\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Karl Weierstrass}
\newcommand{\DestPrefix}{Weierstrass-1856-}
\newcommand{\PdfTitle}{Karl Weierstrass, Three Papers on Abelian Functions, 1849, 1854 and 1856. Original text with an AI translation into English}
\newcommand{\PdfSubject}{Weierstrass's memoir of 1856 on Abelian functions and its two forerunners, in German and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{de}
\newcommand{\OrigName}{German}
\newcommand{\OrigBabel}{ngerman}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}

\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\MisP}{.30}\newcommand{\MisN}{.29}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{\MisP\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{\MisP\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{\MisN\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[\MisP\linewidth][l]{Print}\hspace{.01\linewidth}\makebox[\MisP\linewidth][l]{Read}\hfill\makebox[\MisN\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\WideNotes}{\renewcommand{\MisP}{.235}\renewcommand{\MisN}{.415}}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\newunicodechar{…}{\ldots}
\newcommand{\so}[1]{\emph{#1}}
\newcommand{\Auth}[1]{#1}
\newcommand{\Defn}[1]{\emph{#1}}
\newcommand{\MF}[1]{#1}
\let\rho\varrho
\renewcommand{\centerdot}{\cdot}
\newcommand{\tsum}{\sum}
\newcommand{\Atop}[2]{\overset{\scriptscriptstyle #1}{#2}}
\newcommand{\Underset}[2]{\underset{\scriptstyle\rule{0pt}{1.7ex}#1}{#2}}
\newcommand{\Powfr}[2]{{#1}^{#2}}
\newcommand{\Pow}[2]{{#1}^{#2}}
\newcommand{\smfrac}[2]{\tfrac{#1}{#2}}
\newcommand{\fnfrac}[2]{\tfrac{#1}{#2}}
\newcommand{\Neg}{\phantom{-}}
\newcommand{\fraka}{\mathfrak{a}}\newcommand{\frakb}{\mathfrak{b}}\newcommand{\frakc}{\mathfrak{c}}\newcommand{\frakm}{\mathfrak{m}}\newcommand{\frakn}{\mathfrak{n}}\newcommand{\frakp}{\mathfrak{p}}\newcommand{\frakr}{\mathfrak{r}}
\newcommand{\frakJ}{\mathfrak{J}}\newcommand{\frakM}{\mathfrak{M}}\newcommand{\frakN}{\mathfrak{N}}\newcommand{\frakU}{\mathfrak{U}}
\newcommand{\ofrakM}{\Atop{0}{\frakM}}
\newcommand{\pbar}{\overline{p}}
\newcommand{\sqrtRx}{\sqrt{\vphantom{R(x_2)}\smash[b]{R(x_\varrho)}}}
\DeclareMathOperator{\Al}{\mathfrak{Al}}
\DeclareMathOperator{\Alrm}{Al}
\DeclareMathOperator{\al}{al}
\DeclareMathOperator{\am}{am}
\DeclareMathOperator{\sn}{sn}
\DeclareMathOperator{\cn}{cn}
\DeclareMathOperator{\dn}{dn}
\newcommand{\Subsection}[1]{\par\addvspace{8pt}\noindent\textbf{#1.}\enspace}
\newcommand{\TitleOfPrint}[2]{\par\vskip 22pt{\centering\color{Ink}{\LARGE #1\par}\vskip 8pt{\large #2\par}}\vskip 12pt}
\newcommand{\Abbr}[2]{\ifnum\pdfstrcmp{\Here}{en}=0 #2\else #1\fi}
\newenvironment{theorem}{\SmallHead{\Abbr{Theorem}{Theorem}.}\begingroup\itshape}{\par\endgroup}
\newenvironment{beweis}{\SmallHead{\Abbr{Beweis}{Proof}.}}{\par}
\renewcommand{\Sym}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}\raggedright      
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 4.5pt\Rule\end{minipage}\par}

\UnitName{de}{1}{1849}
\UnitName{de}{2}{1854}
\UnitName{de}{3}{Einleitung}
\UnitName{de}{4}{1.\ Kapitel}
\UnitName{de}{5}{2.\ Kapitel}
\UnitName{en}{1}{1849}
\UnitName{en}{2}{1854}
\UnitName{en}{3}{Introduction}
\UnitName{en}{4}{Chapter~1}
\UnitName{en}{5}{Chapter~2}

\begin{document}
\Drop{cover}{0}{Karl Weierstrass}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1849, 1854, 1856}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Karl Weierstrass}\par
\vskip 6mm
\noindent{\fontsize{26}{31}\selectfont\color{Ink}Theorie der Abel'schen Functionen\par}
\vskip 2mm
\noindent{\large\color{Ink}mit den beiden Vorläufern von 1849 und 1854\par}
\vskip 5mm
\noindent{\Large\color{Ink}Theory of Abelian Functions, with its two forerunners}\par
\vskip 8mm\Rule\vskip 7mm
\noindent{\large The memoir of 1856 inverts the hyperelliptic integrals of the first kind, for any number of variables. It defines the Abelian functions by a system of differential equations, finds their analytic form and the algebraic relations between them, and treats the elliptic functions as the simplest case. The paper of 1849 derives relations between the complete integrals that generalize Legendre's relation. The paper of 1854 announces the solution of the inversion problem and gives its main formulas.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text}{German, 1849, 1854 and 1856}
\ReadingChoice{en-1}{English translation}{AI translation of the three papers}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The three papers in German and English}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same part in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The three papers in German and English}
\THead
\URow{1}{}{111--131}{Beitrag zur Theorie der Abel'schen Integrale}{A Contribution to the Theory of Abelian Integrals}
\SRow{a1}{§~1}{[Ein besonderer Fall des Abel'schen Theorems; Werthe eines Doppelintegrals]}{[A particular case of Abel's theorem; values of a double integral]}
\SRow{a2}{§~2}{[Der Fall des dritten Grades: die Legendre'sche Gleichung]}{[The case of degree three: Legendre's equation]}
\SRow{a3}{§~3}{[Umkehrung der Integral-Gleichungen; die Grössen $K$, $K'$, $J$, $J'$]}{[Inversion of the integral equations; the quantities $K$, $K'$, $J$, $J'$]}
\SRow{a4}{§~4}{[Ableitung der Relationen zwischen den Grössen $K$, $K'$, $J$, $J'$]}{[Derivation of the relations between the quantities $K$, $K'$, $J$, $J'$]}
\SRow{a5}{§~5}{[Folgerungen aus den Relationen; Ausdruck der Hülfsfunctionen durch Reihen]}{[Consequences of the relations; expression of the auxiliary functions by series]}
\URow{2}{}{133--152}{Zur Theorie der Abel'schen Functionen}{On the Theory of Abelian Functions}
\SRow{b1}{1}{[Die Integralgleichungen und die Functionen $\operatorname{al}$]}{[The integral equations and the functions $\operatorname{al}$]}
\SRow{b2}{2}{[Die Grössen $K$; Perioden der Functionen $\operatorname{al}$]}{[The quantities $K$; periods of the functions $\operatorname{al}$]}
\SRow{b3}{3}{[Die Functionen $\operatorname{al}$ als Quotienten von Potenzreihen; Göpel und Rosenhain]}{[The functions $\operatorname{al}$ as quotients of power series; Göpel and Rosenhain]}
\SRow{b4}{4}{[Integrale dritter und zweiter Art; die Functionen $\operatorname{Al}$]}{[Integrals of the third and second kind; the functions $\operatorname{Al}$]}
\SRow{b5}{5}{[Relationen zwischen den $K$ und $J$; die Functionen $\operatorname{Al}$ durch Reihen dargestellt]}{[Relations between the $K$ and $J$; the functions $\operatorname{Al}$ expressed by series]}
\URow{3}{}{285--288}{Theorie der Abel'schen Functionen. Einleitung}{Theory of Abelian Functions. Introduction}
\URow{4}{1}{288--331}{Erklärung der Abel'schen Functionen; Bestimmung der analytischen Form derselben}{Definition of the Abelian functions; determination of their analytic form}
\SRow{1}{§~1}{[Bezeichnungen; Potenzreihen für kleine Werthe der Argumente]}{[Notation; power series for small values of the arguments]}
\SRow{2}{§~2}{[Ausdehnung auf beliebige Werthe der Argumente durch das Abel'sche Theorem]}{[Extension to arbitrary values of the arguments by Abel's theorem]}
\SRow{3}{§~3}{[Die Form der Coefficienten von $M(x)$, $N(x)$ und $\varphi(x)$]}{[The form of the coefficients of $M(x)$, $N(x)$ and $\varphi(x)$]}
\SRow{4}{§~4}{[Die Functionen $\operatorname{al}$ und ihre analytische Form]}{[The functions $\operatorname{al}$ and their analytic form]}
\SRow{5}{§~5}{Algebraische Relationen unter den \Auth{Abel}'schen Functionen und deren ersten Differential-Coefficienten}{Algebraic relations among the \Auth{Abel}ian functions and their first derivatives}
\SRow{6}{§~6}{Die \Auth{Abel}'schen Integral-Functionen}{The \Auth{Abel}ian integrals as functions}
\URow{5}{2}{331--380}{Einige allgemeine Betrachtungen über die Darstellung eindeutiger analytischer Functionen durch Reihen; Digression über die elliptischen Transcendenten}{Some general considerations on the representation of single-valued analytic functions by series; a digression on elliptic transcendents}
\SRow{7}{§~7}{[Eindeutige Functionen als Quotienten beständig convergirender Potenzreihen]}{[Single-valued functions as quotients of power series that converge everywhere]}
\SRow{8}{§~8}{Zur Theorie der elliptischen Functionen}{On the theory of elliptic functions}
\SRow{9}{§~9}{Fortsetzung}{Continuation}
\SRow{10}{§~10}{Fortsetzung}{Continuation}
\SRow{11}{§~11}{Uebergang zu den \Auth{Jacobi}'schen Reihen}{Transition to \Auth{Jacobi}'s series}
\SRow{12}{§~12}{Fortsetzung}{Continuation}
\SRow{13}{§~13}{Schluß der die elliptischen Functionen betreffenden Entwicklungen}{Conclusion of the developments on elliptic functions}
\par\vskip 6pt\noindent{\small The print has no table of contents. Titles in square brackets are ours; in the print these sections have a number only.\par}
\vfill\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Beitrag zur Theorie der Abel'schen Integrale (1849)}
\TitleOfPrint{\Pg{111}Beitrag zur Theorie der Abel'schen Integrale.}{(Beilage zum Jahresbericht über das Gymnasium zu Braunsberg in dem Schuljahre 1848--1849.)}
Unter den sogenannten \Example{41}vollständigen \Example{15}elliptischen \Example{27}Integralen der ersten und zweiten Art (den \Example{29}Modular- und elliptischen Quadranten nach \Auth{Gudermann's} Benennung), welche zu zwei \Example{10}conjugirten Moduln gehören, findet bekanntlich ein einfacher, zuerst von \Auth{Legendre} aufgefundener Zusammenhang statt, welcher in den jetzt gebräuchlichen Zeichen durch die Gleichung
\[
KE'+EK'-KK' = \frac{\pi}{2}
\]
dargestellt wird. In der vorliegenden Abhandlung beabsichtige ich, für die Abel'schen Integrale aller Ordnungen eine \Example{34}Reihe analoger Relationen zu entwickeln, welche, wie ich glaube, nicht bekannt sind. Es findet sich zwar (Crelle's Journal, Bd. 19, S. 312) eine gelegentliche Bemerkung von \Auth{Jacobi}, eine von ihm aufgefundene Verallgemeinerung des Legendre'schen \Example{35}Satzes betreffend; allein nach den Andeutungen, die derselbe a. a. O. giebt, glaube ich annehmen zu dürfen, dass die Relation, welche er im Sinne hat, mit derjenigen übereinstimme, die später \Auth{Hädenkamp} (Crelle's Journal, Bd. 22, S. 184) auf dem von Jacobi angegebenen Wege hergeleitet hat. Die Resultate indess, zu welchen ich gelangt bin, sind nicht nur von dem Hädenkamp'schen verschieden, sondern auch weit einfacher und mit der Legendre'schen Formel übereinstimmender.

Die von mir entwickelten Relationen sind für die Theorie der Abel'schen Transcendenten von besonderer Bedeutung. Ich beschäftige mich seit längerer \Pg{112}Zeit mit dieser Theorie und namentlich mit der Hauptaufgabe, die von Jacobi eingeführten \Example{36}umgekehrten Functionen der Abel'schen Integrale erster Art wirklich darzustellen. Es ist mir gelungen, diese Aufgabe vollständig zu lösen, auf einem Wege, welcher von dem bisher von \Auth{Göpel} u. A. betretenen gänzlich verschieden ist. Ich gehe nämlich unmittelbar von den \Example{28}Integral-Gleichungen aus, durch welche jene Functionen definirt werden, und zeige zunächst, mit Hülfe des Abel'schen Theorems, dass sie sämmtlich Wurzeln einer und derselben algebraischen Gleichung sind, deren Coefficienten ich sodann durch eine Anzahl von \Example{24}Hülfsfunctionen ausdrücke, welche den sogenannten $\Theta$-Functionen, auf welche Jacobi die elliptischen Functionen zurückgeführt hat, vollkommen analog sind, und gleich diesen durch unendliche, nach einem einfachen Gesetze gebildete und \Example{7}beständig convergirende Reihen dargestellt werden können. Diese Reihen-Entwickelungen gewinne ich, indem ich für die genannten Hülfsfunctionen mehrere \Example{9}charakteristische Eigenschaften nachweise, durch welche sie vollständig bestimmt werden. Dazu aber ist die Kenntniss der Relationen, welche der Gegenstand des gegenwärtigen Aufsatzes sind, ein wesentliches Erforderniss. Nun hat zwar der Weg, den ich bei Behandlung der Abel'schen Transcendenten eingeschlagen, das Eigenthümliche, dass man auf ihm selbst in ungesuchter Weise zu jenen Relationen geführt wird, wie ich sie denn in der That auch so zuerst gefunden habe. Es ist aber diese Art der Herleitung einigermassen umständlich, indem namentlich die Bestimmung einiger Constanten Weitläufigkeiten macht. Um so erwünschter war es mir, in einem von \Auth{Abel} in der Abhandlung: Sur une propriété remarquable d'une classe très-étendue de fonctions transcendantes (Œuvres complètes, Tome II, pag. 54) begründeten Theoreme, durch welches die bekannten Sätze über die Vertauschung von Parameter und Argument bei der dritten Art der elliptischen Integrale eine sehr bemerkenswerthe Verallgemeinerung erhalten, die eigentliche Quelle zu entdecken, aus der die in Rede stehenden Relationen, so wie noch andere weit allgemeinere, auf eben so einfachem als directem Wege abgeleitet werden können.

\Sect{a1}{\Pg{113}§~1.}{}{§ 1. [Ein besonderer Fall des Abel'schen Theorems; Werthe eines Doppelintegrals]}
Es sei $R(x)$ eine \Example{18}ganze Function von $x$; $a$, $b$ seien irgend zwei Wurzeln der Gleichung $R(x)=0$, und es werde
\[
\tag{1.}
\frac{1}{2}\,\frac{R(x)-R(y)}{(x-y)^2} - \frac{1}{4}\,\frac{R'(x)+R'(y)}{x-y} = F(x,y)
\]
gesetzt, wo $R'(x)$, $R'(y)$ die ersten \Example{13}Differential-Coefficienten von $R(x)$, $R(y)$ bedeuten, so dass, wie man sich leicht überzeugt, $F(x,y)$ eine \so{ganze} Function von $x$, $y$ ist. Alsdann gilt als ein besonderer Fall des angeführten Abel'schen Theorems die folgende Gleichung, in welcher $\alpha$, $\beta$ irgend zwei bestimmte Werthe der Veränderlichen $x$, $y$ bezeichnen:
\[
\tag{2.}
\sqrt{R(\alpha)}\int_b^\beta \frac{dy}{(y-\alpha)\sqrt{R(y)}} - \sqrt{R(\beta)}\int_a^\alpha \frac{dx}{(x-\beta)\sqrt{R(x)}} = 2\int_a^\alpha\int_b^\beta \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}}.
\]

Als nothwendige Bedingung des Bestehens dieser Gleichung ist noch hinzuzufügen, dass innerhalb der Grenzen der Integration $x-y$ nicht gleich Null werden darf.

Es ist nämlich
\[
\begin{gathered}
\frac{d}{dx}\,\frac{\sqrt{R(x)}}{y-x} = \left(\frac{1}{2}\,\frac{R'(x)}{y-x} + \frac{R(x)}{(y-x)^2}\right)\cdot\frac{1}{\sqrt{R(x)}},\\
\frac{d}{dy}\,\frac{\sqrt{R(y)}}{x-y} = \left(\frac{1}{2}\,\frac{R'(y)}{x-y} + \frac{R(y)}{(x-y)^2}\right)\cdot\frac{1}{\sqrt{R(y)}},\\
\frac{d}{dx}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}} - \frac{d}{dy}\,\frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}} = \frac{2F(x,y)}{\sqrt{R(x)}\,\sqrt{R(y)}},
\end{gathered}
\]
also
\[
\begin{aligned}
\int_a^\alpha\int_b^\beta \frac{2F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} &= \int_b^\beta dy \int_a^\alpha \frac{d}{dx}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}}\,dx - \int_a^\alpha dx \int_b^\beta \frac{d}{dy}\,\frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}}\,dy\\
&= \sqrt{R(\alpha)}\int_b^\beta \frac{dy}{(y-\alpha)\sqrt{R(y)}} - \sqrt{R(\beta)}\int_a^\alpha \frac{dx}{(x-\beta)\sqrt{R(x)}}.
\end{aligned}
\]

Es sei nun
\[
R(x) = (x-a_1)(x-a_2)\ldots(x-a_{2n+1})
\]
und es werde zunächst angenommen, dass die Grössen $a_1$, $a_2$, $\ldots$ sämmtlich reell und so geordnet seien, dass
\[
a_1 < a_2 < a_3 < \ldots < a_{2n+1}.
\]

\Pg{114}Alsdann hat $R(x)$, wenn $x$ zwischen den Grenzen $a_\mu$, $a_{\mu+1}$ enthalten ist, wo $\mu$ irgend eine der Zahlen $1, 2, \ldots\ 2n$ bedeutet, dasselbe Zeichen wie $(-1)^{\mu-1}$, so dass man setzen kann
\[
\sqrt{R(x)} = \pm i^{\mu-1}\sqrt{(-1)^{\mu-1}R(x)},
\]
wo $\sqrt{(-1)^{\mu-1}R(x)}$ den positiven Werth der Quadratwurzel aus der positiven Grösse $(-1)^{\mu-1}R(x)$ bezeichnen soll. Liegt $x$ zwischen $-\infty$ und $a_1$, so hat man
\[
\sqrt{R(x)} = \pm i\sqrt{-R(x)},
\]
und wenn $x$ zwischen $a_{2n+1}$ und $+\infty$ enthalten ist,
\[
\sqrt{R(x)} = \pm\sqrt{+R(x)}.
\]
Um nun einem Integral wie $\displaystyle\int\frac{F(x)\,dx}{\sqrt{R(x)}}$ eine ganz bestimmte Bedeutung zu geben, werde für das Folgende festgesetzt, dass bei der Integration von den beiden Werthen, welche $\sqrt{R(x)}$ hat, immer derjenige in Anwendung kommen soll, den man erhält, wenn man in den vorstehenden Formeln das \so{obere} Zeichen nimmt.

Dies festgestellt, setze man in der Gleichung (2.) $a=a_\mu$, $b=a_\nu$ und nehme zunächst an, dass $\nu>\mu+1$, aber $<2n+1$ sei, so darf man $\alpha=a_{\mu+1}$, $\beta=a_{\nu+1}$ nehmen, weil in diesem Fall die Differenz $x-y$ innerhalb der Grenzen der Integration nicht gleich Null wird. Die linke Seite wird alsdann gleich Null, und man erhält demnach
\[
\tag{3.}
\int_{a_\mu}^{a_{\mu+1}}\int_{a_\nu}^{a_{\nu+1}} \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} = 0.
\]
Wenn aber $\nu=\mu+1$, so kann man den Werth des Doppel-Integrals
\[
\int_{a_\mu}^{a_{\mu+1}}\int_{a_{\mu+1}}^{a_{\mu+2}} \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}},
\]
welches durch $S$ bezeichnet werden möge, mit Hülfe der Gleichung (2.) nicht direct auf dieselbe Weise ermitteln; man gelangt jedoch dazu auf folgendem Wege.

Es werde $a_\mu$ durch $a$, $a_{\mu+1}$ durch $c$, $a_{\mu+2}$ durch $b$ bezeichnet, so ist
\[
S = -\int_a^c\int_b^c \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}}.
\]

\Pg{115}Sodann seien $s$, $t$ zwei \so{positive} Grössen, so gewählt, dass $c-s>a$ und $c+t<b$ bleibt, so ist $S$ die Grenze, welcher sich das Doppel-Integral
\[
-\int_a^{c-s}\int_b^{c+t} \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} = S'
\]
nähert, wenn $s$, $t$ unendlich klein werden. Für dieses letztere Integral aber darf man vermöge der Gleichung (2.) setzen
\[
\frac{1}{2}\int_a^{c-s} \frac{\sqrt{R(c+t)}\,dx}{(x-c-t)\sqrt{R(x)}} - \frac{1}{2}\int_b^{c+t} \frac{\sqrt{R(c-s)}\,dy}{(y-c+s)\sqrt{R(y)}}.
\]
Dieser Ausdruck wandelt sich, wenn $x=c-u$, $y=c+v$ gesetzt wird, in den folgenden um:
\[
S' = \frac{1}{2}\int_{c-a}^s \frac{\sqrt{R(c+t)}}{(u+t)\sqrt{R(c-u)}}\,du - \frac{1}{2}\int_{b-c}^t \frac{\sqrt{R(c-s)}}{(v+s)\sqrt{R(c+v)}}\,dv.
\]

Es mögen jetzt $\sigma$, $\tau$ zwei bestimmte Werthe von $s$ und $t$ bezeichnen, die nur so klein anzunehmen sind, dass sich $\sqrt{R(c-s)}$, $\sqrt{R(c+t)}$ für alle Werthe von $s$, $t$, welche nicht grösser als $\sigma$, $\tau$ sind, durch convergirende Reihen, die nach aufsteigenden Potenzen dieser Veränderlichen fortschreiten, darstellen lassen. Alsdann hat man
\[
\begin{aligned}
2S' = \sqrt{R(c+t)}\int_{c-a}^\sigma \frac{du}{(t+u)\sqrt{R(c-u)}} &- \sqrt{R(c-s)}\int_{b-c}^\tau \frac{dv}{(s+v)\sqrt{R(c+v)}}\\
{}+\int_\sigma^s \frac{\sqrt{R(c+t)}\,du}{(t+u)\sqrt{R(c-u)}} &- \int_\tau^t \frac{\sqrt{R(c-s)}\,dv}{(s+v)\sqrt{R(c+v)}}.
\end{aligned}
\]

Die Integrale
\[
\int_{c-a}^\sigma \frac{du}{(t+u)\sqrt{R(c-u)}},\qquad \int_{b-c}^\tau \frac{dv}{(s+c)\sqrt{R(c+v)}}\Sic{1}
\]
bleiben für alle Werthe von $t$, $s$ innerhalb der für diese Veränderlichen bezeichneten Grenzen endlich; $\sqrt{R(c+t)}$, $\sqrt{R(c-s)}$ nähern sich aber, wenn $t$, $s$ unendlich klein werden, der Grenze $\sqrt{R(c)}=0$. Daraus folgt, dass die Grenze von $S'$ für $t=0$, $s=0$ dieselbe ist wie die, welcher sich die Formel
\[
\frac{1}{2}\int_\sigma^s \frac{\sqrt{R(c+t)}\,du}{(t+u)\sqrt{R(c-u)}} - \frac{1}{2}\int_\tau^t \frac{\sqrt{R(c-s)}\,dv}{(s+v)\sqrt{R(c+v)}}
\]
nähert, wenn $s$, $t$ unendlich klein werden.

\Pg{116}Nach den oben für $\sqrt{R(x)}$ getroffenen Bestimmungen kann man nun, da $c-u$ zwischen $a_\mu$ und $a_{\mu+1}$, $c+v$ zwischen $a_{\mu+1}$ und $a_{\mu+2}$ liegt, setzen
\[
\begin{aligned}
\sqrt{R(c+v)} &= i^\mu\sqrt{(-1)^\mu R'(c)}\,.\,\sqrt{v\,.\,(1+F(v))}\Sic{2},\\
\sqrt{R(c-u)} &= i^{\mu-1}\sqrt{(-1)^\mu R'(c)}\,.\,\sqrt{u\,.\,(1+F(-u))}\Sic{3},
\end{aligned}
\]
wo $F(v)$ in eine convergirende Reihe entwickelt werden kann, die nur ganze, positive Potenzen von $v$ enthält, und $F(-u)$ aus $F(v)$ hervorgeht, wenn man $-u$ für $v$ setzt. $\sqrt{u}$ und $\sqrt{v}$ sind positiv zu nehmen. Alsdann ist
\[
\begin{aligned}
\int_\sigma^s \frac{\sqrt{R(c+t)}\,du}{(t+u)\sqrt{R(c-u)}} &= \int_\sigma^s \frac{i\sqrt{t\,.\,(1+F(t))}\Sic{4}\,du}{(t+u)\sqrt{u\,.\,(1+F(-u))}\Sic{5}}\\
&= i\int_\sigma^s \frac{\sqrt{t}\,du}{(t+u)\sqrt{u}} + i\sqrt{t}\int_\sigma^s \frac{F(t)-F(-u)}{t+u}\cdot\frac{du}{\sqrt{u\,.\,(1+F(-u))}\Sic{6}}.
\end{aligned}
\]
Der zweite Theil auf der rechten Seite dieser Gleichung lässt sich, weil $F(t)-F(-u)$ durch $t+u$ dividirbar ist, in eine Reihe von Gliedern entwickeln, welche nur positive Potenzen von $s$, $\sigma$, $t$ enthalten und für $t=0$ verschwinden. Ebenso findet man
\[
\int_\tau^t \frac{\sqrt{R(c-s)}\,dv}{(s+v)\sqrt{R(c+v)}} = -i\int_\tau^t \frac{\sqrt{s}\,dv}{(s+v)\sqrt{v}} + \text{ Glieder, die für } s=0 \text{ verschwinden.}
\]

Daraus ergiebt sich, dass der Werth von $S$ die Grenze ist, welcher sich die Formel
\[
\frac{i}{2}\int_\sigma^s \frac{\sqrt{t}\,du}{(t+u)\sqrt{u}} + \frac{i}{2}\int_\tau^t \frac{\sqrt{s}\,dv}{(s+v)\sqrt{v}}
\]
nähert, wenn $t$, $s$ unendlich klein werden. Diese Formel lässt sich aber, wenn man bei dem ersten Integrale die Substitution $\frac{\sqrt{u}}{\sqrt{v}}=w\Sic{7}$, bei dem anderen die Substitution $\frac{\sqrt{s}}{\sqrt{v}}=w$ anwendet, und $\frac{\sqrt{s}}{\sqrt{\tau}}=p$, $\frac{\sqrt{\sigma}}{\sqrt{t}}=q$ setzt, umwandeln in
\[
\frac{1}{i}\int_p^q \frac{dw}{1+w^2},
\]
welcher Ausdruck für $s=0$, $t=0$ übergeht in
\[
\frac{1}{i}\int_0^\infty \frac{dw}{1+w^2} = \frac{\pi}{2i}.
\]

\Pg{117}Es ist demnach
\[
S = \frac{\pi}{2i},
\]
oder
\[
\tag{4.}
\int_{a_\mu}^{a_{\mu+1}}\int_{a_{\mu+1}}^{a_{\mu+2}} \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} = \frac{\pi}{2i}.
\]

\Sect{a2}{§~2.}{}{§ 2. [Der Fall des dritten Grades: die Legendre'sche Gleichung]}
Die Doppel-Integrale auf der linken Seite der Gleichungen (3, 4) des vorhergehenden § können, weil $F(x,y)$ in Beziehung auf $x$ sowohl als $y$ eine ganze Function vom $(2n-1)^{\text{ten}}$ Grade ist, dargestellt werden als ein \Example{4}Aggregat von Gliedern, von denen jedes ein Product zweier Abel'schen Integrale der ersten und zweiten Art ist; die Gleichungen (3, 4) geben also eine Reihe von Relationen unter solchen Integralen, die man in Erweiterung der Legendre'schen Benennung \so{\Example{39}vollständige} Abel'sche Integrale nennen kann.

Wenn $R(x)$ vom dritten Grade ist, so ist $F(x,y)=\frac{1}{4}(y-x)$, und es reduciren sich die Gleichungen auf die einzige
\[
\tag{1.}
\int_{a_1}^{a_2}\int_{a_2}^{a_3} \frac{(y-x)\,dx\,dy}{4\sqrt{R(x)}\,\sqrt{R(y)}} = \frac{\pi}{2i},
\]
oder
\[
\tag{2.}
\int_{a_1}^{a_2}\int_{a_2}^{a_3} \frac{(y-x)\,dx\,dy}{4\sqrt{R(x)}\,\sqrt{-R(y)}} = \frac{\pi}{2}.
\]

Setzt man
\[
\sqrt{\frac{x-a_1}{a_2-a_1}} = t,\qquad \sqrt{\frac{y-a_1}{a_2-a_1}} = s,\qquad \sqrt{\frac{a_2-a_1}{a_3-a_1}} = k,
\]
so ist
\[
\begin{aligned}
\frac{dx}{2\sqrt{R(x)}} &= \frac{1}{\sqrt{a_3-a_1}}\,\frac{dt}{\sqrt{(1-t^2)(1-k^2t^2)}}\\
\frac{dy}{2\sqrt{-R(y)}} &= \frac{1}{\sqrt{a_3-a_1}}\,\frac{ds}{\sqrt{(s^2-1)(1-k^2s^2)}},
\end{aligned}
\]
und die Gleichung (2.) geht, wenn man
\[
\begin{aligned}
\int_0^1 \frac{dt}{\sqrt{(1-t^2)(1-k^2t^2)}} &= K, & \int_1^{\frac{1}{k}} \frac{dt}{\sqrt{(t^2-1)(1-k^2t^2)}} &= K_1,\\
\int_0^1 \frac{k^2s^2\,ds}{\sqrt{(1-s^2)(1-k^2s^2)}} &= J, & \int_1^{\frac{1}{k}} \frac{k^2s^2\,ds}{\sqrt{(s^2-1)(1-k^2s^2)}} &= J_1
\end{aligned}
\]
\Pg{118}setzt, über in die folgende:
\[
\tag{3.}
KJ_1 - JK_1 = \frac{\pi}{2}.
\]
Diese Gleichung ist identisch mit der oben angeführten Legendre'schen. Denn es ist
\[
J = K-E,
\]
und wenn man
\[
k' = \sqrt{1-k^2},\qquad t = \frac{1}{k}\sqrt{1-k'^2w^2}
\]
setzt, so erhält man
\[
K_1 = \int_0^1 \frac{dw}{\sqrt{(1-w^2)(1-k'^2w^2)}} = K',
\]
und durch dieselbe Substitution
\[
J_1 = E',
\]
mithin
\[
KE'-(K-E)K' = \frac{\pi}{2},
\]
oder
\[
\tag{4.}
KE'+EK'-KK' = \frac{\pi}{2}.
\]

Ich werde jetzt zeigen, dass man den Gleichungen (3, 4) des \Go{\Here-s-a1}{§~1} eine ganz ähnliche Gestalt geben kann, wie der Gleichung (3.) dieses §. Zu dem Ende wird es aber nöthig sein, einige Bemerkungen über die Form, unter welcher nach meiner Ansicht die Abel'schen Transcendenten zu behandeln sind, voraus zu schicken.

\Sect{a3}{§~3.}{}{§ 3. [Umkehrung der Integral-Gleichungen; die Grössen K, K', J, J']}
Dem System der Integral-Gleichungen, von welchem man nach \Auth{Jacobi} in der Theorie der Abel'schen Transcendenten ausgehen muss, kann man immer folgende Form geben, welche mir die angemessenste zu sein scheint, wenn man die Analogie dieser Functionen mit den elliptischen so viel als möglich will hervortreten lassen.

Es werde die Function $R(x)$ in zwei Factoren $P(x)$, $Q(x)$ zerfällt, und zwar sei
\[
\begin{aligned}
P(x) &= (x-a_1)(x-a_3)\ldots(x-a_{2n-1})(x-a_{2n+1})\Sic{8},\\
Q(x) &= (x-a_2)(x-a_4)\ldots(x-a_{2n})\Sic{9}.
\end{aligned}
\]
Ferner werde
\[
\frac{1}{2}\sqrt{\frac{Q(a_{2\fraka-1})}{(a_{2\fraka}-a_{2\fraka-1})\,P'(a_{2\fraka-1})}} = g_\fraka,\qquad \frac{g_\fraka P(x)}{x-a_{2\fraka-1}} = F_\fraka(x)
\]
gesetzt, wo $\fraka$, wie überhaupt jeder im Folgenden als Index vorkommende \Pg{119}deutsche Buchstabe, eine der Zahlen $1, 2, 3, \ldots\ n$ bedeutet, und es seien $x_1$, $x_2$, $\ldots$ $x_n$ $n$ Veränderliche, welche als Functionen eben so vieler veränderlichen Argumente $u_1$, $u_2$, $\ldots$ $u_n$ durch die Gleichungen
\[
\tag{1.}
\left\{\;
\begin{aligned}
u_1 &= \sum\int_{a_{2\fraka-1}}^{x_\fraka} \frac{F_1(x)\,dx}{\sqrt{R(x)}}\\
u_2 &= \sum\int_{a_{2\fraka-1}}^{x_\fraka} \frac{F_2(x)\,dx}{\sqrt{R(x)}}\\
&\ldots\ldots\ldots\ldots\ldots\\
u_n &= \sum\int_{a_{2\fraka-1}}^{x_\fraka} \frac{F_n(x)\,dx}{\sqrt{R(x)}}
\end{aligned}
\right.
\]
definirt werden, in denen sich das Summenzeichen auf den Index $\fraka$ bezieht. Es handelt sich darum, die Functionen $x_1$, $x_2$, $\ldots$ $x_n$ durch ihre Argumente in einer für alle Werthe der letzteren gültig bleibenden Form wirklich auszudrücken.

Zunächst erhält man für dieselben unendliche Reihen, die nach ganzen positiven Potenzen von $u_1$, $u_2$, $\ldots$ $u_n$ fortschreiten, und zwar ist, wenn man durch $(u_1, u_2, \ldots\ u_n)_\alpha$ eine homogene Function des $\alpha^{\text{ten}}$ Grades von $u_1$, $u_2$, $\ldots$ bezeichnet,
\[
\tag{2.}
\sqrt{\frac{x_\fraka-a_{2\fraka-1}}{a_{2\fraka}-a_{2\fraka-1}}} = u_\fraka + (u_1, u_2, \ldots\ u_n)_3 + (u_1, u_2, \ldots\ u_n)_5 + \cdots
\]

Diese Reihen convergiren zwar nicht beständig, aber doch für alle Werthe von $u_1$, $u_2$, $\ldots$, die ihrem \Example{3}absoluten Betrage nach bestimmte Grenzen nicht überschreiten. Sodann kann man mit Hülfe des Abel'schen Theorems nachweisen, dass $x_1$, $x_2$, $\ldots$ $x_n$ Wurzeln einer und derselben Gleichung $n^{\text{ten}}$ Grades sind, der man die Form
\[
\tag{3.}
\frac{a_2-a_1}{x-a_1}\,p_1^2 + \frac{a_4-a_3}{x-a_3}\,p_2^2 + \cdots + \frac{a_{2n}-a_{2n-1}}{x-a_{2n-1}}\,p_n^2 = 1
\]
geben kann, wo $p_1$, $p_2$, $\ldots$ $p_n$ \so{\Example{32}eindeutige} Functionen von $u_1$, $u_2$, $\ldots$ $u_n$ sind, die ganz den Charakter rationaler Functionen besitzen. In Reihen nach Potenzen von $u_1$, $u_2$, $\ldots$ entwickelt haben sie genau dieselbe Gestalt wie die Reihe auf der rechten Seite der Gleichung (2.), woraus erhellt, dass $p_\fraka$ eine ungrade Function von $u_1$, $u_2$, $\ldots$ ist. Ferner hat man
\[
\tag{4.}
p_\fraka = \sqrt{\frac{(a_{2\fraka-1}-x_1)(a_{2\fraka-1}-x_2)\ldots(a_{2\fraka-1}-x_n)}{(a_{2\fraka-1}-a_{2\fraka})\,P'(a_{2\fraka-1})}}.
\]

\Pg{120}Für $n=1$ ergiebt sich, wenn man $x$, $u$, $p$ für $x_1$, $u_1$, $p_1$ schreibt,
\[
\begin{aligned}
u &= \int_{a_1}^x \frac{\frac{1}{2}\sqrt{a_3-a_1}\,.\,dx}{\sqrt{(x-a_1)(x-a_2)(x-a_3)}},\\
p &= \sqrt{\frac{x-a_1}{a_2-a_1}},
\end{aligned}
\]
woraus
\[
u = \int_0^p \frac{dp}{\sqrt{(1-p^2)(1-k^2p^2)}},\qquad k^2 = \frac{a_2-a_1}{a_3-a_1}
\]
folgt, so dass $p=\sin\am u$, oder nach \Auth{Gudermann's} kürzerer Bezeichnung (Theorie der Modular-Functionen) $p=\sn u$ ist. In Erweiterung dieser letzteren Bezeichnung setze ich
\[
p_\fraka = \sn(u_1, u_2, \ldots\ u_n)_\fraka,
\]
sowie ferner
\begin{align*}
\sqrt{\frac{(a_{2\fraka}-x_1)(a_{2\fraka}-x_2)\ldots(a_{2\fraka}-x_n)}{P(a_{2\fraka})}} &= \cn(u_1, u_2, \ldots\ u_n)_\fraka \tag{5.}\\
\sqrt{\frac{(a_{2n+1}-x_1)(a_{2n+1}-x_2)\ldots(a_{2n+1}-x_n)}{P(a_{2n+1})}} &= \dn(u_1, u_2, \ldots\ u_n). \tag{6.}
\end{align*}
Auf diese Weise sind in die Theorie der \Example{1}Abel'schen Transcendenten $(2n+1)$ Functionen eingeführt, welche mit den drei elliptischen Functionen
\[
\sin\am u = \sn u,\qquad \cos\am u = \cn u,\qquad \Delta\am u = \dn u,
\]
in welche sie für $n=1$ übergehen, eine grosse Aehnlichkeit haben. So z. B. lässt sich $\sn(u+v)$ rational durch $\sn u$, $\frac{d\sn u}{du}$, $\sn v$, $\frac{d\sn v}{dv}$ ausdrücken vermittelst der Formel
\[
\sn(u+v) = \frac{\sn u^2-\sn v^2}{\sn u\,\dfrac{d\sn v}{dv} - \sn v\,\dfrac{d\sn u}{du}} = \frac{\sn u^2-\sn v^2}{\sn u\cn v\dn v - \sn v\cn u\dn u},
\]
und ähnliche Formeln gelten für $\cn(u+v)$ und $\dn(u+v)$. Für die angegebenen Functionen mehrerer Veränderlichen aber findet man,
\[
\frac{a_{2\fraka}-a_{2\fraka-1}}{2g_\fraka} = e_\fraka
\]
setzend:
\begin{multline*}
\sum_\fraka e_\fraka\left(\sn(u_1, u_2, \ldots)_\fraka\,\frac{d\sn(v_1, v_2, \ldots)_\fraka}{dv_\frakb} - \sn(v_1, v_2, \ldots)_\fraka\,\frac{d\sn(u_1, u_2, \ldots)_\fraka}{du_\frakb}\right)\cdot\sn(u_1+v_1, u_2+v_2, \ldots)_\fraka\\
{}= e_\frakb\,.\,(\sn^2(u_1, u_2, \ldots)_\frakb - \sn^2(v_1, v_2, \ldots)_\frakb). \tag{7.}
\end{multline*}

Setzt man in dieser Gleichung $\frakb$ der Reihe nach gleich $1, 2, \ldots\ n$, so erhält \Pg{121}man $n$ Gleichungen, vermittelst welcher die $n$ Functionen $\sn(u_1+v_1, u_2+v_2, \ldots)_\fraka$ rational durch $\sn(u_1, u_2, \ldots)_\fraka$, $\sn(v_1, v_2, \ldots)_\fraka$ und deren partielle Differential-Coefficienten, welche letztere algebraische Functionen jener sind, ausgedrückt werden können. Ähnliches gilt für die durch $\cn$, $\dn$ bezeichneten Functionen. Bezeichnet man ferner
\begin{align*}
\int_{a_{2\frakb-1}}^{a_{2\frakb}} \frac{F_\fraka(x)\,dx}{\sqrt{R(x)}} \quad\text{durch}\quad & K_{\fraka,\frakb}, \tag{8.}\\
\int_{a_{2\frakb}}^{a_{2\frakb+1}} \frac{F_\fraka(x)\,dx}{\sqrt{R(x)}} \quad\text{durch}\quad & \frac{\overline{K}_{\fraka,\frakb}}{i} \tag{9.}
\end{align*}
und setzt
\[
\tag{10.}
\sum_{\frakc=\frakb}^{\frakc=n} \overline{K}_{\fraka,\frakc} = \overline{K}_{\fraka,\frakb} + \overline{K}_{\fraka,\frakb+1} + \cdots + \overline{K}_{\fraka,n} = K'_{\fraka,\frakb},
\]
so haben diese $2\,.\,n^2$ \Example{8}bestimmten Integrale $K_{\fraka,\frakb}$, $K'_{\fraka,\frakb}$ für die Theorie der Abelschen Transcendenten eine ganz ähnliche Bedeutung wie die Grössen $K$, $K'$ für die elliptischen Functionen. So z. B. findet man, wenn man
\[
\tag{11.}
\omega_\fraka = \frakm_1K_{\fraka,1} + \frakm_2K_{\fraka,2} + \cdots + \frakm_nK_{\fraka,n} + (\frakn_1K'_{\fraka,1} + \frakn_2K'_{\fraka,2} + \cdots + \frakn_nK'_{\fraka,n})i
\]
setzt, wo $\frakm_1$, $\frakn_1$, $\frakm_2$, $\frakn_2$, $\ldots$ ganze (positive oder negative) Zahlen bedeuten, für die Functionen $\sn$, $\cn$, $\dn$ die charakteristischen Gleichungen
\[
\tag{12.}
\left\{\;
\begin{aligned}
\sn(u_1+2\omega_1, u_2+2\omega_2, \ldots\ u_n+2\omega_n)_\fraka &= (-1)^{\frakm_\fraka+\frakn_1+\frakn_2+\cdots+\frakn_{\fraka-1}} &&\sn(u_1, u_2, \ldots\ u_n)_\fraka\\
\cn(u_1+2\omega_1, u_2+2\omega_2, \ldots\ u_n+2\omega_n)_\fraka &= (-1)^{\frakm_\fraka+\frakn_1+\frakn_2+\cdots+\frakn_\fraka} &&\cn(u_1, u_2, \ldots\ u_n)_\fraka\\
\dn(u_1+2\omega_1, u_2+2\omega_2, \ldots\ u_n+2\omega_n) &= (-1)^{\frakn_1+\frakn_2+\cdots+\frakn_n} &&\dn(u_1, u_2, \ldots\ u_n),
\end{aligned}
\right.
\]
in welchen Formeln, wenn $\fraka=1$ ist, $\frakn_0=0$ zu setzen ist.

Die Functionen $\sn$, $\cn$, $\dn$ stehen übrigens in einem einfachen algebraischen Zusammenhange, vermöge dessen je $(n+1)$ derselben durch die übrigen ausgedrückt werden können.

Was nun ferner die Abel'schen Integrale der \so{zweiten} Art anlangt, so lassen sich dieselben durch $n$ neue Functionen der Argumente $u_1$, $u_2$, $\ldots$ ausdrücken, von denen ich die $\fraka^{\text{te}}$ durch $J(u_1, u_2, \ldots\ u_n)_\fraka$ bezeichne und auf folgende Weise definire. Man denke sich $x_1$, $x_2$, $\ldots$ vermittelst der Gleichung (3.) durch $u_1$, $u_2$, $\ldots$ ausgedrückt und setze \Pg{122}
\[
\tag{13.}
J(u_1, u_2, \ldots\ u_n)_\fraka = \sum_\frakb\int_{a_{2\frakb-1}}^{x_\frakb} \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\cdot\frac{F_\fraka(x)\,dx}{\sqrt{R(x)}},
\]
mit der Bestimmung, dass $x$ und $\sqrt{R(x)}$ bei jeder einzelnen Integration dieselben Werthe durchlaufen wie in den Gleichungen (1.).\footnote{In der Formel (13.) und in einigen folgenden habe ich mir erlaubt, die allgemein eingeführte Bezeichnung für ein bestimmtes Integral in einem Sinne zu gebrauchen, in welchem sie auch dann noch anwendbar bleibt, wenn die Function unter dem Integral-Zeichen an einer der Grenzen der Integration oder an beiden unendlich wird. Es sei nämlich $F(x)$ eine Function von $x$, die für alle Werthe dieser Veränderlichen \so{innerhalb} eines gegebenen Intervalls, dessen Grenzen $a$, $b$ sind, endlich bleibt, und es lasse sich dieselbe für alle Werthe von $x$ in der Nähe von $a$ durch eine Reihe von der Form
\[
\mathbf{S}A(x-a)^m,
\]
so wie für die Werthe von $x$ in der Nähe von $b$ durch eine Reihe
\[
\mathbf{S}B(x-b)^n
\]
darstellen. Sind nun $\alpha$, $\beta$ zwei bestimmte Werthe von $x$ innerhalb des gegebenen Intervalls, der erste in der Nähe von $a$, der andere in der Nähe von $b$ angenommen, so kann man, wenn unter den Exponenten $m$, $n$ keiner gleich $-1$ ist (auf welchen Fall ich mich hier beschränke), setzen
\[
\int_\alpha^\beta F(x)\,dx = C + \mathbf{S}\,\frac{1}{n+1}\,B(\beta-b)^{n+1} - \mathbf{S}\,\frac{1}{m+1}\,A(\alpha-a)^{m+1},
\]
wo $C$ einen von $\alpha$, $\beta$ unabhängigen Werth hat. Wenn die Exponenten $m+1$, $n+1$ sämmtlich positiv sind, so ist
\[
C = \int_a^b F(x)\,dx.
\]
Weil aber $C$ auch dann noch einen bestimmten endlichen Werth hat, wenn einige der Exponenten $m+1$, $n+1$ negativ sind, so scheint es mir gestattet und angemessen zu sein, die Formel $\int_a^b F(x)\,dx$ allgemein als das constante Glied in der Entwickelung von $\int_\alpha^\beta F(x)\,dx$ nach Potenzen von $(\alpha-a)$ und $(\beta-b)$ zu definiren. In diesem Sinne ist im Verlauf der Abhandlung die Bezeichnung $\int_a^b$ überall aufzufassen.} Auf diese Weise erklärt ist $J(u_1, u_2, \ldots)_\fraka$ eine für alle Werthe der Argumente $u_1$, $u_2$, $\ldots$ völlig bestimmte, eindeutige Function. Drückt man $dx_1$, $dx_2$, $\ldots$ durch $du_1$, $du_2$, $\ldots$ aus, so ergiebt sich für $J(u_1, u_2, \ldots\ u_n)_\fraka$ der Ausdruck
\[
\tag{14.}
\int\left(\frac{du_\fraka}{\sn^2(u_1, u_2, \ldots)_\fraka} + \sum_\frakb \frac{\sn^2(u_1, u_2, \ldots)_\frakb}{\sn^2(u_1, u_2, \ldots)_\fraka}\,\frac{e_\frakb(a_{2\fraka}-a_{2\fraka-1})\,du_\frakb - e_\fraka(a_{2\frakb}-a_{2\frakb-1})\,du_\fraka}{e_\fraka(a_{2\fraka-1}-a_{2\frakb-1})}\right),
\]
wo für $\frakb$ der Werth $\fraka$ auszuschliessen ist. Durch diese Gleichung ist $J(u_1, u_2, \ldots)_\fraka$ vollständig bestimmt, wenn noch hinzugefügt wird, dass in der Entwickelung dieser Function nach fallenden Potenzen von $u_\fraka$ kein von \Pg{123}$u_1$, $u_2$, $\ldots$ $u_n$ unabhängiges Glied vorkommen darf. Für den Fall der elliptischen Functionen hat man
\[
J(u) = \int\frac{du}{\sn^2u},
\]
während man gewöhnlich die elliptischen Integrale zweiter Art auf die Function $\int_0\dn^2u\,.\,du$ zurückführt, was keinen wesentlichen Unterschied macht. Für die Abel'schen Integrale zweiter Art haben aber die hier gewählten Formen den Vorzug, dass sich viele Formeln einfacher gestalten, als es der Fall sein würde, wenn man, was ohne Schwierigkeit angeht, Functionen von $u_1$, $u_2$, $\ldots$ einführte, welche dem angeführten elliptischen Integral conform sind.

Man bezeichne nun
\[
\tag{15.}
\begin{aligned}
\int_{a_{2\frakb-1}}^{a_{2\frakb}} \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\,\frac{F_\fraka(x)\,dx}{\sqrt{R(x)}} \quad\text{durch}\quad & J_{\fraka,\frakb},\\
\int_{a_{2\frakb}}^{a_{2\frakb+1}} \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\,\frac{F_\fraka(x)\,dx}{\sqrt{R(x)}} \quad\text{durch}\quad & \frac{\overline{J}_{\fraka,\frakb}}{i}
\end{aligned}
\]
und
\[
\tag{16.}
\sum_{\frakc=\frakb}^{\frakc=n} \overline{J}_{\fraka,\frakc} = \overline{J}_{\fraka,\frakb} + \overline{J}_{\fraka,\frakb+1} + \cdots + \overline{J}_{\fraka,n} \quad\text{durch}\quad J'_{\fraka,\frakb},
\]
so erhält man $2\,.\,n^2$ bestimmte Integrale $J_{\fraka,\frakb}$, $J'_{\fraka,\frakb}$, welche man in Erweiterung der Legendre'schen Benennung vollständige Abel'sche Integrale zweiter Art nennen kann, und die in der Theorie der Abel'schen Transcendenten dieselbe Bedeutung haben wie die Grössen
\[
K-E,\ E',
\]
auf welche sie sich für $n=1$ reduciren, für die elliptischen Functionen. Während z. B.
\[
J(u) = \int_0\frac{du}{\sn^2u} = \int_0 k^2\sn^2u\,.\,du - \frac{\cn u\dn u}{\sn u} = u - \int_0\dn^2u\,.\,du - \frac{\cn u\dn u}{\sn u},
\]
und daher, wenn $\frakm$, $\frakn$ ganze Zahlen sind,
\[
J(u+2\frakm K+2\frakn K'i) = J(u) + 2\frakm(K-E) + 2\frakn E'i
\]
ist, so erhält man, wenn man setzt \Pg{124}
\[
\tag{17.}
\left\{\;
\begin{aligned}
\omega_\fraka &= \sum_\frakb(\frakm_\frakb K_{\fraka,\frakb} + \frakn_\frakb K'_{\fraka,\frakb}i)\\
\varepsilon_\fraka &= \sum_\frakb(\frakm_\frakb J_{\fraka,\frakb} + \frakn_\frakb J'_{\fraka,\frakb}i):
\end{aligned}
\right.
\]
\[
\tag{18.}
J(u_1+2\omega_1, u_2+2\omega_2, \ldots\ u_n+2\omega_n)_\fraka = J(u_1, u_2, \ldots\ u_n)_\fraka + 2\varepsilon_\fraka.
\]

Nach diesen vorläufigen Auseinandersetzungen, deren nähere Begründung einer ausführlichen Bearbeitung der Abel'schen Transcendenten vorbehalten bleiben muss, werde ich nun nachweisen, dass die Gleichungen (3, 4) des \Go{\Here-s-a1}{§~1} eine Reihe einfacher Relationen unter den $4\,.\,n^2$ Grössen $K_{\fraka,\frakb}$, $K'_{\fraka,\frakb}$, $J_{\fraka,\frakb}$, $J'_{\fraka,\frakb}$ enthalten.

\Sect{a4}{§~4.}{}{§ 4. [Ableitung der Relationen zwischen den Grössen K, K', J, J']}
Es seien $a$, $b$, $c$, $d$ irgend vier Wurzeln der Gleichung $R(x)=0$, und es werde
\[
\begin{gathered}
\sum_\fraka\left(\frac{a_{2\fraka}-a_{2\fraka-1}}{y-a_{2\fraka-1}} - \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\right)\frac{F_\fraka(x)F_\fraka(y)}{\sqrt{R(x)}\,\sqrt{R(y)}} \text{ durch } U,\\
\int_a^b\int_c^d U\,dx\,dy \text{ durch } T
\end{gathered}
\]
bezeichnet. Substituirt man für $F_\fraka(x)$, $F_\fraka(y)$ die in \Go{\Here-s-a3}{§~3} gegebenen Ausdrücke, so erhält man zunächst
\[
U = \frac{1}{4}\sum_\fraka\frac{Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}\left(\frac{1}{(a_{2\fraka-1}-x)^2(a_{2\fraka-1}-y)} - \frac{1}{(a_{2\fraka-1}-y)^2(a_{2\fraka-1}-x)}\right)\frac{P(x)P(y)}{\sqrt{R(x)}\,\sqrt{R(y)}}
\]
und daraus, indem man
\[
\sum_\fraka\frac{Q(a_{2\fraka-1})}{(a_{2\fraka-1}-x)(a_{2\fraka-1}-y)P'(a_{2\fraka-1})} \text{ durch } V
\]
bezeichnet,
\[
U = \frac{1}{4}\left(\frac{dV}{dx}-\frac{dV}{dy}\right)\frac{P(x)P(y)}{\sqrt{R(x)}\,\sqrt{R(y)}}.
\]
Es ist aber, nach bekannten Sätzen über die \Example{44}Zerlegung der Brüche,
\[
\begin{gathered}
\frac{Q(t)}{(t-x)(t-y)P(t)}\\
{}= \frac{Q(x)}{(x-y)P(x)}\cdot\frac{1}{t-x} - \frac{Q(x)}{(x-y)P(y)}\Sic{10}\cdot\frac{1}{t-y} + \sum_\fraka\frac{Q(a_{2\fraka-1})}{(a_{2\fraka-1}-x)(a_{2\fraka-1}-y)P'(a_{2\fraka-1})}\cdot\frac{1}{t-a_{2\fraka-1}}.
\end{gathered}
\]
Entwickelt man beide Seiten dieser Gleichung nach fallenden Potenzen von \Pg{125}$t$ und setzt die beiden Coefficienten von $t^{-1}$ einander gleich, so ergiebt sich
\[
V = 1 - \frac{Q(x)}{(y-x)P(x)}\Sic{11} + \frac{Q(y)}{(x-y)P(y)}.
\]
Setzt man daher $\frac{Q(x)}{P(x)}=N(x)$, wo dann $R(x)=P^2(x)\,.\,N(x)$ wird, so ist
\[
V = 1 - \frac{N(x)-N(y)}{x-y},
\]
und daher
\[
U = \left(\frac{1}{2}\,\frac{N(x)-N(y)}{(x-y)^2} - \frac{1}{4}\,\frac{N'(x)+N'(y)}{x-y}\right)\cdot\frac{1}{\sqrt{N(x)}\,\sqrt{N(y)}}.
\]
Dieser Ausdruck für $U$ lässt sich (s. \Go{\Here-s-a1}{§~1} im Anfange) umgestalten in den folgenden:
\[
2U = \frac{d}{dx}\,\frac{\sqrt{N(x)}}{(y-x)\sqrt{N(y)}} - \frac{d}{dy}\,\frac{\sqrt{N(y)}}{(x-y)\sqrt{N(x)}}.
\]
Es ist aber
\[
\begin{aligned}
\frac{\sqrt{N(x)}}{(y-x)\sqrt{N(y)}} &= \frac{P(y)}{P(x)}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}}\\
&= \frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}} + \frac{P(y)-P(x)}{y-x}\,\frac{\sqrt{R(x)}}{P(x)\sqrt{R(y)}},\\
\frac{\sqrt{N(y)}}{(x-y)\sqrt{N(x)}} &= \frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}} + \frac{P(x)-P(y)}{x-y}\,\frac{\sqrt{R(y)}}{P(y)\sqrt{R(x)}},
\end{aligned}
\]
und daher, wenn man
\[
\frac{P(x)-P(y)}{x-y} = G(x,y)
\]
setzt,
\[
\begin{aligned}
2U = \frac{d}{dx}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}} &- \frac{d}{dy}\,\frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}}\\
{}+\frac{d}{dx}\,\frac{G(x,y)\sqrt{R(x)}}{P(x)\sqrt{R(y)}} &- \frac{d}{dy}\,\frac{G(x,y)\sqrt{R(y)}}{P(y)\sqrt{R(x)}}.
\end{aligned}
\]

Bezeichnen nun $\alpha$, $\beta$ zwei bestimmte Werthe von $x$ in dem Intervall $(a,b)$, und zwar der erste \Example{26}in der Nähe von $a$, der andere in der Nähe von $b$ gelegen, und ebenso $\gamma$, $\delta$ zwei Werthe von $y$ in dem Intervall $(c,d)$, der erste in der Nähe von $c$, der andere in der Nähe von $d$ gelegen, so ergiebt sich aus der vorstehenden Formel mit Beachtung der im \Go{\Here-s-a1}{§~1} bewiesenen Gleichung \Pg{126}
\[
\frac{d}{dx}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}} - \frac{d}{dy}\,\frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}} = \frac{2F(x,y)}{\sqrt{R(x)}\,\sqrt{R(y)}}:
\]
\[
\begin{aligned}
\int_\alpha^\beta\int_\gamma^\delta U\,dx\,dy = {}&\int_\alpha^\beta\int_\gamma^\delta \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}}\\
&{}+\frac{1}{2}\int_\gamma^\delta\left(\frac{G(\beta,y)\sqrt{R(\beta)}}{P(\beta)\sqrt{R(y)}} - \frac{G(\alpha,y)\sqrt{R(\alpha)}}{P(\alpha)\sqrt{R(y)}}\right)dy\\
&{}-\frac{1}{2}\int_\alpha^\beta\left(\frac{G(x,\delta)\sqrt{R(\delta)}}{P(\delta)\sqrt{R(x)}} - \frac{G(x,\gamma)\sqrt{R(\gamma)}}{P(\gamma)\sqrt{R(x)}}\right)dx.
\end{aligned}
\]

Denkt man sich jetzt beide Seiten dieser Gleichung nach Potenzen von $\alpha-a$, $\beta-b$, $\gamma-c$, $\delta-d$ entwickelt, so ist das constante Glied auf der linken Seite die oben durch $T$ bezeichnete Grösse; auf der rechten Seite aber findet sich als constantes Glied das Doppel-Integral
\[
\int_a^b\int_c^d \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}}.
\]

Mithin
\[
\tag{1.}
\begin{gathered}
\int_a^b\int_c^d \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} = \int_a^b\int_c^d U\,dx\,dy =\\
\sum_\fraka\left\{\int_a^b \frac{F_\fraka(x)\,dx}{\sqrt{R(x)}}\int_c^d \frac{a_{2\fraka}-a_{2\fraka-1}}{y-a_{2\fraka-1}}\,\frac{F_\fraka(y)\,dy}{\sqrt{R(y)}} - \int_c^d \frac{F_\fraka(y)\,dy}{\sqrt{R(y)}}\int_a^b \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\,\frac{F_\fraka(x)\,dx}{\sqrt{R(x)}}\right\}.
\end{gathered}
\]

Nimmt man nun
\[
a = a_{2\frakb-1},\qquad b = a_{2\frakb},\qquad c = a_{2\frakc-1},\qquad d = a_{2\frakc},
\]
so erhält man aus der vorstehenden Gleichung (nach \Go{\Here-s-a1}{§~1}, Gl. 3)
\[
\tag{2.}
\sum_\fraka(K_{\fraka,\frakb}J_{\fraka,\frakc} - J_{\fraka,\frakb}K_{\fraka,\frakc}) = 0.\footnotemark
\]
\footnotetext{Wenn in einer Formel, wie hier, mehrere deutsche Buchstaben $\fraka$, $\frakb$, $\frakc$, $\ldots$ vorkommen, welche, wie schon oben bemerkt worden ist, hier ausschliesslich ganze Zahlen, aus der Reihe $1, 2, 3, \ldots\ n$ genommen, bezeichnen sollen, so bezieht sich das Summenzeichen auf denjenigen von ihnen, der unter dem $\sum$ ausdrücklich angezeigt ist, und der dann sämmtliche in der angegebenen Reihe enthaltenen Werthe durchlaufen muss, während jeder andere einen stehenden Werth hat. Sind unter dem Summenzeichen mehrere Buchstaben bezeichnet, so muss jeder derselben, unabhängig von den übrigen, dieselben Werthe durchlaufen.} Nimmt man
\[
a = a_{2\frakb},\qquad b = a_{2\frakb+1},\qquad c = a_{2\frakc},\qquad d = a_{2\frakc+1},
\]
\Pg{127}so ergiebt sich
\[
\tag{3.}
\sum_\fraka(\overline{K}_{\fraka,\frakb}\overline{J}_{\fraka,\frakc} - \overline{J}_{\fraka,\frakb}\overline{K}_{\fraka,\frakc}) = 0.
\]

Setzt man in dieser Gleichung $\frakm$ für $\frakb$, $\frakn$ für $\frakc$ und summirt von $\frakm=\frakb$ bis $\frakm=n$, und von $\frakn=\frakc$ bis $\frakn=n$, so findet man
\[
\tag{4.}
\sum_\fraka(K'_{\fraka,\frakb}J'_{\fraka,\frakc} - J'_{\fraka,\frakb}K'_{\fraka,\frakc}) = 0.
\]
Nimmt man ferner
\[
a = a_{2\frakb-1},\qquad b = a_{2\frakb},\qquad c = a_{2\frakb},\qquad d = a_{2\frakb+1},
\]
so findet sich (nach \Go{\Here-s-a1}{§~1}, Gl. 4)
\[
\tag{5.}
\sum_\fraka(K_{\fraka,\frakb}\overline{J}_{\fraka,\frakb} - J_{\fraka,\frakb}\overline{K}_{\fraka,\frakb}) = \frac{\pi}{2},
\]
und für
\[
a = a_{2\frakb-2},\qquad b = a_{2\frakb-1},\qquad c = a_{2\frakb-1},\qquad d = a_{2\frakb}:
\]
\[
\tag{6.}
\sum_\fraka(\overline{K}_{\fraka,\frakb-1}J_{\fraka,\frakb} - \overline{J}_{\fraka,\frakb-1}K_{\fraka,\frakb}) = \frac{\pi}{2}
\]
oder
\[
\tag{7.}
\sum_\fraka(K_{\fraka,\frakb}\overline{J}_{\fraka,\frakb-1} - J_{\fraka,\frakb}\overline{K}_{\fraka,\frakb-1}) = -\frac{\pi}{2}.
\]

Nimmt man endlich
\[
a = a_{2\frakb-1},\qquad b = a_{2\fraka}\Sic{12},\qquad c = a_{2\frakc},\qquad d = a_{2\frakc+1},
\]
und es ist entweder $\frakc>\frakb$ oder $\frakc<\frakb-1$, so giebt die Gleichung (3.) des \Go{\Here-s-a1}{§~1}
\[
\tag{8.}
\sum_\fraka(K_{\fraka,\frakb}\overline{J}_{\fraka,\frakc} - J_{\fraka,\frakc}\overline{K}_{\fraka,\frakc}\Sic{13}) = 0.
\]
Setzt man in dieser Gleichung $\frakm$ für $\frakc$ und summirt von $\frakm=\frakc$ bis $\frakm=n$, so erhält man, \so{wenn} $\frakc$ \so{von} $\frakb$ \so{verschieden ist},
\[
\tag{9.}
\sum_\fraka(K_{\fraka,\frakb}J'_{\fraka,\frakc} - J_{\fraka,\frakb}K'_{\fraka,\frakc}) = 0.
\]
Denn wenn $\frakb>\fraka$\Sic{14} ist, so ist jedes Glied, das bei der Summation in Betracht kommt, nach (9.) gleich\Sic{15} Null; wenn aber $\frakb<\fraka$\Sic{16} ist, so sind nur diejenigen Glieder nicht gleich Null, welche man für $\frakm=\frakb-1$ und $\frakm=\frakb$ erhält; deren Summe aber ist in Folge der Gleichungen (5, 6, 7) ebenfalls gleich Null.

Setzt man in der Gleichung (9.) $\frakc=\frakb+1$ und addirt alsdann zu ihr die Gleichung (5.), und bemerkt, dass $K'_{\fraka,\frakb}=\overline{K}_{\fraka,\frakb}+K'_{\fraka,\frakb+1}$, $J'_{\fraka,\frakb}=\overline{J}_{\fraka,\frakb}+J'_{\fraka,\frakb+1}$ ist, so erhält man
\[
\tag{10.}
\sum_\fraka(K_{\fraka,\frakb}J'_{\fraka,\frakb} - J_{\fraka,\frakb}K'_{\fraka,\frakb}) = \frac{\pi}{2}.
\]

\Sect{a5}{\Pg{128}§~5.}{}{§ 5. [Folgerungen aus den Relationen; Ausdruck der Hülfsfunctionen durch Reihen]}
Die Gleichungen (2, 4, 9, 10) des vorhergehenden §, welche hier noch einmal zusammengestellt werden mögen:
\begin{align*}
&\sum_\fraka(K_{\fraka,\frakb}J_{\fraka,\frakc} - J_{\fraka,\frakb}K_{\fraka,\frakc}) = 0, \tag{1.}\\
&\sum_\fraka(K'_{\fraka,\frakb}J'_{\fraka,\frakc} - J'_{\fraka,\frakb}K'_{\fraka,\frakc}) = 0, \tag{2.}\\
&\sum_\fraka(K_{\fraka,\frakb}J'_{\fraka,\frakc} - J_{\fraka,\frakb}K'_{\fraka,\frakc}) = 0,\ \text{ wenn } \frakc\gtrless\frakb, \tag{3.}\\
&\sum_\fraka(K_{\fraka,\frakb}J'_{\fraka,\frakb} - J_{\fraka,\frakb}K'_{\fraka,\frakb}) = \frac{\pi}{2}, \tag{4.}
\end{align*}
enthalten eine Reihe von $(2n^2-n)$ Relationen unter den $4n^2$ Grössen $K_{\fraka,\frakb}$, $J_{\fraka,\frakb}$, $K'_{\fraka,\frakb}$, $J'_{\fraka,\frakb}$. Die erste Gleichung nämlich, deren linke Seite identisch gleich Null wird, wenn man $\frakc=\frakb$ nimmt, und nur ihr Zeichen wechselt, wenn diese beiden Indices unter einander vertauscht werden, giebt $\frac{n(n-1)}{2}$ Relationen; eben so viele die zweite; die dritte aber giebt deren $n(n-1)$, und die vierte $n$, alle zusammen also enthalten $\frac{n(n-1)}{2}+\frac{n(n-1)}{2}+n(n-1)+n=2n^2-n$ Relationen.

Ich werde jetzt aus diesen Relationen noch einige andere herleiten, welche bei den in der Einleitung angedeuteten Reihen-Entwickelungen der Abel'schen Transcendenten gebraucht werden.

Es bezeichne $G$ die \Example{12}Determinante des Systems
\[
\begin{array}{llll}
K_{1,1} & K_{1,2} & \ldots & K_{1,n}\\
K_{2,1} & K_{2,2} & \ldots & K_{2,n}\\
\multicolumn{4}{c}{\ldots\ldots\ldots\ldots\ldots\ldots}\\
K_{n,1} & K_{n,2} & \ldots & K_{n,n},
\end{array}
\]
und $\overline{G}_{\fraka,\frakb}$ den Coefficienten von $K_{\fraka,\frakb}$ in dem Ausdrucke von $G$, so ist, wenn
\[
\tag{5.}
G_{\fraka,\frakb} = \frac{\overline{G}_{\fraka,\frakb}}{G}
\]
gesetzt wird,
\begin{align*}
\sum_\fraka G_{\fraka,\frakb}K_{\fraka,\frakc} &= \left\{\begin{aligned} &0, \text{ wenn } \frakc\gtrless\frakb,\\ &1, \text{ wenn } \frakc=\frakb, \end{aligned}\right. \tag{6.}\\
\sum_\frakc G_{\fraka,\frakc}K_{\frakb,\frakc} &= \left\{\begin{aligned} &0, \text{ wenn } \frakb\gtrless\fraka,\\ &1, \text{ wenn } \frakb=\fraka. \end{aligned}\right. \tag{7.}
\end{align*}
Nun hat man (Gl. 1.)
\[
\sum_\frakc K_{\frakc,\frakm}J_{\frakc,\frakn} = \sum_\frakc K_{\frakc,\frakn}J_{\frakc,\frakm},
\]
also
\[
\sum_{\frakm,\frakc,\frakn} G_{\fraka,\frakm}G_{\frakb,\frakn}K_{\frakc,\frakm}J_{\frakc,\frakn} = \sum_{\frakn,\frakc,\frakm} G_{\fraka,\frakm}G_{\frakb,\frakn}K_{\frakc,\frakn}J_{\frakc,\frakm}.
\]

\Pg{129}Summirt man auf beiden Seiten in Bezug auf die einzelnen Indices in der Ordnung, in welcher sie unter dem Summenzeichen geschrieben stehen, so erhält man mit Hülfe der Gleichung (7.)
\[
\tag{8.}
\sum_\frakn G_{\frakb,\frakn}J_{\fraka,\frakn} = \sum_\frakm G_{\fraka,\frakm}J_{\frakb,\frakm}.
\]
Setzt man daher
\[
\tag{9.}
\sum_\frakc G_{\frakb,\frakc}J_{\fraka,\frakc} = F_{\fraka,\frakb},
\]
so ist
\[
\tag{10.}
F_{\fraka,\frakb} = F_{\frakb,\fraka}.
\]
Multiplicirt man die Formel $G_{\frakc,\frakn}J_{\fraka,\frakn}$ mit $K_{\frakc,\frakb}$ und summirt dann in Bezug auf $\frakc$, $\frakn$, so findet man mit Hülfe der Gleichungen (9, 6)
\[
\tag{11.}
J_{\fraka,\frakb} = \sum_\frakc F_{\fraka,\frakc}K_{\frakc,\frakb}.
\]
Ferner ist (Gl. 3, 4)
\[
\sum_\frakm(K_{\frakm,\frakc}J'_{\frakm,\frakb} - J_{\frakm,\frakc}K'_{\frakm,\frakb}) = \left\{\begin{aligned} &0, \text{ wenn } \frakc\gtrless\frakb,\\ &\frac{\pi}{2}, \text{ wenn } \frakc=\frakb, \end{aligned}\right.
\]
daher
\[
\sum_{\frakm,\frakc} G_{\fraka,\frakc}(K_{\frakm,\frakc}J'_{\frakm,\frakb} - J_{\frakm,\frakc}K'_{\frakm,\frakb}) = \frac{\pi}{2}\,G_{\fraka,\frakb}.
\]
Aber
\[
\begin{aligned}
&\sum_{\frakc,\frakm} G_{\fraka,\frakc}K_{\frakm,\frakc}J'_{\frakm,\frakb} = J'_{\fraka,\frakb},\\
&\sum_{\frakc,\frakm} G_{\fraka,\frakc}J_{\frakm,\frakc}K'_{\frakm,\frakb} = \sum_\frakm F_{\frakm,\fraka}K'_{\frakm,\frakb} = \sum_\frakc F_{\frakc,\fraka}K'_{\frakc,\frakb},
\end{aligned}
\]
also
\[
\tag{12.}
J'_{\fraka,\frakb} = \frac{\pi}{2}\,G_{\fraka,\frakb} + \sum_\frakc F_{\frakc,\fraka}K'_{\frakc,\frakb}.
\]

Endlich ist (Gl. 2.)
\[
\sum_\frakc K'_{\frakc,\frakb}J'_{\frakc,\fraka} = \sum_\frakc K'_{\frakc,\fraka}J'_{\frakc,\frakb},
\]
und daher, wenn man $J'_{\frakc,\fraka}$ und $J'_{\frakc,\frakb}$ vermittelst der Formel (12.) ausdrückt, indem man das eine Mal $\frakc$, $\fraka$, $\frakm$ für $\fraka$, $\frakb$, $\frakc$ und das andere Mal $\frakc$, $\frakb$, $\frakm$ für $\fraka$, $\frakb$, $\frakc$ schreibt, und bemerkt, dass
\[
\sum_{\frakc,\frakm} F_{\frakm,\frakc}K'_{\frakc,\frakb}K'_{\frakm,\fraka} = \sum_{\frakc,\frakm} F_{\frakm,\frakc}K'_{\frakc,\fraka}K'_{\frakm,\frakb}
\]
ist, weil man auf der rechten Seite dieser Gleichung $\frakm$ und $\frakc$ mit einander vertauschen und dann wieder $F_{\frakm,\frakc}$ für $F_{\frakc,\frakm}$ setzen darf, \Pg{130}
\[
\tag{13.}
\sum_\frakc G_{\frakc,\fraka}K'_{\frakc,\frakb} = \sum_\frakc G_{\frakc,\frakb}K'_{\frakc,\fraka}.
\]
Diese Gleichung ist besonders bemerkenswerth, weil in ihr nur Abel'sche Integrale der ersten Gattung vorkommen.

Bezeichnet man den Ausdruck auf der linken Seite dieser Gleichung durch $H_{\fraka,\frakb}$, wo dann
\[
\tag{14.}
H_{\fraka,\frakb} = H_{\frakb,\fraka}
\]
ist, so erhält man noch
\[
\tag{15.}
K'_{\fraka,\frakb} = \sum_\frakc H_{\frakc,\fraka}K_{\frakc,\frakb}\Sic{17}.
\]

Durch die hier entwickelten Formeln wird übrigens auch der Beweis geliefert, dass die $(2n^2-n)$ Gleichungen (1, 2, 3, 4) unabhängig von einander sind, d. h. dass keine von ihnen eine Folge der übrigen ist. Dies wird der Fall sein, wenn sich sämmtliche in denselben vorkommende $4n^2$ Grössen durch $(2n^2+n)$ andere, willkürlich angenommene, ausdrücken lassen.

Nimmt man nun aber die $n^2$ Grössen $K_{\fraka,\frakb}$ willkürlich, die durch $F_{\fraka,\frakb}$, $H_{\fraka,\frakb}$ bezeichneten aber so an, dass den Bedingungs-Gleichungen (10, 14) Genüge geschieht, und drückt dann durch diese Grössen, deren Anzahl $(2n^2+n)$ ist, vermittelst der Formeln (11, 12, 15) $J_{\fraka,\frakb}$, $J'_{\fraka,\frakb}$, $K'_{\fraka,\frakb}$ aus, und substituirt die so erhaltenen Ausdrücke derselben in die Gleichungen (1, 2, 3, 4), so überzeugt man sich mit Hülfe der Relationen (6, 7) leicht, dass in jeder dieser Gleichungen die linke Seite identisch gleich Null wird.

\begin{center}\rule{30mm}{0.4pt}\end{center}

Es ist bei den vorstehenden Entwickelungen ausdrücklich angenommen worden, dass $a_1$, $a_2$, $\ldots$ $a_{2n+1}$, die Wurzeln der Gleichung $R(x)=0$, sämmtlich reell und ihrer Grösse nach geordnet seien. Gleichwohl behalten die gewonnenen Resultate unverändert und ohne Ausnahme ihre Gültigkeit, wenn auch diese Bedingungen nicht erfüllt sind; es bedarf alsdann nur einer geeigneten Modification der in \Go{\Here-s-a1}{§~1} getroffenen Bestimmungen hinsichtlich der Aufeinanderfolge der genannten Wurzeln und der Festsetzung desjenigen Werthes von $\sqrt{R(x)}$, der bei jeder einzelnen Integration genommen werden muss. Ich kann jedoch, des beschränkten Raumes wegen, in nähere Erörterungen über diesen Gegenstand nicht eingehen. Ebenso muss ich es mir versagen, über den in der Einleitung erwähnten Gebrauch der entwickelten Relationen \Pg{131}auch nur andeutungsweise etwas Näheres anzugeben. Ich begnüge mich schliesslich -- besonders um darauf hinzuweisen, dass auch die zuletzt gegebenen Entwicklungen nicht ohne Bedeutung sind -- den allgemeinen Ausdruck der Hülfsfunctionen hinzustellen, auf welche die Abel'schen Transcendenten zurückgeführt werden können.

Es seien $t_1$, $t_2$, $\ldots$ $t_n$ \Example{38}unbeschränkt veränderliche Grössen; $\mu_1$, $\mu_2$, $\ldots$ $\mu_n$, $\nu_1$, $\nu_2$, $\ldots$ $\nu_n$ ganze Zahlen, von denen jede entweder gleich 0, oder gleich 1 zu nehmen ist, $\alpha_1$, $\alpha_2$, $\ldots$ $\alpha_n$ veränderliche ganze Zahlen, deren jede unabhängig von den übrigen jeden zwischen den Grenzen $-\infty$ und $+\infty$ enthaltenen Werth annehmen kann; man bezeichne ferner $\pi H_{\fraka,\frakb}$ durch $\vartheta_{\fraka,\frakb}$, $\frac{\pi}{2}G_{\fraka,\frakb}$ durch $\eta_{\fraka,\frakb}$, und bilde die unendliche Reihe
\[
\mathbf{S}e^{\sum(-\vartheta_{\fraka,\frakb}(\alpha_\fraka-\frac{1}{2}\nu_\fraka)(\alpha_\frakb-\frac{1}{2}\nu_\frakb)+(\alpha_\fraka-\frac{1}{2}\nu_\fraka)(t_\fraka+\mu_\fraka\pi)i)},
\]
wo sich das Summenzeichen $\sum$ auf $\fraka$, $\frakb$, $\mathbf{S}$ aber auf $\alpha_1$, $\alpha_2$ $\ldots$ bezieht. Bezeichnet man die durch diese Reihe dargestellte Function von $t_1$, $t_2$, $\ldots$ durch $\operatorname{Hl}(t_1, t_2, \ldots\ t_n)$, so hat dieselbe je nach den verschiedenen Werthen, die man den Zahlen $\mu_\fraka$, $\nu_\fraka$ geben kann, $4^n$ verschiedene Formen, welche den Jacobischen $\Theta$-Functionen, in welche sie für $n=1$ übergehen, durchaus analog sind. Führt man nun statt $t_1$, $t_2$, $\ldots$ die Argumente $u_1$, $u_2$, $\ldots$ ein, indem man
\[
t_\fraka = \eta_{1,\fraka}u_1 + \eta_{2,\fraka}u_2 + \cdots + \eta_{n,\fraka}u_n
\]
setzt, so erhält man die erwähnten Hülfsfunctionen von $u_1$, $u_2$, $\ldots$ $u_n$, durch welche die von mir eingeführten Functionen $\sn(u_1, u_2, \ldots)_\fraka$, $\cn(u_1, u_2, \ldots)_\fraka$, $\dn(u_1, u_2, \ldots)$, und noch mehrere andere, mit diesen im Zusammenhange stehende, ausgedrückt werden können und zwar eine jede als ein Quotient zweier derselben. Das Nähere hierüber gedenke ich in der erforderlichen Ausführlichkeit in einem grössern Werke zu geben, welches ausser allgemeinen Untersuchungen über die Integrale algebraischer Functionen insbesondere die Grundzüge einer umfassenden Theorie der Abel'schen Transcendenten enthalten soll.

\so{Braunsberg}, 17. Juli 1849.

\setcounter{footnote}{0}\PaperStart{2}{Zur Theorie der Abel'schen Functionen (1854)}
\TitleOfPrint{\Pg{133}Zur Theorie der Abel'schen Functionen.}{(Aus dem Crelle'schen Journal, Bd.~47.)}
Seit mehreren Jahren mit der Theorie der Abel'schen Transcendenten mich beschäftigend, bin ich zu Ergebnissen gelangt, welche der Beachtung der Mathematiker nicht unwerth zu sein scheinen, und die ich in einer Reihe von Abhandlungen ausführlich zu entwickeln beabsichtige. Die erste dieser Abhandlungen, welche bereits vollständig ausgearbeitet ist, soll hauptsächlich die Aufgabe behandeln, die \Example{31}periodischen Functionen mehrerer Argumente, deren Grund-Eigenschaften, wie es zuerst \Auth{Jacobi} nachgewiesen hat, in dem Abel'schen Theorem über die \so{hyper-elliptischen Integrale} ausgesprochen sind, wirklich darzustellen; was dasselbe Problem ist, welches für die Functionen \so{zweier} Argumente bereits von \Auth{Göpel} und \Auth{Rosenhain} mit glänzendem Erfolge gelöset ist, hier aber ganz allgemein erledigt wird; auf einem Wege, der nicht nur gänzlich verschieden ist von dem, welchen die genannten Mathematiker eingeschlagen haben, sondern auch, wie ich schon jetzt behaupten darf, die Aussicht giebt, dass er für noch höhere Transcendenten zu ähnlichen Resultaten führen werde. Das Folgende ist eine kurze Uebersicht meiner Arbeit.

\Sect{b1}{1.}{}{1. [Die Integralgleichungen und die Functionen al]}
Dem Systeme der Integralgleichungen, von welchem man, nach Jacobi, bei der Theorie der Abel'schen Transcendenten ausgehen muss, gebe ich folgende Form, welche ich als die einfachste und für die Behandlung geeignetste erkannt habe. Es sei
\[
R(x) = (x-a_0)(x-a_1)(x-a_2)\ldots(x-a_{2n})
\]
\Pg{134}eine ganze Function $(2n+1)^{\text{ten}}$ Grades; wobei ich zunächst annehme, es seien die Grössen $a_0, a_1, \ldots a_{2n}$ sämmtlich \so{reell} und so geordnet, dass
\[
a_0 > a_1 > a_2 > \ldots > a_{2n}
\]
ist.

Ich zerlege nun $R(x)$ in die zwei Factoren
\[
P(x) = (x-a_1)(x-a_3)\ldots(x-a_{2n-1}) \quad\text{und}\quad Q(x) = (x-a_0)(x-a_2)\ldots(x-a_{2n}),
\]
und stelle, indem ich $u_1, u_2, \ldots u_n$ als unbeschränkt veränderliche Grössen, $x_1, x_2, \ldots x_n$ aber als Functionen derselben betrachte, den Zusammenhang zwischen diesen $2n$ Veränderlichen durch nachstehende $n$ Gleichungen dar:
\[
\left\{
\begin{aligned}
u_1 &= \int_{a_1}^{x_1} \frac{P(x)}{x-a_1}\cdot\frac{dx}{2\sqrt{R(x)}} + \int_{a_3}^{x_2} \frac{P(x)}{x-a_1}\cdot\frac{dx}{2\sqrt{R(x)}} + \cdots + \int_{a_{2n-1}}^{x_n} \frac{P(x)}{x-a_1}\cdot\frac{dx}{2\sqrt{R(x)}},\\
u_2 &= \int_{a_1}^{x_1} \frac{P(x)}{x-a_3}\cdot\frac{dx}{2\sqrt{R(x)}} + \int_{a_3}^{x_2} \frac{P(x)}{x-a_3}\cdot\frac{dx}{2\sqrt{R(x)}} + \cdots + \int_{a_{2n-1}}^{x_n} \frac{P(x)}{x-a_3}\cdot\frac{dx}{2\sqrt{R(x)}},\\
&\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\\
u_n &= \int_{a_1}^{x_1} \frac{P(x)}{x-a_{2n-1}}\cdot\frac{dx}{2\sqrt{R(x)}} + \int_{a_3}^{x_2} \frac{P(x)}{x-a_{2n-1}}\cdot\frac{dx}{2\sqrt{R(x)}} + \cdots + \int_{a_{2n-1}}^{x_n} \frac{P(x)}{x-a_{2n-1}}\cdot\frac{dx}{2\sqrt{R(x)}}.
\end{aligned}
\right.
\tag{1.}
\]

Nun begründe ich, mit Hülfe des Abel'schen Theorems, ausführlich den der Hauptsache nach bereits von Jacobi ausgesprochenen Satz, welchen ich als Fundament der ganzen Theorie betrachte; nämlich, dass zwar für gegebene Werthe von $x_1, x_2, \ldots x_n$ die Grössen $u_1, u_2, \ldots u_n$ unendlich viele verschiedene Werthe haben, umgekehrt aber, wenn $u_1, u_2, \ldots u_n$ gegeben sind, die Werthe von $x_1, x_2, \ldots x_n$, so wie auch die zugehörigen Werthe von $\sqrt{R(x_1)}, \sqrt{R(x_2)}, \ldots \sqrt{R(x_n)}$, völlig bestimmt sind. \so{Und zwar sind $x_1, x_2, \ldots x_n$ die Wurzeln einer Gleichung $n^{\text{ten}}$ Grades, deren Coefficienten völlig bestimmte eindeutige Functionen der unbeschränkt veränderlichen Grössen $u_1, u_2, \ldots u_n$ sind, während eine zweite ganze Function von $x$, deren Coefficienten eben solche Functionen von $u_1, u_2, \ldots u_n$ sind, für $x = x_1, x_2, \ldots x_n$ die zugehörigen Werthe von $\sqrt{R(x_1)}, \sqrt{R(x_2)}, \ldots \sqrt{R(x_n)}$ giebt.}

Hiernach kann jeder symmetrische rationale Ausdruck von $x_1, x_2, \ldots x_n$ als eine eindeutige Function von $u_1, u_2, \ldots u_n$ betrachtet werden. Namentlich \Pg{135}aber zeigt es sich, dass
\[
(a_\alpha-x_1)(a_\alpha-x_2)\ldots(a_\alpha-x_n),
\]
(wo $\alpha$ eine der Zahlen $0, 1, \ldots 2n$ bedeutet) das \so{Quadrat} einer solchen Function ist. Ich bezeichne demgemäss, indem ich die grösseste in $\tfrac{1}{2}\alpha$ enthaltene Zahl durch $\overline{\alpha}$ ausdrücke und
\[
(x-x_1)(x-x_2)\ldots(x-x_n) = L(x)
\]
setze,
\[
\frac{\sqrt{(-1)^{\overline{\alpha}} L(a_\alpha)}}{\sqrt[4]{(-1)^\alpha R'(a_\alpha)}} \quad\text{durch}\quad \operatorname{al}(u_1, u_2, \ldots u_n)_\alpha
\tag{2.}
\]
und nenne diese so definirten $(2n+1)$ Grössen $\operatorname{al}(u_1, u_2, \ldots)_0$, $\operatorname{al}(u_1, u_2, \ldots)_1$ u. s. w. \so{Abel'sche Functionen}, indem sie es sind, die den \so{elliptischen} Functionen $\sin\am u$, $\Delta\am u$ vollkommen entsprechen. In Reihen nach Potenzen von $u_1, u_2, \ldots u_n$ entwickelt, haben sie folgende Gestalt:
\begin{align*}
\operatorname{al}(u_1, u_2, \ldots)_{2\fraka-1} &= \sqrt[4]{\frac{-Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}}\cdot\{u_\fraka + (u_1, u_2, \ldots)_3 + (u_1, u_2, \ldots)_5 + \cdots\}, \tag{3.} \\
\operatorname{al}(u_1, u_2, \ldots)_{2\frakb} &= \sqrt[4]{\frac{P(a_{2\frakb})}{Q'(a_{2\frakb})}}\cdot\{1 + (u_1, u_2, \ldots)_2 + (u_1, u_2, \ldots)_4 + \cdots\}. \tag{4.}
\end{align*}
In diesen Formeln bedeutet $\fraka$ irgend eine der Zahlen $1, 2, \ldots n$; $\frakb$ irgend eine der Zahlen $0, 1, \ldots n$; und durch $(u_1, u_2, \ldots)_\alpha$ wird eine \Example{19}ganze homogene Function $\alpha^{\text{ten}}$ Grades von $(u_1, u_2, \ldots u_n)$ bezeichnet. Ich bemerke überhaupt, dass im Folgenden $\fraka$, $\frakc$, so wie auch $\fraka'$, $\frakc'$ eine der Zahlen $1, 2, \ldots n$; $\frakb$ dagegen eine der Zahlen $0, 1, \ldots n$ bedeuten soll. Ferner ist zu bemerken, dass überall, wo, hier und im Folgenden, die Wurzel ($2^{\text{ten}}$ oder $4^{\text{ten}}$ Grades) eines \so{positiven}, aus den Differenzen $a_0-a_1$, $a_0-a_2$, $\ldots$ $a_1-a_2$, $a_1-a_3$ u. s. w. durch Multiplication und Division gebildeten Ausdrucks vorkommt, stets deren \so{positiver} Werth genommen werden soll.

Die vorstehenden Reihen können nicht für \so{alle} Werthe von $u_1, u_2, \ldots$ \so{convergent} sein. Gleichwohl gehe ich von ihnen aus, indem ich die Functionen $\operatorname{al}(u_1, u_2, \ldots)_\alpha$ zunächst nur für solche Werthe von $u_1, u_2, \ldots$ definire, für welche die aufgestellten Reihen sämmtlich convergiren. Darauf entwickle ich die Haupt-Eigenschaft der so erklärten Functionen: nämlich, dass sich die Werthe derselben, wenn an die Stelle von $u_1, u_2, \ldots$ zweitheilige Grössen $u_1+v_1, u_2+v_2, \ldots$ treten, \so{rational} durch $\operatorname{al}(u_1, u_2, \ldots)_0$, $\operatorname{al}(u_1, u_2, \ldots)_1$, $\ldots$ \Pg{136}$\operatorname{al}(u_1, u_2, \ldots)_{2n}$; $\operatorname{al}(v_1, v_2, \ldots)_0$, $\operatorname{al}(v_1, v_2, \ldots)_1$, $\ldots$ $\operatorname{al}(v_1, v_2, \ldots)_{2n}$ und durch deren partielle Differential-Coefficienten erster Ordnung ausdrücken lassen; worauf ich dann mit Hülfe der so gefundenen Formeln zeige, dass es eindeutige, für \so{alle} Werthe von $u_1, u_2, \ldots$ existirende Functionen von $u_1, u_2, \ldots$ giebt, die mit den durch die obigen Reihen dargestellten Functionen für solche Werthe von $u_1, u_2, \ldots$ übereinstimmen, für welche dieselben convergiren, und die ich dann fortan unter $\operatorname{al}(u_1, u_2, \ldots)_0$, $\operatorname{al}(u_1, u_2, \ldots)_1$, $\ldots$ verstehe. Dies vorausgesetzt, sind die Grössen $x_1, x_2, \ldots x_n$, welche für beliebige Werthe von $u_1, u_2, \ldots u_n$ die Gleichungen (1.) befriedigen, die $n$ Wurzeln der folgenden Gleichung:
\[
\frac{e_1^2\operatorname{al}^2(u_1, u_2, \ldots)_1}{a_1-x} + \frac{e_3^2\operatorname{al}^2(u_1, u_2, \ldots)_3}{a_3-x} + \cdots + \frac{e_{2n-1}^2\operatorname{al}^2(u_1, u_2, \ldots)_{2n-1}}{a_{2n-1}-x} = 1,
\tag{5.}
\]
in welcher
\[
\sqrt{\frac{-Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}} = e_{2\fraka-1}\Sic{18}
\]
gesetzt ist. Ferner hat man:
\[
\begin{aligned}
\sqrt{R(x_\fraka)} = \sum_{\frakb,\frakc}\left\{\frac{e_{2\frakb-1}^2 P(x_\fraka)\operatorname{al}(u_1, u_2, \ldots)_{2\frakb-1}}{a_{2\frakb-1}-x_\fraka}\cdot\frac{\partial\operatorname{al}(u_1, u_2, \ldots)_{2\frakb-1}}{\partial u_\frakc}\right\}.\\[-2pt]
{\scriptstyle \frakb,\,\frakc\,=\,1,\,2,\,\ldots\,n}\qquad\qquad
\end{aligned}
\tag{6.}
\]

Uebrigens lassen sich statt der Formeln (5, 6) andere von ganz ähnlicher Gestalt aufstellen, in welchen $n$ beliebige von den Functionen $\operatorname{al}(u_1, u_2, \ldots)_0$, $\operatorname{al}(u_1, u_2, \ldots)_1$, $\ldots$ vorkommen. Indem man ferner die Differentiale dieser Functionen durch $x_1, x_2, \ldots x_n$ ausdrückt, findet man Veranlassung, noch eine Reihe anderer Functionen einzuführen; nämlich die durch die Formel
\[
\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta} = \sqrt{\pm(a_\alpha-a_\beta)}\,.\operatorname{al}(u_1, u_2, \ldots)_\alpha\operatorname{al}(u_1, u_2, \ldots)_\beta\,.\sum_\fraka\left\{\frac{\sqrt{R(a_\fraka)}\Sic{19}}{(x_\fraka-a_\alpha)(x_\fraka-a_\beta)L'(x_\fraka)}\right\}
\tag{7.}
\]
dargestellten, wo das obere oder das untere Zeichen von $(a_\alpha-a_\beta)$ gilt, jenachdem $\alpha<\beta$ oder $\alpha>\beta$ ist. ($\alpha, \beta$ bedeuten je zwei verschiedene Zahlen aus der Reihe $0, 1, 2, \ldots 2n$.) Man hat alsdann
\[
\frac{\partial\operatorname{al}(u_1, u_2, \ldots)_\alpha}{\partial u_\fraka} = -\frac{e_{2\fraka-1}^2}{\sqrt{\pm(a_\alpha-a_{2\fraka-1})}}\cdot\operatorname{al}(u_1, u_2, \ldots)_{2\fraka-1}\operatorname{al}(u_1, u_2, \ldots)_{\alpha,2\fraka-1},
\tag{8.}
\]
vorausgesetzt, dass $\alpha \gtrless 2\fraka-1$ ist. Aus dieser Gleichung ergiebt sich die be\Pg{137}merkenswerthe Relation
\[
e_{2\fraka-1}^2\frac{\partial\operatorname{al}^2(u_1, u_2, \ldots)_{2\fraka-1}}{\partial u_\frakc} = e_{2\frakc-1}^2\frac{\partial\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakc-1}}{\partial u_\fraka}.
\tag{9.}
\]

Zwischen den Functionen $\operatorname{al}(u_1, u_2, \ldots)_\alpha$, $\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta}$ finden übrigens zahlreiche Relationen Statt. Insbesondere sind folgende zu bemerken:
\[
\frac{\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakb}}{e_{2\frakb}^2} = 1 - \mathop{\sum\left\{\frac{e_{2\fraka-1}^2\operatorname{al}^2(u_1, u_2, \ldots)_{2\fraka-1}}{a_{2\frakb}-a_{2\fraka-1}\Sic{20}}\right\}}_{\fraka\,=\,1,\,\ldots\,n},
\tag{10.}
\]
\[
\begin{aligned}
\pm\frac{\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakb,2\frakc-1}}{e_{2\frakb-1}^2}\Sic{21} = {}& \operatorname{al}^2(u_1, u_2, \ldots)_{2\frakc-1} + \frac{e_{2\frakc-1}^2}{a_{2\frakb}+a_{2\frakc-1}}\Sic{22}\\
& + \mathop{\sum\left\{\frac{e_{2\fraka-1}^2\operatorname{al}^2(u_1, u_2, \ldots)_{2\fraka-1,2\frakc-1}}{a_{2\frakb}-a_{2\fraka-1}\Sic{23}}\right\}}_{\fraka\,=\,1,\,\ldots\,\frakc-1}\\
& - \mathop{\sum\left\{\frac{e_{2\fraka-1}^2\operatorname{al}^2(u_1, u_2, \ldots)_{2\fraka-1,2\frakc-1}}{a_{2\frakb}-a_{2\fraka-1}\Sic{24}}\right\}}_{\fraka\,=\,\frakc+1,\,\ldots\,n}.
\end{aligned}
\tag{11.}
\]
In der letzteren Gleichung gilt das obere oder das untere Zeichen, je nachdem $2\frakc-1$ kleiner oder grösser als $2\frakb$ ist. Mittels der Gleichungen (8.) bis (11.) lässt sich auch eine algebraische Gleichung zwischen jedem der $(2n+1)n$ Differential-Coefficienten erster Ordnung der Functionen $\operatorname{al}(u_1, u_1, \ldots)_\alpha\Sic{25}$ und je $n$ der letztern ableiten.

\Sect{b2}{2.}{}{2. [Die Grössen K; Perioden der Functionen al]}
Nunmehr führe ich diejenigen Grössen ein, welche den sogenannten vollständigen elliptischen Integralen \so{erster Art} analog sind. Wenn $x$ reell ist und zwischen den Grenzen $a_{\alpha-1}$ und $a_\alpha$ liegt, so ist
\[
R(x) = (-1)^\alpha(a_0-x)\ldots(a_{\alpha-1}-x)(x-a_\alpha)\ldots(x-a_{2n}),
\]
und man kann daher
\[
\sqrt{R(x)} = \pm i^\alpha\sqrt{a_0-x}\ldots\sqrt{a_{\alpha-1}-x}\,.\sqrt{x-a_\alpha}\ldots\sqrt{x-a_{2n}}
\]
setzen, wo die Wurzeln rechts sämmtlich \so{positiv} zu nehmen sind.

Ferner ist, wenn $x$ zwischen $+\infty$ und $a_0$ liegt:
\[
\sqrt{R(x)} = \pm\sqrt{x-a_0}\ldots\sqrt{x-a_{2n}},
\]
und wenn $x$ zwischen $a_{2n}$ und $-\infty$ enthalten ist:
\[
\sqrt{R(x)} = \pm i^{2n+1}\sqrt{a_0-x}\ldots\sqrt{a_{2n}-x}.
\]

\Pg{138}Wenn nun $a$ und $b$ zwei reelle Grössen sind, so bezeichne ich durch
\[
\overline{\int}_{a}^{b}\frac{F(x)\,dx}{\sqrt{R(x)}},
\]
wo $F(x)$ eine rationale Function von $x$ bedeuten soll, denjenigen besonderen Werth der Formel $\displaystyle\int_a^b\frac{F(x)\,dx}{\sqrt{R(x)}}$, welchen sie dadurch erhält, dass bei der Integration $\sqrt{R(x)}$ stets mittels der obigen Formeln unter Anwendung des \so{obern} Zeichens bestimmt wird. Dies vorausgesetzt, werde
\[
\overline{\int}_{a_\alpha}^{\infty}\frac{P(x)\,dx}{2(x-a_{2\fraka-1})\sqrt{R(x)}} \quad\text{durch}\quad \overset{\alpha}{K}_\fraka
\]
bezeichnet. Dann gilt die Relation:
\[
\overset{0}{K}_\fraka - \overset{1}{K}_\fraka + \overset{2}{K}_\fraka - \cdots + \overset{2n}{K}_\fraka = 0, \quad\text{für}\quad \fraka = 1, 2, \ldots n.
\tag{12.}
\]

Ferner sei
\begin{align*}
K_{\fraka,\frakc} &= \overset{\mathclap{2\frakc-1}}{K}_\fraka - \overset{2\frakc}{K}_\fraka = \overline{\int}_{a_{2\frakc-1}}^{a_{2\frakc}}\frac{P(x)\,dx}{2(x-a_{2\fraka-1})\sqrt{R(x)}} = -\int_{a_{2\frakc-1}}^{a_{2\frakc}}\sqrt{\frac{P(x)}{Q(x)}}\cdot\frac{dx}{2(a_{2\fraka-1}-x)} \tag{13.} \\
i\overline{K}_{\fraka,\frakc} &= \overset{\mathclap{2\frakc-2}}{K}_\fraka - \overset{\mathclap{2\frakc-1}}{K}_\fraka = \overline{\int}_{a_{2\frakc-2}}^{a_{2\frakc-1}}\frac{P(x)\,dx}{2(x-a_{2\fraka-1})\sqrt{R(x)}},
\end{align*}
also
\[
\overline{K}_{\fraka,\frakc} = -\int_{a_{2\frakc-2}}^{a_{2\frakc-1}}\sqrt{\frac{-P(x)}{Q(x)}}\,\frac{dx}{2(x-a_{2\fraka-1})},
\tag{14.}
\]
wo bei der ersten Integration $\sqrt{\dfrac{P(x)}{Q(x)}}$, und bei der andern $\sqrt{\dfrac{-P(x)}{Q(x)}}$ positiv zu nehmen ist. Dann findet sich
\[
\left\{
\begin{aligned}
\overset{0}{K}_\fraka &= K_{\fraka,1} + K_{\fraka,2} + \cdots + K_{\fraka,n}\\
K_\fraka &= K_{\fraka,1}\Sic{26} + K_{\fraka,2} + \cdots + K_{\fraka,n} - i\overline{K}_{\fraka,1}\\
\overset{2}{K}_\fraka &= K_{\fraka,2} + K_{\fraka,3} + \cdots + K_{\fraka,n} - i\overline{K}_{\fraka,1}\\
\overset{3}{K}_\fraka &= K_{\fraka,2} + K_{\fraka,3} + \cdots + K_{\fraka,n} - i\overline{K}_{\fraka,1} - i\overline{K}_{\fraka,2}\\
\overset{4}{K}_\fraka &= K_{\fraka,3} + K_{\fraka,4} + \cdots + K_{\fraka,n} - i\overline{K}_{\fraka,1} - i\overline{K}_{\fraka,2}\\
&\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\\
\overset{2n}{K}_\fraka &= -i\overline{K}_{\fraka,1} - i\overline{K}_{\fraka,2} - \cdots - i\overline{K}_{\fraka,n}.
\end{aligned}
\right.
\tag{15.}
\]

\Pg{139}Ein besonderer Fall des Abel'schen Theorems führt sodann zu den folgenden Relationen, in welchen $\alpha, \beta, \gamma$ Zahlen aus der Reihe $0, 1, 2, \ldots 2n$ bedeuten, und mit dem Symbol $\alpha|\beta$ die Zahl Null bezeichnet wird, wenn $\alpha<\beta$, hingegen die Zahl $1$, wenn $\alpha>\beta$ ist:
\begin{align*}
\operatorname{al}(u_1+\overset{\alpha}{K}_1, \ldots)_\alpha &= \frac{i^{\alpha-2\overline{\alpha}}}{\operatorname{al}(u_1, \ldots)_\alpha}, & \operatorname{al}(u_1-\overset{\alpha}{K}_1, \ldots)_\alpha &= \frac{i^{\alpha-2\overline{\alpha}}}{\operatorname{al}(u_1, \ldots)_\alpha}, \tag{16.} \\
\operatorname{al}(u_1+\overset{\beta}{K}_1, \ldots)_\alpha &= \frac{i^{\beta|\alpha}\operatorname{al}(u_1, \ldots)_{\alpha,\beta}}{\operatorname{al}(u_1, \ldots)_\beta}, & \operatorname{al}(u_1-\overset{\beta}{K}_1, \ldots)_\alpha &= \frac{-i^{\beta|\alpha}\operatorname{al}(u_1, \ldots)_{\alpha,\beta}}{\operatorname{al}(u_1, \ldots)_\beta}. \tag{17.}
\end{align*}
Hieraus lässt sich
\[
\left\{
\begin{aligned}
\operatorname{al}(u_1+2\overset{\alpha}{K}_1, \ldots)_\alpha &= +\operatorname{al}(u_1, \ldots)_\alpha\\
\operatorname{al}(u_1+2\overset{\beta}{K}_1, \ldots)_\alpha &= -\operatorname{al}(u_1, \ldots)_\alpha, \quad\text{wenn}\quad \beta \gtrless \alpha,
\end{aligned}
\right.
\tag{18.}
\]
und wenn man
\[
\begin{aligned}
K_\fraka &= \mu_0\overset{0}{K}_\fraka + \mu_1\overset{1}{K}_\fraka + \cdots + \mu_{2n}\overset{2n}{K}_\fraka,\\
\mu &= \mu_0 + \mu_1 + \cdots + \mu_{2n}
\end{aligned}
\]
setzt, wo unter $\mu_0, \mu_1$ u. s. w. beliebige ganze Zahlen zu verstehen sind,
\[
\operatorname{al}(u_1+2K_1, \ldots)_\alpha = (-1)^{\mu-\mu_\alpha}\operatorname{al}(u_1, \ldots)_\alpha
\tag{19.}
\]
folgern.

Es werde jetzt
\[
K'_{\fraka,\frakc} = \overline{K}_{\fraka,1} + \overline{K}_{\fraka,2} + \cdots + \overline{K}_{\fraka,\frakc}
\tag{20.}
\]
und
\[
\left\{
\begin{aligned}
\omega_\fraka &= \frakm_1K_{\fraka,1} + \frakm_2K_{\fraka,2} + \cdots + \frakm_nK_{\fraka,n},\\
\omega'_\fraka &= \frakn_1K'_{\fraka,1} + \frakn_2K'_{\fraka,2} + \cdots + \frakn_nK'_{\fraka,n},
\end{aligned}
\right.
\tag{21.}
\]
gesetzt (unter $\frakm_1, \frakm_2, \ldots, \frakn_1, \frakn_2, \ldots$ ebenfalls beliebige ganze Zahlen verstanden), so erhält man die Formeln
\[
\operatorname{al}(u_1+2\omega_1, \ldots)_\alpha = (-1)^{\frakm_{\alpha-\overline{\alpha}}}\operatorname{al}(u_1, \ldots)_\alpha,
\tag{22.}
\]
wo, wenn $\alpha=0$ ist, $\frakm_0=0$ genommen werden muss; und
\[
\operatorname{al}(u_1+2\omega'_1i, \ldots)_\alpha = (-1)^{\frakn_n+\frakn_{n-1}+\cdots+\frakn_{\overline{\alpha}+1}}\operatorname{al}(u_1, \ldots)_\alpha,
\tag{23.}
\]
in welcher Formel für $\alpha=2n$ der Factor von $\operatorname{al}(u_1, \ldots)_{2n}$ gleich $1$ zu setzen ist. Ähnliche Relationen erhält man mit Hülfe der Formel (17.) für die Functionen $\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta}$.

\Sect{b3}{\Pg{140}3.}{}{3. [Die Functionen al als Quotienten von Potenzreihen; Göpel und Rosenhain]}
Die Functionen $\operatorname{al}(u_1, u_2, \ldots)_\alpha$ haben die Eigenthümlichkeit, dass sie sämmtlich für dieselben Beträge von $u_1, u_2, \ldots$ unendlich werden. Überdies kann jede derselben, wie es bei dem Beweise des in \Go{\Here-s-b1}{No.~1} angegebenen Hauptsatzes gezeigt wird, (wenn man für die absoluten Beträge von $u_1, u_2, \ldots$ bestimmte, übrigens beliebig weite Grenzen festsetzt, die sie nicht überschreiten sollen), als der Quotient zweier, nach ganzen positiven Potenzen von $u_1, u_2, \ldots$ fortschreitenden Reihen dargestellt werden, welche für alle Werthe dieser Veränderlichen innerhalb der bezeichneten Grenzen convergiren. Dies führt zu der Vermuthung, dass sich $\operatorname{al}(u_1, \ldots)_0$, $\operatorname{al}(u_1, \ldots)_1$, u. s. w. als Brüche mit gemeinschaftlichem Nenner darstellen lassen dürften, bei welchen dieser Nenner sowohl als die \Example{43}Zähler solche Functionen von $u_1, u_2, \ldots$ sind, die nie unendlich werden und sich nach ganzen positiven Potenzen ihrer Argumente in \so{beständig} convergirende Reihen entwickeln lassen. Wenn sich wirklich $\operatorname{al}(u_1, \ldots)_\alpha = \frac{p_\alpha}{p}$ setzen lässt (unter $p, p_\alpha$ Functionen von der eben beschriebenen Art verstanden), so muss $d\log\operatorname{al}(u_1, \ldots)_\alpha$ aus zwei Theilen bestehen, deren einer für alle die Werthe von $u_1, u_2, \ldots$ unendlich wird, für welche $\operatorname{al}(u_1, u_2, \ldots)_\alpha = 0$ ist, der andere hingegen für alle diejenigen, welche $\operatorname{al}(u_1, \ldots)_\alpha$ unendlich machen. Dasselbe ist der Fall für die höheren logarithmischen Differentiale von $\operatorname{al}(u_1, u_2, \ldots)_\alpha$. Angenommen nun, es ergebe sich
\[
d^\mu\log\operatorname{al}(u_1, \ldots)_\alpha = P_\alpha - P,
\]
wo $P_\alpha=\infty$ wird, wenn $\operatorname{al}(u_1, \ldots)_\alpha=0$, und $P=\infty$, wenn $\operatorname{al}(u_1, \ldots)_\alpha=\infty$, so kann man $d^\mu\log p_\alpha = P_\alpha$, $d^\mu\log p = P$ setzen; und da sich $P_\alpha$, $P$ durch $\operatorname{al}(u_1, \ldots)_0$, $\operatorname{al}(u_1, \ldots)_1$ u. s. w. ausdrücken lassen, also auch durch $p_0, p_1, \ldots p_{2n}, p$, so muss man auf diese Weise zu $2n+2$ \Example{14}Differential-Gleichungen für die genannten $2n+2$ Grössen gelangen.*)

Für die \so{elliptischen} Functionen ist die anzustellende Rechnung sehr leicht. Man hat nämlich, wenn $x = \sin\am u$ ist:
\[
\frac{d^2\log x}{du^2} = k^2x^2 - \frac{1}{x^2}.
\]
Setzt man nun $x = \frac{p_1}{p}$, so ergiebt sich
\[
\frac{d^2\log p_1}{du^2} - \frac{d^2\log p}{du^2} = k^2\cdot\frac{p_1^2}{p^2} - \frac{p^2}{p_1^2}.
\]
\Pg{141}Diese Gleichung zerfälle man in zwei, indem man
\[
\frac{d^2\log p_1}{du^2} = -\frac{p^2}{p_1^2}, \qquad \frac{d^2\log p}{du^2} = -\frac{k^2p_1^2}{p^2}
\]
setzt. Nachdem nun vorher gezeigt worden, dass sich $\sin\am u$, wenn der absolute Betrag von $u$ eine beliebig angenommene Grenze nicht übersteigt, als Quotient zweier, nach ganzen Potenzen von $u$ fortschreitenden und für alle unterhalb jener Grenze liegenden Werthe dieser Veränderlichen convergenten Reihen darstellen lässt, kann strenge bewiesen werden, dass sich die durch die beiden vorstehenden Differential-Gleichungen definirten Functionen $p, p_1$ nach ganzen positiven Potenzen von $u$ in beständig (d. h. für alle reellen und imaginären Werthe von $u$) convergirende Reihen entwickeln lassen. Und wenn man die vier willkürlichen Constanten, die sie enthalten, so bestimmt, dass für $u=0$
\[
p = 1, \quad \frac{dp}{du} = 0, \quad p_1 = 0, \quad \frac{dp_1}{du} = 1
\]
ist, so findet sich in der That $\sin\am u = \frac{p_1}{p}$. Ähnliche \Example{16}Entwicklungen giebt es für $\cos\am u$, $\Delta\am u$, und man gelangt auf diese Weise zu denjenigen Darstellungen der elliptischen Functionen, deren Abel in einem Briefe an Legendre (S. Crelle's Journal, B. 4, S. 244; vgl. B. 6, S. 76) erwähnt, ohne jedoch irgendwo die Ausführung, oder eine Andeutung seines Verfahrens gegeben zu haben. Von den Functionen $p, p_1$ aus gelangt man ferner leicht zu den Jacobi'schen Functionen $\Theta(u)$, $\mathrm{H}(u)$, und kann so die Entwicklung der elliptischen Functionen in allen Formen ausführen, ohne dieselbe auf die Transformations- oder Multiplications-Formeln zu gründen. Überhaupt lassen sich die obigen Differential-Gleichungen für $p, p_1$ zur Basis einer vollständigen Theorie der elliptischen Transcendenten machen; wie ich dies in einer bereits im Jahre 1840 von mir verfassten und damals der wissenschaftlichen Prüfungs-Commission zu Münster übergebenen Abhandlung auch wirklich durchgeführt habe.

Für die Functionen $\operatorname{al}(u_1, u_2, \ldots)_\alpha$ habe ich nun eine ähnliche Rechnung versucht. Mit Hülfe der in Nr. 1 erwähnten Formeln, mittels welcher man $\operatorname{al}(u_1+v_1, \ldots)_0$, $\operatorname{al}(u_1+v_1, \ldots)_1$ u. s. w. durch die Functionen von $u_1, u_2, \ldots u_n$ und $v_1, v_2, \ldots v_n$ ausdrücken kann, lassen sich die zweiten Differentiale der Abel'schen Functionen ermitteln, und man erhält $d^2\log\operatorname{al}(u_1, \ldots)_\alpha$ durch \Pg{142}$\operatorname{al}(u_1, \ldots)_0$, $\operatorname{al}(u_1, \ldots)_1$ u. s. w. und deren erste Differentiale ausgedrückt. Mit Benutzung der unter (8.) bis (11.) aufgestellten Relationen lassen sich dann diese Ausdrücke auf die vorhin angegebene Form bringen, und indem man
\[
\operatorname{al}(u_1, \ldots)_\alpha = \frac{p_\alpha}{p}, \qquad \operatorname{al}(u_1, \ldots)_{\alpha,\beta} = \frac{p_{\alpha,\beta}}{p}
\]
setzt, für die Grössen $p, p_\alpha, p_{\alpha,\beta}$ eine hinreichende Anzahl Differential-Gleichungen zweiter Ordnung finden; so wie es sich auch nachweisen lässt, dass die so definirten Functionen sich nach ganzen Potenzen von $u_1, u_2, \ldots$ in beständig convergirende Reihen entwickeln lassen. Auf diese Weise begründete ich (gegen Ende 1847) den Satz, welchen ich als den wichtigsten zur Erreichung meines Zieles, eine für alle Werthe der Argumente $u_1, u_2, \ldots$ geltende Darstellung der Abel'schen Functionen aufzufinden, betrachten durfte: dass nämlich die Functionen $\operatorname{al}(u_1, \ldots)_\alpha$, $\operatorname{al}(u_1, \ldots)_{\alpha,\beta}$ in der Form von Brüchen mit gemeinschaftlichem Nenner sich darstellen lassen, in welchen die Zähler und der Nenner wesentlich den Character \so{ganzer} Functionen haben, indem sie für alle (reellen und imaginären) Werthe der Argumente $u_1, u_2, \ldots$ existiren und sich nach ganzen positiven Potenzen derselben in beständig convergirende Reihen entwickeln lassen. Indem ich nun ferner auf die so gewonnenen Hülfsfunctionen genau dasselbe Verfahren anwandte, welches mich von den oben erwähnten Functionen, durch welche ich die elliptischen Functionen ausgedrückt hatte, zu den sogenannten $\Theta$-Functionen geführt, gelangte ich auf einem, alle Willkürlichkeit ausschliessenden Wege, zu den ebenso einfachen als durch ihre Form ausgezeichneten Reihen, auf welche, für $n=2$, schon vor mir Göpel und Rosenhain die Abel'schen Functionen \so{zweier} Argumente zurückgeführt hatten.

Die zur Erlangung der angegebenen Resultate erforderlichen Rechnungen sind indess nicht ohne Weitläufigkeit. Ich versuchte daher, denselben Grundgedanken verfolgend, auf einem einfacheren Wege den Zweck zu erreichen. Es gelang mir dies, indem ich gleich von Anfang an auch die Abel'schen Integrale zweiter und dritter Art mit in Betracht zog und dieselben durch $u_1, u_2, \ldots u_n$ ausdrückte; in ähnlicher Weise, wie es bei den entsprechenden elliptischen Integralen geschieht.

Göpel's Abhandlung erschien zu der Zeit, als ich mit diesen Untersuchungen beschäftigt war. Seine Resultate sowohl, als sein Verfahren, sind \Pg{143}nicht so einfach, als sie, auch bei dem von ihm gewählten Wege, sein konnten. Von Rosenhain's Arbeit, die erst nach Vollendung der meinigen veröffentlicht worden, kenne ich bis jetzt nur die in diesem Journal aus Briefen an Jacobi mitgetheilten Notizen. So viel daraus zu entnehmen, stimmen für den von ihm behandelten Fall ($n=2$) seine Resultate mit den meinigen, auf durchaus verschiedenem Wege ermittelten, vollkommen überein. Ich glaube aber nicht, dass sich nach den Methoden beider Mathematiker die Abel'schen Functionen von höherer als der ersten Ordnung werden behandeln lassen. Jacobi hat bereits bemerkt, dass schon für $n=3$ die verallgemeinerten $\Theta$-Functionen mehr wesentliche Constanten enthalten, als die Abel'schen Functionen dreier Argumente. Es müssen daher unter diesen Constanten bestimmte \Example{6}Bedingungsgleichungen stattfinden, wenn die betreffenden Reihen zu Abel'schen Functionen führen sollen. Ich habe nun zwar diese Relationen für jeden Werth von $n$ gefunden, zweifle aber, ob dies, wenn man von den genannten Reihen ausgeht, a priori möglich sei, ohne dass die Theorie der Abel'schen Functionen, nach einer andern Methode entwickelt, vorausgesetzt wird.

\Sect{b4}{4.}{}{4. [Integrale dritter und zweiter Art; die Functionen Al]}
Es werde, während $a$ eine willkürliche Grösse bedeutet,
\[
\sum_\fraka\int_{a_{2\fraka-1}}^{x_\fraka}\frac{1}{2}\,\frac{\sqrt{R(a)}}{P(a)}\,\frac{P(x)}{x-a}\,\frac{dx}{\sqrt{R(x)}} = \operatorname{Sl}(u_1, u_2, \ldots)
\tag{24.}
\]
gesetzt, indem man sich $x_1, x_2, \ldots x_n$ durch $u_1, u_2, \ldots u_n$ ausgedrückt vorstellt, und festsetzt, dass bei jeder einzelnen Integration $x$ genau dieselben Werthe durchlaufen soll, wie bei den Integrationen in den Gleichungen (1.). So definirt, lässt sich $\operatorname{Sl}(u_1, u_2, \ldots)$ als eine \so{logarithmische} Function von $u_1, u_2, \ldots$ betrachten; d. h. als eine solche, welche die Form
\[
A\log\varphi(u_1, u_2, \ldots) + \varphi_1(u_1, u_2, \ldots)
\]
hat, wo $\varphi, \varphi_1$ \so{eindeutige} Functionen von $u_1, u_2, \ldots$ sind. Von den vielen Formeln, die sich auf diese Function beziehen, führe ich nur die folgende an:
\[
\begin{aligned}
\frac{\partial\operatorname{Sl}(u_1, \ldots)}{\partial u_\frakc} &= \tfrac{1}{2}e_{2\frakc-1}\operatorname{al}(\overset{\frakc}{w}_1, \ldots)_{2\frakc-1}\operatorname{al}^2(u_1, \ldots)_{2\frakc-1}\,[\operatorname{al}(u_1+\overset{\frakc}{w}_1, \ldots)_{2\frakc-1} + \operatorname{al}(u_1-\overset{\frakc}{w}_1, \ldots)_{2\frakc-1}]\\
&= \frac{e_{2\frakc-1}^2\sqrt{R(a)}}{(a-a_{2\frakc-1})P(a)}\cdot\frac{\operatorname{al}^2(u_1, \ldots)_{2\frakc-1}}{1-\sum\limits_\fraka\left\{\dfrac{e_{2\fraka-1}^2\operatorname{al}^2(u_1, \ldots)_{2\fraka-1}}{a_{2\fraka-1}-a}\right\}},
\end{aligned}
\tag{25.}
\]
\Pg{144}wo
\[
\overset{\frakc}{w}_\fraka = \int_{a_{2\frakc-1}}^{a}\frac{P(x)\,dx}{2(x-a_{2\fraka-1})\sqrt{R(x)}}
\tag{26.}
\]
ist.

Das dem $\sum$ untergesetzte $\fraka$ bedeutet, dass in einer Formel wie $\sum\limits_\fraka A_\fraka$ die Summation auf die veränderliche ganze Zahl $\fraka$ sich beziehe, welche dann alle Werthe von $1$ bis $n$ durchlaufen muss.

Setzt man nun
\[
\frac{P(a)}{\sqrt{R(a)}} = b,
\tag{27.}
\]
so lässt sich jedesmal, wenn $a$ in der Nähe eines der Werthe $a_1, a_3, \ldots a_{2n-1}$ liegt, $\operatorname{Sl}(u_1, u_2, \ldots)$ nach Potenzen von $b$ entwickeln.

Den Coefficienten von $b$ in dieser Entwicklung, für den Fall, wo $a$ wenig von $a_{2\fraka-1}$ verschieden ist, bezeichne ich durch
\[
\operatorname{Sl}(u_1, u_2, \ldots)_\fraka,
\]
wo man dann
\[
d\operatorname{Sl}(u_1, u_2, \ldots)_\frakc = \sum_\fraka\left\{\frac{1}{2}\,\frac{Q(a_{2\frakc-1})}{P'(a_{2\frakc-1})}\,\frac{P(x_\fraka)\,dx_\fraka}{(x_\fraka-a_{2\frakc-1})^2\sqrt{R(x_\fraka)}}\right\},
\tag{28.}
\]
oder auch
\[
d\operatorname{Sl}(u_1, u_2, \ldots)_\frakc = \frac{e_{2\frakc-1}^2\,du_\frakc}{\operatorname{al}^2(u_1, \ldots)_{2\frakc-1}} + \sum_\fraka{}^{\!\prime}\left\{\frac{e_{2\frakc-1}^2e_{2\fraka-1}^2\operatorname{al}^2(u_1, \ldots)_{2\fraka-1}(du_\frakc-du_\fraka)}{(a_{2\frakc-1}-a_{2\fraka-1})\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakc-1}}\right\}
\tag{29.}
\]
findet, in welcher letztern Formel für $\fraka$ der Werth $\frakc$ auszuschliessen ist.

Diese $n$ neuen Grössen $\operatorname{Sl}(u_1, u_2, \ldots)_\fraka$ sind \so{eindeutige} Functionen von $u_1, u_2, \ldots$, von derselben Art wie $\operatorname{al}(u_1, \ldots)_0$ u. s. w. Es lassen sich auf dieselben alle Abel'schen Integrale zweiter Art zurückführen; so wie auf $\operatorname{Sl}(u_1, u_2, \ldots)$ die der dritten.

Ich bezeichne jetzt das bestimmte Integral
\[
\overline{\int}_{a_\alpha}^{\infty}\frac{1}{2}\,\frac{Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}\,\frac{P(x)}{(x-a_{2\fraka-1})^2}\,\frac{dx}{\sqrt{R(x)}} \quad\text{durch}\quad \overset{\alpha}{J}_\fraka,
\tag{30.}
\]
und setze (ähnlich wie oben, wo von den Grössen $\overset{\alpha}{K}_\fraka$ die Rede ist)
\[
\left\{
\begin{gathered}
J_{\fraka,\frakc} = \overset{\mathclap{2\frakc-1}}{J}_\fraka - \overset{2\frakc}{J}_\fraka, \qquad i\overline{J}_{\fraka,\frakc} = \overset{\mathclap{2\frakc-2}}{J}_\fraka - \overset{\mathclap{2\frakc-1}}{J}_\fraka,\\
J'_{\fraka,\frakc} = \overline{J}_{\fraka,1} + \overline{J}_{\fraka,2} + \cdots + \overline{J}_{\fraka,\frakc}.
\end{gathered}
\right.
\tag{31.}
\]
\Pg{145}Dann lässt sich
\[
\frac{\partial\log\operatorname{al}(u_1, u_2, \ldots)_\alpha}{\partial u_\fraka}
\]
durch die Functionen $\operatorname{Sl}(u_1, \ldots)_\fraka$ in folgender Weise ausdrücken:
\[
\frac{\partial\log\operatorname{al}(u_1, u_2, \ldots)_\alpha}{\partial u_\fraka} = \overset{\alpha}{J}_\fraka - \operatorname{Sl}(u_1+\overset{\alpha}{K}_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka + \operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)\;.\Sic{27}
\tag{32.}
\]
Nun lässt sich mit Hülfe der Formel (29.) leicht beweisen, dass
\[
\frac{\partial\operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka}{\partial u_\frakc} = \frac{\partial\operatorname{Sl}(u_1-\overset{\mathclap{2\frakc-1}}{K}_1, \ldots)_\frakc}{\partial u_\fraka}
\tag{33.}
\]
ist, woraus folgt, dass der Ausdruck
\[
\sum_\fraka\{-\overset{\mathclap{2\fraka-1}}{J}_\fraka - \operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka\}\,du_\fraka
\]
\so{ein \Example{40}vollständiges Differential ist.}

Es lässt sich daher eine Function $\operatorname{Al}(u_1, u_2, \ldots)$ dergestalt bestimmen, dass
\[
d\log\operatorname{Al}(u_1, u_2, \ldots) = -\sum_\fraka\{\,\overset{\mathclap{2\fraka-1}}{J}_\fraka + \operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)\}\Sic{28}\,du_\fraka
\tag{34.}
\]
ist, und wenn man dann
\[
\operatorname{al}(u_1, u_2, \ldots)_\alpha = \frac{\operatorname{Al}(u_1, u_2, \ldots)_\alpha}{\operatorname{Al}(u_1, u_2, \ldots)}
\tag{34 a.}
\]
setzt, so erhält man
\[
d\log\operatorname{Al}(u_1, u_2, \ldots)_\alpha = -\sum_\fraka\{\,\overset{\mathclap{2\fraka-1}}{J}_\fraka - \overset{\alpha}{J}_\fraka + \operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{J}_\fraka+\overset{\alpha}{J}_\fraka, \ldots)_\fraka\Sic{29}\}\,du_\fraka.
\tag{35.}
\]

Fügt man diesen Gleichungen die Bestimmung hinzu, dass für $u_1=0$, $u_2=0$, $\ldots$, $u_n=0$ $\operatorname{Al}(u_1, \ldots)=1$ werde, so sind die sämmtlichen durch sie definirten Hülfsfunctionen völlig bestimmt. Entwickelt man sie in Reihen nach Potenzen von $u_1, u_2, \ldots$, so erhält man
\[
\left\{
\begin{aligned}
\operatorname{Al}(u_1, u_2, \ldots) &= 1 + (u_1, u_2, \ldots)_2 + (u_1, u_2, \ldots)_4 + \cdots\\
\operatorname{Al}(u_1, u_2, \ldots)_{2\fraka-1} &= \sqrt[4]{\frac{-Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}}\,\{u_\fraka + (u_1, u_2, \ldots)_3 + (u_1, u_2, \ldots)_5 + \cdots\}\\
\operatorname{Al}(u_1, u_2, \ldots)_{2\frakb} &= \sqrt[4]{\frac{P(a_{2\frakb})}{Q'(a_{2\frakb})}}\,\{1 + (u_1, u_2, \ldots)_2 + (u_1, u_2, \ldots)_4 + \cdots\},
\end{aligned}
\right.
\tag{36.}
\]
\Pg{146}und es lässt sich erweisen, dass diese Reihen für \so{alle} Werthe von $u_1, u_2, \ldots$ convergent sind.

Auf die Function $\operatorname{Al}(u_1, u_2, \ldots)$ lassen sich jetzt auch $\operatorname{Sl}(u_1, \ldots)$ und $\operatorname{Sl}(u_1, \ldots)_\fraka$ zurückführen. Setzt man nämlich
\[
w_\fraka = \int_a^\infty\frac{1}{2}\,\frac{P(x)\,dx}{(x-a_{2\fraka-1})\sqrt{R(x)}}
\tag{37.}
\]
und
\[
\frac{\partial\log\operatorname{Al}(u_1, u_2, \ldots)}{\partial u_\fraka} = \overset{\fraka}{\operatorname{A}}\!\operatorname{l}(u_1, u_2, \ldots),
\tag{38.}
\]
so hat man
\[
\operatorname{Sl}(u_1, u_2, \ldots) = -\sum_\fraka u_\fraka\overset{\fraka}{\operatorname{A}}\!\operatorname{l}(w_1, \ldots) + \frac{1}{2}\log\frac{\operatorname{Al}(u_1+w_1, \ldots)}{\operatorname{Al}(u_1-w_1, \ldots)}.
\tag{39.}
\]

Hieraus lässt sich noch eine Formel herleiten, die für $n=1$ in der Theorie der elliptischen Functionen (namentlich bei Anwendungen derselben) von grossem Nutzen ist, nämlich:
\[
e^{\textstyle\sum\limits_\fraka\int_{a_{2\fraka-1}}^{x_\fraka}\frac{1}{2}\left(1+\frac{P(x)}{P(a)}\,\frac{\sqrt{R(a)}}{\sqrt{R(x)}}\right)\frac{dx}{x-a}} = e^{-\sum\limits_\fraka u_\fraka\overset{\fraka}{\operatorname{A}}\!\operatorname{l}(w_1, \ldots)}\cdot\frac{\operatorname{Al}(u_1+w_1, \ldots)}{\operatorname{Al}(w_1, \ldots)\operatorname{Al}(u_1, \ldots)}.
\tag{40.}
\]
Für $n=1$ dient z. B. dieser Ausdruck dazu, um leicht zu den Formeln zu gelangen, durch welche Jacobi die Rotationsbewegung eines festen Körpers darzustellen gelehrt hat.

\Sect{b5}{5.}{}{5. [Relationen zwischen den K und J; die Functionen Al durch Reihen dargestellt]}
Zur wirklichen Darstellung der Functionen $\operatorname{Al}(u_1, \ldots)$, $\operatorname{Al}(u_1, \ldots)_\alpha$ gelange ich nunmehr auf folgende Weise.

Zunächst entwickle ich die Relation
\[
\operatorname{Al}(u_1+2\overset{\alpha}{K}_1, \ldots) = (-1)^\alpha e^{-2\sum\limits_\fraka\overset{\alpha}{J}_\fraka(u_\fraka+\overset{\alpha}{K}_\fraka)}.\operatorname{Al}(u_1, \ldots).
\tag{41.}
\]
In dieser Gleichung setze ich sodann $u_1+2\overset{\beta}{K}_1$ statt $u_1$ u. s. w. Dies giebt
\[
\operatorname{Al}(u_1+2\overset{\alpha}{K}_1+2\overset{\beta}{K}_1, \ldots) = (-1)^{\alpha+\beta}e^{-2\sum\limits_\fraka[(\overset{\alpha}{J}_\fraka+\overset{\beta}{J}_\fraka)(u_\fraka+\overset{\alpha}{K}_\fraka+\overset{\beta}{K}_\fraka)+\overset{\beta}{K}_\fraka\overset{\alpha}{J}_\fraka-\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka]}.\operatorname{Al}(u_1, \ldots).
\]
Vertauscht man jetzt $\alpha$ und $\beta$ mit einander, so zeigt sich, dass
\[
e^{2\sum\limits_\fraka(\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka-\overset{\alpha}{J}_\fraka\overset{\beta}{K}_\fraka)} = e^{-2\sum\limits_\fraka(\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka-\overset{\alpha}{J}_\fraka\overset{\beta}{K}_\fraka)}
\]
\Pg{147}sein muss. Hieraus folgt, dass
\[
\sum_\fraka(\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka-\overset{\alpha}{J}_\fraka\overset{\beta}{K}_\fraka) = \mu\cdot\tfrac{1}{2}\pi i
\]
ist, wo $\mu$ eine ganze Zahl bedeutet. In der That finde ich durch eine directe Untersuchung der bestimmten Integrale, durch welche $\overset{\alpha}{K}_\fraka$, $\overset{\beta}{K}_\fraka$, $\overset{\alpha}{J}_\fraka$, $\overset{\beta}{J}_\fraka$ ausgedrückt werden:
\[
\sum_\fraka(\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka-\overset{\alpha}{J}_\fraka\overset{\beta}{K}_\fraka) =
\left\{
\begin{aligned}
&+\tfrac{1}{2}\pi i, \quad\text{wenn } \alpha>\beta,\\
&-\tfrac{1}{2}\pi i, \quad\text{wenn } \alpha<\beta.
\end{aligned}
\right.
\tag{42.}
\]
Aus dieser Relation leite ich dann die folgenden ab:
\[
\left\{
\begin{aligned}
&\sum_\fraka(K_{\fraka,\frakc}J_{\fraka,\frakc'}-J_{\fraka,\frakc}K_{\fraka,\frakc'}) = 0,\\
&\sum_\fraka(K'_{\fraka,\frakc}J'_{\fraka,\frakc'}-J'_{\fraka,\frakc}K'_{\fraka,\frakc'}) = 0,\\
&\sum_\fraka(K_{\fraka,\frakc}J'_{\fraka,\frakc'}-J_{\fraka,\frakc}K'_{\fraka,\frakc'}) = 0, \quad\text{wenn } \frakc' \gtrless \frakc,\\
&\sum_\fraka(K_{\fraka,\frakc}J'_{\fraka,\frakc}-J_{\fraka,\frakc}K'_{\fraka,\frakc}) = \tfrac{1}{2}\pi.
\end{aligned}
\right.
\tag{43.}
\]

Diese Relationen, deren Anzahl gleich $(2n-1)n$ ist, entsprechen der bekannten Legendre'schen Gleichung zwischen den ganzen elliptischen Integralen erster und zweiter Art. Ich habe den Beweis derselben in einer Programm-Abhandlung (Braunsberg 1849) veröffentlicht, in welcher ich zugleich über die Resultate, zu welchen ich in der Theorie der Abel'schen Functionen gekommen bin, einige vorläufige Notizen gab, mit der Anzeige, dass ich diese Resultate in einer ausführlichen Schrift darzustellen gedenke; ein Vorhaben, dessen Verwirklichung durch eine Krankheit, die mehrere Jahre lang mich der Arbeit völlig entzog, bisher vereitelt wurde.

Mit Hülfe der aufgestellten Relationen kann man nun aus der Gleichung (41.) folgende zwei allgemeinere Gleichungen herleiten.

Es sei wieder
\[
\begin{aligned}
\omega_\fraka &= \frakm_1K_{\fraka,1} + \frakm_2K_{\fraka,2} + \cdots + \frakm_nK_{\fraka,n}\\
\omega'_\fraka &= \frakn_1K'_{\fraka,1} + \frakn_2K'_{\fraka,2} + \cdots + \frakn_nK'_{\fraka,n}
\end{aligned}
\]
und
\[
\left\{
\begin{aligned}
\varepsilon_\fraka &= \frakm_1J_{\fraka,1} + \frakm_2J_{\fraka,2} + \cdots + \frakm_nJ_{\fraka,n}\\
\varepsilon'_\fraka &= \frakn_1J'_{\fraka,1} + \frakn_2J'_{\fraka,2} + \cdots + \frakn_nJ'_{\fraka,n}
\end{aligned}
\right.
\tag{44.}
\]
(unter $\frakm_1, \frakm_2, \ldots, \frakn_1, \frakn_2, \ldots$ beliebige ganze Zahlen verstanden). Dann hat \Pg{148}man
\[
\left\{
\begin{aligned}
\operatorname{Al}(u_1+2\omega_1, \ldots) &= e^{-2\sum\limits_\fraka\varepsilon_\fraka(u_\fraka+\omega_\fraka)}.\operatorname{Al}(u_1, \ldots)\\
\operatorname{Al}(u_1+2\omega'_1i, \ldots) &= e^{-2\sum\limits_\fraka\varepsilon'_\fraka(u_\fraka+\omega'_\fraka i)i}.\operatorname{Al}(u_1, \ldots),
\end{aligned}
\right.
\tag{45.}
\]
und erhält mittels (17.) ähnliche Formeln auch für $\operatorname{Al}(u_1, \ldots)_\alpha$.

Ich führe jetzt statt $u_1, u_2, \ldots u_n$ $n$ andere Veränderliche $v_1, v_2, \ldots v_n$ ein, mittels der Gleichungen
\[
\left\{
\begin{aligned}
u_1 &= \frac{1}{\pi}(K_{1,1}v_1 + K_{1,2}v_2 + \cdots + K_{1,n}v_n)\\
u_2 &= \frac{1}{\pi}(K_{2,1}v_1 + K_{2,2}v_2 + \cdots + K_{2,n}v_n)\\
&\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\\
u_n &= \frac{1}{\pi}(K_{n,1}v_1 + K_{n,2}v_2 + \cdots + K_{n,n}v_n).
\end{aligned}
\right.
\tag{46.}
\]
Aus denselben mögen sich
\[
\left\{
\begin{aligned}
v_1 &= (G_{1,1}u_1 + G_{2,1}u_2 + \cdots + G_{n,1}u_n)\pi\\
v_2 &= (G_{1,2}u_1 + G_{2,2}u_2 + \cdots + G_{n,2}u_n)\pi\\
&\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\\
v_n &= (G_{1,n}u_1 + G_{2,n}u_2 + \cdots + G_{n,n}u_n)\pi
\end{aligned}
\right.
\tag{47.}
\]
ergeben. Sodann leite ich aus den Gleichungen (43.) die folgenden ab:
\begin{align*}
\sum_\frakc G_{\fraka,\frakc}J_{\fraka',\frakc} &= \sum_\frakc G_{\fraka',\frakc}J_{\fraka,\frakc}, \tag{48.} \\
\sum_\fraka G_{\fraka,\frakc}K'_{\fraka,\frakc'} &= \sum_\fraka G_{\fraka,\frakc'}K'_{\fraka,\frakc}. \tag{49.}
\end{align*}
Setzt man daher
\[
\left\{
\begin{aligned}
\varepsilon_{\fraka,\frakc} &= \sum_{\frakc'}G_{\fraka,\frakc'}J_{\frakc,\frakc'},\\
\delta_{\fraka,\frakc} &= \sum_{\frakc'}G_{\frakc',\fraka}K'_{\frakc',\frakc}\,.\,\pi,\\
\sigma_{\fraka,\frakc} &= G_{\fraka,\frakc}\,.\,\pi,
\end{aligned}
\right.
\tag{50.}
\]
so hat man
\[
\varepsilon_{\fraka,\frakc} = \varepsilon_{\frakc,\fraka}, \qquad \delta_{\fraka,\frakc} = \delta_{\frakc,\fraka},
\tag{51.}
\]
und die obigen Relationen geben
\[
\left\{
\begin{aligned}
J_{\fraka,\frakc} &= \sum_{\frakc'}\varepsilon_{\fraka,\frakc'}K_{\frakc',\frakc},\\
J'_{\fraka,\frakc} &= \tfrac{1}{2}\sigma_{\fraka,\frakc} + \sum_{\frakc'}\varepsilon_{\fraka,\frakc'}K'_{\frakc',\frakc},\\
K'_{\fraka,\frakc} &= \frac{1}{\pi}\sum_{\frakc'}\delta_{\fraka,\frakc'}K_{\frakc',\frakc}\Sic{30}.
\end{aligned}
\right.
\tag{52.}
\]
\Pg{149}Bildet man nun ferner die homogene Function zweiten Grades von $u_1, u_2, \ldots$:
\[
E(u_1, u_2, \ldots) = \tfrac{1}{2}\sum_{\fraka,\frakc}\varepsilon_{\fraka,\frakc}u_\fraka u_\frakc,
\]
so lässt sich mit Hülfe der vorhergehenden Gleichungen zeigen, dass
\[
E(u_1+2\omega_1, \ldots) = E(u_1, \ldots) + 2\sum_\fraka\varepsilon_\fraka(u_\fraka+\omega_\fraka)
\tag{53.}
\]
ist. Hieraus folgt vermöge der ersten Gleichung (45.), wenn man
\[
g\,.\,e^{E(u_1, u_2, \ldots)}\operatorname{Al}(u_1, u_2, \ldots) = \operatorname{Jc}(v_1, v_2, \ldots)
\tag{54.}
\]
setzt, wo $g$ eine Constante bedeutet:
\[
\operatorname{Jc}(v_1+2\frakm_1\pi, v_2+2\frakm_2\pi, \ldots) = \operatorname{Jc}(v_1, v_2, \ldots).
\tag{55.}
\]

Ich nenne diese Function von $v_1, v_2, \ldots$ die Jacobi'sche, weil sie für $n=1$ von Jacobi in die Analysis eingeführt ist. Diesem Namen entsprechend ist das Zeichen $\operatorname{Jc}$ angenommen.

Die zweite der angeführten Gleichungen giebt aber, wenn
\[
\delta_\fraka = \frakn_1\delta_{\fraka,1} + \frakn_2\delta_{\fraka,2} + \cdots + \frakn_n\delta_{\fraka,n}
\]
gesetzt wird:
\[
\operatorname{Jc}(v_1+2\delta_1i, v_2+2\delta_2i, \ldots) = e^{-2\sum\limits_\fraka\frakn_\fraka(v_\fraka+\delta_\fraka i)i}\Sic{31}\operatorname{Jc}(v_1, v_2, \ldots).
\tag{56.}
\]

Nun lässt sich beweisen, dass jede Function, welche die in (55.) ausgesprochene Eigenschaft \so{und überdies}, gleichwie $\operatorname{Jc}(v_1, \ldots)$, \so{den Charakter einer ganzen Function hat}, wie ich denselben oben erklärte, durch eine unendliche, nicht nur für reelle, sondern auch für alle imaginären Werthe von $v_1, v_2, \ldots$ convergirende Reihe von der Form
\[
\mathbf{S}\{A_{\frakn_1, \frakn_2, \ldots\frakn_n}e^{(\frakn_1v_1+\frakn_2v_2+\cdots+\frakn_nv_n)i}\}
\]
sich darstellen lässt, in welcher Formel $\frakn_1, \frakn_2, \ldots \frakn_n$ veränderliche ganze Zahlen bedeuten, deren jede, unabhängig von den übrigen, alle Werthe von $-\infty$ bis $+\infty$ zu durchlaufen hat. Für die Function $\operatorname{Jc}$ giebt die Gleichung (56.) die Bestimmung der Coefficienten, und man erhält
\[
\operatorname{Jc}(v_1, v_2, \ldots) = \mathbf{S}\{e^{[\frakn_1(v_1+\delta_1i)+\frakn_2(v_2+\delta_2i)+\cdots+\frakn_n(v_n+\delta_ni)]i}\},
\tag{57.}
\]
\Pg{150}oder auch
\[
\operatorname{Jc}(v_1, v_2, \ldots) = \mathbf{S}\left\{e^{-\sum\limits_{\fraka,\frakc}\frakn_\fraka\frakn_\frakc\delta_{\fraka,\frakc}}\cos(\frakn_1v_1+\frakn_2v_2+\cdots+\frakn_nv_n)\right\}.
\tag{58.}
\]
Eigentlich wäre der Ausdruck rechts noch mit einer willkürlichen Constante zu multipliciren; was aber wegen der willkürlichen Grösse $g$ unterbleiben kann. Der Coefficient $g$ in (54.) wird dadurch bestimmt, dass für $u_1=0$, $u_2=0$, $\ldots$, $u_n=0$ $\operatorname{Al}(u_1, \ldots)=1$ wird. Hiernach findet sich:
\[
\begin{gathered}
\operatorname{Al}(u_1, u_2, \ldots) = e^{-E(u_1, u_2, \ldots)}\cdot\frac{\operatorname{Jc}(v_1, v_2, \ldots)}{\operatorname{Jc}(0, 0, \ldots)}\\
(v_\fraka = \sum_\frakc\sigma_{\frakc,\fraka}u_\frakc).
\end{gathered}
\tag{59.}
\]

Für die Functionen $\operatorname{Al}(u_1, u_2, \ldots)_\alpha$ erhält man ferner, mit Hülfe der Gleichungen (35.), folgende Ausdrücke. Es sei
\[
\begin{aligned}
\overset{\alpha}{K}_\fraka = {}& \mu_1K_{\fraka,1} + \mu_2K_{\fraka,2} + \cdots + \mu_nK_{\fraka,n}\\
& -(\nu_1K'_{\fraka,1} + \nu_2K'_{\fraka,2} + \cdots + \nu_nK'_{\fraka,n})i,
\end{aligned}
\]
wo jede der Zahlen $\mu_1, \mu_2, \ldots, \nu_1, \nu_2, \ldots$ entweder gleich $1$ oder gleich $0$ ist und mittels der Formeln (15.) gefunden wird. Ferner sei
\[
\delta_\fraka = \nu_1\delta_{\fraka,1} + \nu_2\delta_{\fraka,2} + \cdots + \nu_n\delta_{\fraka,n},
\]
so ist
\[
e^{E(u_1, u_2, \ldots)}\operatorname{Al}(u_1, u_2, \ldots)_\alpha = e^{\frac{1}{2}\sum\limits_\fraka\nu_\fraka(v_\fraka-\mu_\fraka\pi+\frac{1}{2}\delta_\fraka i)i}\;\frac{\operatorname{Jc}(v_1-\mu_1\pi+\delta_1i, \ldots)}{\operatorname{Jc}(0, 0, \ldots)}.
\tag{60.}
\]

Es ist aber, wenn $\mu_1\nu_1+\mu_2\nu_2+\cdots+\mu_n\nu_n = \lambda$ gesetzt wird und

I. \so{$\lambda$ ungerade ist}:
\[
\begin{aligned}
&(-1)^{\frac{1}{2}(1-\lambda)}e^{\frac{1}{2}\sum\nu_\fraka(v_\fraka-\mu_\fraka\pi+\frac{1}{2}\delta_\fraka i)i}\operatorname{Jc}(v_1-\mu_1\pi+\delta_1i, \ldots)\\
&= \mathbf{S}\{(-1)^{\mu_1\frakn_1+\cdots+\mu_n\frakn_n}e^{-\sum\limits_{\fraka,\frakc}(\frakn_\fraka+\frac{1}{2}\nu_\fraka)(\frakn_\frakc+\frac{1}{2}\nu_\frakc)\delta_{\fraka,\frakc}}.\sin[(\frakn_1+\tfrac{1}{2}\nu_1)v_1+\cdots]\}.
\end{aligned}
\tag{61.}
\]

II. \so{Wenn $\lambda$ gerade ist}:
\[
\begin{aligned}
&(-1)^{\frac{1}{2}\lambda}e^{\frac{1}{2}\sum\nu_\fraka(v_\fraka-\mu_\fraka\pi+\frac{1}{2}\delta_\fraka i)i}\operatorname{Jc}(v_1-\mu_1\pi+\delta_1i, \ldots)\\
&= \mathbf{S}\{(-1)^{\mu_1\frakn_1+\cdots+\mu_n\frakn_n}e^{-\sum\limits_{\fraka,\frakc}(\frakn_\fraka+\frac{1}{2}\nu_\fraka)(\frakn_\frakc+\frac{1}{2}\nu_\frakc)\delta_{\fraka,\frakc}}.\cos[(\frakn_1+\tfrac{1}{2}\nu_1)v_1+\cdots]\}.
\end{aligned}
\tag{62.}
\]

Setzt man ferner
\[
\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta} = \frac{\operatorname{Al}(u_1, u_2, \ldots)_{\alpha,\beta}}{\operatorname{Al}(u_1, u_2, \ldots)},
\]
\Pg{151}so giebt der Ausdruck rechts in der Gleichung (60.) den Werth von
\[
e^{E(u_1, \ldots)}\operatorname{Al}(u_1, \ldots)_{\alpha,\beta},
\]
wenn man für jede der Zahlen $\mu_1, \nu_1, \mu_2, \nu_2$ u. s. w. die \so{Summe} derjenigen beiden Werthe setzt, die ihr für $\alpha$ und für $\beta$ zukommen.

Führt man statt $v_1, v_2, \ldots$ wieder $u_1, u_2, \ldots$ ein, so erhält man noch folgende bemerkenswerthe Ausdrücke.

Es sei
\[
\overset{\alpha}{K}_\fraka = \overset{\alpha}{\omega}_\fraka - i\overset{\alpha}{\omega'_\fraka},
\]
wo dann
\[
\begin{gathered}
\overset{0}{\omega}_\fraka = \overset{1}{\omega}_\fraka, \quad \overset{2}{\omega}_\fraka = \overset{3}{\omega}_\fraka, \quad \ldots, \quad \overset{\mathclap{2n-2}}{\omega}_\fraka = \overset{\mathclap{2n-1}}{\omega}_\fraka, \quad \overset{2n}{\omega}_\fraka = 0,\\
\overset{0}{\omega'_\fraka} = 0, \quad \overset{1}{\omega'_\fraka} = \overset{2}{\omega'_\fraka}, \quad \overset{3}{\omega'_\fraka} = \overset{4}{\omega'_\fraka}, \quad \ldots, \quad \overset{2n-1}{\omega'_\fraka} = \overset{2n}{\omega'_\fraka},\\
\begin{aligned}
\overset{\mathclap{2\frakc-1}}{\omega}_\fraka &= K_{\fraka,\frakc} + K_{\fraka,\frakc+1} + \cdots + K_{\fraka,n}\\
\overset{2\frakc}{\omega'_\fraka} &= K'_{\fraka,\frakc}
\end{aligned}
\end{gathered}
\]
ist. Ferner sei
\[
\begin{aligned}
\sigma_\fraka &= \frakn_1\sigma_{\fraka,1} + \frakn_2\sigma_{\fraka,2} + \cdots + \frakn_n\sigma_{\fraka,n},\\
\omega'_\fraka &= \frakn_1K'_{\fraka,1} + \frakn_2K'_{\fraka,2} + \cdots + \frakn_nK'_{\fraka,n},
\end{aligned}
\]
so ist
\[
\operatorname{al}(u_1, u_2, \ldots)_\alpha = \frac{\mathbf{S}\{e^{-\sum\limits_\fraka(\sigma_\fraka+\frac{1}{2}\overset{\alpha}{\sigma}_\fraka)(\omega'_\fraka+\frac{1}{2}\overset{\alpha}{\omega'_\fraka})}.\cos[\sum(\sigma_\fraka+\tfrac{1}{2}\overset{\alpha}{\sigma}_\fraka)(u_\fraka-\overset{\alpha}{\omega}_\fraka)]\}}{\mathbf{S}\{e^{-\sum\limits_\fraka\sigma_\fraka\omega'_\fraka}.\cos\sum\sigma_\fraka u_\fraka\}}\;.
\]

Das Zeichen $\mathbf{S}$ bezieht sich wieder auf die in den Ausdrücken $\sigma_\fraka$, $\omega'_\fraka$ enthaltenen Zahlen $\frakn_1, \frakn_2, \ldots$; $\overset{\alpha}{\sigma}_\fraka$ aber bedeutet denjenigen Werth von $\sigma_\fraka$, den man erhält, wenn man für $\frakn_1, \frakn_2, \ldots$ die Werthe nimmt, welche $\omega'_\fraka$ gleich $\overset{\alpha}{\omega'_\fraka}$ machen. Und wenn man in dem vorstehenden Ausdrucke an die Stelle von $\overset{\alpha}{\sigma}_\fraka$, $\overset{\alpha}{\omega}_\fraka$, $\overset{\alpha}{\omega'_\fraka}$ die Summen
\[
\overset{\alpha}{\sigma}_\fraka + \overset{\beta}{\sigma}_\fraka, \quad \overset{\alpha}{\omega}_\fraka + \overset{\beta}{\omega}_\fraka, \quad \overset{\alpha}{\omega'_\fraka} + \overset{\beta}{\omega'_\fraka}
\]
setzt, so stellt er die Function $\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta}$ dar.

Aehnliche Darstellungen der Abel'schen Functionen, wie die hier angegebenen, existiren noch unzählig viele. Namentlich giebt es, wie bei den elliptischen Functionen, noch eine Darstellungs-Art, bei welcher an die Stelle der \so{\Example{11}cyklischen} Functionen sin, cos die entsprechenden \so{hyperbolischen} \Pg{152}treten. Sodann habe ich in meiner Abhandlung auch ausgeführt, wie sich jeder aus Abel'schen Functionen auf rationale Weise gebildete Ausdruck als Quotient zweier Reihen von ganz ähnlicher Form darstellen lässt; und dadurch zugleich die \so{Transformation der Abelschen Functionen} vorbereitet.

\so{Saline Westernkotten} in Westfalen, 11. September 1853.

{\small Anmerkung des Herausgebers des Journals für reine und angewandte Mathematik: Die schliesslichen Resultate des Obigen finden sich auch schon in einer Gelegenheitsschrift des Verfassers, datirt vom 17. Juli 1849.}

\HEAD{Anmerkung.}
{\small *) Diese Stelle (vom Anfang des \Go{\Here-s-b3}{§~3} an) hätte einer präciseren Fassung bedurft. Vgl. die (für einen folgenden Band bestimmte) Abhandlung „Einige auf die Theorie der analytischen Functionen mehrerer Veränderlichen sich beziehende Sätze“, wo in § 5 ein allgemeiner Satz begründet wird, aus dem die Richtigkeit des hier Behaupteten sich ergiebt.}

\setcounter{footnote}{0}\PaperStart{3}{Einleitung}
\TitleOfPrint{\Pg{285}Theorie der Abel'schen Functionen.}{(Von Herrn Dr.\ C.~Weierstrass.)}
\HEAD{Einleitung.}
Das \Auth{Abel}'sche Theorem über die \Example{25}hyperelliptischen Integrale bildet die Grundlage für die Theorie einer neuen Gattung analytischer Functionen, die deswegen passend \Defn{Abel'sche Functionen} genannt, und folgendermaßen definirt werden können.

Es bedeute
\[
\MF{R}(x) = \MF{A}_0(x-a_1)(x-a_2)\dotsm(x-a_{2\varrho+1})
\]
eine ganze Function $(2\varrho+1)$ten Grades von~$x$, wobei angenommen werde, daß unter den \Example{23}Größen
\[
a_1,\quad a_2,\quad \dots,\quad a_{2\varrho+1}
\]
keine zwei gleiche sich finden, während sie im Übrigen beliebige (reelle und imaginäre) Werthe haben können. Ferner seien $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$ $\varrho$~unbeschränkt veränderliche Größen, und zwischen diesen und eben so vielen von ihnen abhängigen $x_1$, $x_2$, $\dots,~x_\varrho$ die nachstehenden Differential-Gleichungen, in denen
\[
\MF{P}(x) \quad\text{das Product}\quad (x-a_1)(x-a_2)\dotsm(x-a_\varrho)
\]
bedeutet, gegeben:
\begin{align*}
d\MF{u}_1
&=  \frac{1}{2}\frac{\MF{P}(x_1)}{x_1 - a_1} \centerdot \frac{dx_1}{\sqrt{\MF{R}(x_1)}}
  + \frac{1}{2}\frac{\MF{P}(x_2)}{x_2 - a_1} \centerdot \frac{dx_2}{\sqrt{\MF{R}(x_2)}}
  + \dots
  + \frac{1}{2}\frac{\MF{P}(x_\varrho)}{x_\varrho - a_1}
      \centerdot \frac{dx_\varrho}{\sqrtRx}, \\
d\MF{u}_2
&=  \frac{1}{2}\frac{\MF{P}(x_1)}{x_1 - a_2} \centerdot \frac{dx_1}{\sqrt{\MF{R}(x_1)}}
  + \frac{1}{2}\frac{\MF{P}(x_2)}{x_2 - a_2} \centerdot \frac{dx_2}{\sqrt{\MF{R}(x_2)}}
  + \dots
  + \frac{1}{2}\frac{\MF{P}(x_\varrho)}{x_\varrho - a_2}
      \centerdot \frac{dx_\varrho}{\sqrtRx}, \\
\multispan{2}{\dotfill} \\
d\MF{u}_\varrho
&=  \frac{1}{2}\frac{\MF{P}(x_1)}{x_1 - a_\varrho} \centerdot \frac{dx_1}{\sqrt{\MF{R}(x_1)}}
  + \frac{1}{2}\frac{\MF{P}(x_2)}{x_2 - a_\varrho} \centerdot \frac{dx_2}{\sqrt{\MF{R}(x_2)}}
  +\dots
  + \frac{1}{2}\frac{\MF{P}(x_\varrho)}{x_\varrho - a_\varrho}
      \centerdot\frac{dx}{\sqrtRx};\Sic{32}\footnotemark
\end{align*}
\footnotetext{Man kann diesen Differential-Gleichungen mancherlei verschiedene Formen geben; die hier gewählte vereinfacht die Rechnung nicht unwesentlich, ohne daß, wie später soll gezeigt werden, der Allgemeinheit Abbruch geschieht.}\ignorespaces \Pg{286} mit der Bestimmung, daß $x_1$, $x_2$, $\dots,~x_{\varrho}$ die Werthe $a_1$, $a_2$, $\dots,~a_{\varrho}$ annehmen sollen, wenn $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$ sämmtlich verschwinden.

Alsdann sind $x_1$, $x_2$, $\dots,~x_{\varrho}$ als die Wurzeln einer Gleichung von der Form
\[
x^\varrho + \MF{P}_1 x^{\varrho-1} + \MF{P}_2 x^{\varrho-2} + \dots + \MF{P}_{\varrho} = 0
\]
zu betrachten, wo $\MF{P}_1$, $\MF{P}_2$, $\dots,~\MF{P}_{\varrho}$ eindeutige analytische Functionen von $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$ bedeuten; während eine zweite ganze Function von~$x$ des $(\varrho-1)$ten Grades
\[
\MF{Q}_1 x^{\varrho-1} + \MF{Q}_2 x^{\varrho-2} + \dots + \MF{Q}_{\varrho}\,,
\]
deren Coefficienten eben solche Functionen von $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$ sind, wenn man $x=x_1$, $x_2$, $\dots,~x_{\varrho}$ setzt, die zugehörigen Werthe von
\[
\sqrt{\MF{R}(x_1)},\quad \sqrt{\MF{R}(x_2)},\quad \dots,\quad \sqrtRx
\]
giebt.\footnote{Den ersten Theil dieses Satzes hat bereits \Auth{Jacobi} ausgesprochen, und dadurch den wahren analytischen Charakter der Größen $x_1$, $x_2$, $\dots,~x_{\varrho}$ klar gemacht.}

Hiernach ist jeder rational und symmetrisch aus
\[
x_1, x_2, \dots, x_\varrho \quad\text{und}\quad
\sqrt{\MF{R}(x_1)}, \sqrt{\MF{R}(x_2)}, \dots, \sqrtRx
\]
zusammengesetzte Ausdruck als eine eindeutige Function von $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$ anzusehn. Insbesondere aber zeigt es sich, daß das Product
\[
(a_\frakr - x_1) (a_\frakr - x_2) \dotsm (a_\frakr - x_{\varrho}),
\]
wo $\frakr$ eine der Zahlen $1$, $2$, $\dots,~2\varrho + 1$ bedeutet, das \Defn{Quadrat} einer solchen ist. Betrachtet man demgemäß, indem man
\[
\varphi(x) = (x - x_1) (x - x_2) \dotsm (x - x_{\varrho})
\]
setzt, und unter $h_1$, $h_2$, $\dots,~h_{2\varrho+1}$ Constanten versteht, die Größen
\[
\sqrt{h_1 \varphi(a_1)},\quad
\sqrt{h_2 \varphi(a_2)},\quad
\dots,\quad
\sqrt{\vphantom{h_2\varphi}\smash[b]{h_{2\varrho+1} \varphi(a_{2\varrho+1})}}
\]
als Functionen von $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$, so kann man nicht nur aus denselben die Coefficienten der Gleichung, deren Wurzeln $x_1$, $x_2$, $\dots,~x_{\varrho}$ sind, leicht zusammensetzen, sondern sie zeichnen sich auch gleich den \Defn{elliptischen} $ \sin\am\MF{u}$, $\cos\am\MF{u}$, $\Delta\am\MF{u}$, auf welche sie sich für $\varrho = 1$ reduciren, und denen sie überhaupt vollkommen analog sind, durch eine solche Menge merkwürdiger und fruchtbarer Eigenschaften aus, daß man ihnen und einer Reihe anderer, im Zusammenhange mit denselben stehenden, vorzugsweise den Namen "`\Defn{Abel'sche Functionen}'' zu geben berechtigt ist, und sie zum Hauptgegenstande der Betrachtung zu machen aufgefordert wird.

\Pg{287} Die nächste Aufgabe, welche sich nun darbietet, betrifft die wirkliche Darstellung der im Vorstehenden definirten Größen, sowie die Entwicklung ihrer hauptsächlichsten Eigenschaften. Sodann ist es auch erforderlich, das Integral
\[
\int\Biggl\{
    \frac{\MF{F}(x_1)\, dx_1}{\sqrt{\MF{R}(x_1)}}
  + \frac{\MF{F}(x_2)\, dx_2}{\sqrt{\MF{R}(x_2)}}
  + \dots
  + \frac{\MF{F}(x_\varrho)\, dx_\varrho}{\sqrtRx}
  \Biggr\},
\]
wo $\MF{F}(x)$ eine beliebige rationale Function von $x$ bedeutet, als Function von $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$ auszudrücken. Beide Probleme finden in der gegenwärtigen Schrift, deren Resultate ich zum Theil schon früher in zwei kleinern Abhandlungen\footnote{S.~Programm des \textit{Braunsberger} Gymnasiums v.~J.~1849 und \textit{Crelle}'s Journal Bd.~47.} bekannt gemacht habe, ihre vollständige Erledigung, und zwar auf einem Wege, welcher von dem für die \Auth{Abel}'schen Functionen \textit{zweier} Argumente von \Auth{Göpel} und \Auth{Rosenhain} betretenen gänzlich verschieden ist. Die genannten Mathematiker gehen nämlich von unendlichen Reihen aus, die sie aus denen, durch welche \Auth{Jacobi} die elliptischen Functionen auszudrücken gelehrt hat, durch eine von tiefer analytischer Einsicht zeugende Verallgemeinerung erhalten, und zeigen dann, wie sich aus denselben, die zwei veränderliche Größen $\MF{u}_1$, $\MF{u}_2$ enthalten, die Coefficienten einer quadratischen Gleichung so zusammensetzen lassen, daß zwischen deren Wurzeln und $\MF{u}_1$, $\MF{u}_2$ zwei Differential-Gleichungen von der oben aufgestellten Form bestehen. Dagegen war mein Bestreben von Anfang an auf die Auffindung einer Methode gerichtet, die geeignet sei, unmittelbar von den genannten Differential-Gleichungen aus für jeden Werth von $\varrho$ auf einem einfachen, alle Willkührlichkeit ausschließenden Wege zur Darstellung der Größen $x_1$, $x_2$, $\dots,~x_\varrho$ als Functionen von $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$ in einer für alle Werthe der letztern gültig bleibenden Form zu führen. Durch weitere Ausbildung eines Verfahrens, dessen ich mich bereits früher zur directen Entwicklung der elliptischen Functionen, ohne Voraussetzung der Multiplications -- und Transformations-Formeln mit gutem Erfolge bedient hatte, gelang es mir, das Ziel, welches ich mir gesteckt, vollständig zu erreichen; wo sich denn als schließliches Resultat meiner Untersuchungen ergab, daß sich sämmtliche \Auth{Abel}'sche Functionen einer bestimmten Ordnung auf eine einzige, in einfacher Form darstellbare Transcendente zurückführen lassen. Damit ist aber für sie dasselbe erreicht, was für die elliptischen Functionen \Auth{Jacobi} gethan hat, und was \Auth{Lejeune Dirichlet} in seiner Gedächtnißrede auf den großen Mathematiker mit Recht als eine der bedeutendsten Leistungen desselben bezeichnet.

\Pg{288} Die vorliegende Arbeit ist unter mancherlei äußern Hemmungen entstanden, die mir nur von Zeit zu Zeit, und oftmals nach langer Unterbrechung, mit derselben mich zu beschäftigen gestatteten. Ohne Zweifel wird man Spuren davon an nicht wenigen Stellen entdecken. Gleichwohl hoffe ich, daß ihr die Sachkundigen auch in der Gestalt, wie ich sie jetzt ihrer Beurtheilung vorlege, nicht ganz ihren Beifall versagen, und wenigstens \textit{ein} Ergebniß derselben mit Befriedigung aufnehmen werden, die Thatsache nämlich, daß sich die elliptischen und die \Auth{Abel}'schen Functionen nach einer für alle Ordnungen gleich bleibenden und zugleich directen Methode behandeln lassen; und ich trage kein Bedenken, zu gestehen, daß ich auf \textit{dieses} Resultat meiner Arbeit einigen Werth lege, und es als ein für die Wissenschaft nicht unbedeutendes betrachte.

\setcounter{footnote}{0}\PaperStart{4}{Erstes Kapitel. Erklärung der Abel'schen Functionen; Bestimmung der analytischen Form derselben.}
\PartTitle{Erstes Kapitel.}{Erklärung der Abel'schen Functionen; Bestimmung der analytischen Form derselben.}
\Sect{1}{§.~1.}{}{§ 1 [Bezeichnungen; Potenzreihen für kleine Werthe der Argumente]}

Ich beginne mit der Ermittelung der Form, unter welcher der Zusammenhang zwischen den Größen $x_1$, $x_2$, $\dots,~x_\varrho$ und $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$ dargestellt werden kann. Zuvörderst aber möge, zur Vermeidung von Wiederholungen, hier ein für allemal in Betreff einiger Bezeichnungen, die ich im Verlaufe der ganzen Abhandlung unverändert beibehalten werde, Folgendes festgestellt werden.

Die ersten Buchstaben des deutschen Alphabets, $\fraka$, $\frakb$, $\frakc~\dots$ sollen, sobald nicht ausdrücklich etwas Anderes bestimmt wird, ausschließlich Zahlen aus der Reihe
\[
1,\quad 2,\quad \dots,\quad \varrho
\]
bedeuten, in der Art, daß jeder derselben, wo er in einer Formel vorkommt, unabhängig von den übrigen etwa in ihr sich findenden, sämmtliche dieser Reihe angehörigen Werthe durchlaufen kann. Ein Ausdruck, der einen oder mehrere dieser Buchstaben enthält, repräsentirt demnach, je nachdem die Zahl derselben~$1$, oder~$2$, oder~$3$ u.~s.~w.\ ist, $\varrho$, oder~$\varrho^2$, oder~$\varrho^3$ u.~s.~w.\ Werthe. Die Summe aller dieser Werthe soll dann ferner durch ein dem Ausdrucke \Pg{289} vorgesetztes $\sum$ bezeichnet werden, und zwar in der Regel ohne besondere Andeutung der Buchstaben, auf welche es sich bezieht, was nur in dem Falle nicht unterbleiben darf, wenn außer derselben noch andere deutsche Buchstaben vorkommen. Hiernach ist z.~B.
\begin{align*}
  \tsum \MF{F}(\fraka)
  &= \tsum\limits_{\fraka=1}^{\fraka=\varrho} \MF{F}(\fraka) \\
  \tsum \MF{F}(\fraka, \frakb)
  &= \tsum\limits_{\fraka=1}^{\fraka=\varrho}
     \tsum\limits_{\frakb=1}^{\frakb=\varrho} \MF{F}(\fraka, \frakb).
  \intertext{Dagegen soll}
  \tsum\limits_{\fraka} \MF{F}(\fraka, \frakb)
  &= \tsum\limits_{\fraka=1}^{\fraka=\varrho} \MF{F}(\fraka, \frakb) \\
  \tsum\limits_{\fraka, \frakb} \MF{F}(\fraka, \frakb, \frakc)
  &= \tsum\limits_{\fraka=1}^{\fraka=\varrho}
     \tsum\limits_{\frakb=1}^{\frakb=\varrho} \MF{F}(\fraka, \frakb, \frakc)
\end{align*}
sein; u.~s.~w.

Kommt es in einem besondern Falle vor, daß bei einer solchen Summation ein Buchstabe von den festgesetzten Werthen irgend einen bestimmten nicht annehmen darf, so soll darauf durch ein dem $ \sum $ oben beigefügtes ($'$) aufmerksam gemacht, und zugleich der auszuschließende Werth neben der Summenformel angegeben werden; wonach z.~B. die Bedeutung der Formel
\[
  {\sum_\fraka}' \biggl(\frac{1}{a_\fraka - a_\frakb} \biggr)\;,
  \quad (\fraka \gtrless \frakb)
\]
klar ist.

Endlich bemerke ich noch, daß eine Gleichung, die einen, oder zwei u.~s.~w.\ der in Rede stehenden deutschen Buchstaben enthält, ein System von $\varrho$, oder $\varrho^2$ u.~s.~w.\ Gleichungen darstellt; so daß z.~B.\ die in der Einleitung aufgestellten Differential-Gleichungen sämmtlich in der folgenden
\[
\tag{1.}
d\MF{u}_\frakb = \sum_\fraka
\frac{1}{2}\, \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\frakb}
      \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
\]
enthalten sind.

Dies vorausgeschickt soll nun zunächst gezeigt werden, daß sich $x_1$, $x_2$, $\dots,~x_\varrho $ bei hinlänglich kleinen Werthen von $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$  nach ganzen positiven Potenzen dieser Größen in convergirende Reihen entwickeln lassen.

Wenn die Differenz $x - a_\frakr$, wo $\frakr$ irgend eine der Zahlen $1$,~$2$, $\dots,~2\varrho+1$ bezeichnen soll, dem absoluten Betrage\footnote {Unter dem absoluten Betrage oder Werthe einer complexen (imaginären) Größe verstehe ich hier den analytischen Modul derselben, wie er sonst genannt wird. Der Umstand, daß das Wort \textit{Modul} in so verschiedenem Sinne gebraucht wird, und namentlich in der Theorie der elliptischen und \Auth{Abel}'schen Functionen bereits eine feststehende Bedeutung hat, möge die Einführung der vorgeschlagenen Benennung entschuldigen.} nach kleiner ist als die \Pg{290} Differenz zwischen $ a_\frakr$ und jeder andern der Größen $a_1$, $a_2$, $\dots,~a_{2\varrho+1}$ (was durch den Ausdruck "`es befinde sich $x$ in der Nähe von $a_\frakr$'' bezeichnet werden möge), so läßt sich
\begin{gather*}
  \frac{1}{\sqrt{\MF{R}(x)}}
    \quad \text{durch eine convergirende Reihe von der Form} \\
  \frac{1}{\sqrt{\MF{R}'(a_\frakr)(x - a_\frakr)}}
    \centerdot \Bigl\{1 + (\frakr)_1\, (x - a_\frakr)
                   + (\frakr)_2\, (x - a_\frakr)^2 + \dotsb \Bigr\}
\end{gather*}
darstellen, wo $\MF{R}'(x) = \smfrac{\partial \MF{R}(x)}{\partial x}$, und $(\frakr)_1$, $(\frakr)_2$ u.~s.~w.\ rational aus $a_\frakr$ und den Coefficienten von $\MF{R}(x)$ zusammengesetzte Ausdrücke sind.

Wird daher angenommen, es befinde sich $x_1$ in der Nähe von $a_1$, $x_2$ in der Nähe von $a_2$ u.~s.~w., und setzt man,
\[
\frac{\MF{R}(x)}{\MF{P}(x)}
  = \MF{A}_0(x - a_{\varrho+1}) \dotsm (x - a_{2\varrho+1})
    \quad\text{mit}\quad \MF{Q}(x),\qquad
    \dfrac{\partial \MF{P}(x)}{\partial x} \quad\text{mit}\quad\MF{P}'(x)
\]
bezeichnend,
\[
\tag{2.}
\sqrt{\biggl(\frac{\MF{P}'(a_\fraka)}{\MF{Q}(a_\fraka)} (x_\fraka - a_\fraka)\biggr)}
= s_\fraka\,,
\]
so hat man
\[
\frac{1}{2}\, \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\frakb}
  \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
  = \Bigl((\fraka, \frakb)_0
        + (\fraka, \frakb)_1\, s_\fraka^2
        + (\fraka, \frakb)_2\, s_\fraka^4 + \dotsb \Bigr)\, ds_\fraka\,,
\]
wo $(\fraka, \frakb)_0$, $(\fraka, \frakb)_1$ u.~s.~w.\ rationale, aus $a_\fraka$, $a_\frakb$ und den Coefficienten von $\MF{P}(x)$, $\MF{Q}(x)$ zusammengesetzte Ausdrücke bedeuten, und insbesondere
\[
(\fraka, \fraka)_0 = 1, \quad
(\fraka, \frakb)_0 = 0, \quad\text{wenn $\fraka \gtrless \frakb$,}
\]
ist. Hiernach geben die Gleichungen (1.) durch Integration
\[
\tag{3.}
\left\{
\begin{aligned}
\MF{u}_1 &= s_1 + \Underset{\frakn = 1 \dotsc \infty}
  {\mathbf{S}\, \Biggl\{ \sum \frac{(\fraka, 1)_\frakn}{2\frakn+1}\,
    s_\fraka^{2\frakn+1} \Biggr\}}, \\[1ex]
\MF{u}_2 &= s_2 + \Underset{\frakn = 1 \dotsc \infty}
  {\mathbf{S}\, \Biggl\{ \sum \frac{(\fraka, 2)_\frakn}{2\frakn+1}\,
    s_\fraka^{2\frakn+1} \Biggr\}}, \\[1ex]
\multispan{2}{\dotfill} \\[1ex]
\MF{u}_\varrho
&= s_\varrho + \Underset{\frakn = 1 \dotsc \infty}
  {\mathbf{S}\, \Biggl\{ \sum \frac{(\fraka, \varrho)_\frakn}{2\frakn+1}\,
    s_\fraka^{2\frakn+1} \Biggr\}}.
\end{aligned}
\right.
\]
Aus diesen Reihen erhält man dann ferner durch \Example{37}Umkehrung die folgenden, in denen $(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\frakn$ eine ganze homogene Function $\frakn$ten Grades von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ bezeichnen soll. \Pg{291}
\[
\tag{4.}
\left\{
\begin{aligned}
  s_1 &= \sqrt{\biggl(\frac{{\MF{P}}'(a_1)}{\MF{Q}(a_1)} (x_1-a_1)\biggl)}
       = \MF{u}_1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_3
                  + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_5 + \dotsb, \\[1ex]
  s_2 &= \sqrt{\biggl(\frac{\MF{P}'(a_2)}{\MF{Q}(a_2)} (x_2-a_2)\biggl)}
       = \MF{u}_2 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_3
                  + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_5 + \dotsb, \\[1ex]
\multispan{2}{\dotfill} \\[1ex]
  s_\varrho
  &= \sqrt{\biggl(\frac{\MF{P}'(a_\varrho)}{\MF{Q}(a_\varrho)} (x_\varrho-a_\varrho)\biggl)}
       = \MF{u}_\varrho + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_3
                        + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_5 + \dotsb.
\end{aligned}
\right.
\]
Ferner, da sich
\begin{gather*}
  \frac{\MF{P}(x_\fraka)}{\sqrt{\MF{R}(x_\fraka)}}
    \quad\text{in eine Reihe von der Form} \\
  s_\fraka + (\fraka)_1\, s_\fraka^3 + (\fraka)_2\, s_\fraka^5 + \cdots
\end{gather*}
entwickeln läßt,
\[
\tag{5.}
\Underset{ (\fraka=1, 2, \dotsc, \varrho) }
         { \frac{\MF{P}(x_\fraka)}{\sqrt{\MF{R}(x_\fraka)}}
         = \frac{\sqrt{\MF{R}(x_\fraka)}}{\MF{Q}(x_\fraka)}
         = \MF{u}_\fraka + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_3
                    + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_5 + \dotsb
}\;.
\]
Die vorstehenden Reihen können nicht für alle Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ convergiren, sondern nur für solche, die gewisse Bedingungen erfüllen. Es ist aber für den gegenwärtigen Zweck nicht erforderlich, diese aufzusuchen; es genügt vielmehr anzunehmen, daß die Reihen~(3 -- 5) für \textit{irgend welche} Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, deren absolute Beträge durch $\MF{U}_1$, $\MF{U}_2$, $\dotsc,~\MF{U}_\varrho$ bezeichnet werden mögen, sämmtlich convergent seien -- wozu man nach einem allgemeinen Satze über die Reihenentwicklungen von Functionen, die algebraischen Differential-Gleichungen genügen, berechtigt ist\footnote{Vergl.\ meine Abhandlung über die analytischen Facultäten in \textit{Crelle}'s Journal Bd.~51.\ S.~43. }. Dann sind sie es auch unbedingt, sobald man für $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ nur solche Werthe zuläßt, die dem absoluten Betrage nach kleiner als beziehlich $\MF{U}_1$, $\MF{U}_2$, $\dotsc,~\MF{U}_\varrho$ sind, und geben unter dieser Voraussetzung
\[
  x_1,\ x_2,\ \dotsc,\ x_\varrho,\quad
  \sqrt{\MF{R}(x_1)}, \sqrt{\MF{R}(x_2)}, \dotsc, \sqrtRx
\]
als völlig bestimmte, eindeutige Functionen von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$. Wenn man aber die vorstehenden Größen für alle Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ innerhalb der bezeichneten \Example{21}Gränzen berechnen kann, so ist durch das \Auth{Abel'sche Theorem} die Möglichkeit gegeben, dieses auch für \textit{beliebig große} Werthe der genannten Veränderlichen auszuführen.

\Sect{2}{§.~2.}{}{§ 2 [Ausdehnung auf beliebige Werthe der Argumente durch das Abel'sche Theorem]}

Um dieses nachzuweisen, nehme man statt $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho\,(2\mu)$ Reihen von je $\varrho$ solchen veränderlichen Größen \Pg{292}
\[
\tag{1.}
\left\{\begin{alignedat}{4}
&\MF{u}'_1,          && \MF{u}'_2,          && \dotsc,      && \MF{u}'_\varrho,  \\
&\MF{u}''_1,         && \MF{u}''_2,         && \dotsc,      && \MF{u}''_\varrho, \\
\multispan{8}{\dotfill\quad}\\[1ex]
&\MF{u}^{(2\mu)}_1,\ && \MF{u}^{(2\mu)}_2,\ && \dotsc,\quad && \MF{u}^{(2\mu)}_\varrho
\end{alignedat}\right.
\]
an, die keiner andern Beschränkung unterworfen sein sollen, als daß
\[
\MF{u}'_\fraka,\ \MF{u}''_\fraka,\ \dotsc,\ \MF{u}^{(2\mu)}_\fraka
\]
sämmtlich dem absoluten Betrage nach kleiner als $\MF{U}_\fraka$ vorausgesetzt werden. Ferner bezeichne man, wenn $\frakm$ eine der Zahlen $1$, $2$, $\dotsc,~2\mu$ bedeutet, mit
\[
\begin{array}{cccc}
s^{(\frakm)}_1, & s^{(\frakm)}_2, & \dotsc, & s^{(\frakm)}_\varrho, \\[1ex]
x^{(\frakm)}_1, & x^{(\frakm)}_2, & \dotsc, & x^{(\frakm)}_\varrho, \\[1ex]
\sqrt{ \MF{R}(x^{(\frakm)}_1)},\  &
\sqrt{ \MF{R}(x^{(\frakm)}_2)},\  & \dotsc, &
\sqrt{ \MF{R}(x^{(\frakm)}_\varrho) }
\end{array}
\]
die Größen, welche man für
\[
\begin{array}{cccc}
s_1, & s_2, & \dotsc, & s_\varrho, \\[1ex]
x_1, & x_2, & \dotsc, & x_\varrho, \\[1ex]
\sqrt{\vphantom{\big|}\MF{R}(x_1)}, &
\sqrt{\vphantom{\big|}\MF{R}(x_2)}, & \dotsc, &
\vphantom{\big|}\sqrtRx
\end{array}
\]
vermittelst der Reihen $(4, 5)$ des vorhergehenden §.\ erhält, wenn man dort $\MF{u}^{(\frakm)}_1$, $\MF{u}^{(\frakm)}_2$, $\dotsc,~\MF{u}^{(\frakm)}_\varrho$ an die Stelle von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ setzt. Sodann hat man zwei ganze Functionen $\MF{M}(x)$, $\MF{N}(x)$ von der Form
\[
\tag{2.}
\left\{\begin{alignedat}{4}
  \MF{M}(x) &= x^{\mu\varrho} +{} && \MF{M}_1 x^{\mu\varrho-1} && {}+ \dots +{} & \MF{M}_{\mu\varrho}, \\
  \MF{N}(x) &=                    && \MF{N}_1 x^{\mu\varrho-1} && {}+ \dots +{} & \MF{N}_{\mu\varrho}, \\
\end{alignedat}\right.
\]
vermittelst der folgenden $(2\mu\varrho)$ Gleichungen
\[
\tag{3.}
\left\{\Underset{ (\fraka = 1, 2, \dotsc, \varrho) }{
\begin{alignedat}{4}
  & \MF{M}(x'_\fraka)  & \frac{\sqrt{\MF{R}(x'_\fraka) }}{\MF{Q}(x'_\fraka) } +{} & \MF{N}(x'_\fraka) && = 0,
\\[1ex]
  & \MF{M}(x''_\fraka) & \frac{\sqrt{\MF{R}(x''_\fraka)}}{\MF{Q}(x''_\fraka)} +{} & \MF{N}(x''_\fraka) && = 0,
\\[1ex]
\multispan{6}{\dotfill}
\\[1ex]
  & \MF{M}(x^{(2\mu)}_\fraka)
& \frac{\sqrt{ \MF{R}(x^{(2\mu)}_\fraka) }}
       {       \MF{Q}(x^{(2\mu)}_\fraka)  } +{} & \MF{N}(x^{(2\mu)}_\fraka) && = 0,
\end{alignedat}}\right.
\]
zu bestimmen, worauf die ganze Function $(2\mu\varrho + \varrho)$ten Grades
\[
\MF{P}(x)\, \MF{M}^2(x) - \MF{Q}(x)\, \MF{N}^2(x)
\]
für $x=x'_1$, $\dotsc,~x'_\varrho$, $x''_1$, $\dotsc,~x''_\varrho$, $\dotsc,~x^{(2\mu)}_1$, $\dotsc,~x^{(2\mu)}_\varrho$ Null wird, und daher \Pg{293} durch das Product
\[
  (x-x'_1)         \dotsm (x-x'_\varrho)
  (x-x''_1)        \dotsm (x-x''_\varrho) \dotsm
  (x-x^{(2\mu)}_1) \dotsm (x-x^{(2\mu)}_\varrho),
\]
welches durch $\mathit{\Pi}(x)$ bezeichnet werden möge, theilbar ist, so daß man
\[
\tag{4.}
\MF{P}(x)\, \MF{M}^2(x) - \MF{Q}(x)\, \MF{N}^2(x) = \mathit{\Pi}(x)\,\varphi(x)
\]
setzen kann, wo $\varphi(x)$ eine ganze Function von der Form
\[
x^\varrho + \MF{P}_1 x^{\varrho-1} + \MF{P}_2 x^{\varrho-2} + \dotsb + \MF{P}_\varrho
\]
bedeutet, in der $\MF{P}_1$, $\MF{P}_2$, $\dotsc,~\MF{P}_\varrho$ rational aus
\[
\tag{5.}
\left\{
\begin{alignedat}{4}
\vphantom{\sqrt{\MF{R}(x'_\varrho)}}
& x'_1,  && x'_2,  && \dotsc,  && x'_\varrho,\\
\vphantom{\sqrt{\MF{R}(x''_\varrho)}}
& x''_1,  && x''_2,  && \dotsc,  && x''_\varrho,\\
\multispan{8}{\strut\dotfill\ }\\[.5ex]
\vphantom{\sqrt{\MF{R}(x^{(2\mu)}_\varrho)}}
& x^{(2\mu)}_1,\ && x^{(2\mu)}_2,\ && \dotsc,\ && x^{(2\mu)}_\varrho,
\end{alignedat}\right.
\quad\text{und}\quad
\begin{alignedat}{4}
& \sqrt{\MF{R}(x'_1)},  && \sqrt{\MF{R}(x'_2)},  &&\dotsc,  && \sqrt{\MF{R}(x'_\varrho)},\\
& \sqrt{\MF{R}(x''_1)},  && \sqrt{\MF{R}(x''_2)}, &&\dotsc, && \sqrt{\MF{R}(x''_\varrho)},\\
\multispan{8}{\strut\dotfill\ }\\[.5ex]
&\sqrt{\MF{R}(x^{(2\mu)}_1)},\ && \sqrt{\MF{R}(x^{(2\mu)}_2)},\ &&\dotsc,\ && \sqrt{\MF{R}(x^{(2\mu)}_\varrho)},
\end{alignedat}
\]
zusammengesetzt, und daher auch als eindeutige Functionen der Größen (1.) zu betrachten sind. Bezeichnet man jetzt mit $x_1$, $x_2$, $\dotsc,~x_\varrho$ die $\varrho$ Wurzeln der Gleichung
\[
\varphi(x) = 0,
\]
so gelten nach dem \Auth{Abel'schen Theorem} die $\varrho$ Gleichungen, die sich aus der nachstehenden
\[
\tag{6.}
\sum_\fraka \frac{1}{2} \Biggl\{
  \dfrac{\MF{P}(x'_\fraka)}{x'_\fraka - a_\frakb} \centerdot
  \dfrac{dx'_\fraka}{\sqrt{\MF{R}(x'_\fraka)}} +
  \dfrac{\MF{P}(x''_\fraka)}{x''_\fraka-a_\frakb} \centerdot
  \dfrac{dx''_\fraka}{\sqrt{\MF{R}(x''_\fraka)}} + \dotsb \Biggr\}
= \sum_\fraka \frac{1}{2}\,
  \dfrac{\MF{P}(x_\fraka)}{x_\fraka - a_\frakb} \centerdot
  \dfrac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
\]
ergeben, indem man $\frakb = 1$, 2, $\dotsc,~\varrho$ setzt, unter der Bedingung, daß man der \Example{42}Wurzelgröße $\sqrt{\MF{R}(x_\fraka)}$ den durch die Gleichung
\[
  \sqrt{\MF{R}(x_\fraka)}
= \frac{\MF{P}(x_\fraka)\, \MF{M}(x_\fraka)}{\MF{N}(x_\fraka)}
= \frac{\MF{Q}(x_\fraka)\, \MF{N}(x_\fraka)}{\MF{M}(x_\fraka)}
\tag{7.}
\]
bestimmten Werth beilege\footnotemark. Nun ist aber \footnotetext{In Betreff des Beweises dieses Satzes verweise ich auf \Auth{Abel's} Abhandlung: Remarques sur quelques propriétés etc.\ in \textit{Crelle}'s Journal, B.~3, S.~313 und {\OE}uvres complètes, tome~I, 288. Einen auf ganz andern Principien beruhenden Beweis des Satzes werde ich später geben.}
\[
{\sum\limits_\fraka} \frac{1}{2}\,
  \frac{\MF{P}(x'_\fraka)}{x'_\fraka - a_\frakb} \centerdot
  \frac{dx'_\fraka}{\sqrt{\MF{R}(x'_\fraka)}}
= d\MF{u}'_\frakb,
\quad
{\sum\limits_\fraka} \frac{1}{2}\,
  \frac{\MF{P}(x''_\fraka)}{x''_\fraka-a_\frakb} \centerdot
  \frac{dx''_\fraka}{\sqrt{\MF{R}(x''_\fraka)}}
= d\MF{u}''_\frakb,~\text{u.~s.~w.}
\]
\Pg{294} Daher
\[
\tag{8.}
\Underset{(\frakb = 1,  2, \dotsc, \varrho)}{
  d\MF{u}'_\frakb + d\MF{u}''_\frakb + \dotsb + d\MF{u}^{(2\mu)}_\frakb
= {\sum\limits_\fraka} \frac{1}{2}\,
        \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\frakb}
  \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}.
}
\]
Bevor aber aus diesen Gleichungen weitere Folgerungen gezogen werden, ist es nothwendig, die Zusammensetzungsweise der Coefficienten von $\MF{M}(x)$, $\MF{N}(x)$, $\varphi(x)$ aus den Größen~(5.) oder (1.) einer nähern Betrachtung zu unterwerfen.

\Sect{3}{§.~3.}{}{§ 3 [Die Form der Coefficienten von M(x), N(x) und (x)]}

Es läßt sich, wenn $x$ in der Nähe von $a_{\fraka}$ angenommen und
\[
\tag{1.}
  \sqrt{
    \biggl(\frac{\MF{P}'(a_{\fraka})}{\MF{Q}(a_{\fraka})}
    (x - a_{\fraka} )\biggr)} = s, \qquad
  x = a_{\fraka} + \frac{\MF{Q}(a_{\fraka})}{\MF{P}'(a_{\fraka})}\, s^2
\]
gesetzt wird,
\[
  \frac{ \sqrt{\MF{R}(x)}}{\MF{Q}(x)} \quad \text{oder}\quad
  \frac{\MF{P}(x)}{\sqrt{\MF{R}(x)}}
\]
in eine convergirende Reihe
\[
\tag{2.}
  s + (\fraka)_1\, s^3 + (\fraka)_2\, s^5 + \cdots
\]
entwickeln, welche mit $\MF{R}_{\fraka}(s)$ bezeichnet werden möge, so wie auch die Functionen von $s$, in welche $\MF{M}(x)$, $\MF{N}(x)$, $\MF{P}(x)$, $\MF{Q}(x)$ durch die Substitution
\[
  x = a_{\fraka}
    + \frac{\MF{Q}(a_{ \fraka})}{\MF{P}' (a_{ \fraka})}\, s^2
\]
übergehen, durch $\MF{M}_{\fraka}(s)$, $\MF{N}_{\fraka}(s)$, $\MF{P}_{\fraka}(s)$, $\MF{Q}_{\fraka}(s)$ angedeutet werden sollen. Ferner setze man
\[
\tag{3.}
\left\{\begin{aligned}
(s - s'_{\fraka}) (s - s''_{\fraka}) \dotsm (s - s^{(2 \mu)}_{\fraka})
&=  \pi_{\fraka}(s), \\
\MF{M}_{\fraka}(s)\, \MF{R}_{\fraka}(s) + \MF{N}_{\fraka}(s)
&= f_{\fraka}(s),
\end{aligned}\right.
\]
so kann auch $f_{\fraka}(s)$ für jeden Werth von $s$, der so beschaffen ist, daß der zugehörige Werth von $x$ in der Nähe von $a_{\fraka}$ liegt, in eine convergirende Reihe entwickelt werden. Es ist klar, daß $s'_{\fraka}$, $s''_{\fraka}$, u.~s.~w.\ in Folge der oben in Betreff der Größen (1, \Go{\Here-s-2}{§.~2}.) gemachten Annahme sämmtlich zu diesen Werthen von $s$ gehören.

Angenommen nun, es sei überhaupt $f(s)$ eine Function von $s$, die sich für alle Werthe dieser Veränderlichen, die ihrem absoluten Betrage nach kleiner als ein bestimmter \Example{22}Gränzwerth $\mathrm{S}$ sind, durch eine convergirende Reihe von der Form
\[
\MF{A}_0 + \MF{A}_1 s + \MF{A}_2 s^2 + \cdots
\]
\Pg{295} darstellen lasse, und $\pi(s)$ bedeute eine ganze Function $n$ten Grades, wobei zugleich angenommen werde, daß die Wurzeln der Gleichung $\pi(s)=0$ sämmtlich dem absoluten Betrage nach kleiner als $\mathrm{S}$ seien. Alsdann läßt sich für jeden Werth von $s$, der seinem absoluten Betrage nach größer als jede dieser Wurzeln ist,
\[
\frac{1}{\pi(s)} = \MF{C}_0 s^{-n} + \MF{C}_1 s^{-n-1} + \MF{C}_2 s^{-n-2} + \cdots
= \Underset{\frakm = 0 \dotsc \infty }
           {\mathbf{S}\, \MF{C}_\fraka\Sic{33}\, s^{-n-\frakm} }
\]
setzen (wo $\frakm$, so wie überhaupt im Folgenden die Buchstaben $\frakm$, $\frakn$, $\frakp$, eine ganze Zahl, die alle Werthe zwischen den Gränzen 0 und $\infty$ annehmen kann, bezeichnet), und man erhält daher, indem man diese Reihe mit der für $f(s)$ multiplicirt, wenn der absolute Werth von $s$ zugleich kleiner als $\mathbf{S}$ ist,
\[
\begin{split}
  \frac{f(s)}{\pi(s)}
  = \MF{D}_0 &+ \MF{D}_1 s + \MF{D}_2 s^2 + \dotsb  \\
             &+ \MF{E}_0 s^{-1} + \MF{E}_1 s^{-2} + \dotsb,
\end{split}
\]
welche Reihen-Entwicklung von $\dfrac{f(s)}{\pi(s)}$ durch
\[
\left[\frac{f(s)}{\pi(s)}\right]
\]
angedeutet werden möge, so wie durch
\[
\left[\frac{f(s)}{\pi(s)}\right]_{\Pow{s}{\pm\frakm}}
\]
der Coefficient von $s^{\pm\frakm}$ in derselben. Ist nun
\[
\pi(s) = \MF{B}_0 + \MF{B}_1 s + \dotsb + \MF{B}_n s^n,
\]
so müssen, wenn man die Reihe $\left[\smfrac{f(s)}{\pi(s)}\right]$ mit $\pi(s)$ multiplicirt, aus dem Producte alle Glieder mit negativen Potenzen von $s$ fortfallen, und daher
\[
  \MF{B}_0 \MF{E}_\frakm
+ \MF{B}_1 \MF{E}_{\frakm + 1} + \dotsb
+ \MF{B}_n \MF{E}_{\frakm + n} = 0
\]
sein, indem der Ausdruck auf der linken Seite dieser Gleichung der Coefficient von $s^{-\frakm-1}$ in dem gedachten Producte ist. Diese Relation lehrt aber, daß die Coefficienten $\MF{E}_0$, $\MF{E}_1$, u.~s.~w.\ \textit{sämmtlich} gleich Null sind, \textit{sobald dies mit den $\frakn$ ersten\Sic{34} der Fall ist}. Denn da $\MF{B}_n$ nicht Null ist, so erhellt unmittelbar, daß $\MF{E}_{\frakm+n} = 0$ sein muß, wofern $\MF{E}_\frakm$, $\MF{E}_{\frakm+1}$, $\dotsc,~\MF{E}_{\frakm+n-1}$ sämmtlich verschwinden; woraus, indem man der Reihe nach $\frakm = 0, 1, 2$, u.~s.~w.\ setzt, das Behauptete sofort sich ergiebt. Dann hat man
\[
\frac{f(s)}{\pi(s)} = \MF{D}_0 + \MF{D}_1 s + \MF{D}_2 s^2 + \dotsb,
\]
\Pg{296} oder
\[
f(s) = (\MF{B}_0 + \MF{B}_1 s + \dotsb)(\MF{D}_0 + \MF{D}_1 s + \dotsb)
\]
für alle Werthe von $s$ innerhalb der bezeichneten Gränzen. Die letztere Gleichung kann aber nicht anders bestehen, als wenn in der Reihe, die aus der Entwicklung des Products auf der rechten Seite hervorgeht, die Coefficienten mit den gleichstelligen von $f(s)$ übereinstimmen. Dann aber gilt sie, und mit ihr auch die vorhergehende überhaupt für alle Werthe von $s$, bei denen die Reihen
\[
  \MF{A}_0 + \MF{A}_1 s + \dotsb, \quad \MF{D}_0 + \MF{D}_1 s + \dotsb
\]
beide convergiren. Für die letztere steht dies aber, ihrer Herleitung nach, fest, wenn der absolute Betrag von $s$ zwischen zwei Gränzen, von denen die obere $\mathrm{S}$ ist, enthalten ist; es muß daher für \textit{alle} Werthe von $s$, die dem absoluten Betrage nach unter $\mathrm{S}$ liegen, der Fall sein. Hiermit ist folgender Hülfssatz bewiesen, der bei mancherlei Untersuchungen mit Nutzen angewandt werden kann:

\textit{Wenn die oben näher charakterisirten Functionen $f(s)$, $\pi(s)$ so beschaffen sind, daß man}
\[
  \left[\frac{f(s)}{\pi(s)}\right]_{s^{-1}} \mspace{-10mu} = 0, \quad
  \left[\frac{f(s)}{\pi(s)}\right]_{s^{-2}} \mspace{-10mu} = 0, \quad\dotsc,\quad
  \left[\frac{f(s)}{\pi(s)}\right]_{s^{-n}} \mspace{-10mu} = 0,
\]
\textit{oder auch}
\[
  \left[\frac{ f(s)}{\pi(s)}\right]_{s^{-1}} \mspace{-10mu} = 0, \quad
  \left[\frac{sf(s)}{\pi(s)}\right]_{s^{-1}} \mspace{-10mu} = 0, \quad
  \dotsc,\quad
  \left[\frac{s^{n-1}f(s)}{\pi(s)}\right]_{s^{-1}}
                                                 \mspace{-10mu} = 0,
\]
\textit{hat, so läßt sich der Quotient}
\[
\frac{f(s)}{\pi(s)}
\]
\textit{für alle Werthe von $s$, bei denen die Reihe für $f(s)$ convergirt, ebenfalls durch eine nur ganze positive Potenzen von $s$ enthaltende convergirende Reihe darstellen. Umgekehrt ist dies nicht der Fall, sobald die vorstehenden Bedingungsgleichungen nicht sämmtlich befriedigt werden.}

Für die durch die Formeln (3.) definirten Functionen $f_\fraka(s)$, $\pi_\fraka(s)$ ist nun, nach dem oben Bemerkten, die Bedingung erfüllt, daß die Wurzeln der Gleichung $\pi_\fraka(s) = 0$ sämmtlich dem absoluten Betrage nach kleiner sind als der Gränzwerth, unter dem $s$ bleiben muß, damit die Reihe für $f_\fraka(s)$ unbedingt convergire. Wenn daher die Coefficienten von $\MF{M}(x)$ und $\MF{N}(x)$ so bestimmt werden können, daß die folgenden $(2\mu\varrho)$ Gleichungen \Pg{297}
\[
\tag{4.}
\Underset{(\fraka = 1, 2, \dotsc, \varrho)}
{
  \left[ \frac{f_\fraka(s)}{\pi_\fraka(s)} \right]_{s^{-1}} \mspace{-10mu} = 0, \quad
  \left[ \frac{sf_\fraka(s)}{\pi_\fraka(s)} \right]_{s^{-1}} \mspace{-10mu} = 0, \quad
\dotsc,\quad
\left[ \frac{s^{2\mu-1}f_\fraka(s)}{\pi_\fraka(s)} \right]_{s^{-1}} \mspace{-10mu} = 0,
}
\]
befriedigt werden; so hat man für alle Werthe von $s$, bei denen die Reihe für $f_\fraka(s)$ convergirt
\[
\tag{5.}
f_\fraka(s) = \pi_\fraka(s)\overline{f_\fraka}(s),
\]
wo $\overline{f_\fraka}(s)$ eine als unendliche Reihe von derselben Form wie die für $f_\fraka(s)$ darstellbare Function bedeutet. Nun darf man aber in dieser Gleichung $(-s)$ für $s$ setzen, und erhält
\[
f_\fraka(s)\, f_\fraka(-s)
= \pi_\fraka(s)\, \pi_\fraka(-s)\;
  \overline{f_\fraka}(s)\, \overline{f_\fraka}(-s),
\]
oder da
\[
\MF{M}_\fraka(-s) = \MF{M}_\fraka(s),  \quad
\MF{N}_\fraka(-s) = \MF{N}_\fraka(s),  \quad
\MF{R}_\fraka(-s) =-\MF{R}_\fraka(s),
\]
ist,
\[
  \MF{N}_\fraka^2(s) - \MF{M}_\fraka^2(s)\, \MF{R}_\fraka^2(s)
= \pi_\fraka  (s) \pi_\fraka(-s)\;
  \overline{f_\fraka}(s) \overline{f_\fraka}(-s),
\]
oder auch, indem
\[
  \MF{R}_\fraka^2(s)
= \frac{\MF{P}_\fraka(s)}{\MF{Q}_\fraka(s)}
\]
ist, durch Multiplication dieser Gleichung mit $-\MF{Q}_\fraka(s)$
\[
\tag{5.}
  \MF{P}_\fraka(s) \MF{M}_\fraka^2(s)
- \MF{Q}_\fraka(s) \MF{N}_\fraka^2(s)
= \pi_\fraka(s) \pi_\fraka(-s)\, \chi_\fraka(s),
\]
wo
\[
 \chi_\fraka(s)
= -\MF{Q}_\fraka(s)\; \overline{f_\fraka}(s) \overline{f_\fraka}(-s)
\]
gesetzt ist. Nun gehört jeder Werth von $s$, der $\pi_\fraka(s)=0$ oder $\pi_\fraka(-s)=0$ macht, zu denen, für welche die Reihen-Entwicklungen von $f_\fraka(s)$, $f_\fraka(-s)$ und somit auch die von $\overline{f_\fraka}(s)$, $\overline{f_\fraka}(-s)$, $\chi_\fraka(s)$ convergiren; es behält daher der Quotient
\[
\frac{\MF{P}_\fraka(s)\, \MF{M}_\fraka^2(s)
    - \MF{Q}_\fraka(s)\, \MF{N}_\fraka^2(s)}
     {\pi_\fraka(s)\, \pi_\fraka(-s)}
\]
auch dann noch einen endlichen Werth, wenn der Divisor verschwindet; und da Dividendus und Divisor desselben beide ganze Functionen von $s^2$ sind, so muß der erstere durch den letzteren theilbar, und somit $\chi_\fraka(s)$ ebenfalls eine ganze Function von $s^2$ sein. Daraus folgt denn, daß die Gleichung~(5.) für \textit{jeden} Werth von $s$ besteht. Setzt man nun in derselben
\[
\frac{\MF{P}'(a_\fraka)}{\MF{Q}(a_\fraka)}(x-a_\fraka) \quad\text{für}\quad s^2,
\]
so geht der Ausdruck auf der linken Seite in
\[
\MF{P}(x)\, \MF{M}^2(x) - \MF{Q}(x)\, \MF{N}^2(x),
\]
\Pg{298} und
\[
\pi_\fraka(s)\, \pi_\fraka(-s)
  = (s^2 - s'^2_\fraka)(s^2 - s''^2_\fraka) \dotsm,
\]
abgesehen von einem constanten Factor, in
\[
(x - x'_\fraka)(x - x''_\fraka) \dotsm (x - x^{(2\mu)}_\fraka)
\]
über, während sich $\chi_\fraka(s)$ ebenfalls in eine ganze Function von $x$ verwandelt. Demnach wird, wenn die Gleichungen~(4.) sämmtlich bestehen, der Ausdruck
\[
\MF{P}(x)\, \MF{M}^2(x) - \MF{Q}(x)\, \MF{N}^2(x)
  \quad\text{durch}\quad \mathit{\Pi}(x)
\]
theilbar, und es gilt die Gleichung~(4.) des \Go{\Here-s-2}{§.~2}. Die Anzahl dieser Gleichungen ist aber $(2\mu\varrho)$, d.~h.\ gleich der Anzahl der Coefficienten von $\MF{M}(x)$, $\MF{N}(x)$, und sie werden daher zur Bestimmung der letzteren hinreichen.

Nun hat die Reihe
\begin{gather*}
\left [\frac{1}{\pi_{\fraka}(s)} \right ]  \quad\text{die Form}
\\
\tag{6.}
  s^{-2\mu}(1 + \sigma_{\fraka, 1} s^{-1}
              + \sigma_{\fraka, 2} s^{-2} + \cdots )
= \Underset{ \frakn= 0 \dotsc \infty }
           { \mathbf{S}\left( \sigma_{\fraka, \frakn}\,
                               s^{-2\mu-\frakn} \right) },
\end{gather*}
wo $\sigma_{\fraka, \frakn}$ eine ganze homogene und symmetrische Function $\frakn$ten Grades von
\[
s'_\fraka, \quad s''_\fraka, \quad \dotsc, \quad s^{(2 \mu)}_\fraka
\]
bedeutet. Setzt man daher
\[
\tag{7.}
  f_{\fraka}(s) = \MF{F}_{\fraka, 0} + \MF{F}_{\fraka, 1}s + \MF{F}_{\fraka, 2} s^2 + \cdots
= \Underset{ \frakm=0\dotsc \infty }
           { \mathbf{S} \MF{F}_{\fraka, \frakm} s^{\frakm} },
\]
wo die Ausdrücke $\MF{F}_{\fraka, 0}$, $\MF{F}_{\fraka, 1}$ u.~s.~w.\ lineare Functionen von
\[
\begin{array}{cccc}
\MF{M}_1, & \MF{M}_2, & \dotsc, & \MF{M}_{\mu \varrho},\\[1ex]
\MF{N}_1, & \MF{N}_2, & \dotsc, & \MF{N}_{\mu \varrho}
\end{array}
\]
sind, mit Coefficienten, die rational aus $a_\fraka$ und den Coefficienten von $\MF{P}(x)$ und $\MF{R}(x)$ zusammengesetzt werden, so wird
\begin{align*}
\tag{8.}
\left[\frac{s^{2\mu-\frakp-1}f_{\fraka}(s)}{ \pi_{\fraka}(s)} \right]
\phantom{{}_s^{-1}}\mspace{-10mu}
&= \Underset{\frakm = 0 \dotsc \infty,\ \frakn = 0 \dotsc \infty}
{\mathbf{S} \Bigl\{
  \sigma_{\fraka,\frakn}\, \MF{F}_{\fraka,\frakm}\, s^{\frakm-\frakn-\frakp-1}
  \Bigr\},}
\\
\tag{9.}
\left[\frac{s^{2\mu-\frakp-1}f_{\fraka}(s)}{\pi_{\fraka}(s)}\right]_{s^{-1}}
\mspace{-10mu}
&= \Underset{\frakn = 0 \dotsc \infty}
{\mathbf{S} \Bigl\{
  \sigma_{\fraka,\frakn}\, \MF{F}_{\fraka,\frakp+\frakn}
\Bigr\},}
\end{align*}
und man erhält demnach, indem man $\frakp=0,\ 1, \dotsc,\ 2\mu-1$ setzt, zur Bestimmung der Coefficienten von $\MF{M}(x)$, $\MF{N}(x)$ die $(2\mu\varrho)$ Gleichungen, welche \Pg{299} durch die folgende
\[
\tag{10.}
\MF{F}_{\fraka, \frakp}
+ \Underset{\frakn = 1\dotsc\infty}
           {\mathbf{S} \Bigl\{
             \sigma_{\fraka, \frakn}\, \MF{F}_{\fraka, \frakp+\frakn}
             \Bigr\}
           } = 0 \quad
  \left(
  \begin{aligned}
    \fraka &= 1, 2, \dotsc, \varrho \\
    \frakp &= 0, 1, \dotsc, 2\mu-1
  \end{aligned}
  \right)
\]
repräsentirt werden. Diese kann man durch Zusammenziehung der Glieder, welche dieselbe Unbekannte enthalten, auf die Form
\begin{align*}
\tag{11.}
(\fraka, \frakp)_0
&+ (\fraka, \frakp)_1 \MF{M}_1 + \dotsb
 + (\fraka, \frakp)_{\mu\varrho}\, \MF{M}_{\mu\varrho} \\[1ex]
&+ (\fraka, \frakp)_{\mu\varrho+1} \MF{N}_1
 + \dotsb + (\fraka, \frakp)_{2\mu\varrho}\, \MF{N}_{\mu\varrho} = 0
\end{align*}
bringen, wo die Ausdrücke $(\fraka, \frakp)_0$, $(\fraka, \frakp)_1$ u.~s.~w.\ sämmtlich Reihen von der Form
\[
g_0 + g_1 \sigma_{\fraka, 1} + g_2 \sigma_{\fraka, 2} + \dotsb
\]
sind. Bezeichnet man nun mit $\frakM_\frakm$ die Determinante des Systems, welches aus dem folgenden\vspace{2.2ex}
\[
\tag{12.}
\left\{ \begin{array}{llll}
  \raisebox{0ex}[0ex][0ex]{$\overset{(0)}{(1, 0)_0\rule{0pt}{3ex}}$}
& \raisebox{0ex}[0ex][0ex]{$\overset{(1)}{(1, 0)_1\rule{0pt}{3ex}}$}
& \raisebox{0ex}[0ex][0ex]{$\overset{\mbox{\normalsize\dots}}{\dots\rule{0pt}{3ex}}$}
& \raisebox{0ex}[0ex][0ex]{$ \overset{(2\mu\varrho)}{(1, 0)_{2\mu\varrho} \rule{0pt}{3ex}}$}
\\[.5ex]
  (1, 1)_0 & (1, 1)_1 & \dotsc
& (1, 1)_{2\mu\varrho}
\\  \hdotsfor[2]{4}  \\[.5ex]
  (1, 2\mu-1)_0 & (1, 2\mu-1)_1 & \dotsc
& (1, 2\mu-1)_{2\mu\varrho}
\\  \hdotsfor[2]{4}  \\  \hdotsfor[2]{4}  \\  \hdotsfor[2]{4}  \\[.5ex]
  (\varrho, 0)_0 & (\varrho, 0)_1 & \dotsc
& (\varrho, 0)_{2\mu\varrho}
\\[.5ex]
  (\varrho, 1)_0 & (\varrho, 1)_1 & \dotsc
& (\varrho, 1)_{2\mu\varrho}
\\  \hdotsfor[2]{4}  \\[.5ex]
  (\varrho, 2\mu-1)_0 & (\varrho, 2\mu-1)_1 & \dotsc
& (\varrho,2\,\mu-1)_{2\mu\varrho}
\end{array} \right\}
\]
dadurch sich ergiebt, daß man die mit $(\frakm)$ bezeichnete Vertikal-Reihe fortläßt, und zugleich die darauf folgenden, ohne ihre Aufeinanderfolge zu ändern, vor die mit $(0)$ überschriebenen setzt; so erhält man
\[
\tag{13.}
\left\{
\begin{alignedat}{4}
  {\MF{M}_1} &= \dfrac{\frakM_1}{\frakM_0},
& {\MF{M}_2} &= \dfrac{\frakM_2}{\frakM_0}, &\dotsc,\quad
& {\MF{M}_{\mu\varrho}} &= \dfrac{\frakM_{\mu\varrho}}{\frakM_0}\,,
\\[1ex]
  {\MF{N}_1} &= \dfrac{\frakM_{\mu\varrho+1}}{\frakM_0},\quad
& {\MF{N}_2} &= \dfrac{\frakM_{\mu\varrho+2}}{\frakM_0},\quad &\dotsc,\quad
& {\MF{N}_{\mu\varrho}} &= \dfrac{\frakM_{2\mu\varrho}}{\frakM_0}\,,
\end{alignedat}
\right.
\]
wo $\frakM_0$, $\frakM_1$ u.~s.~w.\ als rationale und ganze aus $(\fraka, \frakp)_0$, $(\fraka, \frakp)_1$ u.~s.~w.\ gebildete Ausdrücke gleich den letztern nach ganzen positiven Potenzen der \Pg{300} Größen
\[
\tag{14.}
\left\{\begin{alignedat}{4}
  & s'_1,   && s'_2,    && \dotsc, && s'_\varrho \\
  & s''_1,  && s''_2,   && \dotsc, && s''_\varrho \\
  \multispan{8}{\dotfill}\\
  & s^{(2\mu)}_1, \quad && s^{(2\mu)}_2, \quad && \dotsc, \quad && s^{(2\mu)}_\varrho
\end{alignedat}\right.
\]
in convergirende Reihen entwickelt werden können\footnote{Vergl.\ den Satz (5, B, §.~7) in der angeführten Abhandlung über die Facultäten.}. Hier ist es nun von besonderer Wichtigkeit, die Anfangsglieder dieser Reihen, d.~h.\ die Werthe, welche sie annehmen, wenn die Größen~(14.) sämmtlich verschwinden, zu ermitteln. Offenbar erhält man dieselben, die mit
\[
\ofrakM_0, \quad \ofrakM_1, \quad \dotsc, \quad \ofrakM_{2\mu\varrho}
\]
bezeichnet werden mögen, wenn man bei der Bildung von $\frakM_0$, $\frakM_1$ u.~s.~w.\ die Reihen für $(\fraka, \frakp)_0$, $(\fraka, \frakp)_1$ u.~s.~w.\ auf ihre Anfangsglieder reducirt, oder, was dasselbe ist, wenn man die Gleichungen~(11.), die mit den unter (10.) aufgestellten identisch sind, durch die folgenden ersetzt
\[
\tag{15.}
\Underset{(\fraka=1,\ 2,\ \dotsc,\ \varrho)}
{\MF{F}_{\fraka, 0}=0, \quad \MF{F}_{\fraka, 1}=0,
\quad \dotsc, \quad \MF{F}_{\fraka, 2\mu-1}=0,}
\]
und dann aus den Coefficienten derselben $\ofrakM_0$, $\ofrakM_1$ u.~s.~w.\ so zusammensetzt, wie $\frakM_0$, $\frakM_1$ u.~s.~w.\ aus den Coefficienten der Gleichungen~(11.).

Nun sind aber $\MF{F}_{\fraka, 0}$, $\MF{F}_{\fraka, 1}$ u.~s.~w.\ die Coefficienten der Reihen-Entwicklung von
\[
f_{\fraka}(s)=\MF{M}_{\fraka}(s)\, \MF{R}_{\fraka}(s)+\MF{N}_{\fraka}(s),
\]
und die Gleichungen (15.) drücken also aus, daß die $(2\mu)$ ersten Glieder derselben verschwinden sollen. Dies kann, da $\MF{N}_{\fraka}(s)$ und $\MF{M}_{\fraka}(s)$ \Example{20}gerade Functionen von $s$ sind, $\MF{R}_{\fraka}(s)$ aber eine ungerade, in deren Entwicklung der Coefficient von $s^1$ nicht Null ist, nur unter der Bedingung geschehen, daß in den Entwicklungen von $\MF{M}_{\fraka}(s)$ und $\MF{N}_{\fraka}(s)$ nach Potenzen von $s$ alle Glieder von einer niedrigern als der $(2\mu)$ten Ordnung verschwinden. Da aber $\MF{M}_{\fraka}(s)$ und $\MF{N}_{\fraka}(s)$ aus $\MF{M}(x)$ und $\MF{N}(x)$ durch die Substitution
\[
x=a_{\fraka} + \frac{\MF{P}'(a_{\fraka})}{\MF{Q}(a_{\fraka})}\Sic{35}s^2
\]
\Pg{301} hervorgehn, so muß man, damit die genannten Glieder Null werden,
\begin{alignat*}{4}
  \MF{M}(a_\fraka) &= 0, \quad & \MF{M}'(a_\fraka) &= 0, &
  \quad & \dotsc, \quad & \MF{M}^{(\mu-1)}(a_\fraka) &= 0, \\
  \MF{N}(a_\fraka) &= 0, \quad & \MF{N}'(a_\fraka) &= 0, &
  \quad & \dotsc, \quad & \MF{N}^{(\mu-1)}(a_\fraka) &= 0
\end{alignat*}
haben, d.~h.\ es müssen $\MF{M}(x)$, $\MF{N}(x)$ beide durch $(x-a_{\fraka})^{\mu}$ theilbar sein. Hiernach sagen die Gleichungen (15.) aus, es sollen die Coefficienten von $\MF{M}(x)$ und $\MF{N}(x)$ so bestimmt werden, daß beide durch
\[
(x-a_1)^\mu(x-a_2)^\mu \dotsm (x-a_\varrho)^\mu = \MF{P}^\mu(x)
\]
theilbar werden. Dies kann aber, da $\MF{M}(x)$ vom $(\mu\varrho)$ten, $\MF{N}(x)$ vom $(\mu\varrho-1)$ten Grade, und der Coefficient von $x^{\mu\varrho}$ in $\MF{M}(x)$ der Einheit gleich sein soll, nicht anders geschehen, als wenn man
\[
\MF{N}_1 = 0, \quad \MF{N}_2 = 0, \quad \dotsc, \quad \MF{N}_{\mu\varrho} = 0,
\]
und
\[
\MF{M}(x)=\MF{P}^\mu(x)
\]
annimmt. Hiernach liefern die Gleichungen (15.) für $\MF{M}_1$, $\MF{N}_1$, $\MF{M}_2$, $\MF{N}_2$ u.~s.~w.\ völlig bestimmte endliche Werthe. Daraus folgt zunächst, daß $\ofrakM_0$ oder das Anfangsglied von $\frakM_0$ nicht Null sein kann, indem, wenn dieses der Fall wäre, die Gleichungen (15.) entweder \textit{gar nicht}, oder auf \textit{mehr als eine} Weise befriedigt werden könnten; und daher ergiebt sich
\[
\tag{16.}
\left\{
\begin{aligned}
  & \ofrakM_0 x^{\mu\varrho} + \ofrakM_1 x^{\mu\varrho-1}
    + \dotsb + \ofrakM_{\mu\varrho} = \ofrakM_0 \MF{P}^\mu(x), \\
  & \ofrakM_{\mu\varrho+1} = \ofrakM_{\mu\varrho+2} = \dots
    = \ofrakM_{2\mu\varrho} = 0.
\end{aligned}
\right.
\]
Mithin kann man, wenn man
\[
\frac{\frakM_0}{\ofrakM}\Sic{36} = \MF{M}_0
\]
setzt, $\MF{M}(x)$ und $\MF{N}(x)$ auf die Form
\[
\tag{18.}
\left\{
\begin{aligned}
  \MF{M}(x) &= \MF{P}^\mu(x) + \dfrac{\frakM(x)}{\MF{M}_0}, \\
  \MF{N}(x) &= \dfrac{\frakN(x)}{\MF{M}_0}
\end{aligned}
\right.
\]
bringen, wo jetzt $\frakM(x)$, $\frakN(x)$ ganze Functionen des $(2\mu\varrho-1\Sic{37})$ten Grades von $x$ bedeuten, deren Coefficienten sich gleich wie $\MF{M}_0$ nach ganzen positiven Potenzen der Größen (14.) in convergirende Reihen entwickeln lassen. Dabei reducirt sich $\MF{M}_0$ auf die Einheit, wenn diese Größen sämmtlich den Werth Null annehmen, während die Coefficienten von $\frakM(x)$ und $\frakN(x)$ dann ebenfalls sämmtlich verschwinden.

\Pg{302} Hierzu bemerke ich noch Folgendes. Die Formel (7.) lehrt, indem
\[
f_{\fraka}(s)=\MF{M}_{\fraka}(s)\, \MF{R}_{\fraka}(s)+\MF{N}_{\fraka}(s)
\]
und $\MF{N}_{\fraka}(s)$ eine gerade, $\MF{M}_{\fraka}(s)\,\MF{R}_{\fraka}(s)$ eine ungerade Function von $s$ ist, daß für einen \textit{geraden} Werth von ${\frakm}$
\[
F_{\fraka, \frakm} \quad\text{die Form}\quad
  f_1\MF{N}_1+f_2\MF{N}_2+ \dots + f_{\mu\varrho}\MF{N}_{\mu\varrho},
\]
und für einen \textit{ungeraden}
\[
F_{\fraka, \frakm} \quad\text{die Form}\quad
  f_0 + f_1\MF{M}_1 + f_2\MF{M}_2 + \dotsb + f_{\mu\varrho}\MF{M}_{\mu\varrho},
\]
hat. Ferner ist $\sigma_{\fraka, \frakn}$ eine gerade oder ungerade Function von $s'_\fraka$, $s''_\fraka$, $\dotsc,~s^{(2\mu)}_\fraka$, jenachdem $\frakn$ eine gerade oder ungerade Zahl ist. Aus der Gleichung~(10.) folgt daher, daß
\begin{alignat*}{4}
&(\fraka, \frakp)_0 && (\fraka, \frakp)_1 && \dots && (\fraka, \frakp)_{\mu\varrho} \quad \text{\textit{gerade},}
\intertext{und}
&(\fraka, \frakp)_{\mu\varrho+1} \quad && (\fraka, \frakp)_{\mu\varrho+2} \quad
    && \dotsc \quad && (\fraka, \frakp)_{2\mu\varrho} \quad \text{\textit{ungerade}}
\end{alignat*}
Functionen der eben genannten Größen sind, wenn $\frakp$ eine \textit{ungerade} Zahl ist; daß sich dies aber umgekehrt verhält, sobald $\frakp$ \textit{gerade} ist. Es ändert sich also jeder Coefficient der Gleichungen~(11.) gar nicht, oder wechselt nur sein Zeichen, wenn man $s'_\fraka$, $s''_\fraka$, $\dotsc,~s^{(2\mu)}_\fraka$ in
\[
-s'_\fraka,\ -s''_\fraka,\ \dotsc,\ -s^{(2\mu)}_\fraka
\]
verwandelt; und zwar geht dadurch, wenn man mit
\[
\overline{\frakm} \quad\text{die Zahl 0 oder 1}
\]
bezeichnet, je nachdem $\frakm \leqq \mu\varrho$ oder $\frakm > \mu\varrho$ ist,
\[
(\fraka, \frakp)_\frakm \quad\text{in}\quad
  \Pow{(-1)}{\frakp - 1 + \overline{\frakm}}(\fraka, \frakp)_\frakm
\]
über. Der Ausdruck $\frakM_\frakm$ ist nun ein Aggregat von Gliedern, deren jedes die Form
\[
\pm (\fraka_1, \frakp_1)_{\frakm_1}\,
    (\fraka_2, \frakp_2)_{\frakm_2}
    \dotsm
    (\fraka_\lambda, \frakp_\lambda)_{\frakm_\lambda}
\]
hat, wo $\lambda=2\mu\varrho$ ist und die Reihe der Indices $\frakm_1$, $\frakm_2$, $\dotsc,~\frakm_\lambda$ sämmtliche Zahlen der Reihe 0, 1, $\dotsc,~2\mu\varrho$ enthält, mit Ausnahme von $\frakm$, während für
\[
\fraka_1, \frakp_1 \quad
\fraka_2, \frakp_2 \quad
\dotsc \quad
\fraka_\lambda, \frakp_\lambda
\]
die in der folgenden Zusammenstellung enthaltenen Verbindungen zu setzen sind:
\[
\begin{array}{llll}
1,\ 0\quad & 1,\ 1 & \dotsc & 1,\ 2\mu-1, \\
2,\ 0\quad & 2,\ 1 & \dotsc & 2,\ 2\mu-1, \\
\hdotsfor[2]{4} \\
\varrho,\ 0 & \varrho,\ 1 & \dotsc & \varrho,\ 2\mu-1.
\end{array}
\]
\Pg{303} Giebt man daher jeder der unter (14.) zusammengestellten Größen den entgegengesetzten Werth, so erfährt das vorstehende Product dadurch dieselbe Veränderung als wenn es mit
\[
\Pow{(-1)}{\frakp_1 -1 + \frakp_2 -1 + \dotsb + \frakp_\lambda
      - 1 + \overline{\frakm}_1 + \overline{\frakm}_2 +
      \dots + \overline{\frakm}_\lambda}
\]
multiplicirt wird. Aber
\begin{gather*}
  \frakp_1 + \frakp_2 + \dots + \frakp_\lambda =
    \varrho\bigl(0 + 1 + 2 + \dots + (2\mu-1)\bigr) = \mu\varrho(2\mu-1),
\\
  \overline{\frakm}_1 + \overline{\frakm}_2 + \dots +
    \overline{\frakm}_\lambda = \overline{0} + \overline{1} +
    \dotsb + (\overline{2\mu\varrho}) - \overline{\frakm} =
    \mu\varrho - \overline{\frakm},
\end{gather*}
und daher
\[
\Pow{(-1)}{\frakp_1 -1 + \dots + \frakp_\lambda - 1 +
  \overline{\frakm}_1 + \dots + \overline{\frakm}_\lambda}
= \Pow{(-1)}{2\mu\varrho(\mu-1)-\overline{\frakm}}
= \Pow{(-1)}{\overline{\frakm}}.
\]
Man sieht also, daß die Glieder von $\frakM_\frakm$ nach der Zeichenänderung der Größen (14.) sämmtlich unverändert bleiben, wenn $\frakm\raisebox{1ex}{\scalebox{1}[-1]{${}\leqq{}$}} \mu\varrho$, und nur ihr Zeichen wechseln, wenn $\frakm > \mu\varrho$; d.~h.\ mit andern Worten, daß
\[
\frakM_0, \quad \frakM_1, \quad \dotsc, \quad \frakM_{\mu\varrho}
\]
und somit auch $\MF{M}_0$ und die Coefficienten von $\frakM(x)$ \textit{gerade}, dagegen die Coefficienten von $\frakN(x)$ \textit{ungerade} Functionen der genannten Größen sind.

Hierdurch ist nun die Zusammensetzungsweise der Functionen $\MF{M}(x)$, $\MF{N}(x)$ für den vorliegenden Zweck hinlänglich festgestellt. Aus denselben kann man ferner die Function $\varphi(x)$ leicht erhalten.

Da der Ausdruck auf der linken Seite der Gleichung (4, \Go{\Here-s-2}{§.~2}) durch $\mathit{\Pi}(x)$ theilbar ist, $\mathit{\Pi}(x)$ aber die Form
\[
x^{\mu\varrho} + \mathfrak{P}_1 x^{\mu\varrho-1}
      + \dotsb + \mathfrak{P}_{\mu\varrho}\Sic{38}
\]
hat, wo $\mathfrak{P}_1$, $\mathfrak{P}_2$ u.~s.~w.\ ganze Functionen von $x'_1$, $x''_1$ u.~s.~w.\ und somit auch der Quadrate von $s'_1$, $s''_2\Sic{39}$ u.~s.~w.\ sind, von denen, nachdem man den gedachten Ausdruck durch $\mathit{\Pi}(x)$ dividirt, in dem Quotienten nur ganze positive Potenzen vorkommen; so sieht man, daß man
\[\tag{18.}
\varphi(x) = x^\varrho + \frac{\MF{P}^{(1)}}{\MF{M}_0^2}x^{\varrho-1} +
  \frac{\MF{P}^{(2)}}{\MF{M}_0^2}x^{\varrho-2} + \dots + \frac{\MF{P}^{(\varrho)}}{\MF{M}_0^2}
\]
erhalten muß, wo $\MF{P}^{(1)}$, $\MF{P}^{(2)}$, $\dotsc,~\MF{P}^{(\varrho)}$ ganz dieselbe Gestalt haben wie die Coefficienten von $\frakM(x)$.

Man kann aber dieser Function noch eine andere, sehr bemerkenswerthe Form geben. Setzt man nämlich in der Gleichung (4, \Go{\Here-s-2}{§.~2})
\[
x = a_\fraka, \quad a_{\varrho+\fraka}, \quad a_{2\varrho+1},
\]
\Pg{304} so erhält man
\[
\tag{19.}
\left\{\begin{alignedat}{4}
\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}
  &= \frac{\MF{N}^2(a_\fraka)}{\mathit{\Pi}(a_\fraka)}
 &&= \frac{\frakN^2(a_\fraka)}{\MF{M}_0^2\mathit{\Pi}(a_\fraka)}\;,
\\
\frac{\varphi(a_{\varrho+\fraka})}{\MF{P}(a_{\varrho+\fraka})}
  &= \frac{\MF{M}^2(a_{\varrho+\fraka})}{\mathit{\Pi}(a_{\varrho+\fraka})}
 &&= \frac{\bigl(\MF{M}_0\,\MF{P}^\mu(a_{\varrho+\fraka})+\frakM(a_{\varrho+\fraka})\bigr)^2}
          {\MF{M}_0^2\, \mathit{\Pi}(a_{\varrho+\fraka})},
\\
\frac{\varphi(a^2_{\varrho+1})\Sic{40}}{\MF{P}(a_{2\varrho+1})}
  &= \frac{\MF{M}^2(a_{2\varrho+1})}{\mathit{\Pi}(a_{2\varrho+1})}
 &&= \frac{\bigl(\MF{M}_0\,\MF{P}^\mu(a_{2\varrho+1})+\frakM(a_{2\varrho+1})\bigr)^2}
          {\MF{M}_0^2\, \mathit{\Pi}(a_{2\varrho+1})}.
\end{alignedat}\right.
\]
Nun ist
\[
\frac{1}{(a_\fraka-x'_\fraka) (a_\fraka-x''_\fraka)
    \dotsm(a_\fraka-x^{(2\mu)}_\fraka)} =
    \Biggl\{\biggl(\frac{\MF{P}'(a_\fraka)}{\MF{Q}(a_\fraka)}\biggr)^\mu
    \centerdot \frac{1}{s'_\fraka s''_\fraka \dotsm s^{(2\mu)}_\fraka}\Biggr\}^2,
\]
und, wenn $\frakb$ von $\fraka$ verschieden,
\begin{gather*}
  \frac{1}{(a_\fraka-x'_\frakb)
           (a_\fraka-x''_\frakb)
     \dotsm(a_\fraka-x^{(2\mu)}_\frakb)}
  \\[1ex]
  {}= \Biggl\{ \biggl( \frac{1}{a_\fraka-a_\frakb}\biggr)^\mu
    \biggl(1 - \frac{x'_\frakb-a_\frakb}
                   { a_\fraka-a_\frakb} \biggr)^{-\frac{1}{2}} \dots
    \biggl(1-\frac{x^{(2\mu)}_\frakb-a_\frakb}
                 {         a_\fraka-a_\frakb} \biggr)^{-\frac{1}{2}}\Biggr\}^2.
\end{gather*}
Aber
\[
\biggl(1-\frac{x'_\frakb-a_\frakb}
    {a_\fraka-a_\frakb}\biggr)^{-\frac{1}{2}}, \qquad
\biggl(1-\frac{x''_\frakb-a_\frakb}
    {a_\fraka-a_\frakb}\biggr)^{-\frac{1}{2}} \quad\text{u.~s.~w.}
\]
sind, weil $x'_\frakb$, $x''_\frakb$ u.~s.~w.\ sämmtlich in der Nähe von $a_\frakb$ sich befinden, nach ganzen positiven Potenzen von $(x'_\frakb-a_\frakb)$, $(x''_\frakb-a_\frakb)$ u.~s.~w., und somit auch von $s'^2_\frakb$, $s''^2_\frakb$ u.~s.~w.\ in convergirende Reihen entwickelbar. Folglich kann man
\[
\frac{1}{\mathit{\Pi}(a_\fraka)} =
    \frac{1}{\MF{Q}^{2\mu}(a_\fraka)}
    \Biggl(\frac{\mathbf{S}_\fraka}
                {s'_\fraka\,s''_\fraka\dots s^{(2\mu)}_\fraka}\Biggr)^2
\]
setzen, wo $\mathbf{S}_\fraka$ eine convergirende, nur ganze positive und gerade Potenzen der Größen~(14.) enthaltende Reihe bedeutet. In ähnlicher Weise findet man
\[
\frac{1}{\mathit{\Pi}(a_{\varrho+\fraka})} =
    \frac{\mathbf{S}^2_{\varrho+\fraka} }
         {  \MF{P}^{2\mu}(a_{\varrho+\fraka})}, \qquad
\frac{1}{\mathit{\Pi}(a_{2\varrho+1})} =
    \frac{\mathbf{S}^2_{2\varrho+1}}{\MF{P}^{2\mu}(a_{2\varrho+1})}\;,
\]
wo $\mathbf{S}_{\varrho+\fraka}$, $\mathbf{S}_{2\varrho+1}$ Reihen von ähnlicher Gestalt wie $\mathbf{S}_\fraka$ bedeuten.

Aus (19.) ergiebt sich nun
\[
\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}
  = \Biggl(
    \frac{\frakN(a_\fraka)\mathbf{S}_\fraka}
         {\MF{Q}^\mu(a_\fraka)\, s'_\fraka\dotsm s^{(2\mu)}_\fraka \MF{M}_0}
    \Biggr)^2,
\]
und aus (18.)
\[
\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}
  = \frac{\varphi^{(\fraka)}}{\MF{M}_0^2},
\]
wo $\varphi^{(\fraka)}$ eine nur ganze positive Potenzen von $s'_1$, $s''_1$, u.~s.~w.\ enthaltende Reihe bezeichnet. Mithin muß \Pg{305}
\[
\varphi^{(\fraka)}
  = \Biggl(
    \frac{\frakN(a_{\fraka}) \mathbf{S}_{\fraka}}
         {\MF{Q}^\mu(a_\fraka)\, s'_\fraka\dotsm s^{(2\mu)}_\fraka}
    \Biggr)^2,
\]
und daher $\frakN(a_{\fraka}) \mathbf{S}_{\fraka}$ durch $s'_{\fraka} \dots s^{(2\mu)}_{\fraka}$ theilbar sein. Bemerkt man nun, daß $\frakN(a_{\fraka})$ eine ungerade, $\mathbf{S}_\fraka$, $(s'_{\fraka} \dots s^{(2\mu)}_{\fraka})$, $\MF{M}_0$, $\frakM(a_{\varrho+\fraka})$, $\frakM(a_{2\varrho+1})$  aber gerade Functionen der Größen (14.) sind, so erkennt man, daß man
\[
\tag{20.}
\left\{\begin{alignedat}{4}
  & \frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)} &&=
    \Biggl\{ \frac{\mathbf{S}^{(\fraka)}_1 +
        \mathbf{S}^{(\fraka)}_3 + \dots +
        \mathbf{S}^{(\fraka)}_{2\frakm-1} + \dotsb}
    {1  + \mathbf{S}^{(0)}_2 + \dots + \mathbf{S}^{(0)}_{2\frakm} + \dotsb}
    \Biggr\}^2 = \varphi^2_\fraka\;,
  \\[1ex]
  & \frac{\varphi(a_{\varrho+\fraka})}{\MF{P}(a_\fraka)\Sic{41}} &&=
    \Biggl\{ \frac{ \mathbf{S}^{(\varrho+\fraka)}_0 +
        \mathbf{S}^{(\varrho+\fraka)}_2 + \dots +
        \mathbf{S}^{(\varrho+\fraka)}_{2\frakm} + \dotsb}
    {1  + \mathbf{S}^{(0)}_2 + \dots + \mathbf{S}^{(0)}_{2\frakm} + \dotsb}
    \Biggr\}^2 = \varphi^2_{\varrho+\fraka}\;,
  \\[1ex]
  & \frac{\varphi(a_{2\varrho+1})}{\MF{P}(a_{2\varrho+1})} &&=
    \Biggl\{\frac{ \mathbf{S}^{(2\varrho+1)}_0 +
        \mathbf{S}^{(2\varrho+1)}_2 + \dots +
        \mathbf{S}^{(2\varrho+1)}_{2\frakm} + \dotsb}
    {1 + \mathbf{S}^{(0)}_2 + \dots + \mathbf{S}^{(0)}_{2\frakm} + \dotsb}
    \Biggr\}^2 = \varphi^2_{2\varrho+1}\;.
\end{alignedat}\right.
\]
hat, wo $\mathbf{S}^{(\frakr)}_{\frakm}$ eine ganze homogene Function $\frakm$ten Grades der Größen
\[
\tag{21.}
\left\{\begin{array}{llll}
s'_1, & s''_1, & \dotsc, & s^{(2\mu)}_1  \\[0.5ex]
s'_2, & s''_2, & \dotsc, & s^{(2\mu)}_2  \\
\hdotsfor[2]{4} \\
s'_\varrho, & s''_\varrho, & \dotsc, & s^{(2\mu)}_\varrho
\end{array}\right.
\]
bezeichnen soll. Es ist aber
\[
\tag{22.}
\frac{\varphi(x)}{\MF{P}(x)}
  = 1 + \sum \frac{\varphi(a_\fraka)}{(x-a_\fraka)\MF{P}'(a_\fraka)};
\]
und so erhält man
\[
\tag{23.}
\varphi(x) = \MF{P}(x) - \sum \left\{
  \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)} \centerdot
  \frac{\MF{P}(x)}{x-a_\fraka}\, \varphi^2_\fraka\right\}.
\]
Drückt man nun die Größen (21.) durch die folgenden
\[
\tag{24.}
\left\{\begin{array}{llll}
\MF{u}'_1, & \MF{u}''_1, & \dotsc, & \MF{u}^{(2\mu)}_1 \\[0.5ex]
\MF{u}'_2, & \MF{u}''_2, & \dotsc, & \MF{u}^{(2\mu)}_2 \\
\hdotsfor[2]{4} \\
\MF{u}'_\varrho, & \MF{u}''_\varrho, & \dotsc, & \MF{u}^{(2\mu)}_\varrho \\
\end{array}\right.
\]
aus (vermittelst der Formeln (4.) des \Go{\Here-s-1}{§.~1}), so erhält man
\[
\tag{25.}
\left\{\begin{alignedat}{4}
  & \varphi_\fraka &&=
    \sqrt{ \frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)} } &&=
    \frac{\MF{U}^{(\fraka)}_1 + \MF{U}^{(\fraka)}_3 + \dots +
      \MF{U}^{(\fraka)}_{2\frakm-1} + \dotsb}
    {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb }
  \\[1ex]
  & \varphi_{\varrho+\fraka} &&=
    \sqrt{ \frac{\varphi(a_{\varrho+\fraka})}
        {\MF{P}(a_{\varrho+\fraka})} } &&=
    \frac{\MF{U}^{(\varrho+\fraka)}_0 + \MF{U}^{(\varrho + \fraka)}_2 + \dots +
      \MF{U}^{(\varrho + \fraka)}_{2\frakm} + \dotsb}
    {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb }
  \\[1ex]
  & \varphi_{2\varrho+1} &&=
    \sqrt{ \frac{\varphi(a_{2\varrho+1})}
        {\MF{P}(a_{2\varrho+1})} } &&=
    \frac{\MF{U}^{(2\varrho+1)}_0 + \MF{U}^{(2\varrho + 1)}_2 + \dots +
      \MF{U}^{(2\varrho + 1)}_{2\frakm} + \dotsb}
    {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb }
\end{alignedat}\right.
\]
\Pg{306}
\[
\tag{26.}
\left\{\begin{alignedat}{4}
  \MF{M}(x) &= {}& \MF{P}^\mu(x) + {}&
    \frac{\MF{U}_2(x) + \dots + \MF{U}_{2\frakm}(x) + \dotsb}
      {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb},
  \\[1ex]
  \MF{N}(x) &= && \frac{\MF{U}_1(x) + \dots + \MF{U}_{2\frakm +1}(x) + \dotsb}
    {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb},
\end{alignedat}\right.
\]
wo jezt $\MF{U}^{(\frakr)}_\frakm$, $\MF{U}_\frakm(x)$ ganze homogene Functionen $\frakm$ten Grades der Größen~(24.) sind, die zweite aber zugleich auch eine ganze Function $\bigl((\mu\varrho-1)$ten Grades$\bigr)$ von $x$ ist, und sämmtliche in diesen Ausdrücken vorkommenden unendlichen Reihen unbedingt convergiren, sobald die absoluten Werthe der genannten Veränderlichen unterhalb der oben für sie festgesetzten Gränzen liegen.\footnote{Wenn $\MF{F}(s_1, s_2, \dotsc)$ eine Function mehrerer veränderlichen Größen $s_1$, $s_2$, $\dotsc$ ist, die für alle Werthe derselben, die ihrem absoluten Betrage nach unter gewissen Gränzwerthen $\mathbf{S}_1$, $\mathbf{S}_2$, $\dotsc$ liegen, durch eine convergirende Reihe von der Form
\[
\underset{\mbox{\scriptsize$\frakn_1 = 0\dotsc\infty,\ \frakn_2 = 0\dotsc\infty, \dotsc$}}
{\mathbf{S}\left\{\MF{A}(\frakn_1, \frakn_2, \dotsc)
    s^{\frakn_1}_1 s^{\frakn_2}_2\dotsm\right\}}
\]
dargestellt werden kann; und man substituirt für $s_1$, $s_2$, $\dotsc$ ebenso gebildete Potenz-Reihen beliebig vieler anderer Veränderlichen $\MF{u}_1$, $\MF{u}_2$, $\dotsc$, und ordnet nach Potenzen dieser letztern; so convergirt die so sich ergebende Reihe, sobald man für die absoluten Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc$ solche Gränzen festsetzt, daß nicht nur die Reihen für $s_1$, $s_2$, $\dotsc$ sämmtlich convergent sind, sondern ihre Summen auch zu denjenigen Werthen von $s_1$, $s_2$, $\dotsc$ gehören, für welche die angegebene Darstellung von $\MF{F}(s_1, s_2, \dotsc)$ gültig ist.} Dabei kann man bemerken, daß die Coefficienten von $\MF{U}^{(\frakr)}_\frakm$ und $\MF{U}_\frakm(x)$ aus $a_1$, $a_2$, $\dotsc,~a_\varrho$ und den Coefficienten von $\MF{Q}(x)$ rational zusammengesetzt sind, wie man leicht sieht, wenn man die vorhergehenden Entwicklungen in dieser Beziehung überblickt.

\Sect{4}{§.~4.}{}{§ 4 [Die Functionen al und ihre analytische Form]}

Nachdem nun ermittelt worden, welche Gestalt die Coefficienten von $\MF{M}(x)$, $\MF{N}(x)$, $\varphi(x)$, als Functionen von $\MF{u}'_1$, $\MF{u}''_1$ u.~s.~w.\ betrachtet, haben\footnote{Wenn man die in Rede stehenden Größen direct durch Auflösung der Gleichungen (3, \Go{\Here-s-2}{§.~2}) bestimmen, und in den so sich ergebenden Formeln $x'_1$, $x''_1$, \dots $\sqrt{\MF{R}(x'_1)}$, $\sqrt{\MF{R}(x''_1)}$, $\dotsc$ durch $\MF{u}'_1$, $\MF{u}''_1$, $\dotsc$ ausdrücken wollte, so würden sie die Gestalt von Brüchen erhalten, bei denen Zähler und Nenner gleichzeitig verschwänden, sobald man in zweien oder mehreren der unter (1, \Go{\Here-s-2}{§.~2}) aufgestellten Reihen die gleichstelligen Glieder einander gleich setzte. Um diesen Uebelstand zu vermeiden, der sich schon bei Anwendung des \Auth{Abel}'schen Theorems zur Herleitung der sog. Additions-Formeln für die elliptischen Functionen zeigt, ist das im vorhergehenden §.~auseinandergesetzte, allerdings etwas umständliche Verfahren gewählt worden. Wie man übrigens die Gleichungen (3, \Go{\Here-s-2}{§.~2}), auch ohne $\sqrt{\MF{R}(x'_1)}$, $\sqrt{\MF{R}(x''_1)}$, $\dotsc$ in unendliche Reihen aufzulösen, so umformen kann, daß derselbe Zweck erreicht wird, soll für den besonders wichtigen Fall, wo $\mu=1$ ist, später gezeigt werden. }, kehre ich zu den Gleichungen (8.) des \Go{\Here-s-2}{§.~2}. zurück.

\Pg{307} Wenn die Größen (1.) des \Go{\Here-s-2}{§.~2}. sämmtlich verschwinden, so reduciren sich, nach den Formeln (25, \Go{\Here-s-3}{§.~3}) $\varphi_1$, $\varphi_2$, $\dotsc,~\varphi_\varrho$ ebenfalls sämmtlich auf Null, und daher (nach (23.) desselben §.) $\varphi(x)$ auf $\MF{P}(x)$, so daß alsdann $x_1$, $x_2$, $\dotsc,~x_\varrho$ die Werthe $a_1$, $a_2$, $\dotsc,~a_\varrho$ erhalten. Man kann daher $x_\fraka-a_\fraka$, $\sqrt{\MF{R}(x_\fraka)}$ -- die letztere Größe mit Hülfe der Formel (7, \Go{\Here-s-2}{§.~2}) -- bei hinlänglich kleinen Werthen der genannten Veränderlichen nach ganzen positiven Potenzen derselben in Reihen entwickeln, die gleichzeitig mit ihnen verschwinden, und $x_1$, $x_2$, $\dotsc,~x_\varrho$ als in der Nähe beziehlich von $a_1$, $a_2$, $\dotsc,~a_\varrho$ liegend betrachten. Dann aber führen die Gleichungen (8, \Go{\Here-s-2}{§.~2}) indem man ganz denselben Weg verfolgt wie bei den Entwicklungen des \Go{\Here-s-1}{§.~1}., und wieder
\[
\sqrt{\biggl(
  \frac{\MF{P}'(a_\fraka)}{\MF{Q}(a_\fraka)}(x_\fraka-a_\fraka)
\biggr)}
= s_\fraka
\]
setzt, zu den folgenden
\begin{gather*}
  \MF{u}'_\frakb + \MF{u}''_\frakb + \dotsb \MF{u}^{(2\mu)}_\frakb\Sic{42}
  = s_\frakb + \Underset{\frakn = 1 \dots \infty}
    {\mathbf{S}\Biggl\{
      \sum_\fraka \frac{(\fraka, \frakb)_\frakn}{2\frakn+1}s_\fraka^{2\frakn+1}
      \Biggr\}
    }
  \quad (\frakb = 1, \dotsc, \varrho),
\\
  \frac{\sqrt{\MF{R}(x_\fraka)}}{\MF{Q}(x_\fraka)} =
  s_\fraka + (\fraka)_1 s^3_\fraka + \dotsb,
\end{gather*}
und man sieht daher, daß man, unter der Voraussetzung, es seien nicht nur $\MF{u}'_\fraka$, $\MF{u}''_\fraka$, $\dotsc,~\MF{u}^{(2\mu)}_\fraka$, sondern auch $\MF{u}'_\fraka + \MF{u}''_\fraka + \dots + \MF{u}^{(2\mu)}_\fraka$ dem absoluten Betrage nach kleiner als $\MF{U}_\fraka$, durch Auflösung der Gleichung $\varphi(x)=0$ und Anwendung der Formel (7, \Go{\Here-s-2}{§.~2}) zu denselben Werthen von $x_1$, $x_2$, $\dotsc,~x_\varrho$, $\sqrt{\MF{R}(x_1)}$, $\sqrt{\MF{R}(x_2)}$, $\dotsc,~\sqrtRx$ gelangen muß, die man für diese Größen vermittelst der Formeln (4, 5, \Go{\Here-s-1}{§.~1}) erhält, wenn man in diesen
\begin{alignat*}{10}
  \MF{u}'_1 &+ \MF{u}''_1 &&+ \dotsb &&+ \MF{u}^{(2\mu)}_1 &\quad\text{an die Stelle von}\quad && \MF{u}_1 \\
  \MF{u}'_2 &+ \MF{u}''_2 &&+ \dotsb &&+ \MF{u}^{(2\mu)}_2
&\text{\phantom{ }\rlap{\;--}\phantom{an d}\rlap{--}\phantom{ie St}\rlap{--}\phantom{elle }\rlap{\:--}\phantom{von }}
&& \MF{u}_2 \\
\multispan{10}{\dotfill}\\
  \MF{u}'_\varrho &+ \MF{u}''_\varrho &&+ \dotsb &&+ \MF{u}^{(2\mu)}_\varrho
&\text{\phantom{ }\rlap{\;--}\phantom{an d}\rlap{--}\phantom{ie St}\rlap{--}\phantom{elle }\rlap{\:--}\phantom{von }}
&& \MF{u}_\varrho \end{alignat*}
setzt. Aus den so eben angeführten Formeln erhält man ferner
\[
\tag{1.}
\left\{\begin{gathered}
\sqrt{
\frac{(a_\fraka-x_1) (a_\fraka-x_2)\dots (a_\fraka-x_\varrho)}
     {-\MF{Q}(a_\fraka)}
}
\\
= \MF{u}_\fraka + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(\fraka)}_3 + \dots +
    (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(\fraka)}_{2\frakm-1} + \dotsb,
\\[2ex]
\sqrt{
\frac{(a_{\varrho+\fraka}-x_1) (a_{\varrho+\fraka}-x_2) \dots (a_{\varrho+\fraka}-x_\varrho)}
     {\MF{P}(a_{\varrho + \fraka})}
}
\\
= 1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(\varrho + \fraka)}_2 + \dots +
    (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(\varrho + \fraka)}_{2\frakm} + \dotsb,
\\[2ex]
\sqrt{
\frac{(a_{2\varrho+1}-x_1) (a_{2\varrho+1}-x_2) \dots (a_{2\varrho+1}-x_\varrho)}
     {\MF{P}(a_{2\varrho+1})}
}
\\
= 1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(2\varrho+1)}_2 + \dots +
    (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(2\varrho+1)}_{2\frakm} + \dotsb,
\end{gathered}\right.
\]
\Pg{308} wo wieder $(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)^{(\frakr)}_\frakm$ eine homogene ganze Function $\frakm$ten Grades von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ bedeutet, deren Coefficienten aus denen von $\MF{Q}(x)$, und aus $a_1$, $a_2$, $\dotsc,~a_\varrho$ rational zusammengesetzt sind. Macht man nun in diesen Ausdrücken die angegebene Substitution, so ersieht man aus der Vergleichung der so hervorgehenden Formeln mit den unter (25.) des vorhergehenden §. aufgestellten, wenn man die letztern nach Potenzen von $\MF{u}'_1$, $\MF{u}''_1$, u.~s.~w.\ sich entwickelt denkt, daß
\[
\MF{U}_1^{(\fraka)} = \pm(\MF{u}'_\fraka + \MF{u}''_\fraka + \dots + \MF{u}^{(2\mu)}_\fraka),
\quad \MF{U}^{(\varrho+\fraka)}_0 = \pm 1,
\quad \MF{U}^{(2\varrho+1)}_0 = \pm 1
\]
sein muß. Setzt man nun fest, es solle jeder der Wurzelgrößen
\[
\sqrt{\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}}, \quad
\sqrt{\frac{\varphi(a_{\varrho+\fraka})}{\MF{P}(a_{\varrho+\fraka})}},\quad
\sqrt{\frac{\varphi(a_{2\varrho+1})}{\MF{P}(a_{2\varrho+1})}}
\]
von den beiden Werthen, die sie haben kann, derjenige beigelegt werden, bei dem in den vorstehenden Formeln die obern Zeichen gelten, so sind dieselben jetzt als völlig bestimmte eindeutige Functionen von $\MF{u}'_1$, $\MF{u}''_1$ u.~s.~w.\ zu betrachten, welche bei hinlänglich kleinen Werthen dieser Veränderlichen mit den unter (1.) aufgestellten übereinstimmen, wofern man in den letztern
\begin{alignat*}{8}
  \MF{u}_1 &= \MF{u}'_1 &&+ \MF{u}''_1 &&+ \dotsb &&+ \MF{u}^{(2\mu)}_1 \\[0.5ex]
  \MF{u}_2 &= \MF{u}'_2 &&+ \MF{u}''_2 &&+ \dotsb &&+ \MF{u}^{(2\mu)}_2 \\
  \multispan{8}{\dotfill} \\
  \MF{u}_\varrho &= \MF{u}'_\varrho &&+ \MF{u}''_\varrho &&+ \dotsb &&+ \MF{u}^{(2\mu)}_\varrho
\end{alignat*}
setzt.

Angenommen nun, man habe für die absoluten Werthe der veränderlichen Größen $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ irgend welche Gränzen $\MF{T}_1$, $\MF{T}_2$, $\dotsc,~\MF{T}_\varrho$, die sie nicht überschreiten sollen, festgestellt, so kann man die Zahl $\mu$ so groß annehmen, daß
\[
\MF{T}_1 < 2\mu \MF{U}_1, \quad \MF{T}_2 < 2\mu \MF{U}_2, \quad \dotsc, \quad \MF{T}_\varrho < 2\mu \MF{U}_\varrho.
\]
Dann darf man
\begin{alignat*}{10}
  \MF{u}'_1 &= \MF{u}''_1 &&= \dotsb &&= \MF{u}^{(2\mu)}_1
           &&= \frac{\MF{u}_1}{2\mu}\;, \\[1ex]
  \MF{u}'_2 &= \MF{u}''_2 &&= \dotsb &&= \MF{u}^{(2\mu)}_2
           &&= \frac{\MF{u}_2}{2\mu}\;, \\
  \multispan{10}{\dotfill} \\
  \MF{u}'_\varrho &= \MF{u}''_\varrho &&= \dotsb &&= \MF{u}^{(2\mu)}_\varrho
           &&= \frac{\MF{u}_\varrho}{2\mu}
\end{alignat*}
setzen, und es werden, wenn man die Functionen von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, in \Pg{309} welche dadurch die Ausdrücke auf der rechten Seite der Gleichungen~(25.) des vorhergehenden §. sich verwandeln, mit
\[
\varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_1 \quad
\varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2 \quad
\dots \quad
\varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho+1},
\]
oder auch kürzer mit
\[
\varphi(\MF{u}_1, \dotsc)_1 \quad
\varphi(\MF{u}_1, \dotsc)_2 \quad
\dots \quad
\varphi(\MF{u}_1, \dotsc)_{2\varrho+1},
\]
bezeichnet, dieselben die Gestalt
\[
\tag{2.}
\left\{\begin{alignedat}{4}
  & \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
  &&= \frac{\MF{u}_\fraka + \frakU_3^{(\fraka)} + \dots +
            \frakU_{2\frakm-1}^{(\fraka)} + \dotsb}
      {1 + \frakU_2^{(0)} + \dots + \frakU_{2\frakm}^{(0)} + \dotsb}
  \\[1ex]
  & \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\varrho + \fraka}
  &&= \frac{1 + \frakU_2^{(\varrho + \fraka)} + \dots +
            \frakU_{2\frakm}^{(\varrho + \fraka)} + \dotsb}
      {1 + \frakU_2^{(0)} + \dots + \frakU_{2\frakm}^{(0)} + \dotsb}
  \\[1ex]
  & \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho + 1}
  &&= \frac{1 + \frakU_2^{(2\varrho + 1)} + \dots +
            \frakU_{2\frakm}^{(2\varrho + 1)} + \dotsb}
      {1 + \frakU_2^{(0)} + \dots + \frakU_{2\frakm}^{(0)} + \dotsb}
\end{alignedat}\right.
\]
haben, in welchen Formeln $\frakU_\frakm^{(\frakr)}$ eine ganze homogene Function $\frakm$ten Grades von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ bedeutet, und die unendlichen Reihen, welche den Nenner und die Zähler bilden, für alle Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, die ihrem absoluten Betrage nach die Gränzen $\MF{T}_1$, $\MF{T}_2$, $\dotsc,~\MF{T}_\varrho$ nicht überschreiten, unbedingt convergent sind. Für hinlänglich kleine Werthe der genannten Veränderlichen lassen sich $\varphi(\MF{u}_1, \dotsc)_1$, $\varphi(\MF{u}_1, \dotsc)_2,$ u.~s.~w.\ nach ganzen positiven Potenzen derselben in convergirende Reihen entwickeln, welche mit den entsprechenden unter (1.) aufgestellten übereinstimmen.

Durch Auflösung der Gleichung
\[
\varphi(x) = 0,
\]
wo
\[
\tag{3.}
\varphi(x) = \MF{P}(x) - {\sum} \left\{
    \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)} \centerdot
    \frac{\MF{P}(x)}{x-a_\fraka} \varphi^2
    (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka \right\}
\]
ist, und man
\[
\tag{4.}
\left\{\begin{aligned}
  \sqrt{
    \frac{\varphi(a_\fraka)}{\ -\MF{Q}(a_\fraka)\ } }
    &= \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
  \\
  \sqrt{
    \frac{\varphi(a_{\varrho + \fraka})}{\,\MF{P}(a_{\varrho + \fraka})\ } }
    &= \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\varrho + \fraka}
  \\
  \sqrt{
    \frac{\varphi(a_{2\varrho + 1})}{\MF{P}(a_{2\varrho + 1})} }
    &= \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho + 1}
\end{aligned}\right.
\]
hat, ergeben sich sodann $\varrho$ Größen $x_1$, $x_2$, $\dotsc,~x_\varrho$, welche den Differential-Gleichungen \Pg{310}
\[
\tag{5.}
\left\{\begin{aligned}
  d\MF{u}_1 &= {\sum \frac{1}{2}}\,
    \frac{\MF{P}(x_\fraka)}{x_\fraka-a_1} \centerdot
    \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka)} }
  \\[1ex]
  d\MF{u}_2 &= {\sum \frac{1}{2}}\,
    \frac{\MF{P}(x_\fraka)}{x_\fraka-a_2} \centerdot
    \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka)} }
  \\[1ex]
  \multispan{2}{\dotfill}
  \\[1ex]
  d\MF{u}_\varrho &= {\sum \frac{1}{2}}\,
    \frac{\MF{P}(x_\fraka)}{x_\fraka-a_\varrho} \centerdot
    \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka)} }
\end{aligned}\right.
\]
genügen, und zugleich die Werthe $a_1$, $a_2$, $\dotsc,~a_\varrho$ annehmen, wenn $\MF{u}_1$, $\MF{u}_2$, $\dotsc$, $\MF{u}_\varrho$ sämmtlich verschwinden. Die Werthe, welche die Wurzelgrößen in diesen Gleichungen haben müssen, erhält man ohne Zweideutigkeit, indem man mit
\[
\MF{M}(x, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho), \quad \MF{N}(x, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
\]
die Functionen bezeichnet, in welche die Ausdrücke (26, \Go{\Here-s-3}{§.~3}) durch die angegebene Substitution übergehen, durch die Formel
\[
\tag{6.}
\frac{\sqrt{ \MF{R}(x_\fraka)} }{\MF{Q}(x_\fraka)} =
    \frac{\MF{N}(x_\fraka, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)}
         {\MF{M}(x_\fraka, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)}
    \quad (\fraka = 1, 2, \dotsc, \varrho).
\]

Hierzu ist jetzt noch eine wesentliche Bemerkung zu machen. Der Nenner und die Zähler in den Ausdrücken von
\[
\varphi(\MF{u}_1, \dotsc)_1 \quad \varphi(\MF{u}_1, \dotsc)_2 \quad \text{u.~s.~w.}
\]
hängen, außer von $\MF{u}_1$, $\MF{u}_2$, \dots{}  noch von der Zahl $\mu$ ab. Gleichwohl läßt sich nachweisen, daß die Werthe dieser Functionen selbst stäts dieselben bleiben, welchen Werth man auch dieser Zahl geben möge, wenn derselbe nur groß genug genommen wird, um die in den in Rede stehenden Ausdrücken vorkommenden Reihen convergent zu machen.

Wenn nämlich $\MF{F}(\MF{u}_1, \MF{u}_2, \dotsc)$, $\MF{G}(\MF{u}_1, \MF{u}_2, \dotsc)$, $\MF{F}'(\MF{u}_1, \MF{u}_2, \dotsc)$, $\MF{G}'(\MF{u}_1, \MF{u}_2, \dotsc)$ eindeutige Functionen mehrerer Veränderlichen $\MF{u}_1$, $\MF{u}_2$, $\dotsc$ sind, die sich nach ganzen positiven Potenzen derselben in Reihen entwickeln lassen, und es gilt die Gleichung
\[
\frac{\MF{F}(\MF{u}_1, \MF{u}_2, \dotsc)}{\MF{G}(\MF{u}_1, \MF{u}_2, \dotsc)} =
\frac{\MF{F}'(\MF{u}_1, \MF{u}_2, \dotsc)}{\MF{G}'(\MF{u}_1, \MF{u}_2, \dotsc)}
\]
für alle Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc$, die ihrem absoluten Betrage nach kleiner als gewisse Größen sind; so muß sie überhaupt für alle Werthe der genannten Veränderlichen bestehen, bei denen die Reihen für $\MF{F}$, $\MF{G}$, $\MF{F}'$, $\MF{G}'$ sämmtlich convergiren. Denn es folgt aus ihr
\[
\MF{F}\MF{G}' = \MF{G}\MF{F}',
\]
\Pg{311} und wenn diese Gleichung für beliebige unendlich kleine Werthe von  $\MF{u}_1$, $\MF{u}_2$, \dots{} richtig sein soll, so müssen die Reihen, in welche $\MF{F}\MF{G}'$ und $\MF{G}\MF{F}'$ nach ganzen positiven Potenzen dieser Größen entwickelbar sind, in den gleichstelligen Coefficienten übereinstimmen, woraus denn folgt, daß sie, und mit ihr auch die ursprüngliche
\[
\frac{\MF{F}}{\MF{G}} = \frac{\MF{F}'}{\MF{G}'}
\]
gilt, sobald nur $\MF{u}_1$, $\MF{u}_2$, \dots{} solche Werthe haben, daß die Entwicklungen von $\MF{F}$, $\MF{G}$, $\MF{F}'$, $\MF{G}'$ sämmtlich convergent sind.

Bezeichnet man nun die Reihen, welche in dem Ausdrucke irgend einer der Functionen $\varphi(\MF{u}_1,\dotsc)_1$, $\varphi(\MF{u}_1,\dotsc)_2$ u.~s.~w., bei einem bestimmten Werthe von $\mu$, den Zähler und den Nenner bilden, mit $\MF{F}$, $\MF{G}$, sowie mit $\MF{F}'$, $\MF{G}'$ dieselben Reihen für irgend einen andern Werth von $\mu$, so stimmen, nach dem oben Bemerkten, die Reihen, in welche die Brüche
\[
\frac{\MF{F}}{\MF{G}}\;, \quad \frac{\MF{F}'}{\MF{G}'}
\]
bei hinlänglich kleinen Werthen von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ entwickelt werden können, vollständig überein, und es besteht daher die Gleichung
\[
\frac{\MF{F}}{\MF{G}} = \frac{\MF{F}'}{\MF{G}'}
\]
jedenfalls für alle Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, deren absoluten Beträge kleiner als gewisse Größen sind, und somit, nach dem so eben Bewiesenen, überhaupt für diejenigen Werthe dieser Veränderlichen, bei denen die Reihen $\MF{F}$, $\MF{G}$, $\MF{F}'$, $\MF{G}'$ alle vier convergiren -- wodurch die Richtigkeit des Behaupteten dargethan ist.

In ähnlicher Weise läßt sich ferner zeigen, daß man nach Bestimmung von $x_1$, $x_2$, $\dotsc,~x_\varrho$ auch für die Wurzelgrößen $\sqrt{\MF{R}(x_1)}$, $\sqrt{\MF{R}(x_2)}$, $\dotsc,~\sqrtRx$ vermittelst der Formel (6.) stäts dieselben Werthe erhalte, welche Zahl $\mu$ man auch bei Bildung der Functionen $\MF{M}$, $\MF{N}$ anwenden möge. Es ist aber bemerkenswerth, daß man aus der Function $\varphi(x)$ eine andere vom $(\varrho-1)$ten Grade und mit Coefficienten von demselben \Example{5}analytischen Charakter wie die von $\varphi(x)$ selbst ableiten kann, welche jene Wurzelgrößen liefert, wenn man $x=x_1$, $x_2$, $\dotsc,~x_\varrho$ setzt.

Es werde $\dfrac{\partial\varphi(x)}{\partial x} = \varphi'(x)$ gesetzt, und nachdem man die Gleichung
\[
d\MF{u}_\frakb = {\sum\limits_\frakc\frac{1}{2}}\,
  \frac{\MF{P}(x_\frakc)}{x_\frakc-a_\frakb} \centerdot
  \frac{dx_\frakc}{\sqrt{\MF{R}(x_\frakc)}}
\]
\Pg{312} mit
\[
\frac{\varphi(a_\frakb)}{(x_\fraka - a_\frakb) \MF{P}'(a_\frakb)}
\]
multiplicirt, auf beiden Seiten in Beziehung auf $\frakb$ summirt. Dies giebt
\[
  {\sum\limits_\frakb}
  \frac{ \varphi(a_\frakb) }{ \MF{P}'(a_{\frakb}) } \centerdot
  \frac{ d\MF{u}_\frakb }{ x_\fraka - a_\frakb }
= {\sum\limits_{\frakb,\frakc} \frac{1}{2}}\,
  \frac{ \varphi(a_\frakb) \MF{P}(x_\frakc) }
       { (x_\fraka - a_\frakb)
         (x_\frakc - a_\frakb) \MF{P}'(a_\frakb) }
  \centerdot \frac{ dx_\frakc }{ \sqrt{\MF{R}(x_\frakc)} }.
\]
Nun ist aber
\[
  \frac{\varphi(x)}{ (x_\fraka - x) \MF{P}(x) }
= {\sum\limits_\frakb}
  \frac{ \varphi(a_\frakb) }
       { (x_\fraka - a_\frakb)
         (x        - a_\frakb) \MF{P}'(a_\frakb)}\;,
\]
und daher, wenn man $x = x_\frakc$ setzt,
\begin{align*}
  {\sum\limits_\frakb}
  \frac{ \varphi(a_\frakb) }
       { (x_\frakc - a_\frakb)
         (x_\fraka - a_\frakb) \MF{P}'(a_\frakb) } &= 0,
\quad\text{wofern } \frakc \gtrless \fraka
\\
\text{und }
  {\sum\limits_\frakb}
  \frac{ \varphi(a_\frakb) }
       { (x_\fraka - a_\frakb)
         (x_\fraka - a_\frakb) \MF{P}'(a_\frakb) }
&= -\frac{ \varphi'(x_\fraka) }{ \MF{P}(x_\fraka) }.
\end{align*}
Hiernach reducirt sich die rechte Seite der vorhergehenden Differential"=Gleichung auf
\[
-\frac{1}{2}\, \frac{\varphi'(x_\fraka)\, dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}},
\]
und man erhält
\[
  \varphi'(x_\fraka)\, dx_\fraka
= -2 {\sum\limits_\frakb}
  \frac{\varphi(a_\frakb) \sqrt{\MF{R}(x_\fraka)}}
       {(x_\fraka - a_\frakb) \MF{P}'(a_\frakb)}\, d\MF{u}_\frakb.
\]
Hieraus folgt
\begin{align*}
  \varphi'(x_\fraka)
  \frac{ \partial x_\fraka }{ \partial \MF{u}_\frakb }
&= -\frac{ 2\varphi(a_\frakb) \sqrt{\MF{R}(x_\fraka)} }
         { (x_\fraka - a_\frakb) \MF{P}'(a_\frakb) }\;,
\\[1ex]
-\sum_\frakb \varphi'(x_\fraka)\frac{\partial x_\fraka }{\partial\MF{u}_\frakb}
&= 2\sqrt{\MF{R}(x_\fraka)} \centerdot
   \sum_\frakb \frac{\varphi(a_\frakb)}
                    {(x_\fraka - a_\frakb) \MF{P}'(a_\frakb)}.
\end{align*}
Aber
\[
\frac{\varphi(x)}{\MF{P}(x)}
  = 1 + \sum_\frakb \frac{\varphi(a_\frakb)}{(x-a_\frakb)\MF{P}'(a_\frakb)}\;,
\]
und daher für $x = x_\fraka$
\[
\sum_\frakb\frac{\varphi(a_\frakb)}{(x_\fraka - a_\frakb)\MF{P}'(a_\frakb)}
  = -1.
\]
Folglich
\[
\sum_\frakb\varphi'(x_\fraka)\frac{\partial x_\fraka}{\partial\MF{u}_\frakb}
  = 2\sqrt{\MF{R}(x_\fraka)}.
\]
Nun ist, nach dem Vorhergehenden, $\varphi(x)$ eine eindeutige Function von $x$ und $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, und man hat, weil $\varphi(x_\fraka)=0$ ist,
\[
  \varphi'(x_\fraka)
  \frac{\partial x_\fraka}{\partial \MF{u}_\frakb}
= -\biggl( \frac{\partial \varphi(x)}
               {\partial \MF{u}_\frakb} \biggr)_{x=x_\fraka}.
\]
\Pg{313} Somit giebt die vorhergehende Gleichung, wenn man
\[
\tag{7.}
\frac{1}{2}\, \biggl(
   \frac{\partial\varphi(x)}{\partial\MF{u}_1}
 + \frac{\partial\varphi(x)}{\partial\MF{u}_2} + \cdots
 + \frac{\partial\varphi(x)}{\partial\MF{u}_{\varrho}}
 \biggr) = \psi (x)
\]
setzt, wo dann $\psi(x)$ eine ganze Function $(\varrho-1)$ten Grades von $x$ ist, deren Coefficienten gleich denen von $\varphi(x)$ eindeutige Functionen der Größen $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ sind,
\[
\tag{8.}
\sqrt{\MF{R}(x_{\fraka})}
  = -\psi(x_\fraka)\quad (\fraka = 1, 2, \dotsc, \varrho).
\]
Da nun die Werthe der Coefficienten von $\varphi(x)$, die aus den Functionen $\varphi(\MF{u}_1, \dotsc)_1$, $\dotsc,~\varphi(\MF{u}_1, \dotsc)_\varrho$ zusammengesetzt werden, von $\mu$ unabhängig sind, so gilt dasselbe auch hinsichtlich der Coefficienten von $\varphi(x)\Sic{43}$. Und so ist erwiesen, daß die Werthe der Größen
\[
x_1, x_2, \dotsc, x_{\varrho},\
\sqrt{\MF{R}(x_1)}, \sqrt{\MF{R}(x_2)}, \dotsc, \sqrtRx,
\]
wenn man dieselben vermittelst der im Vorhergehenden entwickelten Formeln berechnet, nur von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, in keinerlei Weise aber von der dabei gebrauchten Zahl $\mu$ abhangen.

Die Functionen $\varphi (\MF{u}_1, \dotsc)_1$, $\varphi (\MF{u}_1, \dotsc)_2$, u.~s.~w., auf welche, der vorstehenden Darstellung nach, das \Auth{Abel}'sche Theorem fast mit Nothwendigkeit führt, können durch die Formeln~(2.) für \textit{alle} Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ als vollständig definirt betrachtet werden, indem man, wie auch die letztern angenommen werden mögen, stäts $\mu$ so groß wählen kann, daß die in den Ausdrücken jener Functionen vorkommenden unendlichen Reihen convergiren. Für $\varrho = 1$ gehen sie, wenn
\[
\sqrt{(a_3 - a_1)\MF{A}_0}\centerdot \MF{u}_1 = \MF{u}
\]
gesetzt wird, in die \textit{elliptischen}
\[
  \sin\am\MF{u} \qquad \cos\am\MF{u} \qquad \varDelta\am\MF{u}
\]
über. Aus diesem Grunde mögen sie vorzugsweise "`\Defn{hyperelliptische oder Abel'\-sche Functionen der Argumente} $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$'' genannt werden. Ferner sollen, der letztern Benennung entsprechend, für dieselben von nun an die Bezeichnungen
\[
  \al(\MF{u}_1, \,\MF{u}_2, \dotsc, \,\MF{u}_{\varrho})_1 \quad
  \al(\MF{u}_1, \,\MF{u}_2, \dotsc, \,\MF{u}_{\varrho})_2 \quad  \dotsm \quad
  \al(\MF{u}_1, \,\MF{u}_2, \dotsc, \,\MF{u}_{\varrho})_{2\varrho + 1},
\]
oder auch kürzer
\[
\al(\MF{u}_1, \dotsc)_1 \quad \al (\MF{u}_1, \dotsc)_2 \quad  \dotsm \quad \al (\MF{u}_1, \dotsc)_{2\varrho + 1}
\]
gebraucht werden.\footnote{Die Form, welche ich in der vorliegenden Abhandlung den \Auth{Abel}'schen Functionen gegeben habe, stimmt nicht ganz mit derjenigen überein, in welcher sie der frühern\Sic{44}, im 47sten Bande des \textit{Crelle}'schen Journals abgedruckten, aufgestellt sind. Die letztere dürfte, an sich betrachtet, einige Vorzüge haben; ich habe sie aber geändert, um den nicht unwesentlichen Vortheil zu erreichen, daß jede \Auth{Abel}'sche Function für $\varrho = 1$ geradezu in eine der elliptischen von der gebräuchlichen Form übergehe -- was bei den dortigen $\al(\MF{u}_1, \dotsc)_0$, $\al(\MF{u}_1, \dotsc)_1$, u.~s.~w.\ nicht der Fall ist, indem diese vielmehr für $\varrho=1$ mit den von \Auth{Abel} in dessen erster Abhandlung über die elliptischen Transcendenten gebrauchten Formen überein kommen -- und auf diese Weise die Vergleichung jedes gefundenen Resultats mit einem aus der Theorie der elliptischen Functionen bekannten erleichtert werde.}

\Pg{314} Durch die bisherigen Entwicklungen ist jetzt das in der Einleitung ausgesprochene, die Form des Abhängigkeitsverhältnisses, welches zwischen den Größen $x_1$, $x_2$, $\dotsc,~x_\varrho$ und  $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ durch die daselbst aufgestellten Differential-Gleichungen begründet ist, betreffende Theorem strenge erwiesen. Dasselbe möge, in noch bestimmterer Weise gefaßt, hier wiederholt und mit einer übersichtlichen Zusammenstellung der wichtigsten Formeln verbunden werden.

\textit{Es sei}
\[
\tag{I.}
\left\{\begin{aligned}
\MF{R}(x)
  &= \MF{A}_0 (x - a_1)(x - a_2) \dotsm (x - a_{2\varrho + 1}), \\[0.5ex]
\MF{P}(x)
  &= (x - a_1)(x - a_2) \dotsm (x - a_{\varrho}),
      \quad \frac{\partial \MF{P}(x)}{\partial x} = \MF{P}'(x), \\[0.5ex]
\MF{Q}(x)
  &= \MF{A}_0 (x - a_{\varrho + 1})(x - a_{\varrho + 2})
      \dotsm (x - a_{2\varrho + 1}),
\end{aligned}\right.
\]
\textit{so lassen sich die Größen $x_1$, $x_2$, $\dotsc,~x_\varrho$, welche die Differential-Gleichungen}
\[
\tag{II.}
\left\{\begin{aligned}
d\MF{u}_1
  &= \sum \frac{1}{2}\, \frac{\MF{P}(x_{\fraka})}{x_{\fraka} - a_1}
    \centerdot \frac{dx_{\fraka}}{\sqrt{ \MF{R} (x_{\fraka})}} \\[1ex]
d\MF{u}_2
  &= \sum \frac{1}{2}\, \frac{\MF{P}(x_{\fraka})}{x_{\fraka} - a_2}
    \centerdot \frac{dx_{\fraka}}{\sqrt{ \MF{R} (x_{\fraka})}} \\[1ex]
\multispan{2}{\dotfill} \\[1ex]
d\MF{u}_{\varrho}
  &= \sum \frac{1}{2}\, \frac{\MF{P}(x_{\fraka})}{x_{\fraka} - a_{\varrho}}
    \centerdot \frac{dx_{\fraka}}{\sqrt{ \MF{R} (x_{\fraka})}}
\end{aligned}\right.
\]
\textit{befriedigen, und zugleich die Werthe $a_1$, $a_2$, $\dotsc,~a_\varrho$ annehmen, wenn $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ sämmtlich verschwinden, als die Wurzeln einer Gleichung $\varrho$ten Grades betrachten, welcher man die Form}
\[
\tag{III.}
\sum \Biggl\{ \frac{\MF{Q}(a_{\fraka})}{\MF{P}'(a_{\fraka})}
  \centerdot \frac{\al^2(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka}
                  {x - a_\fraka} \Biggr\} = 1
\]
\textit{geben kann. In dieser bedeuten}
\[
\al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_1 \quad
\al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_2 \quad \dots \quad
\al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{\varrho}
\]
\Pg{315} \textit{eindeutige Functionen der unbeschränkt veränderlichen Argumente $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, welche für alle innerhalb irgend eines endlichen Bereichs liegenden Werthe dieser Größen in der Form}
\[
\tag{IV.}
\left\{\begin{aligned}
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_1
  &= \frac{\MF{u}_1
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_3 ^{(1)}
     + \dotsb
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{2\frakm-1}^{(1)}
     + \dotsb {}}
  {1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_2 ^{(0)}
     + \dotsb
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{2\frakm}^{(0)}
     + \dotsb {}}, \\[1ex]
\multispan{2}{\dotfill}\\[1ex]
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{\varrho}
  &= \frac{\MF{u}_\varrho
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_3 ^{(\varrho)}
     + \dotsb
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{2\frakm-1}^{(\varrho)}
     + \dotsb {}}
  {1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_2 ^{(0)}
     + \dotsb
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{2\frakm}^{(0)}
     + \dotsb {}},
\end{aligned}\right.
\]
\textit{wo durch $(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\frakm}^{(\frakr)}$ eine homogene ganze Function $\frakm$ten Grades bezeichnet wird, dargestellt werden können}.

\textit{Setzt man ferner}
\[
\tag{V.}
(x-x_1)(x-x_2) \dotsm (x-x_{\varrho}) = \varphi(x),
\]
\textit{wo denn}
\[
\tag{VI.}
\varphi(x) = \MF{P}(x) - \sum \Biggl\{
    \frac{\MF{Q} (a_{\fraka})}
         {\MF{P}'(a_{\fraka})}
    \centerdot \frac{\MF{P}(x)}
                    {x - a_\fraka}
    \al^2(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
  \Biggr\}
\]
\textit{und}
\[
\tag{VII.}
\sqrt{\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}}
  = \sqrt{\frac{(a_\fraka - x_1)(a_\fraka - x_2) \dotsm (x_\fraka - x_\varrho)\Sic{45}}
    {-\MF{A}_0(a_\fraka - a_{\varrho+1}) \dotsm (a_\fraka - a_{2\varrho+1})}}
  = \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
\]
\textit{ist, und}
\[
\tag{VIII.}
\sum \frac{1}{2}\, \frac{\partial\varphi(x)}{\partial\MF{u}_\fraka} = \psi(x),
\]
\textit{oder, indem man}
\[
\tag{IX.}
  \frac{\partial\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka}
       {\partial\MF{u}_1} + \dotsb
+ \frac{\partial\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka}
       {\partial\MF{u}_\varrho}
  \quad\text{\textit{mit}}\quad
  \overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
\]
\textit{bezeichnet,}
\[
\tag{X.}
\psi (x) = \sum \Biggl\{
  \frac{-\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
  \centerdot \frac{\MF{P}(x)}{x - a_\fraka}
          \al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka\,
\overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
\Biggr\},
\]
\textit{so giebt die Formel}
\[
\tag{XI.} \sqrt{\MF{R}(x_\fraka)} = -\psi(x_\fraka)
\]
\textit{nach Bestimmung von $x_1$, $x_2$, $\dotsc,~x_\varrho$ diejenigen Werthe der Wurzelgrößen $\sqrt{\MF{R}(x_1)}$, $\sqrt{\MF{R}(x_2)}$, $\dotsc$, $\sqrtRx$, welche diesen in den obigen Differential-Gleichungen {\upshape(II.)} beigelegt werden müssen. Weiter hat man} \Pg{316}
\[
\tag{XII.}
\left\{
\begin{aligned}
\sqrt{\frac{\varphi(a_{\varrho + \fraka})}{\MF{P}(a_{\varrho + \fraka})}}
&= \sqrt{\frac{(a_{\varrho + \fraka} - x_1)
               (a_{\varrho + \fraka} - x_2) \dotsm
               (a_{\varrho + \fraka} - x_\varrho)}
              {(a_{\varrho + \fraka} - a_1)
               (a_{\varrho + \fraka} - a_2) \dotsm
               (a_{\varrho + \fraka} - a_\varrho)}} \\
&\quad
  = \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\varrho + \fraka}, \\[1ex]
\sqrt{\frac{\varphi(a_{2\varrho + 1})}{\MF{P}(a_{2\varrho + 1})}}
&= \sqrt{\frac{(a_{2\varrho + 1} - x_1)
               (a_{2\varrho + 1} - x_2) \dotsm
               (a_{2\varrho + 1} - x_\varrho)}
              {(a_{2\varrho + 1} - a_1)
               (a_{2\varrho + 1} - a_2) \dotsm
               (a_{2\varrho + 1} - a_\varrho)}} \\
&\quad
  = \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho + 1},
\end{aligned}
\right.
\]
\textit{wo $\al(\MF{u}_1, \dotsc)_{\varrho + 1}$, $\dotsc,~\al(\MF{u}_1, \dotsc)_{2\varrho +1}$ Functionen derselben Art wie $\al(\MF{u}_1,\dotsc)_1$ u.~s.~w.\ sind, die sich in der Form}
\[
\tag{XIII.}
\left\{
\begin{gathered}
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\varrho + 1} \\
{} = \frac{1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2^{(\varrho + 1)}
    + \dotsb + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\frakm}^{(\varrho + 1)}
    + \dotsb}
          {1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2^{(0)}
    + \dotsb + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\frakm}^{(0)}
    + \dotsb}, \\[1ex]
\dotfill \\
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho + 1} \\
{} = \frac{1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2^{(2\varrho + 1)}
    + \dotsb + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\frakm}^{(2\varrho + 1)}
    + \dotsb}
          {1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2^{(0)}
    + \dotsb + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\frakm}^{(0)}
    + \dotsb}
\end{gathered}
\right.
\]
\textit{darstellen lassen, wo der Nenner derselbe ist wie in den Ausdrücken~\textup{(IV.)}.} Diesen Formeln füge ich noch die folgenden hinzu.

Bezeichnet man mit $\alpha$ irgend eine der Zahlen $1, 2, \dotsc, 2\varrho+1$, und setzt
\[
\tag{XIV.}
-\MF{Q}(a_\fraka) = l_\fraka, \quad
 \MF{P}(a_{\varrho  + \fraka}) = l_{\varrho + \fraka}, \quad
 \MF{P}(a_{2\varrho  + 1}) = l_{2\varrho +1},
\]
\[
\tag{XV.}
\frac{\partial\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
     {\partial\MF{u}_1}
  + \dotsb
  + \frac{\partial\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
         {\partial\MF{u}_\varrho}
  = \overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha,
\]
so ist
\[
\tag{XVI.}
\left\{
\begin{aligned}
\varphi (a_\alpha)
&= l_\alpha \al^2(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha, \\
\psi (a_\alpha)
&= l_\alpha \al  (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha \,
  \overline{\al} (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha,
\end{aligned}
\right.
\]
so daß man auch, wenn $\alpha_1$, $\alpha_2$, $\dotsc,~\alpha_\varrho$ \ $\varrho$ verschiedene Werthe von $\alpha$ sind, und
\[
\tag{XVII.}
(x - a_{\alpha_1}) \dotsm (x - a_{\alpha_{\varrho}}) = \MF{R}_1(x)
\]
gesetzt wird,
\[
\tag{XVIII.}
\left\{
\begin{aligned}
\varphi(x)
&= \MF{R}_1(x) + \sum \Biggl\{
    \Underset{\alpha = \alpha_1, \alpha_2, \dotsc, \alpha_\varrho}
             {\frac{l_\alpha}{\MF{R}'_1(a_\alpha)}
                \centerdot \frac{\MF{R}_1(x)}{x - a_\alpha}
                \al^2(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
             \Biggr\}, \\[1ex]
\psi(x)
&= \sum \Biggl\{
    \Underset{\alpha = \alpha_1, \alpha_2, \dotsc, \alpha_\varrho}
             {\frac{l_\alpha}{\MF{R}'_1 (a_\alpha)}
              \centerdot \frac{\MF{R}_1(x)}
                              {x - a_\alpha}
              \al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha\,
    \overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
        \Biggr\},
\end{aligned}
\right.
\]
hat.

\Pg{317} Ferner ist, indem
\[
  \frac{\psi(x)}{\varphi(x)}
= \sum \frac{\psi(x_\fraka)}{(x - x_\fraka)\, \varphi'(x_\fraka)}\;,
  \quad\text{wo}\quad
  \varphi'(x) = \frac{\partial\varphi(x)}{\partial x},
\]
in Folge (X, XVI.)\Sic{46}
\begin{gather*}
\tag{XIX.}
  \frac{\psi(x)}{\varphi(x)}
= \sum \frac{\sqrt{\MF{R}(x_\fraka)}}{(x_\fraka - x)\,\varphi'(x_\fraka)}\;,
\\[1ex]
\tag{XX.}
  \frac{\overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
       {          \al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
= \sum \frac{\sqrt{\MF{R}(x_\fraka)}}
            {(x_\fraka - a_\alpha)\,\varphi'(x_\fraka)}.
\end{gather*}
Nun ist oben bei Herleitung der Gleichung (8.) gefunden worden
\[
  \biggl(\frac{ \partial\varphi(x) }
             { \partial \MF{u}_\frakb} \biggr)_{x=x_\fraka}
= -\varphi'(x_\fraka)
   \frac{ \partial x_\fraka }{ \partial \MF{u}_\frakb }
=  \frac{2\varphi(a_\frakb) \sqrt{\MF{R}(x_\fraka)} }
        { (x_\fraka - a_\frakb) {\MF{P}'}(a_\frakb) }
= -\frac{2\varphi(a_\frakb) \psi(x_\fraka) }
        { (x_\fraka - a_\frakb) {\MF{P}'}(a_\frakb) }.
\]
woraus man schließt, daß für jeden Werth von $x$
\[
\tag{XXI.}
  \frac{1}{2}\, \frac{ \partial\varphi(x) }{ \partial \MF{u}_\frakb }
= \frac{ \psi(a_\frakb)\, \varphi(x) - \varphi(a_\frakb)\, \psi(x) }
       { (x - a_\frakb) \MF{P}'(a_\frakb) }
\]
ist, indem die beiden einander gleichgesetzten Ausdrücke ganze Functionen $(\varrho - 1)$ten Grades von $x$ sind, welche für $\varrho$ Werthe dieser Größe, $x_1$, $x_2$, $\dotsc$, $x_\varrho$, der vorstehenden Formel gemäß übereinstimmen, also identisch sein müssen. Aus dieser Gleichung folgt, wenn man die durch (XIX.) gegebenen Ausdrücke von $\psi(a_\frakb)$ und $\psi(x)$ substituirt
\[
\tag{XXII.}
\frac{1}{2}\, \frac{\partial \varphi(x)}{\partial \MF{u}_\frakb}
= -\frac{ \varphi(a_\frakb)\, \varphi(x) }{ \MF{P}'(a_\frakb) }
   \sum_\fraka \Biggl\{
     \frac{ \sqrt{\MF{R}(x_\fraka)} }
          { (x_\fraka - x) (x_\fraka - a_\frakb)\, \varphi'(x_\fraka) }
   \Biggr\}.
\]
Ferner, wenn man $x = a_\alpha$ setzt,
\begin{multline}
\tag{XXIII.}
\frac{ \partial \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha }
     { \al(\MF{u}_1, \dotsc)_\alpha\Sic{47} \partial \MF{u}_\frakb } \\
= \frac{ -{\MF{Q}}(a_\frakb) }{ \MF{P}'(a_\frakb) }
  \centerdot \frac{ \al (\MF{u}_1, \dotsc)_\alpha
     \overline{\al}(\MF{u}_1, \dotsc)_\frakb
             - \al (\MF{u}_1, \dotsc)_\frakb
     \overline{\al}(\MF{u}_1, \dotsc)_\alpha }{ a_\alpha - a_\frakb },
\end{multline}
vorausgesetzt, daß $\alpha$ von $\frakb$ verschieden sei; oder wenn man, unter der Annahme, daß $\beta \gtrless \alpha$,
\begin{multline}
\tag{XXIV.}
\frac{ \al(\MF{u}_1, \dotsc)_\alpha\, \overline{\al}(\MF{u}_1, \dotsc)_\beta
     - \al(\MF{u}_1, \dotsc)_\beta \, \overline{\al}(\MF{u}_1, \dotsc)_\alpha }
     { a_\alpha - a_\beta } \\
\text{durch }
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\alpha\beta}
\end{multline}
bezeichnet, wo denn, zufolge (XX.)
\[
\tag{XXV.}
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\alpha\beta}
= -\sum \Biggl\{
  \frac{ \al(\MF{u}_1, \dotsc)_\alpha\, \al(\MF{u}_1, \dotsc)_\beta
    \sqrt{\MF{R}(x_\fraka)}}
       { (x_\fraka - a_\alpha)(x_\fraka - a_\beta)\, \varphi'(x_\fraka) }
  \Biggr\}
\]
ist, und man
\[
\tag{XXVI.}
  \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\alpha\beta}
= \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\beta\alpha}
\]
hat: \Pg{318}
\[
\tag{XXVII.}
\Underset{(\frakb \lessgtr \alpha)}{
  \frac{\partial \al(\MF{u}_1,\dotsc)_\alpha} {\partial \MF{u}_\frakb} =
- \frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
  \al (\MF{u}_1,\dotsc)_\frakb \al(\MF{u}_1,\dotsc)_{\alpha\frakb}, }
\]
aus welcher Gleichung, wenn man $\alpha = \fraka$ setzt und auf beiden Seiten mit $\smfrac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)} \al(\MF{u}_1,\dotsc)_\fraka$ multiplicirt, noch
\[
\tag{XXVIII.}
  \frac{ \partial\biggl( \dfrac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka) }
         \al^2(\MF{u}_1,\dotsc)_\fraka \biggr) }
       { \partial \MF{u}_\frakb }
= \frac{ \partial\biggl( \dfrac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb) }
         \al^2(\MF{u}_1,\dotsc)_\frakb\biggr)}
       { \partial \MF{u}_\fraka }
\]
folgt.

Die in dem Vorstehenden eingeführten Functionen
\[
            \al (\MF{u}_1, \dotsc)_\alpha, \quad
  \overline{\al}(\MF{u}_1, \dotsc)_\alpha, \quad
            \al (\MF{u}_1, \dotsc)_{\alpha\beta}
\]
können (nach den Formeln XVI, XX, XXIV) sämmtlich algebraisch durch $x_1$, $x_2$, $\dotsc,~x_\varrho$ ausgedrückt werden; es müssen daher unter ihnen so viele algebraische Relationen bestehen, als Functionen vorhanden sind, weniger $\varrho$. Diese sollen in dem folgenden §. entwickelt und zusammengestellt werden.

\Sect{5}{§.~5.}{Algebraische Relationen unter den \Auth{Abel}'schen Functionen und deren ersten Differential-Coefficienten.}{§ 5 Algebraische Relationen unter den Abel'schen Functionen und deren ersten Differential-Coefficienten}

\indent Es werde der Kürze wegen
\[
\al(\MF{u}_1,\dotsc)_\alpha = \MF{p}_\alpha \quad
\overline{\al}(\MF{u}_1,\dotsc)_\alpha = \pbar_\alpha \quad
\al(\MF{u}_1,\dotsc)_{\alpha\beta} = \MF{p}_{\alpha\beta}
\]
gesetzt; dann gelten folgende Sätze.

\Subsection{I} \textit{Durch je $\varrho$ von den Quadraten der Größen $\MF{p}_\alpha$ können die übrigen linear ausgedrückt werden}.

Aus der Formel (XVIII.) des vorhergehenden §. folgt nämlich, wenn man $x = a_\beta$ setzt, und $\beta$ nicht unter den Zahlen $\alpha_1$, $\alpha_2$, $\dotsc,~\alpha_\varrho$ begriffen ist, mit Berücksichtigung von (XVI.)
\[
\frac{l_\beta}{\MF{R}_1(a_\beta)} \centerdot \MF{p}^2_\beta
= 1 - \sum\Biggl\{
  \Underset{\alpha =\alpha_1, \alpha_2, \dotsc, \alpha_\varrho}
           {\frac{l_\alpha}{\MF{R}'_1(a_\alpha)}
            \centerdot \frac{\MF{p}^2_\alpha}{a_\alpha - a_\beta}}
  \Biggr\}.
\]

\Subsection{II} \textit{Eben so können durch je $\varrho$ von den Größen
\[
\MF{p}^2_\gamma, \quad \MF{p}^2_{1\gamma}, \quad \MF{p}^2_{2\gamma}, \quad \dotsc, \quad \MF{p}^2_{(2\varrho+1)\gamma}
\]
(wo $\MF{p}_{\gamma\gamma}$ fortzulassen ist) die übrigen linear ausgedrückt werden, vermittelst der Formeln} \Pg{319}
\begin{align*}
  \MF{A}_0 \MF{p}^2_\gamma
  &= \frac{\MF{R}'(a_\gamma)}{l_\gamma \MF{R}_1(a_\gamma)}
   - \sum_\alpha \Biggl\{
     \frac{l_\alpha}{\MF{R}'_1(a_\alpha)} \MF{p}^2_{\alpha\gamma}
   \Biggr\},
\\[1ex]
  \frac{(a_\gamma - a_\beta)\, l_\beta}{\MF{R}_1(a_\beta)}
     \MF{p}^2_{\beta\gamma}
  &= \MF{A}_0 \MF{p}^2_\gamma + \sum_\alpha \Biggl\{
     \frac{a_\gamma - a_\alpha}{a_\beta - a_\alpha}
     \centerdot \frac{l_\alpha}{\MF{R}'_1(a_\alpha)}
     \MF{p}^2_{\alpha\gamma}
   \Biggr\}
\\
  &= \frac{\MF{R}'(a_\gamma)}{l_\gamma \MF{R}_1(a_\gamma)}
   + \sum_\alpha \Biggl\{
     \frac{a_\gamma - a_\beta}{a_\beta - a_\alpha}
     \centerdot \frac{l_\alpha}{\MF{R}'_1(a_\alpha)}
     \MF{p}^2_{\alpha\gamma}
   \Biggr\},
\end{align*}
\textit{in denen sich das Summenzeichen auf dieselben Werthe von $\alpha$ bezieht wie in (I.), und $\gamma$ sowohl als $\beta$ nicht unter diesen begriffen sein darf.}

In Folge der Gleichung
\[
\psi(x_\fraka) = -\sqrt{ \MF{R}(x_\fraka)} \quad (\fraka=1, 2, \dotsc, \varrho)
\]
wird die Function $\MF{R}(x)-\psi^2(x)$ für $x=x_1$, $x_2$, $\dotsc,~x_\varrho$ gleich Null, und ist daher durch $\varphi(x)$ theilbar. Setzt man nun
\[
\psi_\gamma(x)
  = \frac{\pbar_\gamma\, \varphi(x)
          - \MF{p}_\gamma\, \psi(x)}{x - a_\gamma},
\]
so wird der Zähler dieses Ausdruckes für $x=a_\gamma$ (zufolge der Formel XVI. des vorhergehenden §.) gleich Null, und es ist somit $\psi_\gamma(x)$ eine ganze Function $(\varrho-1)$ten Grades. Dann hat man
\begin{gather*}
  \MF{p}^2_\gamma \MF{R}(x) - (x-a_\gamma)^2 \psi^2_\gamma(x)
\\
  {} = \MF{p}^2_\gamma \bigl(\MF{R}(x) - \psi^2(x)\bigr)
  + \pbar_\gamma \varphi(x)\,
    \bigl(2\MF{p}_\gamma \psi(x) - \pbar_\gamma \varphi(x) \bigr),
\end{gather*}
und es ist also der Ausdruck auf der linken Seite dieser Gleichung ebenfalls durch $\varphi(x)$ theilbar, wie auch durch $x-a_\gamma$, so daß man setzen kann
\[
\MF{p}^2_\gamma\frac{\MF{R}(x)}{x-a_\gamma} - (x-a_\gamma)\, \psi^2_\gamma(x)
  = \varphi(x)\, \varphi_\gamma(x),
\]
und dann $\varphi_\gamma(x)$ eine ganze Function $\varrho$ten Grades bedeutet. Nimmt man nun $x=a_\alpha$, $\alpha\gtrless\gamma$ vorausgesetzt, so ergiebt sich (zufolge Formel XVI. d.~v.\ §.)
\[
\varphi_\gamma(a_\alpha)
  = (a_\gamma - a_\alpha)\, l_\alpha \MF{p}^2_{\alpha\gamma},
\]
indem
\[
\psi_\gamma(a_\alpha) = l_\alpha \MF{p}_\alpha \MF{p}_{\alpha\gamma}
\]
ist. Ferner erhält man für $x=a_\gamma$
\[
\varphi_\gamma(a_\gamma) = \frac{\MF{R}'(a_\gamma)}{l_\gamma}.
\]
Bemerkt man nun noch, daß der Coefficient des höchsten Gliedes von $\varphi_\gamma(x)$ gleich $\MF{A}_0 \MF{p}^2_\gamma$ ist, und man daher \Pg{320}
\begin{align*}
   \frac{\varphi_\gamma(x)}{\MF{R}_1(x)}
&= \MF{A}_0 \MF{p}^2_\gamma
 + \sum_\alpha
   \frac{\varphi_\gamma(a_\alpha)}{(x-a_\alpha)\,{\MF{R}'}_1(a_\alpha)}
\\
&= \MF{A}_0 \MF{p}^2_\gamma
 + \sum_\alpha
   \frac{a_\gamma - a_\alpha}{x - a_\alpha}
   \centerdot \frac{l_\alpha}{{\MF{R}'}_1(a_\alpha)} \MF{p}_{\alpha\gamma}\Sic{48}
\end{align*}
hat, so ergeben sich die zu beweisenden Relationen, indem man $x = a_\gamma$ und $x = a_\beta$ setzt.

\Subsection{III} \textit{Aehnliche Relationen finden Statt unter den in der Reihe
\[
\MF{p}_1\MF{p}_{1\gamma},\quad
\MF{p}_2\MF{p}_{2\gamma},\quad \dotsc,\quad
\MF{p}_{2\varrho+1}\MF{p}_{(2\varrho+1)\gamma}
\]
enthaltenen Producten.}

Setzt man nämlich in der Gleichung
\[
  \frac{\psi_\gamma(x)}{\MF{R}_1(x)}
= \sum_\alpha \frac{\psi_\gamma(a_\alpha)}{(x-a_\alpha)\MF{R}'_1(a_\alpha)}
= \sum_\alpha \frac{ l_\alpha \MF{p}_\alpha \MF{p}_{\alpha\gamma} }
                   { (x - a_\alpha) \MF{R}'_1(a_\alpha) }
\]
$x = a_\beta$, so ergiebt sich
\[
\frac{l_\gamma\Sic{49}}{\MF{R}_1(a_\beta)} \MF{p}_\beta  \MF{p}_{\beta\gamma}
  = \sum_\alpha    \frac{ l_\alpha \MF{p}_\alpha \MF{p}_{\alpha\gamma} }
                        { (a_\beta - a_\alpha) \MF{R}'_1(a_\alpha) }\;,
\]
wo hinsichtlich der Zahlen $\alpha$, $\beta$, $\gamma$ dasselbe gilt wie bei der vorhergehenden Nr.

\Subsection{IV} \textit{Unter je sechs Functionen $\MF{p}_\alpha$, $\MF{p}_\beta$, $\MF{p}_\gamma$, $\MF{p}_{\beta\gamma}$, $\MF{p}_{\gamma\alpha}$, $\MF{p}_{\alpha\beta}$, wo $\alpha$, $\beta$, $\gamma$ verschiedene Werthe haben müssen, findet die Relation
\[
  (a_\beta  - a_\gamma)\MF{p}_\alpha \MF{p}_{\beta\gamma}
+ (a_\gamma - a_\alpha)\MF{p}_\beta  \MF{p}_{\gamma\alpha}
+ (a_\alpha - a_\beta )\MF{p}_\gamma \MF{p}_{\alpha\beta} = 0,
\]
oder
\[
\MF{p}_{\alpha\beta}
  = \frac{ (a_\gamma - a_\beta) \MF{p}_\alpha \MF{p}_{\beta\gamma}
         - (a_\gamma - a_\alpha)\MF{p}_\beta  \MF{p}_{\alpha\gamma} }
         { (a_\alpha - a_\beta) \MF{p}_\gamma }
\]
Statt}.

Denn es ist (vermöge Formel XXIV. des v.~§.)
\begin{align*}
   \frac{(a_\alpha - a_\beta) \MF{p}_{\alpha\beta}}{\MF{p}_\alpha\MF{p}_\beta}
&= \frac{ \pbar_\beta  }{ \MF{p}_\beta  }
 - \frac{ \pbar_\alpha }{ \MF{p}_\alpha }\;,
\\
   \frac{(a_\beta  - a_\gamma)\MF{p}_{\beta\gamma}}{\MF{p}_\beta \MF{p}_\gamma}
&= \frac{ \pbar_\gamma }{ \MF{p}_\gamma }
 - \frac{ \pbar_\beta  }{ \MF{p}_\beta  }\;,
\\
  \frac{(a_\gamma - a_\alpha)\MF{p}_{\gamma\alpha}}{\MF{p}_\gamma\MF{p}_\alpha}
&= \frac{ \pbar_\alpha }{ \MF{p}_\alpha }
 - \frac{ \pbar_\gamma }{ \MF{p}_\gamma }
\end{align*}
aus welchen Gleichungen, wenn man sie durch Addition verbindet, die aufgestellte Relation sofort folgt.

\Subsection{V} \textit{Endlich ergeben sich noch folgende Gleichungen, in denen
\[
\fraka' \quad\text{irgend eine der Zahlen}\quad
    \varrho+1, \varrho+2, \dotsc, 2\varrho+1
\]
\Pg{321} bedeuten soll},
\begin{align*}
\pbar_\fraka
&= \sum_\frakb \frac{ \partial\MF{p}_\fraka }{ \partial\MF{u}_\frakb }
 = (a_{\fraka'} - a_\fraka) \MF{p}_{\fraka'} \MF{p}_{\fraka\fraka'}
   + {\sum_\frakb}' \Biggl\{
     \Underset{(\frakb \gtrless \fraka)}
       {\frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
       \centerdot \frac{a_\fraka - a_\frakb}{a_\frakb - a_{\fraka'}}
       \MF{p}_\frakb \MF{p}_{\fraka\frakb}
       }
     \Biggr\},
\\[1ex]
\frac{\partial \MF{p}_\fraka}{\partial \MF{u}_\fraka}
&= (a_{\fraka'} - a_\fraka) \MF{p}_{\fraka'} \MF{p}_{\fraka\fraka'}
   + {\sum_\frakb}' \Biggl\{
     \Underset{(\frakb \gtrless \fraka)}
       {\frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
       \centerdot \frac{a_\fraka - a_{\fraka'}}{a_\frakb - a_{\fraka'}}
       \MF{p}_\frakb \MF{p}_{\fraka\frakb}
       }
     \Biggr\},
\\[1ex]
\pbar_{\fraka'}
&= \sum_\frakb \frac{\partial\MF{p}_{\fraka'}}{\partial \MF{u}_\frakb}
 = \sum_\frakb \Biggl\{
     \frac{-\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
       \MF{p}_\frakb \MF{p}_{\fraka'\frakb}
     \Biggr\}.
\end{align*}

Man hat nämlich (Formel~XXVII d.~v.~§.)
\[
\frac{\partial\MF{p}_\alpha}{\partial\MF{u}_\frakb}
  = -\frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
    \MF{p}_\frakb \MF{p}_{\alpha\frakb}
  \qquad (\frakb \gtrless \alpha).
\]
Hieraus folgt, wenn man $\alpha = \fraka'$ setzt, sofort die dritte der vorstehenden Gleichungen. Aus (VI.) aber folgt, wenn man $x = a_{\fraka'}$ nimmt und $\frakb$ statt $\fraka$ schreibt,
\[
\MF{p}^2_{\fraka'}
  = 1 - \sum_\frakb
  \Biggl\{
    \frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
      \centerdot \frac{\MF{p}^2_\frakb}{a_{\fraka'} - a_\frakb}
  \Biggr\},
\]
und hieraus, wenn man nach $\MF{u}_\fraka$ differentiirt,
\[
\MF{p}_{\fraka'} \MF{p}_{\fraka\fraka'}
  = \frac{\dfrac{\partial \MF{p}_\fraka}{\partial \MF{u}_\fraka}}
         {a_{\fraka'} - a_\fraka}
    - {\sum_\frakb{}}' \Biggl\{
        \frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
        \centerdot \frac{\MF{p}_\frakb\MF{p}_{\fraka\frakb}}{a_{\fraka'} - a_\frakb}
      \Biggr\},
\qquad (\frakb \gtrless \fraka),
\]
woraus sich die zweite Gleichung ergiebt, aus der dann weiter die erste folgt.

\Subsection{VI} \textit{Von den vorstehenden Relationen mögen nun die folgenden besonders hervorgehoben werden, in denen der Kürze wegen}
\[
2\varrho +      1 \quad\text{durch}\quad \fraka_0,\quad
 \varrho + \fraka \quad\text{durch}\quad \fraka',\quad
 \varrho + \frakb \quad\text{durch}\quad \frakb'
\]
\textit{bezeichnet ist}.
\[
\tag{1.}
\al^2(\MF{u}_1,\dotsc)_{\fraka_0}
  = 1 - \sum_\fraka \Biggl\{
    \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
    \centerdot \frac{ \al^2(\MF{u}_1,\dotsc)_\fraka}{a_{\fraka_0} - a_{\fraka} }
  \Biggr\}
\]
\[
\tag{2.}
\al^2(\MF{u}_1,\dotsc)_{\fraka'}
  = 1 - \sum_\fraka \Biggl\{
    \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
    \centerdot \frac{\al^2(\MF{u}_1,\dotsc)_\fraka}{a_{\fraka'} - a_\fraka}
  \Biggr\}
\]
\[
\tag{3.}
\MF{A}_0 \al^2(\MF{u}_1,\dotsc)_{\fraka_0}
  = \frac{\MF{Q}'(a_{\fraka_0})}{\MF{P}(a_{\fraka_0})} +
    \sum_\fraka \Biggl\{
    \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
    \al^2(\MF{u}_1,\dotsc)_{\fraka_0\fraka}
  \Biggr\}
\]
\begin{align*}
\tag{4.}
(a_{\fraka_0} - a_{\fraka'}) &\al^2(\MF{u}_1,\dotsc)_{\fraka_0 \fraka'}
\\
&=
  \MF{A}_0 \al^2(\MF{u}_1,\dotsc)_{\fraka_0} - \sum_\fraka \Biggl\{
  \frac{a_{\fraka_0} - a_\fraka}{a_{\fraka'} - a_\fraka}
  \centerdot \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
  \al^2(\MF{u}_1,\dotsc)_{\fraka_0\fraka}
  \Biggr\}
\\
&=\frac{\MF{Q}'(a_{\fraka_0}) }{\MF{P}(a_{\fraka_0})} -
  \sum_\fraka \Biggl\{\frac{a_{\fraka_0} - a_{\fraka'}}{a_{\fraka'} - a_\fraka}
  \centerdot \frac{\MF{Q}(a_\fraka) }{\MF{P}'(a_\fraka)}
  \al^2(\MF{u}_1,\dotsc)_{\fraka_0\fraka} \Biggr\}
\end{align*}
\Pg{322}
\[
\tag{5.}
\al(\MF{u}_1, \dotsc)_{\fraka'} \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka'}
  = \sum_\fraka \Biggl\{
      \frac{ \MF{Q}(a_{\fraka}) }{ \MF{P}'(a_{\fraka}) }
      \centerdot \frac{ \al(\MF{u}_1, \dotsc)_\fraka
                   \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka}}
                 { a_\fraka - a_{\fraka'}   }
      \Biggr\}
\]
\begin{multline}
\tag{6.}
  \al(\MF{u}_1, \dotsc)_{\fraka_0} \al(\MF{u}_1, \dotsc)_{\fraka\frakb} \\
  = \frac{ ( a_{\fraka_0} - a_\frakb )
    \al(\MF{u}_1, \dotsc)_\fraka \al(\MF{u}_1, \dotsc)_{\fraka_0\frakb}
  - ( a_{\fraka_0} - a_\fraka )
    \al(\MF{u}_1, \dotsc)_\frakb \al(\MF{u}_1, \dotsc)_{\fraka_0\fraka}}
       { a_\fraka - a_\frakb }
\end{multline}
\begin{multline}
\tag{7.}
  \al(\MF{u}_1, \dotsc)_{\fraka_0} \al(\MF{u}_1, \dotsc)_{\fraka'\frakb} \\
  = \frac{ ( a_{\fraka_0} - a_\frakb )
    \al(\MF{u}_1, \dotsc)_{\fraka'} \al(\MF{u}_1, \dotsc)_{\fraka_0 \frakb}
  - ( a_{\fraka_0} - a_{\fraka'} )
    \al(\MF{u}_1, \dotsc)_\frakb    \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka'}}
       { a_{\fraka'} - a_\frakb}
\end{multline}
\begin{multline}
\tag{8.}
  \al(\MF{u}_1, \dotsc)_{\fraka_0} \al(\MF{u}_1, \dotsc)_{\fraka' \frakb'} \\
  = \frac{ ( a_{\fraka_0} - a_{\frakb'} )
    \al(\MF{u}_1, \dotsc)_{\fraka'} \al(\MF{u}_1, \dotsc)_{\fraka_0 \frakb'}
  - ( a_{\fraka_0} - a_{\fraka'} )
    \al(\MF{u}_1, \dotsc)_{\frakb'} \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka'}}
       { a_{\fraka'} - a_{\frakb'} }
\end{multline}
\[
\tag{9.}
\left\{ \begin{aligned}
  \frac{ \partial \al(\MF{u}_1, \dotsc)_\fraka }{ \partial \MF{u}_\frakb }
  &= -\frac{ \MF{Q}(a_\frakb) }{ \MF{P}'(a_\frakb) }
    \al(\MF{u}_1, \dotsc)_\frakb \al(\MF{u}_1, \dotsc)_{\fraka \frakb}
    \qquad (\frakb \gtrless \fraka)
\\[1ex]
  \frac{ \partial \al(\MF{u}_1, \dotsc )_{\fraka_0} }
       { \partial \MF{u}_\frakb }
  &= -\frac{ \MF{Q}(a_\frakb) }{ \MF{P}'(a_\frakb) }
    \al(\MF{u}_1, \dotsc)_\frakb \al(\MF{u}_1, \dotsc)_{\fraka_0 \frakb}
\\[1ex]
  \frac{ \partial \al(\MF{u}_1, \dotsc)_{\fraka'} }
       { \partial \MF{u}_\frakb }
&= -\frac{ \MF{Q}(a_\frakb) }{ \MF{P}'(a_\frakb) }
   \al(\MF{u}_1, \dotsc)_\frakb
   \al(\MF{u}_1, \dotsc)_{\fraka' \frakb}
\\[1ex]
  \frac{ \partial \al(\MF{u}_1, \dotsc)_\fraka }
       { \partial \MF{u}_\fraka }
&= (a_{\fraka_0} - a_\fraka)
   \al(\MF{u}_1, \dotsc)_{\fraka_0} \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka }
\\
&-{\sum_\frakb}'
  \Underset{(\frakb \gtrless \fraka)}
           { \Biggl\{
      \frac{ \MF{Q}(a_{\frakb}) }{ \MF{P}'(a_{\frakb}) }
      \centerdot \frac{ a_\fraka - a_{\fraka_0} }
                 { a_{\fraka_0} - a_\frakb }
      \al(\MF{u}_1, \dotsc )_\frakb
      \al(\MF{u}_1, \dotsc )_{\fraka\frakb} \Biggr\}
  }.
\end{aligned} \right.
\]
Von diesen Gleichungen gehen Nr.\ (1, 2, 3, 4, 5) aus (I, II, III) hervor, wenn man in diesen $\MF{R}_1(x) = \MF{P}(x)$ setzt; Nr.\ (6, 7, 8) sind die Relationen (IV.), wenn man $\gamma = \fraka_0$ nimmt, und die unter Nr.\ (9.) finden sich unter (XXVII.) des v.~§.\ und (V.). Sie stellen, wie man sofort übersieht, so viel Relationen unter den Functionen $\al(\MF{u}_1, \dotsc)_\alpha$, $\al(\MF{u}_1, \dotsc)_{\alpha\beta}$ und den ersten Differential-Coefficienten von $\al(\MF{u}_1, \dotsc)_\alpha$ dar, als nöthig sind, um alle diese Größen algebraisch durch
\[
\al(\MF{u}_1, \dots )_1 \qquad \al(\MF{u}_1, \dots )_2 \qquad \dots \qquad \al(\MF{u}_1, \dots )_{\varrho}
\]
(an deren Stelle je $\varrho$ andere der Functionen $\al(\MF{u}_1, \dotsc)_\alpha$ treten könnten) auszudrücken, ohne daß in den betreffenden Formeln die Argumente $\MF{u}_1$, $\MF{u}_2$, $\dotsc$, $\MF{u}_\varrho$ selbst vorkommen; woraus unmittelbar weiter folgt, daß auch die höheren Differential-Coefficienten der \Auth{Abel}'schen Functionen algebraisch durch je $\varrho$ der letztern ausdrückbar sein werden.

\Sect{6}{\Pg{323}§.~6.}{Die \Auth{Abel}'schen Integral-Functionen.}{§ 6 Die Abel'schen Integral-Functionen}

Das Integral
\[
\int \Biggl\{
   \frac{\MF{F}(x_1)\, dx_1}{\sqrt{ \MF{R}(x_1) }}
 + \frac{\MF{F}(x_2)\, dx_2}{\sqrt{ \MF{R}(x_2) }}
 + \dotsb
 + \frac{\MF{F}(x_\varrho)\, dx_\varrho}{\sqrtRx}
\Biggr\},
\]
wo $\MF{F}(x)$ eine beliebige rationale Function von $x$ bedeuten soll, geht, wenn man $x_1$, $x_2$, $\dotsc,~x_\varrho$, $\sqrt{ \MF{R}(x_1)}$, $\sqrt{ \MF{R}(x_2)}$, $\dotsc,~\sqrtRx$ vermittelst der Formeln des \Go{\Here-s-4}{§.~4}.\ durch $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ ausdrückt, in eine Function dieser Argumente über, welche man eine "`\Defn{Abel'sche \Example{2}Integral-Function}'' derselben nennen kann, und deren analytischer Charakter jetzt näher untersucht werden soll.

Man kann, wie weiter unten wird nachgewiesen werden, jede in der vorstehenden Formel enthaltene Function auf eine einzige zurückführen, die mit
\[
\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
  \quad\text{oder kürzer}\quad \Al(\MF{u}_1, \dotsc)
\]
bezeichnet werden soll, und durch die folgende Gleichung
\[
\tag{1.}
d\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
  = \sum \frac{1}{2}\, \frac{\sqrt{\MF{R}(a)}}{\MF{P}(a)}
    \centerdot \frac{\MF{P}(x_\fraka)}{x_\fraka - a}
    \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
\]
definirt wird, mit der nähern Bestimmung, daß $\Al(\MF{u}_1, \dotsc)$ den Werth Null erhalte, wenn $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ sämmtlich verschwinden. Die Constante $a$ kann jeden beliebigen Werth haben, mit Ausnahme von $a_1$, $a_2$, $\dotsc,~a_{2\varrho + 1}$, und auch das Zeichen der Wurzelgröße $\sqrt{\MF{R}(a)}$ willkührlich bestimmt werden. Ist es nöthig, $a$ in die Bezeichnung der erklärten Function mit aufzunehmen, so soll dieselbe $\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho;\, a)$ geschrieben werden.

Nimmt man zunächst die Größen $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ so klein an, daß nicht nur $x_1$, $x_2$, $\dotsc,~x_\varrho$ in der Nähe von $a_1$, $a_2$, $\dotsc,~a_\varrho$ sich befinden, und dieselben daher, so wie $\sqrt{\MF{R}(x_1)}$, $\sqrt{\MF{R}(x_2)}$, $\dotsc,~\sqrtRx$ durch die unendlichen Reihen (4,~5) des \Go{\Here-s-1}{§.~1}.\ ausgedrückt werden können, sondern auch die Differenzen $x_1 - a_1$, $x_2 - a_2$, $\dotsc,~x_\varrho - a_\varrho$ dem absoluten Betrage nach kleiner als beziehlich $a - a_1$, $a - a_2$, $\dotsc,~a - a_\varrho$ sind; so erhält man, indem
\[
\frac{\MF{P}(x_\fraka)}{x_\fraka - a}
  = \frac{x_\fraka - a_\fraka}{x_\fraka - a}
    \centerdot \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\fraka}
\]
und
\begin{align*}
   \frac{x_\fraka - a_\fraka}{x_\fraka - a}
&= \frac{x_\fraka - a_\fraka}{a_\fraka - a}
   \Biggl\{ 1
 + \biggl( \frac{x_\fraka - a_\fraka}{a - a_\fraka} \biggr)
 + \biggl( \frac{x_\fraka - a_\fraka}{a - a_\fraka} \biggr)^2
 + \dotsb \Biggr\}
\\[1ex]
&= \frac{\MF{Q}(a_\fraka)\centerdot s^2_\fraka }
        { (a_\fraka - a) \MF{P}'(a_\fraka) }
   \Underset{\frakm = 1\dots\infty}
     {\Biggl\{ 1 + \mathbf{S}
                     \biggl(\frac{ \MF{Q}(a_\fraka)}
                                 {(a - a_\fraka) \MF{P}'(a_\fraka)}
                     \biggr)
\Sic{50}     \centerdot s^{2\frakm}_\fraka \Biggr\},}
\end{align*}
\Pg{324}
\[
\frac{1}{2}\, \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\fraka}
  \centerdot \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka) }}
  = \bigl( 1 + (\fraka, \fraka)_1 s^2_\fraka
             + (\fraka, \fraka)_2 s^4_\fraka + \dotsb\bigr)\, ds_\fraka
  \quad (\Go{\Here-s-1}{§.~1}.)
\]
ist:
\begin{align*}
\tag{2.}
  \Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
  &= \frac{\sqrt{ \MF{R}(a) }}{ \MF{P}(a) }
  \centerdot \bigl\{\mathbf{S}_3 + \mathbf{S}_5 + \dotsb
             + \mathbf{S}_{2\frakm+1} + \dotsb \bigr\}
\\[1ex]
\notag
  &= \frac{\sqrt{ \MF{R}(a) }}{ \MF{P}(a) }
  \centerdot \bigl\{\frakU_3 + \frakU_5 + \dotsb
             + \frakU_{2\frakm+1} + \dotsb \bigr\},
\end{align*}
wo durch $\mathbf{S}_{2\frakm+1}$ eine homogene ganze Function $(2\frakm+1)$ten Grades von $s_1$, $s_2$, $\dotsc,~s_\varrho$ und durch $\frakU_{2\frakm+1}$ eine eben solche von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ bezeichnet wird. Die Coefficienten von $\mathbf{S}_{2\frakm+1}$, $\frakU_{2\frakm+1}$ werden rational aus $a$, $a_1$, $a_2$, $\dotsc,~a_\varrho$ und den Coefficienten von $\MF{Q}(x)$ zusammengesetzt; nach fallenden Potenzen von $a$ entwickelt, fangen $\mathbf{S}_{2\frakm+1}$, $\frakU_{2\frakm+1}$ mit Gliedern an, die mit $a^{-\frakm}$ multiplicirt sind.

Nun aber findet, wenn man jetzt wieder unter
\[
\begin{array}{cccc}
  \MF{u}'_\fraka, & \MF{u}''_\fraka, & \dotsc, & \MF{u}^{(2\mu)}_\fraka \\[1ex]
  x'_\fraka, & x''_\fraka, & \dotsc, & x^{(2\mu)}_\fraka \\[1ex]
  \sqrt{\vphantom{\big|}\MF{R}(x'_\fraka)}, &
  \sqrt{\vphantom{\big|}\MF{R}(x''_\fraka)}, & \dotsc, &
  \sqrt{\vphantom{\big|}\MF{R}(x^{(2\mu)}_\fraka)} \\[0.5ex]
  \MF{M}(x), & \MF{N}(x), & \multispan{2}{\qquad$\varphi(x)$} \\
  x_\fraka,  & \sqrt{\vphantom{\big|}\MF{R}(x_\fraka)} & &
\end{array}
\]
dieselben Größen versteht wie in \Go{\Here-s-2}{§.~2}, nach dem \Auth{Abel}'schen Theoreme nicht bloß die dort unter (6.) aufgestellte Gleichung Statt, sondern auch die folgende
\begin{multline}
\tag{3.}
\sum_\fraka \frac{1}{2}\, \Biggl\{
   \frac{\sqrt{ \MF{R}(a) }}{\MF{P}(a)} \centerdot
   \frac{\MF{P}(x'_\fraka)}{x'_\fraka - a} \centerdot
   \frac{dx'_\fraka}{\sqrt{ \MF{R}(x'_\fraka) }}
 + \frac{\sqrt{ \MF{R}(a) }}{\MF{P}(a)} \centerdot
   \frac{\MF{P}(x''_\fraka)}{x''_\fraka - a} \centerdot
   \frac{dx''_\fraka}{\sqrt{\MF{R}(x''_\fraka)}} + \dotsb \Biggr\}
\\[1ex]
{} = \sum_\fraka \Biggl\{
  \frac{1}{2}\, \frac{\sqrt{ \MF{R}(a) }}{\MF{P}(a)} \centerdot
  \frac{\MF{P}(x_\fraka)}{x_\fraka-a} \centerdot
  \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka) }} \Biggr\}
  + \tfrac{1}{2}\, d \log \biggl(
  \frac{\MF{M}(a)\, \MF{P}(a) + \MF{N}(a) \sqrt{ \MF{R}(a) }}
       {\MF{M}(a)\, \MF{P}(a) - \MF{N}(a) \sqrt{ \MF{R}(a) }}
  \biggr)\;.
\end{multline}
Werden daher
\[
\MF{u}^{(\frakp)}_1, \quad \MF{u}^{(\frakp)}_2, \quad
\dotsc, \quad \MF{u}^{(\frakp)}_\varrho,
\]
wo $\frakp$ irgend eine der Zahlen $1$, $2$, $\dotsc,~2\mu$ bezeichnet, so klein angenommen, daß die Reihen auf der rechten Seite der Gleichung (2.), wenn man darin diese Größen an die Stelle von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ setzt, convergiren, so hat man
\begin{multline}
  \tag{4.}
  \sum\Biggl\{\frac{1}{2}\,
  \frac{\sqrt{ \MF{R}(a) }}{\MF{P}(a)} \centerdot
  \frac{\MF{P}(x_\fraka)}{x_\fraka - a} \centerdot
  \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka) }} \Biggr\}
\\
{} = d\Al(\MF{u}'_1, \dotsc) + d\Al(\MF{u}''_1, \dotsc) + \dotsb +
  \tfrac{1}{2} d\log \biggl(
  \frac{\MF{M}(a)\, \MF{P}(a) - \MF{N}(a)\, \sqrt{ \MF{R}(a) }}
       {\MF{M}(a)\, \MF{P}(a) + \MF{N}(a)\, \sqrt{ \MF{R}(a) }}
  \biggr)\;.
\end{multline}
Jetzt setze man, wie in \Go{\Here-s-4}{§.~4},
\[
  \MF{u}'_\fraka
= \MF{u}''_\fraka = \dots
= \MF{u}^{(2\mu)}_\fraka = \frac{\MF{u}_\fraka}{2\mu}\;,
\]
\Pg{325} und nehme $\mu$ so groß an, daß nicht nur die unendlichen Reihen, welche in den dortigen Ausdrücken von $\al(\MF{u}_1, \dotsc)_1$, $\al(\MF{u}_1, \dotsc)_2$ u.~s.~w.\ und von $\MF{M}(x, \MF{u}_1, \dotsc)$, $\MF{N}(x, \MF{u}_1, \dotsc)$ vorkommen, convergent werden, sondern auch die für $\Al\biggl(\dfrac{\MF{u}_1}{2\mu},\dotsc\biggr)$; so verwandeln sich die Größen
\[
x_1, \quad x_2, \quad \dotsc, \quad x_\varrho, \quad \sqrt{ \MF{R}(x_1)}, \quad
\sqrt{ \MF{R}(x_2)}, \quad \dotsc, \quad \sqrtRx
\]
der Gleichung (4.) in die durch die Gleichungen (III, XI) des genannten §. bestimmten; und es ergiebt sich durch Integration
\begin{multline}
\tag{5.}
\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
= 2\mu\Al\biggl(\frac{\MF{u}_1}{2\mu}, \frac{\MF{u}_2}{2\mu}, \dotsc,
                \frac{\MF{u}_\varrho}{2\mu}\biggr)
\\
{} + \tfrac{1}{2} \log \biggl(
  \frac{ \MF{M}(a, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)\, \MF{P}(a)
       - \MF{N}(a, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho) \sqrt{ \MF{R}(a) }}
       { \MF{M}(a, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)\, \MF{P}(a)
       + \MF{N}(a, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho) \sqrt{ \MF{R}(a) }}
\biggr)\;.
\end{multline}
Eine Constante ist nach der Integration nicht hinzuzufügen, indem die Function, deren Logarithmus in dieser Gleichung vorkommt, sich auf die Einheit reducirt, wenn $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$ sämmtlich verschwinden, wie aus den unter (26, \Go{\Here-s-2}{§.~2}.)\Sic{51} gegebenen Ausdrücken von $\MF{M}(x)$, $\MF{N}(x)$ zu ersehen ist.

Setzt man
\[
\tag{6.}
\frac{ \MF{M}(a, \MF{u}_1, \dotsc)\, \MF{P}(a)
     - \MF{N}(a, \MF{u}_1, \dotsc) \sqrt{ \MF{R}(a) }}
     { \MF{M}(a, \MF{u}_1, \dotsc)\, \MF{P}(a)
     + \MF{N}(a, \MF{u}_1, \dotsc) \sqrt{ \MF{R}(a) }}
  \centerdot \Powfr{e}{4\mu\Al\Bigl(\fnfrac{\MF{u}_1}{2\mu}, \dotsc \Bigr)}
= \overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho),
\]
so ist
\[
\tag{7.}
\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
= \tfrac{1}{2}\log\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho),
\]
und es bezeichnet alsdann $\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)$ eine eindeutige Function von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, welche, wenn für die absoluten Werthe dieser Veränderlichen irgend welche Gränzen festgesetzt werden, die sie nicht übersteigen sollen, in der Form eines Bruches ausdrückbar ist, dessen Zähler und Nenner nach ganzen positiven Potenzen von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ in convergirende Reihen sich entwickeln lassen. Für hinlänglich kleine Werthe der Argumente hat man
\[
\tag{8.}
\Al(\MF{u}_1\Sic{52}, \MF{u}_2,\dotsc, \MF{u}_\varrho) =
\Pow{e}{2(\frakU_3 + \frakU_5 + \dotsb + \frakU_{2\frakm+1} + \dotsb)
\fnfrac{\sqrt{\MF{R}(a)}}{\MF{P}(a)}},
\]
woraus sich leicht erweisen läßt, ganz in derselben Weise, wie dies in \Go{\Here-s-4}{§.~4}.\ für die Functionen $\varphi(\MF{u}_1,\dotsc)_\alpha$ geschehen ist, daß der Werth von $\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)$, obwohl in dem Ausdrucke dieser Function, wie er durch die Formel~(6.) gegeben ist, die Zahl $\mu$ vorkommt, dennoch von derselben ganz unabhängig ist. Man hat daher folgenden Satz:

\textit{Es giebt eine eindeutige Function $\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)$ der un\-be\-schränkt ver\-än\-der\-lichen Größen $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, welche der Differential-Gleichung} \Pg{326}
\[
\tfrac{1}{2} d\log\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
= \sum \Biggl\{
  \frac{1}{2}\, \frac{\sqrt{ \MF{R}(a) }}{ \MF{P}(a)}
    \centerdot \frac{ \MF{P}(x_\fraka)}{x_\fraka - a}
    \centerdot \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka) }}
  \Biggr\},
\]
\textit{in der $x_1$, $x_2$, $\dotsc,~x_\varrho$, $\sqrt{ \MF{R}(x_1)}$, $\sqrt{ \MF{R}(x_2)}$, $\dotsc,~\sqrtRx$ die durch die Gleichungen {\upshape(III, XI)} des \Go{\Here-s-4}{§.~4}.\ bestimmten Functionen von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ sind, genügt und, wenn diese Veränderlichen sämmtlich verschwinden, den Werth $1$ annimmt}.

Wenn nun $\MF{F}(x)$ eine beliebige rationale Function von $x$ ist, so kann man dieselbe stäts als ein Aggregat von Gliedern von der Form
\[
\frac{\MF{A}}{(x-a)^m} \quad\text{und}\quad \MF{B}x^{m-1}
\]
darstellen, wo $m$ eine ganze positive Zahl, und $\MF{A}$, $\MF{B}$, $a$ Constanten bedeuten. Mit Unterscheidung derjenigen Werthe von $a$, welche $\MF{R}(a) = 0$ machen, von denen, bei welchen dies nicht der Fall ist, kann man daher als den allgemeinsten Ausdruck von $\MF{F}(x)$ den folgenden annehmen
\begin{align*}
\tag{9.}
  \MF{F}(x) &= \sum
  \Underset{\frakm=1\dots m_1}{\Biggl\{
    \frac{ \Atop{1}{\MF{A}}_\frakm }{ (x-\Atop{1}{a})^\frakm }
  \Biggr\}}
  + \sum
  \Underset{\frakm=1\dots m_2}{\Biggl\{
    \frac{ \Atop{2}{\MF{A}}_\frakm }{ (x-\Atop{2}{a})^\frakm }
  \Biggr\}} + \dotsb
\\[1ex]
&\quad{}+ \sum
   \Underset{\frakm=1\dots n_1}{\Biggl\{
    \frac{ \Atop{1}{\MF{B}}_\frakm }{ (x-a_1)^\frakm }
  \Biggr\}}
  + \sum
  \Underset{\frakm=1\dots n_2}{\Biggl\{
    \frac{ \Atop{2}{\MF{B}}_\frakm }{ (x-a_2)^\frakm }
  \Biggr\} } + \dotsb
\\[1ex]
&\quad{}+ \sum
  \Underset{\frakm=1\dots n}{\Bigl\{
    \MF{C}_\frakm\, x^{\frakm - 1}
  \Bigr\}},
\end{align*}
wo $m_1$, $m_2$, $\dotsc,~n$, $n_1$, $n_2$, $\dots$ ganze positive Zahlen (Null ausgeschlossen) und $\Atop{1}{\MF{A}}_\frakm$, $\Atop{2}{\MF{A}}_\frakm$, $\dotsc,~\Atop{1}{\MF{B}}_\frakm$, $\Atop{2}{\MF{B}}_\frakm$, $\dotsc,~\MF{C}_\frakm$, $\Atop{1}{a}$, $\Atop{2}{a}$, $\dotsc$ Constanten bedeuten, und angenommen wird, daß $\Atop{1}{a}$, $\Atop{2}{a}$, $\dotsc$ nicht zu den Größen $a_1$, $a_2$, $\dotsc,~a_{2\varrho+1}$, den Wurzeln der Gleichung $\MF{R}(x)=0$, gehören.

Nun ist
\begin{align*}
\tag{10.}
  d\frac{ \sqrt{\MF{R}(x)} }{ (x-a)^{\frakm} }
&= \biggl( \frac{1}{2} \frac{ \MF{R}'(x) }{ (x-a)^\frakm }
        - \frakm\frac{ \MF{R}(x) }{ (x-a)^{\frakm+1} } \biggr)
   \frac{ dx }{ \sqrt{\MF{R}(x)} }
\\[1ex]
&= \sum
  \Underset{\frakr=0\dots(2\varrho+1)}{ \Biggl\{
    \Bigl( \frac{\frakr}{2} - \frakm \Bigr)\,
    \MF{R}^{(\frakr)}(a) (x-a)^{-\frakm+\frakr-1}
  \Biggr\} } \frac{dx}{\sqrt{ \MF{R}(x) }},
\end{align*}
wenn man
\[
\MF{R}(x) = {\tsum}
  \Underset{\frakr = 0 \dots 2\varrho+1}{ \MF{R}^{(\frakr)}(a) (x-a)^\frakr }
\]
setzt. Da nun $\MF{R}^{(0)}(a) = \MF{R}(a)$ ist, so übersieht man aus dieser Formel sofort, \Pg{327} daß sich, wenn $\MF{R}(a)$ nicht Null ist, indem man $\frakm = 1,\ 2,\dotsc,\ m - 1$ setzt,
\[
\tag{11.}
  \frac{dx}{(x-a)^m \sqrt{\MF{R}(x)}} \quad\text{auf die Form}\quad
  \biggl( \frac{\MF{G}_0}{x-a} + \MF{G}_1(x)\biggr) \frac{dx}{\sqrt{\MF{R}(x)}}
+ d\centerdot \frac{\MF{G}_2(x) \sqrt{\MF{R}(x)}}{(x-a)^{m-1}}
\]
wird bringen lassen, wo $\MF{G}_0$ eine Constante, $\MF{G}_1(x)$ und $\MF{G}_2(x)$ aber ganze Functionen von $x$ bedeuten, die erste vom $(2\varrho - 1)$ten und die zweite vom $(m - 2)$ten Grade, wobei man für $m = 1$  $\MF{G}_0 = 1$, $\MF{G}_1(x) = 0$, $\MF{G}_2(x) = 0$ hat.

Setzt man aber $a = a_\alpha$, so ist $\MF{R}(a) = 0$, nicht aber $\bigl(\frac{1}{2}-\frakm\bigr) \MF{R}^{(1)}(a)$, und es erhellt aus der Formel~(10.), wenn man jetzt $\frakm = 1, 2, \dotsc, m$ nimmt, daß man
\[
\tag{12.}
  \frac{dx}{(x-a_\alpha)^m \sqrt{ \MF{R}(x) }}
= \frac{\MF{G}_1(x)\, dx}{\sqrt{\MF{R}(x)}}
+ d \centerdot \frac{\MF{G}_2(x)\sqrt{\MF{R}(x)}}{(x-a_\alpha)^m}
\]
erhalten muß, wo $\MF{G}_1(x)$, $\MF{G}_2(x)$ wieder ganze Functionen sind, die erste vom $(2\varrho - 1)$ten und die andere vom $(m - 1)$ten Grade. Namentlich hat man
\[
\tag{13.}
  \frac{1}{2}\, \frac{\MF{R}'(a_\alpha)\, dx}{(x-a_\alpha)\sqrt{ \MF{R}(x) }}
= \biggl(\frac{1}{2}\, \frac{\MF{R}'(x)}{x-a_\alpha}
       + \frac{1}{2}\, \frac{\MF{R}'(a_\alpha)}{x-a_\alpha}
       -               \frac{\MF{R} (x)}{(x-a_\alpha)^2}    \biggr)
  \frac{dx}{\sqrt{\MF{R}(x)}} - d\frac{\sqrt{\MF{R}(x)}}{x-a_\alpha}.
\]

Ferner ist
\[
  d\left( x^{m-1} \sqrt{\MF{R}(x)}\, \right)
= \frac{ (m-1) x^{m-2} \MF{R}(x) + \tfrac{1}{2} x^{m-1} \MF{R}'(x) }{\sqrt{\MF{R}(x)}}\, dx
\]
oder, wenn man
\[
\MF{R}(x) = {\tsum}
       \Underset{ \frakr=0 \dots 2\varrho+1}
                { \MF{A}_{\frakr} x^{2\varrho+1-\frakr} }
\]
setzt,
\[
\tag{14.}
  d\left( x^{m-1} \sqrt{ \MF{R}(x) }\, \right)
= \sum
  \Underset{ \frakr=0 \dots 2\varrho+1 \rule{10pt}{0ex} }{
    \biggl( \Bigl( \varrho + m - \frac{\frakr+1}{2} \Bigr)\,
           \MF{A}_\frakr x^{2\varrho + m - \frakr - 1} \biggr) }
  \frac{dx}{\sqrt{\MF{R}(x)}}\;,
\]
und man hat daher
\[
\tag{15.}
  \frac{x^{2\varrho - 1 + m}\, dx}{\sqrt{ \MF{R}(x) }}
= \frac{\MF{G}_1(x)\, dx}{\sqrt{ \MF{R}(x) }}
+ d\left( \MF{G}_2(x) \sqrt{ \MF{R}(x) }\, \right),
\]
wo gleichfalls $\MF{G}_1(x)$, $\MF{G}_2(x)$ ganze Functionen sind, die erste vom $(2\varrho - 1)$ten und die andere vom $(m - 1)$ten Grade.

Aus den Formeln (11, 12, 15) folgt nun sofort, daß sich
\begin{multline*}
\tag{16.}
  \frac{\MF{F}(x)\, dx}{\sqrt{ \MF{R}(x) }} \quad\text{auf die Form}\quad
  \Bigg( \frac{\Atop{1}{\MF{G}}_0}{x-\Atop{1}{a}}
       + \frac{\Atop{2}{\MF{G}}_0}{x-\Atop{2}{a}} + \cdots \Bigg)\,
  \frac{dx}{\sqrt{\MF{R}(x)}}
\\[1ex]
+ \frac{\Atop{2\varrho-1}{\MF{G}}\!(x)\, dx}{\sqrt{ \MF{R}(x) }}
+ d\left( \Bigl( \MF{G}_0(x) + \frac{\MF{G}(x)}{\MF{R}_0(x) H(x)} \Bigr)
  \sqrt{\MF{R}(x)} \right)
\end{multline*}
\Pg{328} bringen läßt, wo $\Atop{1}{\MF{G}}_0$, $\Atop{2}{\MF{G}}_0$, $\dotsc$ Constanten,
\begin{alignat*}{4}
  \MF{H}(x) &= (x-\Atop{1}{a})^{m_1-1}&&(x-\Atop{2}{a})^{m_2-1} &&\ \dotsc,
  \\
  \MF{R}_0(x) &= (x-a_1)^{n_1} &&(x-a_2)^{n_2} &&\ \dotsc,
\end{alignat*}
und $\!\Atop{2\varrho-1}{\MF{G}}\!(x)$, $\MF{G}(x)$, $\MF{G}_0(x)$ ganze Functionen sind, von denen die erste von nicht höherem als dem $(2\varrho - 1)$ten Grade, die zweite von einem niedrigern als $\MF{R}_0(x)$\ $\MF{H}(x)$ ist, und die dritte sich auf Null reducirt, wenn $n \leqq 2\varrho$, während sie vom $(n - 2\varrho - 1)$ten Grade ist, sobald $n > 2\varrho$.

Da man ferner
\[
  \frac{dx}{(x-a)\sqrt{\MF{R}(x)}} = \frac{\MF{P}(x)}{\MF{P}(a)} \centerdot
  \frac{dx}{(x-a)\sqrt{\MF{R}(x)}} - \frac{\MF{P}(x)-\MF{P}(a)}{(x-a)\MF{P}(a)}
\centerdot \frac{dx}{\sqrt{\MF{R}(x)}}
\]
hat, wo $\dfrac{\MF{P}(x)-\MF{P}(a)}{x-a}$ eine ganze Function $(\varrho - 1)$ten Grades ist, und man, wenn $f(x)$ eine Function $(2\varrho - 1)$ Grades\Sic{53} bedeutet,
\[
f(x) = f_1(x)\, \MF{P}(x) + f_2(x)
\]
setzen kann, wo $f_1(x)$, $f_2(x)$ beide vom $(\varrho - 1)$ten Grade sind, und
\[
f_2(x) = \sum\frac{f_2(a_\frakb)}{\MF{P}'(a_\frakb)}
\centerdot \frac{\MF{P}(x)}{x-a_\frakb}
\]
ist; so erhellt, daß man dem Differential $\dfrac{\MF{F}(x)\, dx}{\sqrt{\MF{R}(x)}}$ auch die Form
\begin{align*}
\tag{17.}
\frac{\MF{F}(x)\, dx}{\sqrt{\MF{R}(x)}}
&=  \MF{F}_1 \frac{\sqrt{\MF{R}(\Atop{1}{a})}}{2\MF{P}(\Atop{1}{a})} \centerdot
    \frac{\MF{P}(x)}{x-\Atop{1}{a}} \centerdot
    \frac{dx}{\sqrt{\MF{R}(x)}} +
    \MF{F}_2 \frac{\sqrt{\MF{R}(\Atop{2}{a})}}{2\MF{P}(\Atop{2}{a})} \centerdot
    \frac{\MF{P}(x)}{x-\Atop{2}{a}} \centerdot
    \frac{dx}{\sqrt{\MF{R}(x)}} + \dotsb
\\[1ex]
&\quad
  + \sum \Underset{\frakb = 1 \dots \varrho}
    {\biggl( \frac{1}{2}\, \MF{G}_\frakb
    \frac{x^{\frakb-1}\, \MF{P}(x)\, dx}{\sqrt{\MF{R}(x)}}\biggr)} +
    \sum \Underset{\frakb = 1 \dots \varrho}
    {\biggl( \frac{1}{2}\, \MF{H}_\frakb
    \frac{\MF{P}(x)}{x-a_\frakb} \centerdot
    \frac{dx}{\sqrt{\MF{R}(x)}} \biggr)}
\\[1ex]
&\ \ + d \left\{\biggl(
    \MF{G}_0(x) + \frac{\MF{G}(x)}{\MF{R}_0(x)\, \MF{H}(x)}\biggr)\sqrt{\MF{R}(x)}\right\}
\end{align*}
geben kann, wo $\MF{F}_1$, $\MF{F}_2$, $\dotsc,~\MF{G}_\frakb$, $\MF{H}_\frakb$ Constanten bedeuten.

Nun folgt aus der Gleichung (1.)
\[
\tag{18.}
\sum_\fraka\Biggl\{\frac{1}{2}\,
  \frac{x^{\frakb-1}_\fraka \MF{P}(x_\fraka)\, dx_\fraka}
       {\sqrt{\MF{R}(x_\fraka)}}
  \Biggr\}
= d\, \biggl[
\frac{-\MF{P}(a)}{\sqrt{\MF{R}(a)}}
\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
\biggr]_{a^{-\frakb}}\;,
\]
wo $\biggl[\dfrac{-\MF{P}(a)}{\sqrt{\MF{R}(a)}} \Al(\MF{u}_1,\dotsc)\biggr]_{a^{-\frakb}}$ den Coefficienten von $a^{-\frakb}$ in derjenigen Entwicklung der eingeklammerten Größe, welche für sehr große Werthe von $a$ gilt, bezeichnet. Aus den Formeln (2, 6) ersieht man, daß dieser Coefficient (indem
\[
\frac{\MF{N}(a, \MF{u}_1,\dotsc)}{\MF{M}(a, \MF{u}_1,\dotsc)} \centerdot
\frac{\sqrt{\MF{R}(a)}}{\MF{P}(a)} = 0
\quad\text{wird für}\quad a=\infty, \quad\text{und}
\]
\Pg{329} man daher für alle Werthe von $a$, die ihrem absoluten Betrage nach eine gewisse Gränze übersteigen,
\[
\begin{split}
  \frac{\MF{P}(a)}{2\sqrt{\MF{R}(a)}} \log\biggl(
    \frac{ \MF{M}(a, \MF{u}_1,\dotsc)\, \MF{P}(a)
         - \MF{N}(a, \MF{u}_1,\dotsc) \sqrt{\MF{R}(a)} }
         { \MF{M}(a, \MF{u}_1,\dotsc)\, \MF{P}(a)
         + \MF{N}(a, \MF{u}_1,\dotsc) \sqrt{\MF{R}(a)} } \biggr)
\\[1ex]
= -\mathbf{S} \Underset{\frakm=0\dots\infty}{\Biggl\{
    \frac{1}{2\frakm+1}
    \biggl( \frac{ \MF{N}(a, \MF{u}_1,\dotsc) }{ \MF{M}(a, \MF{u}_1,\dotsc) }
    \biggr)^{2\frakm+1}
    \biggl( \frac{\MF{Q}(a)}{\MF{P}(a)} \biggr)^\frakm \Biggr\}}
\end{split}
\]
hat, so wie auch $\bigl($nach (2.)$\bigr)$
\[
  \frac{2\mu\, \MF{P}(a)}{\sqrt{\MF{R}(a)}}\,
  \Al\biggl( \frac{\MF{u}_1}{2\mu},\dotsc \biggr)
= 2\mu\,\Underset{\frakm=0\dots\infty}{
    \mathbf{S}\biggl( \frakU
      \Bigl( a, \frac{\MF{u}_1}{2\mu},\dotsc \Bigr)_{2\frakm+3}
    \biggr)}\;,
\]
und die in Beziehung auf $a$ rationalen Functionen
\[
  \biggl( \frac{\MF{N}(a, \MF{u}_1,\dotsc)}{\MF{M}(a, \MF{u}_1,\dotsc)}
  \biggr)^{2\frakm+1}
  \biggl( \frac{\MF{Q}(a)}{\MF{P}(a)} \biggr)^\frakm, \qquad
  \frakU\biggl( a, \frac{\MF{u}_1}{2\mu}, \cdots
  \biggr)_{2\frakm+3}\;,
\]
wenn man sie nach fallenden Potenzen von $a$ entwickelt, beide mit einem Gliede anfangen, welches mit $a^{-\frakm-1}$ multiplicirt ist) \textit{eine eindeutige ungerade Function von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ ist, welche für alle Werthe dieser Größen, die ihrem absoluten Betrage nach beliebig festgesetzte Gränzen nicht überschreiten, als Quotient zweier, nach ganzen positiven Potenzen derselben entwickelbare Reihen\Sic{54} dargestellt werden kann.}

Berücksichtigt man ferner, daß
\[
   \tsum \left( f(x_\fraka) \sqrt{\MF{R}(x_\fraka)}\, \right)
= -\tsum        f(x_\fraka) \psi(x_\fraka),
\]
wenn $f(x)$ eine beliebige rationale Function von $x$ ist, rational durch die Coefficienten von $\varphi(x)$ und $\psi(x)$ dargestellt werden kann; so ergiebt sich, wenn man
\[
\tag{19.}
  \biggl[
    \frac{-\MF{P}(a)}{\sqrt{\MF{R}(a)}} \Al(\MF{u}_1,\dotsc)
  \biggr]_{a^{-\frakb}}
= \Al^{(\frakb)} (\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)
\]
setzt, aus (17.)
\begin{align*}
\tag{20.}
\int \sum \frac{ \MF{F}(x_\fraka)\, dx_\fraka }{ \sqrt{\MF{R}(x_\fraka)} }
&= \MF{F}_1 \Al(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho;\, \Atop{1}{a})
 + \MF{F}_2 \Al(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho;\, \Atop{2}{a}) + \cdots \\[-1ex]
&+ {\tsum}
   \left( \MF{G}_\frakb \mathfrak{Al^{(b)}}(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)
        + H_\frakb \MF{u}_\frakb \right)
\\[1ex]
&+ \mathfrak{F} \left( \al(\MF{u}_1,\dotsc)_\fraka,\ \overline{\al}(\MF{u}_1,\dotsc)_\fraka \right),
\end{align*}
wo $\mathfrak{F}$ eine rationale Function von $\al(\MF{u}_1,\dotsc)_1$, $\overline{\al}(\MF{u}_1,\dotsc)_1$ u.~s.~w.\ bedeutet. Man sieht also, daß in der That, wie oben bemerkt worden, \textit{eine jede Abel'sche Integral-Function auf die mit $\Al(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)$ bezeichnete, zurückgeführt werden kann.}

\Pg{330} Es ist in (\Go{\Here-s-4}{§.~4}.) bei Herleitung der dortigen Gleichung (8.) die Formel
\[
  \varphi'(x_\fraka)\, dx_\fraka
= -2 \sum_\frakb
  \frac{ \varphi(a_\frakb) \sqrt{\MF{R}(x_\fraka)}}
       {(x_\fraka-a_\frakb)\, \MF{P}'(a_\frakb)}\, d\MF{u}_\frakb,
\]
oder
\[
  \frac{1}{2}\, \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
= - \sum_\frakb \frac{\varphi(a_\frakb)}{\MF{P}'(a_\frakb)}
  \centerdot \frac{d\MF{u}_\frakb}{(x_\fraka-a_\frakb)\, \varphi'(x_\fraka)}
\]
gefunden worden. Diese Gleichung werde mit $\smfrac{\MF{P}(x_\fraka)}{x_\fraka - a}$ auf beiden Seiten multiplicirt, so findet sich, wenn man dann in Beziehung auf $\fraka$ summirt,
\[
  \sum \frac{1}{2}\,
  \frac{\MF{P}(x_\fraka)}{x_\fraka-a} \centerdot
  \frac{ dx_\fraka }{ \sqrt{\MF{R}(x_\fraka)} }
= - \sum_{\fraka,\frakb}
  \frac{\varphi(a_\frakb)}{\MF{P}'(a_\frakb)} \centerdot
  \frac{ \MF{P}(x_\fraka)\, d\MF{u}_\frakb }
       { (x_\fraka-a) (x_\fraka - a_\frakb)\, \varphi'(x_\fraka) }\;.
\]
Nun ist aber
\[
  \frac{\MF{P}(x)}{(x-a)\, \varphi(x)}
= \frac{\MF{P}(a)}{(x-a)\, \varphi(a)}
+ \sum \frac{\MF{P}(x_\fraka)}
            { (x_\fraka-a) (x-x_\fraka)\, \varphi'(x_\fraka)}\;,
\]
und daher für $x = a_{\frakb}$
\[
\sum_\fraka
   \frac{\MF{P}(x_\fraka)}
        { (x_\fraka-a) (x_\fraka-a_\frakb)\, \varphi'(x_\fraka)}
= -\frac{\MF{P}(a)}{(a-a_\frakb)\, \varphi(a)}\;.
\]
Mithin
\[
  \sum \frac{1}{2}\, \frac{\MF{P}(x_\fraka)}{x_\fraka-a}
    \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
= \sum \frac{\MF{P}(a)}{\varphi(a)}
    \centerdot \frac{\varphi(a_\frakb)}{\MF{P}'(a_\frakb)}
    \centerdot \frac{d\MF{u}_\frakb}{a-a_\frakb}\;,
\]
oder auch, wenn man jetzt auf der rechten Seite $\fraka$ statt $\frakb$ schreibt,
\begin{align*}
\tag{21.}
  \sum \frac{1}{2}\,
  \frac{\MF{P}(x_\fraka)}{x_\fraka - a} \centerdot
  \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
&= \sum
  \frac{\MF{P}(a)}{\varphi(a)} \centerdot
  \frac{\varphi(a_\fraka)}{\MF{P}'(a_\fraka)} \centerdot
  \frac{d\MF{u}_\fraka}{a - a_\fraka}
\\[1ex]
&= \frac{\displaystyle \sum\Biggl\{
  -\frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
   \centerdot \frac{ \al^2(\MF{u}_1,\dotsc)_\fraka\, d\MF{u}_\fraka }
                   { a-a_\fraka }
   \Biggr\} }
   { 1 - \displaystyle\sum \Biggl\{
     \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
     \centerdot \frac{ \al^2(\MF{u}_1,\dotsc)_\fraka }{ a-a_\fraka }
   \Biggr\} }.
\end{align*}
Hieraus folgt
\[
\tag{22.}
  \frac{ \partial \Al(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho) }
       { \partial \MF{u}_\frakb }
= \frac{\sqrt{\MF{R}(a)}}{(a-a_\frakb)\, \MF{P}(a)} \centerdot
  \frac{ \dfrac{-\MF{Q}(a_\frakb)}{\MF{P}(a_\frakb)}\Sic{55}\,
         \al^2(\MF{u}_1,\dotsc)_\frakb}
       { 1 - \displaystyle\sum\Biggl\{
         \frac{\MF{Q} (a_\fraka)}{\MF{P}'(a_\fraka)}
           \centerdot \frac{\al^2(\MF{u}_1,\dotsc)_\fraka}{a-a_\fraka}
       \Biggr\} }.
\]
Ferner ersieht man aus der Gleichung (21.), daß die partiellen Differential-Coefficienten von $\Al^{(1)}(\MF{u}_1,\dotsc)$, $\Al^{(2)}(\MF{u}_1,\dotsc)$ u.~s.~w.\ rationale und ganze Functionen von $\al(\MF{u}_1,\dotsc)_1$, $\al(\MF{u}_1,\dotsc)_2$, $\dotsc,~\al(\MF{u}_1,\dotsc)_\varrho$ sind. Namentlich hat man
\[
\tag{23.}
  \frac{ \partial \Al^{(1)}(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho) }
       { \partial \MF{u}_\fraka }
= \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
  \al^2(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)_\fraka\;,
\]
\Pg{331} so daß man die Gleichung~(III.) des \Go{\Here-s-4}{§.~4}, deren Wurzeln die Größen $x_1$, $x_2$, $\dotsc,~x_\varrho$ sind, auch folgendermaßen
\[
\tag{24.}
\sum \Biggl\{
\frac{\partial \Al^{(1)}(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)}
     {(x-a_\fraka)\, \partial\MF{u}_\fraka} \Biggr\} = 1
\]
ausdrücken kann. Auf diese merkwürdige Form der in Rede stehenden Gleichung werde ich später noch zurückkommen.

\setcounter{footnote}{0}\PaperStart{5}{Zweites Kapitel. Einige allgemeine Betrachtungen über die Darstellung eindeutiger analytischer Functionen durch Reihen; Digression über die elliptischen Transcendenten.}
\PartTitle{Zweites Kapitel.}{Einige allgemeine Betrachtungen über die Darstellung eindeutiger analytischer Functionen durch Reihen; Digression über die elliptischen Transcendenten.}
\Sect{7}{§.~7.}{}{§ 7 [Eindeutige Functionen als Quotienten beständig convergirender Potenzreihen]}

Die im vorhergehenden Kapitel durchgeführten Untersuchungen haben hauptsächlich den Zweck, für die Functionen
\[
\al(\MF{u}_1,\dotsc)_\alpha \quad
\al(\MF{u}_1,\dotsc)_{\alpha\beta} \quad
\Al(\MF{u}_1,\dots;\, a) \quad
\Al^{(\fraka)}(\MF{u}_1, \dotsc),
\]
durch welche sich, wie gezeigt worden ist, alle \Auth{Abel}'schen Transcendenten ausdrücken lassen, zu einer völlig bestimmten, auf beliebige Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ anwendbare \textit{Erklärung}\Sic{56} zu führen, und die analytische Form derselben in so weit festzustellen, als hierfür und zum Behufe der weitern Entwicklungen erforderlich ist. Die in \Go{\Here-s-4}{§.~4}.\ und \Go{\Here-s-6}{§.~6}.\ gegebenen Formeln genügen für \textit{diesen} Zweck zwar vollständig, nicht aber, wenn verlangt wird, die genannten Größen in einer ihrem wahren analytischen Charakter entsprechenden, für alle Werthe der Argumente $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ unverändert dieselbe bleibenden Form darzustellen. Diese bleibt vielmehr noch zu ermitteln.

Der Umstand, daß die unendlichen Reihen, welche in den Formeln (IV, XIII, \Go{\Here-s-4}{§.~4}) und (6, \Go{\Here-s-6}{§.~6}) vorkommen, für um so größere Werthe von $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ convergent bleiben, je größer man die Zahl $\mu$ annimmt, begründet die Vermuthung, es werde sich jede derselben, wenn $\mu=\infty$ gesetzt wird, in eine für \textit{alle} Werthe der genannten Veränderlichen convergirende Reihe verwandeln, und sich auf diese Weise eine Darstellung der in Rede stehenden Functionen in der gesuchten Form ergeben. Es dürfte vielleicht möglich sein, durch eine genauere Untersuchung jener Reihen die Richtigkeit dieser Vermuthung strenge zu erweisen; ich gehe jedoch hierauf nicht ein, \Pg{332} weil man, wenn es auch gelänge, dadurch noch nicht dahin kommen würde, für jede \textit{einzelne} der beiden Functionen, als deren Quotient alsdann irgend eine \Auth{Abel}'sche Function sich darstellen ließe, eine analytische Definition zu gewinnen. Es tritt uns hier vielmehr eine Aufgabe entgegen, welche, so viel ich weiß, noch nicht allgemein behandelt worden, und doch für die Theorie der Functionen von besonderer Wichtigkeit ist.

Die einfachsten transcendenten Functionen sind solche, welche sich nach ganzen positiven Potenzen ihrer Argumente in \textit{beständig} convergirende Reihen entwickeln lassen und somit im Wesentlichen den Charakter der \textit{ganzen} rationalen Functionen besitzen. Nach ihnen kommen diejenigen, welche aus mehreren dieser Art in rationaler Weise zusammengesetzt und daher als Quotienten aus zweien dargestellt werden können. Man kann sie als transcendente Größen vom Charakter der \textit{gebrochenen} rationalen Functionen bezeichnen.

Oftmals aber ist eine Function in der Art definirt -- und so verhält es sich, der vorhergehenden Darstellung nach, mit den \Auth{Abel}'schen -- daß zwar die Möglichkeit gegeben ist, sobald jedes ihrer Argumente auf einen endlichen, übrigens beliebig groß anzunehmenden Bereich beschränkt wird, dieselbe in der Gestalt eines Bruches, dessen Zähler und Nenner nach ganzen positiven Potenzen der Argumente entwickelte Reihen sind, auszudrücken, während eine \textit{stäts} gültig bleibende Darstellungsform noch unbekannt ist. Angenommen nun, es sei eine derartige Function durch eine (algebraische) Differential-Gleichung definirt, (oder auch im Vereine mit andern durch mehrere solche), so kann man untersuchen, ob sie vielleicht zu den gebrochenen rationalen, in dem eben erklärten Sinne, gehöre. Hierfür aber reichen die gewöhnlichen Entwicklungs-Methoden nicht aus. Es handelt sich dann darum, zu entscheiden, ob man, nachdem in die gegebene Differential-Gleichung statt der gesuchten Function ein Bruch, dessen Zähler und Nenner noch zu bestimmende Größen sind, eingeführt worden, dieselbe in zwei andere, aus denen sie wieder folgt, so zerfällt werden könne, daß die genannten Größen beide den Charakter einer ganzen Function erhalten. Dazu kann man in vielen Fällen mit Hülfe eines allgemeinen Satzes gelangen, der verdient, bei dieser Gelegenheit entwickelt zu werden.

Wenn $f(\MF{u})$ eine Function von $\MF{u}$ ist, welche durch eine nur ganze positive Potenzen dieser Veränderlichen enthaltende und beständig convergirende Reihe dargestellt werden kann, so wird der Differential-Quotient \Pg{333}
\[
\frac{\partial^\lambda \log f(\MF{u})}{\partial \MF{u}^\lambda},
\]
wo $\lambda$ eine ganze positive Zahl bezeichnet, nur für solche Werthe von $\MF{u}$ unendlich groß, bei denen $f(\MF{u})$ verschwindet. Es sei $a$ einer dieser Werthe, so kann man setzen
\[
f(a+k) = gk^m + g_1 k^{m+1} + \dotsb,
\]
wo $m$ eine ganze positive Zahl bedeutet und $g$ nicht Null ist, und hat also
\[
\log f(a+k) = m\log k + \log g + \frac{g_1}{g}k + \dotsb,
\]
wo die nicht hingeschriebenen Glieder nur positive ganze Potenzen von $k$ enthalten; woraus folgt
\[
\biggl(\frac{\partial^\lambda \log f(\MF{u})}
            {\partial \MF{u}^\lambda}\biggr)_{\MF{u}=a+k}
= m\, \frac{\partial^\lambda \log k}{\partial k^\lambda}
+ \begin{gathered}
\text{\{Glieder mit nur positiven} \\
\text{\ ganzen Potenzen von $k$\},}
\end{gathered}
\]
welche Reihe convergirt, sobald der absolute Betrag von $k$ kleiner ist als eine gewisse Größe, auf deren nähere Bestimmung es nicht ankommt. Dieselbe Darstellung gilt aber auch für jeden andern Werth von $a$; nur ist dann $m = 0$.

Dieser Satz läßt sich nun in folgender Weise umkehren.

\begin{theorem}
Wenn eine eindeutige Function $\MF{F}(\MF{u})$ der unbeschränkt veränderlichen Größe $\MF{u}$ die Eigenschaft besitzt, daß
\[
\MF{F}(a+k),
\]
wo $a$ irgend einen besondern Werth von $\MF{u}$, $k$ aber eine Veränderliche bezeichnet, für hinlänglich kleine Werthe der letztern in eine convergirende Reihe von der Form
\[
m\, \frac{\partial^\lambda \log k}{\partial k^\lambda}
+ \Underset{\frakm = 0\dots \infty}{\mathbf{S}\, h_\frakm k^\frakm},
\]
wo $m$ entweder Null oder eine ganze positive Zahl bedeuten soll, entwickelbar ist; so läßt sich eine \so{beständig} convergirende Reihe
\[
   f_0\, \MF{u}^\mu
 + f_1\, \MF{u}^{\mu+1} + \dotsb
 + f_\frakm\, \MF{u}^{\mu+\frakm} + \dotsb
 = f(\MF{u}),
\]
in der $\mu$ den zu $a = 0$ gehörigen Werth von $m$ bezeichnet, dergestalt \Pg{334} bestimmen, daß
\[
\frac{\partial^\lambda \log f(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}(\MF{u})
\]
ist. Und zwar erhält man den allgemeinsten Ausdruck von $f(\MF{u})$, indem man, unter der Voraussetzung, daß für hinlänglich kleine Werthe von $\MF{u}$
\[
\MF{F}(\MF{u}) = \mu\, \frac{\partial^\lambda \log\MF{u}}{\partial \MF{u}^\lambda} +
\Underset{\frakm = 0 \dots \infty}
{\mathbf{S}\, \MF{F}_\frakm \MF{u}^\frakm}
\]
gefunden sei, die Formel
\[
\MF{u}^\mu \Powfr{e}{\mathbf{S}
\Bigl\{
\fnfrac{\MF{F}_\frakm\, \MF{u}^{\lambda+\frakm}}
       {(\frakm + 1)\dots(\frakm + \lambda)}
\Bigr\}
  + \MF{C}_0 + \MF{C}_1\MF{u} + \dotsb
  + \MF{C}_{\lambda - 1}\MF{u}^{\lambda-1}},
\]
in der $\MF{C}_0$, $\MF{C}_1$, $\dotsc,~\MF{C}_{\lambda-1}$ willkührliche Constanten bezeichnen, nach Potenzen von $\MF{u}$ entwickelt, wenn auch die dabei gebrauchte Reihe
\[
\mathbf{S}\,
\Biggl\{\frac{\MF{F}_\frakm \MF{u}^{\lambda+\frakm}}
             {(\frakm+1)\dots(\frakm + \lambda)}
\Biggr\}
\]
nicht für alle Werthe von $u$ convergirt.
\end{theorem}

\begin{beweis}
Es seien $a_1$, $a_2$, $\dotsc,~a_{\sigma}$ unter den Werthen von $\MF{u}$, für welche $\MF{F}(\MF{u})$ unendlich groß wird, diejenigen, die ihrem absoluten Betrage nach kleiner als eine beliebig angenommene Größe $\MF{U}$ sind, den Werth Null, wenn er auch zu denselben gehört, ausgeschlossen. Es ist leicht zu erweisen, daß es nur eine endliche Anzahl solcher Werthe geben kann. Denn sonst müßte sich in dem angegebenen Bereiche von $\MF{u}$ wenigstens \textit{ein} Werth $a$ finden, in dessen Nähe eine unbegränzte Menge derselben vorhanden wäre. Dann aber ließe sich $\MF{F}(a + k)$, wie klein auch $k$ angenommen werde, nicht nach ganzen Potenzen dieser Größe in eine convergirende Reihe entwickeln, die, wie doch vorausgesetzt wird, nur eine endliche Zahl Glieder mit negativen Potenzen von $k$ enthält. Bezeichnet man nun mit $m_1$, $m_2$, $\dotsc,~m_{\sigma}$ die zu $a_1$, $a_2$, $\dotsc,~a_{\sigma}$ gehörigen Werthe der Zahl $m$ in den Entwicklungen von
\[
\MF{F}(a_1+k), \quad \MF{F}(a_2+k), \quad \dotsc, \quad \MF{F}(a_\sigma+k),
\]
und setzt
\[
\MF{u}^\mu
\biggl(1-\frac{\MF{u}}{a_1}\biggr)^{m_1}
\biggl(1-\frac{\MF{u}}{a_2}\biggr)^{m_2} \dotsm
\biggl(1-\frac{\MF{u}}{a_\sigma}\biggr)^{m_\sigma} = \pi(\MF{u}),
\]
so hat man nach dem oben Bemerkten
\[
\biggl(
  \frac{\partial^\lambda \log\pi(\MF{u})}{\partial\MF{u}^\lambda}
\biggr)_{\MF{u}=a+k}\kern -1em
= m\, \frac{\partial^\lambda \log k}{\partial k^\lambda}
+ \text{\{Glieder mit ganzen positiven Potenzen von $k$\},}
\]
\Pg{335} wo $m = \mu$, $m_1$, $m_2$, $\dotsc,~m_\sigma$ ist für $a = 0$, $a_1$, $a_2$, $\dotsc,~a_\sigma$, und Null für jeden andern Werth von $a$. Setzt man daher
\[
\MF{F}(\MF{u}) - \frac{\partial^\lambda\log\pi(\MF{u})}
                      {\partial\MF{u}^\lambda} = \MF{F}_1(\MF{u}),
\]
so ist $\MF{F}_1(a+k)$ bei jedem Werthe von $a$, dessen absoluter Betrag kleiner als $\MF{U}$ ist, in eine nur ganze positive Potenzen von $k$ enthaltende Reihe entwickelbar. Daraus folgt, daß $\MF{F}_1(\MF{u})$, so lange der absolute Betrag von $\MF{u}$ unterhalb der genannten Gränze bleibt, stäts einen endlichen Werth hat und sich continuirlich mit $\MF{u}$ ändert. Dasselbe gilt von $\smfrac{\partial\MF{F}_1(\MF{u})}{\partial \MF{u}}$ (so wie von den höhern Differential-Coefficienten dieser Function). Nach einem \Auth{Cauchy}'schen Satze läßt sich daher $\MF{F}_1(\MF{u})$ für alle jene Werthe von $\MF{u}$ durch eine convergirende Reihe
\[
\Underset{\frakm=0\dots\infty}
         {\mathbf{S}\, \MF{G}_\fraka\Sic{57} \MF{u}^\frakm}
\]
darstellen. Wird daher
\[
f_1(\MF{u}) = \pi(\MF{u})\, \Powfr{e}{\mathbf{S}\,
  \Bigl\{\fnfrac{\MF{G}_\frakm \MF{u}^{\lambda+\frakm}}
        {(\frakm+1)\dotsm(\frakm+\lambda)}\Bigr\}}
\]
gesetzt, so ist $f_1(\MF{u})$ in eine, jedenfalls für dieselben Werthe von $\MF{u}$ convergirende Reihe von der Form
\[
f_1(\MF{u}) = \MF{u}^\mu +
\Underset{\frakm=0\dots\infty}
         {\mathbf{S}\,\Atop{1}{f}_\frakm \MF{u}^{\lambda+\frakm}\Sic{58}}
\]
entwickelbar,\footnote{S.~die Sätze des §.~7.\ der Abhandlung über die Facultäten.} und man hat
\[
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda} =
\frac{\partial^\lambda \log \pi(\MF{u})}{\partial \MF{u}^\lambda} +
\MF{F}_1(\MF{u}) = \MF{F}(\MF{u}).
\]
Nun kann man aber, wenn $\MF{u}$ dem absoluten Betrage nach kleiner als jede der Größen $a_1$, $a_2$, $\dotsc,~a_\sigma$ ist, $\MF{F}(\MF{u})$ durch eine convergirende Reihe
\[
\mu\frac{\partial^\lambda \log \MF{u}}{\partial \MF{u}^\lambda} +
\mathbf{S}\, \MF{F}_\frakm \MF{u}^\frakm
\]
ausdrücken, wo $\mu$ Null oder eine ganze positive Zahl ist. Nimmt man daher für $f(\MF{u})$ die aus der Entwicklung des Ausdrucks
\[
\MF{u}^\mu \Powfr{e}{\mathbf{S}\, \Bigl\{
\fnfrac{\MF{F}_\frakm \MF{u}^{\lambda+\frakm}}
       {(\frakm+1)\dotsm(\frakm+\lambda)}\Bigr\}
  + \MF{C}_0 + \MF{C}_1 \MF{u} + \dotsb
  + \MF{C}_{\lambda-1}\MF{u}^{\lambda-1}}
\]
hervorgehende Reihe, so convergirt dieselbe sicher bei den eben genannten \Pg{336} Werthen von $\MF{u}$, und man hat für dieselben
\[
\frac{\partial^\lambda\log f(\MF{u})}{\partial\MF{u}^\lambda}
  = \MF{F}(\MF{u}),
\]
und mithin auch
\[
\frac{\partial^\lambda \log   f(\MF{u})}{\partial \MF{u}^\lambda} =
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda},
\]
woraus durch Integration
\begin{align*}
  \log f(\MF{u})
  &= \log f_1(\MF{u}) + \MF{C}'_0 + \MF{C}'_1 \MF{u} + \dotsb
                      + \MF{C}'_{\lambda-1}\MF{u}^{\lambda-1}, \\
  f(\MF{u})
  &= f_1(\MF{u})\centerdot \Pow{e}{\MF{C}'_0 + \MF{C}'_1 \MF{u} + \dotsb
                            + \MF{C}'_{\lambda-1} \MF{u}^{\lambda-1}}
\end{align*}
folgt, wo $\MF{C}'_0$, $\MF{C}'_1$, $\dotsc,~\MF{C}'_{\lambda-1}$ gleich $\MF{C}_0$, $\MF{C}_1$, $\dotsc,~\MF{C}_{\lambda-1}$ Constanten sind, und aus den für $f(\MF{u})$ und $f_1(\MF{u})$ aufgestellten Ausdrücken sofort erhellt, daß man, wenn
\[
  \log \biggl( \frac{\pi(\MF{u})}{\MF{u}^\mu}\biggr)
= c_1\, \MF{u} + c_2\, \MF{u}^2 + \dotsb
\]
ist,
\[
\MF{C}'_0 + \MF{C}'_1 \MF{u} + \dotsb
          + \MF{C}'_{\lambda-1}\MF{u}^{\lambda-1}
=
\MF{C}_0 + \MF{C}_1 \MF{u} + \dotsb
         + \MF{C}_{\lambda-1}\MF{u}^{\lambda-1}
         - c_1 \MF{u} - \dotsb - c_{\lambda-1}\MF{u}^{\lambda-1}
\]
hat. Der Exponential-Factor in dem vorstehenden Ausdrucke von $f(\MF{u})$ läßt sich aber nach Potenzen von $\MF{u}$ in eine beständig convergirende Reihe entwickeln; folglich muß auch das Product aus derselben und der Reihe für $f_1(\MF{u})$, das heißt die mit $f(\MF{u})$ bezeichnete Reihe convergiren, sobald der absolute Werth von $\MF{u}$ kleiner als $\MF{U}$ ist. Aber $\MF{U}$ kann beliebig groß angenommen werden, während die Coefficienten von $f(\MF{u})$ stäts dieselben bleiben, welchen Werth auch $\MF{U}$ haben möge. Mithin muß die Reihe für $f(\MF{u})$ eine \textit{beständig} convergirende sein, wenn auch die bei der Bildung ihrer Coefficienten gebrauchte
\[
\mathbf{S}\, \Biggl\{
\frac{\MF{F}_\frakm \MF{u}^{\lambda + \frakm}}
     {(\frakm + 1)\dots(\frakm + \lambda)}\Biggr\}
\]
es nicht ist.

Zugleich sieht man aus der vorhergehenden Darstellung, daß die aufgestellte Formel den allgemeinsten Ausdruck der Function $f(\MF{u})$ liefert. Denn gesetzt, es sei $f_0(\MF{u})$ irgend eine andere, welche auch der Differential-Gleichung
\[
\frac{\partial^\lambda \log f_0(\MF{u})}{\partial \MF{u}^\lambda}
= \MF{F}(\MF{u})
\]
genügt, so muß, wie gezeigt,
\[
f_0(\MF{u}) = f(\MF{u})\, \Pow{e}{\chi(\MF{u})}
\]
sein, wo $\chi(\MF{u})$ eine ganze Function $(\lambda-1)$ten Grades bedeutet, wonach $f_0(\MF{u})$ in dem für $f(\MF{u})$ gegebenen Ausdrucke mit einbegriffen ist.
\end{beweis}

\Pg{337} \so{Anmerkung}. Hätte die Function $\MF{F}(\MF{u})$ nicht für \textit{alle} Werthe von $\MF{u}$, sondern nur für alle dem absoluten Betrage nach unterhalb einer gewissen Gränze liegenden, die angegebenen Eigenschaften; so folgt aus dem vorstehenden Beweise, daß die auf die angezeigte Weise gebildete Reihe $f(\MF{u})$ jedenfalls für die bezeichneten Werthe von $\MF{u}$ convergent sein und der Differential-Gleichung $\smfrac{\partial^\lambda f(\MF{u})\Sic{59}}{\partial \MF{u}^\lambda} = \MF{F}(\MF{u})$ genügen würde.

Der bewiesene Satz kann nun, wenn zwischen zwei veränderlichen Größen $x$ und $\MF{u}$ eine algebraische Differential-Gleichung besteht, dazu gebraucht werden, um zu entscheiden, ob sich wirklich $x$ als eine Function von $\MF{u}$, die den Charakter einer ganzen oder gebrochenen rationalen hat, betrachten lasse, und um, wenn das Letztere der Fall ist, zur Bestimmung des Zählers und des Nenners \textit{zwei} Differential-Gleichungen zu ermitteln. Denn immer wird sich aus der gegebenen Differential-Gleichung für irgend einen $\lambda$ten Differential-Coefficienten von $\log x$ ein Ausdruck von der Form
\[
\frac{\partial^\lambda \log x}{\partial \MF{u}^\lambda} =
\MF{F}\biggl(\MF{u},\ x,\ \frac{\partial x}{\partial \MF{u}},\ \dotsc,\
\frac{\partial^{\lambda-1}x}{\partial \MF{u}^\lambda}\biggr)\Sic{60}
\]
herleiten lassen, wo $\MF{F}$ eine rationale Function von $x$, $\smfrac{\partial x}{\partial \MF{u}}$ u.~s.~w.\ bezeichnen soll, deren Coefficienten Constanten oder eindeutige analytische Functionen von $\MF{u}$ sind. Wenn nun $x$ in der Gestalt
\[
\frac{f_1(\MF{u})}{f_2(\MF{u})}\;,
\]
wo unter $f_1(\MF{u})$, $f_2(\MF{u})$ zwei nach ganzen positiven Potenzen von $\MF{u}$ in beständig convergirende Reihen entwickelbare Functionen zu verstehen sind, darstellbar sein soll, so muß, indem dann
\[
\frac{\partial^\lambda \log x}{\partial \MF{u}^\lambda} =
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda} -
\frac{\partial^\lambda \log f_2(\MF{u})}{\partial \MF{u}^\lambda}
\]
ist, $\MF{F}$ sich auf die Form $\MF{F}_1 - \MF{F}_2$ in der Art bringen lassen, daß $\MF{F}_1$, $\MF{F}_2$ Functionen von der in dem aufgestellten Satze beschriebenen Art sind. Gelingt es nun, $\MF{F}$ in dieser Weise umzuformen, wo denn im Allgemeinen $\MF{F}_1$, $\MF{F}_2$ Functionen von $\MF{u}$, $x$, $\smfrac{\partial x}{\partial \MF{u}}$, $\dotsc$, $\smfrac{\partial^{\lambda-1}x}{\partial \MF{u}^{\lambda-1}}$ sein werden, und der Nachweis, daß sie die in Rede stehende Beschaffenheit haben, mit Hülfe dessen, was hinsichtlich des zwischen $x$ und $\MF{u}$ bestehenden Abhängigkeits-Verhältnisses aus der gegebenen Differential-Gleichung folgt, oder sonst bekannt ist, \Pg{338} geliefert werden muß; so kann man
\[
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}_1, \quad
\frac{\partial^\lambda \log f_2(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}_2
\]
setzen, und dann, indem man für $x$ diejenige Entwicklung nach Potenzen von $\MF{u}$ sucht, welche für hinlänglich kleine Werthe von $\MF{u}$ gilt, und hierauf die entsprechenden Entwicklungen von $\MF{F}_1$, $\MF{F}_2$ ausführt, die Reihen für $f_1(\MF{u})$, $f_2(\MF{u})$ in der beschriebenen Weise bilden -- oder man kann auch, in $\MF{F}_1$, $\MF{F}_2$ $\smfrac{f_1(\MF{u})}{f_2(\MF{u})}$ statt $x$ einführend, aus den so sich ergebenden Gleichungen die Coefficienten der gesuchten Reihen, deren Form und beständige Convergenz ja bereits vor ihrer Entwicklung feststeht, nach irgend einer passenden Methode ableiten; worauf man bei gehöriger Constanten-Bestimmung $x=\smfrac{f_1(\MF{u})}{f_2(\MF{u})}$ haben wird.

Wenn man im Stande ist, von der Größe $x$ vor ihrer Entwicklung nachzuweisen, daß sie eine eindeutige Function von $\MF{u}$ ist, welche sich für alle in der Nähe eines beliebigen besondern Werthes $a$ liegenden Werthe dieses Arguments durch eine convergirende Reihe von der Form
\[
  \MF{A}_0\, (\MF{u}-a)^\mu + \MF{A}_1\,(\MF{u}-a)^{\mu+1}
+ \MF{A}_2\, (\MF{u}-a)^{\mu+2} + \dotsb,
\]
wo $\mu$ eine ganze (positive oder negative) Zahl bedeutet, ausdrücken läßt; genügt es\Sic{61}, $\MF{F}$ als die Differenz zweier andern ähnlich gebildeten Ausdrücke $\MF{F}_1$, $\MF{F}_2$ darzustellen, von denen sich zeigen läßt, daß der erste nur für solche Werthe von $x$ unendlich groß werde, bei denen $x = 0$, der andere nur für diejenigen, bei denen $x = \infty$ wird -- und man kann überzeugt sein, \textit{daß die aus den Gleichungen
\[
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}_1
\qquad
\frac{\partial^\lambda \log f_2(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}_2
\]
auf die beschriebene Weise für $f_1(\MF{u})$, $f_2(\MF{u})$ sich ergebenden Reihen beständig convergent sein werden.}

Denn bei der angenommenen Beschaffenheit von $x$ hat man für jeden Werth von $a$
\begin{align*}
\biggl(\frac{\partial^\lambda \log x}
            {\partial \MF{u}^\lambda}\biggr)_{\MF{u}=a+k}
&= \pm m\, \frac{\partial^\lambda \log k}{\partial k^\lambda}
 +
 \begin{aligned}
   &\text{\{Glieder mit nur ganzen} \\
   &\quad\text{positiven Potenzen von $k$\}}
 \end{aligned} \\
&= \MF{F}_1(a+k) - \MF{F}_2(a+k),
\end{align*}
wo $m$ eine ganze positive Zahl ist, wenn für $\MF{u} = a$ $x = 0$ oder ${}= \infty$ wird, und das obere Zeichen im ersten, das untere im andern Falle gilt, während \Pg{339} man $m = 0$ für jeden andern Werth von $a$ hat. Ferner geben $\MF{F}_1$, $\MF{F}_2$, wenn man in denselben $\MF{u} = a+k$ setzt und nach Potenzen von $k$ entwickelt, Reihen mit nur ganzen Potenzen von $k$, wobei jedoch, da $\MF{F}_1$ und $\MF{F}_2$ für keinen Werth von $\MF{u}$ beide unendlich groß werden, niemals in beiden zugleich negative Potenzen von $k$ vorkommen können. Daher folgt aus der vorstehenden Gleichung, wenn $\MF{F}_1(a) = \infty$ ist, (indem man mit $(k)$ eine Reihe von der Form $h_0+h_1\, k+h_2\, k^2 + \dotsb$ andeutet)
\[
\MF{F}_1(a+k) = m\frac{\partial^\lambda \log k}{\partial k^\lambda} + (k),
\quad
\MF{F}_2(a+k) = (k);
\]
und wenn $\MF{F}_2(a) = \infty$,
\[
\MF{F}_2(a+k) = m\frac{\partial^\lambda \log k}{\partial k^\lambda} + (k), \quad
\MF{F}_1(k)\Sic{62} = (k),
\]
während man für jeden andern Werth von $a$
\[
\MF{F}_1(a+k) = (k), \quad \MF{F}_2(a+k) = (k)
\]
hat. Es besitzen also $\MF{F}_1(\MF{u})$, $\MF{F}_2(\MF{u})$ die bei dem entwickelten Satze für die Function $\MF{F}(\MF{u})$ vorausgesetzte Beschaffenheit.

Wenn sich nur nachweisen ließe, daß man $x$ für alle Werthe von $\MF{u}$, die dem absoluten Betrage nach unterhalb einer gewissen Gränze liegen, als eine Function dieser Veränderlichen von der angegebenen Beschaffenheit anzusehen habe; so würde man, in der beschriebenen Weise verfahrend, zu einer jedenfalls für alle jene Werthe von $\MF{u}$ geltenden Darstellung von $x$ gelangen.

Sind für mehrere Functionen $x_1$, $x_2$, $\dotsc$\ von $\MF{u}$ eben so viele algebraische Differential-Gleichungen gegeben, so kann man bei deren Entwicklung in ganz ähnlicher Weise verfahren. Auch ist es möglich, in dem Falle, wo es sich um Functionen von mehr als einem Argumente handelt, die Untersuchung auf den hier betrachteten zurückzuführen, wie dies an dem Beispiel der \Auth{Abel}'schen Functionen wird gezeigt werden. Ich halte es jedoch für zweckmäßig, zuvor die Fruchtbarkeit des im Vorhergehenden entwickelten Princips für die Darstellung der eindeutigen Functionen in seiner Anwendung auf die \textit{elliptischen} Transcendenten klar zu machen.

\Sect{8}{§.~8.}{Zur Theorie der elliptischen Functionen.}{§ 8 Zur Theorie der elliptischen Functionen}

Die in (\Go{\Here-s-1}{§.~1} -- 4.) behandelten Differential-Gleichungen reduciren sich für $\varrho = 1$ auf eine einzige, und zwar, wenn man in diesem Falle $\MF{u}$, $x$ statt \Pg{340} $\MF{u}_1$, $x_1$ schreibt, und
\[
\MF{A}_0 = \frac{1}{a_3 - a_1}
\]
nimmt, so daß man
\[
\tag{1.}
\MF{R}(x) = \frac{(x-a_1)(x-a_2)(x-a_3)}{a_3-a_1},\
\MF{P}(x) = x-a_1,\ \MF{Q}(x) = \frac{(x-a_2)(x-a_3)}{a_3-a_1}
\]
hat, auf die folgende
\[
\tag{2.}
d\MF{u} = \frac{1}{2}\, \frac{dx}{\sqrt{ \MF{R}(x)}}.
\]
Nach den Schlußformeln des \Go{\Here-s-4}{§.~4}. kann man, bei der Annahme, daß $x=a_1$ werde für $\MF{u} = 0$, die erstere Größe in der Form
\[
\tag{3.}
x = a_1 + (a_2 - a_1)\, \al^2 (\MF{u})_1
\]
ausdrücken, wo $\al(\MF{u})_1$ eine eindeutige Function des unbeschränkt veränderlichen Arguments $\MF{u}$ bezeichnet, wobei dann
\[
\tag{4.}
\sqrt{ \MF{R}(x)} = (a_2-a_1)\al(\MF{u})_1 \frac{\partial \al(\MF{u})_1}{\partial \MF{u}}
\]
zu nehmen ist, und man ferner
\[
\tag{5.}
\left\{\begin{aligned}
  a_2 - x &= (a_2 - a_1)\, \al^2(\MF{u})_2, &
  a_3 - x &= (a_3 - a_1)\, \al^2(\MF{u})_3, \\
  \al^2(\MF{u})_2 &= 1 - \al^2(\MF{u})_1, &
  \al^2(\MF{u})_3 &= 1 - \frac{a_3-a_2\Sic{63}}{a_3-a_1} \al^2(\MF{u})_1
\end{aligned}\right.
\]
hat, wo $\al(\MF{u})_2$, $\al(\MF{u})_3$ Functionen derselben Art wie $\al(\MF{u})_1$ sind. Für hinlänglich kleine Werthe von $\MF{u}$ haben $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ die Form
\[
\tag{6.}
\left\{\begin{alignedat}{10}
  \al(\MF{u})_1 &= \MF{u} && {}+ f_1\, \MF{u}^3 && {}+ f_2\, \MF{u}^5 && {}+ \dotsb +
    f_\frakm\, \MF{u}^{2\frakm-1}\Sic{64} + \dotsb
  \\
  \al(\MF{u})_2 &= 1 && {}+ g_1\, \MF{u}^2 && {}+ g_2\, \MF{u}^4 && {}+ \dotsb +
    g_\frakm\, \MF{u}^{2\frakm} + \dotsb
  \\
  \al(\MF{u})_3 &= 1 && {}+ h_1\, \MF{u}^2 && {}+ h_2\, \MF{u}^4 && {}+ \dotsb +
    h_\frakm\, \MF{u}^{2\frakm} + \dotsb,
\end{alignedat}\right.
\]
wo die Coefficienten der unendlichen Reihen rational aus $a_1$, $a_2$, $a_3$ (welche Größen beliebige complexe Werthe haben können) zusammengesetzt werden. Und wenn man für den absoluten Betrag von $\MF{u}$ irgend eine beliebig anzunehmende Gränze, die er nicht überschreiten soll, festsetzt, so kann man $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ in der Form
\[
\tag{7.}
\left\{\begin{aligned}
  \al(\MF{u})_1 &=
    \frac{\MF{u} + \MF{F}_1\, \MF{u}^3 + \dots + \MF{F}_\frakm\, \MF{u}^{2\frakm-1}\Sic{65} + \dotsb}
         {1 + \MF{E}_1\, \MF{u}^2 + \dots + \MF{E}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
  \\[1ex]
  \al(\MF{u})_2 &=
    \frac{1 + \MF{G}_1\, \MF{u}^2 + \dots + \MF{G}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
         {1 + \MF{E}_1\, \MF{u}^2 + \dots + \MF{E}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
  \\[1ex]
  \al(\MF{u})_3 &=
    \frac{1 + \MF{H}_1\, \MF{u}^2 + \dots + \MF{H}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
         {1 + \MF{E}_1\, \MF{u}^2 + \dots + \MF{E}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
\end{aligned}\right.
\]
\Pg{341} ausdrücken, wo die unendlichen Reihen
\[
\MF{u} + \MF{F}_1\, \MF{u}^3 + \dotsb, \quad
1 + \MF{G}_1\, \MF{u}^2 + \dotsb, \quad
1 + \MF{H}_1\, \MF{u}^2 + \dotsb, \quad
1 + \MF{E}_1\, \MF{u}^2 + \dotsb,
\]
deren Coefficienten gleichfalls rational aus $a_1$, $a_2$, $a_3$ zusammengesetzt werden, für alle Werthe von $\MF{u}$ innerhalb des auf die angegebene Weise begränzten Bereiches convergiren.

Dieses vorausgesetzt werde die Gleichung (2.) auf die Form
\[
\tag{8.}
\biggl(\frac{dx}{d\MF{u}}\biggr)^2 = 4 \MF{R}(x)
\]
gebracht, so folgt
\begin{gather*}
\tag{9.}
\frac{d^2 x}{d \MF{u}^2} = 2 \MF{R}'(x),
\\[1ex]
\tag{10.}
\frac{(x-a_1)\, d^2 x - dx\,dx}{2(x-a_1)^2\, d\MF{u}^2} =
\frac{\MF{R}'(x)}{x-a_1} - \frac{2\MF{R}(x)}{(x-a_1)^2}.
\end{gather*}
Aber
\begin{align*}
     \frac{\MF{R}'(x)}{x-a_1}
  &= \frac{\MF{R}'(a_1)}{x-a_1} + \MF{R}''(a_1)
   + \tfrac{1}{2}\MF{R}'''(a_1)(x-a_1) \\[1ex]
   - \frac{2\MF{R}(x)}{(x-a_1)^2} &=
     \frac{-2\MF{R}'(a_1)}{x-a_1} - \MF{R}''(a_1)
   - \tfrac{1}{3}\MF{R}'''(a_1)(x-a_1),
\end{align*}
und daher, indem $\MF{R}'''(a_1)=\dfrac{6}{a_3-a_1}$ ist,
\[
\tag{11.}
\frac{1}{2}\, \frac{d^2 \log(x-a_1)}{d\MF{u}^2} =
\frac{x-a_1}{a_3-a_1} - \frac{\MF{R}'(a_1)}{x-a_1}.
\]
Nimmt man $a_2$, $a_3$ statt $a_1$, so erhält man ebenso
\begin{alignat*}{4}
  \tag{12.}
  \frac{1}{2}\, \frac{d^2 \log(x-a_2)}{d\MF{u}^2} &=
  \frac{x-a_2}{a_3-a_1} - \frac{\MF{R}'(a_2)}{x-a_2} &&=
  \frac{x-a_1}{a_3-a_1} - \frac{\MF{R}'(a_2)}{x-a_2} - \frac{a_2-a_1}{a_3-a_1}\;,
  \\[1ex]
  \tag{13.}
  \frac{1}{2}\, \frac{d^2 \log(x-a_3)}{d\MF{u}^2} &=
  \frac{x-a_2\Sic{66}}{a_3-a_1} - \frac{\MF{R}'(a_3)}{x-a_3} &&=
  \frac{x-a_1}{a_3-a_1} - \frac{\MF{R}'(a_3)}{x-a_3} - 1.
\end{alignat*}
Führt man nun in diese Gleichungen $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ ein, und setzt
\[
\tag{14.}
\frac{a_2-a_1}{a_3-a_1} = k^2, \quad
\frac{a_3-a_2}{a_3-a_1} = 1 - k^2,
\]
so finden sich, indem
\begin{gather*}
  \MF{R}'(a_1) = a_2-a_1, \quad
  \MF{R}'(a_2) = \frac{(a_2-a_1)(a_2-a_3)}{a_3-a_1} = -(a_2-a_1)(1-k^2),
  \\
  \MF{R}'(a_3) = (a_3-a_2) = (a_3-a_1)(1-k^2)
\end{gather*}
ist, die folgenden \Pg{342}
\begin{alignat*}{4}
  \tag{15.}
  \frac{d^2\log\al(\MF{u})_1}{d\MF{u}^2} &=
    k^2\al^2(\MF{u})_1 - \frac{1}{\al^2(\MF{u})_1} &&=
    - \frac{1}{\mspace{10mu} \al^2(\MF{u})_1 \mspace{10mu}}
    - \bigl( -k^2\al^2(\MF{u})_1 \bigr),
  \\[1ex]
  \tag{16.}
  \frac{d^2\log\al(\MF{u})_2}{d\MF{u}^2} &=
    k^2\al^2(\MF{u})_1 - \frac{1-k^2}{\al^2(\MF{u})_2} - k^2 &&=
    - \frac{\al^2(\MF{u}_3)\Sic{67}}
    {\mspace{10mu} \al^2(\MF{u})_2 \mspace{10mu}}
    - \bigl( -k^2\al^2(\MF{u})_1 \bigr),
  \\[1ex]
  \tag{17.}
  \frac{d^2\log\al(\MF{u})_3}{d\MF{u}^2} &=
    k^2\al^2(\MF{u})_1 + \frac{1-k^2}{\al^2(\MF{u})_3} - 1 &&=
    - \frac{k^2\al^2(\MF{u})_2}{\al^2(\MF{u})_3}
    - \bigl( -k^2\al^2(\MF{u})_1 \bigr).
\end{alignat*}
Indem nun
\begin{alignat*}{8}
- \frac{1}{\al^2(\MF{u})_1} &= \infty
\text{ wird nur für solche Werthe von}\ &&\MF{u}, \text{ die } \al^2(\MF{u})_1 &&= 0 &\text{ machen},
\intertext{und}
- k^2\al^2(\MF{u})_1 &= \infty
\phantom{\ w}\rlap{--}\phantom{ird\ }\rlap{--}\phantom{nur\ }\rlap{--}\phantom{fur\ s}\rlap{--}\phantom{olche\ }\rlap{\ --}\phantom{Werth}\rlap{--}
&& \MF{u},
\text{ die } \al^2(\MF{u})_1 &&= \infty & - \quad,
\end{alignat*}
so kann man, nach dem im vorhergehenden §.\ bewiesenen Lehrsatze, zwei Functionen $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, \textit{die sich nach ganzen positiven Potenzen von $\MF{u}$ in beständig convergirende Reihen entwickeln lassen}, bestimmen, welche die Gleichungen
\begin{align*}
  \tag{18.}
  \frac{d^2\log\Alrm(\MF{u})}{d\MF{u}^2} = -k^2\al^2(\MF{u})_1 \\[1ex]
  \tag{19.}
  \frac{d^2\log\Alrm(\MF{u})_1}{d\MF{u}^2} = - \frac{1}{\al^2(\MF{u})_1}
\end{align*}
befriedigen. Ebenso giebt es, weil
\begin{gather*}
-k^2\al^2(\MF{u})_1 = k^2\bigl( \al^2(\MF{u})_2 - 1 \bigr) = \infty
\quad\text{wird nur für solche Werthe von $\MF{u}$,}
\\
\text{für die $\al^2(\MF{u})_2 = \infty$ ist,}
\\
- \frac{1-k^2}{\al^2(\MF{u})_2} - k^2 = \infty
\quad\text{wird nur für solche Werthe von $\MF{u}$,}
\\
\text{für die $\al^2(\MF{u})_2 = 0$ ist,}
\intertext{und}
-k^2\al^2(\MF{u})_1 = \al^2(\MF{u})_3 - 1 = \infty
\quad\text{wird nur für solche Werthe von $\MF{u}$,}
\\
\text{für die $\al^2(\MF{u})_3 = \infty$ ist,}
\\
\frac{1-k^2}{\al^2(\MF{u})_3} - 1 = \infty
\quad\text{wird nur für solche Werthe von $\MF{u}$,}
\\
\text{für die $\al^2(\MF{u})_3 = 0$ ist,}
\end{gather*}
noch zwei Functionen $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ von derselben Art wie $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, welche den Gleichungen
\begin{alignat*}{6}
  \tag{20.}
  \frac{d^2\log\Alrm(\MF{u})_2}{d\MF{u}^2} ={} & {}- &&
   \frac{1-k^2}{\al^2(\MF{u})_2} - k^2 &&=
    - \frac{\al^2(\MF{u})_3}{\al^2(\MF{u})_2}
  \\[1ex]
  \tag{21.}
  \frac{d^2\log\Alrm(\MF{u})_3}{d\MF{u}^2} ={} & &&
    \frac{1-k^2}{\al^2(\MF{u})_3} - 1 &&=
    - \frac{k^2\al^2(\MF{u})_2}{\al^2(\MF{u})_3}
\end{alignat*}
\Pg{343} genügen. Um dieselben darzustellen hat man die Functionen auf der rechten Seite dieser 4 Differential-Gleichungen nach Potenzen von $\MF{u}$ in Reihen zu entwickeln, die bei hinlänglich kleinen Werthen von $\MF{u}$ convergiren, wodurch man, nach den Formeln~(6.),
\[
\tag{22.}
\left\{\begin{aligned}
  -k^2\al^2(\MF{u})_1
  &= \mathbf{S}\, \MF{P}_\frakm \MF{u}^{2\frakm + 2},
  &- \frac{1}{\al^2(\MF{u})_1}
  &= -\frac{1}{\MF{u}^2} + \mathbf{S}\, \MF{P}'_\frakm \MF{u}^{2\frakm},
  \\[1ex]
  - \frac{1-k^2}{\al^2(\MF{u})_2} - k^2
  &= \mathbf{S}\,
    \Underset{\frakm=0\dots\infty\strut}{\MF{P}''_\frakm \MF{u}^{2\frakm},}
  & \frac{1-k^2}{\al^2(\MF{u})_3} - 1
  &= \mathbf{S}\, \MF{P}'''_\frakm \MF{u}^{2\frakm}
\end{aligned}\right.
\]
erhält; und kann dann für $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ die aus der Entwicklung der Ausdrücke
\[
\tag{23.}
\left\{\begin{aligned}
  \Powfr{e}{\mathbf{S}\, \Bigl\{
        \fnfrac{\MF{P}_\frakm\,    \MF{u}^{2\frakm+4}}
               {(2\frakm+3)(2\frakm+4)}\Bigr\}}, &&
  \MF{u} \Powfr{e}{\mathbf{S}\, \Bigl\{
        \fnfrac{\MF{P}'_\frakm\,   \MF{u}^{2\frakm+2}}
               {(2\frakm+1)(2\frakm+2)}\Bigr\}}
  \\[1ex]
  \Powfr{e}{\mathbf{S}\, \Bigl\{
        \fnfrac{\MF{P}''_\frakm\,  \MF{u}^{2\frakm+2}}
               {(2\frakm+1)(2\frakm+2)}\Bigr\}}, &&
  \Powfr{e}{\mathbf{S}\, \Bigl\{
        \fnfrac{\MF{P}'''_\frakm\, \MF{u}^{2\frakm+2}}
               {(2\frakm+1)(2\frakm+2)}\Bigr\}}
\end{aligned}\right.
\]
hervorgehenden Reihen nehmen. Dann ist
\[
\tag{24.}
\left\{\begin{aligned}
    \frac{d^2 \log \al(\MF{u})_1}{d\MF{u}^2} &=
    \frac{d^2 \log \Alrm(\MF{u})_1}{d\MF{u}^2} -
    \frac{d^2 \log \Alrm(\MF{u})  }{d\MF{u}^2}
  \\[1ex]
    \frac{d^2 \log \al(\MF{u})_2}{d\MF{u}^2} &=
    \frac{d^2 \log \Alrm(\MF{u})_2}{d\MF{u}^2} -
    \frac{d^2 \log \Alrm(\MF{u})  }{d\MF{u}^2}
  \\[1ex]
    \frac{d^2 \log \al(\MF{u})_3}{d\MF{u}^2} &=
    \frac{d^2 \log \Alrm(\MF{u})_3}{d\MF{u}^2} -
    \frac{d^2 \log \Alrm(\MF{u})  }{d\MF{u}^2},
\end{aligned}\right.
\]
aus welchen Gleichungen man, mit Berücksichtigung des Umstandes, daß in den Entwicklungen von
\[
\frac{\Alrm(\MF{u})_1}{\Alrm(\MF{u})}, \qquad
\frac{\Alrm(\MF{u})_2}{\Alrm(\MF{u})}, \qquad
\frac{\Alrm(\MF{u})_3}{\Alrm(\MF{u})}
\]
nach Potenzen von $\MF{u}$ die Coefficienten von $\MF{u}^0$ und $\MF{u}^1$ dieselben sein müssen wie in den Reihen (6) für $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$,
\[
\tag{25.}
\al(\MF{u})_1 = \frac{\Alrm(\MF{u})_1}{\Alrm(\MF{u})} \qquad
\al(\MF{u})_2 = \frac{\Alrm(\MF{u})_2}{\Alrm(\MF{u})} \qquad
\al(\MF{u})_3 = \frac{\Alrm(\MF{u})_3}{\Alrm(\MF{u})}
\]
erhält. Man sieht also, \textit{daß man für $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$, sobald nur feststeht, daß sie eindeutige analytische Functionen von $\MF{u}$, in dem oben angegebenen Sinne, sind, unmittelbar aus den Differential-Gleichungen, durch welche sie definirt werden, zu Darstellungen gelangen kann, die für alle Werthe von $\MF{u}$ ihre Gültigkeit behalten}.

\Pg{344} Führt man die gefundenen Ausdrücke von $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ in die Gleichungen (18 -- 21) ein, so verwandeln sich dieselben in die folgenden:
\[
\tag{26.}
\left\{\begin{alignedat}{8}
  &\Alrm(\MF{u}) &&\frac{d^2\Alrm(\MF{u})}{d\MF{u}^2} && {}-
    \frac{d\Alrm(\MF{u})}{d\MF{u}} && \centerdot\frac{d\Alrm(\MF{u})}{d\MF{u}} && {}+
    k^2 \Alrm^2(\MF{u})_1 = 0
  \\[1ex]
  &\Alrm(\MF{u})_1 &&\frac{d^2\Alrm(\MF{u})_1}{d\MF{u}^2} && {}-
    \frac{d\Alrm(\MF{u})_1}{d\MF{u}} && \centerdot\frac{d\Alrm(\MF{u})_1}{d\MF{u}} && {}+
    \Alrm^2(\MF{u}) = 0
  \\[1ex]
  &\Alrm(\MF{u})_2 &&\frac{d^2\Alrm(\MF{u})_2}{d\MF{u}^2} && {}-
    \frac{d\Alrm(\MF{u})_2}{d\MF{u}} && \centerdot\frac{d\Alrm(\MF{u})_2}{d\MF{u}} && {}+
    \Alrm^2(\MF{u})_3 = 0
  \\[1ex]
  &\Alrm(\MF{u})_3 &&\frac{d^2\Alrm(\MF{u})_3}{d\MF{u}^2} && {}-
    \frac{d\Alrm(\MF{u})_3}{d\MF{u}} && \centerdot\frac{d\Alrm(\MF{u})_3}{d\MF{u}} && {}+
    k^2 \Alrm^2(\MF{u})_2 = 0,
\end{alignedat}\right.
\]
wobei zu bemerken ist, daß in Folge der Relationen (5.)
\[
\tag{27.}
\Alrm^2(\MF{u})_2 = \Alrm^2(\MF{u}) - \Alrm^2(\MF{u})_1, \quad
\Alrm^2(\MF{u})_3 = \Alrm^2(\MF{u}) - k^2 \Alrm^2(\MF{u})_1
\]
ist. Berücksichtigt man nun, daß die Reihen für $\Alrm (\MF{u})$ u.~s.~w.\ nach den Formeln~(23.) die Gestalt
\[
\tag{28.}
\left\{\begin{alignedat}{4}
  &\Alrm(\MF{u})   &&= 1 &&{}+ \MF{A}_2 \MF{u}^4 &&{}+ \dots + \MF{A}_\frakm \MF{u}^{2\frakm} + \dotsb
  \\[1ex]
  &\Alrm(\MF{u})_1 &&= \MF{u} &&{}+ \MF{B}_1 \MF{u}^3 &&{}+ \dots + \MF{B}_\frakm \MF{u}^{2\frakm + 1} + \dotsb
  \\[1ex]
  &\Alrm(\MF{u})_2 &&= 1 &&{}+ \MF{C}_1 \MF{u}^2 &&{}+ \dots + \MF{C}_\frakm \MF{u}^{2\frakm} + \dotsb
  \\[1ex]
  &\Alrm(\MF{u})_3 &&= 1 &&{}+ \MF{D}_1 \MF{u}^2 &&{}+ \dots + \MF{D}_\frakm \MF{u}^{2\frakm} + \dotsb
\end{alignedat}\right.
\]
haben, so ist ersichtlich, daß die Gleichungen (26.) zur Bestimmung der Coefficienten dieser Reihen hinreichen, und daß dieselben ganze Functionen von $k^{2}$ mit rationalen Zahl-Coefficienten sind.

Aus den Gleichungen (1 -- 5) folgt noch, wenn man
\[
\al(\MF{u})_1 = \sqrt{ \frac{x-a_1}{a_2-a_1} } = \xi
\]
setzt,
\[
\tag{29.}
\al(\MF{u})_2 = \sqrt{1-\xi^2}, \quad \al(\MF{u})_3 = \sqrt{1-k^2\xi^2}
\]
und
\[
\tag{30.}
\left\{\begin{aligned}
  \frac{d \al (\MF{u})_1}{d\MF{u}} &= \al (\MF{u})_2 \al (\MF{u})_3
  \\[1ex]
  \frac{d \al (\MF{u})_2}{d\MF{u}} &= -\al (\MF{u})_1 \al (\MF{u})_3
  \\[1ex]
  \frac{d \al (\MF{u})_3}{d\MF{u}} &= - k^2 \al (\MF{u})_1 \al (\MF{u})_2
  \\[1ex]
  d\MF{u} &= \frac{d\xi}{ \sqrt{1-\xi^2} \sqrt{1-k^2\xi^2} }.
\end{aligned}\right.
\]
Es sind also
\[
\al(\MF{u})_1 \quad \al(\MF{u})_2 \quad \al(\MF{u})_3
\]
\Pg{345} die von \Auth{Jacobi} mit
\[
\sin\am\MF{u} \qquad  \cos\am\MF{u} \qquad \varDelta\am\MF{u},
\]
und von \Auth{Gudermann} mit
\[
\sn\MF{u} \qquad \cn\MF{u} \qquad \dn\MF{u}
\]
bezeichneten \Defn{elliptischen Functionen}. Nach der vorstehenden Darstellung ist man im Stande, nicht nur gleich im Eingange der Theorie von denselben eine allgemeine, gleichmäßig auf alle reellen und imaginären Werthe des Arguments wie des Moduls sich erstreckende Definition zu geben, sondern sie auch sofort wirklich zu entwickeln, und zwar in einer stäts gültig bleibenden und den wahren analytischen Charakter dieser Größen klar hervortreten lassenden Form. Dadurch ist aber für die weitere Theorie derselben eine sichere Grundlage gewonnen, und namentlich die Schwierigkeit beseitigt, welche bei dem gewöhnlichen Verfahren, wenn man $\sin\am\MF{u}$ vermittelst der Gleichung
\[
\MF{u} = \int^{\sin \am \MF{u}}_0 \frac{d\xi}{\sqrt{ 1-\xi^2} \sqrt{ 1-k^2 \xi^2}}
\]
definirt, aus der \textit{Vieldeutigkeit} eines Integrals von dieser Form entspringt. Nachdem nämlich $\sin\am\MF{u}$ als eine eindeutige Function von $\MF{u}$ erkannt ist, hält es nicht schwer, den richtigen Sinn, in welchem die vorstehende Gleichung aufzufassen ist, festzustellen. Hierauf gehe ich aber hier nicht näher ein, indem dieser Gegenstand weiter unten für die \Auth{Abel}'schen Functionen überhaupt zur Sprache kommen muß. Dagegen möge schon jetzt erwähnt werden, daß von den Functionen $\Alrm(\MF{u})$ u.~s.~w.\ aus ein directer Weg zu den \Auth{Jacobi}'schen $\Theta$ Functionen führt, sowie überhaupt zu allen Darstellungen der elliptischen Transcendenten, die auf deren periodischem Verhalten beruhen.

Bei den Entwicklungen dieses §.\ habe ich, mit Rücksicht darauf, daß sie vorbereitend für die folgenden sein sollen, die für die \Auth{Abel}'schen Functionen überhaupt gewonnenen und aus dem \Auth{Abel}'schen Theoreme hervorgehenden Ergebnisse der bisherigen Untersuchungen vorausgesetzt. Es beruht aber die Anwendbarkeit des im vorhergehenden §.\ begründeten Entwicklungs-Verfahrens auf die Differential-Gleichung
\[
d\MF{u} = \frac{1}{2}\, \frac{dx}{\sqrt{ \MF{R}(x)}}
\]
wesentlich nur darauf, daß vorher \textit{Zweierlei} festgestellt sein muß. Zunächst \Pg{346} ist zu zeigen, daß sich für hinlänglich kleine Werthe von $\MF{u}$
\[
  \sqrt{ \frac{x-a_1}{a_2-a_1} }, \quad
  \sqrt{ \frac{a_2-x}{a_2-a_1} }, \quad
  \sqrt{ \frac{a_3-x}{a_3-a_1} }
\]
in Reihen von der unter (6.) aufgestellten Gestalt entwickeln lassen, und dann muß die Möglichkeit nachgewiesen werden, Ausdrücke von der Form
\[
\frac{p}{s}, \quad \frac{q}{s}, \quad \frac{r}{s}
\]
in denen $p$, $q$, $r$, $s$ ähnlich gestaltete, für alle Werthe von $\MF{u}$, die ihrem absoluten Betrage nach eine willkührlich angenommene Gränze nicht übersteigen, convergirende Reihen sein sollen, in der Art zu bestimmen, daß sie nach Potenzen von $\MF{u}$ entwickelt in jene drei Reihen übergehen. Denn dies reicht hin, um die Existenz eindeutiger analytischer Functionen $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$, durch welche $x$ und $\sqrt{ \MF{R}(x)}$ in der durch die Formeln (3, 4, 5) angegebenen Weise ausgedrückt werden können, zu erweisen. \textit{Beides läßt sich nun in der That durch bloße Betrachtung der aufgestellten Differential-Gleichung in aller Strenge bewerkstelligen; und man kann daher, unmittelbar von dieser Gleichung aus, ohne irgend eine andere Eigenschaft der elliptischen Functionen als bekannt vorauszusetzen, und bloß mit Hülfe allgemeiner Entwicklungs-Principien, zu der hier gegebenen Darstellung dieser Transcendenten gelangen.} Ich kann jedoch dieses, wie es mir scheint, wichtige Ergebniß hier nicht näher begründen, gedenke aber später darauf zurückzukommen, wenn es mir, was bisher noch nicht vollständig der Fall war, gelingen sollte, für die \Auth{Abel}'schen Functionen aller Ordnungen ein ähnliches Resultat zu erhalten. Es möge aber, da man bei den elliptischen Functionen so mancherlei Methoden versucht hat, erlaubt sein, bei dieser Gelegenheit noch ein anderes Verfahren anzudeuten, welches ich in einer bereits im Jahre 1840 verfaßten Prüfungsarbeit zur Entwicklung derselben angewandt habe, und das mir so einfach und elementar zu sein scheint, als man nur wünschen kann.

\Sect{9}{§.~9.}{Fortsetzung.}{§ 9 Fortsetzung}

Ausgehend von den Differential-Gleichungen
\[
\tag{1.}
\frac{d\xi}{d\MF{u}} = \eta \zeta, \quad
\frac{d\eta}{d\MF{u}} = - \xi \zeta, \quad
\frac{d\zeta}{d\MF{u}} = - k^2 \xi \eta,
\]
welche, wenn man noch hinzufügt, daß für $\MF{u}=0$, $\xi=0$, $\eta=1$, $\zeta=1$ \Pg{347} sein sollen, zu den folgenden
\[
\tag{2.}
d\MF{u} = \frac{d\xi}{\sqrt{1-\xi^2} \sqrt{1-k^2\xi^2}}\;, \qquad
\sqrt{1-\xi^2} = \eta, \quad \sqrt{1-k^2\xi^2} = \zeta
\]
führen, kann man $\xi$, $\eta$, $\zeta$ zunächst in der Form gewöhnlicher Potenzreihen
\[
\tag{3.}
\xi = \MF{u} + f_1 \MF{u}^3 + \dotsb, \
\eta = 1+g_1 \MF{u}^2 + \dotsb, \
\zeta = 1 + h_1 \MF{u}^2 + \dotsb \
\text{(S. Gl.\ 6 d.\ v.\ §.)}
\]
entwickeln, deren Coefficienten ganze Functionen von $k^2$ sind. Es ist leicht nachzuweisen, daß dieselben für alle Werthe von $\MF{u}$, deren absoluter Betrag unter einer gewissen Größe $\MF{U}$, deren genauere Kenntniß nicht erforderlich ist, bleibt, unbedingt convergiren. Beschränkt man nun $\MF{u}$ zunächst auf diese Werthe, so stellen die Reihen eindeutige Functionen von $\MF{u}$ dar, die jetzt nach \Auth{Gudermann} mit
\[
\sn\MF{u} \qquad \cn\MF{u} \qquad \dn\MF{u}
\]
bezeichnet werden mögen.

Nun hat man die Formeln herzuleiten, vermittelst welcher, wenn
\[
\MF{u} = \MF{v} + \MF{w}
\]
ist,
\[
\sn\MF{u},\ \cn\MF{u},\ \dn\MF{u} \quad\text{durch}\quad
\sn\MF{v},\ \cn\MF{v},\ \dn\MF{v},\ \sn\MF{w},\ \cn\MF{w},\ \dn\MF{w}
\]
ausgedrückt werden können, nämlich
\[
\tag{4.}
\left\{\begin{aligned}
  \sn\MF{u} &= \frac{\sn\MF{v}\, \cn\MF{w}\, \dn\MF{w}
                   + \cn\MF{v}\, \dn\MF{v}\, \sn\MF{w}}
                    {1 - k^2 \sn^2\MF{v}\, \sn^2\MF{w}}
\\[1ex]
  \cn\MF{u} &= \frac{\cn\MF{v}\, \cn\MF{w}
                   - \sn\MF{v}\, \dn\MF{v}\, \sn\MF{w}\, \dn\MF{w}}
                    {1 - k^2 \sn^2\MF{v}\, \sn^2\MF{w}}
\\[1ex]
  \dn\MF{u} &= \frac{\dn\MF{v}\, \dn\MF{w}
                   - k^2 \sn\MF{v}\, \cn\MF{v}\, \sn\MF{w}\, \cn\MF{w}}
                    {1 - k^2 \sn^2\MF{v}\, \sn^2\MF{w}},
\end{aligned}\right.
\]
wobei vorläufig $\MF{u}$, $\MF{v}$, $\MF{w}$ alle drei dem absoluten Betrage nach kleiner als $\MF{U}$ vorauszusetzen sind. Aus denselben übersieht man sofort, auch ohne die Rechnung auszuführen, daß man, wenn $m$ eine ganze positive Zahl bedeutet, $\sn \MF{u}$, $\cn \MF{u}$, $\dn \MF{u}$ rational durch $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\cn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\dn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ ausdrücken kann, in der Form
\[
\tag{5.}
\sn \MF{u} = \frac{\MF{P}}{\mathbf{S}} \quad
\cn \MF{u} = \frac{\MF{Q}}{\mathbf{S}} \quad
\dn \MF{u} = \frac{\MF{R}}{\mathbf{S}}\;,
\]
wo $\MF{P}$, $\MF{Q}$, $\MF{R}$, $\mathbf{S}$ ganze Functionen von $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\cn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ und $\dn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ bedeuten. Man kann ferner leicht nachweisen, daß $\mathbf{S}$ und auch $\MF{P}^2$, $\MF{Q}^2$, $\MF{R}^2$ ganze Functionen von $\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ sind, und daß sie, als solche betrachtet, keinen \Pg{348} gemeinschaftlichen Factor haben. (S.~\Auth{Abel}, Précis etc. \Go{\Here-s-4}{§.~4}, und \Auth{Gudermann}, Theor.\ d.\ Modular-F. §.~149.) Aus den Gleichungen
\[
\tag{6.}
\left\{\begin{aligned}
  & \frac{d\sn\MF{u}}{d\MF{u}} =     \cn\MF{u}\, \dn\MF{u}, &&
    \frac{d\cn\MF{u}}{d\MF{u}} =    -\sn\MF{u}\, \dn\MF{u}, &&
    \frac{d\dn\MF{u}}{d\MF{u}} = -k^2\sn\MF{u}\, \cn\MF{u}
\\[1ex]
  & \sn^2\MF{u} + \cn^2\MF{u} = 1, &&
    k^2 \sn^2\MF{u} + \dn^2\MF{u} = 1
\end{aligned}\right.
\]
leitet man sodann die Ausdrücke für $\dfrac{d^2\log\sn\MF{u}}{d\MF{u}^2}$ u.~s.~w.\ ab (s.\ Gl.~15, 16, 17 d.~v.\ §.), und führt in dieselben $\MF{P}$, $\MF{Q}$, $\MF{R}$, $\mathbf{S}$ ein, wodurch man
\[
\tag{7.}
\frac{d^2 \log \MF{P}}{d\MF{u}^2} + \frac{\mathbf{S}^2}{\MF{P}^2} =
\frac{d^2 \log \MF{Q}}{d\MF{u}^2} + \frac{\MF{R}^2}{\MF{Q}^2} =
\frac{d^2 \log \MF{R}}{d\MF{u}^2} + \frac{k^2 \MF{Q}^2}{\MF{R}^2} =
\frac{d^2 \log \mathbf{S}}{d\MF{u}^2} + \frac{k^2 \MF{P}^2}{\mathbf{S}^2}
\]
erhält. Setzt man
\[
\frac{d^2 \log \MF{P}}{d\MF{u}^2} = \frac{\MF{P}_1}{\MF{P}^2}\;, \quad
\frac{d^2 \log \MF{Q}}{d\MF{u}^2} = \frac{\MF{Q}_1}{\MF{Q}^2}\;, \quad
\frac{d^2 \log \MF{R}}{d\MF{u}^2} = \frac{\MF{R}_1}{\MF{R}^2}\;, \quad
\frac{d^2 \log \mathbf{S}}{d\MF{u}^2} = \frac{\mathbf{S}_1}{\mathbf{S}^2}\;,
\]
so ist zunächst $\mathbf{S}_1$ eine ganze Function von $\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, indem $\mathbf{S}$, $\Biggl(\dfrac{d\sn^2 \Bigl(\smfrac{\MF{u}}{m}\Bigr)}{d\MF{u}^2}\Sic{68}\Biggr)^2$, $\vphantom{\Bigg|}\dfrac{d^2\sn^2 \Bigl(\smfrac{\MF{u}}{m}\Bigr)}{d\MF{u}^2}$ solche sind, und dann zeigen die vorstehenden Gleichungen~(7.), daß $\dfrac{d^2\log \MF{P}}{d\MF{u}^2}$, $\dfrac{d^2\log \MF{Q}}{d\MF{u}^2}$, $\dfrac{d^2\log \MF{R}}{d\MF{u}^2}$ rationale, und daher $\MF{P}_1$, $\MF{Q}_1$, $\MF{R}_1$ ganze Functionen von $\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ sind. Die Gleichungen
\[
\frac{\MF{P}_1+\mathbf{S}^2}{\MF{P}^2} =
\frac{\MF{Q}_1+\MF{R}^2}{\MF{Q}^2} = \frac{\MF{R}_1 + k^2 \MF{Q}^2}{\MF{R}^2} =
\frac{\mathbf{S}_1 + k^2 \MF{P}^2}{\mathbf{S}^2}
\]
lehren dann, indem $\MF{P}^2$, $\MF{Q}^2$, $\MF{R}^2$, $\mathbf{S}^2$ keinen gemeinschaftlichen Factor haben, daß in diesen Ausdrücken die Zähler durch die Nenner theilbar sind, und der Quotient eine ganze Function von $\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ ist. Die Kenntniß des letztern ist nicht unumgänglich erforderlich; man findet aber, wenn man den Grad von $\MF{P}^2$ und von $\mathbf{S}^2$ bestimmt und dann von den Entwicklungen der Ausdrücke $\dfrac{1}{2}\,\dfrac{d^2\log\MF{P}^2}{d\MF{u}^2} + \dfrac{\mathbf{S}^2}{\MF{P}^2}$, $\dfrac{1}{2}\,\dfrac{d^2\log\mathbf{S}^2}{d\MF{u}^2} + \dfrac{k^2 \MF{P}^2}{\mathbf{S}^2}$ nach steigenden und fallenden Potenzen von $\vphantom{\bigg|}\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ bloß die Anfangsglieder mit einander vergleicht, daß derselbe $k^2\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ ist. Man hat daher \Pg{349}
\[
\tag{8.}
\left\{\begin{alignedat}{4}
  \frac{d^2 \log \MF{P}}{d\MF{u}^2} +{} &\ \frac{1}{\sn^2 \MF{u}}
&& - k^2 \sn^2 \biggl( \frac{\MF{u}}{m} \biggr) = 0
\\[1ex]
  \frac{d^2 \log \MF{Q}}{d\MF{u}^2} +{} &\ \frac {\dn^2\MF{u}}{\cn^2 \MF{u}}
&& - k^2 \sn^2 \biggl( \frac{\MF{u}}{m} \biggr) = 0
\\[1ex]
  \frac{d^2 \log \MF{R}}{d\MF{u}^2} +{} & \frac {k^2 \cn^2\MF{u}}{\dn^2 \MF{u}}
&& - k^2 \sn^2 \biggl( \frac{\MF{u}}{m} \biggr) = 0
\\[1ex]
  \frac{d^2 \log \MF{S}}{d\MF{u}^2} +{} & k^2 \sn^2 \MF{u}
&& - k^2 \sn^2 \biggl( \frac{\MF{u}}{m} \biggr) = 0.
\end{alignedat}\right.
\]
Bildet man nun, ganz so wie im vorhergehenden §., die 4 Functionen $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$, so daß man
\[
\tag{9.}
\left\{\begin{alignedat}{4}
  \frac{d^2 \log \Alrm(\MF{u})  }{d\MF{u}^2} + k^2 \sn^2 \MF{u} &= 0,  \qquad
& \frac{d^2 \log \Alrm(\MF{u})_1}{d\MF{u}^2} +{}&\ \frac{1}{\sn^2 \MF{u}}\ &&= 0,
\\[1ex]
  \frac{d^2 \log \Alrm(\MF{u})_2}{d\MF{u}^2} +\ \frac{\dn^2 \MF{u}}{\cn^2\MF{u}}\ &= 0,
& \frac{d^2 \log \Alrm(\MF{u})_3}{d\MF{u}^2} +{}& \frac{k^2 \cn^2 \MF{u}}{\dn^2 \MF{u}} &&= 0
\end{alignedat}\right.
\]
hat, so geben die Gleichungen (8.)
\[
\tag{10.}
\left\{ \begin{alignedat}{2}
  \frac{d^2 \log \MF{P}}{d\MF{u}^2}
  &= \frac{d^2 \log \Alrm(\MF{u})_1}{d\MF{u}^2}
  &&- m^2 \frac{d^2 \log \Alrm\Bigl( \smfrac{\MF{u}}{m} \Bigr)}{d\MF{u}^2}
\\[1ex]
  \frac{d^2 \log \MF{Q}}{d\MF{u}^2}
  &= \frac{d^2 \log \Alrm(\MF{u})_2}{d\MF{u}^2}
  &&- m^2 \frac{d^2 \log \Alrm\Bigl( \smfrac{\MF{u}}{m} \Bigr)}{d\MF{u}^2}
\\[1ex]
  \frac{d^2 \log \MF{R}}{d\MF{u}^2}
  &= \frac{d^2 \log \Alrm(\MF{u})_3}{d\MF{u}^2}
  &&- m^2 \frac{d^2 \log \Alrm\Bigl( \smfrac{\MF{u}}{m} \Bigr)}{d\MF{u}^2}
\\[1ex]
  \frac{d^2 \log \MF{S}}{d\MF{u}^2}
  &= \frac{d^2 \log \Alrm(\MF{u})\;{}}{d\MF{u}^2}
  &&- m^2 \frac{d^2 \log \Alrm\Bigl( \smfrac{\MF{u}}{m} \Bigr)}{d\MF{u}^2}.
\end{alignedat}\right.
\]
Hieraus aber folgt, mit Rücksicht auf die ersten Glieder in den Reihen"=Entwicklungen der vorkommenden Größen,
\[
\tag{11.}
\left\{\begin{aligned}
  \Alrm(\MF{u})_1 &= \Alrm^{mm} \biggl( \frac{\MF{u}}{m} \biggr) \centerdot \MF{P}
\quad
& \Alrm(\MF{u})_2 &= \Alrm^{mm} \biggl( \frac{\MF{u}}{m} \biggr) \centerdot \MF{Q}
\\[1ex]
  \Alrm(\MF{u})_3 &= \Alrm^{mm} \biggl( \frac{\MF{u}}{m} \biggr) \centerdot \MF{R}
& \Alrm(\MF{u}  ) &= \Alrm^{mm} \biggl( \frac{\MF{u}}{m} \biggr) \centerdot \MF{S}
\end{aligned}\right.
\]
und somit (gemäß 5)
\[
\tag{12.}
  \sn \MF{u} = \frac{\Alrm(\MF{u})_1}{\Alrm(\MF{u})}  \qquad
  \cn \MF{u} = \frac{\Alrm(\MF{u})_2}{\Alrm(\MF{u})}  \qquad
  \dn \MF{u} = \frac{\Alrm(\MF{u})_3}{\Alrm(\MF{u})}.
\]
\Pg{350}
\[
\tag{13.}
\left\{ \begin{alignedat}{2}
  d\, \biggl(\frac{\Alrm(\MF{u})_1          }{\Alrm(\MF{u})} \biggr)
&=  && \frac{\Alrm(\MF{u})_2\,\Alrm(\MF{u})_3}{\Alrm(\MF{u})\, \Alrm(\MF{u})}\, d\MF{u}
\\[1ex]
  d\, \biggl(\frac{\Alrm(\MF{u})_2          }{\Alrm(\MF{u})} \biggr)
&= -&& \frac{\Alrm(\MF{u})_1\,\Alrm(\MF{u})_3}{\Alrm(\MF{u})\, \Alrm(\MF{u})}\, d\MF{u}
\\[1ex]
  d\, \biggl(\frac{\Alrm(\MF{u})_3          }{\Alrm(\MF{u})} \biggr)
&= -&& \frac{k^2 \Alrm(\MF{u})_1\,\Alrm(\MF{u})_2}{\Alrm(\MF{u})\, \Alrm(\MF{u})}\, d\MF{u}.
\end{alignedat}\right.
\]

Alle diese Gleichungen sind zunächst nur unter der Voraussetzung erwiesen, daß $u$ dem absoluten Betrage nach kleiner als $\MF{U}$ sei, weil ja nur für solche Werthe des Arguments die Functionen $\sn\MF{u}$, $\cn\MF{u}$, $\dn\MF{u}$ bis jetzt definirt sind. Aber $\MF{P}$, $\MF{Q}$, $\MF{R}$, $\mathbf{S}$ sind ganze Functionen von $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\cn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\dn\Bigr( \smfrac{\MF{u}}{m}\Bigr)$, und können daher nach Potenzen von $\MF{u}$ in Reihen entwickelt werden, welche convergiren, sobald der absolute Werth von $\MF{u}$ kleiner als $m\MF{U}$ ist. Für die Werthe, die dem absoluten Betrage nach kleiner als $\MF{U}$ sind, convergirt ferner auch die Reihe, welche aus der für $(-k^2 \sn^2 \MF{u})$ durch zweimalige Integration hervorgeht, und die in dem Ausdrucke von $\Alrm(\MF{u})$, der im vorhergehenden §.\ unter Nr.~(23.) gegeben ist, den Exponenten von $e$ bildet. Da nun die Exponential-Reihe eine \textit{beständig} convergirende ist, so muß die für $\Alrm(\MF{u})$ hervorgehende Reihe jedenfalls für die genannten Werthe von $\MF{u}$ convergiren. Die für $\Alrm\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, und somit auch die für $\Alrm^{mm}\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ muß es also, sobald der absolute Betrag von $\MF{u}$ kleiner als $m\MF{U}$ ist, und die Gleichungen~(11.) lehren sodann, daß die Reihen für $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$, $\Alrm(\MF{u})$ ebenfalls für diese Werthe von $\MF{u}$ noch convergent sind. Daraus folgt unmittelbar, daß diese letzteren Reihen \textit{beständig} convergiren müssen, indem einerseits $m\MF{U}$ beliebig groß gemacht werden kann, und anderseits die Coefficienten der genannten Reihen in keinerlei Weise von $m$ abhangen. Nach der in \Go{\Here-s-4}{§.~4}.\ in Betreff der dort mit $\MF{F}(\MF{u}_1, \dotsc)$, $\MF{G}(\MF{u}_1, \dotsc)$, $\MF{F}'(\MF{u}_1,\dotsc)$, $\MF{G}'(\MF{u}_1,\dotsc)$ bezeichneten Functionen gemachten Bemerkung gelten daher die Gleichungen~(13.) jetzt für \textit{alle} Werthe von $\MF{u}$; und wenn man nunmehr $\sn \MF{u}$, $\cn \MF{u}$, $\dn \MF{u}$ allgemein durch die Gleichungen~(12.) definirt, so genügen dieselben nicht nur den Differential-Gleichungen
\[
\frac{d \sn\MF{u}}{d\MF{u}} =  \cn\MF{u}\, \dn\MF{u}, \qquad
\frac{d \cn\MF{u}}{d\MF{u}} = -\sn\MF{u}\, \dn\MF{u}, \qquad
\frac{d \dn\MF{u}}{d\MF{u}} = -k^2 \sn\MF{u}\, \cn\MF{u},
\]
sondern es haben für dieselben, die für hinlänglich kleine Werthe von $\MF{u}$ $\bigl($in Folge der Gleichungen (11, 5)$\bigr)$ mit den ursprünglich so bezeichneten und durch die Reihen~(3.) dargestellten übereinstimmen, auch alle übrigen im \Pg{351} Vorhergehenden entwickelten Gleichungen (namentlich Nr.~4, 6, 9) unbedingte Gültigkeit.

Verfährt man auf die im Vorstehenden angegebene Weise, so braucht man, um zur Entwicklung der elliptischen Functionen zu gelangen, nur einige wenige, auf die Convergenz der gewöhnlichen Potenz-Reihen sich beziehenden und sehr einfach zu erweisenden Sätze vorauszusetzen. (S.\ die mehrfach angeführte Abhandlung über die \Example{17}Facultäten, §.~7.) Dagegen sind die Formeln, welche $\sn\MF{u}$, $\cn\MF{u}$, $\dn\MF{u}$ durch $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\cn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\dn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ auszudrücken lehren, etwas genauer zu untersuchen, als sich dies bei den analogen, für die \Auth{Abel}'schen Functionen geltenden füglich ausführen läßt. Aus diesem Grunde suchte ich die Ableitung der Functionen $\Alrm(\MF{u})$ u.~s.~w.\ aus den ursprünglichen-Differential-Gleichungen\Sic{69} von aller speciell auf den betrachteten Einzelfall sich beziehenden Rechnung möglichst frei zu machen, und kam so auf die im vorhergehenden §.\ befolgte Methode, deren allgemeinere Anwendbarkeit sich deutlich genug herausstellt.

\Sect{10}{§.~10.}{Fortsetzung.}{§ 10 Fortsetzung}

Die Bestimmung der Coefficienten in den Reihen-Entwicklungen von $\Alrm(\MF{u})$ u.~s.~w.\ mit Hülfe der Gleichungen (\Go{\Here-s-7}{§.~7}, 26 oder 22, 23)\Sic{70} ist zwar ausführbar, aber beschwerlich. Obgleich man nun wohl niemals zur \textit{numerischen Berechnung} einer elliptischen Function sich dieser Reihen bedienen wird, so ist es doch nicht ohne Interesse, daß es zur wirklichen Darstellung derselben noch einen andern, die Rechnung ungemein erleichternden Weg giebt. \Auth{Jacobi} hat nämlich zur Bestimmung der im vorhergehenden §.\ mit $\MF{P}$, $\MF{Q}$, $\MF{R}$, $\mathbf{S}$ bezeichneten Größen eine \textit{lineare} Differential-Gleichung gegeben, in der dieselben außer nach $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ oder $\MF{u}$, auch noch in Beziehung auf den Modul $k$ differentiirt erscheinen. Da nun die angeführten Ausdrücke für $m=\infty$, nach den Formeln~(11.) des v.~§., in $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$, $\Alrm(\MF{u})$ übergehen, so muß es auch ähnliche \Example{30}partielle Differential-Gleichungen für diese Functionen geben. Man kann dieselben in einfacher Weise aus den obigen Gleichungen (18 -- 21.) herleiten, und sie dann selbst wieder benutzen, um die erwähnten Gleichungen \Auth{Jacobi's} aus den unter Nr.~8.\ des v.~§.\ aufgestellten herzuleiten (so wie auch die analogen, welche zur Bestimmung der Zähler und des Nenners in den Transformations-Formeln dienen und ebenfalls \Pg{352} von \Auth{Jacobi} ohne Beweis mitgetheilt sind). Auch dieses habe ich in der erwähnten Arbeit ausgeführt; ich begnüge mich aber hier, nur die Ableitung der für $\Alrm(\MF{u})$ u.~s.~w.\ geltenden partiellen Differential-Gleichungen selbst zu geben, und zwar aus dem Grunde, weil das Verfahren, \textit{gegebene Differential-Gleichungen nach einer darin vorkommenden Constanten zu differentiiren, und durch Combinationen der so erhaltenen mit den ursprünglichen andere Gleichungen zu ermitteln, welche für die Reihen-Entwicklung der zu bestimmenden Größen eine geeignetere Form haben,} einer weitern Anwendbarkeit fähig sein dürfte.

Es werde
\[
  \Alrm(\MF{u})_1 = p,  \quad  \Alrm(\MF{u})_2 = q,  \quad
  \Alrm(\MF{u})_3 = r,  \quad  \Alrm(\MF{u}) = s,  \quad  \frac{\Alrm(\MF{u})_1}{\Alrm(\MF{u})} = \xi
\]
gesetzt, so hat man (\Go{\Here-s-8}{§.~8}, 30)
\[
\tag{1.}
  \biggl(\frac{\partial\xi}{\partial \MF{u}}\biggr)^2
= (1-\xi^2) (1-k^2\xi^2) = 1 - (1+k^2)\, \xi^2 + k^2\xi^4,\
  \frac{\partial^2\xi}{\partial \MF{u}^2} = -(1+k^2)\, \xi + 2k^2\xi^3.
\]
Differentiirt man jetzt diese Gleichung, indem man $\xi$, sowie $p$, $q$, $r$, $s$ als Functionen von $\MF{u}$ und $k$ betrachtet, in Beziehung auf $k$, so erhält man
\begin{gather*}
  \frac{\partial   \xi}{\partial \MF{u}} \centerdot
  \frac{\partial^2 \xi}{\partial \MF{u}\,\partial k}
= \bigl( -(1+k^2)\xi + 2k^2\xi^3 \bigr)\, \frac{\partial\xi}{\partial k}
- k\xi^2(1-\xi^2),
\\[1ex]
  \frac{\partial   \xi}{\partial \MF{u}} \centerdot
  \frac{\partial^2 \xi}{\partial \MF{u}\,\partial k}
- \frac{\partial   \xi}{\partial k} \centerdot
  \frac{\partial^2 \xi}{\partial \MF{u}^2} = -k\xi^2(1-\xi^2),
\\[1ex]
  \frac{ \partial\, \biggl( \dfrac{\partial \xi}{\partial k}
                          : \dfrac{\partial \xi}{\partial \MF{u}}\biggr) }
       { \partial \MF{u} }
= -\frac{k\xi^2}{1-k^2\xi^2}
= -\frac{1}{k} \biggl( \frac{1}{1-k^2\xi^2} - 1 \biggr)\;.
\end{gather*}
Nach (\Go{\Here-s-8}{§.~8}, 17) hat man aber, indem $\al^2(\MF{u})_3= 1-k^2\xi^2$ ist,
\[
  \frac{1}{2}\, \frac{\partial^2\log(1-k^2\xi^2)}{\partial \MF{u}^2}
= k^2\xi^2 + \frac{1-k^2}{1-k^2\xi^2} - 1
=-\frac{\partial^2\log s}{\partial \MF{u}^2} + \frac{1-k^2}{1-k^2\xi^2} -1,
\]
oder
\[
\frac{1-k^2}{1-k^2\xi^2}
= \frac{ \partial\, \biggl(
    \dfrac{\partial\log s}{\partial \MF{u}}
  + \frac{1}{2}\, \dfrac{\partial\log(1-k^2\xi^2)}
                        {\partial \MF{u}} + \MF{u}\biggr) }
          { \partial \MF{u} }.
\]
Multiplicirt man daher die zweitvorhergehende Gleichung noch mit $k(1-k^{2})$, und integrirt in Beziehung auf $\MF{u}$, so kommt
\[
  k(1-k^2)
  \frac{\partial\xi}{\partial k} : \frac{\partial\xi}{\partial \MF{u}}
= -\frac{\partial\log s}{\partial \MF{u}}
- \frac{1}{2}\, \frac{\partial\log(1-k^2\xi^2)}{\partial \MF{u}} - k^2\MF{u},
\]
oder wenn man mit $\dfrac{\partial\xi}{\partial \MF{u}}$ multiplicirt, indem \Pg{353}
\[
- \frac{1}{2}\, \frac{\partial \log(1-k^2\xi^2)}{\partial \MF{u}} \centerdot
  \frac{\partial \xi}{\partial \MF{u}}
= \frac{k^2\xi}{1-k^2 \xi^2} \biggl(\frac{\partial \xi}{\partial \MF{u}}\biggr)^2
= k^2 \xi (1 - \xi^2)
\]
ist,
\[
\tag{2.}
k(1-k^2)\frac{\partial \xi}{\partial k}
= k^2 \xi (1 - \xi^2) - \biggl(
  k^2 \MF{u} + \frac{\partial \log s}{\partial \MF{u}}
\biggr) \frac{\partial \xi}{\partial \MF{u}}.
\]
Diese Gleichung multiplicire man mit $4k^2\xi$, so folgt, weil (\Go{\Here-s-8}{§.~8}, 18)
\[
\tag{3.}
\frac{\partial^2 \log s}{\partial \MF{u}^2} + k^2\xi^2 = 0,
\]
und daher
\[
2k^2 \xi\, \frac{\partial \xi}{\partial k} =
  - \frac{\partial^3 \log s}{\partial \MF{u}^2\, \partial k} - 2k\xi^2, \quad
2k^2 \xi \frac{\partial \xi}{\partial \MF{u}} =
  - \frac{\partial^3 \log s}{\partial \MF{u}^3}
\]
ist,
\[
2k(1-k^2)\,   \frac{\partial^3 \log s}{\partial \MF{u}^2\, \partial k} +
2k^2 \MF{u}\, \frac{\partial^3 \log s}{\partial \MF{u}^3} +
2\frac{\partial \log s}{\partial \MF{u}} \centerdot
\frac{\partial^3 \log s}{\partial \MF{u}^3} +
4k^2 \xi^2 - 4k^4 \xi^4 = 0,
\]
oder da
\begin{align*}
  2k^2 \MF{u}\, \frac{\partial^3 \log s}{\partial \MF{u}^3}
  &= 2\frac{\partial^2 \biggl(k^2 \MF{u}
     \dfrac{\partial \log s}{\partial \MF{u}}\biggr)}
           {\partial \MF{u}^2}
   - 4k^2\, \frac{\partial^2 \log s}{\partial \MF{u}^2}
\\[1ex]
  2\frac{\partial \log s}{\partial \MF{u}}
  \centerdot \frac{\partial^3 \log s}{\partial \MF{u}^3}
  &= \frac{\partial^2\centerdot
             \biggl(\dfrac{\partial \log s}{\partial \MF{u}}\biggr)^2}
          {\partial \MF{u}^2}
   - 2\biggl(\frac{\partial^2 \log s}{\partial \MF{u}^2}\biggr)^2
  \\
  &= \frac{\partial^2\centerdot\biggl(\dfrac{\partial \log s}{\partial \MF{u}}\biggr)^2}{\partial \MF{u}^2}
    - 2k^4 \xi^4
\end{align*}
ist,
\[
\frac{\partial^2 \left\{2k(1-k^2) \dfrac{\partial \log s}{\partial k} +
    2k^2 \MF{u} \dfrac{\partial \log s}{\partial \MF{u}} +
    \biggl(\dfrac{\partial \log s}{\partial \MF{u}}\biggr)^2 \right\}}{\partial \MF{u}^2} +
    4k^2(1+k^2)\xi^2 - 6k^4\xi^4 = 0.
\]
Aber
\[
\frac{\partial^4 \log s}{\partial \MF{u}^4} = -2k^2\xi \frac{\partial^2 \xi}{\partial \MF{u}^2} -
2k^2\biggl(\frac{\partial \xi}{\partial \MF{u}}\biggr)^2
  = -2k^2 + 4k^2(1+k^2)\, \xi^2 - 6k^4 \xi^4,
\]
und man kann daher die vorstehende Gleichung zweimal in Beziehung auf $\MF{u}$ integriren, wodurch man
\[
\frac{\partial^2 \log s}{\partial \MF{u}^2} + 2k(1-k^2)\frac{\partial \log s}{\partial k} +
    2k^2 \MF{u} \frac{\partial \log s}{\partial \MF{u}} +
    \biggl(\frac{\partial \log s}{\partial \MF{u}}\biggr)^2 + k^2\MF{u}^2 = 0
\]
erhält. Durch Betrachtung der ersten Glieder in der Reihen-Entwicklung von $s$ überzeugt man sich, daß bei keiner dieser Integrationen eine Constante hinzuzufügen ist. Multiplicirt man nun die vorstehende Gleichung noch mit $s$, so ergiebt sich die folgende lineare partielle Differential-Gleichung für $s$ \Pg{354}
\[
\tag{4.}
  \frac{\partial^2 s}{\partial \MF{u}^2} + 2k^2\MF{u}\frac{\partial s}{\partial \MF{u}} +
2k(1-k^2)\frac{\partial s}{\partial k} + k^2\MF{u}s\Sic{71} = 0.
\]
Setzt man nun in (2.) $\xi = \dfrac{p}{s}$, so ergiebt sich
\[
  k(1-k^2) \frac{ s\dfrac{\partial p}{\partial k}
                - p\dfrac{\partial s}{\partial k} }{ s^2 }
+ \biggl( k^2\MF{u} + \frac{1}{s}\centerdot \frac{\partial s}{\partial \MF{u}} \biggr)\,
  \frac{ s\dfrac{\partial p}{\partial \MF{u}}
       - p\dfrac{\partial s}{\partial \MF{u}} }{ s^2 }
- k^2\frac{p}{s} + k^2\frac{\MF{p}^3}{s^3} = 0,
\]
oder wenn man mit $2ps^3$ multiplicirt,
\begin{gather*}
  ps^2\biggl( 2k^2\MF{u}    \frac{\partial p}{\partial \MF{u}}
           + 2k(1-k^2)\frac{\partial p}{\partial k} \biggr)
- s\MF{p}^2\biggl( 2k^2\MF{u}    \frac{\partial s}{\partial \MF{u}}
           + 2k(1-k^2)\, \frac{\partial s}{\partial k} \biggr)
\\[1ex]
     {}+ 2ps \frac{\partial p}{\partial \MF{u}}
\centerdot        \frac{\partial s}{\partial \MF{u}}
- 2\MF{p}^2\biggl( \frac{\partial s}{\partial \MF{u}} \biggr)^2
- 2k^2\MF{p}^2s^2 + 2k^2\MF{p}^4 = 0.
\end{gather*}
Aus der Gleichung (1.) aber folgt
\[
  s^2\biggl(\frac{\partial p}{\partial \MF{u}}\biggr)^2
+ \MF{p}^2\biggl(\frac{\partial s}{\partial \MF{u}}\biggr)^2
- 2ps \frac{\partial p}{\partial \MF{u}}\centerdot \frac{\partial s}{\partial \MF{u}}
= s^4 - (1 + k^2)\MF{p}^2s^2 + k^2\MF{p}^4,
\]
und man erhält daher, wenn man vermittelst dieser Gleichung aus der vorhergehenden das Glied $\biggl( 2p\Sic{72} \dfrac{\partial p}{\partial \MF{u}} \centerdot \dfrac{\partial s}{\partial \MF{u}}\biggr)$ eliminirt,
\begin{align*}
   & ps^2\biggl( 2k^2\MF{u}\frac{\partial p}{\partial \MF{u}}
          + 2k(1-k^2)\frac{\partial p}{\partial k} + (1-k^2)p \biggr)
   + s^2\biggl(      \frac{\partial p}{\partial\MF{u}} \biggr)^2 - s^4
\\[1ex]
={}& s\MF{p}^2\biggl( 2k^2\MF{u}\frac{\partial s}{\partial \MF{u}}
          + 2k(1-k^2)\frac{\partial p}{\partial k}\Sic{73} \biggr)
   + \MF{p}^2\biggl( \frac{\partial s}{\partial \MF{u}} \biggr)^2 - k^2\MF{p}^4.
\end{align*}
Aber (\Go{\Here-s-8}{§.~8}, 26) $\biggl( \dfrac{\partial   p}{\partial \MF{u}  } \biggr)^2 = p\dfrac{\partial^2 p}{\partial \MF{u}^2} + s^2$, $\biggl( \dfrac{\partial   s}{\partial \MF{u}  } \biggr)^2 = s\dfrac{\partial^2 s}{\partial \MF{u}^2} + k^2\MF{p}^2$; daher verwandelt sich die vorstehende Gleichung in die folgende:
\begin{align*}
  & s\, \biggl(      \frac{\partial^2 p}{\partial \MF{u}^2}
         + 2k^2\MF{u}\frac{\partial   p}{\partial \MF{u}  } + 2k(1-k^2)\frac{\partial p}{\partial\MF{u}}\Sic{74} + (1-k^2)p
        \biggr)
\\[1ex]
&\quad=
    p\, \biggl(      \frac{\partial^2 s}{\partial \MF{u}^2}
         + 2k^2\MF{u}\frac{\partial   s}{\partial \MF{u}  }
         + 2k(1-k^2) \frac{\partial   s}{\partial \MF{u}  }\Sic{75}
        \biggr),
\end{align*}
woraus wegen der 4ten
\[
\tag{5.}
             \frac{\partial^2 p}{\partial \MF{u}^2}
+ 2k^2\MF{u} \frac{\partial   p}{\partial \MF{u}  }
+ 2k(1-k^2)  \frac{\partial   p}{\partial k  } + (1-k^2+k^2\MF{u}^2)p = 0
\]
folgt. Ferner hat man (\Go{\Here-s-8}{§.~8}, 27) $s^2=\MF{p}^2+q^2$, woraus sich
\begin{align*}
& s\frac{\partial s}{\partial \MF{u}}
= p\frac{\partial p}{\partial \MF{u}}
+ q\frac{\partial q}{\partial \MF{u}}, \quad
  s\frac{\partial s}{\partial k}
= p\frac{\partial p}{\partial k}
+ q\frac{\partial q}{\partial k},
\\[1ex]
&       s\frac{\partial^2 s}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   s}{\partial \MF{u}  } \biggr)^2
=       p\frac{\partial^2 p}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   p}{\partial \MF{u}  } \biggr)^2
+       q\frac{\partial^2 q}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   q}{\partial \MF{u}  } \biggr)^2
\end{align*}
\Pg{355} findet, und da, wenn man in der dritten dieser Gleichungen
\begin{gather*}
  \biggl( \frac{\partial   p}{ \partial \MF{u}  } \biggr)^2
= p      \frac{\partial^2 p}{ \partial \MF{u}^2} + s^2,
\qquad
  \biggl( \frac{\partial   q}{ \partial \MF{u}  } \biggr)^2
= q      \frac{\partial^2 q}{ \partial \MF{u}^2} + r^2
= q      \frac{\partial^2 q}{ \partial \MF{u}^2} + s^2 - k^2\MF{p}^2,
\\[1ex]
  \biggl( \frac{\partial   s}{ \partial   \MF{u}} \biggr)^2
= s      \frac{\partial^2 s}{ \partial \MF{u}^2} + k^2\MF{p}^2
\end{gather*}
setzt, sich
\[
  s \frac{\partial^2 s}{\partial \MF{u}^2}
= p \frac{\partial^2 p}{\partial \MF{u}^2} + (1 - k^2)\MF{p}^2
+ q \frac{\partial^2 q}{\partial \MF{u}^2} + q^2
\]
ergiebt,
\begin{gather*}
  s\,\biggl(        \frac{\partial^2 s}{\partial \MF{u}^2}
      + 2k^2 \MF{u} \frac{\partial s}{\partial \MF{u}}
      + 2k(1-k^2)   \frac{\partial s}{\partial k} + k^2\MF{u}^2 s \biggr)
\\[1ex]
= p\,\biggl(        \frac{\partial^2 p}{\partial \MF{u}^2}
      + 2k^2 \MF{u} \frac{\partial p}{\partial \MF{u}}
      + 2k(1-k^2)   \frac{\partial p}{\partial k}
      + (1-k^2 + k^2\MF{u}^2) p \biggr)
\\[1ex]
+ q\,\biggl(        \frac{\partial^2 q}{\partial \MF{u}^2}
      + 2k^2 \MF{u} \frac{\partial q}{\partial \MF{u}}
      + 2k(1-k^2)   \frac{\partial q}{\partial k}
      + (1+ k^2\MF{u}^2) q \biggr);
\end{gather*}
woraus mit Rücksicht auf (4, 5)
\[
\tag{6.}
            \frac{\partial^2 q}{\partial \MF{u}^2}
+ 2k^2 \MF{u}    \frac{\partial q}{\partial \MF{u}}
+ 2k(1-k^2) \frac{\partial q}{\partial k} + (1+ k^2\MF{u}^2)q = 0
\]
folgt.

Endlich ist
\begin{gather*}
s^2 = k^2\MF{p}^2 + r^2
\\
     s \frac{\partial s}{\partial \MF{u}}
= k^2p \frac{\partial p}{\partial \MF{u}}
+    r \frac{\partial r}{\partial \MF{u}},
\qquad
     s \frac{\partial s}{\partial k}
= k^2p \frac{\partial p}{\partial k}
+    r \frac{\partial r}{\partial k} + k\MF{p}^2
\\[1ex]
       s \frac{\partial^2 s}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   s}{\partial \MF{u}  } \biggr)^2
=   k^2p \frac{\partial^2 p}{\partial \MF{u}^2}
+ k^2 \biggl( \frac{\partial p}{\partial \MF{u}} \biggr)^2
+      r \frac{\partial^2 r}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   r}{\partial \MF{u}  } \biggr)^2,
\end{gather*}
oder weil
\begin{gather*}
  \biggl( \frac{\partial s}{\partial \MF{u}} \biggr)^2
= s      \frac{\partial^2 s}{\partial \MF{u}^2} + k^2 \MF{p}^2,
\qquad
  \biggl( \frac{\partial p}{\partial \MF{u}} \biggr)^2
= p      \frac{\partial^2 p}{\partial \MF{u}^2} + s^2,
\qquad
  \biggl(\frac{\partial r}{\partial \MF{u}} \biggr)^2
= r     \frac{\partial^2 r}{\partial \MF{u}^2} + k^2s^2 - k^2 \MF{p}^2,
\\[1ex]
  s\, \biggl(        \frac{\partial^2 s}{\partial \MF{u}^2}
       + 2k^2\MF{u}  \frac{\partial s}{\partial \MF{u}}
       + 2k(1 - k^2) \frac{\partial s}{\partial k} + k^2\MF{u}^2s \biggr)
\\[1ex]
= k^2p\, \biggl(     \frac{\partial^2 p}{\partial \MF{u}^2}
       + 2k^2\MF{u}  \frac{\partial p}{\partial \MF{u}}
       + 2k(1 - k^2) \frac{\partial p}{\partial k}
       + (1 - k^2 + k^2\MF{u}^2) p \biggr)
\\[1ex]
+ r\, \biggl(        \frac{\partial^2 r}{\partial \MF{u}^2}
       + 2k^2\MF{u}  \frac{\partial r}{\partial \MF{u}}
       + 2k(1 - k^2) \frac{\partial r}{\partial k}
       + (k^2 + k^2\MF{u}^2) r \biggr),
\end{gather*}
woraus
\[
\tag{7.}
              \frac{\partial^2 r}{\partial \MF{u}^2}
+ 2k^2 \MF{u}      \frac{\partial r}{\partial \MF{u}}
+ 2k(1 - k^2) \frac{\partial r}{\partial k} + (k^2 + k^2 \MF{u}^2)r = 0
\]
folgt. Mit Hülfe dieser Gleichungen (4 -- 7), die hier nun noch einmal \Pg{356} zusammengestellt werden mögen:
\[
\tag{8.}
\left\{\begin{alignedat}{10}
\frac{\partial^2 \Alrm(\MF{u})}{\partial \MF{u}^2} &+
    2k^2 \MF{u} \frac{\partial \Alrm(\MF{u})}{\partial \MF{u}} &&+
    2k(1-k^2) \frac{\partial \Alrm(\MF{u})}{\partial k} &&+
    k^2 \MF{u}^2 \Alrm(\MF{u}) = 0
\\[1ex]
\frac{\partial^2 \Alrm(\MF{u})_1}{\partial \MF{u}^2} &+
    2k^2 \MF{u} \frac{\partial \Alrm(\MF{u})_1}{\partial \MF{u}} &&+
    2k(1-k^2) \frac{\partial \Alrm(\MF{u})_1}{\partial k} &&+
    (1 - k^2 + k^2 \MF{u}^2) \Alrm(\MF{u})_1 = 0
\\[1ex]
\frac{\partial^2 \Alrm(\MF{u})_2}{\partial \MF{u}^2} &+
    2k^2 \MF{u} \frac{\partial \Alrm(\MF{u})_2}{\partial \MF{u}} &&+
    2k(1-k^2) \frac{\partial \Alrm(\MF{u})_2}{\partial k} &&+
    (1 + k^2 \MF{u}^2) \Alrm(\MF{u})_2 = 0
\\[1ex]
\frac{\partial^2 \Alrm(\MF{u})_3}{\partial \MF{u}^2} &+
    2k^2 \MF{u} \frac{\partial \Alrm(\MF{u})_3}{\partial \MF{u}} &&+
    2k(1-k^2) \frac{\partial \Alrm(\MF{u})_3}{\partial k} &&+
    (k^2 + k^2 \MF{u}^2) \Alrm(\MF{u})_3 = 0
\end{alignedat}\right.
\]
lassen sich nunmehr die Reihen für $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ ohne Mühe entwickeln, wobei man noch mit Vortheil die leicht zu erweisenden Relationen
\[
\tag{9.}
\left\{\begin{aligned}
\Alrm \Bigl( k\MF{u}, \smfrac{1}{k} \Bigr)_1 &= k \Alrm(\MF{u}, k)_1 &
\Alrm \Bigl( k\MF{u}, \smfrac{1}{k} \Bigr)_2 &=   \Alrm(\MF{u}, k)_3
\\[1ex]
\Alrm \Bigl( k\MF{u}, \smfrac{1}{k} \Bigr)_3 &= \phantom{k}\Alrm(\MF{u}, k)_2 &
\Alrm \Bigl( k\MF{u}, \smfrac{1}{k} \Bigr)\phantom{_1}   &=   \Alrm(\MF{u}, k)
\end{aligned}\right.
\]
benutzen kann. Die Resultate der leicht auszuführenden Rechnung sind folgende.

Es seien $\frakm$, $\frakn$ ganze Zahlen, die unabhängig von einander alle Werthe von $0$ bis $+\infty$ zu durchlaufen haben, so ist
\[
\tag{10.}
\left\{\begin{aligned}
  \Alrm(\MF{u})   &= 1 - \mathbf{S} \left\{ \Pow{(-1)}{\frakm+\frakn}
    a_{\frakm, \frakn} k^{2\frakm + 2} \centerdot
    \frac{\MF{u}^{2\frakm + 2\frakn + 4}}{(2\frakm + 2\frakn + 4)!} \right\}
  \\[1ex]
  \Alrm(\MF{u})_1 &=  \phantom{1 -{}}\mathbf{S} \left\{ \Pow{(-1)}{\frakm + \frakn}
    b_{\frakm, \frakn} k^{2\frakm} \centerdot
    \frac{\MF{u}^{2\frakm + 2\frakn + 1}}{(2\frakm + 2\frakn + 1)!} \right\}
  \\[1ex]
  \Alrm(\MF{u})_2 &= 1 - \mathbf{S} \left\{ \Pow{(-1)}{\frakm + \frakn}
    c_{\frakm, \frakn} k^{2\frakm} \centerdot
    \frac{\MF{u}^{2\frakm + 2\frakn + 2}}{(2\frakm + 2\frakn + 2)!} \right\}
  \\[1ex]
  \Alrm(\MF{u})_3 &= 1 - \mathbf{S} \left\{ \Pow{(-1)}{\frakm + \frakn}
    c_{\frakm, \frakn} k^{2\frakn + 2} \centerdot
    \frac{\MF{u}^{2\frakm + 2\frakn + 2}}{(2\frakm + 2\frakn + 2)!} \right\}.
\end{aligned}\right.
\]
In diesen Formeln ist mit $\frakn!$ das Product $(1\centerdot 2\dotsm\frakn)$ bezeichnet, und
\[
a_{\frakm, \frakn} \quad b_{\frakm, \frakn} \quad c_{\frakm, \frakn}
\]
sind ganze Zahlen, welche vermittelst der folgenden Recursions-Formeln zu berechnen sind:
\[
\tag{11.}
\left\{\begin{alignedat}{10}
  a_{\frakm, \frakn} &= (4 \frakm + 4) a_{\frakm, \frakn-1} &&+
    (2\frakn + 4\Sic{76}) a_{\frakm-1, \frakn} &&-
    (2\frakm + 2\frakn + 1)(2\frakm + 2\frakn + 2)
    a_{\frakm-1, \frakn-1}
  \\
  b_{\frakm, \frakn} &= (4 \frakm + 1) b_{\frakm, \frakn-1} &&+
    (2\frakn + 1\Sic{77}) b_{\frakm-1, \frakn} &&-
    (2\frakm + 2\frakn - 2)(2\frakm + 2\frakn - 1)
    b_{\frakm-1, \frakn-1}
  \\
  c_{\frakm, \frakn} &= (4 \frakm + 1) c_{\frakm, \frakn-1} &&+
    (4\frakn + 4) c_{\frakm-1, \frakn} &&-
    (2\frakm + 2\frakn - 1)(2\frakm + 2\frakn)
    c_{\frakm-1, \frakn-1}.
\end{alignedat}\right.
\]
Beim Gebrauche dieser Formeln hat man
\[
a_{0, 0} = 2, \quad b_{0, 0} = 1, \quad c_{0, 0} = 1, \quad
c_{1, 0} = 2, \quad c_{0, 1} = 1
\]
\Pg{357} zu setzen, so wie jedem Coefficienten, bei dem einer der Indices negativ wird, den Werth Null beizulegen. Ferner muß in der ersten $\frakm+\frakn>0$, eben so in der zweiten, und in der dritten $\frakm+\frakn>1$ sein. Auch ist
\[
  a_{\frakm, \frakn} = a_{\frakn, \frakm} \qquad
  b_{\frakm, \frakn} = b_{\frakn, \frakm}.
\]
Da es nützlich sein kann, die Reihen für $\Alrm(\MF{u})$ u.~s.~w.\ in einer Anzahl von Gliedern wirklich dargestellt zu haben, so mögen hier noch für die 10 ersten Coefficienten derselben die vollständig berechneten Ausdrücke Platz finden.

\noindent\begin{minipage}{\linewidth}
\footnotesize
\[
\Alrm(\MF{u})
  = 1 - \MF{A}_2 \frac{\MF{u}^4}{4!}
      + \MF{A}_3 \frac{\MF{u}^6}{6!} - \dotsb
      + \Pow{(-1)}{\frakm-1} \MF{A}_\frakm
        \frac{\MF{u}^{2\frakm}}{(2\frakm)!} \dotsb
\]
\begin{flalign*}
&\multispan{1}{\rule{\textwidth}{0pt}}\\[-\baselineskip]
& \MF{A}_2\phantom{{}_1} = 2\,k^2 \\
& \MF{A}_3\phantom{{}_1} = 8(k^2+k^4) \\
& \MF{A}_4\phantom{{}_1} = 32(k^2+k^6) + 68\,k^4 \\
& \MF{A}_5\phantom{{}_1} = 128 (k^2 + k^8) + 480(k^4 + k^6) \\
& \MF{A}_6\phantom{{}_1} = 512 (k^2 + k^{10})\, 3008\Sic{78} (k^4 + k^8) + 5400\,k^6 \\
& \MF{A}_7\phantom{{}_1} = 2048(k^2+k^{12}) + 17408(k^4 + k^{10})
                    + 49568(k^6 + k^6)\Sic{79} \\
& \MF{A}_8\phantom{{}_1} = 8192 (k^2+k^{14}) + 95232 (k^4 + k^{12})
                    + 395520 (k^6 + k^{10}) + 603376\,k^8  \\
& \MF{A}_9\phantom{{}_1} = 32768 (k^2+k^{16})+ 499712(k^4+k^{14})
                    + 2853888(k^6+k^{12})+5668096 (k^8 + k^{10}) \\
& \MF{A}_{10} = 131072 (k^2+k^{18}) + 2539520 (k^4+k^{16})
         + 19097600 (k^6 + k^{14})  \\
&\multispan{1}{$\hfill {}+ 38153728 (k^8 + k^{12}) + 42090784\,k^{10}$}
\end{flalign*}
u.~s.~w.
\end{minipage}
\noindent\begin{minipage}{\linewidth}
\footnotesize
\[
\Alrm(\MF{u})_1
  = \MF{u} - \MF{B}_1 \frac{\MF{u}^3}{3!}
           + \MF{B}_2 \frac{\MF{u}^5}{5!} - \dotsb
           + \Pow{(-1)}{\frakm} \MF{B}_\frakm
             \frac{\MF{u}^{2\frakm+1}}{(2\frakm+1)!} \dotsb
\]
\begin{flalign*}
&\multispan{1}{\rule{\textwidth}{0pt}}\\[-\baselineskip]
& \MF{B}_1\phantom{{}_1} = 1+k^2 \\
& \MF{B}_2\phantom{{}_1} = 1+k^4 + 4\,k^2 \\
& \MF{B}_3\phantom{{}_1} = 1+k^6+ 9 (k^2+k^4) \\
& \MF{B}_4\phantom{{}_1} = 1+k^8 + 16 (k^2+k^6) - 6\,k^4 \\
& \MF{B}_5\phantom{{}_1} = 1+k^{10} + 25 (k^2+k^8) - 494 (k^4+k^6) \\
& \MF{B}_6\phantom{{}_1} = 1 +k^{12} + 36 (k^2+k^{10}) - 5781 (k^4+k^8)
                    - 12184\,k^6 \\
& \MF{B}_7\phantom{{}_1} = 1+k^{14} + 49 (k^2+k^{12}) - 55173 (k^4+k^{10})
                    - 179605 (k^6+k^8) \\
& \MF{B}_8\phantom{{}_1} = 1 + k^{16} + 64 (k^2+k^{14})
            - 502892 (k^4+k^{12}) - 2279488 (k^6+k^{10})-3547930\,k^8 \\
& \MF{B}_9\phantom{{}_1} = 1+k^{18}+81(k^2+k^{16}) - 4537500 (k^4+k^{14})
                    - 27198588(k^6+k^{12}) \\
&\multispan{1}{$\hfill {}- 59331498 (k^8+k^{10})$} \\
& \MF{B}_{10} = 1 + k^{20}+ 100(k^2 + k^{18}) - 40856715 (k^4+ k^{16})
         - 313180080(k^6+k^{14}) \\
&\multispan{1}{$\hfill {}\phantom{-} 909015270\Sic{80} (k^8 + k^{12}) - 1278530856\,k^{10}$}
\end{flalign*}
u.~s.~w.\
\end{minipage}

\Pg{358} \noindent\begin{minipage}{\linewidth}
\footnotesize
\[
\Alrm(\MF{u})_2
  =  1 - \MF{C}_1\frac{\MF{u}^2}{2!}
       + \MF{C}_2\frac{\MF{u}^4}{4!} - \dotsb
       + \Pow{(-1)}{\frakm} \MF{C}_\frakm
         \frac{\MF{u}^{2\frakm}}{(2\frakm)!} \cdots
\]
\begin{flalign*}
&\multispan{1}{\rule{\textwidth}{0pt}} &&\\[-\baselineskip]
& \MF{C}_1\phantom{{}_1} = 1  \\
& \MF{C}_2\phantom{{}_1} = 1+2\,k^2 \\
& \MF{C}_3\phantom{{}_1} = 1+6\,k^2+8\,k^4 \\
& \MF{C}_4\phantom{{}_1} = 1 + 12\,k^2 + 60\,k^4 + 32\,k^6  \\
& \MF{C}_5\phantom{{}_1} = 1 + 20\,k^2 + 348\,k^4+ 448\,k^6 + 128\,k^8 \\
& \MF{C}_6\phantom{{}_1} = 1 + 30\,k^2+ 2372\,k^4+ 4600\,k^6+ 2880\,k^8
      + 512 \,k^{10}\\
& \MF{C}_7\phantom{{}_1} = 1 + 42\,k^2+19308\,k^4 + 51816\,k^6
      + 45024\,k^8 + 16896\,k^{10} + 2048\,k^{12}\\
& \MF{C}_8\phantom{{}_1} = 1 + 56\,k^2 + 169320\,k^4+ 628064\,k^6+ 757264\,k^8
      + 370944\,k^{10} + 93184\,k^{12}+8192\,k^{14}  &&\\
& \MF{C}_9\phantom{{}_1} = 1 + 72\,k^2+ 1515368\,k^4+7594592\,k^6
      + 12998928\,k^8 + 9100288\,k^{10}\\
&\multispan{1}{$\hfill {}+ 2725888\,k^{12} + 491520\,k^{14}
      + 32768\,k^{16} $}  &&\\
& \MF{C}_{10} = 1 + 90\,k^2 + 13623480\,k^4 + 89348080\,k^6 + 211064400\,k^8
      + 219361824\,k^{10}\\
&\multispan{1}{$\hfill {}+ 100242944\,k^{12} + 18450432\,k^{14} + 2506752\,k^{16} + 131072\,k^{18} $}  &&
\end{flalign*}
u.~s.~w.
\[
\Alrm(\MF{u})_3
  =  1 - \MF{D}_1\frac{\MF{u}^2}{2!}
       + \MF{D}_2 \frac{\MF{u}^4}{4!} - \dotsb
       + \Pow{(-1)}{\frakm} \MF{D}_\frakm
         \frac{\MF{u}^{2\frakm}}{(2\frakm)!} \dotsb
\]
\begin{flalign*}
&\multispan{1}{\rule{\textwidth}{0pt}} &&\\[-\baselineskip]
& \MF{D}_1\phantom{{}_1} = k^2 \\
& \MF{D}_2\phantom{{}_1} = 2\,k^2 + k^4 \\
& \MF{D}_3\phantom{{}_1} = 8\,k^2 + 6\,k^4 + k^6 \\
& \MF{D}_4\phantom{{}_1} = 32\,k^2+ 60\,k^4+ 12\,k^6+ k^8 \\
& \MF{D}_5\phantom{{}_1} = 128\,k^2 + 448\,k^4 + 348\,k^6+ 20\,k^8+ k^{10} \\
& \MF{D}_6\phantom{{}_1} = 512\,k^2+ 2880\,k^4+ 4600\,k^8\Sic{81}+ 2372\,k^8
      + 30\,k^{10}+k^{12} \\
& \MF{D}_7\phantom{{}_1} = 2048\,k^2+ 16896\,k^4+ 45024\,k^6+ 51816\,k^8
      + 19308\,k^{10}+ 42\,k^{12} + k^{14} \\
& \MF{D}_8\phantom{{}_1} = 8192\,k^2+ 93184\,k^4+ 370944\,k^6 + 757264\,k^8
      + 628064\,k^{10} + 169320\,k^{12} + 56\,k^{14} + k^{16}  &&\\
& \MF{D}_9\phantom{{}_1} = 32768\,k^2 + 491520\,k^4+ 2725888\,k^6+ 9100288\,k^8
      + 12998928\,k^{10} \\
&\multispan{1}{$\hfill {}+ 7594592\,k^{12} + 1515368\,k^{14}+ 72\,k^{16}
      + k^{18} $}  &&\\
& \MF{D}_{10} = 131072\,k^2 + 2506752\,k^4+ 18450432\,k^6
      + 100242944\,k^8+219361824\,k^{10} \\
&\multispan{1}{$\hfill {}+ 211064400\,k^{12} + 89348080\,k^{14}
      + 13623480\,k^{16} + 90\,k^{18} + k^{20} $}  &&
\end{flalign*}
u.~s.~w.\par\vspace{1.2ex}
\end{minipage}\par\medskip

Ordnet man diese Ausdrücke von $\Alrm(\MF{u})$ u.~s.~w.\ nach Potenzen von $k$, so erscheinen die Coefficienten als unendliche Reihen, die sich aber summiren lassen.

\Sect{11}{\Pg{359}§.~11.}{Uebergang zu den \Auth{Jacobi}'schen Reihen.}{§ 11 Uebergang zu den Jacobi'schen Reihen}

Nunmehr möge gezeigt werden, wie man von den Functionen $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ aus zu den unendlichen Reihen gelangen kann, durch welche \Auth{Jacobi} die elliptischen Functionen auszudrücken gelehrt hat. Dabei nehme ich jedoch an, daß der absolute Betrag des Moduls $k$ kleiner als Eins sei, was erlaubt ist, weil man vermittelst der Formeln
\begin{align*}
  \Alrm\left(k\MF{u}, \smfrac{1}{k}\right)_{\phantom{1}}   &= \Alrm(\MF{u}, k)   &
  \Alrm\left(k\MF{u}, \smfrac{1}{k}\right)_2 &=   \Alrm(\MF{u}, k)_3 \\
  \Alrm\left(k\MF{u}, \smfrac{1}{k}\right)_1 &= k \Alrm(\MF{u}, k)_1 &
  \Alrm\left(k\MF{u}, \smfrac{1}{k}\right)_3 &=   \Alrm(\MF{u}, k)_2 \end{align*}
jede der 4 genannten Functionen, wenn der absolute Betrag des Moduls die Einheit übersteigt, auf eine andere zurückführen kann, bei welcher derselbe kleiner als 1 ist.

Es werde nun, unter dieser Voraussetzung,
\[
\tag{1.}
  \int_0^1 \frac{d\xi}{\sqrt{1 - \xi^2} \sqrt{1-k^2\xi^2}} = \MF{K}, \quad
  \int_1^{\fnfrac{1}{k}}
           \frac{d\xi}{\sqrt{\xi^2 - 1} \sqrt{1-k^2\xi^2}} = \MF{K}'
\]
gesetzt, wobei, um diesen Integralen eine ganz bestimmte Bedeutung zu geben, festgestellt werden möge, es solle bei beiden Integrationen für $\sqrt{1-k^2\xi^2}$ der durch die Reihe
\[
1 - \frac{1}{2}k^2\, \xi^2 - \frac{1}{2\centerdot 4}k^4\, \xi^4 -
\frac{1\centerdot 3}{2\centerdot 4\centerdot 6}k^6\, \xi^6 - \dotsb
\]
gegebene Werth dieser Wurzelgröße, und bei der ersten
\[
\sqrt{1-\xi^2} = 1 - \frac{1}{2}\xi^2 - \frac{1}{2\centerdot 4}\xi^4 -
\frac{1\centerdot 3}{2\centerdot 4\centerdot 6}\xi^6 - \dotsb,
\]
so wie bei der zweiten
\[
\sqrt{\xi^2-1} = \xi - \frac{1}{2}\xi^3\Sic{82} - \frac{1}{2\centerdot 4}\xi^5\Sic{83} -
\frac{1\centerdot 3}{2\centerdot 4\centerdot 6}\xi^7\Sic{84} - \dotsb
\]
genommen werden. Dann erhält man, wenn man die Reihe
\[
1 + \biggl(\frac{1}{2}\biggr)^2 k^2 +
\biggl(\frac{1\centerdot 3}{2\centerdot 4}\biggr)^2 k^4 + \dots +
\biggl(\frac{1\centerdot 3 \dotsm (2n-1)}{2\centerdot 4 \dotsm\hfill 2n\hfill}\biggr)^2 k^{2n} + \dotsb
\quad\text{mit}\quad \mathfrak{K},
\]
und die Summe ihrer $(n + 1)$ ersten Glieder
\[
1 + \biggl(\frac{1}{2}\biggr)^2 k^2 +
\biggl(\frac{1\centerdot 3}{2\centerdot 4}\biggr)^2 k^4 + \dots +
\biggl(\frac{1\centerdot 3 \dotsm (2n-1)}{2\centerdot 4 \dotsm\hfill 2n\hfill}
  \biggr) k^{2n}\Sic{85}
\quad\text{mit}\quad \mathfrak{K}_n
\]
bezeichnet, \Pg{360}
\[
\tag{2.}
\left\{\begin{aligned}
  \MF{K}\phantom{'} &= \frac{\pi}{2} \mathfrak{K} \\
  \MF{K}' &= \mathfrak{K} \log \biggl(\frac{4}{k}\biggr) - (\mathfrak{K} - 1) -
  \frac{2}{3\centerdot 4}(\mathfrak{K} - \mathfrak{K}_1) -
  \frac{2}{5\centerdot 6}(\mathfrak{K} - \mathfrak{K}_2) - \dotsb,
\end{aligned}\right.
\]
und es ergeben sich die folgenden Gleichungen
\[
\tag{3.}
\left\{\begin{aligned}
  & \sn(\MF{K}) = 1
  && \cn(\MF{K}) = 0
  && \dn(\MF{K}) = k'
  \\
  & \sn(\MF{K}-i\MF{K}') = \smfrac{1}{k}
  && \cn(\MF{K}-i\MF{K}') = \smfrac{k'i}{k}
  && \dn(\MF{K}-i\MF{K}') = 0,
\end{aligned}\right.
\]
in denen
\[
\tag{4.}
k' = \sqrt{1-k^2} = 1 - \frac{1}{2}k^2 - \frac{1}{2\centerdot 4}k^4 - \dotsb
\]
ist.

Die Herleitung derselben, so wie auch die Entwicklung der Reihen für $\MF{K}$ und $\MF{K}'$, muß bei dem hier eingeschlagenen Wege, die Theorie der elliptischen Functionen zu begründen, in einer etwas andern als der gewöhnlichen Weise geschehen. Doch gehe ich hierauf nicht näher ein, sondern verweise auf das folgende Kapitel, wo man alles, was hier zu bemerken wäre, in den daselbst anzustellenden allgemeinern Untersuchungen gehörig erörtert finden wird.

Die Formeln für $\sn(\MF{u}\pm \MF{v})$, $\cn(\MF{u}\pm \MF{v})$, $\dn(\MF{u}\pm \MF{v})$ führen sodann, wenn man $\MF{v}=\MF{K}$, und $\MF{v}=\MF{K}-i\MF{K}'$ setzt, zu den Relationen
\begin{gather*}
  \tag{5.}
  \left\{\begin{aligned}
\multispan{2}{\rule{13em}{0pt}}&
\multispan{2}{\rule{13em}{0pt}}
\\[-\baselineskip]
    \sn(\MF{u}+\MF{K}) &= \frac{\cn \MF{u}}{\dn \MF{u}} &
    \sn(\MF{u}-\MF{K}) &= - \frac{\cn \MF{u}}{\dn \MF{u}} \\[1ex]
    \cn(\MF{u}+\MF{K}) &= \frac{-k' \sn \MF{u}}{\dn \MF{u}} &
    \cn(\MF{u}-\MF{K}) &= \frac{k' \sn \MF{u}}{\dn \MF{u}} \\[1ex]
    \dn(\MF{u}+\MF{K}) &= \frac{k'}{\dn \MF{u}} &
    \dn(\MF{u}-\MF{K}) &= \frac{k'}{\dn \MF{u}}
  \end{aligned}\right. \\[1.5ex]
  \tag{6.}
  \left\{\begin{aligned}
\multispan{2}{\rule{13em}{0pt}}&
\multispan{2}{\rule{13em}{0pt}}
\\[-\baselineskip]
    \sn(\MF{u}+\MF{K}-i\MF{K}') &= \frac{\dn \MF{u}}{k \cn \MF{u}} &
    \sn(\MF{u}-\MF{K}+i\MF{K}') &= - \frac{\dn \MF{u}}{k \cn \MF{u}} \\[1ex]
    \cn(\MF{u}+\MF{K}-i\MF{K}') &= \frac{k'i}{k \cn \MF{u}} &
    \cn(\MF{u}-\MF{K}+i\MF{K}') &= \frac{k'i}{k \cn \MF{u}} \\[1ex]
    \dn(\MF{u}+\MF{K}-i\MF{K}') &= - \frac{ik' \sn \MF{u}}{\cn \MF{u}} &
    \dn(\MF{u}-\MF{K}+i\MF{K}') &= \frac{ik' \sn \MF{u}}{\cn \MF{u}}.
  \end{aligned}\right.
\end{gather*}
Und wenn man in diesen letztern Formeln $\MF{u}-\MF{K}$, sowie auch $\MF{u}+\MF{K}$ für $\MF{u}$ setzt, so erhält man \Pg{361}
\[
\tag{7.}
\left\{ \begin{alignedat}{4}
& \sn(\MF{u} + i\MF{K}') &= \Neg \frac{1}{k \sn\MF{u}} \qquad
& \sn(\MF{u} - i\MF{K}') &= \frac{1}{k \sn\MF{u}}
\\[1ex]
& \cn(\MF{u} + i\MF{K}') &= \frac{-i\dn\MF{u}}{\sn\MF{u}}\Sic{86} \qquad
& \cn(\MF{u} - i\MF{K}') &= \frac{ i\dn\MF{u}}{\sn\MF{u}}\Sic{87}
\\[1ex]
& \dn(\MF{u} + i\MF{K}') &= \frac{-i\cn\MF{u}}{\sn\MF{u}} \qquad
& \dn(\MF{u} - i\MF{K}') &= \frac{ i\cn\MF{u}}{\sn\MF{u}}.
\end{alignedat}\right.
\]
Aus (5, 7) folgt nun
\[
\tag{8.}
\left\{ \begin{aligned}
  \sn(\MF{u} +  \MF{K})  &=    -\sn(\MF{u}- \MF{K}) &\qquad
  \sn(\MF{u} + i\MF{K}') &= \Neg\sn(\MF{u}-i\MF{K}')
\\[1ex]
  \cn(\MF{u} +  \MF{K})  &=    -\cn(\MF{u}- \MF{K}) &\qquad
  \cn(\MF{u} + i\MF{K}') &=    -\cn(\MF{u}-i\MF{K}')
\\[1ex]
  \dn(\MF{u} +  \MF{K})  &= \Neg\dn(\MF{u}- \MF{K}) &\qquad
  \dn(\MF{u} + i\MF{K}') &=    -\dn(\MF{u}-i\MF{K}')
\end{aligned}\right.
\]
und hieraus, indem man $\MF{u}+\MF{K}$ und $\MF{u}+i\MF{K}'$ für $\MF{u}$ setzt,
\[
\tag{9.}
\left\{
  \begin{aligned}
  \sn(\MF{u} +  2\MF{K})  &=    -\sn \MF{u} &\qquad
  \sn(\MF{u} + 2i\MF{K}') &= \Neg\sn \MF{u}
\\[1ex]
  \cn(\MF{u} +  2\MF{K})  &=    -\cn \MF{u} &\qquad
  \cn(\MF{u} + 2i\MF{K}') &=    -\cn \MF{u}
\\[1ex]
  \dn(\MF{u} +  2\MF{K})  &= \Neg\dn \MF{u} &\qquad
  \dn(\MF{u} + 2i\MF{K}') &=    -\dn \MF{u}.
\end{aligned}\right.
\]
Diese Gleichungen führen endlich zu den folgenden allgemeinern, in denen $\frakm$, $\frakn$ beliebige ganze Zahlen bedeuten:
\[
\tag{10.}
\left\{
\begin{aligned}
  \sn(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')
&= \Pow{(-1)}{\frakm}\sn \MF{u}  \\
  \cn(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')
&= \Pow{(-1)}{\frakm + \frakn}\cn \MF{u}  \\
  \dn(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')
&= \Pow{(-1)}{\frakn}\dn \MF{u}.
\end{aligned}\right.
\]
Man hat ferner, wenn man
\begin{gather*}
  \frac{d\, \Alrm(\MF{u})}{d\MF{u}} \quad\text{mit $\Alrm'(\MF{u})$ bezeichnet},
\\[1ex]
\tag{11.}
  d\, \frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} = -k^2 \sn^2 \MF{u}\, d\MF{u},
\end{gather*}
oder wenn
\begin{gather*}
  \xi = \sn \MF{u},  \\[1ex]
\tag{12.}
  d\, \frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})}
= -\frac{k^2 \xi^2\, d\xi}{\sqrt{1-\xi^2} \sqrt{1-k^2\xi^2}}.
\end{gather*}
Wird daher
\[
\tag{13.}
\int_0^1 \frac{k^2 \xi^2\, d\xi}{\sqrt{1-\xi^2} \sqrt{1-k^2\xi^2}} = \MF{J},
\quad
\int_1^{\fnfrac{1}{k}}
  \frac{k^2 \xi^2\, d\xi}{\sqrt{\xi^2-1} \sqrt{1-k^2\xi^2}} = \MF{J}',
\]
gesetzt, mit der Bestimmung, daß bei jeder dieser Integrationen $\xi$ und die \Pg{362} Wurzelgrößen dieselben Werthe durchlaufen sollen, wie bei der entsprechenden, durch welche man beziehl. $\MF{K}$ oder $\MF{K}'$ findet; so ergiebt sich
\[
\tag{14.}
\frac{\Alrm'(\MF{K})}{\Alrm(\MF{K})} = -\MF{J} \quad
\frac{\Alrm'(\MF{K}-i\MF{K}')}{\Alrm(\MF{K}-i\MF{K}')} = -\MF{J}+i\MF{J}'.
\]
Aus den Gleichungen (11, 8) aber folgt
\[
d \frac{\Alrm'(\MF{u}+\MF{K})}{\Alrm(\MF{u}+\MF{K})} =
d \frac{\Alrm'(\MF{u}-\MF{K})}{\Alrm(\MF{u}-\MF{K})},
\]
und daher
\[
\frac{\Alrm'(\MF{u}+\MF{K})}{\Alrm(\MF{u}+\MF{K})} =
\frac{\Alrm'(\MF{u}-\MF{K})}{\Alrm(\MF{u}-\MF{K})} + \MF{C},
\]
wo $\MF{C}$ eine von $\MF{u}$ unabhängige Größe bedeutet. Indem man $\MF{u} = 0$ nimmt, und bemerkt, daß $\Alrm(\MF{u})$ eine gerade, $\Alrm'(\MF{u})$ aber eine ungerade Function von $\MF{u}$ ist, findet sich
\[
\MF{C} = \frac{\Alrm'(\MF{K})}{\Alrm(\MF{K})} -
\frac{\Alrm'(-\MF{K})}{\Alrm(-\MF{K})} =
2\frac{\Alrm'(\MF{K})}{\Alrm(\MF{K})} = -2\MF{J}.
\]
Setzt man nun in der vorhergehenden Gleichung $\MF{u}+\MF{K}$ für $\MF{u}$, so ergiebt sich
\[
\tag{15.}
\frac{\Alrm'(\MF{u}+2\MF{K})}{\Alrm(\MF{u}+2\MF{K})} =
\frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} - 2\MF{J}.
\]
In ganz ähnlicher Weise findet sich
\[
\tag{16.}
\frac{\Alrm'(\MF{u}+2\MF{K}-2i\MF{K}')}{\Alrm(\MF{u}+2\MF{K}-2i\MF{K}')} =
\frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} - 2\MF{J} + 2i\MF{J}'.
\]
Und wenn man in dieser Gleichung $\MF{u}+2i\MF{K}'$ an die Stelle von $\MF{u}$ setzt, so kommt
\[
\tag{17.}
\frac{\Alrm'(\MF{u}+2i\MF{K}')}{\Alrm(\MF{u}+2i\MF{K}')} =
\frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} - 2i\MF{J}',
\]
worauf man dann aus (15, 17) die allgemeinere Relation
\[
\tag{18.}
\frac{\Alrm'(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')}
     {\Alrm(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')} =
\frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} - 2\frakm \MF{J} + 2\frakn i\MF{J}'\Sic{88}
\]
herleiten kann.

Jetzt werde zur Abkürzung
\[
\tag{19.}
\left\{\begin{alignedat}{2}
  \frakm \MF{K} &+ \frakn i\MF{K}' &&= \omega \\
  \frakm \MF{J} &+ \frakn i\MF{J}' &&= \eta
\end{alignedat}\right.
\]
gesetzt. Dann folgt aus der vorstehenden Gleichung
\[
\Alrm(\MF{u} + 2\omega) = \MF{C} \centerdot \Pow{e}{-2\eta \MF{u}}\Alrm(\MF{u}),
\]
wo $\MF{C}$ eine Constante bedeutet. Zur Bestimmung derselben setze man $\MF{u}=-\omega$, \Pg{363} so findet sich
\[
\Alrm(\omega) = \MF{C}\Pow{e}{2\eta\omega}\Alrm(-\omega)
  = \MF{C}\Pow{e}{2\eta\omega}\Alrm(\omega),
\]
und daher, wofern nicht $\Alrm(\omega) = 0$ ist, $\MF{C} = \Pow{e}{-2\eta\omega}$. Es wird aber, wie aus der Gleichung
\[
\frac{d^2\log\Alrm(\MF{u})}{d\MF{u}^2} = -k^2\sn^2 \MF{u}
\]
folgt, $\Alrm(\omega)$ nur dann ${}=0$, wenn $\sn\omega=\infty$ ist; was, wie die Formeln (7, 10) lehren, nur der Fall ist, wenn für $\frakm$ eine gerade und für $\frakn$ eine ungerade Zahl angenommen wird. Dann aber ist, wie die Gleichung
\[
\frac{d^2\log\Alrm(\MF{u})_1}{d\MF{u}^2} = - \frac{1}{\sn^2 \MF{u}}
\]
zeigt, $\Alrm(\omega)_1$ nicht ${}=0$; und da man, nach (10.), jetzt $\sn(\MF{u}+2\omega) = \sn \MF{u}$ hat, und somit aus der vorstehenden Gleichung für $\Alrm(\MF{u}+2\omega)$
\[
\Alrm(\MF{u}+2\omega)_1 = \MF{C}\Pow{e}{-2\eta\MF{u}}\Alrm(\MF{u})_1
\]
folgt, so findet sich jetzt, wenn man wieder $\MF{u}=-\omega$ setzt, $\MF{C}=-\Pow{e}{-2\eta\omega}$. Demgemäß hat man
\[
\Alrm(\MF{u}+2\omega) = \pm \Pow{e}{-2\eta(\MF{u}+\omega)}\Alrm(\MF{u}),
\]
in welcher Gleichung das untere Zeichen gilt, wenn $\frakm$ gerade und gleichzeitig $\frakn$ ungerade, oder wenn das Product $(\frakm+1)\frakn$ ungerade ist. Daher
\[
\Alrm(\MF{u}+2\omega) = \Pow{(-1)}{(\frakm+1)\frakn} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u}).
\]
Verbindet man nun mit dieser Gleichung die unter (10.) aufgestellten, so ergeben sich für die Functionen $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ folgende Relationen:
\[
\tag{20.}
\left\{
\begin{aligned}
  \Alrm(\MF{u}+2\omega)_{\phantom{1}} &=
    \Pow{(-1)}{\frakm \frakn + \frakn} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u}) \\
  \Alrm(\MF{u}+2\omega)_1 &=
    \Pow{(-1)}{\frakm \frakn + \frakm + \frakn} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u})_1 \\
  \Alrm(\MF{u}+2\omega)_2 &=
    \Pow{(-1)}{\frakm \frakn + \frakm} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u})_2 \\
  \Alrm(\MF{u}+2\omega)_3 &=
    \Pow{(-1)}{\frakm \frakn} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u})_3\;.
\end{aligned}\right.
\]
Diese Gleichungen sprechen charakteristische Eigenschaften der Functionen $\Alrm(\MF{u})$ u.~s.~w.\ aus, und führen in einfacher Weise zur Darstellung derselben durch die \Auth{Jacobi}'schen Reihen. Dabei ist die bekannte unter den Größen $\MF{K}$, $\MF{K}'$, $\MF{J}$, $\MF{J}'$ statt findende Relation von wesentlicher Bedeutung, die man aus den vorhergehenden Formeln folgendermaßen erhält.

\Pg{364} Aus (20.) folgt
\begin{align*}
  \Alrm(\MF{u} + 2 \MF{K} )_3 &= \Pow{e}{-2 \MF{J} (\MF{u}+ \MF{K} )} \Alrm(\MF{u})_3  \\
  \Alrm(\MF{u} + 2i\MF{K}')_3 &= \Pow{e}{-2i\MF{J}'(\MF{u}+i\MF{K}')} \Alrm(\MF{u})_3.
\intertext{Setzt man in der ersten dieser Gleichungen $\MF{u}+2i\MF{K}'$, und in der andern
$\MF{u}+2\MF{K}$ für $\MF{u}$, so kommt }
\Alrm(\MF{u} + 2\MF{K} + 2i\MF{K}')_3 &= \Pow{e}{-2 \MF{J} (\MF{u}+2i\MF{K}'+ \MF{K} )} \Alrm(\MF{u}+2i\MF{K}')_3 \\
                     &= \Pow{e}{-2 \MF{J} (\MF{u}+2i\MF{K}'+ \MF{K} )-2i\MF{J}'(\MF{u}+i\MF{K}')} \Alrm(\MF{u})_3, \\[1ex]
\Alrm(\MF{u} + 2\MF{K} + 2i\MF{K}')_3 &= \Pow{e}{-2i\MF{J}'(\MF{u}+2\MF{K}  +i\MF{K}')} \Alrm(\MF{u}+2\MF{K})_3 \\
                     &= \Pow{e}{-2i\MF{J}'(\MF{u}+2\MF{K}  +i\MF{K}')-2\MF{J}(\MF{u}+\MF{K})} \Alrm(\MF{u})_3.
\intertext{Folglich muß }
  \Pow{e}{-4     \MF{J}\MF{K}'i} &= \Pow{e}{-4\MF{K}\MF{J}'i} \\
  \Pow{e}{ 4(\MF{K}\MF{J}'-\MF{J}\MF{K}')i} &= 1,
\intertext{d.~h.\ es muß }
  \MF{K}\MF{J}' - \MF{J}\MF{K}' &= \mu\, \frac{\pi}{2}
\end{align*}
sein, wo $\mu$ eine ganze Zahl bedeutet. Nun aber erhält man, wenn man die Größen $\MF{J}$, $\MF{J}'$ in ähnlicher Weise wie $\MF{K}$, $\MF{K}'$ in Reihen entwickelt
\[
\tag{21.}
\left\{\begin{aligned}
  \MF{J}  &= \frac{\pi}{2}\, \frakJ \\
  \MF{J}' &= \frakJ\log \frac{4}{k} + 1 - (\frakJ - \frakJ_1)
      - \frac{2}{3\centerdot 4} (\frakJ - \frakJ_2)
      - \frac{2}{5\centerdot 6} (\frakJ - \frakJ_3)- \cdots
\end{aligned}\right.
\]
wo
\begin{align*}
\multispan{2}{\rule{.9\textwidth}{0pt}} \\[-1.5\baselineskip]
  \frakJ_{\phantom{1}} &= \tfrac{1}{2}k^2 +
  \tfrac{3}{4}\biggl(\frac{1}{2}\biggr)^2\! k^4 +
  \tfrac{5}{6}\biggl(\frac{1\centerdot3}{2\centerdot4}\biggr)^2\! k^6 +
  \tfrac{7}{8}\biggl(\frac{1\centerdot3\centerdot5}
                         {2\centerdot4\centerdot6}\biggr)^2\! k^8 +\cdots
\\
  \frakJ_1 &= \tfrac{1}{2} \centerdot \tfrac{1}{2}k^2, \qquad
  \frakJ_2  = \tfrac{1}{2}k^2
            + \tfrac{1}{2}\centerdot \tfrac{3}{4}
              \biggl(\frac{1}{2}\biggr)^2\! k^4 \quad\text{etc.}
\\
  \frakJ_n &=  \tfrac{1}{2} k^2
            +  \tfrac{3}{4}\biggl(\frac{1}{2}\biggr)^2\! k^4 + \dotsb +
               \frac{2n-3}{2n-2}\biggl(
                 \frac{1\centerdot3\dotsm 2n-5}
                      {2\centerdot4\dotsm 2n-4}\Sic{89} \biggr)^2\! k^{2n-2}
\\
\multispan{2}{\hfill${}
  + \tfrac{1}{2}\dfrac{2n-1}{2n}
    \biggl( \dfrac{1\centerdot3\dotsm(2n-3)}
                 {2\centerdot4\dotsm(2n-2)} \biggr)^2\! k^{2n} $}
\end{align*}
ist; und man hat daher
\[
\left.\begin{aligned}
\MF{K}' &= \frac{2\MF{K}}{\pi}\log\biggl(\frac{4}{k}\biggr) + {}  \\[1ex]
\MF{J}' &= 1 + \frac{2\MF{J}}{\pi}\log\biggl(\frac{4}{k}\biggr) + {}\
\end{aligned}\right\}
\quad\text{Glieder, welche für $k = 0$ verschwinden.}
\]
Substituirt man diese Ausdrücke in die vorstehende Gleichung, so findet sich, \Pg{365} daß $\mu = 1$ ist. Mithin hat man
\[
\tag{22.}
\MF{K}\MF{J}'-\MF{J}\MF{K}' = \frac{\pi}{2},
\]
aus welcher Gleichung sich, wenn man
\begin{align*}
\omega &= \frakm \MF{K}   + \frakn i\MF{K}' &
\eta &= \frakm \MF{J}  + \frakn i\MF{J}' \\
\omega' &= \frakm'\MF{K} + \frakn'i\MF{K}' &
\eta' &= \frakm'\MF{J} + \frakn'i\MF{J}'
\end{align*}
setzt, und nun unter $\frakm$, $\frakn$, $\frakm'$, $\frakn'$ ganz willkührliche Größen versteht, die allgemeinere
\[
\tag{23.}
\omega\,\eta' - \eta\,\omega' = (\frakm\,\frakn' - \frakn\,\frakm')\,\frac{\pi}{2}i
\]
ergiebt.

\Sect{12}{§.~12.}{Fortsetzung.}{§ 12 Fortsetzung}

Man bezeichne jetzt mit $\MF{F}(\MF{u})$ irgend eine der Functionen $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$, so hat man nach dem Vorhergehenden, wenn $\frakm$, $\frakn$ zwei beliebige ganze Zahlen bedeuten, und
\[
\frakm \MF{K} + \frakn i\MF{K}' = \omega \qquad
\frakm \MF{J} + \frakn i\MF{J}' = \eta
\]
gesetzt wird,
\[
\MF{F}(\MF{u} + 2\omega) = \Pow{e}{-2\eta(\MF{u}+\omega)+m\pi i} \MF{F}(\MF{u}),
\]
wo $m$ für jede Function durch die Formeln (20.) bestimmt ist. Diese Gleichung läßt sich folgendermaßen darstellen:
\[
  \Powfr{e}{\fnfrac{\eta}{2\omega}(\MF{u}+2\omega)^2
     - \fnfrac{m\pi i}{2\omega}(\MF{u}+2\omega)} \MF{F}(\MF{u}+2\omega)
= \Powfr{e}{\fnfrac{\eta\MF{u}^2}{2\omega}
     - \fnfrac{m\pi i}{2\omega}\MF{u}}           \MF{F}(\MF{u}),
\]
und zeigt dann, daß
\[
\Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}
   - \fnfrac{m\pi i}{2\omega}\MF{u}} \MF{F}(\MF{u})
\]
eine \textit{periodische} Function von $\MF{u}$ ist. Nun gilt aber folgender allgemeiner Satz:
\begin{quote}
\textit{Eine eindeutige periodische Function einer unbeschränkt veränderlichen Größe $\MF{u}$ läßt sich, mag nun die Periode, die durch $a$ bezeichnet werde, reell oder imaginär sein, wenn sie zugleich den Charakter einer ganzen rationalen Function -- in dem oben erklärten Sinne des Worts -- besitzt, stäts, und zwar nur auf eine einzige Weise, durch eine für jeden Werth von $\MF{u}$ convergirende Reihe von der Form
\[
{\tsum\limits_\nu}
\Biggl\{\MF{A}_\nu\, \Powfr{e}{\fnfrac{2\nu\pi}{a}\MF{u}i}\Biggr\}
\]
\Pg{366} darstellen, wo der Zeiger $\nu$, auf den sich das Summenzeichen bezieht, die Reihe der ganzen Zahlen von $-\infty$ bis $+\infty$ zu durchlaufen hat, und die Coefficienten $\MF{A}_\nu$ von $\MF{u}$ unabhängig sind}.
\end{quote}

Zum Beweise werde die Function, in welche die in Rede stehende durch die Substitution
\[
\MF{u}=\frac{a}{2\pi}\MF{v}
\]
übergeht, mit $f(\MF{v})$ bezeichnet, so hat man
\[
f(\MF{v} + 2\pi) = f(\MF{v}).
\]
Setzt man nun
\[
\MF{v} = t+ si,
\]
und versteht unter $t$, $s$ reelle Größen, so hat man nach dem \Auth{Fourier}'schen Satze, indem $f(t+si)$ eine continuirliche Function von $t$, $s$ ist, welche in Beziehung auf $t$ die Periode $2\pi$ besitzt,
\[
2\pi i\centerdot f(t+si) = \tsum \MF{B}_\nu\, \Pow{e}{\nu ti},
\]
wo
\[
\MF{B}_\nu = \int_0^{2\pi} f(t+si)\, \Pow{e}{-\nu ti}\,dt
\]
ist. Zugleich weiß man, daß sich $f(t+si)$ auf keine andere Weise in dieser Form darstellen läßt. Nun ist aber nicht nur $f(t+si)$ eine continuirliche Function von $t$, $s$, sondern auch, nach dem, was hinsichtlich des analytischen Charakters von $f(\MF{v})$ angenommen worden ist,
\[
\frac{\partial f(t+si)}{\partial t} \quad\text{und}\quad
\frac{\partial f(t+si)}{\partial s} =
i\,\frac{\partial f(t+si)}{\partial t}.
\]
Mithin müssen auch $\MF{B}_\nu$ und $\dfrac{\partial \MF{B}_\nu}{\partial s}$ continuirliche Functionen von $s$ sein, und man hat daher
\begin{align*}
   \frac{\partial\centerdot \MF{B}_\nu\, \Pow{e}{\nu s}}{\partial s}
&= \frac{\partial \int_0^{2\pi} f(t+si)\,\Pow{e}{-\nu(t+si)i}\,dt}{\partial s} \\
&= \int_0^{2\pi}\biggl(\frac{\partial f(t+si)}{\partial s}
 + \nu f(t+si)\biggr)\, \Pow{e}{-\nu(t+si)i}\, dt.
\end{align*}
Aber
\begin{align*}
\int_0^{2\pi} \frac{\partial f(t+si)}{\partial s}\, \Pow{e}{-\nu(t+si)i}\, dt
&= i\int_0^{2\pi} \frac{\partial f(t+si)}{\partial t}\, \Pow{e}{-\nu(t+si)i}\, dt \\
&= -\nu \int_0^{2\pi} f(t+si)\, \Pow{e}{-\nu(t+si)i}\, dt,
\end{align*}
\Pg{367} indem $f(t+si)\,\Pow{e}{-\nu (t+si)i}$ für $t=0$ und $t=2\pi$ denselben Werth hat. Daher ist
\[
\frac{\partial \centerdot \MF{B}_{\nu}\, \Pow{e}{\nu s}}{\partial s} = 0,
\]
d.~h.\ der Werth von $\MF{B}_{\nu}\, \Pow{e}{\nu s}$ ist unabhängig von $s$, und bleibt, weil $\MF{B}_\nu$ eine continuirliche Function dieser Größe ist, für jeden Werth von $s$ derselbe. Bezeichnet man ihn durch $2\pi i \MF{A}_\nu$, wo man dann, indem $s=0$ genommen wird,
\begin{align*}
  2\pi i \MF{A}_{\nu} &= \int_0^{2 \pi} f(t)\, \Pow{e}{-\nu ti}\, dt
\intertext{erhält, so ist }
  \MF{B}_{\nu} &= 2\pi i\MF{A}_{\nu}\, \Pow{e}{-\nu s},
\intertext{und es ergiebt sich }
  f(t+si) &= \tsum\limits_{\nu} \MF{A}_{\nu}\, \Pow{e}{\nu(t+si)i}
\intertext{für alle Werthe von $t$, $s$, oder }
f(\MF{v}) &= \tsum\limits_{\nu} \MF{A}_{\nu}\, \Pow{e}{\nu \MF{v}i}
\end{align*}
für jeden complexen Werth von $\MF{v}$, woraus, wenn man $\smfrac{2\pi\MF{u}}{a}$ für $\MF{v}$ setzt, die angegebene Reihe für die ursprüngliche Function sich unmittelbar ergiebt\footnotemark. \footnotetext{Setzt man $\Powfr{e}{\fnfrac{2\pi \MF{u}i}{a}}\!\! = x$, so gehören zu jedem Werthe von $x$ zwar unendlich viele von $\MF{u}$, für die aber, da sie sich nur um ein Vielfaches von $a$ unterscheiden, die betrachtete Function denselben Werth hat. Man kann daher die letztere als eine eindeutige Function von $x$ ansehn, die durch $\varphi(x)$ bezeichnet werden möge. Dann ist leicht zu zeigen, daß nicht nur $\varphi(x)$, sondern auch $\smfrac{\partial \varphi (x)}{\partial x}$ sich continuirlich mit $x$ ändert, ohne jemals unendlich groß zu werden, sobald man nur für den absoluten Betrag von $x$ irgend eine, wenn auch noch so kleine Gränze festsetzt, oberhalb welcher er bleiben soll. Dies reicht aber, nach einem von \Auth{Cauchy} gegebenen Theorem hin, um nachzuweisen, daß sich $\varphi(x)$ durch eine für jeden Werth von $x$, der nicht Null ist, convergirende Reihe
\[
\tsum \Underset{\nu = -\infty \dots + \infty}{ \{\quad \MF{A}_\nu\, x^\nu \quad\} }
\]
darstellen läßt; woraus der aufgestellte Satz unmittelbar folgt. Ich habe es aber hier vorgezogen, denselben aus dem \Auth{Fourier}'schen abzuleiten.}

Uebrigens ist leicht zu zeigen, daß sich eine Reihe von der betrachteten Form, wenn sie für \textit{jeden} Werth von $\MF{u}$ convergirt, immer in eine andere von der Gestalt
\[
\tsum \Underset{\nu = 0 \dots \infty}
               { \Bigl\{\: \MF{A}'_\nu\, \MF{u}^\nu \:\Bigr\} },
\]
\textit{die ebenfalls beständig convergent ist,} unmwandeln läßt\Sic{90}; woraus erhellt, daß der bewiesene Satz eben nur dann gilt, wenn die Function, um die es sich handelt, den Charakter einer ganzen rationalen hat.

\Pg{368} Hiernach läßt sich
\[
\Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}
    -\fnfrac{m\pi i}{2\omega}\MF{u}} \MF{F}(\MF{u})
\]
in eine beständig convergirende Reihe
\[
{\tsum\limits_\nu} \Bigl\{
  \MF{A}_\nu\, \Powfr{e}{\fnfrac{\nu\pi \MF{u}i}{\omega}}
\Bigr\}
\]
entwickeln, und es handelt sich jetzt um die Bestimmung der Coefficienten derselben. Dazu gelangt man auf folgende Weise. Man darf unbeschadet der Allgemeinheit annehmen, daß $\frakm$, $\frakn$ keinen gemeinschaftlichen Factor haben. Dann kann man zwei andere ganze Zahlen $\frakm'$, $\frakn'$ dergestalt bestimmen, daß
\[
\frakm\, \frakn' - \frakn\, \frakm' = 1
\]
ist, und es gelten, wenn man mit $\omega'$, $\eta'$, $m'$ die Größen bezeichnet, in welche $\omega$, $\eta$, $m$ übergehn, indem $\frakm'$, $\frakn'$ an die Stelle von $\frakm$, $\frakn$ treten, für $\MF{F}(\MF{u})$ die beiden Gleichungen
\[
\tag{1.}
\left\{
\begin{aligned}
  \MF{F}(\MF{u}+2\omega)
    &= \Pow{e}{-2\eta (\MF{u}+\omega )+m \pi i}\MF{F}(\MF{u})
\\
  \MF{F}(\MF{u}+2\omega')
    &= \Pow{e}{-2\eta'(\MF{u}+\omega')+m'\pi i}\MF{F}(\MF{u}),
\end{aligned}\right.
\]
während zugleich die Größen $\omega$, $\eta$, $\omega'$, $\eta'$ der Formel (23.) des v.~§.\ gemäß durch die Relation
\[
\tag{2.}
\omega\,\eta' - \eta\,\omega' = \frac{\pi}{2}i
\]
mit einander verbunden sind. Man kann dabei bemerken, daß diese Gleichungen bestehen bleiben, wenn
\begin{alignat*}{8}
&&\omega'\!,&&\ -\omega,&&\ \eta'\!,&&\ -\eta,&&\ m'\!,&&\ -m \\
\text{an die Stelle von} \quad && \omega,&&\quad \omega'\!,&&\quad \eta,&&\quad \eta'\!,&&\quad m,&&\quad m'
\end{alignat*}
treten, wie man sofort sieht, sobald man nur in der ersten $\MF{u}-2\omega$ für $\MF{u}$ setzt, und $\Pow{e}{-2\eta(\MF{u}-\omega)+m\pi i}$ auf die andere Seite bringt. Man wird daher aus jeder Gleichung, welche eine Folge der vorstehenden (1, 2) ist, sofort eine neue ableiten können, indem man in ihr die angegebenen Substitutionen macht.

Es werde jetzt
\[
\tag{3.}
\frac{\eta'\MF{u}^2}{2\omega'} - \frac{\eta \MF{u}^2}{2\omega} =
\frac{\pi i\MF{u}^2}{4\omega\omega'} \quad\text{mit}\quad \chi(\MF{u})
\]
bezeichnet, und \Pg{369}
\begin{align*}
\tag{4.}
\Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega } + \chi(\MF{u}-m'\omega)}\MF{F}(\MF{u})
&= f(\MF{u})
\\[1ex]
\tag{5.}
\Powfr{e}{\fnfrac{\eta'\MF{u}^2}{2\omega'} - \chi(\MF{u}+m \omega')}\MF{F}(\MF{u})
&= f'(\MF{u})
\end{align*}
gesetzt. Dann hat man für beliebige Werthe von $p$, $q$
\[
\tag{6.}
\left\{ \begin{alignedat}{4}
&  \chi(\MF{u} + p\omega) &&- \chi (\MF{u})
&&= \frac{p \pi i}{2 \omega'} \biggl( \MF{u} + \frac{p\omega}{2} \biggr)
\\[1ex]
&  \chi(\MF{u} + q\omega') &&- \chi (\MF{u})
&&= \frac{q \pi i}{2 \omega} \biggl( \MF{u} + \frac{q\omega'}{2} \biggr),
\end{alignedat}\right.
\]
woraus weiter
\[
\tag{7.}
\left\{ \begin{alignedat}{4}
&   \chi(\MF{u} + p\omega + q\omega') &&- \chi(\MF{u} + q\omega')
&&= \chi(\MF{u} + p\omega) &&- \chi(\MF{u}) + \frac{pq}{2} \pi i,
\quad\text{oder}
\\[1ex]
&   \chi(\MF{u} + p\omega + q\omega') &&- \chi(\MF{u} + p\omega)
&&= \chi(\MF{u} + q\omega') &&- \chi(\MF{u}) + \frac{pq}{2} \pi i
\end{alignedat}\right.
\]
folgt.

Die Gleichung (4.) läßt sich nun auch so schreiben:
\[
f(\MF{u})
  = \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}
  + \chi(\MF{u}-m' \omega) - \chi (\MF{u})} \MF{F}(\MF{u}),
\]
und man hat daher, indem
\[
  \frac{\eta' (\MF{u} + 2 \omega')^2}{2\omega'}
= \frac{\eta' \MF{u}^2}{2 \omega'} + 2\eta' (\MF{u}+ \omega'),
\]
und nach (7.), wenn $p =-m'$, $q=2$ genommen wird
\[
  \chi(\MF{u} - m' \omega + 2 \omega') - \chi (\MF{u} + 2 \omega')
= \chi(\MF{u} - m' \omega ) - \chi (\MF{u}) -m' \pi i
\]
ist, in Folge von (1.)
\[
\tag{8.}  f(\MF{u} + 2 \omega' ) = f(\MF{u}).
\]
Ebenso, oder wenn man die vorhin angegebenen Substitutionen macht, wodurch sich $\chi(\MF{u})$ in $-\chi(\MF{u})$, $f(\MF{u})$ in $f'(\MF{u})$ und $f'(\MF{u})$ in $f(\MF{u})$ verwandelt, erhält man
\[
\tag{9.}
  f'(\MF{u} - 2 \omega) = f'(\MF{u}) \text{, oder auch }
  f'(\MF{u} + 2 \omega) = f'(\MF{u}).
\]
Ferner folgt aus (4.), wenn man bemerkt, daß nach (7.)
\[
  \chi( \MF{u} - m' \omega + m \omega')
= \chi (\MF{u} + m \omega') + \chi( \MF{u} - m \omega'\Sic{91} )
- \chi (\MF{u}) - \frac{mm'}{2} \pi i
\]
ist, und
\[
\tag{10.}  m \omega' - m' \omega = \Atop{0}{ \omega}
\]
setzt, \Pg{370}
\[
\tag{11.}
\left\{ \begin{aligned}
  f(\MF{u})
&= \Powfr{e}{ \fnfrac{mm'}{2} \pi i + \chi (\MF{u} + \Atop{0}{\omega})} f'(\MF{u}),
\\
  f'(\MF{u})
&= \Powfr{e}{-\fnfrac{mm'}{2} \pi i - \chi (\MF{u} + \Atop{0}{\omega})} f(\MF{u}).
\end{aligned}\right.
\]
Der Gleichung (9.) gemäß kann man nun $f'(\MF{u})$ durch eine Reihe
\[
  \tsum\limits_\nu
  \left\{ \MF{A}_\nu\, \Powfr{e}{\fnfrac{\nu \pi}{\omega}ui} \right\}
\]
darstellen. Man hat aber nach (6.)
\[
\tag{12.}
  \chi(\MF{u} + \Atop{0}{\omega} + 2 \nu \omega')
- \chi(\MF{u} + \Atop{0}{\omega})
= \frac{\nu \pi i}{\omega} (\MF{u} + \Atop{0}{\omega} + \nu \omega').
\]
Folglich, wenn man
\[
\MF{A}_{\nu} = \MF{C}_\nu\,
  \Powfr{e}{\fnfrac{\nu \pi i}{\omega} (\Atop{0}{\omega} + \nu \omega') }
\]
setzt,
\[
\tag{13.}
  f'(\MF{u})
= {\tsum\limits_\nu} \Bigl\{
  \MF{C}_\nu\, \Pow{e}{ \chi(\MF{u} + \Atop{0}{\omega} + 2 \nu \omega')
                   - \chi(\MF{u} + \Atop{0}{\omega}) }
  \Bigr\},
\]
und daher (nach 11.)
\[
\tag{14.}
  f(\MF{u})
= \Powfr{e}{\fnfrac{mm'}{2} \pi i} {\tsum} \Bigl\{
    \MF{C}_\nu\, \Pow{e}{\chi(\MF{u} + \Atop{0}{\omega} + 2 \nu \omega')}
    \Bigr\}.
\]
In dieser Gleichung werde jetzt $\MF{u}+2\omega'$ für $\MF{u}$ gesetzt, und zugleich $\nu-1$ für $\nu$, was erlaubt ist, weil $\nu-1$ so gut als $\nu$ jede ganze Zahl repräsentirt, so kommt mit Berücksichtigung von (8.)
\[
  f(\MF{u})
= \Powfr{e}{\fnfrac{mm'}{2} \pi i} {\tsum\limits_\nu} \Bigl\{
  \MF{C}_{\nu-1}\, \Pow{e}{\chi(\MF{u} + \Atop{0}{\omega} + 2\nu \omega')}
  \Bigr\}.
\]
In dieser Reihe muß aber jeder Coefficient mit dem gleichstelligen der vorhergehenden übereinstimmen, weil sich, wenn dies nicht der Fall wäre, aus ihr durch Multiplication mit $\Pow{e}{-\chi (\MF{u} + \Atop{0}{\omega})}$ für $f'(\MF{u})$ eine zweite Reihe von der Form
\[
  \tsum\limits_{\nu}
  \Bigl\{ \MF{A}'_\nu\, \Powfr{e}{\fnfrac{\nu \pi \MF{u}i}{\omega}} \Bigr\}
\]
ergeben würde, welche es nicht giebt. Daher muß $\MF{C}_\nu = \MF{C}_{\nu-1}$ sein, woraus folgt, daß sämmtliche Coefficienten $\MF{C}_\nu$ denselben Werth haben, der durch
\[
g\Powfr{e}{-\fnfrac{mm'}{2} \pi i}
\]
bezeichnet werden möge. Somit erhält man, wenn zugleich statt $f(\MF{u})$ wieder $\MF{F}(\MF{u})$ eingeführt wird, \Pg{371}
\[
\tag{15.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}+\chi(\MF{u}-m'\omega)} \MF{F}(\MF{u})
= g\centerdot \tsum\limits_\nu\displaystyle \Bigl\{
    \Pow{e}{\chi(\MF{u}+\Atop{0}{\omega}+2\nu\omega')}
  \Bigr\},
\]
oder, da
\[
\tag{16.}
  \chi(\MF{u} + \Atop{0}{\omega} + \nu\omega'\Sic{92}) - \chi(\MF{u}-m'\omega)
= \frac{2\nu+m}{2}\centerdot\frac{\pi i}{\omega}
  \biggl( \MF{u} - m'\omega + \frac{2\nu+m}{2}\omega' \biggr)
\]
ist,
\[
\tag{17.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \MF{F}(\MF{u})
= g\centerdot {\tsum\limits_\nu}\left\{
  \Powfr{e}{\fnfrac{2\nu+m}{2}\centerdot\fnfrac{\pi i}{\omega}
       \left( \MF{u} - m'\omega + \fnfrac{2\nu+m}{2}\omega' \right)}
    \right\}.
\]

Da $m$ eine ganze Zahl ist, so darf man in dieser Reihe $(-\nu-m)$ statt $\nu$ setzen; verbindet man dann die so sich ergebende Gleichung mit der vorstehenden, so kommt
\[
\tag{18.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \MF{F}(\MF{u})
= g\centerdot \tsum\limits_\nu\displaystyle \left\{
    \Powfr{e}{-\left( \nu+\fnfrac{m}{2} \right)^2 \fnfrac{\omega'\pi}{\omega i}}\,
    \cos(2\nu+m)\,\biggl( \frac{\MF{u}}{2\omega} - \frac{m'}{2} \biggr)\,\pi
  \right\}.
\]
Aus diesen Gleichungen (15, 16, 17)\Sic{93} erhält man nun sofort drei neue, indem man die oben angegebene Substitution $\omega'$ für $\omega$ u.~s.~w.\ macht, wobei zugleich ($-\nu$) für $\nu$ geschrieben, und der Werth, den die Constante $g$ alsdann annehmen muß, mit $g'$ bezeichnet werde.
\begin{gather*}
\tag{19.}
  \Powfr{e}{\fnfrac{\eta'\MF{u}^2}{2\omega'} - \chi(\MF{u}+m\omega')} \MF{F}(\MF{u})
= g'\centerdot \tsum\limits_\nu\displaystyle
  \Bigl\{ \Pow{e}{-\chi(\MF{u}+\Atop{0}{\omega}+2\nu\omega)} \Bigr\}
\\
\tag{20.}
  \Powfr{e}{\fnfrac{\eta'\MF{u}^2}{2\omega'}} \MF{F}(\MF{u})
= g'\centerdot \tsum\limits_\nu\displaystyle \Bigl\{
    \Powfr{e}{-\fnfrac{2\nu-m'}{2}\centerdot\fnfrac{\pi i}{\omega'}
         \left( \MF{u}+m\omega'+\fnfrac{2\nu-m'}{2}\omega \right)} \Bigr\}
\\
\tag{21.}
  \Powfr{e}{\fnfrac{\eta'\MF{u}^2}{2\omega'}} \MF{F}(\MF{u})
= g'\centerdot \tsum\limits_\nu\displaystyle \Bigl\{
    \Powfr{e}{-\left(\nu-\fnfrac{m'}{2}\right)^2 \fnfrac{\omega i\pi}{\omega'}}
    \cos(2\nu-m') \biggl( \frac{\MF{u}}{2\omega'} + \frac{m}{2} \biggr)\,\pi
  \Bigr\}
\end{gather*}
Man sieht also, daß die Function $\MF{F}(\MF{u})$, bei dem vorausgesetzten analytischen Charakter derselben, durch die Gleichungen (1, 2) völlig bestimmt ist, bis auf eine Constante ($g$ oder $g'$), welche ebenfalls vermittelst der vorstehenden Formeln gefunden wird, sobald man für irgend einen besondern Werth von $\MF{u}$ den von $\MF{F}(\MF{u})$ kennt, vorausgesetzt, daß der letztere nicht Null ist. Man kann dabei bemerken, daß die Gleichungen (15, 17, 19, 20) auch dann noch eine strenge Folgerung aus den eben genannten bleiben, wenn auch unter $m$, $m'$ nicht mehr ganze Zahlen verstanden werden.

\Pg{372} Da die erhaltenen Reihen für jeden Werth von $\MF{u}$ convergiren, so kann man schließen, daß $\smfrac{\omega'}{\omega i}$, wie auch der Modul $k$ beschaffen sein möge, entweder eine reelle positive Größe sein muß, oder eine imaginäre, deren \Example{33}reeller Theil positiv ist. Umgekehrt sind die Reihen stäts wirklich convergent, sobald man für $\omega$, $\omega'$ beliebige Größen annimmt, welche diese Bedingung erfüllen, abgesehen davon, ob sie in der oben angegebenen Form durch $\MF{K}$ und $\MF{K}'$ ausgedrückt werden können oder nicht. Stellt man sich nun vor, man bestimme, indem man mit $h$ irgend eine (complexe) Größe, deren reeller Theil positiv ist, bezeichnet, bei willkührlicher Annahme von $\omega$, $\eta$ (wobei jedoch für $\omega$ der Werth Null auszuschließen ist) $\omega'$, $\eta'$ durch die Gleichungen
\[
\tag{22.}
  \frac{\omega'}{\omega i}=h, \quad
  \frac{\eta'}{\omega'} - \frac{\eta}{\omega}
= \frac{\pi i}{ 2\omega \omega'}, \quad
  \eta' = h \eta\Sic{94} + \frac{\pi i}{2 \omega}\;,
\]
und definire dann, $m$, $m'$, $g$ ebenfalls beliebig annehmend (also auch die Voraussetzung, daß $m$, $m'$ ganze Zahlen seien, fallen lassend) eine Function $\MF{F}(\MF{u})$ durch die Gleichung~(15.) oder (17.); so besitzt dieselbe den Charakter einer ganzen rationalen Function, und es läßt sich zeigen, daß sie stäts auch die Gleichungen~(1.) befriedigt, und daß daher für sie auch die Gleichungen (19, 20.) gelten.

Denn die Gleichung (17.) -- und es ist ganz einerlei, ob man von dieser oder von Nr.~(15.) ausgeht, indem jede von ihnen eine unmittelbare Folge der andern ist -- zeigt, daß man
\[
  \Powfr{e}{\fnfrac{\eta(\MF{u} + 2 \omega)^2}{2 \omega}} \MF{F}(\MF{u} + 2 \omega)
= \Powfr{e}{\fnfrac{ \eta \MF{u}^2}{2 \omega} + m \pi i}  \MF{F}(\MF{u})
\]
hat, was die erste der genannten Gleichungen ist, indem jedes Glied der Reihe auf der Rechten, wenn man $\MF{u} + 2\omega$ für $\MF{u}$ setzt, dieselbe Veränderung erfährt, als wenn es mit $\Pow{e}{(2\nu + m)\pi i}\! = \Pow{e}{m \pi i}$ multiplicirt wird. In der Reihe auf der Rechten der Gleichung~(15.) aber darf man $\nu - 1$ für $\nu$ setzen, und wenn man dann $\MF{u} + 2\omega'$ an die Stelle von $\MF{u}$ treten läßt, so sieht man, daß
\[
  \Powfr{e}{\fnfrac{\eta(\MF{u} + 2\omega')^2}{2\omega}
    + \chi(\MF{u} - m'\omega + 2\omega') } \MF{F}(\MF{u} + 2\omega')
= \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega} + \chi (\MF{u} -m'\omega)} \MF{F}(\MF{u})
\]
ist, woraus, da man
\begin{gather*}
  \chi(\MF{u} - m'\omega + 2\omega') - \chi (\MF{u} - m'\omega)
= \chi(\MF{u} + 2\omega') -\chi (\MF{u}) - m' \pi i
\\[1ex]
  \frac{\eta \MF{u}^2}{2 \omega} + \chi (\MF{u})
= \frac{\eta' \MF{u}^2}{2\omega'}, \qquad
  \frac{\eta (\MF{u} + 2 \omega')^2}{2 \omega} + \chi (\MF{u} + 2 \omega')
= \frac{\eta'(\MF{u} + 2 \omega')^2}{2 \omega'}
\end{gather*}
hat, \Pg{373}
\[
  \Powfr{e}{\fnfrac{\eta'(\MF{u}+2\omega')^2}{2\omega'}} \MF{F}(\MF{u} + 2\omega')
= \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'} + m'\pi i} \MF{F}(\MF{u})
\]
folgt, was die zweite der Gleichungen (1) ist. Von denselben sind aber die unter (18 -- 21) angegebenen eine Folge.

Hätte man bei willkührlicher Annahme von $\omega'$, $\eta'$, $m$, $m'$, $g'$ die Größen $\eta$, $\omega$ vermittelst der Formeln~(22) bestimmt, und dann $\MF{F}(\MF{u})$ durch die Gleichung~(19) oder (20) definirt; so würde sich eben so ergeben, daß für $\MF{F}(\MF{u})$ die Gleichungen~(1) gelten, und somit auch (15, 17, 18).

Betrachten wir jetzt insbesondere die Function, welche durch die Gleichung~(17) bei der Annahme
\[
  2\omega = 1,\quad \eta = 0,\quad 2\omega' = hi,\quad \eta' = \pi i,\quad
  m = 0,\quad m' = 0,\quad g = 1
\]
definirt wird, welche die einfachste von allen ist, und nach dem Vorschlage \Auth{Lejeune Dirichlet's}, weil sie von \Auth{Jacobi} in die Analysis eingeführt worden ist, die \Auth{Jacobi'sche Function} genannt, und dieser Benennung entsprechend durch
\[
\MF{J}c (\MF{u}, h)
\]
bezeichnet werden möge; wo man dann
\[
\tag{23.}
  \MF{J}c (\MF{u}, h) = \tsum\limits_{\nu}
    \Bigl\{ \Pow{e}{(- \nu^2 h + 2\nu \MF{u}i) \pi} \Bigr\}
= \tsum\limits_{\nu}
    \Bigl\{ \Pow{e}{- \nu^2 h \pi} \cos 2 \nu \MF{u} \pi \Bigr\}
\]
hat, und wenn die Größe $h$, die, wie bemerkt, stäts eine positive reelle, oder eine imaginäre, deren reeller Theil positiv ist, sein muß, im Verlaufe einer Untersuchung denselben Werth beibehält, kürzer auch bloß $\MF{J}c(\MF{u})$ schreiben kann. Die Gleichungen~(1) gestalten sich dann folgendermaßen
\[
\tag{24.}
\left\{ \begin{alignedat}{2}
& \MF{J}c(\MF{u} + 1, \, h) &&= \MF{J}c(\MF{u}, \, h)  \\
& \MF{J}c(\MF{u} + hi, h) &&= \Pow{e}{-(2\MF{u} + hi) \pi i} \MF{J}c(\MF{u}, \, h).
\end{alignedat} \right.
\]
Ferner ist jetzt nach (19), indem $\chi (\MF{u}) = \dfrac{\pi}{h}\MF{u}^2$, $\dfrac{\eta'}{2 \omega'} = \dfrac{\pi}{h}$\;,
\[
  \MF{J}c(\MF{u}, h) =  g'\centerdot \tsum\limits_\nu
    \Bigl\{ \Powfr{e}{-\fnfrac{\pi}{h}(\MF{u} + \nu)^2} \Bigr\},
\]
wo die Constante $g'$, nach \Auth{Jacobi}, auf folgende Weise ermittelt wird. Es ist, wenn man sich jetzt unter $\MF{u}$ eine reelle Größe denkt,
\[
\int_0^1 \MF{J}c(\MF{u}, \, h)\, d\MF{u}
 = \sum_\nu \int_0^1 \Pow{e}{- \nu^2 h \pi} \cos 2\nu \MF{u} \pi\centerdot d\MF{u}
 = 1.
\]
Daher muß \Pg{374}
\begin{gather*}
  \frac{1}{g'} = \int_0^1 \sum_\nu \left\{
    \Powfr{e}{-\fnfrac{\pi}{h}(\MF{u}+ \nu )^2} \right\}\, d\MF{u}
= \sum_\nu \int_0^1 \Powfr{e}{-\fnfrac{\pi}{h}(\MF{u}+\nu)^2}\, d\MF{u}
\\[1ex]
= \sum_\nu
  \int_{\nu}^{\nu + 1}     \Powfr{e}{-\fnfrac{\pi}{h} \MF{u}^2}\, d\MF{u}
= \int_{-\infty}^{+\infty} \Powfr{e}{-\fnfrac{\pi}{h} \MF{u}^2}\, d\MF{u}
\end{gather*}
sein. Aber
\[
  \int_{-\infty}^{+\infty} \Powfr{e}{-\fnfrac{\pi}{h} \MF{u}^2}\, d\MF{u} = \sqrt{h},
\]
wo, wenn $h$ reell ist, der positive Werth der Wurzel, und, wenn $h$ imaginär, derjenige, dessen reeller Theil positiv ist, genommen werden muß. Folglich hat man
\[
\tag{25.}
\sqrt{ h}\centerdot \MF{J}c(\MF{u}, h)
  = {\tsum\limits_\nu} \Bigl\{ \Powfr{e}{-\fnfrac{\pi}{h} (\MF{u} + \nu)^2} \Bigr\}.
\]
Nach der Formel (15.) aber ist
\[
\tag{26.}
\Powfr{e}{\fnfrac{\pi}{h} \MF{u}^2} \MF{J}c(\MF{u}, h)
  = \tsum\limits_\nu \Bigl\{ \Powfr{e}{\fnfrac{\pi}{h} (\MF{u} + \nu hi)^2} \Bigr\}
  = \tsum\limits_\nu \Bigl\{
      \Powfr{e}{-h\pi \Bigl( \fnfrac{\MF{u}}{hi} + \nu \Bigr)^2}
    \Bigr\}.
\]
Aber
\[
  {\tsum\limits_\nu}
  \Bigl\{ \Powfr{e}{-h\pi \Bigl(\fnfrac{\MF{u}}{hi} + \nu \Bigr)^2 } \Bigr\}
= \frac{1}{\sqrt h} \MF{J}c \biggl(\frac{\MF{u}}{hi}, \frac{1}{h} \biggr)\;.
\]
Daher
\begin{gather*}
\tag{27.}
  \MF{J}c(\MF{u}, h)
= \frac{\Powfr{e}{-\fnfrac{\pi}{h}\MF{u}^2}}{\sqrt h}\centerdot
  \MF{J}c \biggl(\frac{\MF{u}}{hi}, \frac{1}{h} \biggr)
= \frac{\Powfr{e}{-\fnfrac{\pi}{h}\MF{u}^2}}{\sqrt h}\centerdot
  \MF{J}c \biggl(\frac{\MF{u}i}{h}, \frac{1}{h} \biggr)
\\[1ex]
\tag{28.}
  \MF{J}c(\MF{u}i, h)
= \frac{\Powfr{e}{\fnfrac{\pi}{h}\MF{u}^2}}{\sqrt h}\centerdot
  \MF{J}c \biggl(\frac{\MF{u}}{h}, \frac{1}{h} \biggr)\;.
\end{gather*}
In der Reihe (23) bleibt ferner das allgemeine Glied ungeändert, wenn man $\MF{u}+\smfrac{\tau}{2}$ für $\MF{u}$, und zugleich $h+\tau i$ für $h$ setzt, $\tau$ aber eine ganze Zahl bedeutet. Denn dadurch wird dasselbe nur mit $\Pow{e}{-\nu(\nu+1)\tau\pi i}\Sic{95}=1$ multiplicirt. Folglich hat man
\[
\tag{29.}
  \MF{J}c(\MF{u}, \,h) = \MF{J}c \biggl( \MF{u}+\frac{\tau}{2}, h+\tau i \biggr),
\]
\Pg{375} und erhält aus (27.)
\begin{align*}
\tag{30.}
\MF{J}c(\MF{u}, h) &= \frac{\Powfr{e}{-\fnfrac{\pi}{h}\MF{u}^2}}{\sqrt h} \centerdot
           \MF{J}c \biggl( \frac{\MF{u}}{hi} + \frac{\tau}{2}, h_1 \biggr), \\
\text{wenn} \quad h_1 &= \frac{1}{h} + \tau i \quad\text{ist.}
\end{align*}
In den vorstehenden Formeln (23 -- 30) sind die wichtigsten Eigenschaften der \Auth{Jacobi}'schen Function ausgesprochen. Durch dieselbe lassen sich nun die obigen Reihen (15, 17, 19, 20) leicht ausdrücken. Man hat nämlich
\begin{align*}
  \chi (\MF{u} + \Atop{0}{\omega} + 2\nu\omega') &=
  - \frac{\omega'\pi}{\omega i}
    \biggl(\frac{\MF{u}+\Atop{0}\omega}{2\omega'} + \nu \biggr)^2
  \\
  - \chi (\MF{u} + \Atop{0}{\omega} + 2\nu\omega) &=
  - \frac{\omega i\pi}{\omega'}
    \biggl(\frac{\MF{u}+\Atop{0}\omega}{2\omega } + \nu \biggr)^2,
\end{align*}
und daher
\begin{align*}
\tag{31.}
{\tsum\limits_\nu}
  \Bigl\{\Pow{e}{-\chi(\MF{u}+\Atop{0}{\omega}+2\nu\omega)} \Bigr\}
  &=
  \sqrt{\frac{\omega'}{\omega i}} \centerdot \MF{J}c
  \biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega}, \frac{\omega'}{\omega i}\biggr)
\\[1ex]
\tag{32.}
{\tsum\limits_\nu}
  \Bigl\{\Pow{e}{\chi(\MF{u}+\Atop{0}{\omega}+2\nu\omega')} \Bigr\}
  &=
  \sqrt{\frac{\omega i}{\omega'}} \centerdot \MF{J}c
  \biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega'}, \frac{\omega i}{\omega'} \biggr)\;.
\end{align*}
Nach (27) aber ist
\[
\tag{33.}
\sqrt{\frac{\omega'}{\omega i}} \centerdot
\MF{J}c \biggl(\frac{\MF{u}}{2\omega}, \frac{\omega'}{\omega i} \biggr) =
\Powfr{e}{-\chi(\MF{u})} \MF{J}c \Bigl(\frac{\MF{u}}{2\omega'}, \frac{\omega i}{\omega'} \Bigr),
\]
und daher
\begin{gather*}
  \tag{34.}
  {\tsum\limits_\nu} \Bigl\{
  \Powfr{e}{ \fnfrac{2\nu + m}{2} \centerdot \fnfrac{\pi i}{\omega}
  \Bigl(\MF{u} - m' \omega + \fnfrac{2\nu + m}{2} \omega' \Bigr)}
  \Bigr\}
= \Pow{e}{\chi (\MF{u}+\Atop{0}{\omega}) - \chi(\MF{u} - m' \omega)} \MF{J}c
  \biggl(
    \frac{\MF{u}+\Atop{0}{\omega}}{2\omega}, \frac{\omega'}{\omega i}
  \biggr)
\\[1ex]
  \tag{35.}
  {\tsum\limits_\nu} \Bigl\{
  \Powfr{e}{-\fnfrac{2\nu - m'}{2} \centerdot \fnfrac{\pi i}{\omega'} \Bigl(
  \MF{u} + m \omega' + \fnfrac{2\nu - m'}{2} \omega \Bigr)}
  \Bigr\}
= \Pow{e}{\chi (\MF{u}+m\omega') - \chi(\MF{u} + \Atop{0}{\omega})} \MF{J}c
  \biggl(
    \frac{\MF{u}+\Atop{0}{\omega}}{2\omega'}, \frac{\omega i}{\omega'}
  \biggr)\;.
\end{gather*}
Hiernach geben die Gleichungen (15, 17, 19, 20)
\begin{align*}
  \tag{36.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \MF{F}(\MF{u}) &=
  g\Pow{e}{\chi(\MF{u}+\Atop{0}{\omega}) - \chi(\MF{u}-m'\omega)}
  \MF{J}c \biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega}, \frac{\omega'}{\omega i} \biggr)
  \\[1ex]
  &= g \sqrt{\frac{\omega i}{\omega'}}
  \centerdot \Powfr{e}{-\chi(\MF{u}-m'\omega)}
                       \MF{J}c \biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega'},
  \frac{\omega i}{\omega'} \biggr)
\end{align*}
\Pg{376}
\begin{align*}
  \tag{37.}
  \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \MF{F}(\MF{u}) &=
  g' \Pow{e}{-\chi(\MF{u}+\Atop{0}{\omega}) + \chi(\MF{u}+m\omega')}
  \MF{J}c\biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega'}, \frac{\omega i}{\omega'}\biggr)
  \\[1ex]
  &= g' \sqrt{\frac{\omega'}{\omega i}}
  \centerdot \Pow{e}{\chi(\MF{u}+m\omega')}
  \MF{J}c\biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega}, \frac{\omega'}{\omega i} \biggr)\;.
\end{align*}
Aus der Vergleichung dieser Ausdrücke ergiebt sich noch, indem
\[
\chi (\MF{u}+\Atop{0}{\omega}) - \chi (\MF{u}-m'\omega) - \chi(\MF{u}+m\omega') =
-\chi(\MF{u}) - \frac{mm'}{2}\pi i
\]
ist,
\[
\tag{38.}
g' = \Powfr{e}{-\fnfrac{mm'}{2}\pi i} \sqrt{\frac{\omega i}{\omega'}} \centerdot g.
\]
Das Ergebniß der vorstehenden Untersuchung ist also, daß sich jede Function, welche die im Anfange dieses §.\ angegebenen Eigenschaften besitzt, welche Werthe auch die Größen $\omega$, $\omega'$, $\eta$, $\eta'$, $m$, $m'$ haben mögen, auf die \Auth{Jacobi}'sche zurückführen läßt.

\Sect{13}{§.~13.}{Schluß der die elliptischen Functionen betreffenden Entwicklungen.}{§ 13 Schluß der die elliptischen Functionen betreffenden Entwicklungen}

Die specielle Anwendung der entwickelten Formeln auf die Functionen $\Alrm(\MF{u})$ u.~s.~w.\ will ich hier nur kurz andeuten. Zuerst bemerke ich, daß $(\frakm + 1)\frakn + \frakm$ und $(\frakm' +1)\frakn' + \frakm'$ aus dem Grunde, weil weder $\frakm$, $\frakn$ noch $\frakm'$, $\frakn'$ einen gemeinschaftlichen Theiler haben, beide ungerade Zahlen sind, und man daher
\[
\tag{1.}
\left\{ \begin{aligned}
  \frakm\frakn + \frakn \equiv \frakm + 1 &\qquad \frakm'\frakn' + \frakn' \equiv \frakm + 1\Sic{96} \\
  \frakm\frakn + \frakm + \frakn \equiv 1 &\qquad \frakm'\frakn' + \frakm' + \frakn' \equiv 1 \\
  \frakm\frakn + \frakm \equiv \frakn + 1 &\qquad \frakm'\frakn' + \frakm' \equiv \frakn' + 1 \\
  \frakm\frakn \equiv \frakm + \frakn + 1 &\qquad \frakm\frakn \equiv \frakm + \frakn + 1\Sic{97}
\end{aligned} \right. \qquad \text{(mod.~2)}
\]
hat. Nimmt man daher
\[
\tag{2.}
\left\{\begin{aligned}
m &\equiv \frakm + 1 & m' &\equiv \frakm' + 1 & l &= 1 - m - n \\
n &\equiv \frakn + 1 & n' &\equiv \frakn' + 1 & l' &= 1 - m' - n',
\end{aligned}\right.
\]
wobei man jeder der Zahlen $m$, $n$, $m'$, $n'$ einen der Werthe 0, 1 beilegen kann, und dann auch $l$ sowohl als $l'$ entweder $= 0$, oder $= 1$ erhält; so geben die Gleichungen~(20) d.\ \Go{\Here-s-11}{§.~11}. \Pg{377}
\[
\tag{3.}
\left\{ \begin{alignedat}{4}
& \Alrm(\MF{u}+2\omega )   &&= \Pow{e}{-2\eta (\MF{u}+\omega ) + m \pi i}\Alrm(\MF{u})
\quad
&&\Alrm(\MF{u}+2\omega')   &&= \Pow{e}{-2\eta'(\MF{u}+\omega') + m'\pi i}\Alrm(\MF{u})
\\
& \Alrm(\MF{u}+2\omega )_1 &&= \Pow{e}{-2\eta (\MF{u}+\omega ) + \pi i}\Alrm(\MF{u})_1
\quad
&&\Alrm(\MF{u}+2\omega')_1 &&= \Pow{e}{-2\eta'(\MF{u}+\omega') + \pi i}\Alrm(\MF{u})_1
\\
& \Alrm(\MF{u}+2\omega )_2 &&= \Pow{e}{-2\eta (\MF{u}+\omega ) +n \pi i}\Alrm(\MF{u})_2
\quad
&&\Alrm(\MF{u}+2\omega')_2 &&= \Pow{e}{-2\eta'(\MF{u}+\omega') +n'\pi i}\Alrm(\MF{u})_2
\\
& \Alrm(\MF{u}+2\omega )_3 &&= \Pow{e}{-2\eta (\MF{u}+\omega ) +l \pi i} \Alrm(\MF{u})_3
\quad
&&\Alrm(\MF{u}+2\omega')_3 &&= \Pow{e}{-2\eta'(\MF{u}+\omega') +l'\pi i} \Alrm(\MF{u})_3.
\end{alignedat} \right.
\]
Es ist leicht nachzuweisen, daß die Combinationen
\begin{align*}
&&  m,&\ \ m'  &  n,&\ \ n'  &   l,&\ \ l' &&
\intertext{mit den folgenden }
&&  0,&\ \  1   &  1,&\ \ 0   &   0,&\ \ 0  &&
\end{align*}
übereinstimmen müssen, abgesehen von der Aufeinanderfolge. Hiernach geben die Formeln (15, 17, 18, 19, 20, 21, 36, 37) d.~v.~§.\ unmittelbar die Ausdrücke von $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$, sobald die Constanten $g$, $g'$ für jede einzelne dieser Functionen bestimmt sind. Dies kann aber unter Andern für die 1ste, 3te und 4te dadurch geschehen, daß man $\MF{u} = 0$ setzt, indem die letztern dann den Werth 1 erhalten.

Zur Abkürzung werde
\begin{align*}
\tag{4.}
  \Pow{e}{\chi(\MF{u}+p\omega'-q\omega) - \chi(\MF{u}-q\omega)}
  \MF{J}c\biggl( \frac{\MF{u}+p\omega'-q\omega}{2\omega},
           \frac{\omega'}{\omega i} \biggr) &= \Theta(\MF{u})_{p, q}
\\[1ex]
\tag{5.}
  \Pow{e}{-\chi(\MF{u}+p\omega'-q\omega) + \chi(\MF{u}+p\omega')}
  \MF{J}c \biggl( \frac{\MF{u}+p\omega'-q\omega}{2\omega'},
            \frac{\omega i}{\omega'} \biggr) &= \Theta'(\MF{u})_{q, p}
\end{align*}
gesetzt, wo $p$, $q$ beliebige Zahlen bedeuten, und man in Folge von (33.) und (7.) d.~v.~§.
\[
\tag{6.}
\Theta(\MF{u})_{p, q} = \sqrt{\frac{\omega i}{\omega'}} \centerdot
  \Powfr{e}{-\chi(\MF{u}) - \fnfrac{pq}{2}\pi i}\, \Theta'(\MF{u})_{q, p}
\]
hat. Dann erhält man aus den Gleichungen (36, 37) nach dem eben Bemerkten
\begin{align*}
\tag{6.}
  \Powfr{e}{\fnfrac{\eta  \MF{u}^2}{2\omega }} \Alrm(\MF{u})_{\phantom{1}}
&= \frac{\Theta(\MF{u})_{m, m'}}{\Theta(0)_{m, m'}}   &\qquad
  \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \Alrm(\MF{u})_{\phantom{1}}
&= \frac{\Theta'(\MF{u})_{m', m}}{\Theta'(0)_{m', m}}
\\[1ex]
\tag{7.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \Alrm(\MF{u})_2
&= \frac{\Theta(\MF{u})_{n, n'}}{\Theta(0)_{n, n'}}  &\qquad
  \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \Alrm(\MF{u})_2
&= \frac{\Theta'(\MF{u})_{n', n}}{\Theta'(0)_{n', n}}
\\[1ex]
\tag{8.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \Alrm(\MF{u})_3
&= \frac{\Theta(\MF{u})_{l, l'}}{\Theta(0)_{l, l'}}  &\qquad
  \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \Alrm(\MF{u})_3
&= \frac{\Theta'(\MF{u})_{l', l}}{\Theta'(0)_{l', l}}.
\end{align*}
Ferner hat man
\[
\Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \Alrm(\MF{u})_1 = g\Theta(\MF{u})_{1, 1}
\]
\Pg{378} und daher
\[
  \sn \MF{u} = g \Theta(0)_{m, m'} \centerdot \frac{\Theta(\MF{u})_{1, 1}}{\Theta(\MF{u})_{m, m'}}.
\]
In dieser Gleichung setze man
\[
  \MF{u} = (n-1) \omega' - (n'-1) \omega,
\]
so erhält man aus (42, 43)\Sic{98} nach einigen Reductionen
\[
  \sn\bigl( (n-1)\omega' - (n'-1)\omega \bigr) =
  i^{(n-1)(1-m')} \frac{g\Theta(0)_{m, m'}\, \Theta(0)_{n, n'}}{\Theta(0)_{l, l'}}.
\]
Aber
\[
  (n-1)\omega' - (n'-1)\omega =
  \bigl( (n-1)\frakm' - (n'-1)\frakm \bigr)\,\MF{K} +
  \bigl( (n-1)\frakn' - (n'-1)\frakn \bigr)\,\MF{K}'i,
\]
oder mit Berücksichtigung der Gleichung $\frakm\,\frakn' - \frakn\,\frakm' = 1$,
\[
  (n-1)\omega' - (n'-1)\omega = (2\frakr - 1)\,\MF{K} + 2\frakr' \MF{K}'i,
\]
wo
\[
\tag{9.}
\left\{\begin{alignedat}{4}
  &2\frakr  &&= (\frakn' + 1 - n')\,\frakm && - (\frakn + 1 - n)\,\frakm' \\
  &2\frakr' &&= (\frakn' + 1 - n')\,\frakn && - (\frakn + 1 - n)\,\frakn'
\end{alignedat}\right.
\]
ist, und aus (40) sich\Sic{99} ergiebt, daß $\frakr$, $\frakr'$ ganze Zahlen sind. Daher hat man
\[
  \sn\bigl( (n-1)\omega' - (n'-1)\omega \bigr) =
  \sn(-\MF{K} + 2\frakr \MF{K} + 2\frakr' \MF{K}' i) = \Pow{(-1)}{\frakr-1}.
\]
Damit ist der Werth von $g$ bestimmt, und man erhält
\[
  \tag{10.}
  \left\{\begin{aligned}
    \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \Alrm(\MF{u})_1 &=
    \frac{\Pow{(-1)}{\frakr-1}}{i^{(n-1)(1-m')}} \centerdot
    \frac{\Theta(0)_{l, l'}}{\Theta(0)_{m, m'}} \centerdot
    \frac{\Theta(\MF{u})_{1, 1}}{\Theta(0)_{n, n'}}
    \\[1ex]
    \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \Alrm(\MF{u})_1 &=
    \frac{\Pow{(-1)}{\frakr-1}}{i^{(n-1)(1-m')+1}} \centerdot
    \frac{\Theta'(0)_{l', l}}{\Theta'(0)_{m', m}} \centerdot
    \frac{\Theta'(\MF{u})_{1, 1}}{\Theta'(0)_{n', n}}.
  \end{aligned}\right.
\]
Die zweite dieser Gleichungen ergiebt sich aus der ersten vermittelst der Relation (6), wobei zu bemerken ist, daß nach dem Obigen $mm' = 0$, $nn' = 0$, $ll' = 0$ ist.

Wenn $p$, $q$ ganze Zahlen sind, so erhält man nach dem, was im vorhergehenden §.\ in Betreff der Ableitung der Formeln (18, 21) aus den unter (17, 20) aufgestellten bemerkt ist
\[
\tag{11.}
\left\{\begin{aligned}
  \Theta(\MF{u})_{p, q} &= {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{-\Bigl(\nu + \fnfrac{p}{2}\Bigr)^2\fnfrac{\omega' \pi}{\omega i}}
  \cos(2\nu + p)\left(\frac{\MF{u}}{2\omega } - \frac{q}{2}\right)\pi \Biggr\}
\\[1ex]
  \Theta'(\MF{u})_{q, p} &= {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{-\Bigl(\nu - \fnfrac{q}{2}\Bigr)^2\fnfrac{\omega i \pi}{\omega'}}
  \cos(2\nu - q)\left(\frac{\MF{u}}{2\omega'} + \frac{p}{2}\right)\pi \Biggr\}.
\end{aligned}\right.
\]
\Pg{379} Und hieraus
\begin{align*}
\tag{12.}
&\left\{ \begin{aligned}
& \Theta(\MF{u})_{0, 0} = {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{ -\nu^2 \fnfrac{\omega'\pi}{\omega i} }
  \cos2\nu \frac{\MF{u}\pi}{2\omega} \Biggr\}
\\[1ex]
& \Theta(\MF{u})_{0, 1} = {\tsum\limits_\nu} \Biggl\{
  \Pow{(-1)}{\nu} \Powfr{e}{ -\nu^2 \fnfrac{\omega'\pi}{\omega i} }
  \cos2\nu \frac{\MF{u}\pi}{2\omega} \Biggr\}
\\[1ex]
& \Theta(\MF{u})_{1, 0} = {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{ -\Bigl(\nu+\fnfrac{1}{2}\Bigr)^2 \fnfrac{\omega'\pi}{\omega i} }
  \cos(2\nu+1) \frac{\MF{u}\pi}{2\omega} \Biggr\}
\\[1ex]
& \Theta(\MF{u})_{1,1} = {\tsum\limits_\nu} \Biggl\{ \Pow{(-1)}{\nu}
  \Powfr{e}{ -\Bigl( \nu+\fnfrac{1}{2} \Bigr)^2 \fnfrac{\omega'\pi}{\omega i}}
  \sin(2\nu+1) \frac{\MF{u}\pi}{2\omega} \Biggr\},
\end{aligned} \right.
\\[1.5ex]
\tag{13.}
&\left\{ \begin{aligned}
& \Theta'(\MF{u})_{0, 0} = {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{ -\nu^2\fnfrac{\omega i\pi}{\omega'} }
  \cos2\nu \frac{\MF{u}\pi}{\omega'}\Sic{100} \Biggr\}
\\[1ex]
& \Theta'(\MF{u})_{0, 1} = {\tsum\limits_\nu} \Biggl\{
  \Pow{(-1)}{\nu} \Powfr{e}{ -\nu^2 \fnfrac{\omega i\pi}{\omega'} }
  \cos2\nu \frac{\MF{u}\pi}{\omega'}\Sic{101} \Biggr\}
\\[1ex]
& \Theta'(\MF{u})_{1, 0} = {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{ -\Bigl( \nu-\fnfrac{1}{2} \Bigr)^2 \fnfrac{\omega i\pi}{\omega'} }
  \cos(2\nu-1) \frac{\MF{u}\pi}{\omega'}\Sic{102} \Biggr\}
\\[1ex]
& \Theta'(\MF{u})_{1, 1} = {\tsum\limits_\nu} \Biggl\{ \Pow{(-1)}{\nu}
  \Powfr{e}{ -\Bigl( \nu-\fnfrac{1}{2} \Bigr)^2 \fnfrac{\omega i\pi}{\omega'} }
  \sin(2\nu-1) \frac{\MF{u}\pi}{\omega'}\Sic{103} \Biggr\}.
\end{aligned} \right.
\end{align*}
Nimmt man $\omega = \MF{K}$, $\omega' = i\MF{K}'$, so erhält man die von \Auth{Jacobi} in den Fundamentis zur Darstellung von $\sn\MF{u}$, $\cn\MF{u}$, $\dn\MF{u}$ gegebenen Reihen.

Die in den Formeln (6, 7, 8, 10) vorkommenden Größen $\Theta(0)_{0,  0}$ u.~s.~w.\ lassen sich bekanntlich durch $k$, $k'$, $\MF{K}$, $\MF{K}'$ ausdrücken; was aber für beliebige Werthe von $\frakm$, $\frakn$, $\frakm'$, $\frakn'$ einige Erörterungen nöthig macht, in die ich hier nicht eingehn kann.

Hiermit breche ich die auf die elliptischen Functionen sich beziehenden Entwicklungen ab, die, obwohl die Resultate bekannt sind, hier einen Platz gefunden haben, weil die dabei befolgte Methode im Wesentlichen dieselbe ist, welche im Folgenden auch bei den \Auth{Abel}'schen Functionen zur Anwendung kommen wird. \Pg{380}

Ehe ich mich nun aber wieder zu diesen wende, darf ich nicht unerwähnt lassen, daß ursprünglich eine Bemerkung \Auth{Abel's}\footnote{S. die Einleitung zu dessen Précis d'une théorie des fonctions elliptiques, {\OE}uvr.\ compl.\ Tom.~I, pag.~234, sowie auch Lettre à Mr.~Legendre, ib.\ Tom.~II, pag.~259.}, in der er auf die in (§.\ 8 -- 10) hergeleitete Darstellungsform der elliptischen Transcendenten hinweis't, es gewesen ist, die mich zu einer neuen Behandlung dieser Functionen in der vorgetragenen Weise veranlaßte, und so auf den Weg führte, der mir auch in die Theorie der hyperelliptischen den Eingang eröffnete.

{\centering\small (Fortsetzung folgt.)\par}

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{A Contribution to the Theory of Abelian Integrals (1849)}
\TitleOfPrint{\Pg{111}A Contribution to the Theory of Abelian Integrals.}{(Supplement to the annual report on the Gymnasium in Braunsberg for the school year 1848--1849.)}
Among the so-called \Example{41}complete \Example{15}elliptic \Example{27}integrals of the first and second kind (the \Example{29}modular and elliptic quadrants, in \Auth{Gudermann's} terminology) belonging to two \Example{10}complementary moduli, there is, as is well known, a simple connection, first discovered by \Auth{Legendre} and expressed in the notation now in use by the equation
\[
KE'+EK'-KK' = \frac{\pi}{2}.
\]
In the present paper I intend to develop, for Abelian integrals of all orders, a \Example{34}series of analogous relations which, I believe, are not known. There is, to be sure, a passing remark by \Auth{Jacobi} (Crelle's Journal, vol. 19, p. 312) concerning a generalization he had found of Legendre's \Example{35}theorem; but from the indications he gives there, I believe I may assume that the relation he has in mind agrees with the one later derived by \Auth{Hädenkamp} (Crelle's Journal, vol. 22, p. 184) by the method Jacobi indicated. The results I have arrived at, however, are not only different from Hädenkamp's but also much simpler and more closely in accord with Legendre's formula.

The relations I have developed are of particular importance for the theory of Abelian transcendents. I have been working on this theory for some \Pg{112}time now, and in particular on the main problem of actually representing the \Example{36}inverse functions that Jacobi introduced for Abelian integrals of the first kind. I have succeeded in solving this problem completely, by a path that is altogether different from the one followed so far by \Auth{Göpel} and others. To do this, I start directly from the \Example{28}integral equations that define these functions and first show, with the help of Abel's theorem, that they are all roots of one and the same algebraic equation, whose coefficients I then express in terms of a number of \Example{24}auxiliary functions entirely analogous to the so-called $\Theta$-functions to which Jacobi reduced the elliptic functions; like their counterparts, these auxiliary functions can be represented by infinite series formed according to a simple rule and converging \Example{7}everywhere. I derive these series expansions by showing that the auxiliary functions have several \Example{9}characteristic properties that determine them completely. For this, however, it is essential to know the relations that are the subject of the present paper. Now the path I have taken in treating Abelian transcendents does have this peculiarity: the path itself leads naturally to those relations, and that is in fact how I first found them. But this way of deriving them is somewhat cumbersome, particularly because some of the constants take a good deal of work to determine. I was all the more pleased, then, to discover, in a theorem that \Auth{Abel} established in his paper Sur une propriété remarquable d'une classe très-étendue de fonctions transcendantes (Œuvres complètes, Tome II, pag. 54), a theorem that gives a very remarkable generalization of the well-known theorems on interchanging parameter and argument in elliptic integrals of the third kind, the true source from which the relations in question, as well as still others that are much more general, can be derived in a way as simple as it is direct.

\Sect{a1}{\Pg{113}§~1}{}{§ 1 [A particular case of Abel's theorem; values of a double integral]}
Let $R(x)$ be an \Example{18}integral function of $x$; let $a$, $b$ be any two roots of the equation $R(x)=0$, and set
\[
\tag{1.}
\frac{1}{2}\,\frac{R(x)-R(y)}{(x-y)^2} - \frac{1}{4}\,\frac{R'(x)+R'(y)}{x-y} = F(x,y),
\]
where $R'(x)$, $R'(y)$ denote the first \Example{13}derivatives of $R(x)$, $R(y)$, so that, as one readily sees, $F(x,y)$ is an \so{integral} function of $x$, $y$. The following equation then holds as a special case of Abel's theorem cited above; in it $\alpha$, $\beta$ denote any two fixed values of the variables $x$, $y$:
\[
\tag{2.}
\sqrt{R(\alpha)}\int_b^\beta \frac{dy}{(y-\alpha)\sqrt{R(y)}} - \sqrt{R(\beta)}\int_a^\alpha \frac{dx}{(x-\beta)\sqrt{R(x)}} = 2\int_a^\alpha\int_b^\beta \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}}.
\]

One must still add, as a necessary condition for this equation to hold, that $x-y$ not vanish within the limits of integration.

For we have
\[
\begin{gathered}
\frac{d}{dx}\,\frac{\sqrt{R(x)}}{y-x} = \left(\frac{1}{2}\,\frac{R'(x)}{y-x} + \frac{R(x)}{(y-x)^2}\right)\cdot\frac{1}{\sqrt{R(x)}},\\
\frac{d}{dy}\,\frac{\sqrt{R(y)}}{x-y} = \left(\frac{1}{2}\,\frac{R'(y)}{x-y} + \frac{R(y)}{(x-y)^2}\right)\cdot\frac{1}{\sqrt{R(y)}},\\
\frac{d}{dx}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}} - \frac{d}{dy}\,\frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}} = \frac{2F(x,y)}{\sqrt{R(x)}\,\sqrt{R(y)}},
\end{gathered}
\]
and hence
\[
\begin{aligned}
\int_a^\alpha\int_b^\beta \frac{2F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} &= \int_b^\beta dy \int_a^\alpha \frac{d}{dx}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}}\,dx - \int_a^\alpha dx \int_b^\beta \frac{d}{dy}\,\frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}}\,dy\\
&= \sqrt{R(\alpha)}\int_b^\beta \frac{dy}{(y-\alpha)\sqrt{R(y)}} - \sqrt{R(\beta)}\int_a^\alpha \frac{dx}{(x-\beta)\sqrt{R(x)}}.
\end{aligned}
\]

Now let
\[
R(x) = (x-a_1)(x-a_2)\ldots(x-a_{2n+1}),
\]
and assume to begin with that the quantities $a_1$, $a_2$, $\ldots$ are all real and ordered so that
\[
a_1 < a_2 < a_3 < \ldots < a_{2n+1}.
\]

\Pg{114}Then, when $x$ lies between the limits $a_\mu$, $a_{\mu+1}$, where $\mu$ denotes any one of the numbers $1, 2, \ldots\ 2n$, $R(x)$ has the same sign as $(-1)^{\mu-1}$, so that we may write
\[
\sqrt{R(x)} = \pm i^{\mu-1}\sqrt{(-1)^{\mu-1}R(x)},
\]
where $\sqrt{(-1)^{\mu-1}R(x)}$ is to denote the positive value of the square root of the positive quantity $(-1)^{\mu-1}R(x)$. If $x$ lies between $-\infty$ and $a_1$, we have
\[
\sqrt{R(x)} = \pm i\sqrt{-R(x)},
\]
and if $x$ lies between $a_{2n+1}$ and $+\infty$,
\[
\sqrt{R(x)} = \pm\sqrt{+R(x)}.
\]
Now, to give an integral such as $\displaystyle\int\frac{F(x)\,dx}{\sqrt{R(x)}}$ a definite meaning, let us agree that in what follows we will always use in the integration whichever of the two values of $\sqrt{R(x)}$ we get by taking the \so{upper} sign in the preceding formulas.

With this settled, set $a=a_\mu$, $b=a_\nu$ in equation (2.) and suppose first that $\nu>\mu+1$ but $<2n+1$. We may then take $\alpha=a_{\mu+1}$, $\beta=a_{\nu+1}$, since in this case the difference $x-y$ does not vanish within the limits of integration. The left-hand side is then zero, and we get
\[
\tag{3.}
\int_{a_\mu}^{a_{\mu+1}}\int_{a_\nu}^{a_{\nu+1}} \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} = 0.
\]
But if $\nu=\mu+1$, we cannot use equation (2.) to find directly, in the same way, the value of the double integral
\[
\int_{a_\mu}^{a_{\mu+1}}\int_{a_{\mu+1}}^{a_{\mu+2}} \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}},
\]
which we may denote by $S$; we can arrive at it, however, as follows.

Let $a_\mu$ be denoted by $a$, $a_{\mu+1}$ by $c$, and $a_{\mu+2}$ by $b$. Then
\[
S = -\int_a^c\int_b^c \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}}.
\]

\Pg{115}Next let $s$, $t$ be two \so{positive} quantities, chosen so that $c-s>a$ and $c+t<b$ still hold. Then $S$ is the limit that the double integral
\[
-\int_a^{c-s}\int_b^{c+t} \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} = S'
\]
approaches as $s$, $t$ tend to zero. For this last integral, however, equation (2.) lets us write
\[
\frac{1}{2}\int_a^{c-s} \frac{\sqrt{R(c+t)}\,dx}{(x-c-t)\sqrt{R(x)}} - \frac{1}{2}\int_b^{c+t} \frac{\sqrt{R(c-s)}\,dy}{(y-c+s)\sqrt{R(y)}}.
\]
On setting $x=c-u$, $y=c+v$, this expression becomes
\[
S' = \frac{1}{2}\int_{c-a}^s \frac{\sqrt{R(c+t)}}{(u+t)\sqrt{R(c-u)}}\,du - \frac{1}{2}\int_{b-c}^t \frac{\sqrt{R(c-s)}}{(v+s)\sqrt{R(c+v)}}\,dv.
\]

Let $\sigma$, $\tau$ now denote two fixed values of $s$ and $t$, which need only be taken small enough that $\sqrt{R(c-s)}$, $\sqrt{R(c+t)}$ can be represented by convergent series in ascending powers of these variables for all values of $s$, $t$ no greater than $\sigma$, $\tau$. We then have
\[
\begin{aligned}
2S' = \sqrt{R(c+t)}\int_{c-a}^\sigma \frac{du}{(t+u)\sqrt{R(c-u)}} &- \sqrt{R(c-s)}\int_{b-c}^\tau \frac{dv}{(s+v)\sqrt{R(c+v)}}\\
{}+\int_\sigma^s \frac{\sqrt{R(c+t)}\,du}{(t+u)\sqrt{R(c-u)}} &- \int_\tau^t \frac{\sqrt{R(c-s)}\,dv}{(s+v)\sqrt{R(c+v)}}.
\end{aligned}
\]

The integrals
\[
\int_{c-a}^\sigma \frac{du}{(t+u)\sqrt{R(c-u)}},\qquad \int_{b-c}^\tau \frac{dv}{(s+v)\sqrt{R(c+v)}}\Sic{1}
\]
remain finite for all values of $t$, $s$ within the limits specified for these variables; but $\sqrt{R(c+t)}$, $\sqrt{R(c-s)}$ approach the limit $\sqrt{R(c)}=0$ as $t$, $s$ tend to zero. It follows that the limit of $S'$ at $t=0$, $s=0$ is the same as that approached by the formula
\[
\frac{1}{2}\int_\sigma^s \frac{\sqrt{R(c+t)}\,du}{(t+u)\sqrt{R(c-u)}} - \frac{1}{2}\int_\tau^t \frac{\sqrt{R(c-s)}\,dv}{(s+v)\sqrt{R(c+v)}}
\]
as $s$, $t$ tend to zero.

\Pg{116}Under the conventions adopted above for $\sqrt{R(x)}$, we may now write, since $c-u$ lies between $a_\mu$ and $a_{\mu+1}$ and $c+v$ between $a_{\mu+1}$ and $a_{\mu+2}$,
\[
\begin{aligned}
\sqrt{R(c+v)} &= i^\mu\sqrt{(-1)^\mu R'(c)}\,.\,\sqrt{v}\,.\,(1+F(v))\Sic{2},\\
\sqrt{R(c-u)} &= i^{\mu-1}\sqrt{(-1)^\mu R'(c)}\,.\,\sqrt{u}\,.\,(1+F(-u))\Sic{3},
\end{aligned}
\]
where $F(v)$ can be expanded in a convergent series containing only positive integral powers of $v$, and $F(-u)$ is obtained from $F(v)$ by putting $-u$ in place of $v$. $\sqrt{u}$ and $\sqrt{v}$ are to be taken positive. Then
\[
\begin{aligned}
\int_\sigma^s \frac{\sqrt{R(c+t)}\,du}{(t+u)\sqrt{R(c-u)}} &= \int_\sigma^s \frac{i\sqrt{t}\,.\,(1+F(t))\Sic{4}\,du}{(t+u)\sqrt{u}\,.\,(1+F(-u))\Sic{5}}\\
&= i\int_\sigma^s \frac{\sqrt{t}\,du}{(t+u)\sqrt{u}} + i\sqrt{t}\int_\sigma^s \frac{F(t)-F(-u)}{t+u}\cdot\frac{du}{\sqrt{u}\,.\,(1+F(-u))\Sic{6}}.
\end{aligned}
\]
Since $F(t)-F(-u)$ is divisible by $t+u$, the second part on the right-hand side of this equation can be expanded in a series of terms that contain only positive powers of $s$, $\sigma$, $t$ and vanish at $t=0$. In the same way we find
\[
\int_\tau^t \frac{\sqrt{R(c-s)}\,dv}{(s+v)\sqrt{R(c+v)}} = -i\int_\tau^t \frac{\sqrt{s}\,dv}{(s+v)\sqrt{v}} + \text{ terms that for } s=0 \text{ vanish.}
\]

It follows that the value of $S$ is the limit approached by the formula
\[
\frac{i}{2}\int_\sigma^s \frac{\sqrt{t}\,du}{(t+u)\sqrt{u}} + \frac{i}{2}\int_\tau^t \frac{\sqrt{s}\,dv}{(s+v)\sqrt{v}}
\]
as $t$, $s$ tend to zero. But if we use the substitution $\frac{\sqrt{u}}{\sqrt{t}}=w\Sic{7}$ in the first integral and the substitution $\frac{\sqrt{s}}{\sqrt{v}}=w$ in the other, and set $\frac{\sqrt{s}}{\sqrt{\tau}}=p$, $\frac{\sqrt{\sigma}}{\sqrt{t}}=q$, we can put this formula in the form
\[
\frac{1}{i}\int_p^q \frac{dw}{1+w^2},
\]
which for $s=0$, $t=0$ becomes
\[
\frac{1}{i}\int_0^\infty \frac{dw}{1+w^2} = \frac{\pi}{2i}.
\]

\Pg{117}Thus
\[
S = \frac{\pi}{2i},
\]
or
\[
\tag{4.}
\int_{a_\mu}^{a_{\mu+1}}\int_{a_{\mu+1}}^{a_{\mu+2}} \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} = \frac{\pi}{2i}.
\]

\Sect{a2}{§~2}{}{§ 2 [The case of degree three: Legendre's equation]}
The double integrals on the left-hand sides of equations (3, 4) of the preceding § can, since $F(x,y)$ is an integral function of the $(2n-1)^{\text{th}}$ degree in $x$ as well as in $y$, be represented as an \Example{4}aggregate of terms, each of which is a product of two Abelian integrals of the first and second kind; equations (3, 4) therefore give a series of relations among such integrals, which, extending Legendre's terminology, one may call \so{\Example{39}complete} Abelian integrals.

When $R(x)$ is of degree three, $F(x,y)=\frac{1}{4}(y-x)$, and the equations reduce to the single equation
\[
\tag{1.}
\int_{a_1}^{a_2}\int_{a_2}^{a_3} \frac{(y-x)\,dx\,dy}{4\sqrt{R(x)}\,\sqrt{R(y)}} = \frac{\pi}{2i},
\]
or
\[
\tag{2.}
\int_{a_1}^{a_2}\int_{a_2}^{a_3} \frac{(y-x)\,dx\,dy}{4\sqrt{R(x)}\,\sqrt{-R(y)}} = \frac{\pi}{2}.
\]

If we set
\[
\sqrt{\frac{x-a_1}{a_2-a_1}} = t,\qquad \sqrt{\frac{y-a_1}{a_2-a_1}} = s,\qquad \sqrt{\frac{a_2-a_1}{a_3-a_1}} = k,
\]
we have
\[
\begin{aligned}
\frac{dx}{2\sqrt{R(x)}} &= \frac{1}{\sqrt{a_3-a_1}}\,\frac{dt}{\sqrt{(1-t^2)(1-k^2t^2)}}\\
\frac{dy}{2\sqrt{-R(y)}} &= \frac{1}{\sqrt{a_3-a_1}}\,\frac{ds}{\sqrt{(s^2-1)(1-k^2s^2)}},
\end{aligned}
\]
and if we put
\[
\begin{aligned}
\int_0^1 \frac{dt}{\sqrt{(1-t^2)(1-k^2t^2)}} &= K, & \int_1^{\frac{1}{k}} \frac{dt}{\sqrt{(t^2-1)(1-k^2t^2)}} &= K_1,\\
\int_0^1 \frac{k^2s^2\,ds}{\sqrt{(1-s^2)(1-k^2s^2)}} &= J, & \int_1^{\frac{1}{k}} \frac{k^2s^2\,ds}{\sqrt{(s^2-1)(1-k^2s^2)}} &= J_1,
\end{aligned}
\]
\Pg{118}equation (2.) becomes the following:
\[
\tag{3.}
KJ_1 - JK_1 = \frac{\pi}{2}.
\]
This equation is identical with Legendre's relation cited above. For
\[
J = K-E,
\]
and if we set
\[
k' = \sqrt{1-k^2},\qquad t = \frac{1}{k}\sqrt{1-k'^2w^2},
\]
we find
\[
K_1 = \int_0^1 \frac{dw}{\sqrt{(1-w^2)(1-k'^2w^2)}} = K',
\]
and by the same substitution
\[
J_1 = E',
\]
hence
\[
KE'-(K-E)K' = \frac{\pi}{2},
\]
or
\[
\tag{4.}
KE'+EK'-KK' = \frac{\pi}{2}.
\]

I will now show that equations (3, 4) of \Go{\Here-s-a1}{§~1} can be put in a form quite similar to that of equation (3.) of this §. To do so, however, I must first make a few remarks about the form in which, in my view, Abelian transcendents should be treated.

\Sect{a3}{§~3}{}{§ 3 [Inversion of the integral equations; the quantities K, K', J, J']}
The system of integral equations from which, according to \Auth{Jacobi}, one must start in the theory of Abelian transcendents can always be given the following form, which seems to me the most suitable if one wants to bring out the analogy between these functions and the elliptic ones as fully as possible.

Let the function $R(x)$ be split into two factors $P(x)$, $Q(x)$, namely
\[
\begin{aligned}
P(x) &= (x-a_1)(x-a_3)\ldots(x-a_{2n-1})\Sic{8},\\
Q(x) &= (x-a_2)(x-a_4)\ldots(x-a_{2n})(x-a_{2n+1})\Sic{9}.
\end{aligned}
\]
Set also
\[
\frac{1}{2}\sqrt{\frac{Q(a_{2\fraka-1})}{(a_{2\fraka}-a_{2\fraka-1})\,P'(a_{2\fraka-1})}} = g_\fraka,\qquad \frac{g_\fraka P(x)}{x-a_{2\fraka-1}} = F_\fraka(x),
\]
where $\fraka$, like every \Pg{119}German letter used as an index in what follows, denotes one of the numbers $1, 2, 3, \ldots\ n$. Let $x_1$, $x_2$, $\ldots$ $x_n$ be $n$ variables defined as functions of just as many variable arguments $u_1$, $u_2$, $\ldots$ $u_n$ by the equations
\[
\tag{1.}
\left\{\;
\begin{aligned}
u_1 &= \sum\int_{a_{2\fraka-1}}^{x_\fraka} \frac{F_1(x)\,dx}{\sqrt{R(x)}}\\
u_2 &= \sum\int_{a_{2\fraka-1}}^{x_\fraka} \frac{F_2(x)\,dx}{\sqrt{R(x)}}\\
&\ldots\ldots\ldots\ldots\ldots\\
u_n &= \sum\int_{a_{2\fraka-1}}^{x_\fraka} \frac{F_n(x)\,dx}{\sqrt{R(x)}},
\end{aligned}
\right.
\]
in which the summation sign refers to the index $\fraka$. The problem is to express the functions $x_1$, $x_2$, $\ldots$ $x_n$ explicitly in terms of their arguments in a form that remains valid for all values of those arguments.

To begin with, we find infinite series for them in positive integral powers of $u_1$, $u_2$, $\ldots$ $u_n$. More precisely, if we write $(u_1, u_2, \ldots\ u_n)_\alpha$ for a homogeneous function of the $\alpha^{\text{th}}$ degree in $u_1$, $u_2$, $\ldots$, we have
\[
\tag{2.}
\sqrt{\frac{x_\fraka-a_{2\fraka-1}}{a_{2\fraka}-a_{2\fraka-1}}} = u_\fraka + (u_1, u_2, \ldots\ u_n)_3 + (u_1, u_2, \ldots\ u_n)_5 + \cdots.
\]

These series do not, to be sure, converge everywhere, but they do converge for all values of $u_1$, $u_2$, $\ldots$ whose \Example{3}absolute values do not exceed certain bounds. Next, with the help of Abel's theorem, we can show that $x_1$, $x_2$, $\ldots$ $x_n$ are roots of one and the same equation of the $n^{\text{th}}$ degree, which can be given the form
\[
\tag{3.}
\frac{a_2-a_1}{x-a_1}\,p_1^2 + \frac{a_4-a_3}{x-a_3}\,p_2^2 + \cdots + \frac{a_{2n}-a_{2n-1}}{x-a_{2n-1}}\,p_n^2 = 1,
\]
where $p_1$, $p_2$, $\ldots$ $p_n$ are \so{\Example{32}single-valued} functions of $u_1$, $u_2$, $\ldots$ $u_n$ with all the character of rational functions. When expanded in powers of $u_1$, $u_2$, $\ldots$, they have exactly the same form as the series on the right-hand side of equation (2.), which shows that $p_\fraka$ is an odd function of $u_1$, $u_2$, $\ldots$. Further, we have
\[
\tag{4.}
p_\fraka = \sqrt{\frac{(a_{2\fraka-1}-x_1)(a_{2\fraka-1}-x_2)\ldots(a_{2\fraka-1}-x_n)}{(a_{2\fraka-1}-a_{2\fraka})\,P'(a_{2\fraka-1})}}.
\]

\Pg{120}For $n=1$, if we write $x$, $u$, $p$ for $x_1$, $u_1$, $p_1$, we have
\[
\begin{aligned}
u &= \int_{a_1}^x \frac{\frac{1}{2}\sqrt{a_3-a_1}\,.\,dx}{\sqrt{(x-a_1)(x-a_2)(x-a_3)}},\\
p &= \sqrt{\frac{x-a_1}{a_2-a_1}},
\end{aligned}
\]
from which it follows that
\[
u = \int_0^p \frac{dp}{\sqrt{(1-p^2)(1-k^2p^2)}},\qquad k^2 = \frac{a_2-a_1}{a_3-a_1},
\]
so that $p=\sin\am u$, or, in \Auth{Gudermann's} shorter notation (Theorie der Modular-Functionen), $p=\sn u$. Extending the latter notation, I set
\[
p_\fraka = \sn(u_1, u_2, \ldots\ u_n)_\fraka,
\]
and further
\begin{align*}
\sqrt{\frac{(a_{2\fraka}-x_1)(a_{2\fraka}-x_2)\ldots(a_{2\fraka}-x_n)}{P(a_{2\fraka})}} &= \cn(u_1, u_2, \ldots\ u_n)_\fraka \tag{5.}\\
\sqrt{\frac{(a_{2n+1}-x_1)(a_{2n+1}-x_2)\ldots(a_{2n+1}-x_n)}{P(a_{2n+1})}} &= \dn(u_1, u_2, \ldots\ u_n). \tag{6.}
\end{align*}
This introduces into the theory of \Example{1}Abelian transcendents $(2n+1)$ functions that closely resemble the three elliptic functions
\[
\sin\am u = \sn u,\qquad \cos\am u = \cn u,\qquad \Delta\am u = \dn u,
\]
to which they reduce for $n=1$. For example, $\sn(u+v)$ can be expressed rationally in terms of $\sn u$, $\frac{d\sn u}{du}$, $\sn v$, $\frac{d\sn v}{dv}$ by the formula
\[
\sn(u+v) = \frac{\sn u^2-\sn v^2}{\sn u\,\dfrac{d\sn v}{dv} - \sn v\,\dfrac{d\sn u}{du}} = \frac{\sn u^2-\sn v^2}{\sn u\cn v\dn v - \sn v\cn u\dn u},
\]
and similar formulas hold for $\cn(u+v)$ and $\dn(u+v)$. For the functions of several variables given above, however, if we set
\[
\frac{a_{2\fraka}-a_{2\fraka-1}}{2g_\fraka} = e_\fraka,
\]
we find
\begin{multline*}
\sum_\fraka e_\fraka\left(\sn(u_1, u_2, \ldots)_\fraka\,\frac{d\sn(v_1, v_2, \ldots)_\fraka}{dv_\frakb} - \sn(v_1, v_2, \ldots)_\fraka\,\frac{d\sn(u_1, u_2, \ldots)_\fraka}{du_\frakb}\right)\cdot\sn(u_1+v_1, u_2+v_2, \ldots)_\fraka\\
{}= e_\frakb\,.\,(\sn^2(u_1, u_2, \ldots)_\frakb - \sn^2(v_1, v_2, \ldots)_\frakb). \tag{7.}
\end{multline*}

If we set $\frakb$ equal in turn to $1, 2, \ldots\ n$ in this equation, we \Pg{121}get $n$ equations from which we can express the $n$ functions $\sn(u_1+v_1, u_2+v_2, \ldots)_\fraka$ rationally in terms of $\sn(u_1, u_2, \ldots)_\fraka$, $\sn(v_1, v_2, \ldots)_\fraka$ and their partial derivatives, the latter being algebraic functions of the former. Something similar holds for the functions denoted by $\cn$, $\dn$. If, further, we denote
\begin{align*}
\int_{a_{2\frakb-1}}^{a_{2\frakb}} \frac{F_\fraka(x)\,dx}{\sqrt{R(x)}} \quad\text{by}\quad & K_{\fraka,\frakb}, \tag{8.}\\
\int_{a_{2\frakb}}^{a_{2\frakb+1}} \frac{F_\fraka(x)\,dx}{\sqrt{R(x)}} \quad\text{by}\quad & \frac{\overline{K}_{\fraka,\frakb}}{i} \tag{9.}
\end{align*}
and set
\[
\tag{10.}
\sum_{\frakc=\frakb}^{\frakc=n} \overline{K}_{\fraka,\frakc} = \overline{K}_{\fraka,\frakb} + \overline{K}_{\fraka,\frakb+1} + \cdots + \overline{K}_{\fraka,n} = K'_{\fraka,\frakb},
\]
these $2\,.\,n^2$ \Example{8}definite integrals $K_{\fraka,\frakb}$, $K'_{\fraka,\frakb}$ have much the same significance for the theory of Abelian transcendents as the quantities $K$, $K'$ have for elliptic functions. For example, if we set
\[
\tag{11.}
\omega_\fraka = \frakm_1K_{\fraka,1} + \frakm_2K_{\fraka,2} + \cdots + \frakm_nK_{\fraka,n} + (\frakn_1K'_{\fraka,1} + \frakn_2K'_{\fraka,2} + \cdots + \frakn_nK'_{\fraka,n})i,
\]
where $\frakm_1$, $\frakn_1$, $\frakm_2$, $\frakn_2$, $\ldots$ denote integers (positive or negative), we find the characteristic equations for the functions $\sn$, $\cn$, $\dn$:
\[
\tag{12.}
\left\{\;
\begin{aligned}
\sn(u_1+2\omega_1, u_2+2\omega_2, \ldots\ u_n+2\omega_n)_\fraka &= (-1)^{\frakm_\fraka+\frakn_1+\frakn_2+\cdots+\frakn_{\fraka-1}} &&\sn(u_1, u_2, \ldots\ u_n)_\fraka\\
\cn(u_1+2\omega_1, u_2+2\omega_2, \ldots\ u_n+2\omega_n)_\fraka &= (-1)^{\frakm_\fraka+\frakn_1+\frakn_2+\cdots+\frakn_\fraka} &&\cn(u_1, u_2, \ldots\ u_n)_\fraka\\
\dn(u_1+2\omega_1, u_2+2\omega_2, \ldots\ u_n+2\omega_n) &= (-1)^{\frakn_1+\frakn_2+\cdots+\frakn_n} &&\dn(u_1, u_2, \ldots\ u_n),
\end{aligned}
\right.
\]
in which, when $\fraka=1$, we are to set $\frakn_0=0$.

The functions $\sn$, $\cn$, $\dn$, moreover, are related in a simple algebraic way, so that any $(n+1)$ of them can be expressed in terms of the others.

As for the Abelian integrals of the \so{second} kind, they can be expressed in terms of $n$ new functions of the arguments $u_1$, $u_2$, $\ldots$, the $\fraka^{\text{th}}$ of which I denote by $J(u_1, u_2, \ldots\ u_n)_\fraka$ and define as follows. Think of $x_1$, $x_2$, $\ldots$ as expressed in terms of $u_1$, $u_2$, $\ldots$ by equation (3.), and set \Pg{122}
\[
\tag{13.}
J(u_1, u_2, \ldots\ u_n)_\fraka = \sum_\frakb\int_{a_{2\frakb-1}}^{x_\frakb} \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\cdot\frac{F_\fraka(x)\,dx}{\sqrt{R(x)}},
\]
with the stipulation that $x$ and $\sqrt{R(x)}$ pass through the same values in each separate integration as in equations (1.).\footnote{In formula (13.) and in some that follow, I have taken the liberty of using the generally adopted notation for a definite integral in a sense in which it still applies even when the function under the integral sign becomes infinite at one or both of the limits of integration. Let $F(x)$, then, be a function of $x$ that remains finite for all values of this variable \so{inside} a given interval with endpoints $a$, $b$, and suppose that it can be represented for all values of $x$ in the neighborhood of $a$ by a series of the form
\[
\mathbf{S}A(x-a)^m,
\]
and for the values of $x$ in the neighborhood of $b$ by a series
\[
\mathbf{S}B(x-b)^n.
\]
Now if $\alpha$, $\beta$ are two fixed values of $x$ inside the given interval, the first taken in the neighborhood of $a$, the other in the neighborhood of $b$, then, if none of the exponents $m$, $n$ equals $-1$ (I confine myself here to this case), we may write
\[
\int_\alpha^\beta F(x)\,dx = C + \mathbf{S}\,\frac{1}{n+1}\,B(\beta-b)^{n+1} - \mathbf{S}\,\frac{1}{m+1}\,A(\alpha-a)^{m+1},
\]
where $C$ has a value independent of $\alpha$, $\beta$. If the exponents $m+1$, $n+1$ are all positive, then
\[
C = \int_a^b F(x)\,dx.
\]
But since $C$ still has a definite finite value even when some of the exponents $m+1$, $n+1$ are negative, it seems to me permissible and appropriate to define the formula $\int_a^b F(x)\,dx$ in general as the constant term in the expansion of $\int_\alpha^\beta F(x)\,dx$ in powers of $(\alpha-a)$ and $(\beta-b)$. Throughout this paper the notation $\int_a^b$ is to be understood in this sense.} So defined, $J(u_1, u_2, \ldots)_\fraka$ is a single-valued function, fully determined for all values of the arguments $u_1$, $u_2$, $\ldots$. If we express $dx_1$, $dx_2$, $\ldots$ in terms of $du_1$, $du_2$, $\ldots$, we find for $J(u_1, u_2, \ldots\ u_n)_\fraka$ the expression
\[
\tag{14.}
\int\left(\frac{du_\fraka}{\sn^2(u_1, u_2, \ldots)_\fraka} + \sum_\frakb \frac{\sn^2(u_1, u_2, \ldots)_\frakb}{\sn^2(u_1, u_2, \ldots)_\fraka}\,\frac{e_\frakb(a_{2\fraka}-a_{2\fraka-1})\,du_\frakb - e_\fraka(a_{2\frakb}-a_{2\frakb-1})\,du_\fraka}{e_\fraka(a_{2\fraka-1}-a_{2\frakb-1})}\right),
\]
where the value $\fraka$ must be excluded for $\frakb$. This equation completely determines $J(u_1, u_2, \ldots)_\fraka$ if we add that the expansion of this function in descending powers of $u_\fraka$ must contain no term independent of \Pg{123}$u_1$, $u_2$, $\ldots$ $u_n$. In the case of elliptic functions we have
\[
J(u) = \int\frac{du}{\sn^2u},
\]
whereas elliptic integrals of the second kind are usually reduced to the function $\int_0\dn^2u\,.\,du$, which makes no essential difference. For Abelian integrals of the second kind, however, the forms chosen here have the advantage that many formulas take a simpler form than they would if, as can be done without difficulty, we introduced functions of $u_1$, $u_2$, $\ldots$ of the same form as the elliptic integral just mentioned.

If we now denote
\[
\tag{15.}
\begin{aligned}
\int_{a_{2\frakb-1}}^{a_{2\frakb}} \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\,\frac{F_\fraka(x)\,dx}{\sqrt{R(x)}} \quad\text{by}\quad & J_{\fraka,\frakb},\\
\int_{a_{2\frakb}}^{a_{2\frakb+1}} \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\,\frac{F_\fraka(x)\,dx}{\sqrt{R(x)}} \quad\text{by}\quad & \frac{\overline{J}_{\fraka,\frakb}}{i}
\end{aligned}
\]
and
\[
\tag{16.}
\sum_{\frakc=\frakb}^{\frakc=n} \overline{J}_{\fraka,\frakc} = \overline{J}_{\fraka,\frakb} + \overline{J}_{\fraka,\frakb+1} + \cdots + \overline{J}_{\fraka,n} \quad\text{by}\quad J'_{\fraka,\frakb},
\]
we get $2\,.\,n^2$ definite integrals $J_{\fraka,\frakb}$, $J'_{\fraka,\frakb}$, which, extending Legendre's terminology, we may call complete Abelian integrals of the second kind, and which have the same significance in the theory of Abelian transcendents as the quantities
\[
K-E,\ E',
\]
to which they reduce for $n=1$, have for elliptic functions. While, for example,
\[
J(u) = \int_0\frac{du}{\sn^2u} = \int_0 k^2\sn^2u\,.\,du - \frac{\cn u\dn u}{\sn u} = u - \int_0\dn^2u\,.\,du - \frac{\cn u\dn u}{\sn u},
\]
and hence, if $\frakm$, $\frakn$ are integers,
\[
J(u+2\frakm K+2\frakn K'i) = J(u) + 2\frakm(K-E) + 2\frakn E'i,
\]
we find, on setting \Pg{124}
\[
\tag{17.}
\left\{\;
\begin{aligned}
\omega_\fraka &= \sum_\frakb(\frakm_\frakb K_{\fraka,\frakb} + \frakn_\frakb K'_{\fraka,\frakb}i)\\
\varepsilon_\fraka &= \sum_\frakb(\frakm_\frakb J_{\fraka,\frakb} + \frakn_\frakb J'_{\fraka,\frakb}i):
\end{aligned}
\right.
\]
\[
\tag{18.}
J(u_1+2\omega_1, u_2+2\omega_2, \ldots\ u_n+2\omega_n)_\fraka = J(u_1, u_2, \ldots\ u_n)_\fraka + 2\varepsilon_\fraka.
\]

After these preliminaries, whose fuller justification must be left to a detailed treatment of the Abelian transcendents, I will now show that equations (3, 4) of \Go{\Here-s-a1}{§~1} contain a series of simple relations among the $4\,.\,n^2$ quantities $K_{\fraka,\frakb}$, $K'_{\fraka,\frakb}$, $J_{\fraka,\frakb}$, $J'_{\fraka,\frakb}$.

\Sect{a4}{§~4}{}{§ 4 [Derivation of the relations between the quantities K, K', J, J']}
Let $a$, $b$, $c$, $d$ be any four roots of the equation $R(x)=0$, and let us denote
\[
\begin{gathered}
\sum_\fraka\left(\frac{a_{2\fraka}-a_{2\fraka-1}}{y-a_{2\fraka-1}} - \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\right)\frac{F_\fraka(x)F_\fraka(y)}{\sqrt{R(x)}\,\sqrt{R(y)}} \text{ by } U,\\
\int_a^b\int_c^d U\,dx\,dy \text{ by } T.
\end{gathered}
\]
Substituting the expressions given in \Go{\Here-s-a3}{§~3} for $F_\fraka(x)$, $F_\fraka(y)$, we first get
\[
U = \frac{1}{4}\sum_\fraka\frac{Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}\left(\frac{1}{(a_{2\fraka-1}-x)^2(a_{2\fraka-1}-y)} - \frac{1}{(a_{2\fraka-1}-y)^2(a_{2\fraka-1}-x)}\right)\frac{P(x)P(y)}{\sqrt{R(x)}\,\sqrt{R(y)}},
\]
and then, if we denote
\[
\sum_\fraka\frac{Q(a_{2\fraka-1})}{(a_{2\fraka-1}-x)(a_{2\fraka-1}-y)P'(a_{2\fraka-1})} \text{ by } V,
\]
we have
\[
U = \frac{1}{4}\left(\frac{dV}{dx}-\frac{dV}{dy}\right)\frac{P(x)P(y)}{\sqrt{R(x)}\,\sqrt{R(y)}}.
\]
Now, by the familiar theorems on \Example{44}decomposition into partial fractions, we have
\[
\begin{gathered}
\frac{Q(t)}{(t-x)(t-y)P(t)}\\
{}= \frac{Q(x)}{(x-y)P(x)}\cdot\frac{1}{t-x} - \frac{Q(y)}{(x-y)P(y)}\Sic{10}\cdot\frac{1}{t-y} + \sum_\fraka\frac{Q(a_{2\fraka-1})}{(a_{2\fraka-1}-x)(a_{2\fraka-1}-y)P'(a_{2\fraka-1})}\cdot\frac{1}{t-a_{2\fraka-1}}.
\end{gathered}
\]
Expanding both sides of this equation in descending powers of \Pg{125}$t$ and equating the two coefficients of $t^{-1}$ gives
\[
V = 1 - \frac{Q(x)}{(x-y)P(x)}\Sic{11} + \frac{Q(y)}{(x-y)P(y)}.
\]
If we therefore set $\frac{Q(x)}{P(x)}=N(x)$, so that $R(x)=P^2(x)\,.\,N(x)$, we have
\[
V = 1 - \frac{N(x)-N(y)}{x-y},
\]
and hence
\[
U = \left(\frac{1}{2}\,\frac{N(x)-N(y)}{(x-y)^2} - \frac{1}{4}\,\frac{N'(x)+N'(y)}{x-y}\right)\cdot\frac{1}{\sqrt{N(x)}\,\sqrt{N(y)}}.
\]
This expression for $U$ can be put in the following form (see the beginning of \Go{\Here-s-a1}{§~1}):
\[
2U = \frac{d}{dx}\,\frac{\sqrt{N(x)}}{(y-x)\sqrt{N(y)}} - \frac{d}{dy}\,\frac{\sqrt{N(y)}}{(x-y)\sqrt{N(x)}}.
\]
Now
\[
\begin{aligned}
\frac{\sqrt{N(x)}}{(y-x)\sqrt{N(y)}} &= \frac{P(y)}{P(x)}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}}\\
&= \frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}} + \frac{P(y)-P(x)}{y-x}\,\frac{\sqrt{R(x)}}{P(x)\sqrt{R(y)}},\\
\frac{\sqrt{N(y)}}{(x-y)\sqrt{N(x)}} &= \frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}} + \frac{P(x)-P(y)}{x-y}\,\frac{\sqrt{R(y)}}{P(y)\sqrt{R(x)}},
\end{aligned}
\]
and so, if we set
\[
\frac{P(x)-P(y)}{x-y} = G(x,y),
\]
we have
\[
\begin{aligned}
2U = \frac{d}{dx}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}} &- \frac{d}{dy}\,\frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}}\\
{}+\frac{d}{dx}\,\frac{G(x,y)\sqrt{R(x)}}{P(x)\sqrt{R(y)}} &- \frac{d}{dy}\,\frac{G(x,y)\sqrt{R(y)}}{P(y)\sqrt{R(x)}}.
\end{aligned}
\]

Now let $\alpha$, $\beta$ denote two fixed values of $x$ in the interval $(a,b)$, the first \Example{26}in the neighborhood of $a$, the other in the neighborhood of $b$, and likewise let $\gamma$, $\delta$ denote two values of $y$ in the interval $(c,d)$, the first in the neighborhood of $c$, the other in the neighborhood of $d$. Then the preceding formula gives, in view of the equation proved in \Go{\Here-s-a1}{§~1}, \Pg{126}
\[
\frac{d}{dx}\,\frac{\sqrt{R(x)}}{(y-x)\sqrt{R(y)}} - \frac{d}{dy}\,\frac{\sqrt{R(y)}}{(x-y)\sqrt{R(x)}} = \frac{2F(x,y)}{\sqrt{R(x)}\,\sqrt{R(y)}}:
\]
\[
\begin{aligned}
\int_\alpha^\beta\int_\gamma^\delta U\,dx\,dy = {}&\int_\alpha^\beta\int_\gamma^\delta \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}}\\
&{}+\frac{1}{2}\int_\gamma^\delta\left(\frac{G(\beta,y)\sqrt{R(\beta)}}{P(\beta)\sqrt{R(y)}} - \frac{G(\alpha,y)\sqrt{R(\alpha)}}{P(\alpha)\sqrt{R(y)}}\right)dy\\
&{}-\frac{1}{2}\int_\alpha^\beta\left(\frac{G(x,\delta)\sqrt{R(\delta)}}{P(\delta)\sqrt{R(x)}} - \frac{G(x,\gamma)\sqrt{R(\gamma)}}{P(\gamma)\sqrt{R(x)}}\right)dx.
\end{aligned}
\]

If we now think of both sides of this equation as expanded in powers of $\alpha-a$, $\beta-b$, $\gamma-c$, $\delta-d$, the constant term on the left-hand side is the quantity denoted above by $T$; on the right-hand side, however, the constant term is the double integral
\[
\int_a^b\int_c^d \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}}.
\]

Hence
\[
\tag{1.}
\begin{gathered}
\int_a^b\int_c^d \frac{F(x,y)\,dx\,dy}{\sqrt{R(x)}\,\sqrt{R(y)}} = \int_a^b\int_c^d U\,dx\,dy =\\
\sum_\fraka\left\{\int_a^b \frac{F_\fraka(x)\,dx}{\sqrt{R(x)}}\int_c^d \frac{a_{2\fraka}-a_{2\fraka-1}}{y-a_{2\fraka-1}}\,\frac{F_\fraka(y)\,dy}{\sqrt{R(y)}} - \int_c^d \frac{F_\fraka(y)\,dy}{\sqrt{R(y)}}\int_a^b \frac{a_{2\fraka}-a_{2\fraka-1}}{x-a_{2\fraka-1}}\,\frac{F_\fraka(x)\,dx}{\sqrt{R(x)}}\right\}.
\end{gathered}
\]

If we now take
\[
a = a_{2\frakb-1},\qquad b = a_{2\frakb},\qquad c = a_{2\frakc-1},\qquad d = a_{2\frakc},
\]
then from the preceding equation (by \Go{\Here-s-a1}{§~1}, eq. 3) we get
\[
\tag{2.}
\sum_\fraka(K_{\fraka,\frakb}J_{\fraka,\frakc} - J_{\fraka,\frakb}K_{\fraka,\frakc}) = 0.\footnotemark
\]
\footnotetext{When a formula, like this one, contains several German letters $\fraka$, $\frakb$, $\frakc$, $\ldots$, which, as already noted above, are to denote here only integers taken from the list $1, 2, 3, \ldots\ n$, the summation sign refers to the one explicitly indicated under the $\sum$. That letter must then run through all the values in the given list, while every other one has a fixed value. If several letters are indicated under the summation sign, each of them must run through the same values, independently of the others.} If we take
\[
a = a_{2\frakb},\qquad b = a_{2\frakb+1},\qquad c = a_{2\frakc},\qquad d = a_{2\frakc+1},
\]
\Pg{127} we get
\[
\tag{3.}
\sum_\fraka(\overline{K}_{\fraka,\frakb}\overline{J}_{\fraka,\frakc} - \overline{J}_{\fraka,\frakb}\overline{K}_{\fraka,\frakc}) = 0.
\]

Putting $\frakm$ for $\frakb$, $\frakn$ for $\frakc$ in this equation and summing from $\frakm=\frakb$ to $\frakm=n$ and from $\frakn=\frakc$ to $\frakn=n$, we find
\[
\tag{4.}
\sum_\fraka(K'_{\fraka,\frakb}J'_{\fraka,\frakc} - J'_{\fraka,\frakb}K'_{\fraka,\frakc}) = 0.
\]
If we further take
\[
a = a_{2\frakb-1},\qquad b = a_{2\frakb},\qquad c = a_{2\frakb},\qquad d = a_{2\frakb+1},
\]
we find (by \Go{\Here-s-a1}{§~1}, eq. 4)
\[
\tag{5.}
\sum_\fraka(K_{\fraka,\frakb}\overline{J}_{\fraka,\frakb} - J_{\fraka,\frakb}\overline{K}_{\fraka,\frakb}) = \frac{\pi}{2},
\]
and for
\[
a = a_{2\frakb-2},\qquad b = a_{2\frakb-1},\qquad c = a_{2\frakb-1},\qquad d = a_{2\frakb}:
\]
\[
\tag{6.}
\sum_\fraka(\overline{K}_{\fraka,\frakb-1}J_{\fraka,\frakb} - \overline{J}_{\fraka,\frakb-1}K_{\fraka,\frakb}) = \frac{\pi}{2},
\]
or
\[
\tag{7.}
\sum_\fraka(K_{\fraka,\frakb}\overline{J}_{\fraka,\frakb-1} - J_{\fraka,\frakb}\overline{K}_{\fraka,\frakb-1}) = -\frac{\pi}{2}.
\]

Finally, if we take
\[
a = a_{2\frakb-1},\qquad b = a_{2\frakb}\Sic{12},\qquad c = a_{2\frakc},\qquad d = a_{2\frakc+1},
\]
and either $\frakc>\frakb$ or $\frakc<\frakb-1$ holds, equation (3.) of \Go{\Here-s-a1}{§~1} gives
\[
\tag{8.}
\sum_\fraka(K_{\fraka,\frakb}\overline{J}_{\fraka,\frakc} - J_{\fraka,\frakb}\overline{K}_{\fraka,\frakc}\Sic{13}) = 0.
\]
If we put $\frakm$ for $\frakc$ in this equation and sum from $\frakm=\frakc$ to $\frakm=n$, we get, \so{if} $\frakc$ \so{differs from} $\frakb$,
\[
\tag{9.}
\sum_\fraka(K_{\fraka,\frakb}J'_{\fraka,\frakc} - J_{\fraka,\frakb}K'_{\fraka,\frakc}) = 0.
\]
For if $\frakc>\frakb$\Sic{14}, each term that enters into the sum is zero by (8.)\Sic{15}; but if $\frakc<\frakb$\Sic{16}, the only nonzero terms are those we get for $\frakm=\frakb-1$ and $\frakm=\frakb$; their sum, by equations (5, 6, 7), is likewise zero.

If we put $\frakc=\frakb+1$ in equation (9.) and then add equation (5.) to it, noting that $K'_{\fraka,\frakb}=\overline{K}_{\fraka,\frakb}+K'_{\fraka,\frakb+1}$, $J'_{\fraka,\frakb}=\overline{J}_{\fraka,\frakb}+J'_{\fraka,\frakb+1}$, we get
\[
\tag{10.}
\sum_\fraka(K_{\fraka,\frakb}J'_{\fraka,\frakb} - J_{\fraka,\frakb}K'_{\fraka,\frakb}) = \frac{\pi}{2}.
\]

\Sect{a5}{\Pg{128}§~5}{}{§ 5 [Consequences of the relations; expression of the auxiliary functions by series]}
Let us gather together here once more equations (2, 4, 9, 10) of the preceding section:
\begin{align*}
&\sum_\fraka(K_{\fraka,\frakb}J_{\fraka,\frakc} - J_{\fraka,\frakb}K_{\fraka,\frakc}) = 0, \tag{1.}\\
&\sum_\fraka(K'_{\fraka,\frakb}J'_{\fraka,\frakc} - J'_{\fraka,\frakb}K'_{\fraka,\frakc}) = 0, \tag{2.}\\
&\sum_\fraka(K_{\fraka,\frakb}J'_{\fraka,\frakc} - J_{\fraka,\frakb}K'_{\fraka,\frakc}) = 0,\ \text{ when } \frakc\gtrless\frakb, \tag{3.}\\
&\sum_\fraka(K_{\fraka,\frakb}J'_{\fraka,\frakb} - J_{\fraka,\frakb}K'_{\fraka,\frakb}) = \frac{\pi}{2}. \tag{4.}
\end{align*}
They contain a series of $(2n^2-n)$ relations among the $4n^2$ quantities $K_{\fraka,\frakb}$, $J_{\fraka,\frakb}$, $K'_{\fraka,\frakb}$, $J'_{\fraka,\frakb}$. The first equation, whose left-hand side is identically zero if we take $\frakc=\frakb$ and merely changes sign if these two indices are interchanged, gives $\frac{n(n-1)}{2}$ relations, and the second gives just as many; the third, on the other hand, gives $n(n-1)$, and the fourth $n$, so that together they contain $\frac{n(n-1)}{2}+\frac{n(n-1)}{2}+n(n-1)+n=2n^2-n$ relations.

I will now derive from these relations a few more that are needed for the series expansions of the Abelian transcendents indicated in the introduction.

Let $G$ denote the \Example{12}determinant of the system
\[
\begin{array}{llll}
K_{1,1} & K_{1,2} & \ldots & K_{1,n}\\
K_{2,1} & K_{2,2} & \ldots & K_{2,n}\\
\multicolumn{4}{c}{\ldots\ldots\ldots\ldots\ldots\ldots}\\
K_{n,1} & K_{n,2} & \ldots & K_{n,n},
\end{array},
\]
and let $\overline{G}_{\fraka,\frakb}$ denote the coefficient of $K_{\fraka,\frakb}$ in the expression for $G$. Then if we set
\[
\tag{5.}
G_{\fraka,\frakb} = \frac{\overline{G}_{\fraka,\frakb}}{G},
\]
we have
\begin{align*}
\sum_\fraka G_{\fraka,\frakb}K_{\fraka,\frakc} &= \left\{\begin{aligned} &0, \text{ when } \frakc\gtrless\frakb,\\ &1, \text{ when } \frakc=\frakb, \end{aligned}\right. \tag{6.}\\
\sum_\frakc G_{\fraka,\frakc}K_{\frakb,\frakc} &= \left\{\begin{aligned} &0, \text{ when } \frakb\gtrless\fraka,\\ &1, \text{ when } \frakb=\fraka. \end{aligned}\right. \tag{7.}
\end{align*}
Now we have (eq. 1.)
\[
\sum_\frakc K_{\frakc,\frakm}J_{\frakc,\frakn} = \sum_\frakc K_{\frakc,\frakn}J_{\frakc,\frakm},
\]
so that
\[
\sum_{\frakm,\frakc,\frakn} G_{\fraka,\frakm}G_{\frakb,\frakn}K_{\frakc,\frakm}J_{\frakc,\frakn} = \sum_{\frakn,\frakc,\frakm} G_{\fraka,\frakm}G_{\frakb,\frakn}K_{\frakc,\frakn}J_{\frakc,\frakm}.
\]

\Pg{129}If we sum on both sides over the individual indices in the order in which they are written under the summation sign, we get, with the help of equation (7.),
\[
\tag{8.}
\sum_\frakn G_{\frakb,\frakn}J_{\fraka,\frakn} = \sum_\frakm G_{\fraka,\frakm}J_{\frakb,\frakm}.
\]
If we therefore set
\[
\tag{9.}
\sum_\frakc G_{\frakb,\frakc}J_{\fraka,\frakc} = F_{\fraka,\frakb},
\]
then
\[
\tag{10.}
F_{\fraka,\frakb} = F_{\frakb,\fraka}.
\]
If we multiply the formula $G_{\frakc,\frakn}J_{\fraka,\frakn}$ by $K_{\frakc,\frakb}$ and then sum over $\frakc$, $\frakn$, equations (9, 6) give
\[
\tag{11.}
J_{\fraka,\frakb} = \sum_\frakc F_{\fraka,\frakc}K_{\frakc,\frakb}.
\]
Further, by equations (3, 4),
\[
\sum_\frakm(K_{\frakm,\frakc}J'_{\frakm,\frakb} - J_{\frakm,\frakc}K'_{\frakm,\frakb}) = \left\{\begin{aligned} &0, \text{ when } \frakc\gtrless\frakb,\\ &\frac{\pi}{2}, \text{ when } \frakc=\frakb, \end{aligned}\right.
\]
and hence
\[
\sum_{\frakm,\frakc} G_{\fraka,\frakc}(K_{\frakm,\frakc}J'_{\frakm,\frakb} - J_{\frakm,\frakc}K'_{\frakm,\frakb}) = \frac{\pi}{2}\,G_{\fraka,\frakb}.
\]
But
\[
\begin{aligned}
&\sum_{\frakc,\frakm} G_{\fraka,\frakc}K_{\frakm,\frakc}J'_{\frakm,\frakb} = J'_{\fraka,\frakb},\\
&\sum_{\frakc,\frakm} G_{\fraka,\frakc}J_{\frakm,\frakc}K'_{\frakm,\frakb} = \sum_\frakm F_{\frakm,\fraka}K'_{\frakm,\frakb} = \sum_\frakc F_{\frakc,\fraka}K'_{\frakc,\frakb},
\end{aligned}
\]
so that
\[
\tag{12.}
J'_{\fraka,\frakb} = \frac{\pi}{2}\,G_{\fraka,\frakb} + \sum_\frakc F_{\frakc,\fraka}K'_{\frakc,\frakb}.
\]

Finally, by equation (2.),
\[
\sum_\frakc K'_{\frakc,\frakb}J'_{\frakc,\fraka} = \sum_\frakc K'_{\frakc,\fraka}J'_{\frakc,\frakb},
\]
and so, if we express $J'_{\frakc,\fraka}$ and $J'_{\frakc,\frakb}$ by means of formula (12.), writing in the first case $\frakc$, $\fraka$, $\frakm$ for $\fraka$, $\frakb$, $\frakc$, and in the second $\frakc$, $\frakb$, $\frakm$ for $\fraka$, $\frakb$, $\frakc$, and noting that
\[
\sum_{\frakc,\frakm} F_{\frakm,\frakc}K'_{\frakc,\frakb}K'_{\frakm,\fraka} = \sum_{\frakc,\frakm} F_{\frakm,\frakc}K'_{\frakc,\fraka}K'_{\frakm,\frakb},
\]
since on the right-hand side of this equation we may interchange $\frakm$ and $\frakc$ and then write $F_{\frakm,\frakc}$ again in place of $F_{\frakc,\frakm}$, \Pg{130}we have
\[
\tag{13.}
\sum_\frakc G_{\frakc,\fraka}K'_{\frakc,\frakb} = \sum_\frakc G_{\frakc,\frakb}K'_{\frakc,\fraka}.
\]
This equation is particularly noteworthy because it contains only Abelian integrals of the first kind.

If we denote the expression on the left-hand side of this equation by $H_{\fraka,\frakb}$, so that
\[
\tag{14.}
H_{\fraka,\frakb} = H_{\frakb,\fraka},
\]
we also find
\[
\tag{15.}
K'_{\fraka,\frakb} = \sum_\frakc H_{\frakc,\frakb}K_{\fraka,\frakc}\Sic{17}.
\]

Incidentally, the formulas developed here also prove that the $(2n^2-n)$ equations (1, 2, 3, 4) are independent of one another, that is, that none of them follows from the others. This will be the case if all $4n^2$ quantities occurring in them can be expressed in terms of $(2n^2+n)$ others chosen arbitrarily.

Now if one chooses the $n^2$ quantities $K_{\fraka,\frakb}$ arbitrarily, but chooses those denoted by $F_{\fraka,\frakb}$ and $H_{\fraka,\frakb}$ so that the equations of condition (10, 14) are satisfied, and then uses formulas (11, 12, 15) to express $J_{\fraka,\frakb}$, $J'_{\fraka,\frakb}$, and $K'_{\fraka,\frakb}$ in terms of these quantities, of which there are $(2n^2+n)$, and substitutes the resulting expressions into equations (1, 2, 3, 4), one readily sees from relations (6, 7) that the left-hand side of each of these equations is then identically zero.

\begin{center}\rule{30mm}{0.4pt}\end{center}

In the preceding derivations it was expressly assumed that $a_1$, $a_2$, $\ldots$ $a_{2n+1}$, the roots of the equation $R(x)=0$, are all real and arranged in order of size. Nevertheless, the results obtained remain valid without change or exception even if these conditions are not met; in that case one need only make a suitable change to the conventions laid down in \Go{\Here-s-a1}{§~1} for the order of these roots and for the choice of the value of $\sqrt{R(x)}$ that must be taken in each individual integration. I cannot, however, for want of space, go further into this subject. In the same way I must deny myself \Pg{131}even a hint of how to put the relations developed here to the use mentioned in the introduction. Finally—chiefly to point out that the derivations just given, too, are not without importance—I will content myself with setting down the general expression for the auxiliary functions to which the Abelian transcendents can be reduced.

Let $t_1$, $t_2$, $\ldots$ $t_n$ be \Example{38}unrestrictedly variable quantities; let $\mu_1$, $\mu_2$, $\ldots$ $\mu_n$, $\nu_1$, $\nu_2$, $\ldots$ $\nu_n$ be integers, each to be taken equal either to 0 or to 1; and let $\alpha_1$, $\alpha_2$, $\ldots$ $\alpha_n$ be variable integers, each of which, independently of the others, can take any value between the limits $-\infty$ and $+\infty$. Denote also $\pi H_{\fraka,\frakb}$ by $\vartheta_{\fraka,\frakb}$ and $\frac{\pi}{2}G_{\fraka,\frakb}$ by $\eta_{\fraka,\frakb}$, and form the infinite series
\[
\mathbf{S}e^{\sum(-\vartheta_{\fraka,\frakb}(\alpha_\fraka-\frac{1}{2}\nu_\fraka)(\alpha_\frakb-\frac{1}{2}\nu_\frakb)+(\alpha_\fraka-\frac{1}{2}\nu_\fraka)(t_\fraka+\mu_\fraka\pi)i)},
\]
where the summation sign $\sum$ refers to $\fraka$, $\frakb$, while $\mathbf{S}$ refers to $\alpha_1$, $\alpha_2$ $\ldots$. If we denote the function of $t_1$, $t_2$, $\ldots$ represented by this series by $\operatorname{Hl}(t_1, t_2, \ldots\ t_n)$, it has $4^n$ different forms according to the different values we may give to the numbers $\mu_\fraka$, $\nu_\fraka$. These are entirely analogous to Jacobi's $\Theta$ functions, to which they reduce for $n=1$. If we now replace $t_1$, $t_2$, $\ldots$ with the arguments $u_1$, $u_2$, $\ldots$ by setting
\[
t_\fraka = \eta_{1,\fraka}u_1 + \eta_{2,\fraka}u_2 + \cdots + \eta_{n,\fraka}u_n,
\]
we get the auxiliary functions of $u_1$, $u_2$, $\ldots$ $u_n$ mentioned above. The functions I have introduced, $\sn(u_1, u_2, \ldots)_\fraka$, $\cn(u_1, u_2, \ldots)_\fraka$, $\dn(u_1, u_2, \ldots)$, and several others related to them can all be expressed, each as a quotient of two of these auxiliary functions. I intend to give the details in the fullness they require in a larger work, which, besides general investigations into integrals of algebraic functions, is to give in particular the outlines of a comprehensive theory of the Abelian transcendents.

\so{Braunsberg}, July 17, 1849.

\setcounter{footnote}{0}\PaperStart{2}{On the Theory of Abelian Functions (1854)}
\TitleOfPrint{\Pg{133}On the Theory of Abelian Functions.}{(From Crelle's Journal, vol.~47.)}
Having been occupied for several years with the theory of Abelian transcendents, I have arrived at results that seem not unworthy of the attention of mathematicians, and that I intend to develop in detail in a series of papers. The first of these papers, which is already fully worked out, is to deal chiefly with the problem of actually representing the \Example{31}periodic functions of several arguments whose fundamental properties, as \Auth{Jacobi} first showed, are expressed in Abel's theorem on \so{hyperelliptic integrals}; this is the same problem that \Auth{Göpel} and \Auth{Rosenhain} have already solved with brilliant success for functions of \so{two} arguments, but it is settled here in full generality, by a path that is not only altogether different from the one those mathematicians took, but also, as I may already assert, holds out the prospect of leading to similar results for still higher transcendents. What follows is a brief overview of my work.

\Sect{b1}{1.}{}{1. [The integral equations and the functions al]}
For the system of integral equations from which, according to Jacobi, one must start in the theory of Abelian transcendents, I adopt the following form, which I have found to be the simplest and the most suitable to work with. Let
\[
R(x) = (x-a_0)(x-a_1)(x-a_2)\ldots(x-a_{2n})
\]
\Pg{134}be an integral function of the $(2n+1)^{\text{th}}$ degree; I assume at first that the quantities $a_0, a_1, \ldots a_{2n}$ are all \so{real} and ordered so that
\[
a_0 > a_1 > a_2 > \ldots > a_{2n}.
\]

I now split $R(x)$ into the two factors
\[
P(x) = (x-a_1)(x-a_3)\ldots(x-a_{2n-1}) \quad\text{and}\quad Q(x) = (x-a_0)(x-a_2)\ldots(x-a_{2n}),
\]
and, treating $u_1, u_2, \ldots u_n$ as unrestrictedly variable quantities but $x_1, x_2, \ldots x_n$ as functions of them, express the connection between these $2n$ variables by the following $n$ equations:
\[
\left\{
\begin{aligned}
u_1 &= \int_{a_1}^{x_1} \frac{P(x)}{x-a_1}\cdot\frac{dx}{2\sqrt{R(x)}} + \int_{a_3}^{x_2} \frac{P(x)}{x-a_1}\cdot\frac{dx}{2\sqrt{R(x)}} + \cdots + \int_{a_{2n-1}}^{x_n} \frac{P(x)}{x-a_1}\cdot\frac{dx}{2\sqrt{R(x)}},\\
u_2 &= \int_{a_1}^{x_1} \frac{P(x)}{x-a_3}\cdot\frac{dx}{2\sqrt{R(x)}} + \int_{a_3}^{x_2} \frac{P(x)}{x-a_3}\cdot\frac{dx}{2\sqrt{R(x)}} + \cdots + \int_{a_{2n-1}}^{x_n} \frac{P(x)}{x-a_3}\cdot\frac{dx}{2\sqrt{R(x)}},\\
&\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\\
u_n &= \int_{a_1}^{x_1} \frac{P(x)}{x-a_{2n-1}}\cdot\frac{dx}{2\sqrt{R(x)}} + \int_{a_3}^{x_2} \frac{P(x)}{x-a_{2n-1}}\cdot\frac{dx}{2\sqrt{R(x)}} + \cdots + \int_{a_{2n-1}}^{x_n} \frac{P(x)}{x-a_{2n-1}}\cdot\frac{dx}{2\sqrt{R(x)}}.
\end{aligned}
\right.
\tag{1.}
\]

I now use Abel's theorem to establish in detail the theorem that Jacobi has already stated in substance and that I regard as the foundation of the whole theory: namely, that although for given values of $x_1, x_2, \ldots x_n$ the quantities $u_1, u_2, \ldots u_n$ have infinitely many different values, conversely, when $u_1, u_2, \ldots u_n$ are given, the values of $x_1, x_2, \ldots x_n$, as well as the corresponding values of $\sqrt{R(x_1)}, \sqrt{R(x_2)}, \ldots \sqrt{R(x_n)}$, are completely determined. \so{More precisely, $x_1, x_2, \ldots x_n$ are the roots of an equation of the $n^{\text{th}}$ degree whose coefficients are completely determined, single-valued functions of the unrestrictedly variable quantities $u_1, u_2, \ldots u_n$, while a second integral function of $x$, whose coefficients are just such functions of $u_1, u_2, \ldots u_n$, gives, for $x = x_1, x_2, \ldots x_n$, the corresponding values of $\sqrt{R(x_1)}, \sqrt{R(x_2)}, \ldots \sqrt{R(x_n)}$.}

Thus every symmetric rational expression in $x_1, x_2, \ldots x_n$ can be treated as a single-valued function of $u_1, u_2, \ldots u_n$. In particular, \Pg{135}it turns out that
\[
(a_\alpha-x_1)(a_\alpha-x_2)\ldots(a_\alpha-x_n),
\]
(where $\alpha$ stands for one of the numbers $0, 1, \ldots 2n$) is the \so{square} of such a function. Accordingly, writing the greatest integer contained in $\tfrac{1}{2}\alpha$ as $\overline{\alpha}$ and setting
\[
(x-x_1)(x-x_2)\ldots(x-x_n) = L(x),
\]
I denote
\[
\frac{\sqrt{(-1)^{\overline{\alpha}} L(a_\alpha)}}{\sqrt[4]{(-1)^\alpha R'(a_\alpha)}} \quad\text{by}\quad \operatorname{al}(u_1, u_2, \ldots u_n)_\alpha
\tag{2.}
\]
and call the $(2n+1)$ quantities thus defined, $\operatorname{al}(u_1, u_2, \ldots)_0$, $\operatorname{al}(u_1, u_2, \ldots)_1$, and so on, \so{Abelian functions}, for it is these that correspond exactly to the \so{elliptic} functions $\sin\am u$, $\Delta\am u$. Expanded in series in powers of $u_1, u_2, \ldots u_n$, they have the following form:
\begin{align*}
\operatorname{al}(u_1, u_2, \ldots)_{2\fraka-1} &= \sqrt[4]{\frac{-Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}}\cdot\{u_\fraka + (u_1, u_2, \ldots)_3 + (u_1, u_2, \ldots)_5 + \cdots\}, \tag{3.} \\
\operatorname{al}(u_1, u_2, \ldots)_{2\frakb} &= \sqrt[4]{\frac{P(a_{2\frakb})}{Q'(a_{2\frakb})}}\cdot\{1 + (u_1, u_2, \ldots)_2 + (u_1, u_2, \ldots)_4 + \cdots\}. \tag{4.}
\end{align*}
In these formulas $\fraka$ stands for any one of the numbers $1, 2, \ldots n$, $\frakb$ for any one of the numbers $0, 1, \ldots n$, and $(u_1, u_2, \ldots)_\alpha$ for a \Example{19}homogeneous integral function of the $\alpha^{\text{th}}$ degree in $(u_1, u_2, \ldots u_n)$. Let me note here that throughout what follows $\fraka$, $\frakc$, as well as $\fraka'$, $\frakc'$, are each to stand for one of the numbers $1, 2, \ldots n$, whereas $\frakb$ is to stand for one of the numbers $0, 1, \ldots n$. Note also that whenever, here or in what follows, a root (of the $2^{\text{nd}}$ or $4^{\text{th}}$ degree) occurs of a \so{positive} expression formed by multiplication and division from the differences $a_0-a_1$, $a_0-a_2$, $\ldots$ $a_1-a_2$, $a_1-a_3$, and so on, we are always to take its \so{positive} value.

The preceding series cannot be \so{convergent} for \so{all} values of $u_1, u_2, \ldots$. Even so, I start from them, at first defining the functions $\operatorname{al}(u_1, u_2, \ldots)_\alpha$ only for those values of $u_1, u_2, \ldots$ for which all the series just given converge. I then develop the main property of the functions so defined: when $u_1, u_2, \ldots$ are replaced by the two-term quantities $u_1+v_1, u_2+v_2, \ldots$, the values of the functions can be expressed \so{rationally} in terms of $\operatorname{al}(u_1, u_2, \ldots)_0$, $\operatorname{al}(u_1, u_2, \ldots)_1$, $\ldots$ \Pg{136}$\operatorname{al}(u_1, u_2, \ldots)_{2n}$; $\operatorname{al}(v_1, v_2, \ldots)_0$, $\operatorname{al}(v_1, v_2, \ldots)_1$, $\ldots$ $\operatorname{al}(v_1, v_2, \ldots)_{2n}$; and their first-order partial derivatives. I then use the formulas found in this way to show that there are single-valued functions of $u_1, u_2, \ldots$ defined for \so{all} values of $u_1, u_2, \ldots$, which agree with the functions represented by the above series at those values of $u_1, u_2, \ldots$ for which the series converge, and which I will henceforth mean by $\operatorname{al}(u_1, u_2, \ldots)_0$, $\operatorname{al}(u_1, u_2, \ldots)_1$, $\ldots$. With this understood, the quantities $x_1, x_2, \ldots x_n$ that satisfy equations (1.) for arbitrary values of $u_1, u_2, \ldots u_n$ are the $n$ roots of the following equation:
\[
\frac{e_1^2\operatorname{al}^2(u_1, u_2, \ldots)_1}{a_1-x} + \frac{e_3^2\operatorname{al}^2(u_1, u_2, \ldots)_3}{a_3-x} + \cdots + \frac{e_{2n-1}^2\operatorname{al}^2(u_1, u_2, \ldots)_{2n-1}}{a_{2n-1}-x} = 1.
\tag{5.}
\]
Here we have set
\[
\sqrt[4]{\frac{-Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}} = e_{2\fraka-1}\Sic{18}.
\]
We also have
\[
\begin{aligned}
\sqrt{R(x_\fraka)} = \sum_{\frakb,\frakc}\left\{\frac{e_{2\frakb-1}^2 P(x_\fraka)\operatorname{al}(u_1, u_2, \ldots)_{2\frakb-1}}{a_{2\frakb-1}-x_\fraka}\cdot\frac{\partial\operatorname{al}(u_1, u_2, \ldots)_{2\frakb-1}}{\partial u_\frakc}\right\}.\\[-2pt]
{\scriptstyle \frakb,\,\frakc\,=\,1,\,2,\,\ldots\,n}.\qquad\qquad
\end{aligned}
\tag{6.}
\]

In place of formulas (5, 6), we can also write down others of much the same form that involve any $n$ of the functions $\operatorname{al}(u_1, u_2, \ldots)_0$, $\operatorname{al}(u_1, u_2, \ldots)_1$, $\ldots$. Expressing the differentials of these functions in terms of $x_1, x_2, \ldots x_n$ also leads us to introduce another set of functions, namely those represented by the formula
\[
\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta} = \sqrt{\pm(a_\alpha-a_\beta)}\,.\operatorname{al}(u_1, u_2, \ldots)_\alpha\operatorname{al}(u_1, u_2, \ldots)_\beta\,.\sum_\fraka\left\{\frac{\sqrt{R(x_\fraka)}\Sic{19}}{(x_\fraka-a_\alpha)(x_\fraka-a_\beta)L'(x_\fraka)}\right\},
\tag{7.}
\]
where we take the upper or lower sign for $(a_\alpha-a_\beta)$ according as $\alpha<\beta$ or $\alpha>\beta$. ($\alpha, \beta$ stand for any two distinct numbers from the list $0, 1, 2, \ldots 2n$.) We then have
\[
\frac{\partial\operatorname{al}(u_1, u_2, \ldots)_\alpha}{\partial u_\fraka} = -\frac{e_{2\fraka-1}^2}{\sqrt{\pm(a_\alpha-a_{2\fraka-1})}}\cdot\operatorname{al}(u_1, u_2, \ldots)_{2\fraka-1}\operatorname{al}(u_1, u_2, \ldots)_{\alpha,2\fraka-1},
\tag{8.}
\]
provided that $\alpha \gtrless 2\fraka-1$. This equation gives the \Pg{137}remarkable relation
\[
e_{2\fraka-1}^2\frac{\partial\operatorname{al}^2(u_1, u_2, \ldots)_{2\fraka-1}}{\partial u_\frakc} = e_{2\frakc-1}^2\frac{\partial\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakc-1}}{\partial u_\fraka}.
\tag{9.}
\]

There are, moreover, numerous relations among the functions $\operatorname{al}(u_1, u_2, \ldots)_\alpha$, $\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta}$. In particular, note the following:
\[
\frac{\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakb}}{e_{2\frakb}^2} = 1 - \mathop{\sum\left\{\frac{e_{2\fraka-1}^2\operatorname{al}^2(u_1, u_2, \ldots)_{2\fraka-1}}{a_{2\fraka-1}-a_{2\frakb}\Sic{20}}\right\}}_{\fraka\,=\,1,\,\ldots\,n},
\tag{10.}
\]
\[
\begin{aligned}
\pm\frac{\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakb,2\frakc-1}}{e_{2\frakb}^2}\Sic{21} = {}& \operatorname{al}^2(u_1, u_2, \ldots)_{2\frakc-1} + \frac{e_{2\frakc-1}^2}{a_{2\frakc-1}-a_{2\frakb}}\Sic{22}\\
& + \mathop{\sum\left\{\frac{e_{2\fraka-1}^2\operatorname{al}^2(u_1, u_2, \ldots)_{2\fraka-1,2\frakc-1}}{a_{2\fraka-1}-a_{2\frakb}\Sic{23}}\right\}}_{\fraka\,=\,1,\,\ldots\,\frakc-1}\\
& - \mathop{\sum\left\{\frac{e_{2\fraka-1}^2\operatorname{al}^2(u_1, u_2, \ldots)_{2\fraka-1,2\frakc-1}}{a_{2\fraka-1}-a_{2\frakb}\Sic{24}}\right\}}_{\fraka\,=\,\frakc+1,\,\ldots\,n}.
\end{aligned}
\tag{11.}
\]
In the latter equation the upper or lower sign applies according as $2\frakc-1$ is less or greater than $2\frakb$. Using equations (8.) through (11.), we can also derive an algebraic equation relating each of the $(2n+1)n$ first-order derivatives of the functions $\operatorname{al}(u_1, u_2, \ldots)_\alpha\Sic{25}$ to any $n$ of those functions.

\Sect{b2}{2.}{}{2. [The quantities K; periods of the functions al]}
I now introduce the quantities analogous to what are called complete elliptic integrals of the \so{first kind}. If $x$ is real and lies between the bounds $a_{\alpha-1}$ and $a_\alpha$, then
\[
R(x) = (-1)^\alpha(a_0-x)\ldots(a_{\alpha-1}-x)(x-a_\alpha)\ldots(x-a_{2n}),
\]
so we can set
\[
\sqrt{R(x)} = \pm i^\alpha\sqrt{a_0-x}\ldots\sqrt{a_{\alpha-1}-x}\,.\sqrt{x-a_\alpha}\ldots\sqrt{x-a_{2n}},
\]
taking all the roots on the right to be \so{positive}.

Also, if $x$ lies between $+\infty$ and $a_0$, we have
\[
\sqrt{R(x)} = \pm\sqrt{x-a_0}\ldots\sqrt{x-a_{2n}};
\]
and if $x$ lies between $a_{2n}$ and $-\infty$, we have
\[
\sqrt{R(x)} = \pm i^{2n+1}\sqrt{a_0-x}\ldots\sqrt{a_{2n}-x}.
\]

\Pg{138}Now if $a$ and $b$ are two real quantities, I use
\[
\overline{\int}_{a}^{b}\frac{F(x)\,dx}{\sqrt{R(x)}},
\]
where $F(x)$ is to denote a rational function of $x$, for the particular value of the formula $\displaystyle\int_a^b\frac{F(x)\,dx}{\sqrt{R(x)}}$ that it takes when, in the course of integration, $\sqrt{R(x)}$ is always determined by using the \so{upper} sign in the formulas above. With this convention, let us denote
\[
\overline{\int}_{a_\alpha}^{\infty}\frac{P(x)\,dx}{2(x-a_{2\fraka-1})\sqrt{R(x)}} \quad\text{by}\quad \overset{\alpha}{K}_\fraka.
\]
Then the following relation holds:
\[
\overset{0}{K}_\fraka - \overset{1}{K}_\fraka + \overset{2}{K}_\fraka - \cdots + \overset{2n}{K}_\fraka = 0, \quad\text{for}\quad \fraka = 1, 2, \ldots n.
\tag{12.}
\]

Next, let
\begin{align*}
K_{\fraka,\frakc} &= \overset{\mathclap{2\frakc-1}}{K}_\fraka - \overset{2\frakc}{K}_\fraka = \overline{\int}_{a_{2\frakc-1}}^{a_{2\frakc}}\frac{P(x)\,dx}{2(x-a_{2\fraka-1})\sqrt{R(x)}} = -\int_{a_{2\frakc-1}}^{a_{2\frakc}}\sqrt{\frac{P(x)}{Q(x)}}\cdot\frac{dx}{2(a_{2\fraka-1}-x)} \tag{13.} \\
i\overline{K}_{\fraka,\frakc} &= \overset{\mathclap{2\frakc-2}}{K}_\fraka - \overset{\mathclap{2\frakc-1}}{K}_\fraka = \overline{\int}_{a_{2\frakc-2}}^{a_{2\frakc-1}}\frac{P(x)\,dx}{2(x-a_{2\fraka-1})\sqrt{R(x)}},
\end{align*}
so that
\[
\overline{K}_{\fraka,\frakc} = -\int_{a_{2\frakc-2}}^{a_{2\frakc-1}}\sqrt{\frac{-P(x)}{Q(x)}}\,\frac{dx}{2(x-a_{2\fraka-1})},
\tag{14.}
\]
taking $\sqrt{\dfrac{P(x)}{Q(x)}}$ to be positive in the first integration and $\sqrt{\dfrac{-P(x)}{Q(x)}}$ to be positive in the other. We then find
\[
\left\{
\begin{aligned}
\overset{0}{K}_\fraka &= K_{\fraka,1} + K_{\fraka,2} + \cdots + K_{\fraka,n}\\
\overset{1}{K}_\fraka &= K_{\fraka,1}\Sic{26} + K_{\fraka,2} + \cdots + K_{\fraka,n} - i\overline{K}_{\fraka,1}\\
\overset{2}{K}_\fraka &= K_{\fraka,2} + K_{\fraka,3} + \cdots + K_{\fraka,n} - i\overline{K}_{\fraka,1}\\
\overset{3}{K}_\fraka &= K_{\fraka,2} + K_{\fraka,3} + \cdots + K_{\fraka,n} - i\overline{K}_{\fraka,1} - i\overline{K}_{\fraka,2}\\
\overset{4}{K}_\fraka &= K_{\fraka,3} + K_{\fraka,4} + \cdots + K_{\fraka,n} - i\overline{K}_{\fraka,1} - i\overline{K}_{\fraka,2}\\
&\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\\
\overset{2n}{K}_\fraka &= -i\overline{K}_{\fraka,1} - i\overline{K}_{\fraka,2} - \cdots - i\overline{K}_{\fraka,n}.
\end{aligned}
\right.
\tag{15.}
\]

\Pg{139}A special case of Abel's theorem then leads to the following relations, in which $\alpha, \beta, \gamma$ stand for numbers from the list $0, 1, 2, \ldots 2n$, and the symbol $\alpha|\beta$ denotes the number zero if $\alpha<\beta$, but the number $1$ if $\alpha>\beta$:
\begin{align*}
\operatorname{al}(u_1+\overset{\alpha}{K}_1, \ldots)_\alpha &= \frac{i^{\alpha-2\overline{\alpha}}}{\operatorname{al}(u_1, \ldots)_\alpha}, & \operatorname{al}(u_1-\overset{\alpha}{K}_1, \ldots)_\alpha &= \frac{i^{\alpha-2\overline{\alpha}}}{\operatorname{al}(u_1, \ldots)_\alpha}, \tag{16.} \\
\operatorname{al}(u_1+\overset{\beta}{K}_1, \ldots)_\alpha &= \frac{i^{\beta|\alpha}\operatorname{al}(u_1, \ldots)_{\alpha,\beta}}{\operatorname{al}(u_1, \ldots)_\beta}, & \operatorname{al}(u_1-\overset{\beta}{K}_1, \ldots)_\alpha &= \frac{-i^{\beta|\alpha}\operatorname{al}(u_1, \ldots)_{\alpha,\beta}}{\operatorname{al}(u_1, \ldots)_\beta}. \tag{17.}
\end{align*}
From these we can infer
\[
\left\{
\begin{aligned}
\operatorname{al}(u_1+2\overset{\alpha}{K}_1, \ldots)_\alpha &= +\operatorname{al}(u_1, \ldots)_\alpha\\
\operatorname{al}(u_1+2\overset{\beta}{K}_1, \ldots)_\alpha &= -\operatorname{al}(u_1, \ldots)_\alpha, \quad\text{if}\quad \beta \gtrless \alpha,
\end{aligned}
\right.
\tag{18.}
\]
and if we set
\[
\begin{aligned}
K_\fraka &= \mu_0\overset{0}{K}_\fraka + \mu_1\overset{1}{K}_\fraka + \cdots + \mu_{2n}\overset{2n}{K}_\fraka,\\
\mu &= \mu_0 + \mu_1 + \cdots + \mu_{2n},
\end{aligned}
\]
with $\mu_0, \mu_1$ and so on understood to be arbitrary integers, we can also infer
\[
\operatorname{al}(u_1+2K_1, \ldots)_\alpha = (-1)^{\mu-\mu_\alpha}\operatorname{al}(u_1, \ldots)_\alpha.
\tag{19.}
\]

Now set
\[
K'_{\fraka,\frakc} = \overline{K}_{\fraka,1} + \overline{K}_{\fraka,2} + \cdots + \overline{K}_{\fraka,\frakc}
\tag{20.}
\]
and
\[
\left\{
\begin{aligned}
\omega_\fraka &= \frakm_1K_{\fraka,1} + \frakm_2K_{\fraka,2} + \cdots + \frakm_nK_{\fraka,n},\\
\omega'_\fraka &= \frakn_1K'_{\fraka,1} + \frakn_2K'_{\fraka,2} + \cdots + \frakn_nK'_{\fraka,n},
\end{aligned}
\right.
\tag{21.}
\]
(with $\frakm_1, \frakm_2, \ldots, \frakn_1, \frakn_2, \ldots$ again understood to be arbitrary integers). We then get the formulas
\[
\operatorname{al}(u_1+2\omega_1, \ldots)_\alpha = (-1)^{\frakm_{\alpha-\overline{\alpha}}}\operatorname{al}(u_1, \ldots)_\alpha,
\tag{22.}
\]
where, if $\alpha=0$, we must take $\frakm_0=0$; and
\[
\operatorname{al}(u_1+2\omega'_1i, \ldots)_\alpha = (-1)^{\frakn_n+\frakn_{n-1}+\cdots+\frakn_{\overline{\alpha}+1}}\operatorname{al}(u_1, \ldots)_\alpha,
\tag{23.}
\]
in which, for $\alpha=2n$, the factor multiplying $\operatorname{al}(u_1, \ldots)_{2n}$ is to be set equal to $1$. Using formula (17.), we find similar relations for the functions $\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta}$.

\Sect{b3}{\Pg{140}3.}{}{3. [The functions al as quotients of power series; Göpel and Rosenhain]}
The functions $\operatorname{al}(u_1, u_2, \ldots)_\alpha$ have the peculiarity that they all become infinite for the same values of $u_1, u_2, \ldots$. Moreover, as is shown in the proof of the main theorem stated in \Go{\Here-s-b1}{No.~1}, each of them can be represented (if we set definite but arbitrarily wide bounds that the absolute values of $u_1, u_2, \ldots$ are not to exceed) as the quotient of two series in positive integral powers of $u_1, u_2, \ldots$ that converge for all values of these variables within the stated bounds. This leads to the conjecture that it may be possible to represent $\operatorname{al}(u_1, \ldots)_0$, $\operatorname{al}(u_1, \ldots)_1$, etc., as fractions with a common denominator, in which this denominator and the \Example{43}numerators alike are functions of $u_1, u_2, \ldots$ that never become infinite and can be expanded in positive integral powers of their arguments in series that converge \so{everywhere}. If we can indeed set $\operatorname{al}(u_1, \ldots)_\alpha = \frac{p_\alpha}{p}$ (with $p, p_\alpha$ understood to be functions of the kind just described), then $d\log\operatorname{al}(u_1, \ldots)_\alpha$ must consist of two parts, one of which becomes infinite for all values of $u_1, u_2, \ldots$ for which $\operatorname{al}(u_1, u_2, \ldots)_\alpha = 0$, while the other becomes infinite for all those that make $\operatorname{al}(u_1, \ldots)_\alpha$ infinite. The same holds for the higher logarithmic differentials of $\operatorname{al}(u_1, u_2, \ldots)_\alpha$. Suppose now that we find
\[
d^\mu\log\operatorname{al}(u_1, \ldots)_\alpha = P_\alpha - P,
\]
where $P_\alpha=\infty$ when $\operatorname{al}(u_1, \ldots)_\alpha=0$, and $P=\infty$ when $\operatorname{al}(u_1, \ldots)_\alpha=\infty$; we can then set $d^\mu\log p_\alpha = P_\alpha$, $d^\mu\log p = P$; and since $P_\alpha$, $P$ can be expressed in terms of $\operatorname{al}(u_1, \ldots)_0$, $\operatorname{al}(u_1, \ldots)_1$, etc., and hence also in terms of $p_0, p_1, \ldots p_{2n}, p$, we must in this way arrive at $2n+2$ \Example{14}differential equations for the $2n+2$ quantities mentioned.*)

For the \so{elliptic} functions the calculation is very easy. For when $x = \sin\am u$, we have
\[
\frac{d^2\log x}{du^2} = k^2x^2 - \frac{1}{x^2}.
\]
Now if we set $x = \frac{p_1}{p}$, we get
\[
\frac{d^2\log p_1}{du^2} - \frac{d^2\log p}{du^2} = k^2\cdot\frac{p_1^2}{p^2} - \frac{p^2}{p_1^2}.
\]
\Pg{141}Split this equation in two by setting
\[
\frac{d^2\log p_1}{du^2} = -\frac{p^2}{p_1^2}, \qquad \frac{d^2\log p}{du^2} = -\frac{k^2p_1^2}{p^2}.
\]
Having first shown that $\sin\am u$, when the absolute value of $u$ does not exceed an arbitrarily chosen bound, can be represented as the quotient of two series in integral powers of $u$ that converge for all values of this variable below that bound, we can now prove rigorously that the functions $p, p_1$ defined by the two preceding differential equations can be expanded in positive integral powers of $u$ in series that converge everywhere (that is, for all real and imaginary values of $u$). And if we choose the four arbitrary constants they contain so that at $u=0$ we have
\[
p = 1, \quad \frac{dp}{du} = 0, \quad p_1 = 0, \quad \frac{dp_1}{du} = 1,
\]
we do indeed find $\sin\am u = \frac{p_1}{p}$. There are similar \Example{16}expansions for $\cos\am u$, $\Delta\am u$, and in this way we arrive at the representations of the elliptic functions that Abel mentions in a letter to Legendre (see Crelle's Journal, vol. 4, p. 244; cf. vol. 6, p. 76), though he nowhere gives the derivation or any hint of his method. From the functions $p, p_1$ we can also pass easily to Jacobi's functions $\Theta(u)$, $\mathrm{H}(u)$, and so carry out the expansion of the elliptic functions in all its forms without basing it on the transformation or multiplication formulas. Indeed, the differential equations above for $p, p_1$ can be made the basis of a complete theory of elliptic transcendents, as I actually did in a paper written as early as 1840 and submitted at that time to the scientific examining commission in Münster.

For the functions $\operatorname{al}(u_1, u_2, \ldots)_\alpha$ I then tried a similar calculation. Using the formulas mentioned in \Go{\Here-s-b1}{No.~1}, which let us express $\operatorname{al}(u_1+v_1, \ldots)_0$, $\operatorname{al}(u_1+v_1, \ldots)_1$, etc., in terms of the functions of $u_1, u_2, \ldots u_n$ and those of $v_1, v_2, \ldots v_n$, we can determine the second differentials of the Abelian functions, and we obtain $d^2\log\operatorname{al}(u_1, \ldots)_\alpha$ in terms of \Pg{142}$\operatorname{al}(u_1, \ldots)_0$, $\operatorname{al}(u_1, \ldots)_1$, etc., and their first differentials. The relations set out in (8.) to (11.) then allow us to put these expressions in the form given earlier, and by setting
\[
\operatorname{al}(u_1, \ldots)_\alpha = \frac{p_\alpha}{p}, \qquad \operatorname{al}(u_1, \ldots)_{\alpha,\beta} = \frac{p_{\alpha,\beta}}{p}
\]
we can find a sufficient number of second-order differential equations for the quantities $p, p_\alpha, p_{\alpha,\beta}$; we can also show that the functions so defined can be expanded in integral powers of $u_1, u_2, \ldots$ in series that converge everywhere. In this way I established (toward the end of 1847) the theorem that I could regard as the most important for reaching my goal of finding a representation of the Abelian functions that would hold for all values of the arguments $u_1, u_2, \ldots$: namely, that the functions $\operatorname{al}(u_1, \ldots)_\alpha$, $\operatorname{al}(u_1, \ldots)_{\alpha,\beta}$ can be represented as fractions with a common denominator, in which the numerators and the denominator have essentially the character of \so{integral} functions, in that they exist for all (real and imaginary) values of the arguments $u_1, u_2, \ldots$ and can be expanded in positive integral powers of those arguments in series that converge everywhere. Then, applying to the auxiliary functions thus found exactly the same procedure that had led me from the functions mentioned above, in terms of which I had expressed the elliptic functions, to the so-called $\Theta$-functions, I arrived, by a path that excludes all arbitrary choice, at the series, as simple as they are remarkable in form, to which, for $n=2$, Göpel and Rosenhain had already reduced the Abelian functions of \so{two} arguments before me.

The calculations needed to reach the results I have stated are not, however, altogether brief. I therefore tried to reach the goal by a simpler route, pursuing the same basic idea. I succeeded by also taking the Abelian integrals of the second and third kinds into account from the outset and expressing them in terms of $u_1, u_2, \ldots u_n$, much as is done with the corresponding elliptic integrals.

Göpel's paper appeared while I was occupied with these investigations. Neither his results nor his method are \Pg{143}as simple as they could have been, even on the path he chose. Of Rosenhain's work, which was not published until after I had completed my own, I know so far only the notes taken from letters to Jacobi and printed in this journal. As far as one can tell from them, in the case he treated ($n=2$) his results agree completely with mine, which I found by an altogether different path. But I do not believe that the methods of either mathematician will ever reach the Abelian functions of higher than the first order. Jacobi has already observed that even for $n=3$ the generalized $\Theta$-functions contain more essential constants than the Abelian functions of three arguments. There must therefore be certain \Example{6}equations of condition among these constants if the series in question are to lead to Abelian functions. Now I have indeed found these relations for every value of $n$, but I doubt whether this can be done a priori, starting from the series just mentioned, without presupposing the theory of Abelian functions developed by some other method.

\Sect{b4}{4.}{}{4. [Integrals of the third and second kind; the functions Al]}
With $a$ an arbitrary quantity, let us set
\[
\sum_\fraka\int_{a_{2\fraka-1}}^{x_\fraka}\frac{1}{2}\,\frac{\sqrt{R(a)}}{P(a)}\,\frac{P(x)}{x-a}\,\frac{dx}{\sqrt{R(x)}} = \operatorname{Sl}(u_1, u_2, \ldots),
\tag{24.}
\]
thinking of $x_1, x_2, \ldots x_n$ as expressed in terms of $u_1, u_2, \ldots u_n$ and stipulating that in each individual integration $x$ is to run through exactly the same values as in the integrations in equations (1.). So defined, $\operatorname{Sl}(u_1, u_2, \ldots)$ can be viewed as a \so{logarithmic} function of $u_1, u_2, \ldots$, that is, a function of the form
\[
A\log\varphi(u_1, u_2, \ldots) + \varphi_1(u_1, u_2, \ldots),
\]
where $\varphi, \varphi_1$ are \so{single-valued} functions of $u_1, u_2, \ldots$. Of the many formulas that concern this function I give only the following:
\[
\begin{aligned}
\frac{\partial\operatorname{Sl}(u_1, \ldots)}{\partial u_\frakc} &= \tfrac{1}{2}e_{2\frakc-1}\operatorname{al}(\overset{\frakc}{w}_1, \ldots)_{2\frakc-1}\operatorname{al}^2(u_1, \ldots)_{2\frakc-1}\,[\operatorname{al}(u_1+\overset{\frakc}{w}_1, \ldots)_{2\frakc-1} + \operatorname{al}(u_1-\overset{\frakc}{w}_1, \ldots)_{2\frakc-1}]\\
&= \frac{e_{2\frakc-1}^2\sqrt{R(a)}}{(a-a_{2\frakc-1})P(a)}\cdot\frac{\operatorname{al}^2(u_1, \ldots)_{2\frakc-1}}{1-\sum\limits_\fraka\left\{\dfrac{e_{2\fraka-1}^2\operatorname{al}^2(u_1, \ldots)_{2\fraka-1}}{a_{2\fraka-1}-a}\right\}},
\end{aligned}
\tag{25.}
\]
\Pg{144}where
\[
\overset{\frakc}{w}_\fraka = \int_{a_{2\frakc-1}}^{a}\frac{P(x)\,dx}{2(x-a_{2\fraka-1})\sqrt{R(x)}}.
\tag{26.}
\]

The $\fraka$ written below $\sum$ means that in a formula such as $\sum\limits_\fraka A_\fraka$ we sum over the variable integer $\fraka$, which must then run through all values from $1$ to $n$.

If we now set
\[
\frac{P(a)}{\sqrt{R(a)}} = b,
\tag{27.}
\]
then whenever $a$ lies in the neighborhood of one of the values $a_1, a_3, \ldots a_{2n-1}$, we can expand $\operatorname{Sl}(u_1, u_2, \ldots)$ in powers of $b$.

I denote the coefficient of $b$ in this expansion, when $a$ differs little from $a_{2\fraka-1}$, by
\[
\operatorname{Sl}(u_1, u_2, \ldots)_\fraka.
\]
We then find
\[
d\operatorname{Sl}(u_1, u_2, \ldots)_\frakc = \sum_\fraka\left\{\frac{1}{2}\,\frac{Q(a_{2\frakc-1})}{P'(a_{2\frakc-1})}\,\frac{P(x_\fraka)\,dx_\fraka}{(x_\fraka-a_{2\frakc-1})^2\sqrt{R(x_\fraka)}}\right\},
\tag{28.}
\]
or, in another form,
\[
d\operatorname{Sl}(u_1, u_2, \ldots)_\frakc = \frac{e_{2\frakc-1}^2\,du_\frakc}{\operatorname{al}^2(u_1, \ldots)_{2\frakc-1}} + \sum_\fraka{}^{\!\prime}\left\{\frac{e_{2\frakc-1}^2e_{2\fraka-1}^2\operatorname{al}^2(u_1, \ldots)_{2\fraka-1}(du_\frakc-du_\fraka)}{(a_{2\frakc-1}-a_{2\fraka-1})\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakc-1}}\right\},
\tag{29.}
\]
where in the latter formula $\fraka$ must not take the value $\frakc$.

These $n$ new quantities $\operatorname{Sl}(u_1, u_2, \ldots)_\fraka$ are \so{single-valued} functions of $u_1, u_2, \ldots$, of the same kind as $\operatorname{al}(u_1, \ldots)_0$ and so on. All Abelian integrals of the second kind can be reduced to these functions, just as those of the third kind can be reduced to $\operatorname{Sl}(u_1, u_2, \ldots)$.

I now denote the definite integral
\[
\overline{\int}_{a_\alpha}^{\infty}\frac{1}{2}\,\frac{Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}\,\frac{P(x)}{(x-a_{2\fraka-1})^2}\,\frac{dx}{\sqrt{R(x)}} \quad\text{by}\quad \overset{\alpha}{J}_\fraka,
\tag{30.}
\]
and set (much as above in the case of the quantities $\overset{\alpha}{K}_\fraka$)
\[
\left\{
\begin{gathered}
J_{\fraka,\frakc} = \overset{\mathclap{2\frakc-1}}{J}_\fraka - \overset{2\frakc}{J}_\fraka, \qquad i\overline{J}_{\fraka,\frakc} = \overset{\mathclap{2\frakc-2}}{J}_\fraka - \overset{\mathclap{2\frakc-1}}{J}_\fraka,\\
J'_{\fraka,\frakc} = \overline{J}_{\fraka,1} + \overline{J}_{\fraka,2} + \cdots + \overline{J}_{\fraka,\frakc}.
\end{gathered}
\right.
\tag{31.}
\]
\Pg{145}Then
\[
\frac{\partial\log\operatorname{al}(u_1, u_2, \ldots)_\alpha}{\partial u_\fraka}
\]
can be expressed in terms of the functions $\operatorname{Sl}(u_1, \ldots)_\fraka$ as follows:
\[
\frac{\partial\log\operatorname{al}(u_1, u_2, \ldots)_\alpha}{\partial u_\fraka} = \overset{\alpha}{J}_\fraka - \operatorname{Sl}(u_1+\overset{\alpha}{K}_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka + \operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka.\Sic{27}.
\tag{32.}
\]
We can now easily prove from formula (29.) that
\[
\frac{\partial\operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka}{\partial u_\frakc} = \frac{\partial\operatorname{Sl}(u_1-\overset{\mathclap{2\frakc-1}}{K}_1, \ldots)_\frakc}{\partial u_\fraka},
\tag{33.}
\]
and it follows that the expression
\[
\sum_\fraka\{-\overset{\mathclap{2\fraka-1}}{J}_\fraka - \operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka\}\,du_\fraka
\]
\so{is an \Example{40}exact differential.}

We can therefore determine a function $\operatorname{Al}(u_1, u_2, \ldots)$ such that
\[
d\log\operatorname{Al}(u_1, u_2, \ldots) = -\sum_\fraka\{\,\overset{\mathclap{2\fraka-1}}{J}_\fraka + \operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka\}\Sic{28}\,du_\fraka;
\tag{34.}
\]
and if we then set
\[
\operatorname{al}(u_1, u_2, \ldots)_\alpha = \frac{\operatorname{Al}(u_1, u_2, \ldots)_\alpha}{\operatorname{Al}(u_1, u_2, \ldots)},
\tag{34 a.}
\]
we get
\[
d\log\operatorname{Al}(u_1, u_2, \ldots)_\alpha = -\sum_\fraka\{\,\overset{\mathclap{2\fraka-1}}{J}_\fraka - \overset{\alpha}{J}_\fraka + \operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1+\overset{\alpha}{K}_1, \ldots)_\fraka\Sic{29}\}\,du_\fraka.
\tag{35.}
\]

If we add to these equations the condition that for $u_1=0$, $u_2=0$, $\ldots$, $u_n=0$ we have $\operatorname{Al}(u_1, \ldots)=1$, all the auxiliary functions they define are fully determined. Expanding them in series in powers of $u_1, u_2, \ldots$, we find
\[
\left\{
\begin{aligned}
\operatorname{Al}(u_1, u_2, \ldots) &= 1 + (u_1, u_2, \ldots)_2 + (u_1, u_2, \ldots)_4 + \cdots\\
\operatorname{Al}(u_1, u_2, \ldots)_{2\fraka-1} &= \sqrt[4]{\frac{-Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}}\,\{u_\fraka + (u_1, u_2, \ldots)_3 + (u_1, u_2, \ldots)_5 + \cdots\}\\
\operatorname{Al}(u_1, u_2, \ldots)_{2\frakb} &= \sqrt[4]{\frac{P(a_{2\frakb})}{Q'(a_{2\frakb})}}\,\{1 + (u_1, u_2, \ldots)_2 + (u_1, u_2, \ldots)_4 + \cdots\},
\end{aligned}
\right.
\tag{36.}
\]
\Pg{146}and it can be shown that these series converge for \so{all} values of $u_1, u_2, \ldots$.

We can now also reduce $\operatorname{Sl}(u_1, \ldots)$ and $\operatorname{Sl}(u_1, \ldots)_\fraka$ to the function $\operatorname{Al}(u_1, u_2, \ldots)$. For if we set
\[
w_\fraka = \int_a^\infty\frac{1}{2}\,\frac{P(x)\,dx}{(x-a_{2\fraka-1})\sqrt{R(x)}}
\tag{37.}
\]
and
\[
\frac{\partial\log\operatorname{Al}(u_1, u_2, \ldots)}{\partial u_\fraka} = \overset{\fraka}{\operatorname{A}}\!\operatorname{l}(u_1, u_2, \ldots),
\tag{38.}
\]
we have
\[
\operatorname{Sl}(u_1, u_2, \ldots) = -\sum_\fraka u_\fraka\overset{\fraka}{\operatorname{A}}\!\operatorname{l}(w_1, \ldots) + \frac{1}{2}\log\frac{\operatorname{Al}(u_1+w_1, \ldots)}{\operatorname{Al}(u_1-w_1, \ldots)}.
\tag{39.}
\]

From this we can derive one more formula, which for $n=1$ is of great use in the theory of elliptic functions (especially in their applications), namely:
\[
e^{\textstyle\sum\limits_\fraka\int_{a_{2\fraka-1}}^{x_\fraka}\frac{1}{2}\left(1+\frac{P(x)}{P(a)}\,\frac{\sqrt{R(a)}}{\sqrt{R(x)}}\right)\frac{dx}{x-a}} = e^{-\sum\limits_\fraka u_\fraka\overset{\fraka}{\operatorname{A}}\!\operatorname{l}(w_1, \ldots)}\cdot\frac{\operatorname{Al}(u_1+w_1, \ldots)}{\operatorname{Al}(w_1, \ldots)\operatorname{Al}(u_1, \ldots)}.
\tag{40.}
\]
For $n=1$, for example, this expression makes it easy to arrive at the formulas by which Jacobi showed how to represent the rotational motion of a rigid body.

\Sect{b5}{5.}{}{5. [Relations between the K and J; the functions Al expressed by series]}
I now arrive at an explicit representation of the functions $\operatorname{Al}(u_1, \ldots)$, $\operatorname{Al}(u_1, \ldots)_\alpha$ in the following way.

First I derive the relation
\[
\operatorname{Al}(u_1+2\overset{\alpha}{K}_1, \ldots) = (-1)^\alpha e^{-2\sum\limits_\fraka\overset{\alpha}{J}_\fraka(u_\fraka+\overset{\alpha}{K}_\fraka)}.\operatorname{Al}(u_1, \ldots).
\tag{41.}
\]
In this equation I then put $u_1+2\overset{\beta}{K}_1$ in place of $u_1$, and so on. This gives
\[
\operatorname{Al}(u_1+2\overset{\alpha}{K}_1+2\overset{\beta}{K}_1, \ldots) = (-1)^{\alpha+\beta}e^{-2\sum\limits_\fraka[(\overset{\alpha}{J}_\fraka+\overset{\beta}{J}_\fraka)(u_\fraka+\overset{\alpha}{K}_\fraka+\overset{\beta}{K}_\fraka)+\overset{\beta}{K}_\fraka\overset{\alpha}{J}_\fraka-\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka]}.\operatorname{Al}(u_1, \ldots).
\]
If we now interchange $\alpha$ and $\beta$, we see that
\[
e^{2\sum\limits_\fraka(\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka-\overset{\alpha}{J}_\fraka\overset{\beta}{K}_\fraka)} = e^{-2\sum\limits_\fraka(\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka-\overset{\alpha}{J}_\fraka\overset{\beta}{K}_\fraka)}
\]
\Pg{147}must hold. It follows that
\[
\sum_\fraka(\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka-\overset{\alpha}{J}_\fraka\overset{\beta}{K}_\fraka) = \mu\cdot\tfrac{1}{2}\pi i,
\]
where $\mu$ is an integer. Indeed, by directly examining the definite integrals that give $\overset{\alpha}{K}_\fraka$, $\overset{\beta}{K}_\fraka$, $\overset{\alpha}{J}_\fraka$, $\overset{\beta}{J}_\fraka$, I find
\[
\sum_\fraka(\overset{\alpha}{K}_\fraka\overset{\beta}{J}_\fraka-\overset{\alpha}{J}_\fraka\overset{\beta}{K}_\fraka) =
\left\{
\begin{aligned}
&+\tfrac{1}{2}\pi i, \quad\text{if } \alpha>\beta,\\
&-\tfrac{1}{2}\pi i, \quad\text{if } \alpha<\beta.
\end{aligned}
\right.
\tag{42.}
\]
From this relation I then derive the following:
\[
\left\{
\begin{aligned}
&\sum_\fraka(K_{\fraka,\frakc}J_{\fraka,\frakc'}-J_{\fraka,\frakc}K_{\fraka,\frakc'}) = 0,\\
&\sum_\fraka(K'_{\fraka,\frakc}J'_{\fraka,\frakc'}-J'_{\fraka,\frakc}K'_{\fraka,\frakc'}) = 0,\\
&\sum_\fraka(K_{\fraka,\frakc}J'_{\fraka,\frakc'}-J_{\fraka,\frakc}K'_{\fraka,\frakc'}) = 0, \quad\text{if } \frakc' \gtrless \frakc,\\
&\sum_\fraka(K_{\fraka,\frakc}J'_{\fraka,\frakc}-J_{\fraka,\frakc}K'_{\fraka,\frakc}) = \tfrac{1}{2}\pi.
\end{aligned}
\right.
\tag{43.}
\]

These relations, of which there are $(2n-1)n$, correspond to Legendre's well-known equation between the complete elliptic integrals of the first and second kinds. I published their proof in a paper in the school program (Braunsberg 1849), in which I also gave a few preliminary notes on the results I had reached in the theory of Abelian functions, announcing that I intended to present these results in a detailed work; a plan that has until now been frustrated by an illness which for several years took me away from work entirely.

With the help of these relations, we can now derive from equation (41.) the following two more general equations.

Let us again set
\[
\begin{aligned}
\omega_\fraka &= \frakm_1K_{\fraka,1} + \frakm_2K_{\fraka,2} + \cdots + \frakm_nK_{\fraka,n}\\
\omega'_\fraka &= \frakn_1K'_{\fraka,1} + \frakn_2K'_{\fraka,2} + \cdots + \frakn_nK'_{\fraka,n}
\end{aligned}
\]
and
\[
\left\{
\begin{aligned}
\varepsilon_\fraka &= \frakm_1J_{\fraka,1} + \frakm_2J_{\fraka,2} + \cdots + \frakm_nJ_{\fraka,n}\\
\varepsilon'_\fraka &= \frakn_1J'_{\fraka,1} + \frakn_2J'_{\fraka,2} + \cdots + \frakn_nJ'_{\fraka,n}
\end{aligned}
\right.
\tag{44.}
\]
(with $\frakm_1, \frakm_2, \ldots, \frakn_1, \frakn_2, \ldots$ understood to be arbitrary integers). Then we \Pg{148}have
\[
\left\{
\begin{aligned}
\operatorname{Al}(u_1+2\omega_1, \ldots) &= e^{-2\sum\limits_\fraka\varepsilon_\fraka(u_\fraka+\omega_\fraka)}.\operatorname{Al}(u_1, \ldots)\\
\operatorname{Al}(u_1+2\omega'_1i, \ldots) &= e^{-2\sum\limits_\fraka\varepsilon'_\fraka(u_\fraka+\omega'_\fraka i)i}.\operatorname{Al}(u_1, \ldots),
\end{aligned}
\right.
\tag{45.}
\]
and can use (17.) to get similar formulas for $\operatorname{Al}(u_1, \ldots)_\alpha$ as well.

I now introduce $n$ other variables $v_1, v_2, \ldots v_n$ in place of $u_1, u_2, \ldots u_n$ by means of the equations
\[
\left\{
\begin{aligned}
u_1 &= \frac{1}{\pi}(K_{1,1}v_1 + K_{1,2}v_2 + \cdots + K_{1,n}v_n)\\
u_2 &= \frac{1}{\pi}(K_{2,1}v_1 + K_{2,2}v_2 + \cdots + K_{2,n}v_n)\\
&\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\\
u_n &= \frac{1}{\pi}(K_{n,1}v_1 + K_{n,2}v_2 + \cdots + K_{n,n}v_n).
\end{aligned}
\right.
\tag{46.}
\]
Let the equations that follow from these be
\[
\left\{
\begin{aligned}
v_1 &= (G_{1,1}u_1 + G_{2,1}u_2 + \cdots + G_{n,1}u_n)\pi\\
v_2 &= (G_{1,2}u_1 + G_{2,2}u_2 + \cdots + G_{n,2}u_n)\pi\\
&\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\quad\,.\\
v_n &= (G_{1,n}u_1 + G_{2,n}u_2 + \cdots + G_{n,n}u_n)\pi.
\end{aligned}
\right.
\tag{47.}
\]
I then derive the following from equations (43.):
\begin{align*}
\sum_\frakc G_{\fraka,\frakc}J_{\fraka',\frakc} &= \sum_\frakc G_{\fraka',\frakc}J_{\fraka,\frakc}, \tag{48.} \\
\sum_\fraka G_{\fraka,\frakc}K'_{\fraka,\frakc'} &= \sum_\fraka G_{\fraka,\frakc'}K'_{\fraka,\frakc}. \tag{49.}
\end{align*}
If we therefore set
\[
\left\{
\begin{aligned}
\varepsilon_{\fraka,\frakc} &= \sum_{\frakc'}G_{\fraka,\frakc'}J_{\frakc,\frakc'},\\
\delta_{\fraka,\frakc} &= \sum_{\frakc'}G_{\frakc',\fraka}K'_{\frakc',\frakc}\,.\,\pi,\\
\sigma_{\fraka,\frakc} &= G_{\fraka,\frakc}\,.\,\pi,
\end{aligned}
\right.
\tag{50.}
\]
we have
\[
\varepsilon_{\fraka,\frakc} = \varepsilon_{\frakc,\fraka}, \qquad \delta_{\fraka,\frakc} = \delta_{\frakc,\fraka},
\tag{51.}
\]
and the relations above give
\[
\left\{
\begin{aligned}
J_{\fraka,\frakc} &= \sum_{\frakc'}\varepsilon_{\fraka,\frakc'}K_{\frakc',\frakc},\\
J'_{\fraka,\frakc} &= \tfrac{1}{2}\sigma_{\fraka,\frakc} + \sum_{\frakc'}\varepsilon_{\fraka,\frakc'}K'_{\frakc',\frakc},\\
K'_{\fraka,\frakc} &= \frac{1}{\pi}\sum_{\frakc'}K_{\fraka,\frakc'}\delta_{\frakc',\frakc}\Sic{30}.
\end{aligned}
\right.
\tag{52.}
\]
\Pg{149}If we now also form the homogeneous function of degree two in $u_1, u_2, \ldots$,
\[
E(u_1, u_2, \ldots) = \tfrac{1}{2}\sum_{\fraka,\frakc}\varepsilon_{\fraka,\frakc}u_\fraka u_\frakc,
\]
we can use the preceding equations to show that
\[
E(u_1+2\omega_1, \ldots) = E(u_1, \ldots) + 2\sum_\fraka\varepsilon_\fraka(u_\fraka+\omega_\fraka).
\tag{53.}
\]
It follows from this, by the first equation in (45.), that if we set
\[
g\,.\,e^{E(u_1, u_2, \ldots)}\operatorname{Al}(u_1, u_2, \ldots) = \operatorname{Jc}(v_1, v_2, \ldots),
\tag{54.}
\]
where $g$ denotes a constant, then
\[
\operatorname{Jc}(v_1+2\frakm_1\pi, v_2+2\frakm_2\pi, \ldots) = \operatorname{Jc}(v_1, v_2, \ldots).
\tag{55.}
\]

I call this function of $v_1, v_2, \ldots$ the Jacobi function, because Jacobi introduced it into analysis for $n=1$. The symbol $\operatorname{Jc}$ has been chosen to match the name.

On the other hand, if we set
\[
\delta_\fraka = \frakn_1\delta_{\fraka,1} + \frakn_2\delta_{\fraka,2} + \cdots + \frakn_n\delta_{\fraka,n},
\]
the second of the equations given above yields
\[
\operatorname{Jc}(v_1+2\delta_1i, v_2+2\delta_2i, \ldots) = e^{-\sum\limits_\fraka\frakn_\fraka(v_\fraka+\delta_\fraka i)i}\Sic{31}\operatorname{Jc}(v_1, v_2, \ldots).
\tag{56.}
\]

It can now be proved that every function that has the property stated in (55.) \so{and in addition}, like $\operatorname{Jc}(v_1, \ldots)$, \so{has the character of an integral function}, in the sense I explained above, can be represented by an infinite series that converges not only for real but also for all imaginary values of $v_1, v_2, \ldots$ and has the form
\[
\mathbf{S}\{A_{\frakn_1, \frakn_2, \ldots\frakn_n}e^{(\frakn_1v_1+\frakn_2v_2+\cdots+\frakn_nv_n)i}\}.
\]
In this formula $\frakn_1, \frakn_2, \ldots \frakn_n$ denote variable integers, each of which is to run through all values from $-\infty$ to $+\infty$ independently of the others. For the function $\operatorname{Jc}$, equation (56.) determines the coefficients, and we get
\[
\operatorname{Jc}(v_1, v_2, \ldots) = \mathbf{S}\{e^{[\frakn_1(v_1+\delta_1i)+\frakn_2(v_2+\delta_2i)+\cdots+\frakn_n(v_n+\delta_ni)]i}\},
\tag{57.}
\]
\Pg{150}or, equivalently,
\[
\operatorname{Jc}(v_1, v_2, \ldots) = \mathbf{S}\left\{e^{-\sum\limits_{\fraka,\frakc}\frakn_\fraka\frakn_\frakc\delta_{\fraka,\frakc}}\cos(\frakn_1v_1+\frakn_2v_2+\cdots+\frakn_nv_n)\right\}.
\tag{58.}
\]
Strictly speaking, the expression on the right would still have to be multiplied by an arbitrary constant; but we can leave this out, since the quantity $g$ is arbitrary. The coefficient $g$ in (54.) is fixed by requiring that for $u_1=0$, $u_2=0$, $\ldots$, $u_n=0$ we have $\operatorname{Al}(u_1, \ldots)=1$. This gives
\[
\begin{gathered}
\operatorname{Al}(u_1, u_2, \ldots) = e^{-E(u_1, u_2, \ldots)}\cdot\frac{\operatorname{Jc}(v_1, v_2, \ldots)}{\operatorname{Jc}(0, 0, \ldots)}\\
(v_\fraka = \sum_\frakc\sigma_{\frakc,\fraka}u_\frakc).
\end{gathered}
\tag{59.}
\]

From equations (35.) we also get the following expressions for the functions $\operatorname{Al}(u_1, u_2, \ldots)_\alpha$. Let
\[
\begin{aligned}
\overset{\alpha}{K}_\fraka = {}& \mu_1K_{\fraka,1} + \mu_2K_{\fraka,2} + \cdots + \mu_nK_{\fraka,n}\\
& -(\nu_1K'_{\fraka,1} + \nu_2K'_{\fraka,2} + \cdots + \nu_nK'_{\fraka,n})i,
\end{aligned}
\]
where each of the numbers $\mu_1, \mu_2, \ldots, \nu_1, \nu_2, \ldots$ is either $1$ or $0$ and is found from formulas (15.). If, in addition, we set
\[
\delta_\fraka = \nu_1\delta_{\fraka,1} + \nu_2\delta_{\fraka,2} + \cdots + \nu_n\delta_{\fraka,n},
\]
then
\[
e^{E(u_1, u_2, \ldots)}\operatorname{Al}(u_1, u_2, \ldots)_\alpha = e^{\frac{1}{2}\sum\limits_\fraka\nu_\fraka(v_\fraka-\mu_\fraka\pi+\frac{1}{2}\delta_\fraka i)i}\;\frac{\operatorname{Jc}(v_1-\mu_1\pi+\delta_1i, \ldots)}{\operatorname{Jc}(0, 0, \ldots)}.
\tag{60.}
\]

But we have, if we set $\mu_1\nu_1+\mu_2\nu_2+\cdots+\mu_n\nu_n = \lambda$ and

I. If \so{$\lambda$ is odd}:
\[
\begin{aligned}
&(-1)^{\frac{1}{2}(1-\lambda)}e^{\frac{1}{2}\sum\nu_\fraka(v_\fraka-\mu_\fraka\pi+\frac{1}{2}\delta_\fraka i)i}\operatorname{Jc}(v_1-\mu_1\pi+\delta_1i, \ldots)\\
&= \mathbf{S}\{(-1)^{\mu_1\frakn_1+\cdots+\mu_n\frakn_n}e^{-\sum\limits_{\fraka,\frakc}(\frakn_\fraka+\frac{1}{2}\nu_\fraka)(\frakn_\frakc+\frac{1}{2}\nu_\frakc)\delta_{\fraka,\frakc}}.\sin[(\frakn_1+\tfrac{1}{2}\nu_1)v_1+\cdots]\}.
\end{aligned}
\tag{61.}
\]

II. \so{If $\lambda$ is even}:
\[
\begin{aligned}
&(-1)^{\frac{1}{2}\lambda}e^{\frac{1}{2}\sum\nu_\fraka(v_\fraka-\mu_\fraka\pi+\frac{1}{2}\delta_\fraka i)i}\operatorname{Jc}(v_1-\mu_1\pi+\delta_1i, \ldots)\\
&= \mathbf{S}\{(-1)^{\mu_1\frakn_1+\cdots+\mu_n\frakn_n}e^{-\sum\limits_{\fraka,\frakc}(\frakn_\fraka+\frac{1}{2}\nu_\fraka)(\frakn_\frakc+\frac{1}{2}\nu_\frakc)\delta_{\fraka,\frakc}}.\cos[(\frakn_1+\tfrac{1}{2}\nu_1)v_1+\cdots]\}.
\end{aligned}
\tag{62.}
\]

If we further set
\[
\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta} = \frac{\operatorname{Al}(u_1, u_2, \ldots)_{\alpha,\beta}}{\operatorname{Al}(u_1, u_2, \ldots)},
\]
\Pg{151}the expression on the right in equation (60.) gives the value of
\[
e^{E(u_1, \ldots)}\operatorname{Al}(u_1, \ldots)_{\alpha,\beta},
\]
when we substitute for each of the numbers $\mu_1, \nu_1, \mu_2, \nu_2$ and so on the \so{sum} of the two values it takes for $\alpha$ and for $\beta$.

If we go back from $v_1, v_2, \ldots$ to $u_1, u_2, \ldots$, we find the following remarkable expressions as well.

Let
\[
\overset{\alpha}{K}_\fraka = \overset{\alpha}{\omega}_\fraka - i\overset{\alpha}{\omega'_\fraka},
\]
so that
\[
\begin{gathered}
\overset{0}{\omega}_\fraka = \overset{1}{\omega}_\fraka, \quad \overset{2}{\omega}_\fraka = \overset{3}{\omega}_\fraka, \quad \ldots, \quad \overset{\mathclap{2n-2}}{\omega}_\fraka = \overset{\mathclap{2n-1}}{\omega}_\fraka, \quad \overset{2n}{\omega}_\fraka = 0,\\
\overset{0}{\omega'_\fraka} = 0, \quad \overset{1}{\omega'_\fraka} = \overset{2}{\omega'_\fraka}, \quad \overset{3}{\omega'_\fraka} = \overset{4}{\omega'_\fraka}, \quad \ldots, \quad \overset{2n-1}{\omega'_\fraka} = \overset{2n}{\omega'_\fraka},\\
\begin{aligned}
\overset{\mathclap{2\frakc-1}}{\omega}_\fraka &= K_{\fraka,\frakc} + K_{\fraka,\frakc+1} + \cdots + K_{\fraka,n}\\
\overset{2\frakc}{\omega'_\fraka} &= K'_{\fraka,\frakc}.
\end{aligned}
\end{gathered}
\]
If we further set
\[
\begin{aligned}
\sigma_\fraka &= \frakn_1\sigma_{\fraka,1} + \frakn_2\sigma_{\fraka,2} + \cdots + \frakn_n\sigma_{\fraka,n},\\
\omega'_\fraka &= \frakn_1K'_{\fraka,1} + \frakn_2K'_{\fraka,2} + \cdots + \frakn_nK'_{\fraka,n},
\end{aligned}
\]
then
\[
\operatorname{al}(u_1, u_2, \ldots)_\alpha = \frac{\mathbf{S}\{e^{-\sum\limits_\fraka(\sigma_\fraka+\frac{1}{2}\overset{\alpha}{\sigma}_\fraka)(\omega'_\fraka+\frac{1}{2}\overset{\alpha}{\omega'_\fraka})}.\cos[\sum(\sigma_\fraka+\tfrac{1}{2}\overset{\alpha}{\sigma}_\fraka)(u_\fraka-\overset{\alpha}{\omega}_\fraka)]\}}{\mathbf{S}\{e^{-\sum\limits_\fraka\sigma_\fraka\omega'_\fraka}.\cos\sum\sigma_\fraka u_\fraka\}}\;.
\]

The symbol $\mathbf{S}$ again refers to the numbers $\frakn_1, \frakn_2, \ldots$ in the expressions $\sigma_\fraka$, $\omega'_\fraka$; $\overset{\alpha}{\sigma}_\fraka$, on the other hand, denotes the value of $\sigma_\fraka$ that we get by taking the values of $\frakn_1, \frakn_2, \ldots$ that make $\omega'_\fraka$ equal to $\overset{\alpha}{\omega'_\fraka}$. And if in the preceding expression we replace $\overset{\alpha}{\sigma}_\fraka$, $\overset{\alpha}{\omega}_\fraka$, $\overset{\alpha}{\omega'_\fraka}$ by the sums
\[
\overset{\alpha}{\sigma}_\fraka + \overset{\beta}{\sigma}_\fraka, \quad \overset{\alpha}{\omega}_\fraka + \overset{\beta}{\omega}_\fraka, \quad \overset{\alpha}{\omega'_\fraka} + \overset{\beta}{\omega'_\fraka},
\]
it represents the function $\operatorname{al}(u_1, u_2, \ldots)_{\alpha,\beta}$.

There are countless other representations of the Abelian functions like those given here. In particular, as with the elliptic functions, there is another form of representation in which the \so{\Example{11}circular} functions sin, cos are replaced by the corresponding \so{hyperbolic} \Pg{152}functions. I have also gone on in my paper to show how any expression formed from Abelian functions by rational operations can be represented as the quotient of two series of very similar form, and have thus at the same time prepared the way for the \so{transformation of Abelian functions}.

\so{Westernkotten Saltworks} in Westphalia, September 11, 1853.

{\small Note by the editor of the Journal für reine und angewandte Mathematik: The final results given above also appear in an occasional publication by the author dated as early as July 17, 1849.}

\HEAD{Note.}
{\small *) This passage (from the beginning of \Go{\Here-s-b3}{§~3} onward) should have been worded more precisely. Cf. the paper “Einige auf die Theorie der analytischen Functionen mehrerer Veränderlichen sich beziehende Sätze” (intended for a subsequent volume), where in § 5 a general theorem is established from which it follows that what is asserted here is correct.}

\setcounter{footnote}{0}\PaperStart{3}{Introduction}
\TitleOfPrint{\Pg{285}Theory of Abelian Functions.}{(By Dr.\ C.~Weierstrass.)}
\HEAD{Introduction.}
\Auth{Abel}'s theorem on \Example{25}hyperelliptic integrals forms the basis for the theory of a new class of analytic functions, which may therefore aptly be called \Defn{Abelian functions} and defined as follows.

Let
\[
\MF{R}(x) = \MF{A}_0(x-a_1)(x-a_2)\dotsm(x-a_{2\varrho+1})
\]
denote an integral function of the $(2\varrho+1)$th degree in~$x$. We assume that no two of the \Example{23}quantities
\[
a_1,\quad a_2,\quad \dots,\quad a_{2\varrho+1}
\]
are equal, but that they may otherwise have arbitrary values (real or imaginary). Let $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$ be $\varrho$~unrestrictedly variable quantities, and let the following differential equations be given between them and as many quantities $x_1$, $x_2$, $\dots,~x_\varrho$ that depend on them, with the notation
\[
\MF{P}(x) \quad\text{the product}\quad (x-a_1)(x-a_2)\dotsm(x-a_\varrho):
\]
\begin{align*}
d\MF{u}_1
&=  \frac{1}{2}\frac{\MF{P}(x_1)}{x_1 - a_1} \centerdot \frac{dx_1}{\sqrt{\MF{R}(x_1)}}
  + \frac{1}{2}\frac{\MF{P}(x_2)}{x_2 - a_1} \centerdot \frac{dx_2}{\sqrt{\MF{R}(x_2)}}
  + \dots
  + \frac{1}{2}\frac{\MF{P}(x_\varrho)}{x_\varrho - a_1}
      \centerdot \frac{dx_\varrho}{\sqrtRx}, \\
d\MF{u}_2
&=  \frac{1}{2}\frac{\MF{P}(x_1)}{x_1 - a_2} \centerdot \frac{dx_1}{\sqrt{\MF{R}(x_1)}}
  + \frac{1}{2}\frac{\MF{P}(x_2)}{x_2 - a_2} \centerdot \frac{dx_2}{\sqrt{\MF{R}(x_2)}}
  + \dots
  + \frac{1}{2}\frac{\MF{P}(x_\varrho)}{x_\varrho - a_2}
      \centerdot \frac{dx_\varrho}{\sqrtRx}, \\
\multispan{2}{\dotfill} \\
d\MF{u}_\varrho
&=  \frac{1}{2}\frac{\MF{P}(x_1)}{x_1 - a_\varrho} \centerdot \frac{dx_1}{\sqrt{\MF{R}(x_1)}}
  + \frac{1}{2}\frac{\MF{P}(x_2)}{x_2 - a_\varrho} \centerdot \frac{dx_2}{\sqrt{\MF{R}(x_2)}}
  +\dots
  + \frac{1}{2}\frac{\MF{P}(x_\varrho)}{x_\varrho - a_\varrho}
      \centerdot\frac{dx_\varrho}{\sqrtRx};\Sic{32}\footnotemark,
\end{align*}
\footnotetext{These differential equations can be given a number of different forms; the one chosen here simplifies the calculation to no small extent, without any loss of generality, as will be shown later.}\ignorespaces \Pg{286} with the stipulation that $x_1$, $x_2$, $\dots,~x_{\varrho}$ take the values $a_1$, $a_2$, $\dots,~a_{\varrho}$ when $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$ all vanish.

Then $x_1$, $x_2$, $\dots,~x_{\varrho}$ can be viewed as the roots of an equation of the form
\[
x^\varrho + \MF{P}_1 x^{\varrho-1} + \MF{P}_2 x^{\varrho-2} + \dots + \MF{P}_{\varrho} = 0,
\]
where $\MF{P}_1$, $\MF{P}_2$, $\dots,~\MF{P}_{\varrho}$ denote single-valued analytic functions of $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$; a second integral function in~$x$ of degree $(\varrho-1)$,
\[
\MF{Q}_1 x^{\varrho-1} + \MF{Q}_2 x^{\varrho-2} + \dots + \MF{Q}_{\varrho}\,,
\]
whose coefficients are functions of the same kind of $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$, gives, when we set $x=x_1$, $x_2$, $\dots,~x_{\varrho}$, the corresponding values of
\[
\sqrt{\MF{R}(x_1)},\quad \sqrt{\MF{R}(x_2)},\quad \dots,\quad \sqrtRx.\footnotemark
\]
\footnotetext{\Auth{Jacobi} had already stated the first part of this theorem and thus made clear the true analytic character of the quantities $x_1$, $x_2$, $\dots,~x_{\varrho}$.}\ignorespaces 

It follows that any expression formed rationally and symmetrically from
\[
x_1, x_2, \dots, x_\varrho \quad\text{and}\quad
\sqrt{\MF{R}(x_1)}, \sqrt{\MF{R}(x_2)}, \dots, \sqrtRx
\]
can be viewed as a single-valued function of $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$. In particular, however, the product
\[
(a_\frakr - x_1) (a_\frakr - x_2) \dotsm (a_\frakr - x_{\varrho}),
\]
where $\frakr$ denotes one of the numbers $1$, $2$, $\dots,~2\varrho + 1$, turns out to be the \Defn{square} of such a function. Accordingly, if we set
\[
\varphi(x) = (x - x_1) (x - x_2) \dotsm (x - x_{\varrho}),
\]
take $h_1$, $h_2$, $\dots,~h_{2\varrho+1}$ to be constants, and consider the quantities
\[
\sqrt{h_1 \varphi(a_1)},\quad
\sqrt{h_2 \varphi(a_2)},\quad
\dots,\quad
\sqrt{\vphantom{h_2\varphi}\smash[b]{h_{2\varrho+1} \varphi(a_{2\varrho+1})}}
\]
as functions of $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_{\varrho}$, not only can we readily form from them the coefficients of the equation whose roots are $x_1$, $x_2$, $\dots,~x_{\varrho}$, but, like the \Defn{elliptic} $ \sin\am\MF{u}$, $\cos\am\MF{u}$, $\Delta\am\MF{u}$, to which they reduce for $\varrho = 1$ and to which they are altogether analogous, they stand out for so many remarkable and fruitful properties that we are justified in giving the name ``\Defn{Abelian functions}'' especially to them and a number of other functions connected with them, and are led to make them our main object of study.

\Pg{287} The next task that presents itself, then, is to represent explicitly the quantities defined above and to develop their principal properties. It is then also necessary to express the integral
\[
\int\Biggl\{
    \frac{\MF{F}(x_1)\, dx_1}{\sqrt{\MF{R}(x_1)}}
  + \frac{\MF{F}(x_2)\, dx_2}{\sqrt{\MF{R}(x_2)}}
  + \dots
  + \frac{\MF{F}(x_\varrho)\, dx_\varrho}{\sqrtRx}
  \Biggr\},
\]
where $\MF{F}(x)$ denotes an arbitrary rational function of $x$, as a function of $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$. Both problems are solved completely in the present memoir, some of whose results I have already made known in two earlier, shorter papers\footnote{The \textit{Braunsberg} Gymnasium's program for 1849 and \textit{Crelle}'s Journal, vol.~47.}, and this by a path altogether different from the one taken by \Auth{Göpel} and \Auth{Rosenhain} for the \Auth{Abel}ian functions of \textit{two} arguments. These mathematicians, in fact, start from infinite series, which they derive, by a generalization that shows deep analytic insight, from those by which \Auth{Jacobi} taught us to express the elliptic functions, and then show how to form the coefficients of a quadratic equation from these series, which contain two variable quantities $\MF{u}_1$, $\MF{u}_2$, in such a way that two differential equations of the form set out above hold between its roots and $\MF{u}_1$, $\MF{u}_2$. My aim, by contrast, was from the beginning to find a method that, starting directly from these differential equations, would lead for every value of $\varrho$, by a simple path that excludes all arbitrariness, to a representation of the quantities $x_1$, $x_2$, $\dots,~x_\varrho$ as functions of $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$ in a form that remains valid for all values of the latter. By developing further a procedure that I had already used successfully to expand the elliptic functions directly, without assuming the multiplication and transformation formulas, I succeeded in achieving in full the goal I had set myself; the final result of my investigations, then, was that all the \Auth{Abel}ian functions of a given order can be reduced to a single transcendent expressible in a simple form. Thus the same has been achieved for them as \Auth{Jacobi} achieved for the elliptic functions, an accomplishment that \Auth{Lejeune Dirichlet}, in his memorial address for the great mathematician, rightly calls one of \Auth{Jacobi}'s most important achievements.

\Pg{288} The present work came into being under outward hindrances of many kinds, which allowed me to give myself to it only from time to time, and often after a long interruption. No doubt traces of this will be found in not a few places. Nevertheless I hope that those versed in the subject will not altogether withhold their approval, even from the work in the form in which I now submit it to their judgment, and will receive with satisfaction at least \textit{one} of its results, namely the fact that the elliptic and the \Auth{Abel}ian functions can be treated by a method that remains the same for all orders and is at the same time direct; and I do not hesitate to confess that I set some value on \textit{this} result of my work, and regard it as one not without importance for science.

\setcounter{footnote}{0}\PaperStart{4}{Chapter one. Definition of the Abelian functions; determination of their analytic form.}
\PartTitle{Chapter one.}{Definition of the Abelian functions; determination of their analytic form.}
\Sect{1}{§~1}{}{§ 1 [Notation; power series for small values of the arguments]}

I begin by determining the form in which the connection between the quantities $x_1$, $x_2$, $\dots,~x_\varrho$ and $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$ can be represented. First, however, to avoid repetition, let the following conventions be established here once and for all for certain notations that I will retain unchanged throughout the memoir.

The first letters of the German alphabet, $\fraka$, $\frakb$, $\frakc~\dots$, unless expressly specified otherwise, are to denote only numbers from the sequence
\[
1,\quad 2,\quad \dots,\quad \varrho,
\]
with each letter, wherever it occurs in a formula, able to take all the values in this sequence independently of any other such letters in the formula. An expression containing one or more of these letters thus represents $\varrho$, or~$\varrho^2$, or~$\varrho^3$ values, and so on, according as it contains~$1$, or~$2$, or~$3$ of them, and so on. The sum of all these values is then to be denoted by placing before the expression \Pg{289} a $\sum$, generally without explicitly indicating the letters to which it applies; such an indication is required only when other German letters occur besides those to be summed over. Thus, for example, we have
\begin{align*}
  \tsum \MF{F}(\fraka)
  &= \tsum\limits_{\fraka=1}^{\fraka=\varrho} \MF{F}(\fraka) \\
  \tsum \MF{F}(\fraka, \frakb)
  &= \tsum\limits_{\fraka=1}^{\fraka=\varrho}
     \tsum\limits_{\frakb=1}^{\frakb=\varrho} \MF{F}(\fraka, \frakb).
  \intertext{On the other hand, let}
  \tsum\limits_{\fraka} \MF{F}(\fraka, \frakb)
  &= \tsum\limits_{\fraka=1}^{\fraka=\varrho} \MF{F}(\fraka, \frakb) \\
  \tsum\limits_{\fraka, \frakb} \MF{F}(\fraka, \frakb, \frakc)
  &= \tsum\limits_{\fraka=1}^{\fraka=\varrho}
     \tsum\limits_{\frakb=1}^{\frakb=\varrho} \MF{F}(\fraka, \frakb, \frakc);
\end{align*}
and so on.

If, in a particular case of such a summation, a letter must not take some particular one of the specified values, this is to be indicated by appending a ($'$) above the $ \sum $ and at the same time giving the value to be excluded beside the summation formula; thus, for example, the meaning of the formula
\[
  {\sum_\fraka}' \biggl(\frac{1}{a_\fraka - a_\frakb} \biggr)\;,
  \quad (\fraka \gtrless \frakb)
\]
is clear.

Finally, I should add that an equation containing one or two or more of the German letters in question represents a system of $\varrho$ or $\varrho^2$ equations, and so on; thus, for example, the differential equations set out in the introduction are all contained in the following equation:
\[
\tag{1.}
d\MF{u}_\frakb = \sum_\fraka
\frac{1}{2}\, \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\frakb}
      \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}.
\]

With that said, we will first show that $x_1$, $x_2$, $\dots,~x_\varrho $ can, for sufficiently small values of $\MF{u}_1$, $\MF{u}_2$, $\dots,~\MF{u}_\varrho$, be expanded in convergent series in positive integral powers of these quantities.

If the difference $x - a_\frakr$, where $\frakr$ is to denote any one of the numbers $1$,~$2$, $\dots,~2\varrho+1$, is smaller in absolute value\footnote {By the absolute magnitude or value of a complex (imaginary) quantity I mean here its analytic modulus, as it is otherwise called. The fact that the word \textit{modulus} is used in such different senses, and in particular already has a settled meaning in the theory of elliptic and \Auth{Abel}ian functions, may excuse the introduction of the proposed term.} than the \Pg{290} difference between $ a_\frakr$ and any other of the quantities $a_1$, $a_2$, $\dots,~a_{2\varrho+1}$ (which we may express by saying ``$x$ is in the neighborhood of $a_\frakr$''), then we can represent
\begin{gather*}
  \frac{1}{\sqrt{\MF{R}(x)}}
    \quad \text{by a convergent series of the form} \\
  \frac{1}{\sqrt{\MF{R}'(a_\frakr)(x - a_\frakr)}}
    \centerdot \Bigl\{1 + (\frakr)_1\, (x - a_\frakr)
                   + (\frakr)_2\, (x - a_\frakr)^2 + \dotsb \Bigr\},
\end{gather*}
where $\MF{R}'(x) = \smfrac{\partial \MF{R}(x)}{\partial x}$, and $(\frakr)_1$, $(\frakr)_2$, and so on, are expressions formed rationally from $a_\frakr$ and the coefficients of $\MF{R}(x)$.

If we therefore assume that $x_1$ is in the neighborhood of $a_1$, $x_2$ in the neighborhood of $a_2$, and so on, denote
\[
\frac{\MF{R}(x)}{\MF{P}(x)}
  = \MF{A}_0(x - a_{\varrho+1}) \dotsm (x - a_{2\varrho+1})
    \quad\text{by}\quad \MF{Q}(x),\qquad
    \dfrac{\partial \MF{P}(x)}{\partial x} \quad\text{by}\quad\MF{P}'(x),
\]
and set
\[
\tag{2.}
\sqrt{\biggl(\frac{\MF{P}'(a_\fraka)}{\MF{Q}(a_\fraka)} (x_\fraka - a_\fraka)\biggr)}
= s_\fraka\,,
\]
then we have
\[
\frac{1}{2}\, \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\frakb}
  \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
  = \Bigl((\fraka, \frakb)_0
        + (\fraka, \frakb)_1\, s_\fraka^2
        + (\fraka, \frakb)_2\, s_\fraka^4 + \dotsb \Bigr)\, ds_\fraka\,,
\]
where $(\fraka, \frakb)_0$, $(\fraka, \frakb)_1$, and so on, denote rational expressions formed from $a_\fraka$, $a_\frakb$ and the coefficients of $\MF{P}(x)$, $\MF{Q}(x)$, and in particular
\[
(\fraka, \fraka)_0 = 1, \quad
(\fraka, \frakb)_0 = 0, \quad\text{when $\fraka \gtrless \frakb$}.
\]
The equations (1) then give, upon integration,
\[
\tag{3.}
\left\{
\begin{aligned}
\MF{u}_1 &= s_1 + \Underset{\frakn = 1 \dotsc \infty}
  {\mathbf{S}\, \Biggl\{ \sum \frac{(\fraka, 1)_\frakn}{2\frakn+1}\,
    s_\fraka^{2\frakn+1} \Biggr\}}, \\[1ex]
\MF{u}_2 &= s_2 + \Underset{\frakn = 1 \dotsc \infty}
  {\mathbf{S}\, \Biggl\{ \sum \frac{(\fraka, 2)_\frakn}{2\frakn+1}\,
    s_\fraka^{2\frakn+1} \Biggr\}}, \\[1ex]
\multispan{2}{\dotfill} \\[1ex]
\MF{u}_\varrho
&= s_\varrho + \Underset{\frakn = 1 \dotsc \infty}
  {\mathbf{S}\, \Biggl\{ \sum \frac{(\fraka, \varrho)_\frakn}{2\frakn+1}\,
    s_\fraka^{2\frakn+1} \Biggr\}}.
\end{aligned}
\right.
\]
\Example{37}Inverting these series gives the following ones, in which $(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\frakn$ is to denote a homogeneous integral function of degree $\frakn$ in $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$: \Pg{291}
\[
\tag{4.}
\left\{
\begin{aligned}
  s_1 &= \sqrt{\biggl(\frac{{\MF{P}}'(a_1)}{\MF{Q}(a_1)} (x_1-a_1)\biggl)}
       = \MF{u}_1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_3
                  + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_5 + \dotsb, \\[1ex]
  s_2 &= \sqrt{\biggl(\frac{\MF{P}'(a_2)}{\MF{Q}(a_2)} (x_2-a_2)\biggl)}
       = \MF{u}_2 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_3
                  + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_5 + \dotsb, \\[1ex]
\multispan{2}{\dotfill} \\[1ex]
  s_\varrho
  &= \sqrt{\biggl(\frac{\MF{P}'(a_\varrho)}{\MF{Q}(a_\varrho)} (x_\varrho-a_\varrho)\biggl)}
       = \MF{u}_\varrho + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_3
                        + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_5 + \dotsb.
\end{aligned}
\right.
\]
Further, since we can expand
\begin{gather*}
  \frac{\MF{P}(x_\fraka)}{\sqrt{\MF{R}(x_\fraka)}}
    \quad\text{in a series of the form} \\
  s_\fraka + (\fraka)_1\, s_\fraka^3 + (\fraka)_2\, s_\fraka^5 + \cdots,
\end{gather*}
we have
\[
\tag{5.}
\Underset{ (\fraka=1, 2, \dotsc, \varrho) }
         { \frac{\MF{P}(x_\fraka)}{\sqrt{\MF{R}(x_\fraka)}}
         = \frac{\sqrt{\MF{R}(x_\fraka)}}{\MF{Q}(x_\fraka)}
         = \MF{u}_\fraka + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_3
                    + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_5 + \dotsb
}\;.
\]
The preceding series cannot converge for all values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, but only for those that satisfy certain conditions. For the present purpose, however, there is no need to find these conditions; it is enough to assume that the series~(3–5) all converge for \textit{some} values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, whose absolute values we may denote by $\MF{U}_1$, $\MF{U}_2$, $\dotsc,~\MF{U}_\varrho$—an assumption justified by a general theorem on the series expansions of functions that satisfy algebraic differential equations\footnote{Cf.\ my paper on analytic factorials in \textit{Crelle}'s Journal, vol.~51, p.~43. }. Then they also converge unconditionally as soon as we allow only values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ smaller in absolute value than the corresponding \Example{21}bounds $\MF{U}_1$, $\MF{U}_2$, $\dotsc,~\MF{U}_\varrho$, and under this assumption they give
\[
  x_1,\ x_2,\ \dotsc,\ x_\varrho,\quad
  \sqrt{\MF{R}(x_1)}, \sqrt{\MF{R}(x_2)}, \dotsc, \sqrtRx
\]
as completely determined single-valued functions of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$. But if we can calculate these quantities for all values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ within the stated bounds, \Auth{Abel's theorem} makes it possible to do so for \textit{arbitrarily large} values of these variables as well.

\Sect{2}{§~2}{}{§ 2 [Extension to arbitrary values of the arguments by Abel's theorem]}

To show this, take in place of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho\,(2\mu)$ sets of $\varrho$ such variable quantities each, \Pg{292}
\[
\tag{1.}
\left\{\begin{alignedat}{4}
&\MF{u}'_1,          && \MF{u}'_2,          && \dotsc,      && \MF{u}'_\varrho,  \\
&\MF{u}''_1,         && \MF{u}''_2,         && \dotsc,      && \MF{u}''_\varrho, \\
\multispan{8}{\dotfill\quad}\\[1ex]
&\MF{u}^{(2\mu)}_1,\ && \MF{u}^{(2\mu)}_2,\ && \dotsc,\quad && \MF{u}^{(2\mu)}_\varrho,
\end{alignedat}\right.
\]
subject to no restriction other than that
\[
\MF{u}'_\fraka,\ \MF{u}''_\fraka,\ \dotsc,\ \MF{u}^{(2\mu)}_\fraka
\]
are all assumed to be smaller in absolute value than $\MF{U}_\fraka$. Further, if $\frakm$ denotes one of the numbers $1$, $2$, $\dotsc,~2\mu$, let us write
\[
\begin{array}{cccc}
s^{(\frakm)}_1, & s^{(\frakm)}_2, & \dotsc, & s^{(\frakm)}_\varrho, \\[1ex]
x^{(\frakm)}_1, & x^{(\frakm)}_2, & \dotsc, & x^{(\frakm)}_\varrho, \\[1ex]
\sqrt{ \MF{R}(x^{(\frakm)}_1)},\  &
\sqrt{ \MF{R}(x^{(\frakm)}_2)},\  & \dotsc, &
\sqrt{ \MF{R}(x^{(\frakm)}_\varrho) }
\end{array}
\]
for the quantities we get for
\[
\begin{array}{cccc}
s_1, & s_2, & \dotsc, & s_\varrho, \\[1ex]
x_1, & x_2, & \dotsc, & x_\varrho, \\[1ex]
\sqrt{\vphantom{\big|}\MF{R}(x_1)}, &
\sqrt{\vphantom{\big|}\MF{R}(x_2)}, & \dotsc, &
\vphantom{\big|}\sqrtRx
\end{array}
\]
from the series $(4, 5)$ of the preceding § when we put $\MF{u}^{(\frakm)}_1$, $\MF{u}^{(\frakm)}_2$, $\dotsc,~\MF{u}^{(\frakm)}_\varrho$ in place of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$. Next we must determine two integral functions $\MF{M}(x)$, $\MF{N}(x)$ of the form
\[
\tag{2.}
\left\{\begin{alignedat}{4}
  \MF{M}(x) &= x^{\mu\varrho} +{} && \MF{M}_1 x^{\mu\varrho-1} && {}+ \dots +{} & \MF{M}_{\mu\varrho}, \\
  \MF{N}(x) &=                    && \MF{N}_1 x^{\mu\varrho-1} && {}+ \dots +{} & \MF{N}_{\mu\varrho}, \\
\end{alignedat}\right.
\]
by means of the following $(2\mu\varrho)$ equations:
\[
\tag{3.}
\left\{\Underset{ (\fraka = 1, 2, \dotsc, \varrho) }{
\begin{alignedat}{4}
  & \MF{M}(x'_\fraka)  & \frac{\sqrt{\MF{R}(x'_\fraka) }}{\MF{Q}(x'_\fraka) } +{} & \MF{N}(x'_\fraka) && = 0,
\\[1ex]
  & \MF{M}(x''_\fraka) & \frac{\sqrt{\MF{R}(x''_\fraka)}}{\MF{Q}(x''_\fraka)} +{} & \MF{N}(x''_\fraka) && = 0,
\\[1ex]
\multispan{6}{\dotfill}
\\[1ex]
  & \MF{M}(x^{(2\mu)}_\fraka)
& \frac{\sqrt{ \MF{R}(x^{(2\mu)}_\fraka) }}
       {       \MF{Q}(x^{(2\mu)}_\fraka)  } +{} & \MF{N}(x^{(2\mu)}_\fraka) && = 0,
\end{alignedat}}\right..
\]
The integral function of degree $(2\mu\varrho + \varrho)$,
\[
\MF{P}(x)\, \MF{M}^2(x) - \MF{Q}(x)\, \MF{N}^2(x),
\]
then vanishes for $x=x'_1$, $\dotsc,~x'_\varrho$, $x''_1$, $\dotsc,~x''_\varrho$, $\dotsc,~x^{(2\mu)}_1$, $\dotsc,~x^{(2\mu)}_\varrho$ and is therefore \Pg{293} divisible by the product
\[
  (x-x'_1)         \dotsm (x-x'_\varrho)
  (x-x''_1)        \dotsm (x-x''_\varrho) \dotsm
  (x-x^{(2\mu)}_1) \dotsm (x-x^{(2\mu)}_\varrho),
\]
which we may denote by $\mathit{\Pi}(x)$. Thus we can set
\[
\tag{4.}
\MF{P}(x)\, \MF{M}^2(x) - \MF{Q}(x)\, \MF{N}^2(x) = \mathit{\Pi}(x)\,\varphi(x),
\]
where $\varphi(x)$ denotes an integral function of the form
\[
x^\varrho + \MF{P}_1 x^{\varrho-1} + \MF{P}_2 x^{\varrho-2} + \dotsb + \MF{P}_\varrho,
\]
in which $\MF{P}_1$, $\MF{P}_2$, $\dotsc,~\MF{P}_\varrho$ are formed rationally from
\[
\tag{5.}
\left\{
\begin{alignedat}{4}
\vphantom{\sqrt{\MF{R}(x'_\varrho)}}
& x'_1,  && x'_2,  && \dotsc,  && x'_\varrho,\\
\vphantom{\sqrt{\MF{R}(x''_\varrho)}}
& x''_1,  && x''_2,  && \dotsc,  && x''_\varrho,\\
\multispan{8}{\strut\dotfill\ }\\[.5ex]
\vphantom{\sqrt{\MF{R}(x^{(2\mu)}_\varrho)}}
& x^{(2\mu)}_1,\ && x^{(2\mu)}_2,\ && \dotsc,\ && x^{(2\mu)}_\varrho,
\end{alignedat}\right.
\quad\text{and}\quad
\begin{alignedat}{4}
& \sqrt{\MF{R}(x'_1)},  && \sqrt{\MF{R}(x'_2)},  &&\dotsc,  && \sqrt{\MF{R}(x'_\varrho)},\\
& \sqrt{\MF{R}(x''_1)},  && \sqrt{\MF{R}(x''_2)}, &&\dotsc, && \sqrt{\MF{R}(x''_\varrho)},\\
\multispan{8}{\strut\dotfill\ }\\[.5ex]
&\sqrt{\MF{R}(x^{(2\mu)}_1)},\ && \sqrt{\MF{R}(x^{(2\mu)}_2)},\ &&\dotsc,\ && \sqrt{\MF{R}(x^{(2\mu)}_\varrho)},
\end{alignedat}
\]
and so can also be viewed as single-valued functions of the quantities (1). If we now denote by $x_1$, $x_2$, $\dotsc,~x_\varrho$ the $\varrho$ roots of the equation
\[
\varphi(x) = 0,
\]
then by \Auth{Abel's theorem} the $\varrho$ equations that follow from
\[
\tag{6.}
\sum_\fraka \frac{1}{2} \Biggl\{
  \dfrac{\MF{P}(x'_\fraka)}{x'_\fraka - a_\frakb} \centerdot
  \dfrac{dx'_\fraka}{\sqrt{\MF{R}(x'_\fraka)}} +
  \dfrac{\MF{P}(x''_\fraka)}{x''_\fraka-a_\frakb} \centerdot
  \dfrac{dx''_\fraka}{\sqrt{\MF{R}(x''_\fraka)}} + \dotsb \Biggr\}
= \sum_\fraka \frac{1}{2}\,
  \dfrac{\MF{P}(x_\fraka)}{x_\fraka - a_\frakb} \centerdot
  \dfrac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
\]
on setting $\frakb = 1$, 2, $\dotsc,~\varrho$ hold provided we assign the \Example{42}radical $\sqrt{\MF{R}(x_\fraka)}$ the value determined by the equation
\[
  \sqrt{\MF{R}(x_\fraka)}
= \frac{\MF{P}(x_\fraka)\, \MF{M}(x_\fraka)}{\MF{N}(x_\fraka)}
= \frac{\MF{Q}(x_\fraka)\, \MF{N}(x_\fraka)}{\MF{M}(x_\fraka)}.\footnotemark
\tag{7.}
\]
But we have \footnotetext{For the proof of this theorem I refer to \Auth{Abel's} paper: Remarques sur quelques propriétés etc. in \textit{Crelle}'s Journal, vol.~3, p.~313, and {\OE}uvres complètes, vol.~I, 288. I will give a proof of the theorem later, based on quite different principles.}
\[
{\sum\limits_\fraka} \frac{1}{2}\,
  \frac{\MF{P}(x'_\fraka)}{x'_\fraka - a_\frakb} \centerdot
  \frac{dx'_\fraka}{\sqrt{\MF{R}(x'_\fraka)}}
= d\MF{u}'_\frakb,
\quad
{\sum\limits_\fraka} \frac{1}{2}\,
  \frac{\MF{P}(x''_\fraka)}{x''_\fraka-a_\frakb} \centerdot
  \frac{dx''_\fraka}{\sqrt{\MF{R}(x''_\fraka)}}
= d\MF{u}''_\frakb,~\text{etc.}
\]
\Pg{294} Hence
\[
\tag{8.}
\Underset{(\frakb = 1,  2, \dotsc, \varrho)}{
  d\MF{u}'_\frakb + d\MF{u}''_\frakb + \dotsb + d\MF{u}^{(2\mu)}_\frakb
= {\sum\limits_\fraka} \frac{1}{2}\,
        \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\frakb}
  \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}.
}.
\]
But before drawing any further conclusions from these equations, we must look more closely at how the coefficients of $\MF{M}(x)$, $\MF{N}(x)$, $\varphi(x)$ are formed from the quantities~(5) or (1).

\Sect{3}{§~3}{}{§ 3 [The form of the coefficients of M(x), N(x) and (x)]}

If $x$ is taken in the neighborhood of $a_{\fraka}$ and we set
\[
\tag{1.}
  \sqrt{
    \biggl(\frac{\MF{P}'(a_{\fraka})}{\MF{Q}(a_{\fraka})}
    (x - a_{\fraka} )\biggr)} = s, \qquad
  x = a_{\fraka} + \frac{\MF{Q}(a_{\fraka})}{\MF{P}'(a_{\fraka})}\, s^2,
\]
we can expand
\[
  \frac{ \sqrt{\MF{R}(x)}}{\MF{Q}(x)} \quad \text{or}\quad
  \frac{\MF{P}(x)}{\sqrt{\MF{R}(x)}}
\]
in a convergent series
\[
\tag{2.}
  s + (\fraka)_1\, s^3 + (\fraka)_2\, s^5 + \cdots,
\]
which we may denote by $\MF{R}_{\fraka}(s)$. Likewise, let us denote the functions of $s$ into which $\MF{M}(x)$, $\MF{N}(x)$, $\MF{P}(x)$, $\MF{Q}(x)$ pass under the substitution
\[
  x = a_{\fraka}
    + \frac{\MF{Q}(a_{ \fraka})}{\MF{P}' (a_{ \fraka})}\, s^2
\]
by $\MF{M}_{\fraka}(s)$, $\MF{N}_{\fraka}(s)$, $\MF{P}_{\fraka}(s)$, $\MF{Q}_{\fraka}(s)$. Further, let us set
\[
\tag{3.}
\left\{\begin{aligned}
(s - s'_{\fraka}) (s - s''_{\fraka}) \dotsm (s - s^{(2 \mu)}_{\fraka})
&=  \pi_{\fraka}(s), \\
\MF{M}_{\fraka}(s)\, \MF{R}_{\fraka}(s) + \MF{N}_{\fraka}(s)
&= f_{\fraka}(s).
\end{aligned}\right.
\]
Then $f_{\fraka}(s)$ too can be expanded in a convergent series for every value of $s$ for which the corresponding value of $x$ lies in the neighborhood of $a_{\fraka}$. It is clear from the assumption made above about the quantities (1, \Go{\Here-s-2}{§~2}) that $s'_{\fraka}$, $s''_{\fraka}$, and so on, are all among these values of $s$.

Suppose now, in general, that $f(s)$ is a function of $s$ which, for all values of this variable smaller in absolute value than a certain \Example{22}limiting value $\mathrm{S}$, can be represented by a convergent series of the form
\[
\MF{A}_0 + \MF{A}_1 s + \MF{A}_2 s^2 + \cdots,
\]
\Pg{295} and that $\pi(s)$ denotes an integral function of degree $n$, with all the roots of the equation $\pi(s)=0$ assumed to be smaller in absolute value than $\mathrm{S}$. Then for every value of $s$ larger in absolute value than each of these roots we can set
\[
\frac{1}{\pi(s)} = \MF{C}_0 s^{-n} + \MF{C}_1 s^{-n-1} + \MF{C}_2 s^{-n-2} + \cdots
= \Underset{\frakm = 0 \dotsc \infty }
           {\mathbf{S}\, \MF{C}_\frakm\Sic{33}\, s^{-n-\frakm} }
\]
(where $\frakm$, like the letters $\frakm$, $\frakn$, $\frakp$ generally in what follows, denotes an integer that can take every value between the bounds 0 and $\infty$), and by multiplying this series by the one for $f(s)$, provided the absolute value of $s$ is also smaller than $\mathbf{S}$, we get
\[
\begin{split}
  \frac{f(s)}{\pi(s)}
  = \MF{D}_0 &+ \MF{D}_1 s + \MF{D}_2 s^2 + \dotsb  \\
             &+ \MF{E}_0 s^{-1} + \MF{E}_1 s^{-2} + \dotsb.
\end{split}
\]
Let us denote this series expansion of $\dfrac{f(s)}{\pi(s)}$ by
\[
\left[\frac{f(s)}{\pi(s)}\right]
\]
and the coefficient of $s^{\pm\frakm}$ in it by
\[
\left[\frac{f(s)}{\pi(s)}\right]_{\Pow{s}{\pm\frakm}}.
\]
Now if
\[
\pi(s) = \MF{B}_0 + \MF{B}_1 s + \dotsb + \MF{B}_n s^n,
\]
then, when we multiply the series $\left[\smfrac{f(s)}{\pi(s)}\right]$ by $\pi(s)$, all terms with negative powers of $s$ must disappear from the product, so that
\[
  \MF{B}_0 \MF{E}_\frakm
+ \MF{B}_1 \MF{E}_{\frakm + 1} + \dotsb
+ \MF{B}_n \MF{E}_{\frakm + n} = 0,
\]
since the expression on the left of this equation is the coefficient of $s^{-\frakm-1}$ in that product. But this relation shows that the coefficients $\MF{E}_0$, $\MF{E}_1$, and so on, are \textit{all} zero \textit{as soon as the first $n$\Sic{34} are zero}. For since $\MF{B}_n$ is not zero, it is immediately clear that $\MF{E}_{\frakm+n} = 0$ if $\MF{E}_\frakm$, $\MF{E}_{\frakm+1}$, $\dotsc,~\MF{E}_{\frakm+n-1}$ all vanish. Setting $\frakm = 0, 1, 2$, and so on, in succession gives the assertion at once. We then have
\[
\frac{f(s)}{\pi(s)} = \MF{D}_0 + \MF{D}_1 s + \MF{D}_2 s^2 + \dotsb,
\]
\Pg{296} or
\[
f(s) = (\MF{B}_0 + \MF{B}_1 s + \dotsb)(\MF{D}_0 + \MF{D}_1 s + \dotsb)
\]
for all values of $s$ within the stated bounds. But the latter equation can hold only if the coefficients of the series formed by expanding the product on the right-hand side agree with the corresponding coefficients of $f(s)$. In that case, however, it holds, and so does the preceding equation, for all values of $s$ for which the series
\[
  \MF{A}_0 + \MF{A}_1 s + \dotsb, \quad \MF{D}_0 + \MF{D}_1 s + \dotsb
\]
both converge. The way the latter series was derived, however, establishes that it converges whenever the absolute value of $s$ lies between two bounds, the upper of which is $\mathrm{S}$; it must therefore converge for \textit{all} values of $s$ whose absolute value is less than $\mathrm{S}$. This proves the following lemma, which can be used to advantage in various investigations:

\textit{If the functions $f(s)$, $\pi(s)$ described in detail above are such that one has}
\[
  \left[\frac{f(s)}{\pi(s)}\right]_{s^{-1}} \mspace{-10mu} = 0, \quad
  \left[\frac{f(s)}{\pi(s)}\right]_{s^{-2}} \mspace{-10mu} = 0, \quad\dotsc,\quad
  \left[\frac{f(s)}{\pi(s)}\right]_{s^{-n}} \mspace{-10mu} = 0,
\]
\textit{or alternatively}
\[
  \left[\frac{ f(s)}{\pi(s)}\right]_{s^{-1}} \mspace{-10mu} = 0, \quad
  \left[\frac{sf(s)}{\pi(s)}\right]_{s^{-1}} \mspace{-10mu} = 0, \quad
  \dotsc,\quad
  \left[\frac{s^{n-1}f(s)}{\pi(s)}\right]_{s^{-1}}
                                                 \mspace{-10mu} = 0,
\]
\textit{then the quotient}
\[
\frac{f(s)}{\pi(s)}
\]
\textit{can likewise be represented, for all values of $s$ for which the series for $f(s)$ converges, by a convergent series containing only positive integral powers of $s$. Conversely, this is not the case if the preceding equations of condition are not all satisfied.}

For the functions $f_\fraka(s)$, $\pi_\fraka(s)$ defined by formulas (3), the condition that all the roots of the equation $\pi_\fraka(s) = 0$ be smaller in absolute value than the limiting value below which $s$ must remain for the series for $f_\fraka(s)$ to converge unconditionally is satisfied, as we saw above. So if the coefficients of $\MF{M}(x)$ and $\MF{N}(x)$ can be chosen to satisfy the following $(2\mu\varrho)$ equations, \Pg{297}
\[
\tag{4.}
\Underset{(\fraka = 1, 2, \dotsc, \varrho)}
{
  \left[ \frac{f_\fraka(s)}{\pi_\fraka(s)} \right]_{s^{-1}} \mspace{-10mu} = 0, \quad
  \left[ \frac{sf_\fraka(s)}{\pi_\fraka(s)} \right]_{s^{-1}} \mspace{-10mu} = 0, \quad
\dotsc,\quad
\left[ \frac{s^{2\mu-1}f_\fraka(s)}{\pi_\fraka(s)} \right]_{s^{-1}} \mspace{-10mu} = 0,
},
\]
then for all values of $s$ for which the series for $f_\fraka(s)$ converges we have
\[
\tag{5.}
f_\fraka(s) = \pi_\fraka(s)\overline{f_\fraka}(s),
\]
where $\overline{f_\fraka}(s)$ denotes a function expressible as an infinite series of the same form as the one for $f_\fraka(s)$. But we may now put $(-s)$ in place of $s$ in this equation, which gives
\[
f_\fraka(s)\, f_\fraka(-s)
= \pi_\fraka(s)\, \pi_\fraka(-s)\;
  \overline{f_\fraka}(s)\, \overline{f_\fraka}(-s);
\]
or, since
\[
\MF{M}_\fraka(-s) = \MF{M}_\fraka(s),  \quad
\MF{N}_\fraka(-s) = \MF{N}_\fraka(s),  \quad
\MF{R}_\fraka(-s) =-\MF{R}_\fraka(s),
\]
\[
  \MF{N}_\fraka^2(s) - \MF{M}_\fraka^2(s)\, \MF{R}_\fraka^2(s)
= \pi_\fraka  (s) \pi_\fraka(-s)\;
  \overline{f_\fraka}(s) \overline{f_\fraka}(-s);
\]
or again, since
\[
  \MF{R}_\fraka^2(s)
= \frac{\MF{P}_\fraka(s)}{\MF{Q}_\fraka(s)},
\]
on multiplying this equation by $-\MF{Q}_\fraka(s)$,
\[
\tag{5.}
  \MF{P}_\fraka(s) \MF{M}_\fraka^2(s)
- \MF{Q}_\fraka(s) \MF{N}_\fraka^2(s)
= \pi_\fraka(s) \pi_\fraka(-s)\, \chi_\fraka(s),
\]
where we have set
\[
 \chi_\fraka(s)
= -\MF{Q}_\fraka(s)\; \overline{f_\fraka}(s) \overline{f_\fraka}(-s).
\]
Now every value of $s$ that makes $\pi_\fraka(s)=0$ or $\pi_\fraka(-s)=0$ is one at which the series expansions of $f_\fraka(s)$, $f_\fraka(-s)$, and thus also those of $\overline{f_\fraka}(s)$, $\overline{f_\fraka}(-s)$, $\chi_\fraka(s)$, converge. The quotient
\[
\frac{\MF{P}_\fraka(s)\, \MF{M}_\fraka^2(s)
    - \MF{Q}_\fraka(s)\, \MF{N}_\fraka^2(s)}
     {\pi_\fraka(s)\, \pi_\fraka(-s)}
\]
therefore still has a finite value even when the divisor vanishes; and since its dividend and divisor are both integral functions of $s^2$, the former must be divisible by the latter, so that $\chi_\fraka(s)$ too must be an integral function of $s^2$. It follows that equation~(5) holds for \textit{every} value of $s$. Now if in this equation we substitute
\[
\frac{\MF{P}'(a_\fraka)}{\MF{Q}(a_\fraka)}(x-a_\fraka) \quad\text{for}\quad s^2,
\]
for $s^2$, the expression on the left becomes
\[
\MF{P}(x)\, \MF{M}^2(x) - \MF{Q}(x)\, \MF{N}^2(x),
\]
\Pg{298} and
\[
\pi_\fraka(s)\, \pi_\fraka(-s)
  = (s^2 - s'^2_\fraka)(s^2 - s''^2_\fraka) \dotsm,
\]
becomes, apart from a constant factor,
\[
(x - x'_\fraka)(x - x''_\fraka) \dotsm (x - x^{(2\mu)}_\fraka),
\]
while $\chi_\fraka(s)$ also becomes an integral function of $x$. Hence if equations~(4) all hold, we can divide the expression
\[
\MF{P}(x)\, \MF{M}^2(x) - \MF{Q}(x)\, \MF{N}^2(x)
  \quad\text{by}\quad \mathit{\Pi}(x),
\]
and equation~(4) of \Go{\Here-s-2}{§~2} holds. There are $(2\mu\varrho)$ of these equations, that is, as many as there are coefficients of $\MF{M}(x)$, $\MF{N}(x)$, so they will suffice to determine the latter.

Now the series has the following form:
\begin{gather*}
\left [\frac{1}{\pi_{\fraka}(s)} \right ]  \quad\text{has the form}
\\
\tag{6.}
  s^{-2\mu}(1 + \sigma_{\fraka, 1} s^{-1}
              + \sigma_{\fraka, 2} s^{-2} + \cdots )
= \Underset{ \frakn= 0 \dotsc \infty }
           { \mathbf{S}\left( \sigma_{\fraka, \frakn}\,
                               s^{-2\mu-\frakn} \right) },
\end{gather*}
where $\sigma_{\fraka, \frakn}$ denotes a homogeneous and symmetric integral function of degree $\frakn$ in
\[
s'_\fraka, \quad s''_\fraka, \quad \dotsc, \quad s^{(2 \mu)}_\fraka.
\]
If we therefore set
\[
\tag{7.}
  f_{\fraka}(s) = \MF{F}_{\fraka, 0} + \MF{F}_{\fraka, 1}s + \MF{F}_{\fraka, 2} s^2 + \cdots
= \Underset{ \frakm=0\dotsc \infty }
           { \mathbf{S} \MF{F}_{\fraka, \frakm} s^{\frakm} },
\]
where the expressions $\MF{F}_{\fraka, 0}$, $\MF{F}_{\fraka, 1}$, and so on, are linear functions of
\[
\begin{array}{cccc}
\MF{M}_1, & \MF{M}_2, & \dotsc, & \MF{M}_{\mu \varrho},\\[1ex]
\MF{N}_1, & \MF{N}_2, & \dotsc, & \MF{N}_{\mu \varrho}
\end{array},
\]
with coefficients formed rationally from $a_\fraka$ and the coefficients of $\MF{P}(x)$ and $\MF{R}(x)$, we get
\begin{align*}
\tag{8.}
\left[\frac{s^{2\mu-\frakp-1}f_{\fraka}(s)}{ \pi_{\fraka}(s)} \right]
\phantom{{}_s^{-1}}\mspace{-10mu}
&= \Underset{\frakm = 0 \dotsc \infty,\ \frakn = 0 \dotsc \infty}
{\mathbf{S} \Bigl\{
  \sigma_{\fraka,\frakn}\, \MF{F}_{\fraka,\frakm}\, s^{\frakm-\frakn-\frakp-1}
  \Bigr\},}
\\
\tag{9.}
\left[\frac{s^{2\mu-\frakp-1}f_{\fraka}(s)}{\pi_{\fraka}(s)}\right]_{s^{-1}}
\mspace{-10mu}
&= \Underset{\frakn = 0 \dotsc \infty}
{\mathbf{S} \Bigl\{
  \sigma_{\fraka,\frakn}\, \MF{F}_{\fraka,\frakp+\frakn}
\Bigr\},}.
\end{align*}
Hence by setting $\frakp=0,\ 1, \dotsc,\ 2\mu-1$ we get, to determine the coefficients of $\MF{M}(x)$, $\MF{N}(x)$, the $(2\mu\varrho)$ equations represented \Pg{299} by the following one:
\[
\tag{10.}
\MF{F}_{\fraka, \frakp}
+ \Underset{\frakn = 1\dotsc\infty}
           {\mathbf{S} \Bigl\{
             \sigma_{\fraka, \frakn}\, \MF{F}_{\fraka, \frakp+\frakn}
             \Bigr\}
           } = 0 \quad
  \left(
  \begin{aligned}
    \fraka &= 1, 2, \dotsc, \varrho \\
    \frakp &= 0, 1, \dotsc, 2\mu-1
  \end{aligned}
  \right).
\]
By collecting the terms that contain the same unknown, we can put these equations in the form
\begin{align*}
\tag{11.}
(\fraka, \frakp)_0
&+ (\fraka, \frakp)_1 \MF{M}_1 + \dotsb
 + (\fraka, \frakp)_{\mu\varrho}\, \MF{M}_{\mu\varrho} \\[1ex]
&+ (\fraka, \frakp)_{\mu\varrho+1} \MF{N}_1
 + \dotsb + (\fraka, \frakp)_{2\mu\varrho}\, \MF{N}_{\mu\varrho} = 0,
\end{align*}
where the expressions $(\fraka, \frakp)_0$, $(\fraka, \frakp)_1$, and so on, are all series of the form
\[
g_0 + g_1 \sigma_{\fraka, 1} + g_2 \sigma_{\fraka, 2} + \dotsb.
\]
Let $\frakM_\frakm$ denote the determinant of the system formed from the following one,\vspace{2.2ex}
\[
\tag{12.}
\left\{ \begin{array}{llll}
  \raisebox{0ex}[0ex][0ex]{$\overset{(0)}{(1, 0)_0\rule{0pt}{3ex}}$}
& \raisebox{0ex}[0ex][0ex]{$\overset{(1)}{(1, 0)_1\rule{0pt}{3ex}}$}
& \raisebox{0ex}[0ex][0ex]{$\overset{\mbox{\normalsize\dots}}{\dots\rule{0pt}{3ex}}$}
& \raisebox{0ex}[0ex][0ex]{$ \overset{(2\mu\varrho)}{(1, 0)_{2\mu\varrho} \rule{0pt}{3ex}}$}
\\[.5ex]
  (1, 1)_0 & (1, 1)_1 & \dotsc
& (1, 1)_{2\mu\varrho}
\\  \hdotsfor[2]{4}  \\[.5ex]
  (1, 2\mu-1)_0 & (1, 2\mu-1)_1 & \dotsc
& (1, 2\mu-1)_{2\mu\varrho}
\\  \hdotsfor[2]{4}  \\  \hdotsfor[2]{4}  \\  \hdotsfor[2]{4}  \\[.5ex]
  (\varrho, 0)_0 & (\varrho, 0)_1 & \dotsc
& (\varrho, 0)_{2\mu\varrho}
\\[.5ex]
  (\varrho, 1)_0 & (\varrho, 1)_1 & \dotsc
& (\varrho, 1)_{2\mu\varrho}
\\  \hdotsfor[2]{4}  \\[.5ex]
  (\varrho, 2\mu-1)_0 & (\varrho, 2\mu-1)_1 & \dotsc
& (\varrho,2\,\mu-1)_{2\mu\varrho}
\end{array} \right\},
\]
by omitting the column marked $(\frakm)$ and moving the columns that follow it, without changing their order, in front of the one headed $(0)$. Then we get
\[
\tag{13.}
\left\{
\begin{alignedat}{4}
  {\MF{M}_1} &= \dfrac{\frakM_1}{\frakM_0},
& {\MF{M}_2} &= \dfrac{\frakM_2}{\frakM_0}, &\dotsc,\quad
& {\MF{M}_{\mu\varrho}} &= \dfrac{\frakM_{\mu\varrho}}{\frakM_0}\,,
\\[1ex]
  {\MF{N}_1} &= \dfrac{\frakM_{\mu\varrho+1}}{\frakM_0},\quad
& {\MF{N}_2} &= \dfrac{\frakM_{\mu\varrho+2}}{\frakM_0},\quad &\dotsc,\quad
& {\MF{N}_{\mu\varrho}} &= \dfrac{\frakM_{2\mu\varrho}}{\frakM_0}\,,
\end{alignedat}
\right.
\]
where $\frakM_0$, $\frakM_1$, and so on, being rational and integral expressions formed from $(\fraka, \frakp)_0$, $(\fraka, \frakp)_1$, and so on, can, like the latter, be expanded in convergent series in positive integral powers of the \Pg{300} quantities
\[
\tag{14.}
\left\{\begin{alignedat}{4}
  & s'_1,   && s'_2,    && \dotsc, && s'_\varrho \\
  & s''_1,  && s''_2,   && \dotsc, && s''_\varrho \\
  \multispan{8}{\dotfill}\\
  & s^{(2\mu)}_1, \quad && s^{(2\mu)}_2, \quad && \dotsc, \quad && s^{(2\mu)}_\varrho
\end{alignedat}\right..\footnotemark
\]
\footnotetext{Cf.\ theorem (5, B, §~7) in the paper on factorials cited above.}\ignorespaces Here it is particularly important to find the initial terms of these series, that is, the values they take when all the quantities~(14) vanish. We plainly get these initial terms, which we may denote by
\[
\ofrakM_0, \quad \ofrakM_1, \quad \dotsc, \quad \ofrakM_{2\mu\varrho},
\]
if, in forming $\frakM_0$, $\frakM_1$, and so on, we reduce the series for $(\fraka, \frakp)_0$, $(\fraka, \frakp)_1$, and so on, to their initial terms; or, what amounts to the same thing, if we replace equations~(11), which are identical to those set out under (10), by the following ones,
\[
\tag{15.}
\Underset{(\fraka=1,\ 2,\ \dotsc,\ \varrho)}
{\MF{F}_{\fraka, 0}=0, \quad \MF{F}_{\fraka, 1}=0,
\quad \dotsc, \quad \MF{F}_{\fraka, 2\mu-1}=0,},
\]
and then form $\ofrakM_0$, $\ofrakM_1$, and so on, from their coefficients in the same way as we form $\frakM_0$, $\frakM_1$, and so on, from the coefficients of equations~(11).

But $\MF{F}_{\fraka, 0}$, $\MF{F}_{\fraka, 1}$, and so on, are the coefficients in the series expansion of
\[
f_{\fraka}(s)=\MF{M}_{\fraka}(s)\, \MF{R}_{\fraka}(s)+\MF{N}_{\fraka}(s),
\]
so equations (15) say that the first $(2\mu)$ terms of that series must vanish. Since $\MF{N}_{\fraka}(s)$ and $\MF{M}_{\fraka}(s)$ are \Example{20}even functions of $s$, while $\MF{R}_{\fraka}(s)$ is odd and the coefficient of $s^1$ in its expansion is not zero, this can happen only if all terms of order below the $(2\mu)$th in the expansions of $\MF{M}_{\fraka}(s)$ and $\MF{N}_{\fraka}(s)$ in powers of $s$ vanish. But $\MF{M}_{\fraka}(s)$ and $\MF{N}_{\fraka}(s)$ come from $\MF{M}(x)$ and $\MF{N}(x)$ by the substitution
\[
x=a_{\fraka} + \frac{\MF{Q}(a_{\fraka})}{\MF{P}'(a_{\fraka})}\Sic{35}s^2,
\]
\Pg{301} and so, for the terms just mentioned to be zero, we must have
\begin{alignat*}{4}
  \MF{M}(a_\fraka) &= 0, \quad & \MF{M}'(a_\fraka) &= 0, &
  \quad & \dotsc, \quad & \MF{M}^{(\mu-1)}(a_\fraka) &= 0, \\
  \MF{N}(a_\fraka) &= 0, \quad & \MF{N}'(a_\fraka) &= 0, &
  \quad & \dotsc, \quad & \MF{N}^{(\mu-1)}(a_\fraka) &= 0.
\end{alignat*}
That is, $\MF{M}(x)$, $\MF{N}(x)$ must both be divisible by $(x-a_{\fraka})^{\mu}$. Thus equations (15) say that the coefficients of $\MF{M}(x)$ and $\MF{N}(x)$ must be chosen so that both are divisible by
\[
(x-a_1)^\mu(x-a_2)^\mu \dotsm (x-a_\varrho)^\mu = \MF{P}^\mu(x).
\]
But since $\MF{M}(x)$ has degree $(\mu\varrho)$, $\MF{N}(x)$ has degree $(\mu\varrho-1)$, and the coefficient of $x^{\mu\varrho}$ in $\MF{M}(x)$ is to be equal to unity, this can be done only by taking
\[
\MF{N}_1 = 0, \quad \MF{N}_2 = 0, \quad \dotsc, \quad \MF{N}_{\mu\varrho} = 0,
\]
and
\[
\MF{M}(x)=\MF{P}^\mu(x).
\]
So equations (15) give completely determined finite values for $\MF{M}_1$, $\MF{N}_1$, $\MF{M}_2$, $\MF{N}_2$, and so on. It follows first that $\ofrakM_0$, the initial term of $\frakM_0$, cannot be zero: if it were, equations (15) could be satisfied either \textit{not at all} or in \textit{more than one} way. Hence
\[
\tag{16.}
\left\{
\begin{aligned}
  & \ofrakM_0 x^{\mu\varrho} + \ofrakM_1 x^{\mu\varrho-1}
    + \dotsb + \ofrakM_{\mu\varrho} = \ofrakM_0 \MF{P}^\mu(x), \\
  & \ofrakM_{\mu\varrho+1} = \ofrakM_{\mu\varrho+2} = \dots
    = \ofrakM_{2\mu\varrho} = 0.
\end{aligned}
\right.
\]
Accordingly, if we set
\[
\frac{\frakM_0}{\ofrakM_0}\Sic{36} = \MF{M}_0,
\]
we can put $\MF{M}(x)$ and $\MF{N}(x)$ in the form
\[
\tag{18.}
\left\{
\begin{aligned}
  \MF{M}(x) &= \MF{P}^\mu(x) + \dfrac{\frakM(x)}{\MF{M}_0}, \\
  \MF{N}(x) &= \dfrac{\frakN(x)}{\MF{M}_0},
\end{aligned}
\right.
\]
where $\frakM(x)$, $\frakN(x)$ now denote integral functions of $x$ of degree $(\mu\varrho-1\Sic{37})$ whose coefficients, like $\MF{M}_0$, can be expanded in convergent series in positive integral powers of the quantities (14). Here $\MF{M}_0$ reduces to unity when these quantities all take the value zero, and the coefficients of $\frakM(x)$ and $\frakN(x)$ then all vanish as well.

\Pg{302} I add the following. Formula (7) shows that, since
\[
f_{\fraka}(s)=\MF{M}_{\fraka}(s)\, \MF{R}_{\fraka}(s)+\MF{N}_{\fraka}(s)
\]
and $\MF{N}_{\fraka}(s)$ is an even function of $s$ while $\MF{M}_{\fraka}(s)\,\MF{R}_{\fraka}(s)$ is an odd one, for an \textit{even} value of ${\frakm}$ we have
\[
F_{\fraka, \frakm} \quad\text{has the form}\quad
  f_1\MF{N}_1+f_2\MF{N}_2+ \dots + f_{\mu\varrho}\MF{N}_{\mu\varrho},
\]
and for an \textit{odd} one
\[
F_{\fraka, \frakm} \quad\text{has the form}\quad
  f_0 + f_1\MF{M}_1 + f_2\MF{M}_2 + \dotsb + f_{\mu\varrho}\MF{M}_{\mu\varrho}.
\]
Further, $\sigma_{\fraka, \frakn}$ is an even or odd function of $s'_\fraka$, $s''_\fraka$, $\dotsc,~s^{(2\mu)}_\fraka$, according as $\frakn$ is even or odd. It follows from equation~(10) that the expressions in
\begin{alignat*}{4}
&(\fraka, \frakp)_0 && (\fraka, \frakp)_1 && \dots && (\fraka, \frakp)_{\mu\varrho} \quad \text{are \textit{even},}
\intertext{and}
&(\fraka, \frakp)_{\mu\varrho+1} \quad && (\fraka, \frakp)_{\mu\varrho+2} \quad
    && \dotsc \quad && (\fraka, \frakp)_{2\mu\varrho} \quad \text{are \textit{odd}}
\end{alignat*}
are even and odd functions of the quantities just named as indicated when $\frakp$ is an \textit{odd} number, and that the reverse holds as soon as $\frakp$ is \textit{even}. Each coefficient of equations~(11) therefore either remains unchanged or merely changes sign when we replace $s'_\fraka$, $s''_\fraka$, $\dotsc,~s^{(2\mu)}_\fraka$ by
\[
-s'_\fraka,\ -s''_\fraka,\ \dotsc,\ -s^{(2\mu)}_\fraka.
\]
Specifically, if we use the notation
\[
\overline{\frakm} \quad\text{the number 0 or 1},
\]
according as $\frakm \leqq \mu\varrho$ or $\frakm > \mu\varrho$, the change is as follows:
\[
(\fraka, \frakp)_\frakm \quad\text{into}\quad
  \Pow{(-1)}{\frakp - 1 + \overline{\frakm}}(\fraka, \frakp)_\frakm.
\]
Now the expression $\frakM_\frakm$ is an aggregate of terms, each of the form
\[
\pm (\fraka_1, \frakp_1)_{\frakm_1}\,
    (\fraka_2, \frakp_2)_{\frakm_2}
    \dotsm
    (\fraka_\lambda, \frakp_\lambda)_{\frakm_\lambda},
\]
where $\lambda=2\mu\varrho$, and the sequence of indices $\frakm_1$, $\frakm_2$, $\dotsc,~\frakm_\lambda$ contains all the numbers in the sequence 0, 1, $\dotsc,~2\mu\varrho$ except for $\frakm$, while for
\[
\fraka_1, \frakp_1 \quad
\fraka_2, \frakp_2 \quad
\dotsc \quad
\fraka_\lambda, \frakp_\lambda
\]
we are to take the combinations listed in the following array:
\[
\begin{array}{llll}
1,\ 0\quad & 1,\ 1 & \dotsc & 1,\ 2\mu-1, \\
2,\ 0\quad & 2,\ 1 & \dotsc & 2,\ 2\mu-1, \\
\hdotsfor[2]{4} \\
\varrho,\ 0 & \varrho,\ 1 & \dotsc & \varrho,\ 2\mu-1.
\end{array}.
\]
\Pg{303} If, then, we give each of the quantities listed in (14) the opposite value, the effect on the preceding product is the same as multiplying it by
\[
\Pow{(-1)}{\frakp_1 -1 + \frakp_2 -1 + \dotsb + \frakp_\lambda
      - 1 + \overline{\frakm}_1 + \overline{\frakm}_2 +
      \dots + \overline{\frakm}_\lambda}.
\]
But
\begin{gather*}
  \frakp_1 + \frakp_2 + \dots + \frakp_\lambda =
    \varrho\bigl(0 + 1 + 2 + \dots + (2\mu-1)\bigr) = \mu\varrho(2\mu-1),
\\
  \overline{\frakm}_1 + \overline{\frakm}_2 + \dots +
    \overline{\frakm}_\lambda = \overline{0} + \overline{1} +
    \dotsb + (\overline{2\mu\varrho}) - \overline{\frakm} =
    \mu\varrho - \overline{\frakm},
\end{gather*}
and hence
\[
\Pow{(-1)}{\frakp_1 -1 + \dots + \frakp_\lambda - 1 +
  \overline{\frakm}_1 + \dots + \overline{\frakm}_\lambda}
= \Pow{(-1)}{2\mu\varrho(\mu-1)-\overline{\frakm}}
= \Pow{(-1)}{\overline{\frakm}}.
\]
We see, then, that when the quantities (14) change sign, the terms of $\frakM_\frakm$ all remain unchanged if $\frakm\raisebox{1ex}{\scalebox{1}[-1]{${}\leqq{}$}} \mu\varrho$, and merely change sign if $\frakm > \mu\varrho$. In other words,
\[
\frakM_0, \quad \frakM_1, \quad \dotsc, \quad \frakM_{\mu\varrho},
\]
and so also $\MF{M}_0$ and the coefficients of $\frakM(x)$, are \textit{even} functions of these quantities, while the coefficients of $\frakN(x)$ are \textit{odd} functions of them.

This settles how the functions $\MF{M}(x)$, $\MF{N}(x)$ are formed, so far as is needed for the present purpose. From them we can readily find the function $\varphi(x)$ as well.

The expression on the left of equation (4, \Go{\Here-s-2}{\S~2}) is divisible by $\mathit{\Pi}(x)$, and $\mathit{\Pi}(x)$ has the form
\[
x^{2\mu\varrho} + \mathfrak{P}_1 x^{2\mu\varrho-1} + \dotsb + \mathfrak{P}_{2\mu\varrho}\Sic{38},
\]
where $\mathfrak{P}_1$, $\mathfrak{P}_2$, and so on, are integral functions of $x'_1$, $x''_1$, and so on, and thus also of the squares of $s'_1$, $s''_1\Sic{39}$, and so on, of which only positive integral powers occur in the quotient when we divide the expression in question by $\mathit{\Pi}(x)$. We see, then, that we must get
\[\tag{18.}
\varphi(x) = x^\varrho + \frac{\MF{P}^{(1)}}{\MF{M}_0^2}x^{\varrho-1} +
  \frac{\MF{P}^{(2)}}{\MF{M}_0^2}x^{\varrho-2} + \dots + \frac{\MF{P}^{(\varrho)}}{\MF{M}_0^2},
\]
where $\MF{P}^{(1)}$, $\MF{P}^{(2)}$, $\dotsc,~\MF{P}^{(\varrho)}$ have exactly the same form as the coefficients of $\frakM(x)$.

But this function can be given another, very remarkable form. In fact, if in equation (4, \Go{\Here-s-2}{\S~2}) we set
\[
x = a_\fraka, \quad a_{\varrho+\fraka}, \quad a_{2\varrho+1},
\]
\Pg{304} we get
\[
\tag{19.}
\left\{\begin{alignedat}{4}
\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}
  &= \frac{\MF{N}^2(a_\fraka)}{\mathit{\Pi}(a_\fraka)}
 &&= \frac{\frakN^2(a_\fraka)}{\MF{M}_0^2\mathit{\Pi}(a_\fraka)}\;,
\\
\frac{\varphi(a_{\varrho+\fraka})}{\MF{P}(a_{\varrho+\fraka})}
  &= \frac{\MF{M}^2(a_{\varrho+\fraka})}{\mathit{\Pi}(a_{\varrho+\fraka})}
 &&= \frac{\bigl(\MF{M}_0\,\MF{P}^\mu(a_{\varrho+\fraka})+\frakM(a_{\varrho+\fraka})\bigr)^2}
          {\MF{M}_0^2\, \mathit{\Pi}(a_{\varrho+\fraka})},
\\
\frac{\varphi(a_{2\varrho+1})\Sic{40}}{\MF{P}(a_{2\varrho+1})}
  &= \frac{\MF{M}^2(a_{2\varrho+1})}{\mathit{\Pi}(a_{2\varrho+1})}
 &&= \frac{\bigl(\MF{M}_0\,\MF{P}^\mu(a_{2\varrho+1})+\frakM(a_{2\varrho+1})\bigr)^2}
          {\MF{M}_0^2\, \mathit{\Pi}(a_{2\varrho+1})}.
\end{alignedat}\right.
\]
Now
\[
\frac{1}{(a_\fraka-x'_\fraka) (a_\fraka-x''_\fraka)
    \dotsm(a_\fraka-x^{(2\mu)}_\fraka)} =
    \Biggl\{\biggl(\frac{\MF{P}'(a_\fraka)}{\MF{Q}(a_\fraka)}\biggr)^\mu
    \centerdot \frac{1}{s'_\fraka s''_\fraka \dotsm s^{(2\mu)}_\fraka}\Biggr\}^2,
\]
and if $\frakb$ differs from $\fraka$,
\begin{gather*}
  \frac{1}{(a_\fraka-x'_\frakb)
           (a_\fraka-x''_\frakb)
     \dotsm(a_\fraka-x^{(2\mu)}_\frakb)}
  \\[1ex]
  {}= \Biggl\{ \biggl( \frac{1}{a_\fraka-a_\frakb}\biggr)^\mu
    \biggl(1 - \frac{x'_\frakb-a_\frakb}
                   { a_\fraka-a_\frakb} \biggr)^{-\frac{1}{2}} \dots
    \biggl(1-\frac{x^{(2\mu)}_\frakb-a_\frakb}
                 {         a_\fraka-a_\frakb} \biggr)^{-\frac{1}{2}}\Biggr\}^2.
\end{gather*}
But
\[
\biggl(1-\frac{x'_\frakb-a_\frakb}
    {a_\fraka-a_\frakb}\biggr)^{-\frac{1}{2}}, \qquad
\biggl(1-\frac{x''_\frakb-a_\frakb}
    {a_\fraka-a_\frakb}\biggr)^{-\frac{1}{2}} \quad\text{etc.},
\]
since $x'_\frakb$, $x''_\frakb$, and so on, all lie in the neighborhood of $a_\frakb$, can be expanded in convergent series in positive integral powers of $(x'_\frakb-a_\frakb)$, $(x''_\frakb-a_\frakb)$, and so on, and thus also of $s'^2_\frakb$, $s''^2_\frakb$, and so on. Consequently we can set
\[
\frac{1}{\mathit{\Pi}(a_\fraka)} =
    \frac{1}{\MF{Q}^{2\mu}(a_\fraka)}
    \Biggl(\frac{\mathbf{S}_\fraka}
                {s'_\fraka\,s''_\fraka\dots s^{(2\mu)}_\fraka}\Biggr)^2,
\]
where $\mathbf{S}_\fraka$ denotes a convergent series containing only positive even integral powers of the quantities~(14). Similarly, we find
\[
\frac{1}{\mathit{\Pi}(a_{\varrho+\fraka})} =
    \frac{\mathbf{S}^2_{\varrho+\fraka} }
         {  \MF{P}^{2\mu}(a_{\varrho+\fraka})}, \qquad
\frac{1}{\mathit{\Pi}(a_{2\varrho+1})} =
    \frac{\mathbf{S}^2_{2\varrho+1}}{\MF{P}^{2\mu}(a_{2\varrho+1})}\;,
\]
where $\mathbf{S}_{\varrho+\fraka}$, $\mathbf{S}_{2\varrho+1}$ denote series of much the same form as $\mathbf{S}_\fraka$.

From (19) we now get
\[
\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}
  = \Biggl(
    \frac{\frakN(a_\fraka)\mathbf{S}_\fraka}
         {\MF{Q}^\mu(a_\fraka)\, s'_\fraka\dotsm s^{(2\mu)}_\fraka \MF{M}_0}
    \Biggr)^2,
\]
and from (18)
\[
\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}
  = \frac{\varphi^{(\fraka)}}{\MF{M}_0^2},
\]
where $\varphi^{(\fraka)}$ denotes a series containing only positive integral powers of $s'_1$, $s''_1$, and so on. Therefore we must have \Pg{305}
\[
\varphi^{(\fraka)}
  = \Biggl(
    \frac{\frakN(a_{\fraka}) \mathbf{S}_{\fraka}}
         {\MF{Q}^\mu(a_\fraka)\, s'_\fraka\dotsm s^{(2\mu)}_\fraka}
    \Biggr)^2,
\]
and so $\frakN(a_{\fraka}) \mathbf{S}_{\fraka}$ must be divisible by $s'_{\fraka} \dots s^{(2\mu)}_{\fraka}$. Now if we note that $\frakN(a_{\fraka})$ is an odd function, whereas $\mathbf{S}_\fraka$, $(s'_\fraka \dots s^{(2\mu)}_\fraka)$, $\MF{M}_0$, $\frakM(a_{\varrho+\fraka})$, $\frakM(a_{2\varrho+1})$ are even functions of the quantities (14), we see that we have
\[
\tag{20.}
\left\{\begin{alignedat}{4}
  & \frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)} &&=
    \Biggl\{ \frac{\mathbf{S}^{(\fraka)}_1 +
        \mathbf{S}^{(\fraka)}_3 + \dots +
        \mathbf{S}^{(\fraka)}_{2\frakm-1} + \dotsb}
    {1  + \mathbf{S}^{(0)}_2 + \dots + \mathbf{S}^{(0)}_{2\frakm} + \dotsb}
    \Biggr\}^2 = \varphi^2_\fraka\;,
  \\[1ex]
  & \frac{\varphi(a_{\varrho+\fraka})}{\MF{P}(a_{\varrho+\fraka})\Sic{41}} &&=
    \Biggl\{ \frac{ \mathbf{S}^{(\varrho+\fraka)}_0 +
        \mathbf{S}^{(\varrho+\fraka)}_2 + \dots +
        \mathbf{S}^{(\varrho+\fraka)}_{2\frakm} + \dotsb}
    {1  + \mathbf{S}^{(0)}_2 + \dots + \mathbf{S}^{(0)}_{2\frakm} + \dotsb}
    \Biggr\}^2 = \varphi^2_{\varrho+\fraka}\;,
  \\[1ex]
  & \frac{\varphi(a_{2\varrho+1})}{\MF{P}(a_{2\varrho+1})} &&=
    \Biggl\{\frac{ \mathbf{S}^{(2\varrho+1)}_0 +
        \mathbf{S}^{(2\varrho+1)}_2 + \dots +
        \mathbf{S}^{(2\varrho+1)}_{2\frakm} + \dotsb}
    {1 + \mathbf{S}^{(0)}_2 + \dots + \mathbf{S}^{(0)}_{2\frakm} + \dotsb}
    \Biggr\}^2 = \varphi^2_{2\varrho+1}\;,
\end{alignedat}\right.
\]
where $\mathbf{S}^{(\frakr)}_{\frakm}$ is to denote a homogeneous integral function of degree $\frakm$ in the quantities
\[
\tag{21.}
\left\{\begin{array}{llll}
s'_1, & s''_1, & \dotsc, & s^{(2\mu)}_1  \\[0.5ex]
s'_2, & s''_2, & \dotsc, & s^{(2\mu)}_2  \\
\hdotsfor[2]{4} \\
s'_\varrho, & s''_\varrho, & \dotsc, & s^{(2\mu)}_\varrho.
\end{array}\right.
\]
But
\[
\tag{22.}
\frac{\varphi(x)}{\MF{P}(x)}
  = 1 + \sum \frac{\varphi(a_\fraka)}{(x-a_\fraka)\MF{P}'(a_\fraka)},
\]
so we get
\[
\tag{23.}
\varphi(x) = \MF{P}(x) - \sum \left\{
  \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)} \centerdot
  \frac{\MF{P}(x)}{x-a_\fraka}\, \varphi^2_\fraka\right\}.
\]
If we now express the quantities (21) in terms of the following ones,
\[
\tag{24.}
\left\{\begin{array}{llll}
\MF{u}'_1, & \MF{u}''_1, & \dotsc, & \MF{u}^{(2\mu)}_1 \\[0.5ex]
\MF{u}'_2, & \MF{u}''_2, & \dotsc, & \MF{u}^{(2\mu)}_2 \\
\hdotsfor[2]{4} \\
\MF{u}'_\varrho, & \MF{u}''_\varrho, & \dotsc, & \MF{u}^{(2\mu)}_\varrho \\,
\end{array}\right.
\]
by means of formulas (4) of \Go{\Here-s-1}{§~1}, we get
\[
\tag{25.}
\left\{\begin{alignedat}{4}
  & \varphi_\fraka &&=
    \sqrt{ \frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)} } &&=
    \frac{\MF{U}^{(\fraka)}_1 + \MF{U}^{(\fraka)}_3 + \dots +
      \MF{U}^{(\fraka)}_{2\frakm-1} + \dotsb}
    {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb }
  \\[1ex]
  & \varphi_{\varrho+\fraka} &&=
    \sqrt{ \frac{\varphi(a_{\varrho+\fraka})}
        {\MF{P}(a_{\varrho+\fraka})} } &&=
    \frac{\MF{U}^{(\varrho+\fraka)}_0 + \MF{U}^{(\varrho + \fraka)}_2 + \dots +
      \MF{U}^{(\varrho + \fraka)}_{2\frakm} + \dotsb}
    {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb }
  \\[1ex]
  & \varphi_{2\varrho+1} &&=
    \sqrt{ \frac{\varphi(a_{2\varrho+1})}
        {\MF{P}(a_{2\varrho+1})} } &&=
    \frac{\MF{U}^{(2\varrho+1)}_0 + \MF{U}^{(2\varrho + 1)}_2 + \dots +
      \MF{U}^{(2\varrho + 1)}_{2\frakm} + \dotsb}
    {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb }
\end{alignedat}\right.
\]
\Pg{306}
\[
\tag{26.}
\left\{\begin{alignedat}{4}
  \MF{M}(x) &= {}& \MF{P}^\mu(x) + {}&
    \frac{\MF{U}_2(x) + \dots + \MF{U}_{2\frakm}(x) + \dotsb}
      {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb},
  \\[1ex]
  \MF{N}(x) &= && \frac{\MF{U}_1(x) + \dots + \MF{U}_{2\frakm +1}(x) + \dotsb}
    {1 + \MF{U}^{(0)}_2 + \dots + \MF{U}^{(0)}_{2\frakm} + \dotsb},
\end{alignedat}\right.
\]
where $\MF{U}^{(\frakr)}_\frakm$, $\MF{U}_\frakm(x)$ are now homogeneous integral functions of degree $\frakm$ in the quantities~(24), the second also being an integral function $\bigl((\mu\varrho-1)$th degree$\bigr)$ of $x$, and all the infinite series in these expressions converge unconditionally as soon as the absolute values of the variables named lie below the bounds set for them above.\footnote{If $\MF{F}(s_1, s_2, \dotsc)$ is a function of several variable quantities $s_1$, $s_2$, $\dotsc$ and can be represented, for all values of these quantities smaller in absolute value than certain limiting values $\mathbf{S}_1$, $\mathbf{S}_2$, $\dotsc$, by a convergent series of the form
\[
\underset{\mbox{\scriptsize$\frakn_1 = 0\dotsc\infty,\ \frakn_2 = 0\dotsc\infty, \dotsc$}}
{\mathbf{S}\left\{\MF{A}(\frakn_1, \frakn_2, \dotsc)
    s^{\frakn_1}_1 s^{\frakn_2}_2\dotsm\right\}},
\]
and we substitute for $s_1$, $s_2$, $\dotsc$ power series of the same form in any number of other variables $\MF{u}_1$, $\MF{u}_2$, $\dotsc$, and arrange in powers of the latter, the resulting series converges as soon as we set bounds for the absolute values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc$ such that not only do all the series for $s_1$, $s_2$, $\dotsc$ converge, but their sums also belong to the values of $s_1$, $s_2$, $\dotsc$ for which the stated representation of $\MF{F}(s_1, s_2, \dotsc)$ is valid.} We may observe here that the coefficients of $\MF{U}^{(\frakr)}_\frakm$ and $\MF{U}_\frakm(x)$ are formed rationally from $a_1$, $a_2$, $\dotsc,~a_\varrho$, and the coefficients of $\MF{Q}(x)$, as is easy to see by looking back over the preceding expansions from this point of view.

\Sect{4}{§~4}{}{§ 4 [The functions al and their analytic form]}

Now that it is clear what form the coefficients of $\MF{M}(x)$, $\MF{N}(x)$, $\varphi(x)$ take as functions of $\MF{u}'_1$, $\MF{u}''_1$ and so on\footnote{If one tried to determine the quantities in question directly by solving equations (3, \Go{\Here-s-2}{§~2}) and, in the resulting formulas, to express $x'_1$, $x''_1$, \dots, $\sqrt{\MF{R}(x'_1)}$, $\sqrt{\MF{R}(x''_1)}$, $\dotsc$ in terms of $\MF{u}'_1$, $\MF{u}''_1$, $\dotsc$, the quantities would take the form of fractions whose numerators and denominators would vanish simultaneously as soon as one set the corresponding terms of two or more of the rows given in (1, \Go{\Here-s-2}{§~2}) equal to one another. To avoid this difficulty, which already arises when \Auth{Abel}'s theorem is used to derive the so-called addition formulas for the elliptic functions, the admittedly somewhat cumbersome procedure set out in the preceding section was chosen. I will also show later, for the particularly important case in which $\mu=1$, how to recast equations (3, \Go{\Here-s-2}{§~2}) so as to achieve the same purpose even without expanding $\sqrt{\MF{R}(x'_1)}$, $\sqrt{\MF{R}(x''_1)}$, $\dotsc$ in infinite series. }, I return to equations (8.) of \Go{\Here-s-2}{§~2}.

\Pg{307} When the quantities (1) of \Go{\Here-s-2}{§~2} all vanish, formulas (25, \Go{\Here-s-3}{§~3}) show that $\varphi_1$, $\varphi_2$, $\dotsc,~\varphi_\varrho$ all reduce to zero too, and hence, by (23) of the same §, $\varphi(x)$ reduces to $\MF{P}(x)$, so that $x_1$, $x_2$, $\dotsc,~x_\varrho$ then take the values $a_1$, $a_2$, $\dotsc,~a_\varrho$. For sufficiently small values of the variables just named we can therefore expand $x_\fraka-a_\fraka$, $\sqrt{\MF{R}(x_\fraka)}$—the latter quantity by means of formula (7, \Go{\Here-s-2}{§~2})—in series in positive integral powers of those variables, which vanish when the variables do, and take $x_1$, $x_2$, $\dotsc,~x_\varrho$ as lying in the neighborhoods of $a_1$, $a_2$, $\dotsc,~a_\varrho$ in that order. But then, if we follow exactly the same course as in the expansions of \Go{\Here-s-1}{§~1} and again set
\[
\sqrt{\biggl(
  \frac{\MF{P}'(a_\fraka)}{\MF{Q}(a_\fraka)}(x_\fraka-a_\fraka)
\biggr)}
= s_\fraka,
\]
equations (8, \Go{\Here-s-2}{§~2}) lead to the following:
\begin{gather*}
  \MF{u}'_\frakb + \MF{u}''_\frakb + \dotsb + \MF{u}^{(2\mu)}_\frakb\Sic{42}
  = s_\frakb + \Underset{\frakn = 1 \dots \infty}
    {\mathbf{S}\Biggl\{
      \sum_\fraka \frac{(\fraka, \frakb)_\frakn}{2\frakn+1}s_\fraka^{2\frakn+1}
      \Biggr\}
    }
  \quad (\frakb = 1, \dotsc, \varrho),
\\
  \frac{\sqrt{\MF{R}(x_\fraka)}}{\MF{Q}(x_\fraka)} =
  s_\fraka + (\fraka)_1 s^3_\fraka + \dotsb.
\end{gather*}
We see, then, that if not only $\MF{u}'_\fraka$, $\MF{u}''_\fraka$, $\dotsc,~\MF{u}^{(2\mu)}_\fraka$ but also $\MF{u}'_\fraka + \MF{u}''_\fraka + \dots + \MF{u}^{(2\mu)}_\fraka$ are smaller in absolute value than $\MF{U}_\fraka$, solving $\varphi(x)=0$ and using formula (7, \Go{\Here-s-2}{§~2}) must give us the same values of $x_1$, $x_2$, $\dotsc,~x_\varrho$, $\sqrt{\MF{R}(x_1)}$, $\sqrt{\MF{R}(x_2)}$, $\dotsc,~\sqrtRx$ as formulas (4, 5, \Go{\Here-s-1}{§~1}) give for these quantities when we make the following substitution:
\begin{alignat*}{10}
  \MF{u}'_1 &+ \MF{u}''_1 &&+ \dotsb &&+ \MF{u}^{(2\mu)}_1 &\quad\text{in place of}\quad && \MF{u}_1 \\
  \MF{u}'_2 &+ \MF{u}''_2 &&+ \dotsb &&+ \MF{u}^{(2\mu)}_2
&\text{\phantom{ }\rlap{\;--}\phantom{in }\rlap{--}\phantom{pla}\rlap{--}\phantom{ce }\rlap{\:--}\phantom{of }}
&& \MF{u}_2 \\
\multispan{10}{\dotfill}\\
  \MF{u}'_\varrho &+ \MF{u}''_\varrho &&+ \dotsb &&+ \MF{u}^{(2\mu)}_\varrho
&\text{\phantom{ }\rlap{\;--}\phantom{in }\rlap{--}\phantom{pla}\rlap{--}\phantom{ce }\rlap{\:--}\phantom{of }}
&& \MF{u}_\varrho \\.
\end{alignat*}
The formulas just cited also give
\[
\tag{1.}
\left\{\begin{gathered}
\sqrt{
\frac{(a_\fraka-x_1) (a_\fraka-x_2)\dots (a_\fraka-x_\varrho)}
     {-\MF{Q}(a_\fraka)}
}
\\
= \MF{u}_\fraka + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(\fraka)}_3 + \dots +
    (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(\fraka)}_{2\frakm-1} + \dotsb,
\\[2ex]
\sqrt{
\frac{(a_{\varrho+\fraka}-x_1) (a_{\varrho+\fraka}-x_2) \dots (a_{\varrho+\fraka}-x_\varrho)}
     {\MF{P}(a_{\varrho + \fraka})}
}
\\
= 1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(\varrho + \fraka)}_2 + \dots +
    (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(\varrho + \fraka)}_{2\frakm} + \dotsb,
\\[2ex]
\sqrt{
\frac{(a_{2\varrho+1}-x_1) (a_{2\varrho+1}-x_2) \dots (a_{2\varrho+1}-x_\varrho)}
     {\MF{P}(a_{2\varrho+1})}
}
\\
= 1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(2\varrho+1)}_2 + \dots +
    (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)^{(2\varrho+1)}_{2\frakm} + \dotsb,
\end{gathered}\right.
\]
\Pg{308} where again $(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)^{(\frakr)}_\frakm$ denotes a homogeneous integral function of degree $\frakm$ in $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, whose coefficients are formed rationally from those of $\MF{Q}(x)$ and from $a_1$, $a_2$, $\dotsc,~a_\varrho$. If we now make the indicated substitution in these expressions and compare the resulting formulas with those set out under (25) of the preceding §, thinking of the latter as expanded in powers of $\MF{u}'_1$, $\MF{u}''_1$, and so on, we see that we must have
\[
\MF{U}_1^{(\fraka)} = \pm(\MF{u}'_\fraka + \MF{u}''_\fraka + \dots + \MF{u}^{(2\mu)}_\fraka),
\quad \MF{U}^{(\varrho+\fraka)}_0 = \pm 1,
\quad \MF{U}^{(2\varrho+1)}_0 = \pm 1.
\]
Now let us agree to assign to each of the radicals
\[
\sqrt{\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}}, \quad
\sqrt{\frac{\varphi(a_{\varrho+\fraka})}{\MF{P}(a_{\varrho+\fraka})}},\quad
\sqrt{\frac{\varphi(a_{2\varrho+1})}{\MF{P}(a_{2\varrho+1})}}
\]
that one of its two possible values for which the upper signs hold in the preceding formulas. They can then be viewed as completely determined single-valued functions of $\MF{u}'_1$, $\MF{u}''_1$, and so on, which for sufficiently small values of these variables agree with those set out under (1), provided that in the latter we set
\begin{alignat*}{8}
  \MF{u}_1 &= \MF{u}'_1 &&+ \MF{u}''_1 &&+ \dotsb &&+ \MF{u}^{(2\mu)}_1 \\[0.5ex]
  \MF{u}_2 &= \MF{u}'_2 &&+ \MF{u}''_2 &&+ \dotsb &&+ \MF{u}^{(2\mu)}_2 \\
  \multispan{8}{\dotfill} \\
  \MF{u}_\varrho &= \MF{u}'_\varrho &&+ \MF{u}''_\varrho &&+ \dotsb &&+ \MF{u}^{(2\mu)}_\varrho.
\end{alignat*}

Suppose now that for the absolute values of the variables $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ we have set arbitrary bounds $\MF{T}_1$, $\MF{T}_2$, $\dotsc,~\MF{T}_\varrho$, which they are not to exceed. We can then take the number $\mu$ large enough that
\[
\MF{T}_1 < 2\mu \MF{U}_1, \quad \MF{T}_2 < 2\mu \MF{U}_2, \quad \dotsc, \quad \MF{T}_\varrho < 2\mu \MF{U}_\varrho.
\]
We may then set
\begin{alignat*}{10}
  \MF{u}'_1 &= \MF{u}''_1 &&= \dotsb &&= \MF{u}^{(2\mu)}_1
           &&= \frac{\MF{u}_1}{2\mu}\;, \\[1ex]
  \MF{u}'_2 &= \MF{u}''_2 &&= \dotsb &&= \MF{u}^{(2\mu)}_2
           &&= \frac{\MF{u}_2}{2\mu}\;, \\
  \multispan{10}{\dotfill} \\
  \MF{u}'_\varrho &= \MF{u}''_\varrho &&= \dotsb &&= \MF{u}^{(2\mu)}_\varrho
           &&= \frac{\MF{u}_\varrho}{2\mu},
\end{alignat*}
and if we denote the functions of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ into \Pg{309} which the expressions on the right of equations~(25) of the preceding § are thus transformed by
\[
\varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_1 \quad
\varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2 \quad
\dots \quad
\varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho+1},
\]
or more briefly by
\[
\varphi(\MF{u}_1, \dotsc)_1 \quad
\varphi(\MF{u}_1, \dotsc)_2 \quad
\dots \quad
\varphi(\MF{u}_1, \dotsc)_{2\varrho+1},
\]
they will have the form
\[
\tag{2.}
\left\{\begin{alignedat}{4}
  & \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
  &&= \frac{\MF{u}_\fraka + \frakU_3^{(\fraka)} + \dots +
            \frakU_{2\frakm-1}^{(\fraka)} + \dotsb}
      {1 + \frakU_2^{(0)} + \dots + \frakU_{2\frakm}^{(0)} + \dotsb}
  \\[1ex]
  & \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\varrho + \fraka}
  &&= \frac{1 + \frakU_2^{(\varrho + \fraka)} + \dots +
            \frakU_{2\frakm}^{(\varrho + \fraka)} + \dotsb}
      {1 + \frakU_2^{(0)} + \dots + \frakU_{2\frakm}^{(0)} + \dotsb}
  \\[1ex]
  & \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho + 1}
  &&= \frac{1 + \frakU_2^{(2\varrho + 1)} + \dots +
            \frakU_{2\frakm}^{(2\varrho + 1)} + \dotsb}
      {1 + \frakU_2^{(0)} + \dots + \frakU_{2\frakm}^{(0)} + \dotsb}.
\end{alignedat}\right.
\]
In these formulas $\frakU_\frakm^{(\frakr)}$ denotes a homogeneous integral function of degree $\frakm$ in $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, and the infinite series that make up the denominator and the numerators converge unconditionally for all values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ whose absolute values do not exceed the bounds $\MF{T}_1$, $\MF{T}_2$, $\dotsc,~\MF{T}_\varrho$. For sufficiently small values of these variables, $\varphi(\MF{u}_1, \dotsc)_1$, $\varphi(\MF{u}_1, \dotsc)_2,$ and so on, can be expanded in convergent series in positive integral powers of the variables, and these series agree with the corresponding ones set out under (1).

Solving the equation
\[
\varphi(x) = 0,
\]
where
\[
\tag{3.}
\varphi(x) = \MF{P}(x) - {\sum} \left\{
    \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)} \centerdot
    \frac{\MF{P}(x)}{x-a_\fraka} \varphi^2
    (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka \right\}
\]
and where we have
\[
\tag{4.}
\left\{\begin{aligned}
  \sqrt{
    \frac{\varphi(a_\fraka)}{\ -\MF{Q}(a_\fraka)\ } }
    &= \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
  \\
  \sqrt{
    \frac{\varphi(a_{\varrho + \fraka})}{\,\MF{P}(a_{\varrho + \fraka})\ } }
    &= \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\varrho + \fraka}
  \\
  \sqrt{
    \frac{\varphi(a_{2\varrho + 1})}{\MF{P}(a_{2\varrho + 1})} }
    &= \varphi(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho + 1},
\end{aligned}\right.
\]
gives in turn $\varrho$ quantities $x_1$, $x_2$, $\dotsc,~x_\varrho$ that satisfy the differential equations \Pg{310}
\[
\tag{5.}
\left\{\begin{aligned}
  d\MF{u}_1 &= {\sum \frac{1}{2}}\,
    \frac{\MF{P}(x_\fraka)}{x_\fraka-a_1} \centerdot
    \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka)} }
  \\[1ex]
  d\MF{u}_2 &= {\sum \frac{1}{2}}\,
    \frac{\MF{P}(x_\fraka)}{x_\fraka-a_2} \centerdot
    \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka)} }
  \\[1ex]
  \multispan{2}{\dotfill}
  \\[1ex]
  d\MF{u}_\varrho &= {\sum \frac{1}{2}}\,
    \frac{\MF{P}(x_\fraka)}{x_\fraka-a_\varrho} \centerdot
    \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka)} }
\end{aligned}\right.
\]
and also take the values $a_1$, $a_2$, $\dotsc,~a_\varrho$ when $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ all vanish. The values that the radicals in these equations must have can be found without ambiguity. If we denote by
\[
\MF{M}(x, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho), \quad \MF{N}(x, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
\]
the functions that expressions (26, \Go{\Here-s-3}{§~3}) become under the indicated substitution, these values are given by the formula
\[
\tag{6.}
\frac{\sqrt{ \MF{R}(x_\fraka)} }{\MF{Q}(x_\fraka)} =
    \frac{\MF{N}(x_\fraka, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)}
         {\MF{M}(x_\fraka, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)}
    \quad (\fraka = 1, 2, \dotsc, \varrho).
\]

One essential point remains to be made here. The denominator and the numerators in the expressions for
\[
\varphi(\MF{u}_1, \dotsc)_1 \quad \varphi(\MF{u}_1, \dotsc)_2 \quad \text{etc.}
\]
depend not only on $\MF{u}_1$, $\MF{u}_2$, \dots{} but also on the number $\mu$. Nevertheless, it can be shown that the values of the functions themselves always remain the same, whatever value is assigned to this number, provided only that it is taken large enough to make the series occurring in these expressions converge.

For if $\MF{F}(\MF{u}_1, \MF{u}_2, \dotsc)$, $\MF{G}(\MF{u}_1, \MF{u}_2, \dotsc)$, $\MF{F}'(\MF{u}_1, \MF{u}_2, \dotsc)$, $\MF{G}'(\MF{u}_1, \MF{u}_2, \dotsc)$ are single-valued functions of several variables $\MF{u}_1$, $\MF{u}_2$, $\dotsc$ that can be expanded in series in positive integral powers of those variables, and if the equation
\[
\frac{\MF{F}(\MF{u}_1, \MF{u}_2, \dotsc)}{\MF{G}(\MF{u}_1, \MF{u}_2, \dotsc)} =
\frac{\MF{F}'(\MF{u}_1, \MF{u}_2, \dotsc)}{\MF{G}'(\MF{u}_1, \MF{u}_2, \dotsc)}
\]
holds for all values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc$ smaller in absolute value than certain quantities, then it must hold in general for all values of those variables for which the series for $\MF{F}$, $\MF{G}$, $\MF{F}'$, $\MF{G}'$ all converge. For it implies
\[
\MF{F}\MF{G}' = \MF{G}\MF{F}',
\]
\Pg{311} and if this equation is to hold for arbitrary infinitesimal values of $\MF{u}_1$, $\MF{u}_2$, $\dots{}$, then the series in which $\MF{F}\MF{G}'$ and $\MF{G}\MF{F}'$ can be expanded in positive integral powers of these quantities must agree in the corresponding coefficients. It follows that this equation holds, and with it the original equation
\[
\frac{\MF{F}}{\MF{G}} = \frac{\MF{F}'}{\MF{G}'},
\]
as soon as $\MF{u}_1$, $\MF{u}_2$, $\dots{}$ have values for which the expansions of $\MF{F}$, $\MF{G}$, $\MF{F}'$, $\MF{G}'$ all converge.

Now if we denote by $\MF{F}$, $\MF{G}$ the series that form the numerator and denominator in the expression for any one of the functions $\varphi(\MF{u}_1,\dotsc)_1$, $\varphi(\MF{u}_1,\dotsc)_2$, and so on, for a fixed value of $\mu$, and by $\MF{F}'$, $\MF{G}'$ the same series for any other value of $\mu$, then, as noted above, the series in which the fractions
\[
\frac{\MF{F}}{\MF{G}}\;, \quad \frac{\MF{F}'}{\MF{G}'}
\]
can be expanded for sufficiently small values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ agree completely. Thus the equation
\[
\frac{\MF{F}}{\MF{G}} = \frac{\MF{F}'}{\MF{G}'}
\]
certainly holds for all values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ whose absolute values are smaller than certain quantities, and so, by what we have just proved, it holds in general for the values of those variables at which the series $\MF{F}$, $\MF{G}$, $\MF{F}'$, $\MF{G}'$ all four converge. This proves the assertion.

Similarly, we can also show that once $x_1$, $x_2$, $\dotsc,~x_\varrho$ are determined, formula (6) always gives the same values for the radicals $\sqrt{\MF{R}(x_1)}$, $\sqrt{\MF{R}(x_2)}$, $\dotsc,~\sqrtRx$, whatever number $\mu$ we use in forming the functions $\MF{M}$, $\MF{N}$. But it is remarkable that from the function $\varphi(x)$ we can derive another of degree $(\varrho-1)$, with coefficients of the same \Example{5}analytic character as those of $\varphi(x)$ itself, that gives these radicals when we set $x=x_1$, $x_2$, $\dotsc,~x_\varrho$.

Let us set $\dfrac{\partial\varphi(x)}{\partial x} = \varphi'(x)$ and, after multiplying the equation
\[
d\MF{u}_\frakb = {\sum\limits_\frakc\frac{1}{2}}\,
  \frac{\MF{P}(x_\frakc)}{x_\frakc-a_\frakb} \centerdot
  \frac{dx_\frakc}{\sqrt{\MF{R}(x_\frakc)}}
\]
\Pg{312} by
\[
\frac{\varphi(a_\frakb)}{(x_\fraka - a_\frakb) \MF{P}'(a_\frakb)},
\]
sum on both sides over $\frakb$. This gives
\[
  {\sum\limits_\frakb}
  \frac{ \varphi(a_\frakb) }{ \MF{P}'(a_{\frakb}) } \centerdot
  \frac{ d\MF{u}_\frakb }{ x_\fraka - a_\frakb }
= {\sum\limits_{\frakb,\frakc} \frac{1}{2}}\,
  \frac{ \varphi(a_\frakb) \MF{P}(x_\frakc) }
       { (x_\fraka - a_\frakb)
         (x_\frakc - a_\frakb) \MF{P}'(a_\frakb) }
  \centerdot \frac{ dx_\frakc }{ \sqrt{\MF{R}(x_\frakc)} }.
\]
But
\[
  \frac{\varphi(x)}{ (x_\fraka - x) \MF{P}(x) }
= {\sum\limits_\frakb}
  \frac{ \varphi(a_\frakb) }
       { (x_\fraka - a_\frakb)
         (x        - a_\frakb) \MF{P}'(a_\frakb)}\;,
\]
so setting $x = x_\frakc$ gives
\begin{align*}
  {\sum\limits_\frakb}
  \frac{ \varphi(a_\frakb) }
       { (x_\frakc - a_\frakb)
         (x_\fraka - a_\frakb) \MF{P}'(a_\frakb) } &= 0,
\quad\text{provided that } \frakc \gtrless \fraka
\\
\text{and }
  {\sum\limits_\frakb}
  \frac{ \varphi(a_\frakb) }
       { (x_\fraka - a_\frakb)
         (x_\fraka - a_\frakb) \MF{P}'(a_\frakb) }
&= -\frac{ \varphi'(x_\fraka) }{ \MF{P}(x_\fraka) }.
\end{align*}
Thus the right side of the preceding differential equation reduces to
\[
-\frac{1}{2}\, \frac{\varphi'(x_\fraka)\, dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}},
\]
and we get
\[
  \varphi'(x_\fraka)\, dx_\fraka
= -2 {\sum\limits_\frakb}
  \frac{\varphi(a_\frakb) \sqrt{\MF{R}(x_\fraka)}}
       {(x_\fraka - a_\frakb) \MF{P}'(a_\frakb)}\, d\MF{u}_\frakb.
\]
From this it follows that
\begin{align*}
  \varphi'(x_\fraka)
  \frac{ \partial x_\fraka }{ \partial \MF{u}_\frakb }
&= -\frac{ 2\varphi(a_\frakb) \sqrt{\MF{R}(x_\fraka)} }
         { (x_\fraka - a_\frakb) \MF{P}'(a_\frakb) }\;,
\\[1ex]
-\sum_\frakb \varphi'(x_\fraka)\frac{\partial x_\fraka }{\partial\MF{u}_\frakb}
&= 2\sqrt{\MF{R}(x_\fraka)} \centerdot
   \sum_\frakb \frac{\varphi(a_\frakb)}
                    {(x_\fraka - a_\frakb) \MF{P}'(a_\frakb)}.
\end{align*}
But
\[
\frac{\varphi(x)}{\MF{P}(x)}
  = 1 + \sum_\frakb \frac{\varphi(a_\frakb)}{(x-a_\frakb)\MF{P}'(a_\frakb)}\;,
\]
and hence for $x = x_\fraka$ we have
\[
\sum_\frakb\frac{\varphi(a_\frakb)}{(x_\fraka - a_\frakb)\MF{P}'(a_\frakb)}
  = -1.
\]
Consequently
\[
\sum_\frakb\varphi'(x_\fraka)\frac{\partial x_\fraka}{\partial\MF{u}_\frakb}
  = 2\sqrt{\MF{R}(x_\fraka)}.
\]
Now, as we have seen, $\varphi(x)$ is a single-valued function of $x$ and $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, and because $\varphi(x_\fraka)=0$ we have
\[
  \varphi'(x_\fraka)
  \frac{\partial x_\fraka}{\partial \MF{u}_\frakb}
= -\biggl( \frac{\partial \varphi(x)}
               {\partial \MF{u}_\frakb} \biggr)_{x=x_\fraka}.
\]
\Pg{313} Thus the preceding equation, if we set
\[
\tag{7.}
\frac{1}{2}\, \biggl(
   \frac{\partial\varphi(x)}{\partial\MF{u}_1}
 + \frac{\partial\varphi(x)}{\partial\MF{u}_2} + \cdots
 + \frac{\partial\varphi(x)}{\partial\MF{u}_{\varrho}}
 \biggr) = \psi (x),
\]
so that $\psi(x)$ is an integral function of $x$ of degree $(\varrho-1)$ whose coefficients, like those of $\varphi(x)$, are single-valued functions of the quantities $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, gives
\[
\tag{8.}
\sqrt{\MF{R}(x_{\fraka})}
  = -\psi(x_\fraka)\quad (\fraka = 1, 2, \dotsc, \varrho).
\]
Now since the values of the coefficients of $\varphi(x)$, which are formed from the functions $\varphi(\MF{u}_1, \dotsc)_1$, $\dotsc,~\varphi(\MF{u}_1, \dotsc)_\varrho$, are independent of $\mu$, the same is true of the coefficients of $\psi(x)\Sic{43}$. And so we have proved that the values of the quantities
\[
x_1, x_2, \dotsc, x_{\varrho},\
\sqrt{\MF{R}(x_1)}, \sqrt{\MF{R}(x_2)}, \dotsc, \sqrtRx,
\]
when calculated by the formulas developed above, depend only on $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ and in no way on the number $\mu$ used in the calculation.

The functions $\varphi (\MF{u}_1, \dotsc)_1$, $\varphi (\MF{u}_1, \dotsc)_2$, and so on, to which \Auth{Abel}'s theorem leads almost of necessity, as the preceding account shows, may be considered completely defined by formulas~(2.) for \textit{all} values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, since, whatever these values may be, one can always choose $\mu$ large enough for the infinite series in the expressions for those functions to converge. For $\varrho = 1$, if we set
\[
\sqrt{(a_3 - a_1)\MF{A}_0}\centerdot \MF{u}_1 = \MF{u},
\]
they become the \textit{elliptic} functions
\[
  \sin\am\MF{u} \qquad \cos\am\MF{u} \qquad \varDelta\am\MF{u}.
\]
For this reason we may single them out by the name ``\Defn{hyperelliptic or Abelian functions of the arguments} $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$''. Further, in keeping with the latter name, I will from now on use for them the notations
\[
  \al(\MF{u}_1, \,\MF{u}_2, \dotsc, \,\MF{u}_{\varrho})_1 \quad
  \al(\MF{u}_1, \,\MF{u}_2, \dotsc, \,\MF{u}_{\varrho})_2 \quad  \dotsm \quad
  \al(\MF{u}_1, \,\MF{u}_2, \dotsc, \,\MF{u}_{\varrho})_{2\varrho + 1},
\]
or, more briefly,
\[
\al(\MF{u}_1, \dotsc)_1 \quad \al (\MF{u}_1, \dotsc)_2 \quad  \dotsm \quad \al (\MF{u}_1, \dotsc)_{2\varrho + 1}.\footnotemark
\]
\footnotetext{The form I have given the \Auth{Abel}ian functions in the present memoir does not entirely agree with the one in which they are set out in the earlier memoir printed in volume 47 of \textit{Crelle}'s Journal. The latter form, considered on its own, may have some advantages; but I have changed it to secure the not inconsiderable advantage that every \Auth{Abel}ian function for $\varrho = 1$ passes directly into one of the elliptic functions in its customary form---which is not the case with the $\al(\MF{u}_1, \dotsc)_0$, $\al(\MF{u}_1, \dotsc)_1$, and so on, of that memoir, since for $\varrho=1$ these agree instead with the forms used by \Auth{Abel} in his first memoir on the elliptic transcendents---and that in this way each result found can more easily be compared with a known result from the theory of elliptic functions.}\ignorespaces 

\Pg{314} The developments so far have now given a rigorous proof of the theorem stated in the introduction about the form of the dependence that the differential equations set out there establish between the quantities $x_1$, $x_2$, $\dotsc,~x_\varrho$ and $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$. Let it be stated again here in still more precise terms, with the most important formulas brought together for easy reference.

\textit{Let}
\[
\tag{I.}
\left\{\begin{aligned}
\MF{R}(x)
  &= \MF{A}_0 (x - a_1)(x - a_2) \dotsm (x - a_{2\varrho + 1}), \\[0.5ex]
\MF{P}(x)
  &= (x - a_1)(x - a_2) \dotsm (x - a_{\varrho}),
      \quad \frac{\partial \MF{P}(x)}{\partial x} = \MF{P}'(x), \\[0.5ex]
\MF{Q}(x)
  &= \MF{A}_0 (x - a_{\varrho + 1})(x - a_{\varrho + 2})
      \dotsm (x - a_{2\varrho + 1});
\end{aligned}\right.
\]
\textit{then the quantities $x_1$, $x_2$, $\dotsc,~x_\varrho$ that satisfy the differential equations}
\[
\tag{II.}
\left\{\begin{aligned}
d\MF{u}_1
  &= \sum \frac{1}{2}\, \frac{\MF{P}(x_{\fraka})}{x_{\fraka} - a_1}
    \centerdot \frac{dx_{\fraka}}{\sqrt{ \MF{R} (x_{\fraka})}} \\[1ex]
d\MF{u}_2
  &= \sum \frac{1}{2}\, \frac{\MF{P}(x_{\fraka})}{x_{\fraka} - a_2}
    \centerdot \frac{dx_{\fraka}}{\sqrt{ \MF{R} (x_{\fraka})}} \\[1ex]
\multispan{2}{\dotfill} \\[1ex]
d\MF{u}_{\varrho}
  &= \sum \frac{1}{2}\, \frac{\MF{P}(x_{\fraka})}{x_{\fraka} - a_{\varrho}}
    \centerdot \frac{dx_{\fraka}}{\sqrt{ \MF{R} (x_{\fraka})}}
\end{aligned}\right.
\]
\textit{and also take the values $a_1$, $a_2$, $\dotsc,~a_\varrho$ when $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ all vanish can be viewed as the roots of an equation of degree $\varrho$ that can be given the form}
\[
\tag{III.}
\sum \Biggl\{ \frac{\MF{Q}(a_{\fraka})}{\MF{P}'(a_{\fraka})}
  \centerdot \frac{\al^2(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka}
                  {x - a_\fraka} \Biggr\} = 1.
\]
\textit{In this equation,}
\[
\al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_1 \quad
\al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_2 \quad \dots \quad
\al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{\varrho}
\]
\Pg{315} \textit{are single-valued functions of the unrestrictedly variable arguments $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ and can, for all values of these quantities lying within any finite region, be represented in the form}
\[
\tag{IV.}
\left\{\begin{aligned}
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_1
  &= \frac{\MF{u}_1
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_3 ^{(1)}
     + \dotsb
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{2\frakm-1}^{(1)}
     + \dotsb {}}
  {1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_2 ^{(0)}
     + \dotsb
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{2\frakm}^{(0)}
     + \dotsb {}}, \\[1ex]
\multispan{2}{\dotfill}\\[1ex]
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{\varrho}
  &= \frac{\MF{u}_\varrho
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_3 ^{(\varrho)}
     + \dotsb
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{2\frakm-1}^{(\varrho)}
     + \dotsb {}}
  {1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_2 ^{(0)}
     + \dotsb
     + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_{\varrho})_{2\frakm}^{(0)}
     + \dotsb {}},
\end{aligned}\right.
\]
\textit{where $(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\frakm}^{(\frakr)}$ denotes a homogeneous integral function of degree $\frakm$}.

\textit{If we further set}
\[
\tag{V.}
(x-x_1)(x-x_2) \dotsm (x-x_{\varrho}) = \varphi(x),
\]
\textit{so that}
\[
\tag{VI.}
\varphi(x) = \MF{P}(x) - \sum \Biggl\{
    \frac{\MF{Q} (a_{\fraka})}
         {\MF{P}'(a_{\fraka})}
    \centerdot \frac{\MF{P}(x)}
                    {x - a_\fraka}
    \al^2(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
  \Biggr\}
\]
\textit{and}
\[
\tag{VII.}
\sqrt{\frac{\varphi(a_\fraka)}{-\MF{Q}(a_\fraka)}}
  = \sqrt{\frac{(a_\fraka - x_1)(a_\fraka - x_2) \dotsm (a_\fraka - x_\varrho)\Sic{45}}
    {-\MF{A}_0(a_\fraka - a_{\varrho+1}) \dotsm (a_\fraka - a_{2\varrho+1})}}
  = \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka,
\]
\textit{and if we set}
\[
\tag{VIII.}
\sum \frac{1}{2}\, \frac{\partial\varphi(x)}{\partial\MF{u}_\fraka} = \psi(x),
\]
\textit{or, denoting}
\[
\tag{IX.}
  \frac{\partial\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka}
       {\partial\MF{u}_1} + \dotsb
+ \frac{\partial\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka}
       {\partial\MF{u}_\varrho}
  \quad\text{\textit{by}}\quad
  \overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka,
\]
\[
\tag{X.}
\psi (x) = \sum \Biggl\{
  \frac{-\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
  \centerdot \frac{\MF{P}(x)}{x - a_\fraka}
          \al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka\,
\overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\fraka
\Biggr\},
\]
\textit{then the formula}
\[
\tag{XI.} \sqrt{\MF{R}(x_\fraka)} = -\psi(x_\fraka),
\]
\textit{once $x_1$, $x_2$, $\dotsc,~x_\varrho$ have been determined, gives the values of the radicals $\sqrt{\MF{R}(x_1)}$, $\sqrt{\MF{R}(x_2)}$, $\dotsc$, $\sqrtRx$ that must be assigned to them in the differential equations {\upshape(II.)} above. Further, we have} \Pg{316}
\[
\tag{XII.}
\left\{
\begin{aligned}
\sqrt{\frac{\varphi(a_{\varrho + \fraka})}{\MF{P}(a_{\varrho + \fraka})}}
&= \sqrt{\frac{(a_{\varrho + \fraka} - x_1)
               (a_{\varrho + \fraka} - x_2) \dotsm
               (a_{\varrho + \fraka} - x_\varrho)}
              {(a_{\varrho + \fraka} - a_1)
               (a_{\varrho + \fraka} - a_2) \dotsm
               (a_{\varrho + \fraka} - a_\varrho)}} \\
&\quad
  = \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\varrho + \fraka}, \\[1ex]
\sqrt{\frac{\varphi(a_{2\varrho + 1})}{\MF{P}(a_{2\varrho + 1})}}
&= \sqrt{\frac{(a_{2\varrho + 1} - x_1)
               (a_{2\varrho + 1} - x_2) \dotsm
               (a_{2\varrho + 1} - x_\varrho)}
              {(a_{2\varrho + 1} - a_1)
               (a_{2\varrho + 1} - a_2) \dotsm
               (a_{2\varrho + 1} - a_\varrho)}} \\
&\quad
  = \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho + 1},
\end{aligned}
\right.
\]
\textit{where $\al(\MF{u}_1, \dotsc)_{\varrho + 1}$, $\dotsc,~\al(\MF{u}_1, \dotsc)_{2\varrho +1}$ are functions of the same kind as $\al(\MF{u}_1,\dotsc)_1$ and so on, and can be represented in the form}
\[
\tag{XIII.}
\left\{
\begin{gathered}
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\varrho + 1} \\
{} = \frac{1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2^{(\varrho + 1)}
    + \dotsb + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\frakm}^{(\varrho + 1)}
    + \dotsb}
          {1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2^{(0)}
    + \dotsb + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\frakm}^{(0)}
    + \dotsb}, \\[1ex]
\dotfill \\
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\varrho + 1} \\
{} = \frac{1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2^{(2\varrho + 1)}
    + \dotsb + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\frakm}^{(2\varrho + 1)}
    + \dotsb}
          {1 + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_2^{(0)}
    + \dotsb + (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{2\frakm}^{(0)}
    + \dotsb},
\end{gathered}
\right.
\]
\textit{with the same denominator as in expressions~\textup{(IV.)}.} To these formulas I add the following.

If $\alpha$ denotes any one of the numbers $1, 2, \dotsc, 2\varrho+1$ and we set
\[
\tag{XIV.}
-\MF{Q}(a_\fraka) = l_\fraka, \quad
 \MF{P}(a_{\varrho  + \fraka}) = l_{\varrho + \fraka}, \quad
 \MF{P}(a_{2\varrho  + 1}) = l_{2\varrho +1},
\]
\[
\tag{XV.}
\frac{\partial\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
     {\partial\MF{u}_1}
  + \dotsb
  + \frac{\partial\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
         {\partial\MF{u}_\varrho}
  = \overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha,
\]
then
\[
\tag{XVI.}
\left\{
\begin{aligned}
\varphi (a_\alpha)
&= l_\alpha \al^2(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha, \\
\psi (a_\alpha)
&= l_\alpha \al  (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha \,
  \overline{\al} (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha,
\end{aligned}
\right.
\]
so that if $\alpha_1$, $\alpha_2$, $\dotsc,~\alpha_\varrho$ are $\varrho$ distinct values of $\alpha$ and we set
\[
\tag{XVII.}
(x - a_{\alpha_1}) \dotsm (x - a_{\alpha_{\varrho}}) = \MF{R}_1(x),
\]
we also have
\[
\tag{XVIII.}
\left\{
\begin{aligned}
\varphi(x)
&= \MF{R}_1(x) + \sum \Biggl\{
    \Underset{\alpha = \alpha_1, \alpha_2, \dotsc, \alpha_\varrho}
             {\frac{l_\alpha}{\MF{R}'_1(a_\alpha)}
                \centerdot \frac{\MF{R}_1(x)}{x - a_\alpha}
                \al^2(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
             \Biggr\}, \\[1ex]
\psi(x)
&= \sum \Biggl\{
    \Underset{\alpha = \alpha_1, \alpha_2, \dotsc, \alpha_\varrho}
             {\frac{l_\alpha}{\MF{R}'_1 (a_\alpha)}
              \centerdot \frac{\MF{R}_1(x)}
                              {x - a_\alpha}
              \al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha\,
    \overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
        \Biggr\}.
\end{aligned}
\right.
\]

\Pg{317} Further, since
\[
  \frac{\psi(x)}{\varphi(x)}
= \sum \frac{\psi(x_\fraka)}{(x - x_\fraka)\, \varphi'(x_\fraka)}\;,
  \quad\text{where}\quad
  \varphi'(x) = \frac{\partial\varphi(x)}{\partial x},
\]
we have by (XI, XVI)\Sic{46}
\begin{gather*}
\tag{XIX.}
  \frac{\psi(x)}{\varphi(x)}
= \sum \frac{\sqrt{\MF{R}(x_\fraka)}}{(x_\fraka - x)\,\varphi'(x_\fraka)}\;,
\\[1ex]
\tag{XX.}
  \frac{\overline{\al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
       {          \al (\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha}
= \sum \frac{\sqrt{\MF{R}(x_\fraka)}}
            {(x_\fraka - a_\alpha)\,\varphi'(x_\fraka)}.
\end{gather*}
Now in deriving equation (8) above we found
\[
  \biggl(\frac{ \partial\varphi(x) }
             { \partial \MF{u}_\frakb} \biggr)_{x=x_\fraka}
= -\varphi'(x_\fraka)
   \frac{ \partial x_\fraka }{ \partial \MF{u}_\frakb }
=  \frac{2\varphi(a_\frakb) \sqrt{\MF{R}(x_\fraka)} }
        { (x_\fraka - a_\frakb) {\MF{P}'}(a_\frakb) }
= -\frac{2\varphi(a_\frakb) \psi(x_\fraka) }
        { (x_\fraka - a_\frakb) {\MF{P}'}(a_\frakb) },
\]
from which we conclude that for every value of $x$ we have
\[
\tag{XXI.}
  \frac{1}{2}\, \frac{ \partial\varphi(x) }{ \partial \MF{u}_\frakb }
= \frac{ \psi(a_\frakb)\, \varphi(x) - \varphi(a_\frakb)\, \psi(x) }
       { (x - a_\frakb) \MF{P}'(a_\frakb) },
\]
since the two expressions equated are integral functions of $x$ of degree $(\varrho - 1)$ that agree, by the preceding formula, for $\varrho$ values of that quantity, $x_1$, $x_2$, $\dotsc$, $x_\varrho$, and so must be identical. If we substitute the expressions for $\psi(a_\frakb)$ and $\psi(x)$ given by (XIX) into this equation, we get
\[
\tag{XXII.}
\frac{1}{2}\, \frac{\partial \varphi(x)}{\partial \MF{u}_\frakb}
= -\frac{ \varphi(a_\frakb)\, \varphi(x) }{ \MF{P}'(a_\frakb) }
   \sum_\fraka \Biggl\{
     \frac{ \sqrt{\MF{R}(x_\fraka)} }
          { (x_\fraka - x) (x_\fraka - a_\frakb)\, \varphi'(x_\fraka) }
   \Biggr\}.
\]
Further, setting $x = a_\alpha$, we get
\begin{multline}
\tag{XXIII.}
\frac{ \partial \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_\alpha }
     { \al(\MF{u}_1, \dotsc)_\frakb\Sic{47} \partial \MF{u}_\frakb } \\
= \frac{ -{\MF{Q}}(a_\frakb) }{ \MF{P}'(a_\frakb) }
  \centerdot \frac{ \al (\MF{u}_1, \dotsc)_\alpha
     \overline{\al}(\MF{u}_1, \dotsc)_\frakb
             - \al (\MF{u}_1, \dotsc)_\frakb
     \overline{\al}(\MF{u}_1, \dotsc)_\alpha }{ a_\alpha - a_\frakb },
\end{multline}
provided $\alpha$ differs from $\frakb$. Or if, on the assumption that $\beta \gtrless \alpha$, we denote
\begin{multline}
\tag{XXIV.}
\frac{ \al(\MF{u}_1, \dotsc)_\alpha\, \overline{\al}(\MF{u}_1, \dotsc)_\beta
     - \al(\MF{u}_1, \dotsc)_\beta \, \overline{\al}(\MF{u}_1, \dotsc)_\alpha }
     { a_\alpha - a_\beta } \\
\text{by }
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\alpha\beta},
\end{multline}
so that by (XX) we have
\[
\tag{XXV.}
\al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\alpha\beta}
= -\sum \Biggl\{
  \frac{ \al(\MF{u}_1, \dotsc)_\alpha\, \al(\MF{u}_1, \dotsc)_\beta
    \sqrt{\MF{R}(x_\fraka)}}
       { (x_\fraka - a_\alpha)(x_\fraka - a_\beta)\, \varphi'(x_\fraka) }
  \Biggr\}
\]
and
\[
\tag{XXVI.}
  \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\alpha\beta}
= \al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)_{\beta\alpha},
\]
then \Pg{318}
\[
\tag{XXVII.}
\Underset{(\frakb \lessgtr \alpha)}{
  \frac{\partial \al(\MF{u}_1,\dotsc)_\alpha} {\partial \MF{u}_\frakb} =
- \frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
  \al (\MF{u}_1,\dotsc)_\frakb \al(\MF{u}_1,\dotsc)_{\alpha\frakb}, }.
\]
From this equation, if we set $\alpha = \fraka$ and multiply both sides by $\smfrac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)} \al(\MF{u}_1,\dotsc)_\fraka$, we further get
\[
\tag{XXVIII.}
  \frac{ \partial\biggl( \dfrac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka) }
         \al^2(\MF{u}_1,\dotsc)_\fraka \biggr) }
       { \partial \MF{u}_\frakb }
= \frac{ \partial\biggl( \dfrac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb) }
         \al^2(\MF{u}_1,\dotsc)_\frakb\biggr)}
       { \partial \MF{u}_\fraka }.
\]

The functions introduced above,
\[
            \al (\MF{u}_1, \dotsc)_\alpha, \quad
  \overline{\al}(\MF{u}_1, \dotsc)_\alpha, \quad
            \al (\MF{u}_1, \dotsc)_{\alpha\beta},
\]
can all be expressed algebraically in terms of $x_1$, $x_2$, $\dotsc,~x_\varrho$ (by formulas XVI, XX, XXIV). There must therefore be as many algebraic relations among them as there are functions, less $\varrho$. These will be worked out and brought together in the following §.

\Sect{5}{§~5}{Algebraic relations among the \Auth{Abel}ian functions and their first derivatives.}{§ 5 Algebraic relations among the Abelian functions and their first derivatives}

\indent For brevity, let us set
\[
\al(\MF{u}_1,\dotsc)_\alpha = \MF{p}_\alpha \quad
\overline{\al}(\MF{u}_1,\dotsc)_\alpha = \pbar_\alpha \quad
\al(\MF{u}_1,\dotsc)_{\alpha\beta} = \MF{p}_{\alpha\beta};
\]
then the following theorems hold.

\Subsection{I} \textit{The remaining squares of the quantities $\MF{p}_\alpha$ can be expressed linearly in terms of any $\varrho$ of those squares}.

For if we put $x = a_\beta$ in formula (XVIII) of the preceding §, with $\beta$ not among the numbers $\alpha_1$, $\alpha_2$, $\dotsc,~\alpha_\varrho$, then, taking (XVI) into account, we get
\[
\frac{l_\beta}{\MF{R}_1(a_\beta)} \centerdot \MF{p}^2_\beta
= 1 - \sum\Biggl\{
  \Underset{\alpha =\alpha_1, \alpha_2, \dotsc, \alpha_\varrho}
           {\frac{l_\alpha}{\MF{R}'_1(a_\alpha)}
            \centerdot \frac{\MF{p}^2_\alpha}{a_\alpha - a_\beta}}
  \Biggr\}.
\]

\Subsection{II} \textit{In the same way, given any $\varrho$ of the quantities}
\[
\MF{p}^2_\gamma, \quad \MF{p}^2_{1\gamma}, \quad \MF{p}^2_{2\gamma}, \quad \dotsc, \quad \MF{p}^2_{(2\varrho+1)\gamma}
\]
\textit{(with $\MF{p}_{\gamma\gamma}$ omitted), we can express the rest linearly in terms of them by the formulas} \Pg{319}
\begin{align*}
  \MF{A}_0 \MF{p}^2_\gamma
  &= \frac{\MF{R}'(a_\gamma)}{l_\gamma \MF{R}_1(a_\gamma)}
   - \sum_\alpha \Biggl\{
     \frac{l_\alpha}{\MF{R}'_1(a_\alpha)} \MF{p}^2_{\alpha\gamma}
   \Biggr\},
\\[1ex]
  \frac{(a_\gamma - a_\beta)\, l_\beta}{\MF{R}_1(a_\beta)}
     \MF{p}^2_{\beta\gamma}
  &= \MF{A}_0 \MF{p}^2_\gamma + \sum_\alpha \Biggl\{
     \frac{a_\gamma - a_\alpha}{a_\beta - a_\alpha}
     \centerdot \frac{l_\alpha}{\MF{R}'_1(a_\alpha)}
     \MF{p}^2_{\alpha\gamma}
   \Biggr\}
\\
  &= \frac{\MF{R}'(a_\gamma)}{l_\gamma \MF{R}_1(a_\gamma)}
   + \sum_\alpha \Biggl\{
     \frac{a_\gamma - a_\beta}{a_\beta - a_\alpha}
     \centerdot \frac{l_\alpha}{\MF{R}'_1(a_\alpha)}
     \MF{p}^2_{\alpha\gamma}
   \Biggr\},
\end{align*}
\textit{in which the summation sign refers to the same values of $\alpha$ as in (I), and neither $\gamma$ nor $\beta$ may be among them.}

By the equation
\[
\psi(x_\fraka) = -\sqrt{ \MF{R}(x_\fraka)} \quad (\fraka=1, 2, \dotsc, \varrho),
\]
the function $\MF{R}(x)-\psi^2(x)$ vanishes for $x=x_1$, $x_2$, $\dotsc,~x_\varrho$ and is therefore divisible by $\varphi(x)$. Now if we set
\[
\psi_\gamma(x)
  = \frac{\pbar_\gamma\, \varphi(x)
          - \MF{p}_\gamma\, \psi(x)}{x - a_\gamma},
\]
the numerator of this expression vanishes for $x=a_\gamma$ (by formula XVI of the preceding §), so $\psi_\gamma(x)$ is an integral function of degree $(\varrho-1)$. Then we have
\begin{gather*}
  \MF{p}^2_\gamma \MF{R}(x) - (x-a_\gamma)^2 \psi^2_\gamma(x)
\\
  {} = \MF{p}^2_\gamma \bigl(\MF{R}(x) - \psi^2(x)\bigr)
  + \pbar_\gamma \varphi(x)\,
    \bigl(2\MF{p}_\gamma \psi(x) - \pbar_\gamma \varphi(x) \bigr),
\end{gather*}
so the expression on the left of this equation is likewise divisible by $\varphi(x)$, and by $x-a_\gamma$ as well. We can therefore set
\[
\MF{p}^2_\gamma\frac{\MF{R}(x)}{x-a_\gamma} - (x-a_\gamma)\, \psi^2_\gamma(x)
  = \varphi(x)\, \varphi_\gamma(x),
\]
where $\varphi_\gamma(x)$ then denotes an integral function of degree $\varrho$. Now if we take $x=a_\alpha$, assuming $\alpha\gtrless\gamma$, we get (by formula XVI of the preceding §)
\[
\varphi_\gamma(a_\alpha)
  = (a_\gamma - a_\alpha)\, l_\alpha \MF{p}^2_{\alpha\gamma},
\]
since
\[
\psi_\gamma(a_\alpha) = l_\alpha \MF{p}_\alpha \MF{p}_{\alpha\gamma}.
\]
Further, for $x=a_\gamma$ we get
\[
\varphi_\gamma(a_\gamma) = \frac{\MF{R}'(a_\gamma)}{l_\gamma}.
\]
If we note, in addition, that the coefficient of the highest term of $\varphi_\gamma(x)$ is equal to $\MF{A}_0 \MF{p}^2_\gamma$ and hence that we have \Pg{320}
\begin{align*}
   \frac{\varphi_\gamma(x)}{\MF{R}_1(x)}
&= \MF{A}_0 \MF{p}^2_\gamma
 + \sum_\alpha
   \frac{\varphi_\gamma(a_\alpha)}{(x-a_\alpha)\,{\MF{R}'}_1(a_\alpha)}
\\
&= \MF{A}_0 \MF{p}^2_\gamma
 + \sum_\alpha
   \frac{a_\gamma - a_\alpha}{x - a_\alpha}
   \centerdot \frac{l_\alpha}{{\MF{R}'}_1(a_\alpha)} \MF{p}^2_{\alpha\gamma}\Sic{48},
\end{align*}
the relations to be proved follow by setting $x = a_\gamma$ and $x = a_\beta$.

\Subsection{III} \textit{Similar relations hold among the products in the list}
\[
\MF{p}_1\MF{p}_{1\gamma},\quad
\MF{p}_2\MF{p}_{2\gamma},\quad \dotsc,\quad
\MF{p}_{2\varrho+1}\MF{p}_{(2\varrho+1)\gamma}.
\]

For if in the equation
\[
  \frac{\psi_\gamma(x)}{\MF{R}_1(x)}
= \sum_\alpha \frac{\psi_\gamma(a_\alpha)}{(x-a_\alpha)\MF{R}'_1(a_\alpha)}
= \sum_\alpha \frac{ l_\alpha \MF{p}_\alpha \MF{p}_{\alpha\gamma} }
                   { (x - a_\alpha) \MF{R}'_1(a_\alpha) }
\]
we set $x = a_\beta$, we get
\[
\frac{l_\beta\Sic{49}}{\MF{R}_1(a_\beta)} \MF{p}_\beta  \MF{p}_{\beta\gamma}
  = \sum_\alpha    \frac{ l_\alpha \MF{p}_\alpha \MF{p}_{\alpha\gamma} }
                        { (a_\beta - a_\alpha) \MF{R}'_1(a_\alpha) }\;,
\]
where the same conditions apply to the numbers $\alpha$, $\beta$, $\gamma$ as in the preceding item.

\Subsection{IV} \textit{For any six functions $\MF{p}_\alpha$, $\MF{p}_\beta$, $\MF{p}_\gamma$, $\MF{p}_{\beta\gamma}$, $\MF{p}_{\gamma\alpha}$, $\MF{p}_{\alpha\beta}$, where $\alpha$, $\beta$, $\gamma$ must have distinct values, the relation}
\[
  (a_\beta  - a_\gamma)\MF{p}_\alpha \MF{p}_{\beta\gamma}
+ (a_\gamma - a_\alpha)\MF{p}_\beta  \MF{p}_{\gamma\alpha}
+ (a_\alpha - a_\beta )\MF{p}_\gamma \MF{p}_{\alpha\beta} = 0,
\]
\textit{or}
\[
\MF{p}_{\alpha\beta}
  = \frac{ (a_\gamma - a_\beta) \MF{p}_\alpha \MF{p}_{\beta\gamma}
         - (a_\gamma - a_\alpha)\MF{p}_\beta  \MF{p}_{\alpha\gamma} }
         { (a_\alpha - a_\beta) \MF{p}_\gamma },
\]
\textit{holds}.

For we have (by formula XXIV of the preceding §)
\begin{align*}
   \frac{(a_\alpha - a_\beta) \MF{p}_{\alpha\beta}}{\MF{p}_\alpha\MF{p}_\beta}
&= \frac{ \pbar_\beta  }{ \MF{p}_\beta  }
 - \frac{ \pbar_\alpha }{ \MF{p}_\alpha }\;,
\\
   \frac{(a_\beta  - a_\gamma)\MF{p}_{\beta\gamma}}{\MF{p}_\beta \MF{p}_\gamma}
&= \frac{ \pbar_\gamma }{ \MF{p}_\gamma }
 - \frac{ \pbar_\beta  }{ \MF{p}_\beta  }\;,
\\
  \frac{(a_\gamma - a_\alpha)\MF{p}_{\gamma\alpha}}{\MF{p}_\gamma\MF{p}_\alpha}
&= \frac{ \pbar_\alpha }{ \MF{p}_\alpha }
 - \frac{ \pbar_\gamma }{ \MF{p}_\gamma }.
\end{align*}
Adding these equations gives the stated relation at once.

\Subsection{V} \textit{Finally we get the following equations, in which}
\[
\fraka' \quad\text{is to denote any one of the numbers}\quad
    \varrho+1, \varrho+2, \dotsc, 2\varrho+1:
\]
\Pg{321}
\begin{align*}
\pbar_\fraka
&= \sum_\frakb \frac{ \partial\MF{p}_\fraka }{ \partial\MF{u}_\frakb }
 = (a_{\fraka'} - a_\fraka) \MF{p}_{\fraka'} \MF{p}_{\fraka\fraka'}
   + {\sum_\frakb}' \Biggl\{
     \Underset{(\frakb \gtrless \fraka)}
       {\frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
       \centerdot \frac{a_\fraka - a_\frakb}{a_\frakb - a_{\fraka'}}
       \MF{p}_\frakb \MF{p}_{\fraka\frakb}
       }
     \Biggr\},
\\[1ex]
\frac{\partial \MF{p}_\fraka}{\partial \MF{u}_\fraka}
&= (a_{\fraka'} - a_\fraka) \MF{p}_{\fraka'} \MF{p}_{\fraka\fraka'}
   + {\sum_\frakb}' \Biggl\{
     \Underset{(\frakb \gtrless \fraka)}
       {\frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
       \centerdot \frac{a_\fraka - a_{\fraka'}}{a_\frakb - a_{\fraka'}}
       \MF{p}_\frakb \MF{p}_{\fraka\frakb}
       }
     \Biggr\},
\\[1ex]
\pbar_{\fraka'}
&= \sum_\frakb \frac{\partial\MF{p}_{\fraka'}}{\partial \MF{u}_\frakb}
 = \sum_\frakb \Biggl\{
     \frac{-\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
       \MF{p}_\frakb \MF{p}_{\fraka'\frakb}
     \Biggr\}.
\end{align*}

For we have (formula XXVII of the preceding \S)
\[
\frac{\partial\MF{p}_\alpha}{\partial\MF{u}_\frakb}
  = -\frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
    \MF{p}_\frakb \MF{p}_{\alpha\frakb}
  \qquad (\frakb \gtrless \alpha).
\]
Setting $\alpha = \fraka'$ in this gives the third of the preceding equations at once. From (VI), however, if we take $x = a_{\fraka'}$ and write $\frakb$ in place of $\fraka$, we get
\[
\MF{p}^2_{\fraka'}
  = 1 - \sum_\frakb
  \Biggl\{
    \frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
      \centerdot \frac{\MF{p}^2_\frakb}{a_{\fraka'} - a_\frakb}
  \Biggr\}.
\]
Differentiating this with respect to $\MF{u}_\fraka$ gives
\[
\MF{p}_{\fraka'} \MF{p}_{\fraka\fraka'}
  = \frac{\dfrac{\partial \MF{p}_\fraka}{\partial \MF{u}_\fraka}}
         {a_{\fraka'} - a_\fraka}
    - {\sum_\frakb{}}' \Biggl\{
        \frac{\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}
        \centerdot \frac{\MF{p}_\frakb\MF{p}_{\fraka\frakb}}{a_{\fraka'} - a_\frakb}
      \Biggr\},
\qquad (\frakb \gtrless \fraka),
\]
from which the second equation follows, and then from the second, the first.

\Subsection{VI} \textit{Of the preceding relations, the following may be singled out, in which, for brevity, one denotes}
\[
2\varrho +      1 \quad\text{by}\quad \fraka_0,\quad
 \varrho + \fraka \quad\text{by}\quad \fraka',\quad
 \varrho + \frakb \quad\text{by}\quad \frakb'.
\]
\[
\tag{1.}
\al^2(\MF{u}_1,\dotsc)_{\fraka_0}
  = 1 - \sum_\fraka \Biggl\{
    \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
    \centerdot \frac{ \al^2(\MF{u}_1,\dotsc)_\fraka}{a_{\fraka_0} - a_{\fraka} }
  \Biggr\}
\]
\[
\tag{2.}
\al^2(\MF{u}_1,\dotsc)_{\fraka'}
  = 1 - \sum_\fraka \Biggl\{
    \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
    \centerdot \frac{\al^2(\MF{u}_1,\dotsc)_\fraka}{a_{\fraka'} - a_\fraka}
  \Biggr\}
\]
\[
\tag{3.}
\MF{A}_0 \al^2(\MF{u}_1,\dotsc)_{\fraka_0}
  = \frac{\MF{Q}'(a_{\fraka_0})}{\MF{P}(a_{\fraka_0})} +
    \sum_\fraka \Biggl\{
    \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
    \al^2(\MF{u}_1,\dotsc)_{\fraka_0\fraka}
  \Biggr\}
\]
\begin{align*}
\tag{4.}
(a_{\fraka_0} - a_{\fraka'}) &\al^2(\MF{u}_1,\dotsc)_{\fraka_0 \fraka'}
\\
&=
  \MF{A}_0 \al^2(\MF{u}_1,\dotsc)_{\fraka_0} - \sum_\fraka \Biggl\{
  \frac{a_{\fraka_0} - a_\fraka}{a_{\fraka'} - a_\fraka}
  \centerdot \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
  \al^2(\MF{u}_1,\dotsc)_{\fraka_0\fraka}
  \Biggr\}
\\
&=\frac{\MF{Q}'(a_{\fraka_0}) }{\MF{P}(a_{\fraka_0})} -
  \sum_\fraka \Biggl\{\frac{a_{\fraka_0} - a_{\fraka'}}{a_{\fraka'} - a_\fraka}
  \centerdot \frac{\MF{Q}(a_\fraka) }{\MF{P}'(a_\fraka)}
  \al^2(\MF{u}_1,\dotsc)_{\fraka_0\fraka} \Biggr\}
\end{align*}
\Pg{322}
\[
\tag{5.}
\al(\MF{u}_1, \dotsc)_{\fraka'} \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka'}
  = \sum_\fraka \Biggl\{
      \frac{ \MF{Q}(a_{\fraka}) }{ \MF{P}'(a_{\fraka}) }
      \centerdot \frac{ \al(\MF{u}_1, \dotsc)_\fraka
                   \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka}}
                 { a_\fraka - a_{\fraka'}   }
      \Biggr\}
\]
\begin{multline}
\tag{6.}
  \al(\MF{u}_1, \dotsc)_{\fraka_0} \al(\MF{u}_1, \dotsc)_{\fraka\frakb} \\
  = \frac{ ( a_{\fraka_0} - a_\frakb )
    \al(\MF{u}_1, \dotsc)_\fraka \al(\MF{u}_1, \dotsc)_{\fraka_0\frakb}
  - ( a_{\fraka_0} - a_\fraka )
    \al(\MF{u}_1, \dotsc)_\frakb \al(\MF{u}_1, \dotsc)_{\fraka_0\fraka}}
       { a_\fraka - a_\frakb }
\end{multline}
\begin{multline}
\tag{7.}
  \al(\MF{u}_1, \dotsc)_{\fraka_0} \al(\MF{u}_1, \dotsc)_{\fraka'\frakb} \\
  = \frac{ ( a_{\fraka_0} - a_\frakb )
    \al(\MF{u}_1, \dotsc)_{\fraka'} \al(\MF{u}_1, \dotsc)_{\fraka_0 \frakb}
  - ( a_{\fraka_0} - a_{\fraka'} )
    \al(\MF{u}_1, \dotsc)_\frakb    \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka'}}
       { a_{\fraka'} - a_\frakb}
\end{multline}
\begin{multline}
\tag{8.}
  \al(\MF{u}_1, \dotsc)_{\fraka_0} \al(\MF{u}_1, \dotsc)_{\fraka' \frakb'} \\
  = \frac{ ( a_{\fraka_0} - a_{\frakb'} )
    \al(\MF{u}_1, \dotsc)_{\fraka'} \al(\MF{u}_1, \dotsc)_{\fraka_0 \frakb'}
  - ( a_{\fraka_0} - a_{\fraka'} )
    \al(\MF{u}_1, \dotsc)_{\frakb'} \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka'}}
       { a_{\fraka'} - a_{\frakb'} }
\end{multline}
\[
\tag{9.}
\left\{ \begin{aligned}
  \frac{ \partial \al(\MF{u}_1, \dotsc)_\fraka }{ \partial \MF{u}_\frakb }
  &= -\frac{ \MF{Q}(a_\frakb) }{ \MF{P}'(a_\frakb) }
    \al(\MF{u}_1, \dotsc)_\frakb \al(\MF{u}_1, \dotsc)_{\fraka \frakb}
    \qquad (\frakb \gtrless \fraka)
\\[1ex]
  \frac{ \partial \al(\MF{u}_1, \dotsc )_{\fraka_0} }
       { \partial \MF{u}_\frakb }
  &= -\frac{ \MF{Q}(a_\frakb) }{ \MF{P}'(a_\frakb) }
    \al(\MF{u}_1, \dotsc)_\frakb \al(\MF{u}_1, \dotsc)_{\fraka_0 \frakb}
\\[1ex]
  \frac{ \partial \al(\MF{u}_1, \dotsc)_{\fraka'} }
       { \partial \MF{u}_\frakb }
&= -\frac{ \MF{Q}(a_\frakb) }{ \MF{P}'(a_\frakb) }
   \al(\MF{u}_1, \dotsc)_\frakb
   \al(\MF{u}_1, \dotsc)_{\fraka' \frakb}
\\[1ex]
  \frac{ \partial \al(\MF{u}_1, \dotsc)_\fraka }
       { \partial \MF{u}_\fraka }
&= (a_{\fraka_0} - a_\fraka)
   \al(\MF{u}_1, \dotsc)_{\fraka_0} \al(\MF{u}_1, \dotsc)_{\fraka_0 \fraka }
\\
&-{\sum_\frakb}'
  \Underset{(\frakb \gtrless \fraka)}
           { \Biggl\{
      \frac{ \MF{Q}(a_{\frakb}) }{ \MF{P}'(a_{\frakb}) }
      \centerdot \frac{ a_\fraka - a_{\fraka_0} }
                 { a_{\fraka_0} - a_\frakb }
      \al(\MF{u}_1, \dotsc )_\frakb
      \al(\MF{u}_1, \dotsc )_{\fraka\frakb} \Biggr\}
  }.
\end{aligned} \right.
\]
Of these equations, nos.\ (1, 2, 3, 4, 5) follow from (I, II, III) if we set $\MF{R}_1(x) = \MF{P}(x)$ in those relations; nos.\ (6, 7, 8) are the relations (IV) when we take $\gamma = \fraka_0$, and those under no.\ (9) are found in (XXVII) of the preceding \S\ and in (V). As we see at once, they give as many relations among the functions $\al(\MF{u}_1, \dotsc)_\alpha$, $\al(\MF{u}_1, \dotsc)_{\alpha\beta}$ and the first derivatives of $\al(\MF{u}_1, \dotsc)_\alpha$ as are needed to express all these quantities algebraically in terms of
\[
\al(\MF{u}_1, \dots )_1 \qquad \al(\MF{u}_1, \dots )_2 \qquad \dots \qquad \al(\MF{u}_1, \dots )_{\varrho}
\]
(for which any $\varrho$ other functions $\al(\MF{u}_1, \dotsc)_\alpha$ could be substituted), without the arguments $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ themselves appearing in the formulas in question. It follows at once that the higher derivatives of the \Auth{Abel}ian functions can also be expressed algebraically in terms of any $\varrho$ of those functions.

\Sect{6}{\Pg{323}§~6}{The \Auth{Abel}ian integrals as functions.}{§ 6 The Abelian integrals as functions}

The integral
\[
\int \Biggl\{
   \frac{\MF{F}(x_1)\, dx_1}{\sqrt{ \MF{R}(x_1) }}
 + \frac{\MF{F}(x_2)\, dx_2}{\sqrt{ \MF{R}(x_2) }}
 + \dotsb
 + \frac{\MF{F}(x_\varrho)\, dx_\varrho}{\sqrtRx}
\Biggr\},
\]
where $\MF{F}(x)$ is to denote an arbitrary rational function of $x$, becomes a function of the arguments $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ when we express $x_1$, $x_2$, $\dotsc,~x_\varrho$, $\sqrt{ \MF{R}(x_1)}$, $\sqrt{ \MF{R}(x_2)}$, $\dotsc,~\sqrtRx$ in terms of them by means of the formulas of \Go{\Here-s-4}{§~4}. We may call it an ``\Defn{Abelian \Example{2}integral, as a function}'' of these arguments, and we will now examine its analytic character more closely.

As will be shown below, every function included in the preceding formula can be reduced to a single one, which we will denote by
\[
\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
  \quad\text{or, more briefly,}\quad \Al(\MF{u}_1, \dotsc)
\]
and define by the following equation,
\[
\tag{1.}
d\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
  = \sum \frac{1}{2}\, \frac{\sqrt{\MF{R}(a)}}{\MF{P}(a)}
    \centerdot \frac{\MF{P}(x_\fraka)}{x_\fraka - a}
    \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}},
\]
with the further stipulation that $\Al(\MF{u}_1, \dotsc)$ take the value zero when $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ all vanish. The constant $a$ may take any value other than $a_1$, $a_2$, $\dotsc,~a_{2\varrho + 1}$, and the sign of the radical $\sqrt{\MF{R}(a)}$ may also be chosen arbitrarily. If we need to include $a$ in the notation for the function just defined, we will write it as $\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho;\, a)$.

First take the quantities $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ so small that not only are $x_1$, $x_2$, $\dotsc,~x_\varrho$ in the neighborhoods of $a_1$, $a_2$, $\dotsc,~a_\varrho$ in that order, and hence expressible, along with $\sqrt{\MF{R}(x_1)}$, $\sqrt{\MF{R}(x_2)}$, $\dotsc,~\sqrtRx$, by the infinite series (4,~5) of \Go{\Here-s-1}{§~1}, but the differences $x_1 - a_1$, $x_2 - a_2$, $\dotsc,~x_\varrho - a_\varrho$ are also smaller in absolute value than $a - a_1$, $a - a_2$, $\dotsc,~a - a_\varrho$ in that order. Then since
\[
\frac{\MF{P}(x_\fraka)}{x_\fraka - a}
  = \frac{x_\fraka - a_\fraka}{x_\fraka - a}
    \centerdot \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\fraka}
\]
and
\begin{align*}
   \frac{x_\fraka - a_\fraka}{x_\fraka - a}
&= \frac{x_\fraka - a_\fraka}{a_\fraka - a}
   \Biggl\{ 1
 + \biggl( \frac{x_\fraka - a_\fraka}{a - a_\fraka} \biggr)
 + \biggl( \frac{x_\fraka - a_\fraka}{a - a_\fraka} \biggr)^2
 + \dotsb \Biggr\}
\\[1ex]
&= \frac{\MF{Q}(a_\fraka)\centerdot s^2_\fraka }
        { (a_\fraka - a) \MF{P}'(a_\fraka) }
   \Underset{\frakm = 1\dots\infty}
     {\Biggl\{ 1 + \mathbf{S}
                     \biggl(\frac{ \MF{Q}(a_\fraka)}
                                 {(a - a_\fraka) \MF{P}'(a_\fraka)}
                     \biggr)^\frakm\Sic{50}     \centerdot s^{2\frakm}_\fraka \Biggr\},},
\end{align*}
\Pg{324}
\[
\frac{1}{2}\, \frac{\MF{P}(x_\fraka)}{x_\fraka - a_\fraka}
  \centerdot \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka) }}
  = \bigl( 1 + (\fraka, \fraka)_1 s^2_\fraka
             + (\fraka, \fraka)_2 s^4_\fraka + \dotsb\bigr)\, ds_\fraka
  \quad (\Go{\Here-s-1}{§~1}),
\]
we get
\begin{align*}
\tag{2.}
  \Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
  &= \frac{\sqrt{ \MF{R}(a) }}{ \MF{P}(a) }
  \centerdot \bigl\{\mathbf{S}_3 + \mathbf{S}_5 + \dotsb
             + \mathbf{S}_{2\frakm+1} + \dotsb \bigr\}
\\[1ex]
\notag
  &= \frac{\sqrt{ \MF{R}(a) }}{ \MF{P}(a) }
  \centerdot \bigl\{\frakU_3 + \frakU_5 + \dotsb
             + \frakU_{2\frakm+1} + \dotsb \bigr\},
\end{align*}
where $\mathbf{S}_{2\frakm+1}$ denotes a homogeneous integral function of degree $(2\frakm+1)$ in $s_1$, $s_2$, $\dotsc,~s_\varrho$ and $\frakU_{2\frakm+1}$ denotes such a function in $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$. The coefficients of $\mathbf{S}_{2\frakm+1}$, $\frakU_{2\frakm+1}$ are formed rationally from $a$, $a_1$, $a_2$, $\dotsc,~a_\varrho$ and the coefficients of $\MF{Q}(x)$. Expanded in descending powers of $a$, $\mathbf{S}_{2\frakm+1}$, $\frakU_{2\frakm+1}$ begin with terms multiplied by $a^{-\frakm}$.

But now, if by
\[
\begin{array}{cccc}
  \MF{u}'_\fraka, & \MF{u}''_\fraka, & \dotsc, & \MF{u}^{(2\mu)}_\fraka \\[1ex]
  x'_\fraka, & x''_\fraka, & \dotsc, & x^{(2\mu)}_\fraka \\[1ex]
  \sqrt{\vphantom{\big|}\MF{R}(x'_\fraka)}, &
  \sqrt{\vphantom{\big|}\MF{R}(x''_\fraka)}, & \dotsc, &
  \sqrt{\vphantom{\big|}\MF{R}(x^{(2\mu)}_\fraka)} \\[0.5ex]
  \MF{M}(x), & \MF{N}(x), & \multispan{2}{\qquad$\varphi(x)$} \\
  x_\fraka,  & \sqrt{\vphantom{\big|}\MF{R}(x_\fraka)} & &
\end{array}
\]
we again mean the same quantities as in \Go{\Here-s-2}{§~2}, \Auth{Abel}'s theorem gives not only equation (6) set out there but also the following one:
\begin{multline}
\tag{3.}
\sum_\fraka \frac{1}{2}\, \Biggl\{
   \frac{\sqrt{ \MF{R}(a) }}{\MF{P}(a)} \centerdot
   \frac{\MF{P}(x'_\fraka)}{x'_\fraka - a} \centerdot
   \frac{dx'_\fraka}{\sqrt{ \MF{R}(x'_\fraka) }}
 + \frac{\sqrt{ \MF{R}(a) }}{\MF{P}(a)} \centerdot
   \frac{\MF{P}(x''_\fraka)}{x''_\fraka - a} \centerdot
   \frac{dx''_\fraka}{\sqrt{\MF{R}(x''_\fraka)}} + \dotsb \Biggr\}
\\[1ex]
{} = \sum_\fraka \Biggl\{
  \frac{1}{2}\, \frac{\sqrt{ \MF{R}(a) }}{\MF{P}(a)} \centerdot
  \frac{\MF{P}(x_\fraka)}{x_\fraka-a} \centerdot
  \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka) }} \Biggr\}
  + \tfrac{1}{2}\, d \log \biggl(
  \frac{\MF{M}(a)\, \MF{P}(a) + \MF{N}(a) \sqrt{ \MF{R}(a) }}
       {\MF{M}(a)\, \MF{P}(a) - \MF{N}(a) \sqrt{ \MF{R}(a) }}
  \biggr)\;.
\end{multline}
Hence, if
\[
\MF{u}^{(\frakp)}_1, \quad \MF{u}^{(\frakp)}_2, \quad
\dotsc, \quad \MF{u}^{(\frakp)}_\varrho,
\]
where $\frakp$ denotes any one of the numbers $1$, $2$, $\dotsc,~2\mu$, are taken so small that the series on the right of equation (2) converge when we put these quantities there in place of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, we have
\begin{multline}
  \tag{4.}
  \sum\Biggl\{\frac{1}{2}\,
  \frac{\sqrt{ \MF{R}(a) }}{\MF{P}(a)} \centerdot
  \frac{\MF{P}(x_\fraka)}{x_\fraka - a} \centerdot
  \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka) }} \Biggr\}
\\
{} = d\Al(\MF{u}'_1, \dotsc) + d\Al(\MF{u}''_1, \dotsc) + \dotsb +
  \tfrac{1}{2} d\log \biggl(
  \frac{\MF{M}(a)\, \MF{P}(a) - \MF{N}(a)\, \sqrt{ \MF{R}(a) }}
       {\MF{M}(a)\, \MF{P}(a) + \MF{N}(a)\, \sqrt{ \MF{R}(a) }}
  \biggr)\;.
\end{multline}
Now let us set, as in \Go{\Here-s-4}{§~4},
\[
  \MF{u}'_\fraka
= \MF{u}''_\fraka = \dots
= \MF{u}^{(2\mu)}_\fraka = \frac{\MF{u}_\fraka}{2\mu}\;,
\]
\Pg{325} and take $\mu$ large enough that not only do the infinite series in the expressions given there for $\al(\MF{u}_1, \dotsc)_1$, $\al(\MF{u}_1, \dotsc)_2$, and so on, and for $\MF{M}(x, \MF{u}_1, \dotsc)$, $\MF{N}(x, \MF{u}_1, \dotsc)$ converge, but so does the series for $\Al\biggl(\dfrac{\MF{u}_1}{2\mu},\dotsc\biggr)$. The quantities
\[
x_1, \quad x_2, \quad \dotsc, \quad x_\varrho, \quad \sqrt{ \MF{R}(x_1)}, \quad
\sqrt{ \MF{R}(x_2)}, \quad \dotsc, \quad \sqrtRx
\]
in equation (4) then become those determined by equations (III, XI) of the § just cited, and integrating gives
\begin{multline}
\tag{5.}
\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
= 2\mu\Al\biggl(\frac{\MF{u}_1}{2\mu}, \frac{\MF{u}_2}{2\mu}, \dotsc,
                \frac{\MF{u}_\varrho}{2\mu}\biggr)
\\
{} + \tfrac{1}{2} \log \biggl(
  \frac{ \MF{M}(a, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)\, \MF{P}(a)
       - \MF{N}(a, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho) \sqrt{ \MF{R}(a) }}
       { \MF{M}(a, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)\, \MF{P}(a)
       + \MF{N}(a, \MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho) \sqrt{ \MF{R}(a) }}
\biggr)\;.
\end{multline}
No constant need be added after integration, since the function whose logarithm occurs in this equation reduces to unity when $\MF{u}_1$, $\MF{u}_2$, $\dots \MF{u}_\varrho$ all vanish, as can be seen from the expressions for $\MF{M}(x)$, $\MF{N}(x)$ given under (26, \Go{\Here-s-3}{§~3})\Sic{51}.

If we set
\[
\tag{6.}
\frac{ \MF{M}(a, \MF{u}_1, \dotsc)\, \MF{P}(a)
     - \MF{N}(a, \MF{u}_1, \dotsc) \sqrt{ \MF{R}(a) }}
     { \MF{M}(a, \MF{u}_1, \dotsc)\, \MF{P}(a)
     + \MF{N}(a, \MF{u}_1, \dotsc) \sqrt{ \MF{R}(a) }}
  \centerdot \Powfr{e}{4\mu\Al\Bigl(\fnfrac{\MF{u}_1}{2\mu}, \dotsc \Bigr)}
= \overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho),
\]
then
\[
\tag{7.}
\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
= \tfrac{1}{2}\log\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho),
\]
and $\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)$ denotes a single-valued function of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ that, if any bounds are set which the absolute values of these variables are not to exceed, can be expressed as a fraction whose numerator and denominator can be expanded in convergent series in positive integral powers of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$. For sufficiently small values of the arguments we have
\[
\tag{8.}
\overline{\Al}(\MF{u}_1\Sic{52}, \MF{u}_2,\dotsc, \MF{u}_\varrho) =
\Pow{e}{2(\frakU_3 + \frakU_5 + \dotsb + \frakU_{2\frakm+1} + \dotsb)
\fnfrac{\sqrt{\MF{R}(a)}}{\MF{P}(a)}},
\]
from which it is easy to prove, in just the same way as for the functions $\varphi(\MF{u}_1,\dotsc)_\alpha$ in \Go{\Here-s-4}{§~4}, that the value of $\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)$, though the number $\mu$ occurs in the expression for this function given by formula~(6), is nevertheless quite independent of that number. We therefore have the following theorem:

\textit{There is a single-valued function $\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)$ of the unrestrictedly variable quantities $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ that satisfies the differential equation} \Pg{326}
\[
\tfrac{1}{2} d\log\overline{\Al}(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
= \sum \Biggl\{
  \frac{1}{2}\, \frac{\sqrt{ \MF{R}(a) }}{ \MF{P}(a)}
    \centerdot \frac{ \MF{P}(x_\fraka)}{x_\fraka - a}
    \centerdot \frac{dx_\fraka}{\sqrt{ \MF{R}(x_\fraka) }}
  \Biggr\},
\]
\textit{in which $x_1$, $x_2$, $\dotsc,~x_\varrho$, $\sqrt{ \MF{R}(x_1)}$, $\sqrt{ \MF{R}(x_2)}$, $\dotsc,~\sqrtRx$ are the functions of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ determined by equations {\upshape(III, XI)} of \Go{\Here-s-4}{§~4}, and that takes the value $1$ when all these variables vanish}.

Now if $\MF{F}(x)$ is an arbitrary rational function of $x$, we can always represent it as an aggregate of terms of the form
\[
\frac{\MF{A}}{(x-a)^m} \quad\text{and}\quad \MF{B}x^{m-1},
\]
where $m$ denotes a positive integer and $\MF{A}$, $\MF{B}$, $a$ denote constants. By distinguishing the values of $a$ for which $\MF{R}(a) = 0$ from those for which this is not the case, we may therefore take as the most general expression for $\MF{F}(x)$ the following:
\begin{align*}
\tag{9.}
  \MF{F}(x) &= \sum
  \Underset{\frakm=1\dots m_1}{\Biggl\{
    \frac{ \Atop{1}{\MF{A}}_\frakm }{ (x-\Atop{1}{a})^\frakm }
  \Biggr\}}
  + \sum
  \Underset{\frakm=1\dots m_2}{\Biggl\{
    \frac{ \Atop{2}{\MF{A}}_\frakm }{ (x-\Atop{2}{a})^\frakm }
  \Biggr\}} + \dotsb
\\[1ex]
&\quad{}+ \sum
   \Underset{\frakm=1\dots n_1}{\Biggl\{
    \frac{ \Atop{1}{\MF{B}}_\frakm }{ (x-a_1)^\frakm }
  \Biggr\}}
  + \sum
  \Underset{\frakm=1\dots n_2}{\Biggl\{
    \frac{ \Atop{2}{\MF{B}}_\frakm }{ (x-a_2)^\frakm }
  \Biggr\} } + \dotsb
\\[1ex]
&\quad{}+ \sum
  \Underset{\frakm=1\dots n}{\Bigl\{
    \MF{C}_\frakm\, x^{\frakm - 1}
  \Bigr\}},
\end{align*}
where $m_1$, $m_2$, $\dotsc,~n$, $n_1$, $n_2$, $\dots$ denote positive integers (zero excluded) and $\Atop{1}{\MF{A}}_\frakm$, $\Atop{2}{\MF{A}}_\frakm$, $\dotsc,~\Atop{1}{\MF{B}}_\frakm$, $\Atop{2}{\MF{B}}_\frakm$, $\dotsc,~\MF{C}_\frakm$, $\Atop{1}{a}$, $\Atop{2}{a}$, $\dotsc$ denote constants, with $\Atop{1}{a}$, $\Atop{2}{a}$, $\dotsc$ assumed not to be among the quantities $a_1$, $a_2$, $\dotsc,~a_{2\varrho+1}$, the roots of the equation $\MF{R}(x)=0$.

Now we have
\begin{align*}
\tag{10.}
  d\frac{ \sqrt{\MF{R}(x)} }{ (x-a)^{\frakm} }
&= \biggl( \frac{1}{2} \frac{ \MF{R}'(x) }{ (x-a)^\frakm }
        - \frakm\frac{ \MF{R}(x) }{ (x-a)^{\frakm+1} } \biggr)
   \frac{ dx }{ \sqrt{\MF{R}(x)} }
\\[1ex]
&= \sum
  \Underset{\frakr=0\dots(2\varrho+1)}{ \Biggl\{
    \Bigl( \frac{\frakr}{2} - \frakm \Bigr)\,
    \MF{R}^{(\frakr)}(a) (x-a)^{-\frakm+\frakr-1}
  \Biggr\} } \frac{dx}{\sqrt{ \MF{R}(x) }},
\end{align*}
if we set
\[
\MF{R}(x) = {\tsum}
  \Underset{\frakr = 0 \dots 2\varrho+1}{ \MF{R}^{(\frakr)}(a) (x-a)^\frakr }.
\]
Since $\MF{R}^{(0)}(a) = \MF{R}(a)$, this formula shows at once \Pg{327} that if $\MF{R}(a)$ is not zero, we can, by setting $\frakm = 1,\ 2,\dotsc,\ m - 1$, write
\[
\tag{11.}
  \frac{dx}{(x-a)^m \sqrt{\MF{R}(x)}} \quad\text{can be brought to the form}\quad
  \biggl( \frac{\MF{G}_0}{x-a} + \MF{G}_1(x)\biggr) \frac{dx}{\sqrt{\MF{R}(x)}}
+ d\centerdot \frac{\MF{G}_2(x) \sqrt{\MF{R}(x)}}{(x-a)^{m-1}},
\]
where $\MF{G}_0$ denotes a constant, while $\MF{G}_1(x)$ and $\MF{G}_2(x)$ denote integral functions of $x$, the first of degree $(2\varrho - 1)$ and the second of degree $(m - 2)$; for $m = 1$ we have $\MF{G}_0 = 1$, $\MF{G}_1(x) = 0$, $\MF{G}_2(x) = 0$.

But if we set $a = a_\alpha$, then $\MF{R}(a) = 0$ whereas $\bigl(\frac{1}{2}-\frakm\bigr) \MF{R}^{(1)}(a)$ is not zero, and formula~(10) makes it clear that by taking $\frakm = 1, 2, \dotsc, m$ this time we must get
\[
\tag{12.}
  \frac{dx}{(x-a_\alpha)^m \sqrt{ \MF{R}(x) }}
= \frac{\MF{G}_1(x)\, dx}{\sqrt{\MF{R}(x)}}
+ d \centerdot \frac{\MF{G}_2(x)\sqrt{\MF{R}(x)}}{(x-a_\alpha)^m},
\]
where $\MF{G}_1(x)$, $\MF{G}_2(x)$ are again integral functions, the first of degree $(2\varrho - 1)$ and the other of degree $(m - 1)$. In particular we have
\[
\tag{13.}
  \frac{1}{2}\, \frac{\MF{R}'(a_\alpha)\, dx}{(x-a_\alpha)\sqrt{ \MF{R}(x) }}
= \biggl(\frac{1}{2}\, \frac{\MF{R}'(x)}{x-a_\alpha}
       + \frac{1}{2}\, \frac{\MF{R}'(a_\alpha)}{x-a_\alpha}
       -               \frac{\MF{R} (x)}{(x-a_\alpha)^2}    \biggr)
  \frac{dx}{\sqrt{\MF{R}(x)}} - d\frac{\sqrt{\MF{R}(x)}}{x-a_\alpha}.
\]

Further, we have
\[
  d\left( x^{m-1} \sqrt{\MF{R}(x)}\, \right)
= \frac{ (m-1) x^{m-2} \MF{R}(x) + \tfrac{1}{2} x^{m-1} \MF{R}'(x) }{\sqrt{\MF{R}(x)}}\, dx,
\]
or, if we set
\[
\MF{R}(x) = {\tsum}
       \Underset{ \frakr=0 \dots 2\varrho+1}
                { \MF{A}_{\frakr} x^{2\varrho+1-\frakr} },
\]
\[
\tag{14.}
  d\left( x^{m-1} \sqrt{ \MF{R}(x) }\, \right)
= \sum
  \Underset{ \frakr=0 \dots 2\varrho+1 \rule{10pt}{0ex} }{
    \biggl( \Bigl( \varrho + m - \frac{\frakr+1}{2} \Bigr)\,
           \MF{A}_\frakr x^{2\varrho + m - \frakr - 1} \biggr) }
  \frac{dx}{\sqrt{\MF{R}(x)}}\;.
\]
Hence we have
\[
\tag{15.}
  \frac{x^{2\varrho - 1 + m}\, dx}{\sqrt{ \MF{R}(x) }}
= \frac{\MF{G}_1(x)\, dx}{\sqrt{ \MF{R}(x) }}
+ d\left( \MF{G}_2(x) \sqrt{ \MF{R}(x) }\, \right),
\]
where $\MF{G}_1(x)$, $\MF{G}_2(x)$ are likewise integral functions, the first of degree $(2\varrho - 1)$ and the other of degree $(m - 1)$.

It now follows at once from formulas (11, 12, 15) that the reduction
\begin{multline*}
\tag{16.}
  \frac{\MF{F}(x)\, dx}{\sqrt{ \MF{R}(x) }} \quad\text{can be brought to the form}\quad
  \Bigg( \frac{\Atop{1}{\MF{G}}_0}{x-\Atop{1}{a}}
       + \frac{\Atop{2}{\MF{G}}_0}{x-\Atop{2}{a}} + \cdots \Bigg)\,
  \frac{dx}{\sqrt{\MF{R}(x)}}
\\[1ex]
+ \frac{\Atop{2\varrho-1}{\MF{G}}\!(x)\, dx}{\sqrt{ \MF{R}(x) }}
+ d\left( \Bigl( \MF{G}_0(x) + \frac{\MF{G}(x)}{\MF{R}_0(x) H(x)} \Bigr)
  \sqrt{\MF{R}(x)} \right)
\end{multline*}
\Pg{328} can be carried out, where $\Atop{1}{\MF{G}}_0$, $\Atop{2}{\MF{G}}_0$, $\dotsc$ are constants,
\begin{alignat*}{4}
  \MF{H}(x) &= (x-\Atop{1}{a})^{m_1-1}&&(x-\Atop{2}{a})^{m_2-1} &&\ \dotsc,
  \\
  \MF{R}_0(x) &= (x-a_1)^{n_1} &&(x-a_2)^{n_2} &&\ \dotsc,
\end{alignat*}
and $\!\Atop{2\varrho-1}{\MF{G}}\!(x)$, $\MF{G}(x)$, $\MF{G}_0(x)$ are integral functions, the first of degree no higher than $(2\varrho - 1)$, the second of lower degree than $\MF{R}_0(x)$\ $\MF{H}(x)$, and the third reducing to zero when $n \leqq 2\varrho$, but of degree $(n - 2\varrho - 1)$ as soon as $n > 2\varrho$.

Further, we have
\[
  \frac{dx}{(x-a)\sqrt{\MF{R}(x)}} = \frac{\MF{P}(x)}{\MF{P}(a)} \centerdot
  \frac{dx}{(x-a)\sqrt{\MF{R}(x)}} - \frac{\MF{P}(x)-\MF{P}(a)}{(x-a)\MF{P}(a)}
\centerdot \frac{dx}{\sqrt{\MF{R}(x)}},
\]
where $\dfrac{\MF{P}(x)-\MF{P}(a)}{x-a}$ is an integral function of degree $(\varrho - 1)$; and if $f(x)$ denotes a function of degree $(2\varrho - 1)$, we can set
\[
f(x) = f_1(x)\, \MF{P}(x) + f_2(x),
\]
where $f_1(x)$, $f_2(x)$ are both of degree $(\varrho - 1)$, and
\[
f_2(x) = \sum\frac{f_2(a_\frakb)}{\MF{P}'(a_\frakb)}
\centerdot \frac{\MF{P}(x)}{x-a_\frakb}.
\]
It is clear, then, that we can also give the differential $\dfrac{\MF{F}(x)\, dx}{\sqrt{\MF{R}(x)}}$ the form
\begin{align*}
\tag{17.}
\frac{\MF{F}(x)\, dx}{\sqrt{\MF{R}(x)}}
&=  \MF{F}_1 \frac{\sqrt{\MF{R}(\Atop{1}{a})}}{2\MF{P}(\Atop{1}{a})} \centerdot
    \frac{\MF{P}(x)}{x-\Atop{1}{a}} \centerdot
    \frac{dx}{\sqrt{\MF{R}(x)}} +
    \MF{F}_2 \frac{\sqrt{\MF{R}(\Atop{2}{a})}}{2\MF{P}(\Atop{2}{a})} \centerdot
    \frac{\MF{P}(x)}{x-\Atop{2}{a}} \centerdot
    \frac{dx}{\sqrt{\MF{R}(x)}} + \dotsb
\\[1ex]
&\quad
  + \sum \Underset{\frakb = 1 \dots \varrho}
    {\biggl( \frac{1}{2}\, \MF{G}_\frakb
    \frac{x^{\frakb-1}\, \MF{P}(x)\, dx}{\sqrt{\MF{R}(x)}}\biggr)} +
    \sum \Underset{\frakb = 1 \dots \varrho}
    {\biggl( \frac{1}{2}\, \MF{H}_\frakb
    \frac{\MF{P}(x)}{x-a_\frakb} \centerdot
    \frac{dx}{\sqrt{\MF{R}(x)}} \biggr)}
\\[1ex]
&\ \ + d \left\{\biggl(
    \MF{G}_0(x) + \frac{\MF{G}(x)}{\MF{R}_0(x)\, \MF{H}(x)}\biggr)\sqrt{\MF{R}(x)}\right\},
\end{align*}
where $\MF{F}_1$, $\MF{F}_2$, $\dotsc,~\MF{G}_\frakb$, $\MF{H}_\frakb$ denote constants.

Equation (1.) now gives
\[
\tag{18.}
\sum_\fraka\Biggl\{\frac{1}{2}\,
  \frac{x^{\frakb-1}_\fraka \MF{P}(x_\fraka)\, dx_\fraka}
       {\sqrt{\MF{R}(x_\fraka)}}
  \Biggr\}
= d\, \biggl[
\frac{-\MF{P}(a)}{\sqrt{\MF{R}(a)}}
\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)
\biggr]_{a^{-\frakb}}\;,
\]
where $\biggl[\dfrac{-\MF{P}(a)}{\sqrt{\MF{R}(a)}} \Al(\MF{u}_1,\dotsc)\biggr]_{a^{-\frakb}}$ denotes the coefficient of $a^{-\frakb}$ in the expansion of the quantity in brackets that holds for very large values of $a$. We see from formulas (2, 6) that this coefficient (since
\[
\frac{\MF{N}(a, \MF{u}_1,\dotsc)}{\MF{M}(a, \MF{u}_1,\dotsc)} \centerdot
\frac{\sqrt{\MF{R}(a)}}{\MF{P}(a)} = 0
\quad\text{when}\quad a=\infty, \quad\text{and}
\]
\Pg{329} we therefore have, for all values of $a$ whose absolute value exceeds a certain bound,
\[
\begin{split}
  \frac{\MF{P}(a)}{2\sqrt{\MF{R}(a)}} \log\biggl(
    \frac{ \MF{M}(a, \MF{u}_1,\dotsc)\, \MF{P}(a)
         - \MF{N}(a, \MF{u}_1,\dotsc) \sqrt{\MF{R}(a)} }
         { \MF{M}(a, \MF{u}_1,\dotsc)\, \MF{P}(a)
         + \MF{N}(a, \MF{u}_1,\dotsc) \sqrt{\MF{R}(a)} } \biggr)
\\[1ex]
= -\mathbf{S} \Underset{\frakm=0\dots\infty}{\Biggl\{
    \frac{1}{2\frakm+1}
    \biggl( \frac{ \MF{N}(a, \MF{u}_1,\dotsc) }{ \MF{M}(a, \MF{u}_1,\dotsc) }
    \biggr)^{2\frakm+1}
    \biggl( \frac{\MF{Q}(a)}{\MF{P}(a)} \biggr)^\frakm \Biggr\}},
\end{split}
\]
as well as $\bigl($by (2.)$\bigr)$
\[
  \frac{2\mu\, \MF{P}(a)}{\sqrt{\MF{R}(a)}}\,
  \Al\biggl( \frac{\MF{u}_1}{2\mu},\dotsc \biggr)
= 2\mu\,\Underset{\frakm=0\dots\infty}{
    \mathbf{S}\biggl( \frakU
      \Bigl( a, \frac{\MF{u}_1}{2\mu},\dotsc \Bigr)_{2\frakm+3}
    \biggr)}\;,
\]
and the functions
\[
  \biggl( \frac{\MF{N}(a, \MF{u}_1,\dotsc)}{\MF{M}(a, \MF{u}_1,\dotsc)}
  \biggr)^{2\frakm+1}
  \biggl( \frac{\MF{Q}(a)}{\MF{P}(a)} \biggr)^\frakm, \qquad
  \frakU\biggl( a, \frac{\MF{u}_1}{2\mu}, \cdots
  \biggr)_{2\frakm+3}\;,
\]
which are rational in $a$, both start, when expanded in descending powers of $a$, with a term multiplied by $a^{-\frakm-1}$) \textit{is a single-valued odd function of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, which, for all values of these quantities whose absolute values do not exceed arbitrarily fixed bounds, can be represented as the quotient of two series that can be expanded in positive integral powers of these quantities.}

If we also take into account that
\[
   \tsum \left( f(x_\fraka) \sqrt{\MF{R}(x_\fraka)}\, \right)
= -\tsum        f(x_\fraka) \psi(x_\fraka),
\]
can be expressed rationally in terms of the coefficients of $\varphi(x)$ and $\psi(x)$ when $f(x)$ is an arbitrary rational function of $x$, then, on setting
\[
\tag{19.}
  \biggl[
    \frac{-\MF{P}(a)}{\sqrt{\MF{R}(a)}} \Al(\MF{u}_1,\dotsc)
  \biggr]_{a^{-\frakb}}
= \Al^{(\frakb)} (\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho),
\]
we find from (17.)
\begin{align*}
\tag{20.}
\int \sum \frac{ \MF{F}(x_\fraka)\, dx_\fraka }{ \sqrt{\MF{R}(x_\fraka)} }
&= \MF{F}_1 \Al(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho;\, \Atop{1}{a})
 + \MF{F}_2 \Al(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho;\, \Atop{2}{a}) + \cdots \\[-1ex]
&+ {\tsum}
   \left( \MF{G}_\frakb \mathfrak{Al^{(b)}}(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)
        + H_\frakb \MF{u}_\frakb \right)
\\[1ex]
&+ \mathfrak{F} \left( \al(\MF{u}_1,\dotsc)_\fraka,\ \overline{\al}(\MF{u}_1,\dotsc)_\fraka \right),
\end{align*}
where $\mathfrak{F}$ denotes a rational function of $\al(\MF{u}_1,\dotsc)_1$, $\overline{\al}(\MF{u}_1,\dotsc)_1$, and so on. We see, then, that indeed, as noted above, \textit{every Abelian integral, as a function, can be reduced to the one denoted by $\Al(\MF{u}_1, \MF{u}_2, \dotsc, \MF{u}_\varrho)$.}

\Pg{330} In deriving equation (8.) in \Go{\Here-s-4}{\S~4} we found the formula
\[
  \varphi'(x_\fraka)\, dx_\fraka
= -2 \sum_\frakb
  \frac{ \varphi(a_\frakb) \sqrt{\MF{R}(x_\fraka)}}
       {(x_\fraka-a_\frakb)\, \MF{P}'(a_\frakb)}\, d\MF{u}_\frakb,
\]
or
\[
  \frac{1}{2}\, \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
= - \sum_\frakb \frac{\varphi(a_\frakb)}{\MF{P}'(a_\frakb)}
  \centerdot \frac{d\MF{u}_\frakb}{(x_\fraka-a_\frakb)\, \varphi'(x_\fraka)}.
\]
Multiply both sides of this equation by $\smfrac{\MF{P}(x_\fraka)}{x_\fraka - a}$ and then sum over $\fraka$ to find
\[
  \sum \frac{1}{2}\,
  \frac{\MF{P}(x_\fraka)}{x_\fraka-a} \centerdot
  \frac{ dx_\fraka }{ \sqrt{\MF{R}(x_\fraka)} }
= - \sum_{\fraka,\frakb}
  \frac{\varphi(a_\frakb)}{\MF{P}'(a_\frakb)} \centerdot
  \frac{ \MF{P}(x_\fraka)\, d\MF{u}_\frakb }
       { (x_\fraka-a) (x_\fraka - a_\frakb)\, \varphi'(x_\fraka) }\;.
\]
But
\[
  \frac{\MF{P}(x)}{(x-a)\, \varphi(x)}
= \frac{\MF{P}(a)}{(x-a)\, \varphi(a)}
+ \sum \frac{\MF{P}(x_\fraka)}
            { (x_\fraka-a) (x-x_\fraka)\, \varphi'(x_\fraka)}\;,
\]
so for $x = a_{\frakb}$ we have
\[
\sum_\fraka
   \frac{\MF{P}(x_\fraka)}
        { (x_\fraka-a) (x_\fraka-a_\frakb)\, \varphi'(x_\fraka)}
= -\frac{\MF{P}(a)}{(a-a_\frakb)\, \varphi(a)}\;.
\]
Consequently
\[
  \sum \frac{1}{2}\, \frac{\MF{P}(x_\fraka)}{x_\fraka-a}
    \centerdot \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
= \sum \frac{\MF{P}(a)}{\varphi(a)}
    \centerdot \frac{\varphi(a_\frakb)}{\MF{P}'(a_\frakb)}
    \centerdot \frac{d\MF{u}_\frakb}{a-a_\frakb}\;,
\]
or, writing $\fraka$ for $\frakb$ on the right,
\begin{align*}
\tag{21.}
  \sum \frac{1}{2}\,
  \frac{\MF{P}(x_\fraka)}{x_\fraka - a} \centerdot
  \frac{dx_\fraka}{\sqrt{\MF{R}(x_\fraka)}}
&= \sum
  \frac{\MF{P}(a)}{\varphi(a)} \centerdot
  \frac{\varphi(a_\fraka)}{\MF{P}'(a_\fraka)} \centerdot
  \frac{d\MF{u}_\fraka}{a - a_\fraka}
\\[1ex]
&= \frac{\displaystyle \sum\Biggl\{
  -\frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
   \centerdot \frac{ \al^2(\MF{u}_1,\dotsc)_\fraka\, d\MF{u}_\fraka }
                   { a-a_\fraka }
   \Biggr\} }
   { 1 - \displaystyle\sum \Biggl\{
     \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
     \centerdot \frac{ \al^2(\MF{u}_1,\dotsc)_\fraka }{ a-a_\fraka }
   \Biggr\} }.
\end{align*}
It follows that
\[
\tag{22.}
  \frac{ \partial \Al(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho) }
       { \partial \MF{u}_\frakb }
= \frac{\sqrt{\MF{R}(a)}}{(a-a_\frakb)\, \MF{P}(a)} \centerdot
  \frac{ \dfrac{-\MF{Q}(a_\frakb)}{\MF{P}'(a_\frakb)}\Sic{55}\,
         \al^2(\MF{u}_1,\dotsc)_\frakb}
       { 1 - \displaystyle\sum\Biggl\{
         \frac{\MF{Q} (a_\fraka)}{\MF{P}'(a_\fraka)}
           \centerdot \frac{\al^2(\MF{u}_1,\dotsc)_\fraka}{a-a_\fraka}
       \Biggr\} }.
\]
Equation (21.) also shows that the partial derivatives of $\Al^{(1)}(\MF{u}_1,\dotsc)$, $\Al^{(2)}(\MF{u}_1,\dotsc)$, and so on are rational and integral functions of $\al(\MF{u}_1,\dotsc)_1$, $\al(\MF{u}_1,\dotsc)_2$, $\dotsc,~\al(\MF{u}_1,\dotsc)_\varrho$. In particular we have
\[
\tag{23.}
  \frac{ \partial \Al^{(1)}(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho) }
       { \partial \MF{u}_\fraka }
= \frac{\MF{Q}(a_\fraka)}{\MF{P}'(a_\fraka)}
  \al^2(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)_\fraka\;,
\]
\Pg{331} so that equation~(III.) of \Go{\Here-s-4}{\S~4}, whose roots are the quantities $x_1$, $x_2$, $\dotsc,~x_\varrho$, can also be written as follows:
\[
\tag{24.}
\sum \Biggl\{
\frac{\partial \Al^{(1)}(\MF{u}_1, \MF{u}_2,\dotsc, \MF{u}_\varrho)}
     {(x-a_\fraka)\, \partial\MF{u}_\fraka} \Biggr\} = 1.
\]
I will come back later to this remarkable form of the equation.

\setcounter{footnote}{0}\PaperStart{5}{Chapter two. Some general considerations on the representation of single-valued analytic functions by series; a digression on elliptic transcendents.}
\PartTitle{Chapter two.}{Some general considerations on the representation of single-valued analytic functions by series; a digression on elliptic transcendents.}
\Sect{7}{§~7}{}{§ 7 [Single-valued functions as quotients of power series that converge everywhere]}

The chief purpose of the investigations carried out in the preceding chapter is to arrive at a completely determinate \textit{definition}, applicable to arbitrary values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$, for the functions
\[
\al(\MF{u}_1,\dotsc)_\alpha \quad
\al(\MF{u}_1,\dotsc)_{\alpha\beta} \quad
\Al(\MF{u}_1,\dots;\, a) \quad
\Al^{(\fraka)}(\MF{u}_1, \dotsc),
\]
in terms of which, as has been shown, all \Auth{Abel}ian transcendents can be expressed, and to establish their analytic form to the extent needed for this purpose and for the developments that follow. The formulas given in \Go{\Here-s-4}{§~4} and \Go{\Here-s-6}{§~6} do indeed suffice completely for \textit{this} purpose, but not if the quantities in question are to be represented in a form that accords with their true analytic character and remains the same for all values of the arguments $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$. Such a form still has to be found.

The fact that the infinite series in formulas (IV, XIII, \Go{\Here-s-4}{§~4}) and (6, \Go{\Here-s-6}{§~6}) remain convergent for larger and larger values of $\MF{u}_1$, $\MF{u}_2$, $\dotsc,~\MF{u}_\varrho$ as the number $\mu$ is increased gives grounds for conjecturing that, if we set $\mu=\infty$, each of them will become a series converging for \textit{all} values of these variables, and that in this way the functions in question will be represented in the form sought. It might perhaps be possible to prove this conjecture rigorously by examining these series more closely; I will not pursue it here, however, \Pg{332} because even if this were to succeed, it would still not yield an analytic definition of each \textit{individual} function in the pair whose quotient would then represent a given \Auth{Abel}ian function. We are faced instead with a problem that, as far as I know, has not yet been treated in general, though it is of particular importance for the theory of functions.

The simplest transcendental functions are those that can be expanded in positive integral powers of their arguments in series that converge \textit{everywhere}, and thus have essentially the character of \textit{integral} rational functions. Next come those formed rationally from several functions of this kind and thus expressible as quotients of two such functions. They may be described as transcendental quantities with the character of \textit{fractional} rational functions.

Often, however, a function is defined in such a way---and this, as the preceding account shows, is the case with the \Auth{Abel}ian functions---that whenever each of its arguments is restricted to a bounded range, otherwise as large as one pleases, it can be expressed as a fraction whose numerator and denominator are series in positive integral powers of the arguments, while a form of representation that \textit{always} remains valid is still unknown. Suppose now that a function of this kind is defined by an (algebraic) differential equation (or that it is defined along with other functions by several such equations); one can then ask whether it might belong to the fractional rational functions in the sense just explained. The usual methods of expansion, however, do not suffice for this. The question then is whether, after a fraction whose numerator and denominator are quantities still to be determined has been substituted for the function sought, the given differential equation can be split into two others from which it follows in turn, in such a way that both quantities have the character of integral functions. In many cases this can be done with the help of a general theorem that deserves to be developed here.

If $f(\MF{u})$ is a function of $\MF{u}$ that can be represented by a series that converges everywhere and contains only positive integral powers of this variable, then the derivative \Pg{333}
\[
\frac{\partial^\lambda \log f(\MF{u})}{\partial \MF{u}^\lambda},
\]
where $\lambda$ denotes a positive integer, becomes infinite only at values of $\MF{u}$ at which $f(\MF{u})$ vanishes. Let $a$ be one of these values. We can then set
\[
f(a+k) = gk^m + g_1 k^{m+1} + \dotsb,
\]
where $m$ denotes a positive integer and $g$ is not zero, so that
\[
\log f(a+k) = m\log k + \log g + \frac{g_1}{g}k + \dotsb,
\]
where the terms not written out contain only positive integral powers of $k$. It follows that
\[
\biggl(\frac{\partial^\lambda \log f(\MF{u})}
            {\partial \MF{u}^\lambda}\biggr)_{\MF{u}=a+k}
= m\, \frac{\partial^\lambda \log k}{\partial k^\lambda}
+ \begin{gathered}
\text{\{Terms with only positive} \\
\text{\ integral powers of $k$\},},
\end{gathered}
\]
and this series converges whenever the absolute value of $k$ is smaller than a certain quantity whose exact value need not concern us. The same representation also holds for every other value of $a$, except that then $m = 0$.

This theorem now has the following converse.

\begin{theorem}
Suppose a single-valued function $\MF{F}(\MF{u})$ of the unrestrictedly variable quantity $\MF{u}$ has the property that
\[
\MF{F}(a+k),
\]
where $a$ denotes any particular value of $\MF{u}$ and $k$ denotes a variable, can be expanded for sufficiently small values of the latter in a convergent series of the form
\[
m\, \frac{\partial^\lambda \log k}{\partial k^\lambda}
+ \Underset{\frakm = 0\dots \infty}{\mathbf{S}\, h_\frakm k^\frakm},
\]
with $m$ either zero or a positive integer. Then a series that converges \so{everywhere},
\[
   f_0\, \MF{u}^\mu
 + f_1\, \MF{u}^{\mu+1} + \dotsb
 + f_\frakm\, \MF{u}^{\mu+\frakm} + \dotsb
 = f(\MF{u}),
\]
in which $\mu$ denotes the value of $m$ corresponding to $a = 0$, can be \Pg{334} determined so that
\[
\frac{\partial^\lambda \log f(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}(\MF{u}).
\]
To find the most general expression for $f(\MF{u})$, suppose that for sufficiently small values of $\MF{u}$ we have found
\[
\MF{F}(\MF{u}) = \mu\, \frac{\partial^\lambda \log\MF{u}}{\partial \MF{u}^\lambda} +
\Underset{\frakm = 0 \dots \infty}
{\mathbf{S}\, \MF{F}_\frakm \MF{u}^\frakm}.
\]
We then expand the formula
\[
\MF{u}^\mu \Powfr{e}{\mathbf{S}
\Bigl\{
\fnfrac{\MF{F}_\frakm\, \MF{u}^{\lambda+\frakm}}
       {(\frakm + 1)\dots(\frakm + \lambda)}
\Bigr\}
  + \MF{C}_0 + \MF{C}_1\MF{u} + \dotsb
  + \MF{C}_{\lambda - 1}\MF{u}^{\lambda-1}},
\]
in which $\MF{C}_0$, $\MF{C}_1$, $\dotsc,~\MF{C}_{\lambda-1}$ denote arbitrary constants, in powers of $\MF{u}$, even if the series
\[
\mathbf{S}\,
\Biggl\{\frac{\MF{F}_\frakm \MF{u}^{\lambda+\frakm}}
             {(\frakm+1)\dots(\frakm + \lambda)}
\Biggr\}
\]
used in the expansion does not converge for all values of $u$.
\end{theorem}

\begin{beweis}
Among the values of $\MF{u}$ at which $\MF{F}(\MF{u})$ becomes infinite, let $a_1$, $a_2$, $\dotsc,~a_{\sigma}$ be those whose absolute values are smaller than an arbitrarily chosen quantity $\MF{U}$, leaving out zero if it too is among them. It is easy to show that there can be only finitely many such values. Otherwise, in the indicated range of $\MF{u}$, there would have to be at least \textit{one} value $a$ with an unlimited number of them in its neighborhood. But then, however small $k$ is taken, $\MF{F}(a + k)$ could not be expanded in a convergent series in integral powers of $k$ containing, as we are assuming, only finitely many terms with negative powers of $k$. Now denote by $m_1$, $m_2$, $\dotsc,~m_{\sigma}$ the values of the number $m$ corresponding to $a_1$, $a_2$, $\dotsc,~a_{\sigma}$ in the expansions of
\[
\MF{F}(a_1+k), \quad \MF{F}(a_2+k), \quad \dotsc, \quad \MF{F}(a_\sigma+k),
\]
and set
\[
\MF{u}^\mu
\biggl(1-\frac{\MF{u}}{a_1}\biggr)^{m_1}
\biggl(1-\frac{\MF{u}}{a_2}\biggr)^{m_2} \dotsm
\biggl(1-\frac{\MF{u}}{a_\sigma}\biggr)^{m_\sigma} = \pi(\MF{u}).
\]
We then have, from what was said above,
\[
\biggl(
  \frac{\partial^\lambda \log\pi(\MF{u})}{\partial\MF{u}^\lambda}
\biggr)_{\MF{u}=a+k}\kern -1em
= m\, \frac{\partial^\lambda \log k}{\partial k^\lambda}
+ \text{\{Terms with positive integral powers of $k$\},},
\]
\Pg{335} where $m = \mu$, $m_1$, $m_2$, $\dotsc,~m_\sigma$ for $a = 0$, $a_1$, $a_2$, $\dotsc,~a_\sigma$, in that order, and is zero for every other value of $a$. Thus, if we set
\[
\MF{F}(\MF{u}) - \frac{\partial^\lambda\log\pi(\MF{u})}
                      {\partial\MF{u}^\lambda} = \MF{F}_1(\MF{u}),
\]
then $\MF{F}_1(a+k)$ can be expanded in a series containing only positive integral powers of $k$ at every value of $a$ whose absolute value is less than $\MF{U}$. It follows that $\MF{F}_1(\MF{u})$ always has a finite value and varies continuously with $\MF{u}$ as long as the absolute value of $\MF{u}$ remains below that bound. The same holds for $\smfrac{\partial\MF{F}_1(\MF{u})}{\partial \MF{u}}$ (and for the higher derivatives of this function). By a theorem of \Auth{Cauchy}'s, $\MF{F}_1(\MF{u})$ can therefore be represented for all those values of $\MF{u}$ by a convergent series
\[
\Underset{\frakm=0\dots\infty}
         {\mathbf{S}\, \MF{G}_\frakm\Sic{57} \MF{u}^\frakm}.
\]
If we therefore set
\[
f_1(\MF{u}) = \pi(\MF{u})\, \Powfr{e}{\mathbf{S}\,
  \Bigl\{\fnfrac{\MF{G}_\frakm \MF{u}^{\lambda+\frakm}}
        {(\frakm+1)\dotsm(\frakm+\lambda)}\Bigr\}},
\]
then $f_1(\MF{u})$ can be expanded in a series of the form
\[
f_1(\MF{u}) = \MF{u}^\mu +
\Underset{\frakm=0\dots\infty}
         {\mathbf{S}\,\Atop{1}{f}_\frakm \MF{u}^{\mu+\frakm}\Sic{58}}
\]
that converges at least for the same values of $\MF{u}$,\footnote{See the theorems in §~7 of the paper on factorials.} and we have
\[
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda} =
\frac{\partial^\lambda \log \pi(\MF{u})}{\partial \MF{u}^\lambda} +
\MF{F}_1(\MF{u}) = \MF{F}(\MF{u}).
\]
But when $\MF{u}$ is smaller in absolute value than each of the quantities $a_1$, $a_2$, $\dotsc,~a_\sigma$, we can express $\MF{F}(\MF{u})$ by a convergent series
\[
\mu\frac{\partial^\lambda \log \MF{u}}{\partial \MF{u}^\lambda} +
\mathbf{S}\, \MF{F}_\frakm \MF{u}^\frakm,
\]
where $\mu$ is zero or a positive integer. So if we take for $f(\MF{u})$ the series that comes from expanding the expression
\[
\MF{u}^\mu \Powfr{e}{\mathbf{S}\, \Bigl\{
\fnfrac{\MF{F}_\frakm \MF{u}^{\lambda+\frakm}}
       {(\frakm+1)\dotsm(\frakm+\lambda)}\Bigr\}
  + \MF{C}_0 + \MF{C}_1 \MF{u} + \dotsb
  + \MF{C}_{\lambda-1}\MF{u}^{\lambda-1}},
\]
it certainly converges for the \Pg{336} values of $\MF{u}$ just mentioned, and for these values we have
\[
\frac{\partial^\lambda\log f(\MF{u})}{\partial\MF{u}^\lambda}
  = \MF{F}(\MF{u}),
\]
and thus also
\[
\frac{\partial^\lambda \log   f(\MF{u})}{\partial \MF{u}^\lambda} =
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda}.
\]
Integration gives
\begin{align*}
  \log f(\MF{u})
  &= \log f_1(\MF{u}) + \MF{C}'_0 + \MF{C}'_1 \MF{u} + \dotsb
                      + \MF{C}'_{\lambda-1}\MF{u}^{\lambda-1}, \\
  f(\MF{u})
  &= f_1(\MF{u})\centerdot \Pow{e}{\MF{C}'_0 + \MF{C}'_1 \MF{u} + \dotsb
                            + \MF{C}'_{\lambda-1} \MF{u}^{\lambda-1}},
\end{align*}
where $\MF{C}'_0$, $\MF{C}'_1$, $\dotsc,~\MF{C}'_{\lambda-1}$, like $\MF{C}_0$, $\MF{C}_1$, $\dotsc,~\MF{C}_{\lambda-1}$, are constants; and it is clear at once from the expressions given for $f(\MF{u})$ and $f_1(\MF{u})$ that if
\[
  \log \biggl( \frac{\pi(\MF{u})}{\MF{u}^\mu}\biggr)
= c_1\, \MF{u} + c_2\, \MF{u}^2 + \dotsb,
\]
then
\[
\MF{C}'_0 + \MF{C}'_1 \MF{u} + \dotsb
          + \MF{C}'_{\lambda-1}\MF{u}^{\lambda-1}
=
\MF{C}_0 + \MF{C}_1 \MF{u} + \dotsb
         + \MF{C}_{\lambda-1}\MF{u}^{\lambda-1}
         - c_1 \MF{u} - \dotsb - c_{\lambda-1}\MF{u}^{\lambda-1}.
\]
But the exponential factor in the preceding expression for $f(\MF{u})$ can be expanded in powers of $\MF{u}$ in a series that converges everywhere; consequently its product with the series for $f_1(\MF{u})$, that is, the series denoted by $f(\MF{u})$, must also converge whenever the absolute value of $\MF{u}$ is less than $\MF{U}$. Yet $\MF{U}$ can be chosen arbitrarily large, while the coefficients of $f(\MF{u})$ always remain the same, whatever value $\MF{U}$ may have. Thus the series for $f(\MF{u})$ must converge \textit{everywhere}, even if the series
\[
\mathbf{S}\, \Biggl\{
\frac{\MF{F}_\frakm \MF{u}^{\lambda + \frakm}}
     {(\frakm + 1)\dots(\frakm + \lambda)}\Biggr\}
\]
used to form its coefficients does not.

At the same time, the preceding argument shows that the formula we have set out gives the most general expression for the function $f(\MF{u})$. For suppose $f_0(\MF{u})$ is any other function that also satisfies the differential equation
\[
\frac{\partial^\lambda \log f_0(\MF{u})}{\partial \MF{u}^\lambda}
= \MF{F}(\MF{u}).
\]
Then, as we have shown, we must have
\[
f_0(\MF{u}) = f(\MF{u})\, \Pow{e}{\chi(\MF{u})},
\]
where $\chi(\MF{u})$ denotes an integral function of degree $(\lambda-1)$, so $f_0(\MF{u})$ is already included in the expression given for $f(\MF{u})$.
\end{beweis}

\Pg{337} \so{Remark}. If the function $\MF{F}(\MF{u})$ had the stated properties not for \textit{all} values of $\MF{u}$ but only for those below a certain bound in absolute value, then the preceding proof shows that the series $f(\MF{u})$ formed in the indicated way would in any case converge for the specified values of $\MF{u}$ and satisfy the differential equation $\smfrac{\partial^\lambda \log f(\MF{u})\Sic{59}}{\partial \MF{u}^\lambda} = \MF{F}(\MF{u})$.

When an algebraic differential equation holds between two variable quantities $x$ and $\MF{u}$, the theorem we have proved can now be used to decide whether $x$ really can be treated as a function of $\MF{u}$ that has the character of an integral or fractional rational function, and, if it can, to find \textit{two} differential equations to determine the numerator and the denominator. For we can always derive from the given differential equation, for some $\lambda$th derivative of $\log x$, an expression of the form
\[
\frac{\partial^\lambda \log x}{\partial \MF{u}^\lambda} =
\MF{F}\biggl(\MF{u},\ x,\ \frac{\partial x}{\partial \MF{u}},\ \dotsc,\
\frac{\partial^{\lambda-1}x}{\partial \MF{u}^{\lambda-1}}\biggr)\Sic{60},
\]
where $\MF{F}$ is to denote a rational function of $x$, $\smfrac{\partial x}{\partial \MF{u}}$, and so on, whose coefficients are constants or single-valued analytic functions of $\MF{u}$. Now if $x$ is to be representable in the form
\[
\frac{f_1(\MF{u})}{f_2(\MF{u})}\;,
\]
where $f_1(\MF{u})$, $f_2(\MF{u})$ are two functions that can be expanded in positive integral powers of $\MF{u}$ in series converging everywhere, then, since in that case
\[
\frac{\partial^\lambda \log x}{\partial \MF{u}^\lambda} =
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda} -
\frac{\partial^\lambda \log f_2(\MF{u})}{\partial \MF{u}^\lambda},
\]
it must be possible to put $\MF{F}$ in the form $\MF{F}_1 - \MF{F}_2$ so that $\MF{F}_1$, $\MF{F}_2$ are functions of the kind described in the theorem. If we succeed in putting $\MF{F}$ in this form, then in general $\MF{F}_1$, $\MF{F}_2$ will be functions of $\MF{u}$, $x$, $\smfrac{\partial x}{\partial \MF{u}}$, $\dotsc$, $\smfrac{\partial^{\lambda-1}x}{\partial \MF{u}^{\lambda-1}}$, and we must \Pg{338} show that they have the required character using what the given differential equation tells us, or what we otherwise know, about the dependence between $x$ and $\MF{u}$. We can then set
\[
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}_1, \quad
\frac{\partial^\lambda \log f_2(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}_2
\]
and form the series for $f_1(\MF{u})$, $f_2(\MF{u})$ as described, by finding the expansion of $x$ in powers of $\MF{u}$ that holds for sufficiently small values of $\MF{u}$ and then carrying out the corresponding expansions of $\MF{F}_1$, $\MF{F}_2$ -- or we can substitute $\smfrac{f_1(\MF{u})}{f_2(\MF{u})}$ for $x$ in $\MF{F}_1$, $\MF{F}_2$ and use any suitable method to derive from the resulting equations the coefficients of the series we are looking for, since we already know their form and that they converge everywhere before we expand them. Once we have chosen the constants properly, we will then have $x=\smfrac{f_1(\MF{u})}{f_2(\MF{u})}$.

If we can show, before expanding $x$, that it is a single-valued function of $\MF{u}$ which, for all values of this argument in the neighborhood of an arbitrary particular value $a$, can be expressed by a convergent series of the form
\[
  \MF{A}_0\, (\MF{u}-a)^\mu + \MF{A}_1\,(\MF{u}-a)^{\mu+1}
+ \MF{A}_2\, (\MF{u}-a)^{\mu+2} + \dotsb,
\]
where $\mu$ denotes an integer (positive or negative), then it is enough to express $\MF{F}$ as the difference of two other expressions $\MF{F}_1$, $\MF{F}_2$ formed in the same way, the first of which can be shown to become infinite only at those values of $x$ at which $x = 0$, and the second only at those at which $x = \infty$ -- and we can be sure \textit{that the series for $f_1(\MF{u})$, $f_2(\MF{u})$ that come from the equations
\[
\frac{\partial^\lambda \log f_1(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}_1
\qquad
\frac{\partial^\lambda \log f_2(\MF{u})}{\partial \MF{u}^\lambda} = \MF{F}_2
\]
in the way described will converge everywhere.}

For, with the assumed character of $x$, we have for every value of $a$
\begin{align*}
\biggl(\frac{\partial^\lambda \log x}
            {\partial \MF{u}^\lambda}\biggr)_{\MF{u}=a+k}
&= \pm m\, \frac{\partial^\lambda \log k}{\partial k^\lambda}
 +
 \begin{aligned}
   &\text{\{Terms with only positive} \\
   &\quad\text{integral powers of $k$\}}
 \end{aligned} \\
&= \MF{F}_1(a+k) - \MF{F}_2(a+k),
\end{align*}
where $m$ is a positive integer if at $\MF{u} = a$ we have $x = 0$ or ${}= \infty$, and the upper sign applies in the first case and the lower in the second, while \Pg{339} for every other value of $a$ we have $m = 0$. Further, when we put $\MF{u} = a+k$ in $\MF{F}_1$, $\MF{F}_2$ and expand in powers of $k$, they give series with only integral powers of $k$; but since there is no value of $\MF{u}$ at which $\MF{F}_1$ and $\MF{F}_2$ both become infinite, negative powers of $k$ can never occur in both at the same time. It therefore follows from the preceding equation, if we denote a series of the form $h_0+h_1\, k+h_2\, k^2 + \dotsb$ by $(k)$, that when $\MF{F}_1(a) = \infty$,
\[
\MF{F}_1(a+k) = m\frac{\partial^\lambda \log k}{\partial k^\lambda} + (k),
\quad
\MF{F}_2(a+k) = (k),
\]
and when $\MF{F}_2(a) = \infty$,
\[
\MF{F}_2(a+k) = m\frac{\partial^\lambda \log k}{\partial k^\lambda} + (k), \quad
\MF{F}_1(a+k)\Sic{62} = (k),
\]
while for every other value of $a$ we have
\[
\MF{F}_1(a+k) = (k), \quad \MF{F}_2(a+k) = (k).
\]
Thus $\MF{F}_1(\MF{u})$, $\MF{F}_2(\MF{u})$ have the character assumed for the function $\MF{F}(\MF{u})$ in the theorem we have developed.

If one could show only that $x$, for all values of $\MF{u}$ whose absolute value lies below a certain bound, is a function of that variable with the stated properties, then, proceeding as described, one would arrive at a representation of $x$ valid at any rate for all those values of $\MF{u}$.

If several functions $x_1$, $x_2$, $\dotsc$\ of $\MF{u}$ are given by as many algebraic differential equations, one can proceed in much the same way in expanding them. When the functions have more than one argument, it is also possible to reduce the investigation to the case considered here, as will be shown by the example of the \Auth{Abel}ian functions. I think it best, however, first to show how fruitful the principle developed above is for representing single-valued functions by applying it to the \textit{elliptic} transcendents.

\Sect{8}{§~8}{On the theory of elliptic functions.}{§ 8 On the theory of elliptic functions}

For $\varrho = 1$ the differential equations treated in \Go{\Here-s-1}{\S~1} -- 4 reduce to a single one. In this case, writing $\MF{u}$, $x$ in place of \Pg{340} $\MF{u}_1$, $x_1$ and taking
\[
\MF{A}_0 = \frac{1}{a_3 - a_1},
\]
so that
\[
\tag{1.}
\MF{R}(x) = \frac{(x-a_1)(x-a_2)(x-a_3)}{a_3-a_1},\
\MF{P}(x) = x-a_1,\ \MF{Q}(x) = \frac{(x-a_2)(x-a_3)}{a_3-a_1},
\]
we get the following equation:
\[
\tag{2.}
d\MF{u} = \frac{1}{2}\, \frac{dx}{\sqrt{ \MF{R}(x)}}.
\]
By the concluding formulas of \Go{\Here-s-4}{\S~4}, if we assume that $x=a_1$ when $\MF{u} = 0$, we can express the former quantity in the form
\[
\tag{3.}
x = a_1 + (a_2 - a_1)\, \al^2 (\MF{u})_1,
\]
where $\al(\MF{u})_1$ denotes a single-valued function of the unrestrictedly variable argument $\MF{u}$. We must then take
\[
\tag{4.}
\sqrt{ \MF{R}(x)} = (a_2-a_1)\al(\MF{u})_1 \frac{\partial \al(\MF{u})_1}{\partial \MF{u}},
\]
and we further have
\[
\tag{5.}
\left\{\begin{aligned}
  a_2 - x &= (a_2 - a_1)\, \al^2(\MF{u})_2, &
  a_3 - x &= (a_3 - a_1)\, \al^2(\MF{u})_3, \\
  \al^2(\MF{u})_2 &= 1 - \al^2(\MF{u})_1, &
  \al^2(\MF{u})_3 &= 1 - \frac{a_2-a_1\Sic{63}}{a_3-a_1} \al^2(\MF{u})_1,
\end{aligned}\right.
\]
where $\al(\MF{u})_2$, $\al(\MF{u})_3$ are functions of the same kind as $\al(\MF{u})_1$. For sufficiently small values of $\MF{u}$, $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ have the form
\[
\tag{6.}
\left\{\begin{alignedat}{10}
  \al(\MF{u})_1 &= \MF{u} && {}+ f_1\, \MF{u}^3 && {}+ f_2\, \MF{u}^5 && {}+ \dotsb +
    f_\frakm\, \MF{u}^{2\frakm+1}\Sic{64} + \dotsb
  \\
  \al(\MF{u})_2 &= 1 && {}+ g_1\, \MF{u}^2 && {}+ g_2\, \MF{u}^4 && {}+ \dotsb +
    g_\frakm\, \MF{u}^{2\frakm} + \dotsb
  \\
  \al(\MF{u})_3 &= 1 && {}+ h_1\, \MF{u}^2 && {}+ h_2\, \MF{u}^4 && {}+ \dotsb +
    h_\frakm\, \MF{u}^{2\frakm} + \dotsb,
\end{alignedat}\right.
\]
where the coefficients of the infinite series are formed rationally from $a_1$, $a_2$, $a_3$ (which may have arbitrary complex values). And if we fix an arbitrary bound that the absolute value of $\MF{u}$ is not to exceed, we can express $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ in the form
\[
\tag{7.}
\left\{\begin{aligned}
  \al(\MF{u})_1 &=
    \frac{\MF{u} + \MF{F}_1\, \MF{u}^3 + \dots + \MF{F}_\frakm\, \MF{u}^{2\frakm+1}\Sic{65} + \dotsb}
         {1 + \MF{E}_1\, \MF{u}^2 + \dots + \MF{E}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
  \\[1ex]
  \al(\MF{u})_2 &=
    \frac{1 + \MF{G}_1\, \MF{u}^2 + \dots + \MF{G}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
         {1 + \MF{E}_1\, \MF{u}^2 + \dots + \MF{E}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
  \\[1ex]
  \al(\MF{u})_3 &=
    \frac{1 + \MF{H}_1\, \MF{u}^2 + \dots + \MF{H}_\frakm\, \MF{u}^{2\frakm} + \dotsb}
         {1 + \MF{E}_1\, \MF{u}^2 + \dots + \MF{E}_\frakm\, \MF{u}^{2\frakm} + \dotsb}.
\end{aligned}\right.
\]
\Pg{341} Here the infinite series
\[
\MF{u} + \MF{F}_1\, \MF{u}^3 + \dotsb, \quad
1 + \MF{G}_1\, \MF{u}^2 + \dotsb, \quad
1 + \MF{H}_1\, \MF{u}^2 + \dotsb, \quad
1 + \MF{E}_1\, \MF{u}^2 + \dotsb,
\]
whose coefficients are likewise formed rationally from $a_1$, $a_2$, $a_3$, converge for all values of $\MF{u}$ within the region bounded in the way specified.

With this assumed, put equation (2.) in the form
\[
\tag{8.}
\biggl(\frac{dx}{d\MF{u}}\biggr)^2 = 4 \MF{R}(x).
\]
It follows that
\begin{gather*}
\tag{9.}
\frac{d^2 x}{d \MF{u}^2} = 2 \MF{R}'(x),
\\[1ex]
\tag{10.}
\frac{(x-a_1)\, d^2 x - dx\,dx}{2(x-a_1)^2\, d\MF{u}^2} =
\frac{\MF{R}'(x)}{x-a_1} - \frac{2\MF{R}(x)}{(x-a_1)^2}.
\end{gather*}
But
\begin{align*}
     \frac{\MF{R}'(x)}{x-a_1}
  &= \frac{\MF{R}'(a_1)}{x-a_1} + \MF{R}''(a_1)
   + \tfrac{1}{2}\MF{R}'''(a_1)(x-a_1) \\[1ex]
   - \frac{2\MF{R}(x)}{(x-a_1)^2} &=
     \frac{-2\MF{R}'(a_1)}{x-a_1} - \MF{R}''(a_1)
   - \tfrac{1}{3}\MF{R}'''(a_1)(x-a_1),
\end{align*}
so, since $\MF{R}'''(a_1)=\dfrac{6}{a_3-a_1}$,
\[
\tag{11.}
\frac{1}{2}\, \frac{d^2 \log(x-a_1)}{d\MF{u}^2} =
\frac{x-a_1}{a_3-a_1} - \frac{\MF{R}'(a_1)}{x-a_1}.
\]
Taking $a_2$, $a_3$ in place of $a_1$ gives in the same way
\begin{alignat*}{4}
  \tag{12.}
  \frac{1}{2}\, \frac{d^2 \log(x-a_2)}{d\MF{u}^2} &=
  \frac{x-a_2}{a_3-a_1} - \frac{\MF{R}'(a_2)}{x-a_2} &&=
  \frac{x-a_1}{a_3-a_1} - \frac{\MF{R}'(a_2)}{x-a_2} - \frac{a_2-a_1}{a_3-a_1}\;,
  \\[1ex]
  \tag{13.}
  \frac{1}{2}\, \frac{d^2 \log(x-a_3)}{d\MF{u}^2} &=
  \frac{x-a_3\Sic{66}}{a_3-a_1} - \frac{\MF{R}'(a_3)}{x-a_3} &&=
  \frac{x-a_1}{a_3-a_1} - \frac{\MF{R}'(a_3)}{x-a_3} - 1.
\end{alignat*}
Now introduce $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ into these equations and set
\[
\tag{14.}
\frac{a_2-a_1}{a_3-a_1} = k^2, \quad
\frac{a_3-a_2}{a_3-a_1} = 1 - k^2.
\]
Then, since
\begin{gather*}
  \MF{R}'(a_1) = a_2-a_1, \quad
  \MF{R}'(a_2) = \frac{(a_2-a_1)(a_2-a_3)}{a_3-a_1} = -(a_2-a_1)(1-k^2),
  \\
  \MF{R}'(a_3) = (a_3-a_2) = (a_3-a_1)(1-k^2),
\end{gather*}
we find the following equations: \Pg{342}
\begin{alignat*}{4}
  \tag{15.}
  \frac{d^2\log\al(\MF{u})_1}{d\MF{u}^2} &=
    k^2\al^2(\MF{u})_1 - \frac{1}{\al^2(\MF{u})_1} &&=
    - \frac{1}{\mspace{10mu} \al^2(\MF{u})_1 \mspace{10mu}}
    - \bigl( -k^2\al^2(\MF{u})_1 \bigr),
  \\[1ex]
  \tag{16.}
  \frac{d^2\log\al(\MF{u})_2}{d\MF{u}^2} &=
    k^2\al^2(\MF{u})_1 - \frac{1-k^2}{\al^2(\MF{u})_2} - k^2 &&=
    - \frac{\al^2(\MF{u})_3\Sic{67}}
    {\mspace{10mu} \al^2(\MF{u})_2 \mspace{10mu}}
    - \bigl( -k^2\al^2(\MF{u})_1 \bigr),
  \\[1ex]
  \tag{17.}
  \frac{d^2\log\al(\MF{u})_3}{d\MF{u}^2} &=
    k^2\al^2(\MF{u})_1 + \frac{1-k^2}{\al^2(\MF{u})_3} - 1 &&=
    - \frac{k^2\al^2(\MF{u})_2}{\al^2(\MF{u})_3}
    - \bigl( -k^2\al^2(\MF{u})_1 \bigr).
\end{alignat*}
Now since
\begin{alignat*}{8}
- \frac{1}{\al^2(\MF{u})_1} &= \infty
\text{ holds only for those values of}\ &&\MF{u}, \text{ for which } \al^2(\MF{u})_1 &&= 0 &\text{ holds},
\intertext{and}
- k^2\al^2(\MF{u})_1 &= \infty
\phantom{\ w}\rlap{--}\phantom{ird\ }\rlap{--}\phantom{nur\ }\rlap{--}\phantom{fur\ s}\rlap{--}\phantom{olche\ }\rlap{\ --}\phantom{Werth}\rlap{--}
&& \MF{u},
\text{ for which } \al^2(\MF{u})_1 &&= \infty & - \quad,
\end{alignat*}
by the theorem proved in the preceding section we can find two functions $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$ \textit{that can be expanded in positive integral powers of $\MF{u}$ in series converging everywhere}, and that satisfy the equations
\begin{align*}
  \tag{18.}
  \frac{d^2\log\Alrm(\MF{u})}{d\MF{u}^2} = -k^2\al^2(\MF{u})_1 \\[1ex]
  \tag{19.}
  \frac{d^2\log\Alrm(\MF{u})_1}{d\MF{u}^2} = - \frac{1}{\al^2(\MF{u})_1}.
\end{align*}
Similarly, since
\begin{gather*}
-k^2\al^2(\MF{u})_1 = k^2\bigl( \al^2(\MF{u})_2 - 1 \bigr) = \infty
\quad\text{holds only for those values of $\MF{u}$}
\\
\text{for which $\al^2(\MF{u})_2 = \infty$,}
\\
- \frac{1-k^2}{\al^2(\MF{u})_2} - k^2 = \infty
\quad\text{holds only for those values of $\MF{u}$}
\\
\text{for which $\al^2(\MF{u})_2 = 0$,}
\intertext{and}
-k^2\al^2(\MF{u})_1 = \al^2(\MF{u})_3 - 1 = \infty
\quad\text{holds only for those values of $\MF{u}$}
\\
\text{for which $\al^2(\MF{u})_3 = \infty$,}
\\
\frac{1-k^2}{\al^2(\MF{u})_3} - 1 = \infty
\quad\text{holds only for those values of $\MF{u}$}
\\
\text{for which $\al^2(\MF{u})_3 = 0$,},
\end{gather*}
there are two further functions $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ of the same kind as $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, which satisfy the equations
\begin{alignat*}{6}
  \tag{20.}
  \frac{d^2\log\Alrm(\MF{u})_2}{d\MF{u}^2} ={} & {}- &&
   \frac{1-k^2}{\al^2(\MF{u})_2} - k^2 &&=
    - \frac{\al^2(\MF{u})_3}{\al^2(\MF{u})_2}
  \\[1ex]
  \tag{21.}
  \frac{d^2\log\Alrm(\MF{u})_3}{d\MF{u}^2} ={} & &&
    \frac{1-k^2}{\al^2(\MF{u})_3} - 1 &&=
    - \frac{k^2\al^2(\MF{u})_2}{\al^2(\MF{u})_3}.
\end{alignat*}
\Pg{343} To represent these functions, expand the functions on the right of these 4 differential equations in powers of $\MF{u}$ in series that converge for sufficiently small values of $\MF{u}$. By formulas~(6.) this gives
\[
\tag{22.}
\left\{\begin{aligned}
  -k^2\al^2(\MF{u})_1
  &= \mathbf{S}\, \MF{P}_\frakm \MF{u}^{2\frakm + 2},
  &- \frac{1}{\al^2(\MF{u})_1}
  &= -\frac{1}{\MF{u}^2} + \mathbf{S}\, \MF{P}'_\frakm \MF{u}^{2\frakm},
  \\[1ex]
  - \frac{1-k^2}{\al^2(\MF{u})_2} - k^2
  &= \mathbf{S}\,
    \Underset{\frakm=0\dots\infty\strut}{\MF{P}''_\frakm \MF{u}^{2\frakm},}
  & \frac{1-k^2}{\al^2(\MF{u})_3} - 1
  &= \mathbf{S}\, \MF{P}'''_\frakm \MF{u}^{2\frakm}.
\end{aligned}\right.
\]
We can then take for $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ the series that result from expanding the expressions
\[
\tag{23.}
\left\{\begin{aligned}
  \Powfr{e}{\mathbf{S}\, \Bigl\{
        \fnfrac{\MF{P}_\frakm\,    \MF{u}^{2\frakm+4}}
               {(2\frakm+3)(2\frakm+4)}\Bigr\}}, &&
  \MF{u} \Powfr{e}{\mathbf{S}\, \Bigl\{
        \fnfrac{\MF{P}'_\frakm\,   \MF{u}^{2\frakm+2}}
               {(2\frakm+1)(2\frakm+2)}\Bigr\}}
  \\[1ex]
  \Powfr{e}{\mathbf{S}\, \Bigl\{
        \fnfrac{\MF{P}''_\frakm\,  \MF{u}^{2\frakm+2}}
               {(2\frakm+1)(2\frakm+2)}\Bigr\}}, &&
  \Powfr{e}{\mathbf{S}\, \Bigl\{
        \fnfrac{\MF{P}'''_\frakm\, \MF{u}^{2\frakm+2}}
               {(2\frakm+1)(2\frakm+2)}\Bigr\}}.
\end{aligned}\right.
\]
Then
\[
\tag{24.}
\left\{\begin{aligned}
    \frac{d^2 \log \al(\MF{u})_1}{d\MF{u}^2} &=
    \frac{d^2 \log \Alrm(\MF{u})_1}{d\MF{u}^2} -
    \frac{d^2 \log \Alrm(\MF{u})  }{d\MF{u}^2}
  \\[1ex]
    \frac{d^2 \log \al(\MF{u})_2}{d\MF{u}^2} &=
    \frac{d^2 \log \Alrm(\MF{u})_2}{d\MF{u}^2} -
    \frac{d^2 \log \Alrm(\MF{u})  }{d\MF{u}^2}
  \\[1ex]
    \frac{d^2 \log \al(\MF{u})_3}{d\MF{u}^2} &=
    \frac{d^2 \log \Alrm(\MF{u})_3}{d\MF{u}^2} -
    \frac{d^2 \log \Alrm(\MF{u})  }{d\MF{u}^2},
\end{aligned}\right.
\]
and since in the expansions of
\[
\frac{\Alrm(\MF{u})_1}{\Alrm(\MF{u})}, \qquad
\frac{\Alrm(\MF{u})_2}{\Alrm(\MF{u})}, \qquad
\frac{\Alrm(\MF{u})_3}{\Alrm(\MF{u})}
\]
in powers of $\MF{u}$ the coefficients of $\MF{u}^0$ and $\MF{u}^1$ must be the same as in series (6) for $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$, we get from these equations
\[
\tag{25.}
\al(\MF{u})_1 = \frac{\Alrm(\MF{u})_1}{\Alrm(\MF{u})} \qquad
\al(\MF{u})_2 = \frac{\Alrm(\MF{u})_2}{\Alrm(\MF{u})} \qquad
\al(\MF{u})_3 = \frac{\Alrm(\MF{u})_3}{\Alrm(\MF{u})}.
\]
We see, then, \textit{that as soon as it is established that $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ are single-valued analytic functions of $\MF{u}$ in the sense specified above, we can derive directly from the differential equations that define them representations that remain valid for all values of $\MF{u}$}.

\Pg{344} Substituting the expressions we have found for $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$ into equations (18 -- 21) turns them into the following:
\[
\tag{26.}
\left\{\begin{alignedat}{8}
  &\Alrm(\MF{u}) &&\frac{d^2\Alrm(\MF{u})}{d\MF{u}^2} && {}-
    \frac{d\Alrm(\MF{u})}{d\MF{u}} && \centerdot\frac{d\Alrm(\MF{u})}{d\MF{u}} && {}+
    k^2 \Alrm^2(\MF{u})_1 = 0
  \\[1ex]
  &\Alrm(\MF{u})_1 &&\frac{d^2\Alrm(\MF{u})_1}{d\MF{u}^2} && {}-
    \frac{d\Alrm(\MF{u})_1}{d\MF{u}} && \centerdot\frac{d\Alrm(\MF{u})_1}{d\MF{u}} && {}+
    \Alrm^2(\MF{u}) = 0
  \\[1ex]
  &\Alrm(\MF{u})_2 &&\frac{d^2\Alrm(\MF{u})_2}{d\MF{u}^2} && {}-
    \frac{d\Alrm(\MF{u})_2}{d\MF{u}} && \centerdot\frac{d\Alrm(\MF{u})_2}{d\MF{u}} && {}+
    \Alrm^2(\MF{u})_3 = 0
  \\[1ex]
  &\Alrm(\MF{u})_3 &&\frac{d^2\Alrm(\MF{u})_3}{d\MF{u}^2} && {}-
    \frac{d\Alrm(\MF{u})_3}{d\MF{u}} && \centerdot\frac{d\Alrm(\MF{u})_3}{d\MF{u}} && {}+
    k^2 \Alrm^2(\MF{u})_2 = 0.
\end{alignedat}\right.
\]
Note that by relations (5.)
\[
\tag{27.}
\Alrm^2(\MF{u})_2 = \Alrm^2(\MF{u}) - \Alrm^2(\MF{u})_1, \quad
\Alrm^2(\MF{u})_3 = \Alrm^2(\MF{u}) - k^2 \Alrm^2(\MF{u})_1.
\]
Now, by formulas~(23.), the series for $\Alrm (\MF{u})$ and so on have the form
\[
\tag{28.}
\left\{\begin{alignedat}{4}
  &\Alrm(\MF{u})   &&= 1 &&{}+ \MF{A}_2 \MF{u}^4 &&{}+ \dots + \MF{A}_\frakm \MF{u}^{2\frakm} + \dotsb
  \\[1ex]
  &\Alrm(\MF{u})_1 &&= \MF{u} &&{}+ \MF{B}_1 \MF{u}^3 &&{}+ \dots + \MF{B}_\frakm \MF{u}^{2\frakm + 1} + \dotsb
  \\[1ex]
  &\Alrm(\MF{u})_2 &&= 1 &&{}+ \MF{C}_1 \MF{u}^2 &&{}+ \dots + \MF{C}_\frakm \MF{u}^{2\frakm} + \dotsb
  \\[1ex]
  &\Alrm(\MF{u})_3 &&= 1 &&{}+ \MF{D}_1 \MF{u}^2 &&{}+ \dots + \MF{D}_\frakm \MF{u}^{2\frakm} + \dotsb,
\end{alignedat}\right.
\]
so it is clear that equations (26.) suffice to determine the coefficients of these series and that the coefficients are integral functions of $k^{2}$ with rational numerical coefficients.

It also follows from equations (1 -- 5) that if we set
\[
\al(\MF{u})_1 = \sqrt{ \frac{x-a_1}{a_2-a_1} } = \xi,
\]
then
\[
\tag{29.}
\al(\MF{u})_2 = \sqrt{1-\xi^2}, \quad \al(\MF{u})_3 = \sqrt{1-k^2\xi^2}
\]
and
\[
\tag{30.}
\left\{\begin{aligned}
  \frac{d \al (\MF{u})_1}{d\MF{u}} &= \al (\MF{u})_2 \al (\MF{u})_3
  \\[1ex]
  \frac{d \al (\MF{u})_2}{d\MF{u}} &= -\al (\MF{u})_1 \al (\MF{u})_3
  \\[1ex]
  \frac{d \al (\MF{u})_3}{d\MF{u}} &= - k^2 \al (\MF{u})_1 \al (\MF{u})_2
  \\[1ex]
  d\MF{u} &= \frac{d\xi}{ \sqrt{1-\xi^2} \sqrt{1-k^2\xi^2} }.
\end{aligned}\right.
\]
Thus
\[
\al(\MF{u})_1 \quad \al(\MF{u})_2 \quad \al(\MF{u})_3
\]
\Pg{345} the \Defn{elliptic functions} that \Auth{Jacobi} denotes by
\[
\sin\am\MF{u} \qquad  \cos\am\MF{u} \qquad \varDelta\am\MF{u},
\]
and \Auth{Gudermann} by
\[
\sn\MF{u} \qquad \cn\MF{u} \qquad \dn\MF{u}.
\]
The preceding account makes it possible not only to give these functions, at the very outset of the theory, a general definition that applies equally to all real and imaginary values of the argument and of the modulus, but also to expand them explicitly at once, in a form that remains valid everywhere and clearly brings out the true analytic character of these quantities. This gives us a secure foundation for developing their theory further and in particular removes the difficulty that, in the usual procedure of defining $\sin\am\MF{u}$ by the equation
\[
\MF{u} = \int^{\sin \am \MF{u}}_0 \frac{d\xi}{\sqrt{ 1-\xi^2} \sqrt{ 1-k^2 \xi^2}},
\]
arises from the \textit{multivaluedness} of an integral of this form. Once $\sin\am\MF{u}$ has been recognized as a single-valued function of $\MF{u}$, it is not difficult to settle the proper sense in which the preceding equation is to be understood. I will not go into this further here, however, since the subject will have to be taken up below for \Auth{Abel}ian functions in general. But I may say now that there is a direct path from the functions $\Alrm(\MF{u})$ and so on to \Auth{Jacobi}'s $\Theta$ functions, and indeed to all representations of the elliptic transcendents that depend on their periodic behavior.

Since the developments in this section are meant to prepare for those that follow, I have taken as given the results of the investigations so far that were established for \Auth{Abel}ian functions in general and follow from \Auth{Abel}'s theorem. But to apply the method of expansion established in the preceding section to the differential equation
\[
d\MF{u} = \frac{1}{2}\, \frac{dx}{\sqrt{ \MF{R}(x)}},
\]
essentially all that is needed is to establish \textit{two things} beforehand. First \Pg{346} we must show that for sufficiently small values of $\MF{u}$ the quantities
\[
  \sqrt{ \frac{x-a_1}{a_2-a_1} }, \quad
  \sqrt{ \frac{a_2-x}{a_2-a_1} }, \quad
  \sqrt{ \frac{a_3-x}{a_3-a_1} }
\]
can be expanded in series of the form given in (6.); then we must show that it is possible to determine expressions of the form
\[
\frac{p}{s}, \quad \frac{q}{s}, \quad \frac{r}{s},
\]
where $p$, $q$, $r$, $s$ are to be series of similar form converging for all values of $\MF{u}$ whose absolute value does not exceed an arbitrarily chosen bound, in such a way that, when expanded in powers of $\MF{u}$, the expressions yield those three series. For this is enough to prove the existence of single-valued analytic functions $\al(\MF{u})_1$, $\al(\MF{u})_2$, $\al(\MF{u})_3$, in terms of which $x$ and $\sqrt{ \MF{R}(x)}$ can be expressed as indicated by formulas (3, 4, 5). \textit{Both things can in fact be done with full rigor simply by considering the stated differential equation; thus, starting directly from this equation, without assuming any other property of the elliptic functions to be known, and using only general principles of expansion, one can arrive at the representation of these transcendents given here.} I cannot, however, give a fuller justification here of this result, which seems to me important, but I intend to return to it later if I should succeed, as I have not yet fully done, in reaching a similar result for the \Auth{Abel}ian functions of all orders. But since so many different methods have been tried for the elliptic functions, I may be permitted on this occasion to sketch one more procedure, which I used to expand them in a paper I wrote for an examination as early as 1840, and which seems to me as simple and elementary as one could wish.

\Sect{9}{§~9}{Continuation.}{§ 9 Continuation}

We start from the differential equations
\[
\tag{1.}
\frac{d\xi}{d\MF{u}} = \eta \zeta, \quad
\frac{d\eta}{d\MF{u}} = - \xi \zeta, \quad
\frac{d\zeta}{d\MF{u}} = - k^2 \xi \eta.
\]
If we add that for $\MF{u}=0$ we are to have $\xi=0$, $\eta=1$, $\zeta=1$, \Pg{347} these lead to the following:
\[
\tag{2.}
d\MF{u} = \frac{d\xi}{\sqrt{1-\xi^2} \sqrt{1-k^2\xi^2}}\;, \qquad
\sqrt{1-\xi^2} = \eta, \quad \sqrt{1-k^2\xi^2} = \zeta.
\]
We can first expand $\xi$, $\eta$, $\zeta$ in the form of ordinary power series
\[
\tag{3.}
\xi = \MF{u} + f_1 \MF{u}^3 + \dotsb, \
\eta = 1+g_1 \MF{u}^2 + \dotsb, \
\zeta = 1 + h_1 \MF{u}^2 + \dotsb \
\text{(See Eq.~6 of the preceding section.)},
\]
whose coefficients are integral functions of $k^2$. It is easy to show that these series converge unconditionally for all values of $\MF{u}$ whose absolute value remains below a certain quantity $\MF{U}$, which we need not know more precisely. If for now we restrict $\MF{u}$ to these values, the series represent single-valued functions of $\MF{u}$, which, following \Auth{Gudermann}, we may now denote by
\[
\sn\MF{u} \qquad \cn\MF{u} \qquad \dn\MF{u}.
\]

We must now derive the formulas that, when
\[
\MF{u} = \MF{v} + \MF{w},
\]
express
\[
\sn\MF{u},\ \cn\MF{u},\ \dn\MF{u} \quad\text{in terms of}\quad
\sn\MF{v},\ \cn\MF{v},\ \dn\MF{v},\ \sn\MF{w},\ \cn\MF{w},\ \dn\MF{w},
\]
namely
\[
\tag{4.}
\left\{\begin{aligned}
  \sn\MF{u} &= \frac{\sn\MF{v}\, \cn\MF{w}\, \dn\MF{w}
                   + \cn\MF{v}\, \dn\MF{v}\, \sn\MF{w}}
                    {1 - k^2 \sn^2\MF{v}\, \sn^2\MF{w}}
\\[1ex]
  \cn\MF{u} &= \frac{\cn\MF{v}\, \cn\MF{w}
                   - \sn\MF{v}\, \dn\MF{v}\, \sn\MF{w}\, \dn\MF{w}}
                    {1 - k^2 \sn^2\MF{v}\, \sn^2\MF{w}}
\\[1ex]
  \dn\MF{u} &= \frac{\dn\MF{v}\, \dn\MF{w}
                   - k^2 \sn\MF{v}\, \cn\MF{v}\, \sn\MF{w}\, \cn\MF{w}}
                    {1 - k^2 \sn^2\MF{v}\, \sn^2\MF{w}},
\end{aligned}\right.
\]
where for the present the absolute values of $\MF{u}$, $\MF{v}$, $\MF{w}$ must all be assumed smaller than $\MF{U}$. From these formulas we see at once, without even carrying out the calculation, that if $m$ denotes a positive integer we can express $\sn \MF{u}$, $\cn \MF{u}$, $\dn \MF{u}$ rationally in terms of $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\cn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\dn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, in the form
\[
\tag{5.}
\sn \MF{u} = \frac{\MF{P}}{\mathbf{S}} \quad
\cn \MF{u} = \frac{\MF{Q}}{\mathbf{S}} \quad
\dn \MF{u} = \frac{\MF{R}}{\mathbf{S}}\;,
\]
where $\MF{P}$, $\MF{Q}$, $\MF{R}$, $\mathbf{S}$ denote integral functions of $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\cn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ and $\dn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$. It is also easy to show that $\mathbf{S}$, as well as $\MF{P}^2$, $\MF{Q}^2$, $\MF{R}^2$, are integral functions of $\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ and that, as such, they have no \Pg{348} common factor. (See \Auth{Abel}, Précis etc. \Go{\Here-s-4}{§~4}, and \Auth{Gudermann}, Theor.\ d, Modular-F. §~149) Next, from equations
\[
\tag{6.}
\left\{\begin{aligned}
  & \frac{d\sn\MF{u}}{d\MF{u}} =     \cn\MF{u}\, \dn\MF{u}, &&
    \frac{d\cn\MF{u}}{d\MF{u}} =    -\sn\MF{u}\, \dn\MF{u}, &&
    \frac{d\dn\MF{u}}{d\MF{u}} = -k^2\sn\MF{u}\, \cn\MF{u}
\\[1ex]
  & \sn^2\MF{u} + \cn^2\MF{u} = 1, &&
    k^2 \sn^2\MF{u} + \dn^2\MF{u} = 1
\end{aligned}\right.
\]
we derive the expressions for $\dfrac{d^2\log\sn\MF{u}}{d\MF{u}^2}$ and so on (see eqs. 15, 16, 17 of the preceding section), and introduce $\MF{P}$, $\MF{Q}$, $\MF{R}$, $\mathbf{S}$ into them, giving
\[
\tag{7.}
\frac{d^2 \log \MF{P}}{d\MF{u}^2} + \frac{\mathbf{S}^2}{\MF{P}^2} =
\frac{d^2 \log \MF{Q}}{d\MF{u}^2} + \frac{\MF{R}^2}{\MF{Q}^2} =
\frac{d^2 \log \MF{R}}{d\MF{u}^2} + \frac{k^2 \MF{Q}^2}{\MF{R}^2} =
\frac{d^2 \log \mathbf{S}}{d\MF{u}^2} + \frac{k^2 \MF{P}^2}{\mathbf{S}^2}.
\]
If we set
\[
\frac{d^2 \log \MF{P}}{d\MF{u}^2} = \frac{\MF{P}_1}{\MF{P}^2}\;, \quad
\frac{d^2 \log \MF{Q}}{d\MF{u}^2} = \frac{\MF{Q}_1}{\MF{Q}^2}\;, \quad
\frac{d^2 \log \MF{R}}{d\MF{u}^2} = \frac{\MF{R}_1}{\MF{R}^2}\;, \quad
\frac{d^2 \log \mathbf{S}}{d\MF{u}^2} = \frac{\mathbf{S}_1}{\mathbf{S}^2}\;,
\]
then first of all $\mathbf{S}_1$ is an integral function of $\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, since $\mathbf{S}$, $\Biggl(\dfrac{d\sn^2 \Bigl(\smfrac{\MF{u}}{m}\Bigr)}{d\MF{u}}\Sic{68}\Biggr)^2$, $\vphantom{\Bigg|}\dfrac{d^2\sn^2 \Bigl(\smfrac{\MF{u}}{m}\Bigr)}{d\MF{u}^2}$ are functions of this kind; and the preceding equations~(7.) then show that $\dfrac{d^2\log \MF{P}}{d\MF{u}^2}$, $\dfrac{d^2\log \MF{Q}}{d\MF{u}^2}$, $\dfrac{d^2\log \MF{R}}{d\MF{u}^2}$ are rational functions, and thus that $\MF{P}_1$, $\MF{Q}_1$, $\MF{R}_1$ are integral functions, of $\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$. The equations
\[
\frac{\MF{P}_1+\mathbf{S}^2}{\MF{P}^2} =
\frac{\MF{Q}_1+\MF{R}^2}{\MF{Q}^2} = \frac{\MF{R}_1 + k^2 \MF{Q}^2}{\MF{R}^2} =
\frac{\mathbf{S}_1 + k^2 \MF{P}^2}{\mathbf{S}^2}
\]
then show, since $\MF{P}^2$, $\MF{Q}^2$, $\MF{R}^2$, $\mathbf{S}^2$ have no common factor, that in these expressions the numerators are divisible by the denominators and the quotient is an integral function of $\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$. We do not absolutely need to know this quotient. But if we determine the degrees of $\MF{P}^2$ and $\mathbf{S}^2$, and then compare just the initial terms in the expansions of $\dfrac{1}{2}\,\dfrac{d^2\log\MF{P}^2}{d\MF{u}^2} + \dfrac{\mathbf{S}^2}{\MF{P}^2}$ and $\dfrac{1}{2}\,\dfrac{d^2\log\mathbf{S}^2}{d\MF{u}^2} + \dfrac{k^2 \MF{P}^2}{\mathbf{S}^2}$ in ascending and descending powers of $\vphantom{\bigg|}\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, we find that it is $k^2\sn^2\Bigl(\smfrac{\MF{u}}{m}\Bigr)$. We therefore have \Pg{349}
\[
\tag{8.}
\left\{\begin{alignedat}{4}
  \frac{d^2 \log \MF{P}}{d\MF{u}^2} +{} &\ \frac{1}{\sn^2 \MF{u}}
&& - k^2 \sn^2 \biggl( \frac{\MF{u}}{m} \biggr) = 0
\\[1ex]
  \frac{d^2 \log \MF{Q}}{d\MF{u}^2} +{} &\ \frac {\dn^2\MF{u}}{\cn^2 \MF{u}}
&& - k^2 \sn^2 \biggl( \frac{\MF{u}}{m} \biggr) = 0
\\[1ex]
  \frac{d^2 \log \MF{R}}{d\MF{u}^2} +{} & \frac {k^2 \cn^2\MF{u}}{\dn^2 \MF{u}}
&& - k^2 \sn^2 \biggl( \frac{\MF{u}}{m} \biggr) = 0
\\[1ex]
  \frac{d^2 \log \MF{S}}{d\MF{u}^2} +{} & k^2 \sn^2 \MF{u}
&& - k^2 \sn^2 \biggl( \frac{\MF{u}}{m} \biggr) = 0.
\end{alignedat}\right.
\]
Now form the 4 functions $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ just as in the preceding section, so that
\[
\tag{9.}
\left\{\begin{alignedat}{4}
  \frac{d^2 \log \Alrm(\MF{u})  }{d\MF{u}^2} + k^2 \sn^2 \MF{u} &= 0,  \qquad
& \frac{d^2 \log \Alrm(\MF{u})_1}{d\MF{u}^2} +{}&\ \frac{1}{\sn^2 \MF{u}}\ &&= 0,
\\[1ex]
  \frac{d^2 \log \Alrm(\MF{u})_2}{d\MF{u}^2} +\ \frac{\dn^2 \MF{u}}{\cn^2\MF{u}}\ &= 0,
& \frac{d^2 \log \Alrm(\MF{u})_3}{d\MF{u}^2} +{}& \frac{k^2 \cn^2 \MF{u}}{\dn^2 \MF{u}} &&= 0.
\end{alignedat}\right.
\]
Equations (8.) then give
\[
\tag{10.}
\left\{ \begin{alignedat}{2}
  \frac{d^2 \log \MF{P}}{d\MF{u}^2}
  &= \frac{d^2 \log \Alrm(\MF{u})_1}{d\MF{u}^2}
  &&- m^2 \frac{d^2 \log \Alrm\Bigl( \smfrac{\MF{u}}{m} \Bigr)}{d\MF{u}^2}
\\[1ex]
  \frac{d^2 \log \MF{Q}}{d\MF{u}^2}
  &= \frac{d^2 \log \Alrm(\MF{u})_2}{d\MF{u}^2}
  &&- m^2 \frac{d^2 \log \Alrm\Bigl( \smfrac{\MF{u}}{m} \Bigr)}{d\MF{u}^2}
\\[1ex]
  \frac{d^2 \log \MF{R}}{d\MF{u}^2}
  &= \frac{d^2 \log \Alrm(\MF{u})_3}{d\MF{u}^2}
  &&- m^2 \frac{d^2 \log \Alrm\Bigl( \smfrac{\MF{u}}{m} \Bigr)}{d\MF{u}^2}
\\[1ex]
  \frac{d^2 \log \MF{S}}{d\MF{u}^2}
  &= \frac{d^2 \log \Alrm(\MF{u})\;{}}{d\MF{u}^2}
  &&- m^2 \frac{d^2 \log \Alrm\Bigl( \smfrac{\MF{u}}{m} \Bigr)}{d\MF{u}^2}.
\end{alignedat}\right.
\]
From this, taking account of the first terms in the series expansions of the quantities involved, we find
\[
\tag{11.}
\left\{\begin{aligned}
  \Alrm(\MF{u})_1 &= \Alrm^{mm} \biggl( \frac{\MF{u}}{m} \biggr) \centerdot \MF{P}
\quad
& \Alrm(\MF{u})_2 &= \Alrm^{mm} \biggl( \frac{\MF{u}}{m} \biggr) \centerdot \MF{Q}
\\[1ex]
  \Alrm(\MF{u})_3 &= \Alrm^{mm} \biggl( \frac{\MF{u}}{m} \biggr) \centerdot \MF{R}
& \Alrm(\MF{u}  ) &= \Alrm^{mm} \biggl( \frac{\MF{u}}{m} \biggr) \centerdot \MF{S},
\end{aligned}\right.
\]
and thus (by 5)
\[
\tag{12.}
  \sn \MF{u} = \frac{\Alrm(\MF{u})_1}{\Alrm(\MF{u})}  \qquad
  \cn \MF{u} = \frac{\Alrm(\MF{u})_2}{\Alrm(\MF{u})}  \qquad
  \dn \MF{u} = \frac{\Alrm(\MF{u})_3}{\Alrm(\MF{u})}.
\]
\Pg{350}
\[
\tag{13.}
\left\{ \begin{alignedat}{2}
  d\, \biggl(\frac{\Alrm(\MF{u})_1          }{\Alrm(\MF{u})} \biggr)
&=  && \frac{\Alrm(\MF{u})_2\,\Alrm(\MF{u})_3}{\Alrm(\MF{u})\, \Alrm(\MF{u})}\, d\MF{u}
\\[1ex]
  d\, \biggl(\frac{\Alrm(\MF{u})_2          }{\Alrm(\MF{u})} \biggr)
&= -&& \frac{\Alrm(\MF{u})_1\,\Alrm(\MF{u})_3}{\Alrm(\MF{u})\, \Alrm(\MF{u})}\, d\MF{u}
\\[1ex]
  d\, \biggl(\frac{\Alrm(\MF{u})_3          }{\Alrm(\MF{u})} \biggr)
&= -&& \frac{k^2 \Alrm(\MF{u})_1\,\Alrm(\MF{u})_2}{\Alrm(\MF{u})\, \Alrm(\MF{u})}\, d\MF{u}.
\end{alignedat}\right.
\]

All these equations have so far been proved only on the assumption that the absolute value of $u$ is less than $\MF{U}$, since the functions $\sn\MF{u}$, $\cn\MF{u}$, $\dn\MF{u}$ have up to now been defined only for such values of the argument. But $\MF{P}$, $\MF{Q}$, $\MF{R}$, $\mathbf{S}$ are integral functions of $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\cn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\dn\Bigr( \smfrac{\MF{u}}{m}\Bigr)$, and so can be expanded in powers of $\MF{u}$ in series that converge whenever the absolute value of $\MF{u}$ is less than $m\MF{U}$. For values whose absolute value is less than $\MF{U}$, the series formed by integrating the series for $(-k^2 \sn^2 \MF{u})$ twice also converges. It forms the exponent of $e$ in the expression for $\Alrm(\MF{u})$ given under No.~(23.) of the preceding section. Now, since the exponential series converges \textit{everywhere}, the resulting series for $\Alrm(\MF{u})$ must at least converge for the values of $\MF{u}$ just mentioned. The series for $\Alrm\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, and thus also the one for $\Alrm^{mm}\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, must therefore converge whenever the absolute value of $\MF{u}$ is less than $m\MF{U}$, and equations~(11.) then show that the series for $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$, $\Alrm(\MF{u})$ still converge for these values of $\MF{u}$ as well. It follows at once that the latter series must converge \textit{everywhere}, since on the one hand $m\MF{U}$ can be made arbitrarily large, while on the other the coefficients of these series do not depend on $m$ in any way. By the remark in \Go{\Here-s-4}{\S~4} about the functions there denoted by $\MF{F}(\MF{u}_1, \dotsc)$, $\MF{G}(\MF{u}_1, \dotsc)$, $\MF{F}'(\MF{u}_1,\dotsc)$, $\MF{G}'(\MF{u}_1,\dotsc)$, equations~(13.) therefore now hold for \textit{all} values of $\MF{u}$; and if we now define $\sn \MF{u}$, $\cn \MF{u}$, $\dn \MF{u}$ in general by equations~(12.), they not only satisfy the differential equations
\[
\frac{d \sn\MF{u}}{d\MF{u}} =  \cn\MF{u}\, \dn\MF{u}, \qquad
\frac{d \cn\MF{u}}{d\MF{u}} = -\sn\MF{u}\, \dn\MF{u}, \qquad
\frac{d \dn\MF{u}}{d\MF{u}} = -k^2 \sn\MF{u}\, \cn\MF{u},
\]
but for these functions, which for sufficiently small values of $\MF{u}$ $\bigl($by equations (11, 5)$\bigr)$ agree with those originally so denoted and represented by series~(3.), all the other equations developed \Pg{351} above (in particular Nos.~4, 6, 9) also hold unconditionally.

To arrive at expansions of the elliptic functions by the procedure described above, one need assume only a few theorems about the convergence of ordinary power series, all very easy to prove. (See the paper on \Example{17}factorials cited several times, \S~7.) On the other hand, the formulas that express $\sn\MF{u}$, $\cn\MF{u}$, $\dn\MF{u}$ in terms of $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\cn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$, $\dn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ have to be examined a little more closely than can readily be done with the analogous formulas for the \Auth{Abel}ian functions. For this reason I sought to make the derivation of the functions $\Alrm(\MF{u})$ and so on from the original differential equations as free as possible of any calculation specific to the particular case under consideration, and so arrived at the method followed in the preceding section, whose more general applicability is clear enough.

\Sect{10}{§~10}{Continuation.}{§ 10 Continuation}

It is possible, though laborious, to determine the coefficients in the series expansions of $\Alrm(\MF{u})$ and so on using equations (\Go{\Here-s-8}{\S~8}, 26 or 22, 23)\Sic{70}. Though these series will probably never be used for the \textit{numerical calculation} of an elliptic function, it is nevertheless not without interest that there is another way to work out the series explicitly, one that greatly simplifies the calculation. \Auth{Jacobi}, in fact, gave a \textit{linear} differential equation for determining the quantities denoted in the preceding section by $\MF{P}$, $\MF{Q}$, $\MF{R}$, $\mathbf{S}$, in which they are differentiated not only with respect to $\sn\Bigl(\smfrac{\MF{u}}{m}\Bigr)$ or $\MF{u}$ but also with respect to the modulus $k$. Now for $m=\infty$, according to formulas~(11.) of the preceding section, these expressions become $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$, $\Alrm(\MF{u})$, so there must also be similar \Example{30}partial differential equations for these functions. These can be derived quite simply from equations (18--21.) above and then used in turn to derive \Auth{Jacobi's} equations just mentioned from those set out under no.~8 in the preceding section (as well as the analogous equations used to determine the numerators and the denominator in the transformation formulas, which were likewise \Pg{352} given by \Auth{Jacobi} without proof). I carried this out too in the work I mentioned; here, however, I will confine myself to deriving the partial differential equations themselves for $\Alrm(\MF{u})$ and so on, because the procedure of \textit{differentiating given differential equations with respect to a constant that occurs in them, and combining the resulting equations with the original ones to find other equations in a form better suited to expanding the quantities to be determined in series} may be more widely applicable.

Set
\[
  \Alrm(\MF{u})_1 = p,  \quad  \Alrm(\MF{u})_2 = q,  \quad
  \Alrm(\MF{u})_3 = r,  \quad  \Alrm(\MF{u}) = s,  \quad  \frac{\Alrm(\MF{u})_1}{\Alrm(\MF{u})} = \xi.
\]
Then by (\Go{\Here-s-8}{\S~8}, 30) we have
\[
\tag{1.}
  \biggl(\frac{\partial\xi}{\partial \MF{u}}\biggr)^2
= (1-\xi^2) (1-k^2\xi^2) = 1 - (1+k^2)\, \xi^2 + k^2\xi^4,\
  \frac{\partial^2\xi}{\partial \MF{u}^2} = -(1+k^2)\, \xi + 2k^2\xi^3.
\]
Now, treating $\xi$, as well as $p$, $q$, $r$, $s$, as functions of $\MF{u}$ and $k$, differentiate this equation with respect to $k$ to get
\begin{gather*}
  \frac{\partial   \xi}{\partial \MF{u}} \centerdot
  \frac{\partial^2 \xi}{\partial \MF{u}\,\partial k}
= \bigl( -(1+k^2)\xi + 2k^2\xi^3 \bigr)\, \frac{\partial\xi}{\partial k}
- k\xi^2(1-\xi^2),
\\[1ex]
  \frac{\partial   \xi}{\partial \MF{u}} \centerdot
  \frac{\partial^2 \xi}{\partial \MF{u}\,\partial k}
- \frac{\partial   \xi}{\partial k} \centerdot
  \frac{\partial^2 \xi}{\partial \MF{u}^2} = -k\xi^2(1-\xi^2),
\\[1ex]
  \frac{ \partial\, \biggl( \dfrac{\partial \xi}{\partial k}
                          : \dfrac{\partial \xi}{\partial \MF{u}}\biggr) }
       { \partial \MF{u} }
= -\frac{k\xi^2}{1-k^2\xi^2}
= -\frac{1}{k} \biggl( \frac{1}{1-k^2\xi^2} - 1 \biggr)\;.
\end{gather*}
But by (\Go{\Here-s-8}{\S~8}, 17), since $\al^2(\MF{u})_3= 1-k^2\xi^2$, we have
\[
  \frac{1}{2}\, \frac{\partial^2\log(1-k^2\xi^2)}{\partial \MF{u}^2}
= k^2\xi^2 + \frac{1-k^2}{1-k^2\xi^2} - 1
=-\frac{\partial^2\log s}{\partial \MF{u}^2} + \frac{1-k^2}{1-k^2\xi^2} -1,
\]
or
\[
\frac{1-k^2}{1-k^2\xi^2}
= \frac{ \partial\, \biggl(
    \dfrac{\partial\log s}{\partial \MF{u}}
  + \frac{1}{2}\, \dfrac{\partial\log(1-k^2\xi^2)}
                        {\partial \MF{u}} + \MF{u}\biggr) }
          { \partial \MF{u} }.
\]
So if we multiply the equation before the last by $k(1-k^{2})$ and integrate with respect to $\MF{u}$, we get
\[
  k(1-k^2)
  \frac{\partial\xi}{\partial k} : \frac{\partial\xi}{\partial \MF{u}}
= -\frac{\partial\log s}{\partial \MF{u}}
- \frac{1}{2}\, \frac{\partial\log(1-k^2\xi^2)}{\partial \MF{u}} - k^2\MF{u};
\]
or, multiplying by $\dfrac{\partial\xi}{\partial \MF{u}}$ and using \Pg{353}
\[
- \frac{1}{2}\, \frac{\partial \log(1-k^2\xi^2)}{\partial \MF{u}} \centerdot
  \frac{\partial \xi}{\partial \MF{u}}
= \frac{k^2\xi}{1-k^2 \xi^2} \biggl(\frac{\partial \xi}{\partial \MF{u}}\biggr)^2
= k^2 \xi (1 - \xi^2),
\]
we get
\[
\tag{2.}
k(1-k^2)\frac{\partial \xi}{\partial k}
= k^2 \xi (1 - \xi^2) - \biggl(
  k^2 \MF{u} + \frac{\partial \log s}{\partial \MF{u}}
\biggr) \frac{\partial \xi}{\partial \MF{u}}.
\]
Multiply this equation by $4k^2\xi$. Since, by (\Go{\Here-s-8}{\S~8}, 18),
\[
\tag{3.}
\frac{\partial^2 \log s}{\partial \MF{u}^2} + k^2\xi^2 = 0,
\]
and hence
\[
2k^2 \xi\, \frac{\partial \xi}{\partial k} =
  - \frac{\partial^3 \log s}{\partial \MF{u}^2\, \partial k} - 2k\xi^2, \quad
2k^2 \xi \frac{\partial \xi}{\partial \MF{u}} =
  - \frac{\partial^3 \log s}{\partial \MF{u}^3},
\]
this gives
\[
2k(1-k^2)\,   \frac{\partial^3 \log s}{\partial \MF{u}^2\, \partial k} +
2k^2 \MF{u}\, \frac{\partial^3 \log s}{\partial \MF{u}^3} +
2\frac{\partial \log s}{\partial \MF{u}} \centerdot
\frac{\partial^3 \log s}{\partial \MF{u}^3} +
4k^2 \xi^2 - 4k^4 \xi^4 = 0,
\]
or, since
\begin{align*}
  2k^2 \MF{u}\, \frac{\partial^3 \log s}{\partial \MF{u}^3}
  &= 2\frac{\partial^2 \biggl(k^2 \MF{u}
     \dfrac{\partial \log s}{\partial \MF{u}}\biggr)}
           {\partial \MF{u}^2}
   - 4k^2\, \frac{\partial^2 \log s}{\partial \MF{u}^2}
\\[1ex]
  2\frac{\partial \log s}{\partial \MF{u}}
  \centerdot \frac{\partial^3 \log s}{\partial \MF{u}^3}
  &= \frac{\partial^2\centerdot
             \biggl(\dfrac{\partial \log s}{\partial \MF{u}}\biggr)^2}
          {\partial \MF{u}^2}
   - 2\biggl(\frac{\partial^2 \log s}{\partial \MF{u}^2}\biggr)^2
  \\
  &= \frac{\partial^2\centerdot\biggl(\dfrac{\partial \log s}{\partial \MF{u}}\biggr)^2}{\partial \MF{u}^2}
    - 2k^4 \xi^4,
\end{align*}
\[
\frac{\partial^2 \left\{2k(1-k^2) \dfrac{\partial \log s}{\partial k} +
    2k^2 \MF{u} \dfrac{\partial \log s}{\partial \MF{u}} +
    \biggl(\dfrac{\partial \log s}{\partial \MF{u}}\biggr)^2 \right\}}{\partial \MF{u}^2} +
    4k^2(1+k^2)\xi^2 - 6k^4\xi^4 = 0.
\]
But
\[
\frac{\partial^4 \log s}{\partial \MF{u}^4} = -2k^2\xi \frac{\partial^2 \xi}{\partial \MF{u}^2} -
2k^2\biggl(\frac{\partial \xi}{\partial \MF{u}}\biggr)^2
  = -2k^2 + 4k^2(1+k^2)\, \xi^2 - 6k^4 \xi^4,
\]
so we can integrate the preceding equation twice with respect to $\MF{u}$, giving
\[
\frac{\partial^2 \log s}{\partial \MF{u}^2} + 2k(1-k^2)\frac{\partial \log s}{\partial k} +
    2k^2 \MF{u} \frac{\partial \log s}{\partial \MF{u}} +
    \biggl(\frac{\partial \log s}{\partial \MF{u}}\biggr)^2 + k^2\MF{u}^2 = 0.
\]
The first terms in the series expansion of $s$ show that there is no constant to add in either integration. Now multiply the preceding equation by $s$ to get the following linear partial differential equation for $s$: \Pg{354}
\[
\tag{4.}
  \frac{\partial^2 s}{\partial \MF{u}^2} + 2k^2\MF{u}\frac{\partial s}{\partial \MF{u}} +
2k(1-k^2)\frac{\partial s}{\partial k} + k^2\MF{u}^2s\Sic{71} = 0.
\]
If we now put $\xi = \dfrac{p}{s}$ in (2.), we get
\[
  k(1-k^2) \frac{ s\dfrac{\partial p}{\partial k}
                - p\dfrac{\partial s}{\partial k} }{ s^2 }
+ \biggl( k^2\MF{u} + \frac{1}{s}\centerdot \frac{\partial s}{\partial \MF{u}} \biggr)\,
  \frac{ s\dfrac{\partial p}{\partial \MF{u}}
       - p\dfrac{\partial s}{\partial \MF{u}} }{ s^2 }
- k^2\frac{p}{s} + k^2\frac{\MF{p}^3}{s^3} = 0,
\]
or, on multiplying by $2ps^3$,
\begin{gather*}
  ps^2\biggl( 2k^2\MF{u}    \frac{\partial p}{\partial \MF{u}}
           + 2k(1-k^2)\frac{\partial p}{\partial k} \biggr)
- s\MF{p}^2\biggl( 2k^2\MF{u}    \frac{\partial s}{\partial \MF{u}}
           + 2k(1-k^2)\, \frac{\partial s}{\partial k} \biggr)
\\[1ex]
     {}+ 2ps \frac{\partial p}{\partial \MF{u}}
\centerdot        \frac{\partial s}{\partial \MF{u}}
- 2\MF{p}^2\biggl( \frac{\partial s}{\partial \MF{u}} \biggr)^2
- 2k^2\MF{p}^2s^2 + 2k^2\MF{p}^4 = 0.
\end{gather*}
But from equation (1.) it follows that
\[
  s^2\biggl(\frac{\partial p}{\partial \MF{u}}\biggr)^2
+ \MF{p}^2\biggl(\frac{\partial s}{\partial \MF{u}}\biggr)^2
- 2ps \frac{\partial p}{\partial \MF{u}}\centerdot \frac{\partial s}{\partial \MF{u}}
= s^4 - (1 + k^2)\MF{p}^2s^2 + k^2\MF{p}^4.
\]
Using this equation to eliminate the term $\biggl( 2ps\Sic{72} \dfrac{\partial p}{\partial \MF{u}} \centerdot \dfrac{\partial s}{\partial \MF{u}}\biggr)$ from the preceding one, we find
\begin{align*}
   & ps^2\biggl( 2k^2\MF{u}\frac{\partial p}{\partial \MF{u}}
          + 2k(1-k^2)\frac{\partial p}{\partial k} + (1-k^2)p \biggr)
   + s^2\biggl(      \frac{\partial p}{\partial\MF{u}} \biggr)^2 - s^4
\\[1ex]
={}& s\MF{p}^2\biggl( 2k^2\MF{u}\frac{\partial s}{\partial \MF{u}}
          + 2k(1-k^2)\frac{\partial s}{\partial k}\Sic{73} \biggr)
   + \MF{p}^2\biggl( \frac{\partial s}{\partial \MF{u}} \biggr)^2 - k^2\MF{p}^4.
\end{align*}
But by (\Go{\Here-s-8}{\S~8}, 26), $\biggl( \dfrac{\partial p}{\partial \MF{u} } \biggr)^2 = p\dfrac{\partial^2 p}{\partial \MF{u}^2} + s^2$ and $\biggl( \dfrac{\partial s}{\partial \MF{u} } \biggr)^2 = s\dfrac{\partial^2 s}{\partial \MF{u}^2} + k^2\MF{p}^2$; so the preceding equation becomes
\begin{align*}
  & s\, \biggl(      \frac{\partial^2 p}{\partial \MF{u}^2}
         + 2k^2\MF{u}\frac{\partial   p}{\partial \MF{u}  } + 2k(1-k^2)\frac{\partial p}{\partial k}\Sic{74} + (1-k^2)p
        \biggr)
\\[1ex]
&\quad=
    p\, \biggl(      \frac{\partial^2 s}{\partial \MF{u}^2}
         + 2k^2\MF{u}\frac{\partial   s}{\partial \MF{u}  }
         + 2k(1-k^2) \frac{\partial s}{\partial k}\Sic{75}
        \biggr),
\end{align*}
from which, by the 4th equation,
\[
\tag{5.}
             \frac{\partial^2 p}{\partial \MF{u}^2}
+ 2k^2\MF{u} \frac{\partial   p}{\partial \MF{u}  }
+ 2k(1-k^2)  \frac{\partial   p}{\partial k  } + (1-k^2+k^2\MF{u}^2)p = 0
\]
follows. Also, by (\Go{\Here-s-8}{\S~8}, 27) we have $s^2=\MF{p}^2+q^2$, which gives
\begin{align*}
& s\frac{\partial s}{\partial \MF{u}}
= p\frac{\partial p}{\partial \MF{u}}
+ q\frac{\partial q}{\partial \MF{u}}, \quad
  s\frac{\partial s}{\partial k}
= p\frac{\partial p}{\partial k}
+ q\frac{\partial q}{\partial k},
\\[1ex]
&       s\frac{\partial^2 s}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   s}{\partial \MF{u}  } \biggr)^2
=       p\frac{\partial^2 p}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   p}{\partial \MF{u}  } \biggr)^2
+       q\frac{\partial^2 q}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   q}{\partial \MF{u}  } \biggr)^2.
\end{align*}
\Pg{355} And since substituting
\begin{gather*}
  \biggl( \frac{\partial   p}{ \partial \MF{u}  } \biggr)^2
= p      \frac{\partial^2 p}{ \partial \MF{u}^2} + s^2,
\qquad
  \biggl( \frac{\partial   q}{ \partial \MF{u}  } \biggr)^2
= q      \frac{\partial^2 q}{ \partial \MF{u}^2} + r^2
= q      \frac{\partial^2 q}{ \partial \MF{u}^2} + s^2 - k^2\MF{p}^2,
\\[1ex]
  \biggl( \frac{\partial   s}{ \partial   \MF{u}} \biggr)^2
= s      \frac{\partial^2 s}{ \partial \MF{u}^2} + k^2\MF{p}^2
\end{gather*}
in the third of these equations gives
\[
  s \frac{\partial^2 s}{\partial \MF{u}^2}
= p \frac{\partial^2 p}{\partial \MF{u}^2} + (1 - k^2)\MF{p}^2
+ q \frac{\partial^2 q}{\partial \MF{u}^2} + q^2,
\]
we find
\begin{gather*}
  s\,\biggl(        \frac{\partial^2 s}{\partial \MF{u}^2}
      + 2k^2 \MF{u} \frac{\partial s}{\partial \MF{u}}
      + 2k(1-k^2)   \frac{\partial s}{\partial k} + k^2\MF{u}^2 s \biggr)
\\[1ex]
= p\,\biggl(        \frac{\partial^2 p}{\partial \MF{u}^2}
      + 2k^2 \MF{u} \frac{\partial p}{\partial \MF{u}}
      + 2k(1-k^2)   \frac{\partial p}{\partial k}
      + (1-k^2 + k^2\MF{u}^2) p \biggr)
\\[1ex]
+ q\,\biggl(        \frac{\partial^2 q}{\partial \MF{u}^2}
      + 2k^2 \MF{u} \frac{\partial q}{\partial \MF{u}}
      + 2k(1-k^2)   \frac{\partial q}{\partial k}
      + (1+ k^2\MF{u}^2) q \biggr).
\end{gather*}
Taking (4, 5) into account, it follows that
\[
\tag{6.}
            \frac{\partial^2 q}{\partial \MF{u}^2}
+ 2k^2 \MF{u}    \frac{\partial q}{\partial \MF{u}}
+ 2k(1-k^2) \frac{\partial q}{\partial k} + (1+ k^2\MF{u}^2)q = 0.
\]

Finally we have
\begin{gather*}
s^2 = k^2\MF{p}^2 + r^2
\\
     s \frac{\partial s}{\partial \MF{u}}
= k^2p \frac{\partial p}{\partial \MF{u}}
+    r \frac{\partial r}{\partial \MF{u}},
\qquad
     s \frac{\partial s}{\partial k}
= k^2p \frac{\partial p}{\partial k}
+    r \frac{\partial r}{\partial k} + k\MF{p}^2
\\[1ex]
       s \frac{\partial^2 s}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   s}{\partial \MF{u}  } \biggr)^2
=   k^2p \frac{\partial^2 p}{\partial \MF{u}^2}
+ k^2 \biggl( \frac{\partial p}{\partial \MF{u}} \biggr)^2
+      r \frac{\partial^2 r}{\partial \MF{u}^2}
+ \biggl( \frac{\partial   r}{\partial \MF{u}  } \biggr)^2,
\end{gather*}
or, on substitution,
\begin{gather*}
  \biggl( \frac{\partial s}{\partial \MF{u}} \biggr)^2
= s      \frac{\partial^2 s}{\partial \MF{u}^2} + k^2 \MF{p}^2,
\qquad
  \biggl( \frac{\partial p}{\partial \MF{u}} \biggr)^2
= p      \frac{\partial^2 p}{\partial \MF{u}^2} + s^2,
\qquad
  \biggl(\frac{\partial r}{\partial \MF{u}} \biggr)^2
= r     \frac{\partial^2 r}{\partial \MF{u}^2} + k^2s^2 - k^2 \MF{p}^2,
\\[1ex]
  s\, \biggl(        \frac{\partial^2 s}{\partial \MF{u}^2}
       + 2k^2\MF{u}  \frac{\partial s}{\partial \MF{u}}
       + 2k(1 - k^2) \frac{\partial s}{\partial k} + k^2\MF{u}^2s \biggr)
\\[1ex]
= k^2p\, \biggl(     \frac{\partial^2 p}{\partial \MF{u}^2}
       + 2k^2\MF{u}  \frac{\partial p}{\partial \MF{u}}
       + 2k(1 - k^2) \frac{\partial p}{\partial k}
       + (1 - k^2 + k^2\MF{u}^2) p \biggr)
\\[1ex]
+ r\, \biggl(        \frac{\partial^2 r}{\partial \MF{u}^2}
       + 2k^2\MF{u}  \frac{\partial r}{\partial \MF{u}}
       + 2k(1 - k^2) \frac{\partial r}{\partial k}
       + (k^2 + k^2\MF{u}^2) r \biggr).
\end{gather*}
From this it follows that
\[
\tag{7.}
              \frac{\partial^2 r}{\partial \MF{u}^2}
+ 2k^2 \MF{u}      \frac{\partial r}{\partial \MF{u}}
+ 2k(1 - k^2) \frac{\partial r}{\partial k} + (k^2 + k^2 \MF{u}^2)r = 0.
\]
The series for $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ can now be expanded without difficulty using equations (4 -- 7), which we may gather here once more: \Pg{356}
\[
\tag{8.}
\left\{\begin{alignedat}{10}
\frac{\partial^2 \Alrm(\MF{u})}{\partial \MF{u}^2} &+
    2k^2 \MF{u} \frac{\partial \Alrm(\MF{u})}{\partial \MF{u}} &&+
    2k(1-k^2) \frac{\partial \Alrm(\MF{u})}{\partial k} &&+
    k^2 \MF{u}^2 \Alrm(\MF{u}) = 0
\\[1ex]
\frac{\partial^2 \Alrm(\MF{u})_1}{\partial \MF{u}^2} &+
    2k^2 \MF{u} \frac{\partial \Alrm(\MF{u})_1}{\partial \MF{u}} &&+
    2k(1-k^2) \frac{\partial \Alrm(\MF{u})_1}{\partial k} &&+
    (1 - k^2 + k^2 \MF{u}^2) \Alrm(\MF{u})_1 = 0
\\[1ex]
\frac{\partial^2 \Alrm(\MF{u})_2}{\partial \MF{u}^2} &+
    2k^2 \MF{u} \frac{\partial \Alrm(\MF{u})_2}{\partial \MF{u}} &&+
    2k(1-k^2) \frac{\partial \Alrm(\MF{u})_2}{\partial k} &&+
    (1 + k^2 \MF{u}^2) \Alrm(\MF{u})_2 = 0
\\[1ex]
\frac{\partial^2 \Alrm(\MF{u})_3}{\partial \MF{u}^2} &+
    2k^2 \MF{u} \frac{\partial \Alrm(\MF{u})_3}{\partial \MF{u}} &&+
    2k(1-k^2) \frac{\partial \Alrm(\MF{u})_3}{\partial k} &&+
    (k^2 + k^2 \MF{u}^2) \Alrm(\MF{u})_3 = 0.
\end{alignedat}\right.
\]
In doing so we can also make use, to advantage, of the relations
\[
\tag{9.}
\left\{\begin{aligned}
\Alrm \Bigl( k\MF{u}, \smfrac{1}{k} \Bigr)_1 &= k \Alrm(\MF{u}, k)_1 &
\Alrm \Bigl( k\MF{u}, \smfrac{1}{k} \Bigr)_2 &=   \Alrm(\MF{u}, k)_3
\\[1ex]
\Alrm \Bigl( k\MF{u}, \smfrac{1}{k} \Bigr)_3 &= \phantom{k}\Alrm(\MF{u}, k)_2 &
\Alrm \Bigl( k\MF{u}, \smfrac{1}{k} \Bigr)\phantom{_1}   &=   \Alrm(\MF{u}, k),
\end{aligned}\right.
\]
which are easy to prove. Here are the results of the straightforward calculation.

Let $\frakm$, $\frakn$ be integers that independently run through all the values from $0$ to $+\infty$. Then
\[
\tag{10.}
\left\{\begin{aligned}
  \Alrm(\MF{u})   &= 1 - \mathbf{S} \left\{ \Pow{(-1)}{\frakm+\frakn}
    a_{\frakm, \frakn} k^{2\frakm + 2} \centerdot
    \frac{\MF{u}^{2\frakm + 2\frakn + 4}}{(2\frakm + 2\frakn + 4)!} \right\}
  \\[1ex]
  \Alrm(\MF{u})_1 &=  \phantom{1 -{}}\mathbf{S} \left\{ \Pow{(-1)}{\frakm + \frakn}
    b_{\frakm, \frakn} k^{2\frakm} \centerdot
    \frac{\MF{u}^{2\frakm + 2\frakn + 1}}{(2\frakm + 2\frakn + 1)!} \right\}
  \\[1ex]
  \Alrm(\MF{u})_2 &= 1 - \mathbf{S} \left\{ \Pow{(-1)}{\frakm + \frakn}
    c_{\frakm, \frakn} k^{2\frakm} \centerdot
    \frac{\MF{u}^{2\frakm + 2\frakn + 2}}{(2\frakm + 2\frakn + 2)!} \right\}
  \\[1ex]
  \Alrm(\MF{u})_3 &= 1 - \mathbf{S} \left\{ \Pow{(-1)}{\frakm + \frakn}
    c_{\frakm, \frakn} k^{2\frakn + 2} \centerdot
    \frac{\MF{u}^{2\frakm + 2\frakn + 2}}{(2\frakm + 2\frakn + 2)!} \right\}.
\end{aligned}\right.
\]
In these formulas $\frakn!$ denotes the product $(1\centerdot 2\dotsm\frakn)$, and
\[
a_{\frakm, \frakn} \quad b_{\frakm, \frakn} \quad c_{\frakm, \frakn}
\]
are integers to be calculated by the following recurrence formulas:
\[
\tag{11.}
\left\{\begin{alignedat}{10}
  a_{\frakm, \frakn} &= (4 \frakm + 4) a_{\frakm, \frakn-1} &&+
    (4\frakn + 4\Sic{76}) a_{\frakm-1, \frakn} &&-
    (2\frakm + 2\frakn + 1)(2\frakm + 2\frakn + 2)
    a_{\frakm-1, \frakn-1}
  \\
  b_{\frakm, \frakn} &= (4 \frakm + 1) b_{\frakm, \frakn-1} &&+
    (4\frakn + 1\Sic{77}) b_{\frakm-1, \frakn} &&-
    (2\frakm + 2\frakn - 2)(2\frakm + 2\frakn - 1)
    b_{\frakm-1, \frakn-1}
  \\
  c_{\frakm, \frakn} &= (4 \frakm + 1) c_{\frakm, \frakn-1} &&+
    (4\frakn + 4) c_{\frakm-1, \frakn} &&-
    (2\frakm + 2\frakn - 1)(2\frakm + 2\frakn)
    c_{\frakm-1, \frakn-1}.
\end{alignedat}\right.
\]
In using these formulas one must take
\[
a_{0, 0} = 2, \quad b_{0, 0} = 1, \quad c_{0, 0} = 1, \quad
c_{1, 0} = 2, \quad c_{0, 1} = 1
\]
\Pg{357} and give the value zero to every coefficient for which one of the indices becomes negative. Further, in the first formula we must have $\frakm+\frakn>0$, and likewise in the second, while in the third we must have $\frakm+\frakn>1$. We also have
\[
  a_{\frakm, \frakn} = a_{\frakn, \frakm} \qquad
  b_{\frakm, \frakn} = b_{\frakn, \frakm}.
\]
Since it may be useful to have a number of terms of the series for $\Alrm(\MF{u})$ and so on worked out explicitly, I give here the fully calculated expressions for their first 10 coefficients as well.

\noindent\begin{minipage}{\linewidth}
\footnotesize
\[
\Alrm(\MF{u})
  = 1 - \MF{A}_2 \frac{\MF{u}^4}{4!}
      + \MF{A}_3 \frac{\MF{u}^6}{6!} - \dotsb
      + \Pow{(-1)}{\frakm-1} \MF{A}_\frakm
        \frac{\MF{u}^{2\frakm}}{(2\frakm)!} \dotsb
\]
\begin{flalign*}
&\multispan{1}{\rule{\textwidth}{0pt}}\\[-\baselineskip]
& \MF{A}_2\phantom{{}_1} = 2\,k^2 \\
& \MF{A}_3\phantom{{}_1} = 8(k^2+k^4) \\
& \MF{A}_4\phantom{{}_1} = 32(k^2+k^6) + 68\,k^4 \\
& \MF{A}_5\phantom{{}_1} = 128 (k^2 + k^8) + 480(k^4 + k^6) \\
& \MF{A}_6\phantom{{}_1} = 512 (k^2 + k^{10}) + 3008\Sic{78} (k^4 + k^8) + 5400\,k^6 \\
& \MF{A}_7\phantom{{}_1} = 2048(k^2+k^{12}) + 17408(k^4 + k^{10})
                    + 49568(k^6 + k^8)\Sic{79} \\
& \MF{A}_8\phantom{{}_1} = 8192 (k^2+k^{14}) + 95232 (k^4 + k^{12})
                    + 395520 (k^6 + k^{10}) + 603376\,k^8  \\
& \MF{A}_9\phantom{{}_1} = 32768 (k^2+k^{16})+ 499712(k^4+k^{14})
                    + 2853888(k^6+k^{12})+5668096 (k^8 + k^{10}) \\
& \MF{A}_{10} = 131072 (k^2+k^{18}) + 2539520 (k^4+k^{16})
         + 19097600 (k^6 + k^{14})  \\
&\multispan{1}{$\hfill {}+ 38153728 (k^8 + k^{12}) + 42090784\,k^{10}$}
\end{flalign*}
etc.
\end{minipage}
\noindent\begin{minipage}{\linewidth}
\footnotesize
\[
\Alrm(\MF{u})_1
  = \MF{u} - \MF{B}_1 \frac{\MF{u}^3}{3!}
           + \MF{B}_2 \frac{\MF{u}^5}{5!} - \dotsb
           + \Pow{(-1)}{\frakm} \MF{B}_\frakm
             \frac{\MF{u}^{2\frakm+1}}{(2\frakm+1)!} \dotsb
\]
\begin{flalign*}
&\multispan{1}{\rule{\textwidth}{0pt}}\\[-\baselineskip]
& \MF{B}_1\phantom{{}_1} = 1+k^2 \\
& \MF{B}_2\phantom{{}_1} = 1+k^4 + 4\,k^2 \\
& \MF{B}_3\phantom{{}_1} = 1+k^6+ 9 (k^2+k^4) \\
& \MF{B}_4\phantom{{}_1} = 1+k^8 + 16 (k^2+k^6) - 6\,k^4 \\
& \MF{B}_5\phantom{{}_1} = 1+k^{10} + 25 (k^2+k^8) - 494 (k^4+k^6) \\
& \MF{B}_6\phantom{{}_1} = 1 +k^{12} + 36 (k^2+k^{10}) - 5781 (k^4+k^8)
                    - 12184\,k^6 \\
& \MF{B}_7\phantom{{}_1} = 1+k^{14} + 49 (k^2+k^{12}) - 55173 (k^4+k^{10})
                    - 179605 (k^6+k^8) \\
& \MF{B}_8\phantom{{}_1} = 1 + k^{16} + 64 (k^2+k^{14})
            - 502892 (k^4+k^{12}) - 2279488 (k^6+k^{10})-3547930\,k^8 \\
& \MF{B}_9\phantom{{}_1} = 1+k^{18}+81(k^2+k^{16}) - 4537500 (k^4+k^{14})
                    - 27198588(k^6+k^{12}) \\
&\multispan{1}{$\hfill {}- 59331498 (k^8+k^{10})$} \\
& \MF{B}_{10} = 1 + k^{20}+ 100(k^2 + k^{18}) - 40856715 (k^4+ k^{16})
         - 313180080(k^6+k^{14}) \\
&\multispan{1}{$\hfill {}- 909015270\Sic{80} (k^8 + k^{12}) - 1278530856\,k^{10}$}
\end{flalign*}
etc.
\end{minipage}

\Pg{358} \noindent\begin{minipage}{\linewidth}
\footnotesize
\[
\Alrm(\MF{u})_2
  =  1 - \MF{C}_1\frac{\MF{u}^2}{2!}
       + \MF{C}_2\frac{\MF{u}^4}{4!} - \dotsb
       + \Pow{(-1)}{\frakm} \MF{C}_\frakm
         \frac{\MF{u}^{2\frakm}}{(2\frakm)!} \cdots
\]
\begin{flalign*}
&\multispan{1}{\rule{\textwidth}{0pt}} &&\\[-\baselineskip]
& \MF{C}_1\phantom{{}_1} = 1  \\
& \MF{C}_2\phantom{{}_1} = 1+2\,k^2 \\
& \MF{C}_3\phantom{{}_1} = 1+6\,k^2+8\,k^4 \\
& \MF{C}_4\phantom{{}_1} = 1 + 12\,k^2 + 60\,k^4 + 32\,k^6  \\
& \MF{C}_5\phantom{{}_1} = 1 + 20\,k^2 + 348\,k^4+ 448\,k^6 + 128\,k^8 \\
& \MF{C}_6\phantom{{}_1} = 1 + 30\,k^2+ 2372\,k^4+ 4600\,k^6+ 2880\,k^8
      + 512 \,k^{10}\\
& \MF{C}_7\phantom{{}_1} = 1 + 42\,k^2+19308\,k^4 + 51816\,k^6
      + 45024\,k^8 + 16896\,k^{10} + 2048\,k^{12}\\
& \MF{C}_8\phantom{{}_1} = 1 + 56\,k^2 + 169320\,k^4+ 628064\,k^6+ 757264\,k^8
      + 370944\,k^{10} + 93184\,k^{12}+8192\,k^{14}  &&\\
& \MF{C}_9\phantom{{}_1} = 1 + 72\,k^2+ 1515368\,k^4+7594592\,k^6
      + 12998928\,k^8 + 9100288\,k^{10}\\
&\multispan{1}{$\hfill {}+ 2725888\,k^{12} + 491520\,k^{14}
      + 32768\,k^{16} $}  &&\\
& \MF{C}_{10} = 1 + 90\,k^2 + 13623480\,k^4 + 89348080\,k^6 + 211064400\,k^8
      + 219361824\,k^{10}\\
&\multispan{1}{$\hfill {}+ 100242944\,k^{12} + 18450432\,k^{14} + 2506752\,k^{16} + 131072\,k^{18} $}  &&
\end{flalign*}
etc.
\[
\Alrm(\MF{u})_3
  =  1 - \MF{D}_1\frac{\MF{u}^2}{2!}
       + \MF{D}_2 \frac{\MF{u}^4}{4!} - \dotsb
       + \Pow{(-1)}{\frakm} \MF{D}_\frakm
         \frac{\MF{u}^{2\frakm}}{(2\frakm)!} \dotsb
\]
\begin{flalign*}
&\multispan{1}{\rule{\textwidth}{0pt}} &&\\[-\baselineskip]
& \MF{D}_1\phantom{{}_1} = k^2 \\
& \MF{D}_2\phantom{{}_1} = 2\,k^2 + k^4 \\
& \MF{D}_3\phantom{{}_1} = 8\,k^2 + 6\,k^4 + k^6 \\
& \MF{D}_4\phantom{{}_1} = 32\,k^2+ 60\,k^4+ 12\,k^6+ k^8 \\
& \MF{D}_5\phantom{{}_1} = 128\,k^2 + 448\,k^4 + 348\,k^6+ 20\,k^8+ k^{10} \\
& \MF{D}_6\phantom{{}_1} = 512\,k^2+ 2880\,k^4+ 4600\,k^6\Sic{81}+ 2372\,k^8
      + 30\,k^{10}+k^{12} \\
& \MF{D}_7\phantom{{}_1} = 2048\,k^2+ 16896\,k^4+ 45024\,k^6+ 51816\,k^8
      + 19308\,k^{10}+ 42\,k^{12} + k^{14} \\
& \MF{D}_8\phantom{{}_1} = 8192\,k^2+ 93184\,k^4+ 370944\,k^6 + 757264\,k^8
      + 628064\,k^{10} + 169320\,k^{12} + 56\,k^{14} + k^{16}  &&\\
& \MF{D}_9\phantom{{}_1} = 32768\,k^2 + 491520\,k^4+ 2725888\,k^6+ 9100288\,k^8
      + 12998928\,k^{10} \\
&\multispan{1}{$\hfill {}+ 7594592\,k^{12} + 1515368\,k^{14}+ 72\,k^{16}
      + k^{18} $}  &&\\
& \MF{D}_{10} = 131072\,k^2 + 2506752\,k^4+ 18450432\,k^6
      + 100242944\,k^8+219361824\,k^{10} \\
&\multispan{1}{$\hfill {}+ 211064400\,k^{12} + 89348080\,k^{14}
      + 13623480\,k^{16} + 90\,k^{18} + k^{20} $}  &&
\end{flalign*}
etc.\par\vspace{1.2ex}
\end{minipage}\par\medskip

If we arrange these expressions for $\Alrm(\MF{u})$ and so on in powers of $k$, the coefficients appear as infinite series, but these series can be summed.

\Sect{11}{\Pg{359}§~11}{Transition to \Auth{Jacobi}'s series.}{§ 11 Transition to Jacobi's series}

Let me now show how one can pass from the functions $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ to the infinite series by which \Auth{Jacobi} taught us to express the elliptic functions. Here, however, I assume that the absolute value of the modulus $k$ is less than one, which is permissible because the formulas
\begin{align*}
  \Alrm\left(k\MF{u}, \smfrac{1}{k}\right)_{\phantom{1}}   &= \Alrm(\MF{u}, k)   &
  \Alrm\left(k\MF{u}, \smfrac{1}{k}\right)_2 &=   \Alrm(\MF{u}, k)_3 \\
  \Alrm\left(k\MF{u}, \smfrac{1}{k}\right)_1 &= k \Alrm(\MF{u}, k)_1 &
  \Alrm\left(k\MF{u}, \smfrac{1}{k}\right)_3 &=   \Alrm(\MF{u}, k)_2 \end{align*}
allow each of the 4 functions named above, if the absolute value of the modulus exceeds unity, to be reduced to another for which it is less than 1.

Under this assumption, set
\[
\tag{1.}
  \int_0^1 \frac{d\xi}{\sqrt{1 - \xi^2} \sqrt{1-k^2\xi^2}} = \MF{K}, \quad
  \int_1^{\fnfrac{1}{k}}
           \frac{d\xi}{\sqrt{\xi^2 - 1} \sqrt{1-k^2\xi^2}} = \MF{K}'.
\]
To give these integrals a definite meaning, let the radical $\sqrt{1-k^2\xi^2}$ in both integrations have the value given by the series
\[
1 - \frac{1}{2}k^2\, \xi^2 - \frac{1}{2\centerdot 4}k^4\, \xi^4 -
\frac{1\centerdot 3}{2\centerdot 4\centerdot 6}k^6\, \xi^6 - \dotsb,
\]
and take in the first
\[
\sqrt{1-\xi^2} = 1 - \frac{1}{2}\xi^2 - \frac{1}{2\centerdot 4}\xi^4 -
\frac{1\centerdot 3}{2\centerdot 4\centerdot 6}\xi^6 - \dotsb,
\]
and in the second
\[
\sqrt{\xi^2-1} = \xi - \frac{1}{2}\xi^{-1}\Sic{82} - \frac{1}{2\centerdot 4}\xi^{-3}\Sic{83} -
\frac{1\centerdot 3}{2\centerdot 4\centerdot 6}\xi^{-5}\Sic{84} - \dotsb.
\]
Then, if we denote the series
\[
1 + \biggl(\frac{1}{2}\biggr)^2 k^2 +
\biggl(\frac{1\centerdot 3}{2\centerdot 4}\biggr)^2 k^4 + \dots +
\biggl(\frac{1\centerdot 3 \dotsm (2n-1)}{2\centerdot 4 \dotsm\hfill 2n\hfill}\biggr)^2 k^{2n} + \dotsb
\quad\text{by}\quad \mathfrak{K},
\]
and the sum of its first $(n + 1)$ terms
\[
1 + \biggl(\frac{1}{2}\biggr)^2 k^2 +
\biggl(\frac{1\centerdot 3}{2\centerdot 4}\biggr)^2 k^4 + \dots +
\biggl(\frac{1\centerdot 3 \dotsm (2n-1)}{2\centerdot 4 \dotsm\hfill 2n\hfill}
  \biggr)^2 k^{2n}\Sic{85}
\quad\text{by}\quad \mathfrak{K}_n,
\]
we get \Pg{360}
\[
\tag{2.}
\left\{\begin{aligned}
  \MF{K}\phantom{'} &= \frac{\pi}{2} \mathfrak{K} \\
  \MF{K}' &= \mathfrak{K} \log \biggl(\frac{4}{k}\biggr) - (\mathfrak{K} - 1) -
  \frac{2}{3\centerdot 4}(\mathfrak{K} - \mathfrak{K}_1) -
  \frac{2}{5\centerdot 6}(\mathfrak{K} - \mathfrak{K}_2) - \dotsb,
\end{aligned}\right.
\]
and the following equations:
\[
\tag{3.}
\left\{\begin{aligned}
  & \sn(\MF{K}) = 1
  && \cn(\MF{K}) = 0
  && \dn(\MF{K}) = k'
  \\
  & \sn(\MF{K}-i\MF{K}') = \smfrac{1}{k}
  && \cn(\MF{K}-i\MF{K}') = \smfrac{k'i}{k}
  && \dn(\MF{K}-i\MF{K}') = 0,
\end{aligned}\right.
\]
in which
\[
\tag{4.}
k' = \sqrt{1-k^2} = 1 - \frac{1}{2}k^2 - \frac{1}{2\centerdot 4}k^4 - \dotsb.
\]

These equations must be derived, and the series for $\MF{K}$ and $\MF{K}'$ worked out, in a somewhat different way from the usual one, given the path taken here to establish the theory of the elliptic functions. I will not go into this further here, however, but refer instead to the next chapter, where everything that would have to be said here will be duly discussed in the more general investigations to be undertaken there.

The formulas for $\sn(\MF{u}\pm \MF{v})$, $\cn(\MF{u}\pm \MF{v})$, $\dn(\MF{u}\pm \MF{v})$ then lead, when we set $\MF{v}=\MF{K}$ and $\MF{v}=\MF{K}-i\MF{K}'$, to the relations
\begin{gather*}
  \tag{5.}
  \left\{\begin{aligned}
\multispan{2}{\rule{13em}{0pt}}&
\multispan{2}{\rule{13em}{0pt}}
\\[-\baselineskip]
    \sn(\MF{u}+\MF{K}) &= \frac{\cn \MF{u}}{\dn \MF{u}} &
    \sn(\MF{u}-\MF{K}) &= - \frac{\cn \MF{u}}{\dn \MF{u}} \\[1ex]
    \cn(\MF{u}+\MF{K}) &= \frac{-k' \sn \MF{u}}{\dn \MF{u}} &
    \cn(\MF{u}-\MF{K}) &= \frac{k' \sn \MF{u}}{\dn \MF{u}} \\[1ex]
    \dn(\MF{u}+\MF{K}) &= \frac{k'}{\dn \MF{u}} &
    \dn(\MF{u}-\MF{K}) &= \frac{k'}{\dn \MF{u}}
  \end{aligned}\right. \\[1.5ex]
  \tag{6.}
  \left\{\begin{aligned}
\multispan{2}{\rule{13em}{0pt}}&
\multispan{2}{\rule{13em}{0pt}}
\\[-\baselineskip]
    \sn(\MF{u}+\MF{K}-i\MF{K}') &= \frac{\dn \MF{u}}{k \cn \MF{u}} &
    \sn(\MF{u}-\MF{K}+i\MF{K}') &= - \frac{\dn \MF{u}}{k \cn \MF{u}} \\[1ex]
    \cn(\MF{u}+\MF{K}-i\MF{K}') &= \frac{k'i}{k \cn \MF{u}} &
    \cn(\MF{u}-\MF{K}+i\MF{K}') &= \frac{k'i}{k \cn \MF{u}} \\[1ex]
    \dn(\MF{u}+\MF{K}-i\MF{K}') &= - \frac{ik' \sn \MF{u}}{\cn \MF{u}} &
    \dn(\MF{u}-\MF{K}+i\MF{K}') &= \frac{ik' \sn \MF{u}}{\cn \MF{u}}.
  \end{aligned}\right.
\end{gather*}
And if in the latter formulas we put $\MF{u}-\MF{K}$ and also $\MF{u}+\MF{K}$ in place of $\MF{u}$, we get \Pg{361}
\[
\tag{7.}
\left\{ \begin{alignedat}{4}
& \sn(\MF{u} + i\MF{K}') &= \Neg \frac{1}{k \sn\MF{u}} \qquad
& \sn(\MF{u} - i\MF{K}') &= \frac{1}{k \sn\MF{u}}
\\[1ex]
& \cn(\MF{u} + i\MF{K}') &= \frac{-i\dn\MF{u}}{k\sn\MF{u}}\Sic{86} \qquad
& \cn(\MF{u} - i\MF{K}') &= \frac{ i\dn\MF{u}}{k\sn\MF{u}}\Sic{87}
\\[1ex]
& \dn(\MF{u} + i\MF{K}') &= \frac{-i\cn\MF{u}}{\sn\MF{u}} \qquad
& \dn(\MF{u} - i\MF{K}') &= \frac{ i\cn\MF{u}}{\sn\MF{u}}.
\end{alignedat}\right.
\]
Now (5, 7) give
\[
\tag{8.}
\left\{ \begin{aligned}
  \sn(\MF{u} +  \MF{K})  &=    -\sn(\MF{u}- \MF{K}) &\qquad
  \sn(\MF{u} + i\MF{K}') &= \Neg\sn(\MF{u}-i\MF{K}')
\\[1ex]
  \cn(\MF{u} +  \MF{K})  &=    -\cn(\MF{u}- \MF{K}) &\qquad
  \cn(\MF{u} + i\MF{K}') &=    -\cn(\MF{u}-i\MF{K}')
\\[1ex]
  \dn(\MF{u} +  \MF{K})  &= \Neg\dn(\MF{u}- \MF{K}) &\qquad
  \dn(\MF{u} + i\MF{K}') &=    -\dn(\MF{u}-i\MF{K}'),
\end{aligned}\right.
\]
and on putting $\MF{u}+\MF{K}$ and $\MF{u}+i\MF{K}'$ in place of $\MF{u}$, these give
\[
\tag{9.}
\left\{
  \begin{aligned}
  \sn(\MF{u} +  2\MF{K})  &=    -\sn \MF{u} &\qquad
  \sn(\MF{u} + 2i\MF{K}') &= \Neg\sn \MF{u}
\\[1ex]
  \cn(\MF{u} +  2\MF{K})  &=    -\cn \MF{u} &\qquad
  \cn(\MF{u} + 2i\MF{K}') &=    -\cn \MF{u}
\\[1ex]
  \dn(\MF{u} +  2\MF{K})  &= \Neg\dn \MF{u} &\qquad
  \dn(\MF{u} + 2i\MF{K}') &=    -\dn \MF{u}.
\end{aligned}\right.
\]
Finally these equations lead to the following more general ones, in which $\frakm$, $\frakn$ denote arbitrary integers:
\[
\tag{10.}
\left\{
\begin{aligned}
  \sn(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')
&= \Pow{(-1)}{\frakm}\sn \MF{u}  \\
  \cn(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')
&= \Pow{(-1)}{\frakm + \frakn}\cn \MF{u}  \\
  \dn(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')
&= \Pow{(-1)}{\frakn}\dn \MF{u}.
\end{aligned}\right.
\]
Further, if we denote
\begin{gather*}
  \frac{d\, \Alrm(\MF{u})}{d\MF{u}} \quad\text{by $\Alrm'(\MF{u})$, one has},
\\[1ex]
\tag{11.}
  d\, \frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} = -k^2 \sn^2 \MF{u}\, d\MF{u},
\end{gather*}
or, on changing the variable,
\begin{gather*}
  \xi = \sn \MF{u},  \\[1ex]
\tag{12.}
  d\, \frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})}
= -\frac{k^2 \xi^2\, d\xi}{\sqrt{1-\xi^2} \sqrt{1-k^2\xi^2}}.
\end{gather*}
So if we set
\[
\tag{13.}
\int_0^1 \frac{k^2 \xi^2\, d\xi}{\sqrt{1-\xi^2} \sqrt{1-k^2\xi^2}} = \MF{J},
\quad
\int_1^{\fnfrac{1}{k}}
  \frac{k^2 \xi^2\, d\xi}{\sqrt{\xi^2-1} \sqrt{1-k^2\xi^2}} = \MF{J}',
\]
specifying that in each integration $\xi$ and the \Pg{362} radicals are to run through the same values as in the corresponding integration that gives $\MF{K}$ or $\MF{K}'$, we find
\[
\tag{14.}
\frac{\Alrm'(\MF{K})}{\Alrm(\MF{K})} = -\MF{J} \quad
\frac{\Alrm'(\MF{K}-i\MF{K}')}{\Alrm(\MF{K}-i\MF{K}')} = -\MF{J}+i\MF{J}'.
\]
But equations (11, 8) give
\[
d \frac{\Alrm'(\MF{u}+\MF{K})}{\Alrm(\MF{u}+\MF{K})} =
d \frac{\Alrm'(\MF{u}-\MF{K})}{\Alrm(\MF{u}-\MF{K})},
\]
and hence
\[
\frac{\Alrm'(\MF{u}+\MF{K})}{\Alrm(\MF{u}+\MF{K})} =
\frac{\Alrm'(\MF{u}-\MF{K})}{\Alrm(\MF{u}-\MF{K})} + \MF{C},
\]
where $\MF{C}$ denotes a quantity independent of $\MF{u}$. Taking $\MF{u} = 0$ and noting that $\Alrm(\MF{u})$ is an even function and $\Alrm'(\MF{u})$ an odd function of $\MF{u}$, we find
\[
\MF{C} = \frac{\Alrm'(\MF{K})}{\Alrm(\MF{K})} -
\frac{\Alrm'(-\MF{K})}{\Alrm(-\MF{K})} =
2\frac{\Alrm'(\MF{K})}{\Alrm(\MF{K})} = -2\MF{J}.
\]
Now put $\MF{u}+\MF{K}$ in place of $\MF{u}$ in the preceding equation to get
\[
\tag{15.}
\frac{\Alrm'(\MF{u}+2\MF{K})}{\Alrm(\MF{u}+2\MF{K})} =
\frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} - 2\MF{J}.
\]
In much the same way we find
\[
\tag{16.}
\frac{\Alrm'(\MF{u}+2\MF{K}-2i\MF{K}')}{\Alrm(\MF{u}+2\MF{K}-2i\MF{K}')} =
\frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} - 2\MF{J} + 2i\MF{J}'.
\]
And if in this equation we put $\MF{u}+2i\MF{K}'$ in place of $\MF{u}$, we get
\[
\tag{17.}
\frac{\Alrm'(\MF{u}+2i\MF{K}')}{\Alrm(\MF{u}+2i\MF{K}')} =
\frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} - 2i\MF{J}',
\]
after which we can derive from (15, 17) the more general relation
\[
\tag{18.}
\frac{\Alrm'(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')}
     {\Alrm(\MF{u} + 2\frakm \MF{K} + 2\frakn i\MF{K}')} =
\frac{\Alrm'(\MF{u})}{\Alrm(\MF{u})} - 2\frakm \MF{J} - 2\frakn i\MF{J}'\Sic{88}.
\]

Now, for brevity, set
\[
\tag{19.}
\left\{\begin{alignedat}{2}
  \frakm \MF{K} &+ \frakn i\MF{K}' &&= \omega \\
  \frakm \MF{J} &+ \frakn i\MF{J}' &&= \eta.
\end{alignedat}\right.
\]
The preceding equation then gives
\[
\Alrm(\MF{u} + 2\omega) = \MF{C} \centerdot \Pow{e}{-2\eta \MF{u}}\Alrm(\MF{u}),
\]
where $\MF{C}$ denotes a constant. To determine it, put $\MF{u}=-\omega$, which gives \Pg{363}
\[
\Alrm(\omega) = \MF{C}\Pow{e}{2\eta\omega}\Alrm(-\omega)
  = \MF{C}\Pow{e}{2\eta\omega}\Alrm(\omega),
\]
and hence, unless $\Alrm(\omega) = 0$, $\MF{C} = \Pow{e}{-2\eta\omega}$. But as the equation
\[
\frac{d^2\log\Alrm(\MF{u})}{d\MF{u}^2} = -k^2\sn^2 \MF{u}
\]
shows, we have $\Alrm(\omega)$ ${}=0$ only when $\sn\omega=\infty$; and as formulas (7, 10) show, this happens only if $\frakm$ is taken to be even and $\frakn$ odd. In that case, however, the equation
\[
\frac{d^2\log\Alrm(\MF{u})_1}{d\MF{u}^2} = - \frac{1}{\sn^2 \MF{u}}
\]
shows that we do not have $\Alrm(\omega)_1$ ${}=0$; and since by (10.) we now have $\sn(\MF{u}+2\omega) = \sn \MF{u}$, so that the preceding equation for $\Alrm(\MF{u}+2\omega)$ gives
\[
\Alrm(\MF{u}+2\omega)_1 = \MF{C}\Pow{e}{-2\eta\MF{u}}\Alrm(\MF{u})_1,
\]
we now find, on setting $\MF{u}=-\omega$ again, that $\MF{C}=-\Pow{e}{-2\eta\omega}$. Accordingly we have
\[
\Alrm(\MF{u}+2\omega) = \pm \Pow{e}{-2\eta(\MF{u}+\omega)}\Alrm(\MF{u}),
\]
where the lower sign applies if $\frakm$ is even and $\frakn$ odd at the same time, or if the product $(\frakm+1)\frakn$ is odd. Hence
\[
\Alrm(\MF{u}+2\omega) = \Pow{(-1)}{(\frakm+1)\frakn} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u}).
\]
Combining this equation with those given under (10.) yields the following relations for the functions $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$:
\[
\tag{20.}
\left\{
\begin{aligned}
  \Alrm(\MF{u}+2\omega)_{\phantom{1}} &=
    \Pow{(-1)}{\frakm \frakn + \frakn} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u}) \\
  \Alrm(\MF{u}+2\omega)_1 &=
    \Pow{(-1)}{\frakm \frakn + \frakm + \frakn} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u})_1 \\
  \Alrm(\MF{u}+2\omega)_2 &=
    \Pow{(-1)}{\frakm \frakn + \frakm} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u})_2 \\
  \Alrm(\MF{u}+2\omega)_3 &=
    \Pow{(-1)}{\frakm \frakn} \Pow{e}{-2\eta(\MF{u}+\omega)} \Alrm(\MF{u})_3\;.
\end{aligned}\right.
\]
These equations express characteristic properties of the functions $\Alrm(\MF{u})$ and so on, and lead in a simple way to their representation by \Auth{Jacobi}'s series. The familiar relation among the quantities $\MF{K}$, $\MF{K}'$, $\MF{J}$, $\MF{J}'$ is essential here; it can be derived from the preceding formulas as follows.

\Pg{364} From (20.) it follows that
\begin{align*}
  \Alrm(\MF{u} + 2 \MF{K} )_3 &= \Pow{e}{-2 \MF{J} (\MF{u}+ \MF{K} )} \Alrm(\MF{u})_3  \\
  \Alrm(\MF{u} + 2i\MF{K}')_3 &= \Pow{e}{-2i\MF{J}'(\MF{u}+i\MF{K}')} \Alrm(\MF{u})_3.
\intertext{If in the first of these equations one substitutes $\MF{u}+2i\MF{K}'$ for $\MF{u}$, and in the other $\MF{u}+2\MF{K}$, one obtains }
\Alrm(\MF{u} + 2\MF{K} + 2i\MF{K}')_3 &= \Pow{e}{-2 \MF{J} (\MF{u}+2i\MF{K}'+ \MF{K} )} \Alrm(\MF{u}+2i\MF{K}')_3 \\
                     &= \Pow{e}{-2 \MF{J} (\MF{u}+2i\MF{K}'+ \MF{K} )-2i\MF{J}'(\MF{u}+i\MF{K}')} \Alrm(\MF{u})_3, \\[1ex]
\Alrm(\MF{u} + 2\MF{K} + 2i\MF{K}')_3 &= \Pow{e}{-2i\MF{J}'(\MF{u}+2\MF{K}  +i\MF{K}')} \Alrm(\MF{u}+2\MF{K})_3 \\
                     &= \Pow{e}{-2i\MF{J}'(\MF{u}+2\MF{K}  +i\MF{K}')-2\MF{J}(\MF{u}+\MF{K})} \Alrm(\MF{u})_3.
\intertext{Consequently, one must have }
  \Pow{e}{-4     \MF{J}\MF{K}'i} &= \Pow{e}{-4\MF{K}\MF{J}'i} \\
  \Pow{e}{ 4(\MF{K}\MF{J}'-\MF{J}\MF{K}')i} &= 1,
\intertext{i.e., one must have }
  \MF{K}\MF{J}' - \MF{J}\MF{K}' &= \mu\, \frac{\pi}{2},
\end{align*}
where $\mu$ denotes an integer. Now if we expand the quantities $\MF{J}$, $\MF{J}'$ in series in much the same way as $\MF{K}$, $\MF{K}'$, we get
\[
\tag{21.}
\left\{\begin{aligned}
  \MF{J}  &= \frac{\pi}{2}\, \frakJ \\
  \MF{J}' &= \frakJ\log \frac{4}{k} + 1 - (\frakJ - \frakJ_1)
      - \frac{2}{3\centerdot 4} (\frakJ - \frakJ_2)
      - \frac{2}{5\centerdot 6} (\frakJ - \frakJ_3)- \cdots,
\end{aligned}\right.
\]
where
\begin{align*}
\multispan{2}{\rule{.9\textwidth}{0pt}} \\[-1.5\baselineskip]
  \frakJ_{\phantom{1}} &= \tfrac{1}{2}k^2 +
  \tfrac{3}{4}\biggl(\frac{1}{2}\biggr)^2\! k^4 +
  \tfrac{5}{6}\biggl(\frac{1\centerdot3}{2\centerdot4}\biggr)^2\! k^6 +
  \tfrac{7}{8}\biggl(\frac{1\centerdot3\centerdot5}
                         {2\centerdot4\centerdot6}\biggr)^2\! k^8 +\cdots
\\
  \frakJ_1 &= \tfrac{1}{2} \centerdot \tfrac{1}{2}k^2, \qquad
  \frakJ_2  = \tfrac{1}{2}k^2
            + \tfrac{1}{2}\centerdot \tfrac{3}{4}
              \biggl(\frac{1}{2}\biggr)^2\! k^4 \quad\text{etc.}
\\
  \frakJ_n &=  \tfrac{1}{2} k^2
            +  \tfrac{3}{4}\biggl(\frac{1}{2}\biggr)^2\! k^4 + \dotsb +
               \frac{2n-3}{2n-2}\biggl(
                 \frac{1\centerdot3\dotsm(2n-5)}
                      {2\centerdot4\dotsm(2n-4)}\Sic{89} \biggr)^2\! k^{2n-2}
\\
\multispan{2}{\hfill${}
  + \tfrac{1}{2}\dfrac{2n-1}{2n}
    \biggl( \dfrac{1\centerdot3\dotsm(2n-3)}
                 {2\centerdot4\dotsm(2n-2)} \biggr)^2\! k^{2n} $},
\end{align*}
and we therefore have
\[
\left.\begin{aligned}
\MF{K}' &= \frac{2\MF{K}}{\pi}\log\biggl(\frac{4}{k}\biggr) + {}  \\[1ex]
\MF{J}' &= 1 + \frac{2\MF{J}}{\pi}\log\biggl(\frac{4}{k}\biggr) + {}\
\end{aligned}\right\}
\quad\text{terms that vanish for $k = 0$.}
\]
Substituting these expressions in the preceding equation, we find \Pg{365} that $\mu = 1$. It follows that
\[
\tag{22.}
\MF{K}\MF{J}'-\MF{J}\MF{K}' = \frac{\pi}{2},
\]
from which, if we set
\begin{align*}
\omega &= \frakm \MF{K}   + \frakn i\MF{K}' &
\eta &= \frakm \MF{J}  + \frakn i\MF{J}' \\
\omega' &= \frakm'\MF{K} + \frakn'i\MF{K}' &
\eta' &= \frakm'\MF{J} + \frakn'i\MF{J}'
\end{align*}
and now let $\frakm$, $\frakn$, $\frakm'$, $\frakn'$ be wholly arbitrary quantities, we get the more general relation
\[
\tag{23.}
\omega\,\eta' - \eta\,\omega' = (\frakm\,\frakn' - \frakn\,\frakm')\,\frac{\pi}{2}i.
\]

\Sect{12}{§~12}{Continuation.}{§ 12 Continuation}

Now denote by $\MF{F}(\MF{u})$ any one of the functions $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$. By what precedes, if $\frakm$, $\frakn$ are two arbitrary integers and we set
\[
\frakm \MF{K} + \frakn i\MF{K}' = \omega \qquad
\frakm \MF{J} + \frakn i\MF{J}' = \eta,
\]
then
\[
\MF{F}(\MF{u} + 2\omega) = \Pow{e}{-2\eta(\MF{u}+\omega)+m\pi i} \MF{F}(\MF{u}),
\]
where $m$ is determined for each function by formulas (20.). This equation can be written as
\[
  \Powfr{e}{\fnfrac{\eta}{2\omega}(\MF{u}+2\omega)^2
     - \fnfrac{m\pi i}{2\omega}(\MF{u}+2\omega)} \MF{F}(\MF{u}+2\omega)
= \Powfr{e}{\fnfrac{\eta\MF{u}^2}{2\omega}
     - \fnfrac{m\pi i}{2\omega}\MF{u}}           \MF{F}(\MF{u}),
\]
and then shows that
\[
\Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}
   - \fnfrac{m\pi i}{2\omega}\MF{u}} \MF{F}(\MF{u})
\]
is a \textit{periodic} function of $\MF{u}$. Now the following general theorem holds:
\begin{quote}
\textit{A single-valued periodic function of an unrestrictedly variable quantity $\MF{u}$, whether its period, which we will denote by $a$, is real or imaginary, can, if it also has the character of an integral rational function---in the sense of the term explained above---always be represented, and in only one way, by a series that converges for every value of $\MF{u}$ and has the form
\[
{\tsum\limits_\nu}
\Biggl\{\MF{A}_\nu\, \Powfr{e}{\fnfrac{2\nu\pi}{a}\MF{u}i}\Biggr\},
\]
\Pg{366} where the index $\nu$ to which the summation sign refers runs through the integers from $-\infty$ to $+\infty$, and the coefficients $\MF{A}_\nu$ are independent of $\MF{u}$}.
\end{quote}

To prove this, denote by $f(\MF{v})$ what the function in question becomes under the substitution
\[
\MF{u}=\frac{a}{2\pi}\MF{v}.
\]
We then have
\[
f(\MF{v} + 2\pi) = f(\MF{v}).
\]
Now set
\[
\MF{v} = t+ si,
\]
taking $t$, $s$ to be real quantities. Then, since $f(t+si)$ is a continuous function of $t$, $s$ and has period $2\pi$ in $t$, \Auth{Fourier}'s theorem gives
\[
2\pi i\centerdot f(t+si) = \tsum \MF{B}_\nu\, \Pow{e}{\nu ti},
\]
where
\[
\MF{B}_\nu = \int_0^{2\pi} f(t+si)\, \Pow{e}{-\nu ti}\,dt.
\]
We also know that there is no other way to represent $f(t+si)$ in this form. But not only is $f(t+si)$ a continuous function of $t$, $s$; by what we have assumed about the analytic character of $f(\MF{v})$, so are
\[
\frac{\partial f(t+si)}{\partial t} \quad\text{and}\quad
\frac{\partial f(t+si)}{\partial s} =
i\,\frac{\partial f(t+si)}{\partial t}.
\]
Thus $\MF{B}_\nu$ and $\dfrac{\partial \MF{B}_\nu}{\partial s}$ must also be continuous functions of $s$, and therefore
\begin{align*}
   \frac{\partial\centerdot \MF{B}_\nu\, \Pow{e}{\nu s}}{\partial s}
&= \frac{\partial \int_0^{2\pi} f(t+si)\,\Pow{e}{-\nu(t+si)i}\,dt}{\partial s} \\
&= \int_0^{2\pi}\biggl(\frac{\partial f(t+si)}{\partial s}
 + \nu f(t+si)\biggr)\, \Pow{e}{-\nu(t+si)i}\, dt.
\end{align*}
But
\begin{align*}
\int_0^{2\pi} \frac{\partial f(t+si)}{\partial s}\, \Pow{e}{-\nu(t+si)i}\, dt
&= i\int_0^{2\pi} \frac{\partial f(t+si)}{\partial t}\, \Pow{e}{-\nu(t+si)i}\, dt \\
&= -\nu \int_0^{2\pi} f(t+si)\, \Pow{e}{-\nu(t+si)i}\, dt,
\end{align*}
\Pg{367} since $f(t+si)\,\Pow{e}{-\nu (t+si)i}$ has the same value at $t=0$ and $t=2\pi$. Thus
\[
\frac{\partial \centerdot \MF{B}_{\nu}\, \Pow{e}{\nu s}}{\partial s} = 0,
\]
that is, the value of $\MF{B}_{\nu}\, \Pow{e}{\nu s}$ is independent of $s$ and, since $\MF{B}_\nu$ is a continuous function of this quantity, remains the same for every value of $s$. Denote it by $2\pi i \MF{A}_\nu$. Then by taking $s=0$ we get
\begin{align*}
  2\pi i \MF{A}_{\nu} &= \int_0^{2 \pi} f(t)\, \Pow{e}{-\nu ti}\, dt
\intertext{and so }
  \MF{B}_{\nu} &= 2\pi i\MF{A}_{\nu}\, \Pow{e}{-\nu s},
\intertext{and it follows that }
  f(t+si) &= \tsum\limits_{\nu} \MF{A}_{\nu}\, \Pow{e}{\nu(t+si)i}
\intertext{for all values of $t$, $s$, or }
f(\MF{v}) &= \tsum\limits_{\nu} \MF{A}_{\nu}\, \Pow{e}{\nu \MF{v}i}
\end{align*}
for every complex value of $\MF{v}$. If we now put $\smfrac{2\pi\MF{u}}{a}$ in place of $\MF{v}$, the stated series for the original function follows at once\footnotemark. \footnotetext{If we set $\Powfr{e}{\fnfrac{2\pi \MF{u}i}{a}}\!\! = x$, each value of $x$ does indeed correspond to infinitely many values of $\MF{u}$, but since these differ only by a multiple of $a$, the function under consideration takes the same value at all of them. We can therefore view it as a single-valued function of $x$, which we may denote by $\varphi(x)$. It is then easy to show that not only $\varphi(x)$ but also $\smfrac{\partial \varphi (x)}{\partial x}$ varies continuously with $x$, without ever becoming infinite, if only we fix some bound, however small, above which the absolute value of $x$ is to remain. By a theorem of \Auth{Cauchy}'s this is enough to show that $\varphi(x)$ can be represented by a series
\[
\tsum \Underset{\nu = -\infty \dots + \infty}{ \{\quad \MF{A}_\nu\, x^\nu \quad\} }
\]
that converges for every value of $x$ other than zero, and the stated theorem follows at once. Here, though, I have preferred to derive it from \Auth{Fourier}'s theorem.}

It is also easy to show that a series of the form under consideration, if it converges for \textit{every} value of $\MF{u}$, can always be converted into another series of the form
\[
\tsum \Underset{\nu = 0 \dots \infty}
               { \Bigl\{\: \MF{A}'_\nu\, \MF{u}^\nu \:\Bigr\} },
\]
\textit{which likewise converges everywhere}; this makes clear that the theorem just proved holds only when the function in question has the character of an integral rational function.

\Pg{368} Thus
\[
\Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}
    -\fnfrac{m\pi i}{2\omega}\MF{u}} \MF{F}(\MF{u})
\]
can be expanded in a series
\[
{\tsum\limits_\nu} \Bigl\{
  \MF{A}_\nu\, \Powfr{e}{\fnfrac{\nu\pi \MF{u}i}{\omega}}
\Bigr\}
\]
that converges everywhere, and we now have to determine its coefficients. We can do this as follows. Without loss of generality we may assume that $\frakm$, $\frakn$ have no common factor. We can then choose two other integers $\frakm'$, $\frakn'$ so that
\[
\frakm\, \frakn' - \frakn\, \frakm' = 1.
\]
If we denote by $\omega'$, $\eta'$, $m'$ the quantities into which $\omega$, $\eta$, $m$ pass when $\frakm'$, $\frakn'$ take the place of $\frakm$, $\frakn$, then the two equations
\[
\tag{1.}
\left\{
\begin{aligned}
  \MF{F}(\MF{u}+2\omega)
    &= \Pow{e}{-2\eta (\MF{u}+\omega )+m \pi i}\MF{F}(\MF{u})
\\
  \MF{F}(\MF{u}+2\omega')
    &= \Pow{e}{-2\eta'(\MF{u}+\omega')+m'\pi i}\MF{F}(\MF{u}),
\end{aligned}\right.
\]
hold for $\MF{F}(\MF{u})$, while the quantities $\omega$, $\eta$, $\omega'$, $\eta'$ are related by
\[
\tag{2.}
\omega\,\eta' - \eta\,\omega' = \frac{\pi}{2}i,
\]
in accordance with formula (23.) of the preceding section. We may note that these equations continue to hold on making the substitutions
\begin{alignat*}{8}
&&\omega'\!,&&\ -\omega,&&\ \eta'\!,&&\ -\eta,&&\ m'\!,&&\ -m \\
\text{for} \quad && \omega,&&\quad \omega'\!,&&\quad \eta,&&\quad \eta'\!,&&\quad m,&&\quad m',
\end{alignat*}
as we see at once if we only put $\MF{u}-2\omega$ in place of $\MF{u}$ in the first and move $\Pow{e}{-2\eta(\MF{u}-\omega)+m\pi i}$ to the other side. Thus we can derive a new equation at once from any equation that follows from the preceding (1, 2), by making the indicated substitutions.

Now denote
\[
\tag{3.}
\frac{\eta'\MF{u}^2}{2\omega'} - \frac{\eta \MF{u}^2}{2\omega} =
\frac{\pi i\MF{u}^2}{4\omega\omega'} \quad\text{by}\quad \chi(\MF{u}),
\]
and \Pg{369} set
\begin{align*}
\tag{4.}
\Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega } + \chi(\MF{u}-m'\omega)}\MF{F}(\MF{u})
&= f(\MF{u})
\\[1ex]
\tag{5.}
\Powfr{e}{\fnfrac{\eta'\MF{u}^2}{2\omega'} - \chi(\MF{u}+m \omega')}\MF{F}(\MF{u})
&= f'(\MF{u}).
\end{align*}
Then for arbitrary values of $p$, $q$ we have
\[
\tag{6.}
\left\{ \begin{alignedat}{4}
&  \chi(\MF{u} + p\omega) &&- \chi (\MF{u})
&&= \frac{p \pi i}{2 \omega'} \biggl( \MF{u} + \frac{p\omega}{2} \biggr)
\\[1ex]
&  \chi(\MF{u} + q\omega') &&- \chi (\MF{u})
&&= \frac{q \pi i}{2 \omega} \biggl( \MF{u} + \frac{q\omega'}{2} \biggr),
\end{alignedat}\right.
\]
from which it further follows that
\[
\tag{7.}
\left\{ \begin{alignedat}{4}
&   \chi(\MF{u} + p\omega + q\omega') &&- \chi(\MF{u} + q\omega')
&&= \chi(\MF{u} + p\omega) &&- \chi(\MF{u}) + \frac{pq}{2} \pi i,
\quad\text{or}
\\[1ex]
&   \chi(\MF{u} + p\omega + q\omega') &&- \chi(\MF{u} + p\omega)
&&= \chi(\MF{u} + q\omega') &&- \chi(\MF{u}) + \frac{pq}{2} \pi i.
\end{alignedat}\right.
\]

Equation (4.) can now also be written as
\[
f(\MF{u})
  = \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}
  + \chi(\MF{u}-m' \omega) - \chi (\MF{u})} \MF{F}(\MF{u}).
\]
Now
\[
  \frac{\eta' (\MF{u} + 2 \omega')^2}{2\omega'}
= \frac{\eta' \MF{u}^2}{2 \omega'} + 2\eta' (\MF{u}+ \omega'),
\]
and, by (7.), if we take $p =-m'$, $q=2$,
\[
  \chi(\MF{u} - m' \omega + 2 \omega') - \chi (\MF{u} + 2 \omega')
= \chi(\MF{u} - m' \omega ) - \chi (\MF{u}) -m' \pi i.
\]
So by (1.) we have
\[
\tag{8.}  f(\MF{u} + 2 \omega' ) = f(\MF{u}).
\]
In the same way, or by making the substitutions given above, which turn $\chi(\MF{u})$ into $-\chi(\MF{u})$, $f(\MF{u})$ into $f'(\MF{u})$, and $f'(\MF{u})$ into $f(\MF{u})$, we get
\[
\tag{9.}
  f'(\MF{u} - 2 \omega) = f'(\MF{u}) \text{, or equivalently }
  f'(\MF{u} + 2 \omega) = f'(\MF{u}).
\]
Further, noting that by (7.)
\[
  \chi( \MF{u} - m' \omega + m \omega')
= \chi (\MF{u} + m \omega') + \chi( \MF{u} - m' \omega\Sic{91} )
- \chi (\MF{u}) - \frac{mm'}{2} \pi i,
\]
and setting
\[
\tag{10.}  m \omega' - m' \omega = \Atop{0}{ \omega},
\]
we find from (4.) \Pg{370}
\[
\tag{11.}
\left\{ \begin{aligned}
  f(\MF{u})
&= \Powfr{e}{ \fnfrac{mm'}{2} \pi i + \chi (\MF{u} + \Atop{0}{\omega})} f'(\MF{u}),
\\
  f'(\MF{u})
&= \Powfr{e}{-\fnfrac{mm'}{2} \pi i - \chi (\MF{u} + \Atop{0}{\omega})} f(\MF{u}).
\end{aligned}\right.
\]
By equation (9.) we can now represent $f'(\MF{u})$ by a series
\[
  \tsum\limits_\nu
  \left\{ \MF{A}_\nu\, \Powfr{e}{\fnfrac{\nu \pi}{\omega}ui} \right\}.
\]
But by (6.) we have
\[
\tag{12.}
  \chi(\MF{u} + \Atop{0}{\omega} + 2 \nu \omega')
- \chi(\MF{u} + \Atop{0}{\omega})
= \frac{\nu \pi i}{\omega} (\MF{u} + \Atop{0}{\omega} + \nu \omega').
\]
Consequently, if we set
\[
\MF{A}_{\nu} = \MF{C}_\nu\,
  \Powfr{e}{\fnfrac{\nu \pi i}{\omega} (\Atop{0}{\omega} + \nu \omega') },
\]
then
\[
\tag{13.}
  f'(\MF{u})
= {\tsum\limits_\nu} \Bigl\{
  \MF{C}_\nu\, \Pow{e}{ \chi(\MF{u} + \Atop{0}{\omega} + 2 \nu \omega')
                   - \chi(\MF{u} + \Atop{0}{\omega}) }
  \Bigr\},
\]
and hence (by 11.)
\[
\tag{14.}
  f(\MF{u})
= \Powfr{e}{\fnfrac{mm'}{2} \pi i} {\tsum} \Bigl\{
    \MF{C}_\nu\, \Pow{e}{\chi(\MF{u} + \Atop{0}{\omega} + 2 \nu \omega')}
    \Bigr\}.
\]
Now put $\MF{u}+2\omega'$ in place of $\MF{u}$, and at the same time $\nu-1$ in place of $\nu$, which we may do because $\nu-1$ runs through all integers just as $\nu$ does. Taking (8.) into account, we get
\[
  f(\MF{u})
= \Powfr{e}{\fnfrac{mm'}{2} \pi i} {\tsum\limits_\nu} \Bigl\{
  \MF{C}_{\nu-1}\, \Pow{e}{\chi(\MF{u} + \Atop{0}{\omega} + 2\nu \omega')}
  \Bigr\}.
\]
But each coefficient in this series must agree with the corresponding coefficient in the preceding series; otherwise multiplying this series by $\Pow{e}{-\chi (\MF{u} + \Atop{0}{\omega})}$ would give a second series of the form
\[
  \tsum\limits_{\nu}
  \Bigl\{ \MF{A}'_\nu\, \Powfr{e}{\fnfrac{\nu \pi \MF{u}i}{\omega}} \Bigr\}
\]
for $f'(\MF{u})$, and there is no such series. We must therefore have $\MF{C}_\nu = \MF{C}_{\nu-1}$, so all the coefficients $\MF{C}_\nu$ have the same value, which we may denote by
\[
g\Powfr{e}{-\fnfrac{mm'}{2} \pi i}.
\]
Thus, bringing back $\MF{F}(\MF{u})$ in place of $f(\MF{u})$, we get \Pg{371}
\[
\tag{15.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}+\chi(\MF{u}-m'\omega)} \MF{F}(\MF{u})
= g\centerdot \tsum\limits_\nu\displaystyle \Bigl\{
    \Pow{e}{\chi(\MF{u}+\Atop{0}{\omega}+2\nu\omega')}
  \Bigr\},
\]
or, since
\[
\tag{16.}
  \chi(\MF{u} + \Atop{0}{\omega} + 2\nu\omega'\Sic{92}) - \chi(\MF{u}-m'\omega)
= \frac{2\nu+m}{2}\centerdot\frac{\pi i}{\omega}
  \biggl( \MF{u} - m'\omega + \frac{2\nu+m}{2}\omega' \biggr),
\]
\[
\tag{17.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \MF{F}(\MF{u})
= g\centerdot {\tsum\limits_\nu}\left\{
  \Powfr{e}{\fnfrac{2\nu+m}{2}\centerdot\fnfrac{\pi i}{\omega}
       \left( \MF{u} - m'\omega + \fnfrac{2\nu+m}{2}\omega' \right)}
    \right\}.
\]

Since $m$ is an integer, we may replace $\nu$ by $(-\nu-m)$ in this series. Combining the resulting equation with the preceding one gives
\[
\tag{18.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \MF{F}(\MF{u})
= g\centerdot \tsum\limits_\nu\displaystyle \left\{
    \Powfr{e}{-\left( \nu+\fnfrac{m}{2} \right)^2 \fnfrac{\omega'\pi}{\omega i}}\,
    \cos(2\nu+m)\,\biggl( \frac{\MF{u}}{2\omega} - \frac{m'}{2} \biggr)\,\pi
  \right\}.
\]
From these equations (15, 17, 18)\Sic{93} we get three new ones at once by making the substitution indicated above, $\omega'$ for $\omega$ and so on, at the same time writing ($-\nu$) for $\nu$ and denoting by $g'$ the value the constant $g$ must then take:
\begin{gather*}
\tag{19.}
  \Powfr{e}{\fnfrac{\eta'\MF{u}^2}{2\omega'} - \chi(\MF{u}+m\omega')} \MF{F}(\MF{u})
= g'\centerdot \tsum\limits_\nu\displaystyle
  \Bigl\{ \Pow{e}{-\chi(\MF{u}+\Atop{0}{\omega}+2\nu\omega)} \Bigr\}
\\
\tag{20.}
  \Powfr{e}{\fnfrac{\eta'\MF{u}^2}{2\omega'}} \MF{F}(\MF{u})
= g'\centerdot \tsum\limits_\nu\displaystyle \Bigl\{
    \Powfr{e}{-\fnfrac{2\nu-m'}{2}\centerdot\fnfrac{\pi i}{\omega'}
         \left( \MF{u}+m\omega'+\fnfrac{2\nu-m'}{2}\omega \right)} \Bigr\}
\\
\tag{21.}
  \Powfr{e}{\fnfrac{\eta'\MF{u}^2}{2\omega'}} \MF{F}(\MF{u})
= g'\centerdot \tsum\limits_\nu\displaystyle \Bigl\{
    \Powfr{e}{-\left(\nu-\fnfrac{m'}{2}\right)^2 \fnfrac{\omega i\pi}{\omega'}}
    \cos(2\nu-m') \biggl( \frac{\MF{u}}{2\omega'} + \frac{m}{2} \biggr)\,\pi
  \Bigr\}.
\end{gather*}
We see, then, that if the function $\MF{F}(\MF{u})$ has the assumed analytic character, equations (1, 2) determine it completely up to a constant ($g$ or $g'$), which can itself be found by the preceding formulas as soon as we know the value of $\MF{F}(\MF{u})$ at some particular value of $\MF{u}$, provided the value of the function is not zero. We can also note that equations (15, 17, 19, 20) still follow rigorously from the equations just named even when $m$, $m'$ are no longer taken to be integers.

\Pg{372} Since the series we have found converge for every value of $\MF{u}$, we can conclude that $\smfrac{\omega'}{\omega i}$, whatever the modulus $k$ may be, must be either a positive real quantity or an imaginary quantity whose \Example{33}real part is positive. Conversely, the series do indeed converge whenever we take $\omega$, $\omega'$ to be arbitrary quantities satisfying this condition, whether or not they can be expressed in terms of $\MF{K}$ and $\MF{K}'$ in the form given above. If we now let $h$ denote any (complex) quantity whose real part is positive, choose $\omega$, $\eta$ arbitrarily (except that the value zero must be excluded for $\omega$), and determine $\omega'$, $\eta'$ by the equations
\[
\tag{22.}
  \frac{\omega'}{\omega i}=h, \quad
  \frac{\eta'}{\omega'} - \frac{\eta}{\omega}
= \frac{\pi i}{ 2\omega \omega'}, \quad
  \eta' = hi \eta\Sic{94} + \frac{\pi i}{2 \omega}\;,
\]
and if we then choose $m$, $m'$, $g$ arbitrarily as well (thus also dropping the assumption that $m$, $m'$ are integers) and define a function $\MF{F}(\MF{u})$ by equation~(15.) or (17.), then this function has the character of an integral rational function, and it can be shown that it always satisfies equations~(1.) as well, and consequently that equations (19, 20.) also hold for it.

For equation (17.) -- and it makes no difference whether we start from this equation or from No.~(15.), since each follows directly from the other -- shows that we have
\[
  \Powfr{e}{\fnfrac{\eta(\MF{u} + 2 \omega)^2}{2 \omega}} \MF{F}(\MF{u} + 2 \omega)
= \Powfr{e}{\fnfrac{ \eta \MF{u}^2}{2 \omega} + m \pi i}  \MF{F}(\MF{u}),
\]
which is the first of the equations mentioned, since when we put $\MF{u} + 2\omega$ in place of $\MF{u}$ each term of the series on the right changes just as it would if multiplied by $\Pow{e}{(2\nu + m)\pi i}\! = \Pow{e}{m \pi i}$. But in the series on the right of equation~(15.) we may put $\nu - 1$ in place of $\nu$, and if we then put $\MF{u} + 2\omega'$ in place of $\MF{u}$, we see that
\[
  \Powfr{e}{\fnfrac{\eta(\MF{u} + 2\omega')^2}{2\omega}
    + \chi(\MF{u} - m'\omega + 2\omega') } \MF{F}(\MF{u} + 2\omega')
= \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega} + \chi (\MF{u} -m'\omega)} \MF{F}(\MF{u}),
\]
from which, since we have
\begin{gather*}
  \chi(\MF{u} - m'\omega + 2\omega') - \chi (\MF{u} - m'\omega)
= \chi(\MF{u} + 2\omega') -\chi (\MF{u}) - m' \pi i
\\[1ex]
  \frac{\eta \MF{u}^2}{2 \omega} + \chi (\MF{u})
= \frac{\eta' \MF{u}^2}{2\omega'}, \qquad
  \frac{\eta (\MF{u} + 2 \omega')^2}{2 \omega} + \chi (\MF{u} + 2 \omega')
= \frac{\eta'(\MF{u} + 2 \omega')^2}{2 \omega'},
\end{gather*}
it follows \Pg{373} that
\[
  \Powfr{e}{\fnfrac{\eta'(\MF{u}+2\omega')^2}{2\omega'}} \MF{F}(\MF{u} + 2\omega')
= \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'} + m'\pi i} \MF{F}(\MF{u}).
\]
This is the second of equations (1). The equations given under (18 -- 21), in turn, follow from these.

If, after choosing $\omega'$, $\eta'$, $m$, $m'$, $g'$ arbitrarily, we had determined $\eta$, $\omega$ by formulas~(22) and then defined $\MF{F}(\MF{u})$ by equation~(19) or (20), we would find in just the same way that equations~(1) hold for $\MF{F}(\MF{u})$, and hence also (15, 17, 18).

Let us now consider in particular the function defined by equation~(17) on taking
\[
  2\omega = 1,\quad \eta = 0,\quad 2\omega' = hi,\quad \eta' = \pi i,\quad
  m = 0,\quad m' = 0,\quad g = 1.
\]
It is the simplest of all, and, at \Auth{Lejeune Dirichlet's} suggestion, we may call it the \Auth{Jacobi function}, since \Auth{Jacobi} introduced it into analysis, and denote it accordingly by
\[
\MF{J}c (\MF{u}, h).
\]
We then have
\[
\tag{23.}
  \MF{J}c (\MF{u}, h) = \tsum\limits_{\nu}
    \Bigl\{ \Pow{e}{(- \nu^2 h + 2\nu \MF{u}i) \pi} \Bigr\}
= \tsum\limits_{\nu}
    \Bigl\{ \Pow{e}{- \nu^2 h \pi} \cos 2 \nu \MF{u} \pi \Bigr\},
\]
and if the quantity $h$, which, as noted, must always be a positive real quantity or an imaginary quantity with positive real part, keeps the same value throughout an investigation, we may write simply $\MF{J}c(\MF{u})$ for short. Equations~(1) then take the following form:
\[
\tag{24.}
\left\{ \begin{alignedat}{2}
& \MF{J}c(\MF{u} + 1, \, h) &&= \MF{J}c(\MF{u}, \, h)  \\
& \MF{J}c(\MF{u} + hi, h) &&= \Pow{e}{-(2\MF{u} + hi) \pi i} \MF{J}c(\MF{u}, \, h).
\end{alignedat} \right.
\]
Further, since $\chi (\MF{u}) = \dfrac{\pi}{h}\MF{u}^2$ and $\dfrac{\eta'}{2 \omega'} = \dfrac{\pi}{h}$\;, by (19) we now have
\[
  \MF{J}c(\MF{u}, h) =  g'\centerdot \tsum\limits_\nu
    \Bigl\{ \Powfr{e}{-\fnfrac{\pi}{h}(\MF{u} + \nu)^2} \Bigr\},
\]
where, following \Auth{Jacobi}, we find the constant $g'$ as follows. If we now take $\MF{u}$ to be a real quantity, we have
\[
\int_0^1 \MF{J}c(\MF{u}, \, h)\, d\MF{u}
 = \sum_\nu \int_0^1 \Pow{e}{- \nu^2 h \pi} \cos 2\nu \MF{u} \pi\centerdot d\MF{u}
 = 1.
\]
Hence we must have \Pg{374}
\begin{gather*}
  \frac{1}{g'} = \int_0^1 \sum_\nu \left\{
    \Powfr{e}{-\fnfrac{\pi}{h}(\MF{u}+ \nu )^2} \right\}\, d\MF{u}
= \sum_\nu \int_0^1 \Powfr{e}{-\fnfrac{\pi}{h}(\MF{u}+\nu)^2}\, d\MF{u}
\\[1ex]
= \sum_\nu
  \int_{\nu}^{\nu + 1}     \Powfr{e}{-\fnfrac{\pi}{h} \MF{u}^2}\, d\MF{u}
= \int_{-\infty}^{+\infty} \Powfr{e}{-\fnfrac{\pi}{h} \MF{u}^2}\, d\MF{u}.
\end{gather*}
But
\[
  \int_{-\infty}^{+\infty} \Powfr{e}{-\fnfrac{\pi}{h} \MF{u}^2}\, d\MF{u} = \sqrt{h},
\]
where we must take the positive value of the root if $h$ is real and the value with positive real part if $h$ is imaginary. It follows that
\[
\tag{25.}
\sqrt{ h}\centerdot \MF{J}c(\MF{u}, h)
  = {\tsum\limits_\nu} \Bigl\{ \Powfr{e}{-\fnfrac{\pi}{h} (\MF{u} + \nu)^2} \Bigr\}.
\]
But according to formula (15.) we have
\[
\tag{26.}
\Powfr{e}{\fnfrac{\pi}{h} \MF{u}^2} \MF{J}c(\MF{u}, h)
  = \tsum\limits_\nu \Bigl\{ \Powfr{e}{\fnfrac{\pi}{h} (\MF{u} + \nu hi)^2} \Bigr\}
  = \tsum\limits_\nu \Bigl\{
      \Powfr{e}{-h\pi \Bigl( \fnfrac{\MF{u}}{hi} + \nu \Bigr)^2}
    \Bigr\}.
\]
But
\[
  {\tsum\limits_\nu}
  \Bigl\{ \Powfr{e}{-h\pi \Bigl(\fnfrac{\MF{u}}{hi} + \nu \Bigr)^2 } \Bigr\}
= \frac{1}{\sqrt h} \MF{J}c \biggl(\frac{\MF{u}}{hi}, \frac{1}{h} \biggr)\;.
\]
Hence
\begin{gather*}
\tag{27.}
  \MF{J}c(\MF{u}, h)
= \frac{\Powfr{e}{-\fnfrac{\pi}{h}\MF{u}^2}}{\sqrt h}\centerdot
  \MF{J}c \biggl(\frac{\MF{u}}{hi}, \frac{1}{h} \biggr)
= \frac{\Powfr{e}{-\fnfrac{\pi}{h}\MF{u}^2}}{\sqrt h}\centerdot
  \MF{J}c \biggl(\frac{\MF{u}i}{h}, \frac{1}{h} \biggr)
\\[1ex]
\tag{28.}
  \MF{J}c(\MF{u}i, h)
= \frac{\Powfr{e}{\fnfrac{\pi}{h}\MF{u}^2}}{\sqrt h}\centerdot
  \MF{J}c \biggl(\frac{\MF{u}}{h}, \frac{1}{h} \biggr)\;.
\end{gather*}
Further, in series (23) the general term is unchanged if we put $\MF{u}+\smfrac{\tau}{2}$ in place of $\MF{u}$ and at the same time $h+\tau i$ in place of $h$, where $\tau$ denotes an integer. For this merely multiplies it by $\Pow{e}{-\nu(\nu-1)\tau\pi i}\Sic{95}=1$. Thus we have
\[
\tag{29.}
  \MF{J}c(\MF{u}, \,h) = \MF{J}c \biggl( \MF{u}+\frac{\tau}{2}, h+\tau i \biggr),
\]
\Pg{375} and from (27.) we get
\begin{align*}
\tag{30.}
\MF{J}c(\MF{u}, h) &= \frac{\Powfr{e}{-\fnfrac{\pi}{h}\MF{u}^2}}{\sqrt h} \centerdot
           \MF{J}c \biggl( \frac{\MF{u}}{hi} + \frac{\tau}{2}, h_1 \biggr), \\
\text{where} \quad h_1 &= \frac{1}{h} + \tau i \quad\text{.}
\end{align*}
The preceding formulas (23 -- 30) express the most important properties of the \Auth{Jacobi} function. We can now readily express the series (15, 17, 19, 20) above in terms of this function. In fact we have
\begin{align*}
  \chi (\MF{u} + \Atop{0}{\omega} + 2\nu\omega') &=
  - \frac{\omega'\pi}{\omega i}
    \biggl(\frac{\MF{u}+\Atop{0}\omega}{2\omega'} + \nu \biggr)^2
  \\
  - \chi (\MF{u} + \Atop{0}{\omega} + 2\nu\omega) &=
  - \frac{\omega i\pi}{\omega'}
    \biggl(\frac{\MF{u}+\Atop{0}\omega}{2\omega } + \nu \biggr)^2,
\end{align*}
and hence
\begin{align*}
\tag{31.}
{\tsum\limits_\nu}
  \Bigl\{\Pow{e}{-\chi(\MF{u}+\Atop{0}{\omega}+2\nu\omega)} \Bigr\}
  &=
  \sqrt{\frac{\omega'}{\omega i}} \centerdot \MF{J}c
  \biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega}, \frac{\omega'}{\omega i}\biggr)
\\[1ex]
\tag{32.}
{\tsum\limits_\nu}
  \Bigl\{\Pow{e}{\chi(\MF{u}+\Atop{0}{\omega}+2\nu\omega')} \Bigr\}
  &=
  \sqrt{\frac{\omega i}{\omega'}} \centerdot \MF{J}c
  \biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega'}, \frac{\omega i}{\omega'} \biggr)\;.
\end{align*}
But by (27) we have
\[
\tag{33.}
\sqrt{\frac{\omega'}{\omega i}} \centerdot
\MF{J}c \biggl(\frac{\MF{u}}{2\omega}, \frac{\omega'}{\omega i} \biggr) =
\Powfr{e}{-\chi(\MF{u})} \MF{J}c \Bigl(\frac{\MF{u}}{2\omega'}, \frac{\omega i}{\omega'} \Bigr),
\]
and hence
\begin{gather*}
  \tag{34.}
  {\tsum\limits_\nu} \Bigl\{
  \Powfr{e}{ \fnfrac{2\nu + m}{2} \centerdot \fnfrac{\pi i}{\omega}
  \Bigl(\MF{u} - m' \omega + \fnfrac{2\nu + m}{2} \omega' \Bigr)}
  \Bigr\}
= \Pow{e}{\chi (\MF{u}+\Atop{0}{\omega}) - \chi(\MF{u} - m' \omega)} \MF{J}c
  \biggl(
    \frac{\MF{u}+\Atop{0}{\omega}}{2\omega}, \frac{\omega'}{\omega i}
  \biggr)
\\[1ex]
  \tag{35.}
  {\tsum\limits_\nu} \Bigl\{
  \Powfr{e}{-\fnfrac{2\nu - m'}{2} \centerdot \fnfrac{\pi i}{\omega'} \Bigl(
  \MF{u} + m \omega' + \fnfrac{2\nu - m'}{2} \omega \Bigr)}
  \Bigr\}
= \Pow{e}{\chi (\MF{u}+m\omega') - \chi(\MF{u} + \Atop{0}{\omega})} \MF{J}c
  \biggl(
    \frac{\MF{u}+\Atop{0}{\omega}}{2\omega'}, \frac{\omega i}{\omega'}
  \biggr)\;.
\end{gather*}
Accordingly equations (15, 17, 19, 20) give
\begin{align*}
  \tag{36.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \MF{F}(\MF{u}) &=
  g\Pow{e}{\chi(\MF{u}+\Atop{0}{\omega}) - \chi(\MF{u}-m'\omega)}
  \MF{J}c \biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega}, \frac{\omega'}{\omega i} \biggr)
  \\[1ex]
  &= g \sqrt{\frac{\omega i}{\omega'}}
  \centerdot \Powfr{e}{-\chi(\MF{u}-m'\omega)}
                       \MF{J}c \biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega'},
  \frac{\omega i}{\omega'} \biggr)
\end{align*}
\Pg{376}
\begin{align*}
  \tag{37.}
  \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \MF{F}(\MF{u}) &=
  g' \Pow{e}{-\chi(\MF{u}+\Atop{0}{\omega}) + \chi(\MF{u}+m\omega')}
  \MF{J}c\biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega'}, \frac{\omega i}{\omega'}\biggr)
  \\[1ex]
  &= g' \sqrt{\frac{\omega'}{\omega i}}
  \centerdot \Pow{e}{\chi(\MF{u}+m\omega')}
  \MF{J}c\biggl(\frac{\MF{u}+\Atop{0}{\omega}}{2\omega}, \frac{\omega'}{\omega i} \biggr)\;.
\end{align*}
Comparing these expressions also gives, since
\[
\chi (\MF{u}+\Atop{0}{\omega}) - \chi (\MF{u}-m'\omega) - \chi(\MF{u}+m\omega') =
-\chi(\MF{u}) - \frac{mm'}{2}\pi i,
\]
\[
\tag{38.}
g' = \Powfr{e}{-\fnfrac{mm'}{2}\pi i} \sqrt{\frac{\omega i}{\omega'}} \centerdot g.
\]
The result of the preceding investigation, then, is that every function with the properties stated at the beginning of this section can be reduced to the \Auth{Jacobi} function, whatever values the quantities $\omega$, $\omega'$, $\eta$, $\eta'$, $m$, $m'$ may have.

\Sect{13}{§~13}{Conclusion of the developments on elliptic functions.}{§ 13 Conclusion of the developments on elliptic functions}

I will only briefly indicate here how the formulas we have developed apply specifically to the functions $\Alrm(\MF{u})$ and so on. First I note that $(\frakm + 1)\frakn + \frakm$ and $(\frakm' +1)\frakn' + \frakm'$ are both odd, since neither the pair $\frakm$, $\frakn$ nor the pair $\frakm'$, $\frakn'$ has a common divisor, so that we have
\[
\tag{1.}
\left\{ \begin{aligned}
  \frakm\frakn + \frakn \equiv \frakm + 1 &\qquad \frakm'\frakn' + \frakn' \equiv \frakm' + 1\Sic{96} \\
  \frakm\frakn + \frakm + \frakn \equiv 1 &\qquad \frakm'\frakn' + \frakm' + \frakn' \equiv 1 \\
  \frakm\frakn + \frakm \equiv \frakn + 1 &\qquad \frakm'\frakn' + \frakm' \equiv \frakn' + 1 \\
  \frakm\frakn \equiv \frakm + \frakn + 1 &\qquad \frakm'\frakn' \equiv \frakm' + \frakn' + 1\Sic{97}
\end{aligned} \right. \qquad \text{(mod.~2)}.
\]
If we therefore take
\[
\tag{2.}
\left\{\begin{aligned}
m &\equiv \frakm + 1 & m' &\equiv \frakm' + 1 & l &= 1 - m - n \\
n &\equiv \frakn + 1 & n' &\equiv \frakn' + 1 & l' &= 1 - m' - n',
\end{aligned}\right.
\]
where we can give each of the numbers $m$, $n$, $m'$, $n'$ one of the values 0, 1 and then find that $l$ and $l'$ are each either $= 0$ or $= 1$, equations~(20) of \Go{\Here-s-11}{\S~11} give \Pg{377}
\[
\tag{3.}
\left\{ \begin{alignedat}{4}
& \Alrm(\MF{u}+2\omega )   &&= \Pow{e}{-2\eta (\MF{u}+\omega ) + m \pi i}\Alrm(\MF{u})
\quad
&&\Alrm(\MF{u}+2\omega')   &&= \Pow{e}{-2\eta'(\MF{u}+\omega') + m'\pi i}\Alrm(\MF{u})
\\
& \Alrm(\MF{u}+2\omega )_1 &&= \Pow{e}{-2\eta (\MF{u}+\omega ) + \pi i}\Alrm(\MF{u})_1
\quad
&&\Alrm(\MF{u}+2\omega')_1 &&= \Pow{e}{-2\eta'(\MF{u}+\omega') + \pi i}\Alrm(\MF{u})_1
\\
& \Alrm(\MF{u}+2\omega )_2 &&= \Pow{e}{-2\eta (\MF{u}+\omega ) +n \pi i}\Alrm(\MF{u})_2
\quad
&&\Alrm(\MF{u}+2\omega')_2 &&= \Pow{e}{-2\eta'(\MF{u}+\omega') +n'\pi i}\Alrm(\MF{u})_2
\\
& \Alrm(\MF{u}+2\omega )_3 &&= \Pow{e}{-2\eta (\MF{u}+\omega ) +l \pi i} \Alrm(\MF{u})_3
\quad
&&\Alrm(\MF{u}+2\omega')_3 &&= \Pow{e}{-2\eta'(\MF{u}+\omega') +l'\pi i} \Alrm(\MF{u})_3.
\end{alignedat} \right.
\]
It is easy to show that, apart from their order, there must be agreement between the combinations
\begin{align*}
&&  m,&\ \ m'  &  n,&\ \ n'  &   l,&\ \ l' &&
\intertext{must agree with the following }
&&  0,&\ \  1   &  1,&\ \ 0   &   0,&\ \ 0.  &&
\end{align*}
Accordingly formulas (15, 17, 18, 19, 20, 21, 36, 37) of the preceding section give the expressions for $\Alrm(\MF{u})$, $\Alrm(\MF{u})_1$, $\Alrm(\MF{u})_2$, $\Alrm(\MF{u})_3$ directly once the constants $g$, $g'$ have been determined for each of these functions. For the 1st, 3rd, and 4th this can be done, among other ways, by setting $\MF{u} = 0$, since these functions then take the value 1.

For brevity, set
\begin{align*}
\tag{4.}
  \Pow{e}{\chi(\MF{u}+p\omega'-q\omega) - \chi(\MF{u}-q\omega)}
  \MF{J}c\biggl( \frac{\MF{u}+p\omega'-q\omega}{2\omega},
           \frac{\omega'}{\omega i} \biggr) &= \Theta(\MF{u})_{p, q}
\\[1ex]
\tag{5.}
  \Pow{e}{-\chi(\MF{u}+p\omega'-q\omega) + \chi(\MF{u}+p\omega')}
  \MF{J}c \biggl( \frac{\MF{u}+p\omega'-q\omega}{2\omega'},
            \frac{\omega i}{\omega'} \biggr) &= \Theta'(\MF{u})_{q, p},
\end{align*}
where $p$, $q$ denote arbitrary numbers. Then, by (33.) and (7.) of the preceding section, we have
\[
\tag{6.}
\Theta(\MF{u})_{p, q} = \sqrt{\frac{\omega i}{\omega'}} \centerdot
  \Powfr{e}{-\chi(\MF{u}) - \fnfrac{pq}{2}\pi i}\, \Theta'(\MF{u})_{q, p}.
\]
Now, by the remark just made, equations (36, 37) give
\begin{align*}
\tag{6.}
  \Powfr{e}{\fnfrac{\eta  \MF{u}^2}{2\omega }} \Alrm(\MF{u})_{\phantom{1}}
&= \frac{\Theta(\MF{u})_{m, m'}}{\Theta(0)_{m, m'}}   &\qquad
  \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \Alrm(\MF{u})_{\phantom{1}}
&= \frac{\Theta'(\MF{u})_{m', m}}{\Theta'(0)_{m', m}}
\\[1ex]
\tag{7.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \Alrm(\MF{u})_2
&= \frac{\Theta(\MF{u})_{n, n'}}{\Theta(0)_{n, n'}}  &\qquad
  \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \Alrm(\MF{u})_2
&= \frac{\Theta'(\MF{u})_{n', n}}{\Theta'(0)_{n', n}}
\\[1ex]
\tag{8.}
  \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \Alrm(\MF{u})_3
&= \frac{\Theta(\MF{u})_{l, l'}}{\Theta(0)_{l, l'}}  &\qquad
  \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \Alrm(\MF{u})_3
&= \frac{\Theta'(\MF{u})_{l', l}}{\Theta'(0)_{l', l}}.
\end{align*}
Further we have
\[
\Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \Alrm(\MF{u})_1 = g\Theta(\MF{u})_{1, 1}
\]
\Pg{378} and hence
\[
  \sn \MF{u} = g \Theta(0)_{m, m'} \centerdot \frac{\Theta(\MF{u})_{1, 1}}{\Theta(\MF{u})_{m, m'}}.
\]
Now set
\[
  \MF{u} = (n-1) \omega' - (n'-1) \omega,
\]
in this equation. After a few reductions we get from (4, 5)\Sic{98}
\[
  \sn\bigl( (n-1)\omega' - (n'-1)\omega \bigr) =
  i^{(n-1)(1-m')} \frac{g\Theta(0)_{m, m'}\, \Theta(0)_{n, n'}}{\Theta(0)_{l, l'}}.
\]
But
\[
  (n-1)\omega' - (n'-1)\omega =
  \bigl( (n-1)\frakm' - (n'-1)\frakm \bigr)\,\MF{K} +
  \bigl( (n-1)\frakn' - (n'-1)\frakn \bigr)\,\MF{K}'i,
\]
or, taking into account the equation $\frakm\,\frakn' - \frakn\,\frakm' = 1$,
\[
  (n-1)\omega' - (n'-1)\omega = (2\frakr - 1)\,\MF{K} + 2\frakr' \MF{K}'i,
\]
where
\[
\tag{9.}
\left\{\begin{alignedat}{4}
  &2\frakr  &&= (\frakn' + 1 - n')\,\frakm && - (\frakn + 1 - n)\,\frakm' \\
  &2\frakr' &&= (\frakn' + 1 - n')\,\frakn && - (\frakn + 1 - n)\,\frakn'
\end{alignedat}\right.
\]
and, as follows from (2)\Sic{99}, $\frakr$, $\frakr'$ are integers. Hence we have
\[
  \sn\bigl( (n-1)\omega' - (n'-1)\omega \bigr) =
  \sn(-\MF{K} + 2\frakr \MF{K} + 2\frakr' \MF{K}' i) = \Pow{(-1)}{\frakr-1}.
\]
This determines the value of $g$, and we get
\[
  \tag{10.}
  \left\{\begin{aligned}
    \Powfr{e}{\fnfrac{\eta \MF{u}^2}{2\omega}} \Alrm(\MF{u})_1 &=
    \frac{\Pow{(-1)}{\frakr-1}}{i^{(n-1)(1-m')}} \centerdot
    \frac{\Theta(0)_{l, l'}}{\Theta(0)_{m, m'}} \centerdot
    \frac{\Theta(\MF{u})_{1, 1}}{\Theta(0)_{n, n'}}
    \\[1ex]
    \Powfr{e}{\fnfrac{\eta' \MF{u}^2}{2\omega'}} \Alrm(\MF{u})_1 &=
    \frac{\Pow{(-1)}{\frakr-1}}{i^{(n-1)(1-m')+1}} \centerdot
    \frac{\Theta'(0)_{l', l}}{\Theta'(0)_{m', m}} \centerdot
    \frac{\Theta'(\MF{u})_{1, 1}}{\Theta'(0)_{n', n}}.
  \end{aligned}\right.
\]
The second of these equations follows from the first by relation (6), noting that, by what was said above, $mm' = 0$, $nn' = 0$, $ll' = 0$.

When $p$, $q$ are integers, what was said in the preceding section about deriving formulas (18, 21) from those given under (17, 20) gives
\[
\tag{11.}
\left\{\begin{aligned}
  \Theta(\MF{u})_{p, q} &= {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{-\Bigl(\nu + \fnfrac{p}{2}\Bigr)^2\fnfrac{\omega' \pi}{\omega i}}
  \cos(2\nu + p)\left(\frac{\MF{u}}{2\omega } - \frac{q}{2}\right)\pi \Biggr\}
\\[1ex]
  \Theta'(\MF{u})_{q, p} &= {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{-\Bigl(\nu - \fnfrac{q}{2}\Bigr)^2\fnfrac{\omega i \pi}{\omega'}}
  \cos(2\nu - q)\left(\frac{\MF{u}}{2\omega'} + \frac{p}{2}\right)\pi \Biggr\}.
\end{aligned}\right.
\]
\Pg{379} And this gives
\begin{align*}
\tag{12.}
&\left\{ \begin{aligned}
& \Theta(\MF{u})_{0, 0} = {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{ -\nu^2 \fnfrac{\omega'\pi}{\omega i} }
  \cos2\nu \frac{\MF{u}\pi}{2\omega} \Biggr\}
\\[1ex]
& \Theta(\MF{u})_{0, 1} = {\tsum\limits_\nu} \Biggl\{
  \Pow{(-1)}{\nu} \Powfr{e}{ -\nu^2 \fnfrac{\omega'\pi}{\omega i} }
  \cos2\nu \frac{\MF{u}\pi}{2\omega} \Biggr\}
\\[1ex]
& \Theta(\MF{u})_{1, 0} = {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{ -\Bigl(\nu+\fnfrac{1}{2}\Bigr)^2 \fnfrac{\omega'\pi}{\omega i} }
  \cos(2\nu+1) \frac{\MF{u}\pi}{2\omega} \Biggr\}
\\[1ex]
& \Theta(\MF{u})_{1,1} = {\tsum\limits_\nu} \Biggl\{ \Pow{(-1)}{\nu}
  \Powfr{e}{ -\Bigl( \nu+\fnfrac{1}{2} \Bigr)^2 \fnfrac{\omega'\pi}{\omega i}}
  \sin(2\nu+1) \frac{\MF{u}\pi}{2\omega} \Biggr\},
\end{aligned} \right.
\\[1.5ex]
\tag{13.}
&\left\{ \begin{aligned}
& \Theta'(\MF{u})_{0, 0} = {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{ -\nu^2\fnfrac{\omega i\pi}{\omega'} }
  \cos2\nu \frac{\MF{u}\pi}{2\omega'}\Sic{100} \Biggr\}
\\[1ex]
& \Theta'(\MF{u})_{0, 1} = {\tsum\limits_\nu} \Biggl\{
  \Pow{(-1)}{\nu} \Powfr{e}{ -\nu^2 \fnfrac{\omega i\pi}{\omega'} }
  \cos2\nu \frac{\MF{u}\pi}{2\omega'}\Sic{101} \Biggr\}
\\[1ex]
& \Theta'(\MF{u})_{1, 0} = {\tsum\limits_\nu} \Biggl\{
  \Powfr{e}{ -\Bigl( \nu-\fnfrac{1}{2} \Bigr)^2 \fnfrac{\omega i\pi}{\omega'} }
  \cos(2\nu-1) \frac{\MF{u}\pi}{2\omega'}\Sic{102} \Biggr\}
\\[1ex]
& \Theta'(\MF{u})_{1, 1} = {\tsum\limits_\nu} \Biggl\{ \Pow{(-1)}{\nu}
  \Powfr{e}{ -\Bigl( \nu-\fnfrac{1}{2} \Bigr)^2 \fnfrac{\omega i\pi}{\omega'} }
  \sin(2\nu-1) \frac{\MF{u}\pi}{2\omega'}\Sic{103} \Biggr\}.
\end{aligned} \right.
\end{align*}
If we take $\omega = \MF{K}$, $\omega' = i\MF{K}'$, we get the series that \Auth{Jacobi} gave in the Fundamentis to represent $\sn\MF{u}$, $\cn\MF{u}$, $\dn\MF{u}$.

As is well known, the quantities $\Theta(0)_{0, 0}$ and so on in formulas (6, 7, 8, 10) can be expressed in terms of $k$, $k'$, $\MF{K}$, $\MF{K}'$. For arbitrary values of $\frakm$, $\frakn$, $\frakm'$, $\frakn'$, however, this requires some discussion that I cannot go into here.

Here I break off the developments concerning the elliptic functions; although their results are known, these developments have been given a place here because the method followed in them is essentially the same as the one that will be used below for the \Auth{Abel}ian functions as well. \Pg{380}

But before I turn to these again, I must not leave unsaid that it was originally a remark of \Auth{Abel's}\footnote{See the introduction to his Précis d'une théorie des fonctions elliptiques, {\OE}uvr.\ compl.\ vol.~I, p.~234, and also Lettre à Mr.~Legendre, ib.\ vol.~II, p.~259. }, in which he points to the form derived in (\Go{\Here-s-8}{§~8}--10) for representing the elliptic transcendents, that led me to treat these functions anew in the way set out here, and so brought me to the path that opened the entrance to the theory of the hyperelliptic ones for me as well.

{\centering\small (To be continued.)\par}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand the works in English that use the word; the \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{Abel'sche Function; Abel'sches Theorem}{Abelian function; Abel's theorem}{\Go{ref-2}{Baker}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{2}{Abel'sche Integral-Function}{Abelian integral, as a function of its arguments}{our rendering; no established English word was found; “integral function” is kept for \emph{ganze Function}}
\TermRow{3}{absoluter Betrag; absoluter Werth}{absolute value}{\Go{ref-6}{Whittaker--Watson}}
\TermRow{4}{Aggregat}{aggregate}{\Go{ref-2}{Baker}}
\TermRow{5}{analytischer Charakter}{analytic character}{\Go{ref-6}{Whittaker--Watson}}
\TermRow{6}{Bedingungsgleichung}{equation of condition}{\Go{ref-4}{Goursat I}, \Go{ref-1}{Smith}}
\TermRow{7}{beständig, unbedingt convergiren}{to converge everywhere, unconditionally}{\Go{ref-3}{Forsyth}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{8}{bestimmtes Integral; Doppel-Integral}{definite integral; double integral}{\Go{ref-4}{Goursat I}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{9}{charakteristische Gleichung, Eigenschaft}{characteristic equation, property}{determines a function completely}
\TermRow{10}{conjugirte Moduln}{complementary moduli}{\Go{ref-10}{Greenhill}, \Go{ref-7}{Hancock}; \(k\) and \(\sqrt{1-k^2}\)}
\TermRow{11}{cyklische, hyperbolische Function}{circular, hyperbolic function}{\Go{ref-10}{Greenhill}, \Go{ref-9}{Harkness--Morley 1898}}
\TermRow{12}{Determinante; Vertikal-Reihe; Horizontal-Reihe}{determinant; column; row}{\Go{ref-4}{Goursat I}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{13}{Differential-Coefficient}{derivative}{\Go{ref-6}{Whittaker--Watson}; the older name is “differential coefficient”}
\TermRow{14}{Differential-Gleichung}{differential equation}{\Go{ref-3}{Forsyth}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{15}{elliptische, Abel'sche Transcendente}{elliptic, Abelian transcendent}{\Go{ref-1}{Smith}}
\TermRow{16}{Entwicklung; Reihen-Entwicklung}{expansion; series expansion}{\Go{ref-6}{Whittaker--Watson}}
\TermRow{17}{Facultäten}{factorials; analytic factorials}{our rendering; no established English word was found; the subject of an earlier memoir by Weierstrass}
\TermRow{18}{ganze Function}{integral function}{\Go{ref-2}{Baker}, \Go{ref-3}{Forsyth}, \Go{ref-9}{Harkness--Morley 1898}; of a stated degree: a polynomial}
\TermRow{19}{ganze homogene Function}{homogeneous integral function}{\Go{ref-1}{Smith}, \Go{ref-4}{Goursat I}}
\TermRow{20}{gerade, ungerade Function}{even, odd function}{\Go{ref-2}{Baker}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{21}{Gränze}{bound; limit}{\Go{ref-4}{Goursat I}, \Go{ref-6}{Whittaker--Watson}; the limits of an integral, the bounds of a region}
\TermRow{22}{Gränzwerth}{limiting value}{\Go{ref-3}{Forsyth}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{23}{Größe; veränderliche Größe; Veränderliche}{quantity; variable quantity; variable}{\Go{ref-4}{Goursat I}, \Go{ref-7}{Hancock}}
\TermRow{24}{Hülfsfunction}{auxiliary function}{\Go{ref-4}{Goursat I}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{25}{hyperelliptisches Integral}{hyperelliptic integral}{\Go{ref-2}{Baker}, \Go{ref-5}{Goursat II}, \Go{ref-8}{Harkness--Morley 1893}}
\TermRow{26}{in der Nähe von}{in the neighborhood of}{\Go{ref-5}{Goursat II}, \Go{ref-7}{Hancock}}
\TermRow{27}{Integral erster, zweiter, dritter Art}{integral of the first, second, third kind}{\Go{ref-2}{Baker}, \Go{ref-7}{Hancock}}
\TermRow{28}{Integral-Gleichung; Integralgleichung}{integral equation}{gives a variable as a sum of integrals with variable limits; not an equation for an unknown function under the integral sign}
\TermRow{29}{Modul}{modulus}{\Go{ref-7}{Hancock}, \Go{ref-6}{Whittaker--Watson}; of the elliptic functions}
\TermRow{30}{partielle Differential-Gleichung}{partial differential equation}{\Go{ref-3}{Forsyth}, \Go{ref-6}{Whittaker--Watson}}
\TermRow{31}{Periode}{period}{\Go{ref-7}{Hancock}, \Go{ref-2}{Baker}}
\TermRow{32}{rationale, analytische, eindeutige Function}{rational, analytic, single-valued function}{\Go{ref-2}{Baker}, \Go{ref-5}{Goursat II}}
\TermRow{33}{reeller Theil; conjugirt}{real part; conjugate}{\Go{ref-6}{Whittaker--Watson}, \Go{ref-3}{Forsyth}}
\TermRow{34}{Reihe; Potenzreihe; Glied}{series; power series; term}{\Go{ref-6}{Whittaker--Watson}, \Go{ref-3}{Forsyth}}
\TermRow{35}{Satz; Theorem; Hülfssatz}{theorem; lemma}{\Go{ref-6}{Whittaker--Watson}, \Go{ref-3}{Forsyth}}
\TermRow{36}{umgekehrte Function}{inverse function}{\Go{ref-4}{Goursat I}, \Go{ref-5}{Goursat II}}
\TermRow{37}{Umkehrung}{inversion, inverting}{\Go{ref-7}{Hancock}, \Go{ref-3}{Forsyth}}
\TermRow{38}{unbeschränkt veränderlich}{unrestrictedly variable}{our rendering; no established English word was found}
\TermRow{39}{vollständiges Abel'sches Integral}{complete Abelian integral}{our rendering; no established English word was found; taken between two zeros of \(R(x)\)}
\TermRow{40}{vollständiges Differential}{exact differential}{in common use}
\TermRow{41}{vollständiges elliptisches Integral}{complete elliptic integral}{\Go{ref-6}{Whittaker--Watson}, \Go{ref-10}{Greenhill}}
\TermRow{42}{Wurzelgröße; Wurzelzeichen}{radical; radical sign}{\Go{ref-4}{Goursat I}, \Go{ref-1}{Smith}}
\TermRow{43}{Zähler; Nenner}{numerator; denominator}{\Go{ref-6}{Whittaker--Watson}, \Go{ref-4}{Goursat I}}
\TermRow{44}{Zerlegung der Brüche}{decomposition into partial fractions}{\Go{ref-7}{Hancock}, \Go{ref-1}{Smith}}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages keep the notation of the print. The entries below explain the signs that recur, and those that are now written in another way. The three works use some letters in different senses, so each has its own part here; the memoir of 1856 stands last. The links on the right open the printed page on which the sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The print of the memoir sets some letters of the formulas in a heavier type and others not, without a difference of meaning; here they all have the same weight. It mostly writes roots with the bare sign \(\surd\) and puts brackets round longer quantities; here, as in the transcription of Project Gutenberg, a line over the quantity takes the place of most of these brackets. The numbers of the formulas stand on the right, in the print on the left. The footnotes are numbered; the print marks them with asterisks. The numbers in the outer margin are the page numbers of the print: for the memoir those of the journal, for the papers of 1849 and 1854 those of volume~I of the \emph{Mathematische Werke}. A small circle marks a \Go{misprints}{misprint}.\par\smallskip
\noindent The German letters are \(\mathfrak a, \mathfrak b, \mathfrak c, \mathfrak m, \mathfrak n, \mathfrak p, \mathfrak r\)~(a, b, c, m, n, p, r) and the capitals \(\mathfrak F, \mathfrak J, \mathfrak M, \mathfrak N, \mathfrak P, \mathfrak U\)~(F, J, M, N, P, U). They serve as indices with a fixed range and, in the memoir, also for a few auxiliary functions.\par
\Subhead{The paper of 1849}
\Sym{113}{\(R(x),\ n\)}{\(R(x) = (x-a_1)(x-a_2)\cdots(x-a_{2n+1})\), with real zeros \(a_1 < a_2 < \cdots < a_{2n+1}\). The number \(n\) is the number of the variables \(u_1, \dots, u_n\) (p.~119), written \(\varrho\) in the memoir. The memoir allows a constant factor \(A_0\) and zeros in any order, also complex ones.}
\Sym{114}{\(\sqrt{R(x)}\)}{Under an integral sign, the value \(i^{\mu-1}\sqrt{(-1)^{\mu-1}R(x)}\) for \(x\) between \(a_\mu\) and \(a_{\mu+1}\), where the second root is positive. It is real for odd~\(\mu\) and imaginary for even~\(\mu\).}
\Sym{118}{\(P(x),\ Q(x)\)}{\(R(x) = P(x)\,Q(x)\), where \(P(x) = (x-a_1)(x-a_3)\cdots(x-a_{2n-1})\) and \(Q(x) = (x-a_2)(x-a_4)\cdots(x-a_{2n})(x-a_{2n+1})\). The print puts the factor \(x-a_{2n+1}\) into \(P(x)\), a misprint: the formulas that follow need it in \(Q(x)\). In the memoir the zeros are numbered differently, and \(P(x)\) has the zeros \(a_1, \dots, a_\varrho\).}
\Sym{118}{\(\mathfrak a, \mathfrak b, \mathfrak c, \dots\)}{As indices, the numbers \(1, 2, \dots, n\). A sum runs only over the letters written below the sign~\(\sum\) (p.~126); in the memoir it runs over all of them when none is written there. In \(\omega_{\mathfrak a}\) and \(\varepsilon_{\mathfrak a}\) the letters \(\mathfrak m_1, \mathfrak n_1, \dots\) are any integers, also negative ones (p.~121).}
\Sym{118}{\(g_{\mathfrak a},\ F_{\mathfrak a}(x),\ e_{\mathfrak a}\)}{\(F_{\mathfrak a}(x) = \frac{g_{\mathfrak a}P(x)}{x-a_{2\mathfrak a-1}}\) is the numerator of the integral of the first kind that belongs to \(u_{\mathfrak a}\). The constant is \(g_{\mathfrak a} = \frac12\sqrt{\frac{Q(a_{2\mathfrak a-1})}{(a_{2\mathfrak a}-a_{2\mathfrak a-1})\,P'(a_{2\mathfrak a-1})}}\), and \(e_{\mathfrak a} = \frac{a_{2\mathfrak a}-a_{2\mathfrak a-1}}{2g_{\mathfrak a}}\) (p.~120). The polynomial \(F(x,y)\) of p.~113 and the constants \(F_{\mathfrak a,\mathfrak b}\) of p.~129 are different things.}
\Sym{120}{\(\operatorname{sn}(u_1, \dots)_{\mathfrak a}\), \(\operatorname{cn}(u_1, \dots)_{\mathfrak a}\), \(\operatorname{dn}(u_1, \dots)\)}{The \(2n+1\) Abelian functions, belonging to the zeros \(a_{2\mathfrak a-1}\), \(a_{2\mathfrak a}\) and \(a_{2n+1}\). On p.~119 \(\operatorname{sn}(u_1, \dots, u_n)_{\mathfrak a}\) is called \(p_{\mathfrak a}\). In the memoir they are \(\operatorname{al}(\dots)_{\mathfrak a}\), \(\operatorname{al}(\dots)_{\varrho+\mathfrak a}\) and \(\operatorname{al}(\dots)_{2\varrho+1}\), with the zeros numbered as there. The scale also differs: each \(u_{\mathfrak a}\) of the paper is \(2g_{\mathfrak a}\) times that of the memoir, and \(\operatorname{sn}(\dots)_{\mathfrak a} = 2g_{\mathfrak a}\operatorname{al}(\dots)_{\mathfrak a}\).}
\Sym{120}{\(\operatorname{sn} u^2,\ \operatorname{sn}^2 u\)}{Both mean the square of \(\operatorname{sn} u\), not the function \(\operatorname{sn}\) of~\(u^2\).}
\Sym{121}{\(K_{\mathfrak a,\mathfrak b},\ \overline{K}_{\mathfrak a,\mathfrak b},\ K'_{\mathfrak a,\mathfrak b}\)}{The integrals of \(\frac{F_{\mathfrak a}(x)\,dx}{\sqrt{R(x)}}\) between neighbouring zeros: \(K_{\mathfrak a,\mathfrak b}\) from \(a_{2\mathfrak b-1}\) to \(a_{2\mathfrak b}\), and \(\overline{K}_{\mathfrak a,\mathfrak b}\), which is \(i\)~times the integral from \(a_{2\mathfrak b}\) to \(a_{2\mathfrak b+1}\). The first index names the integrand, the second the interval. \(K'_{\mathfrak a,\mathfrak b} = \overline{K}_{\mathfrak a,\mathfrak b} + \overline{K}_{\mathfrak a,\mathfrak b+1} + \cdots + \overline{K}_{\mathfrak a,n}\). For \(n = 1\) they are \(K\), \(K'\) and \(K'\).}
\Sym{121}{\(\omega_{\mathfrak a},\ \varepsilon_{\mathfrak a}\)}{\(\omega_{\mathfrak a} = \sum_{\mathfrak b}(\mathfrak m_{\mathfrak b}K_{\mathfrak a,\mathfrak b} + \mathfrak n_{\mathfrak b}K'_{\mathfrak a,\mathfrak b}\,i)\). When every \(u_{\mathfrak a}\) grows by \(2\omega_{\mathfrak a}\), the functions \(\operatorname{sn}\), \(\operatorname{cn}\), \(\operatorname{dn}\) change at most their sign. \(\varepsilon_{\mathfrak a}\) is formed in the same way from \(J\) and \(J'\) (p.~124); the memoir writes \(\eta\) for it in the elliptic case.}
\Sym{122}{\(J(u_1, \dots, u_n)_{\mathfrak a}\)}{The integral of the second kind, as a function of \(u_1, \dots, u_n\): the sum over~\(\mathfrak b\) of the integrals of \(\frac{a_{2\mathfrak a}-a_{2\mathfrak a-1}}{x-a_{2\mathfrak a-1}}\cdot\frac{F_{\mathfrak a}(x)\,dx}{\sqrt{R(x)}}\) from \(a_{2\mathfrak b-1}\) to \(x_{\mathfrak b}\).}
\Sym{122}{\(\int_a^b F(x)\,dx\)}{Also used where the integrand becomes infinite at \(a\) or~\(b\) in such a way that the integral diverges. It then means the constant term in the expansion of \(\int_\alpha^\beta F(x)\,dx\) in powers of \(\alpha-a\) and \(\beta-b\).}
\Sym{122}{\(\mathbf S\)}{An upright S is the sign of an infinite series, as in the memoir. In the footnote on p.~122 it stands for a sum of terms with different coefficients and exponents. On p.~131 it is the sum over all integers \(\alpha_1, \dots, \alpha_n\) from \(-\infty\) to~\(+\infty\).}
\Sym{123}{\(J_{\mathfrak a,\mathfrak b},\ \overline{J}_{\mathfrak a,\mathfrak b},\ J'_{\mathfrak a,\mathfrak b}\)}{Formed like \(K_{\mathfrak a,\mathfrak b}\), \(\overline{K}_{\mathfrak a,\mathfrak b}\), \(K'_{\mathfrak a,\mathfrak b}\), with the integrand of \(J(u_1, \dots, u_n)_{\mathfrak a}\). For \(n = 1\), \(J = K-E\) and \(J' = E'\) in the notation of Legendre.}
\Sym{128}{\(G,\ \overline{G}_{\mathfrak a,\mathfrak b},\ G_{\mathfrak a,\mathfrak b}\)}{\(G\) is the determinant of the \(K_{\mathfrak a,\mathfrak b}\), \(\overline{G}_{\mathfrak a,\mathfrak b}\) the cofactor of \(K_{\mathfrak a,\mathfrak b}\) in it, and \(G_{\mathfrak a,\mathfrak b} = \overline{G}_{\mathfrak a,\mathfrak b}/G\). The matrix \((G_{\mathfrak a,\mathfrak b})\) is the transposed inverse of \((K_{\mathfrak a,\mathfrak b})\). The function \(G(x,y)\) of p.~125 is unrelated.}
\Sym{129}{\(F_{\mathfrak a,\mathfrak b},\ H_{\mathfrak a,\mathfrak b}\)}{\(F_{\mathfrak a,\mathfrak b} = \sum_{\mathfrak c} G_{\mathfrak b,\mathfrak c}J_{\mathfrak a,\mathfrak c}\) and \(H_{\mathfrak a,\mathfrak b} = \sum_{\mathfrak c} G_{\mathfrak c,\mathfrak a}K'_{\mathfrak c,\mathfrak b}\) (p.~130). Both stay the same when the two indices are exchanged. For \(n = 1\) they are \(J/K\) and \(K'/K\). The matrix \((i H_{\mathfrak a,\mathfrak b})\) is what is now called the period matrix~\(\tau\).}
\Sym{131}{\(\operatorname{Hl}(t_1, \dots, t_n)\), \(\vartheta_{\mathfrak a,\mathfrak b}\), \(\eta_{\mathfrak a,\mathfrak b}\)}{\(\operatorname{Hl}\) is the theta series in \(n\) variables with the coefficients \(\vartheta_{\mathfrak a,\mathfrak b} = \pi H_{\mathfrak a,\mathfrak b}\). The numbers \(\mu_{\mathfrak a}\), \(\nu_{\mathfrak a}\), each 0 or~1, distinguish \(4^n\) such functions; they are now called the characteristic. Here \(\vartheta\) is a constant, not a theta function. \(\eta_{\mathfrak a,\mathfrak b} = \frac{\pi}{2}G_{\mathfrak a,\mathfrak b}\) are the coefficients of \(t_{\mathfrak a} = \sum_{\mathfrak b}\eta_{\mathfrak b,\mathfrak a}u_{\mathfrak b}\) and have nothing to do with the \(\eta\) of the memoir.}
\Subhead{The paper of 1854}
\Sym{134}{\(R(x),\ P(x),\ Q(x);\ n\)}{\(R(x) = (x-a_0)(x-a_1)\cdots(x-a_{2n})\) (p.~133), with real zeros \(a_0 > a_1 > \dots > a_{2n}\) that are numbered from~0. \(P(x) = (x-a_1)(x-a_3)\cdots(x-a_{2n-1})\) has the zeros with odd index, \(Q(x) = (x-a_0)(x-a_2)\cdots(x-a_{2n})\) those with even index. In the memoir \(P(x)\) is the product of the first \(\varrho\) factors, and the zeros are numbered from~1. The number \(n\) of the variables is the \(\varrho\) of the memoir, the genus.}
\Sym{135}{\(\alpha, \beta;\ \mathfrak a, \mathfrak c, \mathfrak a', \mathfrak c';\ \mathfrak b\)}{As indices, \(\alpha\) and \(\beta\) run from 0 to \(2n\), the letters \(\mathfrak a, \mathfrak c, \mathfrak a', \mathfrak c'\) from 1 to \(n\), and \(\mathfrak b\) from 0 to \(n\); in formula (6.) \(\mathfrak b\) begins with~1. A letter below \(\sum\) is the index of summation and takes the values \(1, \dots, n\) (p.~144), unless other values are given below the sum. A prime at the sum, \(\sum_{\mathfrak a}{}^{\!\prime}\), leaves out the term \(\mathfrak a = \mathfrak c\).}
\Sym{135}{\(\overline{\alpha}\)}{The greatest whole number contained in \(\frac12\alpha\), so that \(\overline{2\mathfrak b} = \mathfrak b\) and \(\overline{2\mathfrak a-1} = \mathfrak a-1\). It occurs in exponents and indices. In the memoir the bar has another meaning.}
\Sym{135}{\(\operatorname{al}(u_1, u_2, \dots, u_n)_\alpha\)}{The Abelian functions with one index, \(\alpha = 0, 1, \dots, 2n\). With \(L(x) = (x-x_1)\cdots(x-x_n)\), which the memoir calls \(\varphi(x)\), the square of the function is \((-1)^{\overline{\alpha}} L(a_\alpha)\) divided by the positive square root of \((-1)^\alpha R'(a_\alpha)\). The functions of the same name in the memoir differ from these by constant factors, and for one variable only those of the memoir are \(\operatorname{sn}\), \(\operatorname{cn}\) and \(\operatorname{dn}\).}
\Sym{136}{\(e_\alpha\)}{Positive constants: \(e_{2\mathfrak a-1} = \sqrt[4]{-Q(a_{2\mathfrak a-1})/P'(a_{2\mathfrak a-1})}\) and \(e_{2\mathfrak b} = \sqrt[4]{P(a_{2\mathfrak b})/Q'(a_{2\mathfrak b})}\). The print has a square root in the first definition, by mistake, and does not state the second, which formula (10.) requires (p.~137). They are the factors before the series (3.) and~(4.).}
\Sym{136}{\(\operatorname{al}(u_1, u_2, \dots)_{\alpha,\beta}\)}{The Abelian functions with two different indices, defined by formula~(7.). Under the root there, the sign \(+\) holds for \(\alpha < \beta\) and \(-\) for \(\alpha > \beta\). The functions with two indices in the memoir have another constant factor.}
\Sym{138}{\(\overline{\int}\)}{An integral between real limits in which the sign of \(\sqrt{R(x)}\) is fixed: \(\sqrt{R(x)}\) is positive for \(x > a_0\), it is \(i^\alpha\) times a positive quantity between \(a_{\alpha-1}\) and \(a_\alpha\), and \(i^{2n+1}\) times a positive quantity for \(x < a_{2n}\). These are the formulas of p.~137 with the upper sign.}
\Sym{138}{\(\overset{\alpha}{K}_{\mathfrak a};\ K_{\mathfrak a,\mathfrak c},\ \overline{K}_{\mathfrak a,\mathfrak c},\ K'_{\mathfrak a,\mathfrak c}\)}{Complete integrals of the first kind. \(\overset{\alpha}{K}_{\mathfrak a}\) is the integral of \(\frac{P(x)\,dx}{2(x-a_{2\mathfrak a-1})\sqrt{R(x)}}\) from \(a_\alpha\) to~\(\infty\), taken with \(\overline{\int}\); the number above the letter is an index. The integral from \(a_{2\mathfrak c-1}\) to \(a_{2\mathfrak c}\) is \(K_{\mathfrak a,\mathfrak c}\), that from \(a_{2\mathfrak c-2}\) to \(a_{2\mathfrak c-1}\) is \(i\overline{K}_{\mathfrak a,\mathfrak c}\), and \(K'_{\mathfrak a,\mathfrak c} = \overline{K}_{\mathfrak a,1} + \dots + \overline{K}_{\mathfrak a,\mathfrak c}\) (p.~139). All three are real. The prime does not mean a derivative.}
\Sym{139}{\(\alpha|\beta\)}{The number 0 if \(\alpha < \beta\), and 1 if \(\alpha > \beta\). It stands in exponents of~\(i\). It does not mean that \(\alpha\) divides~\(\beta\).}
\Sym{139}{\(K_{\mathfrak a};\ \omega_{\mathfrak a},\ \omega'_{\mathfrak a}\)}{Sums with arbitrary whole numbers as coefficients: \(K_{\mathfrak a} = \mu_0\overset{0}{K}_{\mathfrak a} + \dots + \mu_{2n}\overset{2n}{K}_{\mathfrak a}\), \(\omega_{\mathfrak a} = \mathfrak m_1K_{\mathfrak a,1} + \dots + \mathfrak m_nK_{\mathfrak a,n}\) and \(\omega'_{\mathfrak a} = \mathfrak n_1K'_{\mathfrak a,1} + \dots + \mathfrak n_nK'_{\mathfrak a,n}\); \(\mu\) without an index is \(\mu_0 + \dots + \mu_{2n}\). In the memoir \(\omega\) is the whole half period \(\mathfrak m K + \mathfrak n iK'\); here that is \(\omega_{\mathfrak a} + i\omega'_{\mathfrak a}\). On p.~151 the \(\mathfrak n_{\mathfrak c}\) in \(\omega'_{\mathfrak a}\) are indices of summation.}
\Sym{140}{\(p,\ p_\alpha,\ p_{\alpha,\beta};\ P,\ P_\alpha\)}{\(p\) is the common denominator, \(p_\alpha\) and \(p_{\alpha,\beta}\) (p.~142) are the numerators, when the functions \(\operatorname{al}\) are written as quotients of power series. \(P_\alpha\) and \(P\) are the differentials \(d^\mu \log p_\alpha\) and \(d^\mu \log p\), where \(\mu\) is the order; this \(P\) is not the polynomial \(P(x)\). In § 5 of the memoir \(p_\alpha\) stands for the function \(\operatorname{al}\) itself.}
\Sym{143}{\(\operatorname{Sl}(u_1, \dots),\ \operatorname{Sl}(u_1, \dots)_{\mathfrak a}\)}{Without an index, the sum (24.) of integrals of the third kind as a function of \(u_1, \dots, u_n\). It depends on a parameter~\(a\) that the sign does not show, and corresponds to \(\mathfrak{Al}(u_1, \dots;\, a)\) in the memoir. With the index \(\mathfrak a\), the coefficient of \(b = P(a)/\sqrt{R(a)}\) in the expansion of that function in powers of~\(b\) for \(a\) near \(a_{2\mathfrak a-1}\) (p.~144); it is a sum of integrals of the second kind.}
\Sym{144}{\(\overset{\mathfrak c}{w}_{\mathfrak a},\ w_{\mathfrak a}\)}{The integral of \(\frac{P(x)\,dx}{2(x-a_{2\mathfrak a-1})\sqrt{R(x)}}\), with a letter above from \(a_{2\mathfrak c-1}\) to \(a\), without it from \(a\) to~\(\infty\) (p.~146). Here \(a\) is the parameter of \(\operatorname{Sl}\).}
\Sym{144}{\(\overset{\alpha}{J}_{\mathfrak a};\ J_{\mathfrak a,\mathfrak c},\ \overline{J}_{\mathfrak a,\mathfrak c},\ J'_{\mathfrak a,\mathfrak c};\ \varepsilon_{\mathfrak a},\ \varepsilon'_{\mathfrak a}\)}{Complete integrals of the second kind. \(\overset{\alpha}{J}_{\mathfrak a}\) is defined by formula~(30.), and the others are formed from it as the \(K\) with the same marks are formed from \(\overset{\alpha}{K}_{\mathfrak a}\). The sums \(\varepsilon_{\mathfrak a}\) and \(\varepsilon'_{\mathfrak a}\) (p.~147) are formed from \(J_{\mathfrak a,\mathfrak c}\) and \(J'_{\mathfrak a,\mathfrak c}\) with the same whole numbers as \(\omega_{\mathfrak a}\) and \(\omega'_{\mathfrak a}\); in the memoir the corresponding letter is~\(\eta\).}
\Sym{145}{\(\operatorname{Al}(u_1, \dots),\ \operatorname{Al}(u_1, \dots)_\alpha;\ \overset{\mathfrak a}{\operatorname{A}}\!\operatorname{l}(u_1, \dots)\)}{Without an index, the function with the logarithmic differential (34.) and the value 1 for \(u_1 = \dots = u_n = 0\). With an index, \(\operatorname{Al}(u_1, \dots)_\alpha = \operatorname{al}(u_1, \dots)_\alpha \operatorname{Al}(u_1, \dots)\), and in the same way for two indices (p.~150). Their power series converge for all values of the variables. With a letter above the A (p.~146), the partial derivative of \(\log\operatorname{Al}(u_1, \dots)\) with respect to \(u_{\mathfrak a}\).}
\Sym{148}{\(v_{\mathfrak a};\ G_{\mathfrak a,\mathfrak c},\ \sigma_{\mathfrak a,\mathfrak c},\ \delta_{\mathfrak a,\mathfrak c},\ \varepsilon_{\mathfrak a,\mathfrak c}\)}{The variables \(v_{\mathfrak a}\) are defined by \(u_{\mathfrak a} = \frac1\pi\sum_{\mathfrak c} K_{\mathfrak a,\mathfrak c}\,v_{\mathfrak c}\); solved for them, \(v_{\mathfrak a} = \sum_{\mathfrak c}\sigma_{\mathfrak c,\mathfrak a}\,u_{\mathfrak c}\) with \(\sigma_{\mathfrak a,\mathfrak c} = \pi G_{\mathfrak a,\mathfrak c}\). On pp.~135, 136 and 141 the \(v\) are a second set of arbitrary arguments. \(\delta_{\mathfrak a,\mathfrak c}\) and \(\varepsilon_{\mathfrak a,\mathfrak c}\), defined by~(50.), are symmetric in the two indices. With one index, \(\delta_{\mathfrak a} = \sum_{\mathfrak c}\mathfrak n_{\mathfrak c}\,\delta_{\mathfrak a,\mathfrak c}\) (p.~149) and \(\sigma_{\mathfrak a} = \sum_{\mathfrak c}\mathfrak n_{\mathfrak c}\,\sigma_{\mathfrak a,\mathfrak c}\) (p.~151), but \(\varepsilon_{\mathfrak a}\) is the sum of p.~147.}
\Sym{149}{\(\operatorname{Jc}(v_1, v_2, \dots, v_n)\)}{The theta series (58.) in \(n\) variables. The sign \(\mathbf S\) before it means the sum over all whole numbers \(\mathfrak n_1, \dots, \mathfrak n_n\) from \(-\infty\) to~\(+\infty\). The function has the period \(2\pi\) in each variable. In the notation of today it is \(\theta(z, \tau)\) with \(z_{\mathfrak a} = v_{\mathfrak a}/2\pi\) and \(\tau_{\mathfrak a\mathfrak c} = i\delta_{\mathfrak a,\mathfrak c}/\pi\). The function \(\operatorname{Jc}(u, h)\) of the memoir has one variable~\(u\), with the period~1.}
\Sym{150}{\(\mu_{\mathfrak a},\ \nu_{\mathfrak a};\ \overset{\alpha}{\omega}_{\mathfrak a},\ \overset{\alpha}{\omega'_{\mathfrak a}},\ \overset{\alpha}{\sigma}_{\mathfrak a}\)}{From here on \(\mu_{\mathfrak a}\) and \(\nu_{\mathfrak a}\) are the numbers 0 or 1 that belong to an index~\(\alpha\) through \(\overset{\alpha}{K}_{\mathfrak a} = \sum_{\mathfrak c}\mu_{\mathfrak c}K_{\mathfrak a,\mathfrak c} - i\sum_{\mathfrak c}\nu_{\mathfrak c}K'_{\mathfrak a,\mathfrak c}\). The two sums are \(\overset{\alpha}{\omega}_{\mathfrak a}\) and \(\overset{\alpha}{\omega'_{\mathfrak a}}\) (p.~151), and \(\overset{\alpha}{\sigma}_{\mathfrak a} = \sum_{\mathfrak c}\nu_{\mathfrak c}\,\sigma_{\mathfrak a,\mathfrak c}\). In formulas (60.) to (62.) \(\delta_{\mathfrak a}\) is likewise formed with \(\nu_{\mathfrak c}\) in place of~\(\mathfrak n_{\mathfrak c}\).}
\Subhead{The memoir of 1856: letters and signs}
\Sym{285}{\(R(x),\ P(x)\)}{\(R(x) = A_0(x-a_1)(x-a_2)\cdots(x-a_{2\varrho+1})\) is the function under the square root, and \(P(x)\) is the product of its first \(\varrho\) factors \(x-a_1, \dots, x-a_\varrho\).}
\Sym{290}{\(Q(x)\)}{The remaining factor: \(R(x) = P(x)\,Q(x)\).}
\Sym{285}{\(\varrho\)}{The number of the variables \(u_1, \dots, u_\varrho\) and of the integrals of the first kind, now called the genus and usually written~\(g\).}
\Sym{288}{\(\mathfrak a, \mathfrak b, \mathfrak c, \dots\)}{As indices, the numbers \(1, 2, \dots, \varrho\), each independently of the others. A formula that contains one such letter stands for \(\varrho\) formulas.}
\Sym{289}{\(\sum F(\mathfrak a)\)}{Without an index below it, the sum over all German letters that occur in the expression, from 1 to~\(\varrho\).}
\Sym{289}{\(\mathfrak r\)}{One of the numbers \(1, 2, \dots, 2\varrho+1\). From § 4 on, \(\alpha, \beta, \gamma\) have the same range (p.~316).}
\Sym{295}{\(\mathfrak m, \mathfrak n, \mathfrak p\)}{Integers from 0 to~\(\infty\).}
\Sym{290}{\((u_1, u_2, \dots, u_\varrho)_{\mathfrak n}\)}{A homogeneous integral function of degree~\(\mathfrak n\) in the variables named. The coefficients are left open, so that the same sign can mean different functions.}
\Sym{290}{\(\mathfrak a \gtrless \mathfrak b\)}{\(\mathfrak a\) is greater or less than~\(\mathfrak b\), that is, different from it: \(\mathfrak a \neq \mathfrak b\).}
\Sym{295}{\(\left[\frac{f(s)}{\pi(s)}\right]_{s^{\pm\mathfrak m}}\)}{The coefficient of \(s^{\pm\mathfrak m}\) in the expansion of the quotient in powers of~\(s\).}
\Sym{290}{\(\mathbf S\)}{The sign of an infinite series. The range of the index of summation stands below it. With an index, as in \(\mathbf S_{\mathfrak a}\), it is the name of a particular series.}
\Sym{326}{\(\overset{\scriptscriptstyle 1}{A},\ \overset{\scriptscriptstyle 2}{A}\)}{A small number above a letter is an index and tells several quantities of the same kind apart. It is not an exponent.}
\Sym{297}{\(\overline{f}\)}{A bar marks a second function that belongs to the first. It does not mean the conjugate.}
\Subhead{The memoir of 1856: Abelian functions}
\Sym{313}{\(\operatorname{al}(u_1, u_2, \dots, u_\varrho)_\alpha\)}{The hyperelliptic Abelian functions with one index, \(\alpha = 1, 2, \dots, 2\varrho+1\). If \(\varphi(x) = (x-x_1)\cdots(x-x_\varrho)\), then \(\varphi(a_\alpha) = l_\alpha \operatorname{al}^2(u_1, \dots, u_\varrho)_\alpha\) with a constant \(l_\alpha\) (p.~316). For \(\varrho = 1\) they are the elliptic functions \(\operatorname{sn}\), \(\operatorname{cn}\) and \(\operatorname{dn}\).}
\Sym{316}{\(\overline{\operatorname{al}}(u_1, u_2, \dots, u_\varrho)_\alpha\)}{The sum of the partial derivatives of \(\operatorname{al}(u_1, \dots, u_\varrho)_\alpha\) with respect to \(u_1, \dots, u_\varrho\).}
\Sym{317}{\(\operatorname{al}(u_1, \dots)_{\alpha\beta}\)}{The Abelian functions with two indices, for \(\alpha \gtrless \beta\).}
\Sym{318}{\(p_\alpha,\ \overline{p}_\alpha,\ p_{\alpha\beta}\)}{In § 5, short for \(\operatorname{al}(u_1, \dots)_\alpha\), \(\overline{\operatorname{al}}(u_1, \dots)_\alpha\) and \(\operatorname{al}(u_1, \dots)_{\alpha\beta}\).}
\Sym{323}{\(\mathfrak{Al}(u_1, \dots, u_\varrho;\, a)\)}{In German letters: an Abelian integral, as a function of \(u_1, \dots, u_\varrho\). It depends on a parameter~\(a\), which is often left out. All the integrals considered can be reduced to it.}
\Sym{325}{\(\overline{\mathfrak{Al}}(u_1, \dots, u_\varrho)\)}{\(\overline{\mathfrak{Al}} = e^{2\mathfrak{Al}}\). This function is single-valued.}
\Sym{329}{\(\mathfrak{Al}^{(\mathfrak b)}(u_1, \dots, u_\varrho)\)}{The coefficient of \(a^{-\mathfrak b}\) in the expansion of \(\frac{-P(a)}{\sqrt{R(a)}}\,\mathfrak{Al}(u_1, \dots;\, a)\) for large values of~\(a\).}
\Subhead{The memoir of 1856: elliptic functions}
\Sym{340}{\(\operatorname{al}(u)_1,\ \operatorname{al}(u)_2,\ \operatorname{al}(u)_3\)}{The case \(\varrho = 1\) of the functions of p.~313.}
\Sym{347}{\(\operatorname{sn} u,\ \operatorname{cn} u,\ \operatorname{dn} u\)}{Gudermann's names for Jacobi's \(\sin\operatorname{am} u\), \(\cos\operatorname{am} u\), \(\varDelta\operatorname{am} u\).}
\Sym{342}{\(\operatorname{Al}(u),\ \operatorname{Al}(u)_1,\ \operatorname{Al}(u)_2,\ \operatorname{Al}(u)_3\)}{In Roman letters: four power series that converge for every value of~\(u\). The quotients of the last three by the first are \(\operatorname{sn} u\), \(\operatorname{cn} u\), \(\operatorname{dn} u\). Weierstrass later replaced these functions by his sigma functions.}
\Sym{356}{\(\mathfrak n!\)}{The product \(1 \cdot 2 \cdots \mathfrak n\).}
\Sym{359}{\(K,\ K';\ J,\ J'\)}{\(K\) and \(K'\) are the complete integrals of the first kind for the moduli \(k\) and \(\sqrt{1-k^2}\). \(J\) and \(J'\) are integrals of the second kind between the same limits (p.~361); in the notation of Legendre, \(J = K - E\).}
\Sym{365}{\(\omega,\ \eta\)}{\(\omega = \mathfrak m K + \mathfrak n i K'\) is half a period of the squares of the elliptic functions, and \(\eta = \mathfrak m J + \mathfrak n i J'\) belongs to it. For two such pairs, \(\omega\eta' - \eta\omega' = (\mathfrak m\mathfrak n' - \mathfrak n\mathfrak m')\frac{\pi}{2} i\).}
\Sym{373}{\(\operatorname{Jc}(u, h)\)}{Jacobi's function, the simplest theta series, from which the four functions \(\operatorname{Al}\) are formed. The name follows a proposal of Dirichlet.}
\Sym{377}{\(\Theta(u)_{p,q}\)}{Jacobi's function with the argument shifted by \(p\omega' - q\omega\), times an exponential factor.}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.}{\Go{g-6}{6}, \Go{g-15}{15}, \Go{g-19}{19}, \Go{g-42}{42}, \Go{g-44}{44}}
\GRef{2}{Henry Frederick Baker, \emph{Abel's Theorem and the Allied Theory, including the Theory of the Theta Functions}. Cambridge: University Press, 1897; and \emph{An Introduction to the Theory of Multiply Periodic Functions}. Cambridge: University Press, 1907.}{\Go{g-1}{1}, \Go{g-4}{4}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-25}{25}, \Go{g-27}{27}, \Go{g-31}{31}, \Go{g-32}{32}}
\GRef{3}{Andrew Russell Forsyth, \emph{Theory of Functions of a Complex Variable}. Cambridge: University Press, 1893.}{\Go{g-7}{7}, \Go{g-14}{14}, \Go{g-18}{18}, \Go{g-22}{22}, \Go{g-30}{30}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-37}{37}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.}{\Go{g-6}{6}, \Go{g-8}{8}, \Go{g-12}{12}, \Go{g-19}{19}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-36}{36}, \Go{g-42}{42}, \Go{g-43}{43}}
\GRef{5}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1916.}{\Go{g-25}{25}, \Go{g-26}{26}, \Go{g-32}{32}, \Go{g-36}{36}}
\GRef{6}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-3}{3}, \Go{g-5}{5}, \Go{g-8}{8}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-16}{16}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-24}{24}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-41}{41}, \Go{g-43}{43}}
\GRef{7}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: Wiley, 1910.}{\Go{g-10}{10}, \Go{g-23}{23}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-29}{29}, \Go{g-31}{31}, \Go{g-37}{37}, \Go{g-44}{44}}
\GRef{8}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions}. New York: Macmillan, 1893.}{\Go{g-1}{1}, \Go{g-7}{7}, \Go{g-22}{22}, \Go{g-25}{25}}
\GRef{9}{James Harkness and Frank Morley, \emph{Introduction to the Theory of Analytic Functions}. New York: Macmillan, 1898.}{\Go{g-11}{11}, \Go{g-18}{18}}
\GRef{10}{Alfred George Greenhill, \emph{The Applications of Elliptic Functions}. London: Macmillan, 1892.}{\Go{g-10}{10}, \Go{g-11}{11}, \Go{g-41}{41}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The German text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading. Every entry was looked up in the scan. The note says why the print is wrong there: a calculation, the sentence itself, or the same formula elsewhere in the book. Slips of spelling have no note.\par\smallskip\noindent The formula numbers are those of the print, which gives (5.) to two formulas on p.~297 and (18.) to one formula on p.~301 and to another on p.~303; references to (18.) mean the second.\par\medskip
\WideNotes\MisHead
\Mis{1}{115}{$\frac{dv}{(s+c)\sqrt{R(c+v)}}$}{$\frac{dv}{(s+v)\sqrt{R(c+v)}}$}{The same integral stands in the formula for $2S'$ just above with the factor $s+v$, where $v$ is the variable of integration; $c$ is the fixed root.}
\Mis{2}{116}{$\sqrt{v\,.\,(1+F(v))}$}{$\sqrt{v}\,.\,(1+F(v))$}{With $\sqrt{R(c-u)}\sim\sqrt u\,(1+F(-u))$, $\frac{1+F(t)}{1+F(-u)}=1+\frac{F(t)-F(-u)}{1+F(-u)}$ gives the split integral below exactly; with $1+F$ under the root it fails.}
\Mis{3}{116}{$\sqrt{u\,.\,(1+F(-u))}$}{$\sqrt{u}\,.\,(1+F(-u))$}{The next display splits off $\frac{F(t)-F(-u)}{1+F(-u)}$, which is right only if $1+F(-u)$ itself, not its square root, is the factor beside $\sqrt u$.}
\Mis{4}{116}{$\sqrt{t\,.\,(1+F(t))}$}{$\sqrt{t}\,.\,(1+F(t))$}{The second line has the numerator $F(t)-F(-u)$, which comes from $(1+F(t))-(1+F(-u))$; with $1+F(t)$ under the root it would be $\sqrt{1+F(t)}-\sqrt{1+F(-u)}$.}
\Mis{5}{116}{$\sqrt{u\,.\,(1+F(-u))}$}{$\sqrt{u}\,.\,(1+F(-u))$}{The next line rests on $\frac{1+F(t)}{1+F(-u)}-1=\frac{F(t)-F(-u)}{1+F(-u)}$, so $1+F(-u)$ must stand outside the root in this denominator.}
\Mis{6}{116}{$\sqrt{u\,.\,(1+F(-u))}$}{$\sqrt{u}\,.\,(1+F(-u))$}{The remainder is $\frac{\sqrt t}{\sqrt u}\left(\frac{1+F(t)}{1+F(-u)}-1\right)$, whose denominator is $\sqrt u\,(1+F(-u))$, with only $u$ under the root.}
\Mis{7}{116}{$\frac{\sqrt{u}}{\sqrt{v}}=w$}{$\frac{\sqrt{u}}{\sqrt{t}}=w$}{The first integral contains only $t$ and $u$; $u=tw^2$ turns $\frac{\sqrt t\,du}{(t+u)\sqrt u}$ into $\frac{2\,dw}{1+w^2}$ and gives the limit $q=\sqrt\sigma/\sqrt t$.}
\Mis{8}{118}{$(x-a_{2n-1})(x-a_{2n+1})$}{$(x-a_{2n-1})$}{$V=1-\dots$ on p. 125 is the coefficient of $t^{-1}$ in $\frac{Q(t)}{(t-x)(t-y)P(t)}$, so $\deg Q=\deg P+1$; the partial fractions also use only the $n$ roots $a_1,\dots,a_{2n-1}$ of $P$.}
\Mis{9}{118}{$(x-a_4)\ldots(x-a_{2n})$}{$(x-a_4)\ldots(x-a_{2n})(x-a_{2n+1})$}{The constant $1$ in $V=1-\dots$ needs $\deg Q=\deg P+1$; since $R=PQ$ has $2n+1$ roots, $Q$ has $n+1$ factors, the last one with $a_{2n+1}$.}
\Mis{10}{124}{$\frac{Q(x)}{(x-y)P(y)}$}{$\frac{Q(y)}{(x-y)P(y)}$}{The coefficient of $\frac{1}{t-y}$ is the residue at $t=y$, namely $\frac{Q(y)}{(y-x)P(y)}$; the formula for $V$ below also has $Q(y)$ over $P(y)$.}
\Mis{11}{125}{$\frac{Q(x)}{(y-x)P(x)}$}{$\frac{Q(x)}{(x-y)P(x)}$}{Comparing the coefficients of $t^{-1}$ gives $1=\frac{Q(x)}{(x-y)P(x)}-\frac{Q(y)}{(x-y)P(y)}+V$, and the next formula $V=1-\frac{N(x)-N(y)}{x-y}$ agrees.}
\Mis{12}{127}{$b = a_{2\fraka}$}{$b = a_{2\frakb}$}{$K_{\mathfrak a,\mathfrak b}$ in (8.) is the integral from $a_{2\mathfrak b-1}$ to $a_{2\mathfrak b}$, as in the choice before (5.); $\mathfrak a$ is only the summation index.}
\Mis{13}{127}{$J_{\fraka,\frakc}\overline{K}_{\fraka,\frakc}$}{$J_{\fraka,\frakb}\overline{K}_{\fraka,\frakc}$}{In (5.), (7.) and (9.) every product pairs one integral with second index $\mathfrak b$ and one with $\mathfrak c$; the form is antisymmetric in $K,J$, so the second term needs $J_{\mathfrak a,\mathfrak b}$.}
\Mis{14}{127}{$\frakb>\fraka$}{$\frakc>\frakb$}{$\mathfrak a$ is the summation index; the sum over $\mathfrak m$ starts at $\mathfrak c$, and all its terms vanish by (8.) exactly when $\mathfrak c>\mathfrak b$.}
\Mis{15}{127}{nach (9.) gleich}{nach (8.) gleich}{(9.) is the equation being proved here; the single terms $\mathfrak m=\mathfrak c,\dots,n$ vanish by (8.), which holds for $\mathfrak c>\mathfrak b$.}
\Mis{16}{127}{$\frakb<\fraka$}{$\frakc<\frakb$}{The terms $\mathfrak m=\mathfrak b-1$ and $\mathfrak m=\mathfrak b$ both occur in the sum from $\mathfrak c$ to $n$ exactly when $\mathfrak c<\mathfrak b$; $\mathfrak a$ is only the summation index.}
\Mis{17}{130}{$H_{\frakc,\fraka}K_{\frakc,\frakb}$}{$H_{\frakc,\frakb}K_{\fraka,\frakc}$}{With $a,b,c$ for the indices, $\sum_cH_{c,b}K_{a,c}=\sum_{m,c}G_{m,c}K_{a,c}K'_{m,b}=K'_{a,b}$ by (7.); the printed order of indices does not contract.}
\Mis{18}{136}{$\sqrt{\frac{-Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}} = e_{2\fraka-1}$}{$\sqrt[4]{\frac{-Q(a_{2\fraka-1})}{P'(a_{2\fraka-1})}} = e_{2\fraka-1}$}{Near $u=0$, $a-x\approx\frac{-Q(a)}{P'(a)}u^2$ with $a=a_{2\mathfrak a-1}$, so (5.) needs $e^2\,\mathrm{al}^2=\frac{-Q}{P'}u^2$; as $\mathrm{al}\approx\sqrt[4]{-Q/P'}\,u$ (p. 145), $e$ is the fourth root.}
\Mis{19}{136}{$\sqrt{R(a_\fraka)}$}{$\sqrt{R(x_\fraka)}$}{The sum runs over the roots $x_{\mathfrak a}$, whose value stands in every other factor of the term; $R(a_{\mathfrak a})$ is zero, so the whole sum would vanish.}
\Mis{20}{137}{$a_{2\frakb}-a_{2\fraka-1}$}{$a_{2\fraka-1}-a_{2\frakb}$}{Putting $x=a_{2\mathfrak b}$ in (5.) gives the terms $\frac{e^2\,\mathrm{al}^2}{a_{2\mathfrak a-1}-a_{2\mathfrak b}}$ after $1-\sum$; a numerical test with $n=2$ confirms this sign.}
\Mis{21}{137}{$\frac{\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakb,2\frakc-1}}{e_{2\frakb-1}^2}$}{$\frac{\operatorname{al}^2(u_1, u_2, \ldots)_{2\frakb,2\frakc-1}}{e_{2\frakb}^2}$}{At $u=0$ the left side carries the factor $\mathrm{al}^2_{2\mathfrak b}(0)=e_{2\mathfrak b}^2$, as in (10.), so this must be divided out; a numerical test with $n=2$ confirms it.}
\Mis{22}{137}{$\frac{e_{2\frakc-1}^2}{a_{2\frakb}+a_{2\frakc-1}}$}{$\frac{e_{2\frakc-1}^2}{a_{2\frakc-1}-a_{2\frakb}}$}{At $u=0$ all other terms on the right vanish and the left side is $\frac{e_{2\mathfrak c-1}^2}{a_{2\mathfrak c-1}-a_{2\mathfrak b}}$; the formula depends only on differences of the roots.}
\Mis{23}{137}{$a_{2\frakb}-a_{2\fraka-1}$}{$a_{2\fraka-1}-a_{2\frakb}$}{A numerical test of (11.) with $n=2$, $\mathfrak c=2$ and all three $\mathfrak b$ holds only with the denominator $a_{2\mathfrak a-1}-a_{2\mathfrak b}$ in this sum.}
\Mis{24}{137}{$a_{2\frakb}-a_{2\fraka-1}$}{$a_{2\fraka-1}-a_{2\frakb}$}{A numerical test of (11.) with $n=2$, $\mathfrak c=1$ and all three $\mathfrak b$ holds only with the denominator $a_{2\mathfrak a-1}-a_{2\mathfrak b}$ in this sum.}
\Mis{25}{137}{$\operatorname{al}(u_1, u_1, \ldots)_\alpha$}{$\operatorname{al}(u_1, u_2, \ldots)_\alpha$}{The functions depend on the arguments $u_1,u_2,\dots,u_n$, as in every other formula of the section; the second argument is $u_2$.}
\Mis{26}{138}{$K_\fraka = K_{\fraka,1}$}{$\overset{1}{K}_\fraka = K_{\fraka,1}$}{By (13.) and (14.) $i\overline K_{\mathfrak a,1}$ is the value with upper index 0 minus the one with upper index 1, so this line, between those for 0 and 2, needs the upper index 1.}
\Mis{27}{145}{$\operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)\;.$}{$\operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka.$}{There are $n$ functions $\mathrm{Sl}(\dots)_{\mathfrak a}$; the first $\mathrm{Sl}$ in (32.) and the one in (33.) carry the index $\mathfrak a$, which the derivative by $u_{\mathfrak a}$ requires.}
\Mis{28}{145}{$\operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)\}$}{$\operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1, \ldots)_\fraka\}$}{The differential whose integrability was just shown from (33.) has $\mathrm{Sl}(u_1-\dots)_{\mathfrak a}$ with the index $\mathfrak a$, and (34.) is this same sum with the sign taken out.}
\Mis{29}{145}{$\operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{J}_\fraka+\overset{\alpha}{J}_\fraka, \ldots)_\fraka$}{$\operatorname{Sl}(u_1-\overset{\mathclap{2\fraka-1}}{K}_1+\overset{\alpha}{K}_1, \ldots)_\fraka$}{Adding (32.) to (34.) gives $\mathrm{Sl}(u_1+K_1^{(\alpha)}-K_1^{(2\mathfrak a-1)},\dots)_{\mathfrak a}$; the argument $u_1$ is shifted by the periods $K_1$, not by $J_{\mathfrak a}$.}
\Mis{30}{148}{$\delta_{\fraka,\frakc'}K_{\frakc',\frakc}$}{$K_{\fraka,\frakc'}\delta_{\frakc',\frakc}$}{With $\delta_{c',c}=\pi\sum_m G_{m,c'}K'_{m,c}$ and $\sum_{c'}K_{\mathfrak a,c'}G_{m,c'}=\delta_{\mathfrak a m}$ the sum gives $\pi K'_{\mathfrak a,c}$; the print's order of indices does not contract.}
\Mis{31}{149}{$e^{-2\sum\limits_\fraka\frakn_\fraka(v_\fraka+\delta_\fraka i)i}$}{$e^{-\sum\limits_\fraka\frakn_\fraka(v_\fraka+\delta_\fraka i)i}$}{By (52.) $J'$ contains $\frac12\sigma$, so the shift gives $e^{-\sum\sigma_{\mathfrak a,\mathfrak c}\mathfrak n_{\mathfrak c}(u_{\mathfrak a}+\omega_{\mathfrak a})i}=e^{-\sum\mathfrak n(v+\delta i)i}$ without a factor 2.}
\Mis{32}{285}{$\centerdot\frac{dx}{\sqrtRx};$}{$\centerdot\frac{dx_\varrho}{\sqrtRx};$}{In each of the $\varrho$ equations the last term belongs to the variable $x_\varrho$; the two equations printed above end with $dx_\varrho$.}
\Mis{33}{295}{$\MF{C}_\fraka$}{$\MF{C}_\frakm$}{The coefficient of $s^{-n-\mathfrak m}$ in the series written out before it is $C_{\mathfrak m}$, and the summation runs over $\mathfrak m$ from 0 to $\infty$.}
\Mis{34}{295}{$\frakn$ ersten}{$n$ ersten}{The recursion with $B_n\ne0$ gives $E_{\mathfrak m+n}$ from the $n$ preceding coefficients, where $n$ is the degree of $\pi(s)$; $\mathfrak n$ is a running index from 0 to $\infty$.}
\Mis{35}{300}{$\frac{\MF{P}'(a_{\fraka})}{\MF{Q}(a_{\fraka})}$}{$\frac{\MF{Q}(a_{\fraka})}{\MF{P}'(a_{\fraka})}$}{By (2.) $s^2=\frac{P'(a)}{Q(a)}(x-a)$, so solving for $x$ gives $x=a+\frac{Q(a)}{P'(a)}s^2$.}
\Mis{36}{301}{${\ofrakM}$}{${\ofrakM_0}$}{$M_0$ must become 1 when all quantities (14.) vanish, so $\mathfrak M_0$ is divided by its own initial term, the one with index 0 that was just shown to be nonzero and stands in (16.).}
\Mis{37}{301}{$2\mu\varrho-1$}{$\mu\varrho-1$}{$M(x)$ has degree $\mu\varrho$ with leading coefficient 1, like $P^\mu(x)$, and $N(x)$ has degree $\mu\varrho-1$, so $\mathfrak M(x)$ and $\mathfrak N(x)$ have degree $\mu\varrho-1$.}
\Mis{38}{303}{$x^{\mu\varrho} + \mathfrak{P}_1 x^{\mu\varrho-1} + \dotsb + \mathfrak{P}_{\mu\varrho}$}{$x^{2\mu\varrho} + \mathfrak{P}_1 x^{2\mu\varrho-1} + \dotsb + \mathfrak{P}_{2\mu\varrho}$}{$\Pi(x)$ has as roots the $2\mu$ values $x'_{\mathfrak a},\dots,x^{(2\mu)}_{\mathfrak a}$ for each of $\varrho$ indices; also $M^2P$ has degree $(2\mu+1)\varrho$ and $\varphi$ degree $\varrho$, leaving $2\mu\varrho$.}
\Mis{39}{303}{$s''_2$}{$s''_1$}{The $s$ belong one by one to the quantities $x'_1$, $x''_1$ named just before, so the second one is $s''_1$, as in the first row of table (21.).}
\Mis{40}{304}{$\varphi(a^2_{\varrho+1})$}{$\varphi(a_{2\varrho+1})$}{The line comes from $x=a_{2\varrho+1}$, and all its other terms, $P$, $M$, $\Pi$ and $\mathfrak M$, are taken at $a_{2\varrho+1}$.}
\Mis{41}{305}{$\MF{P}(a_\fraka)$}{$\MF{P}(a_{\varrho+\fraka})$}{The second line of (19.) has $\varphi(a_{\varrho+\mathfrak a})$ over $P(a_{\varrho+\mathfrak a})$, and $P(a_{\mathfrak a})=0$ for $\mathfrak a\le\varrho$, so the printed quotient would be infinite.}
\Mis{42}{307}{$+ \dotsb \MF{u}^{(2\mu)}_\frakb$}{$+ \dotsb + \MF{u}^{(2\mu)}_\frakb$}{The left side is the sum of the $2\mu$ arguments, written $u'_1+u''_1+\dots+u^{(2\mu)}_1$ a few lines below; without the sign the last term would be a factor.}
\Mis{43}{313}{$\varphi(x)$}{$\psi(x)$}{The independence of $\mu$ for the coefficients of $\varphi$ is the premise of the sentence; what follows, and is needed for the roots $\sqrt{R(x)}=-\psi(x)$ in (8.), concerns $\psi$.}
\Mis{44}{313}{in welcher sie der frühern}{in welcher sie in der frühern}{The relative clause needs a preposition before the dative “der frühern [Abhandlung], ... abgedruckten”; without “in” the participle “aufgestellt” has no place to refer to.}
\Mis{45}{315}{$\dotsm (x_\fraka - x_\varrho)$}{$\dotsm (a_\fraka - x_\varrho)$}{By (V.) $\varphi(a_{\mathfrak a})=(a_{\mathfrak a}-x_1)\dotsm(a_{\mathfrak a}-x_\varrho)$, so every factor of the numerator begins with $a_{\mathfrak a}$.}
\Mis{46}{317}{(X, XVI.)}{(XI, XVI.)}{The step puts $-\sqrt{R(x_{\mathfrak a})}$ for $\psi(x_{\mathfrak a})$, and that is (XI.); (X.) only defines $\psi(x)$.}
\Mis{47}{317}{$\al(\MF{u}_1, \dotsc)_\alpha$}{$\al(\MF{u}_1, \dotsc)_\frakb$}{By (XXIV.) the right side is $-\frac{Q}{P'}\mathrm{al}_{\alpha b}$, and by (XXVII.) $\frac{\partial\mathrm{al}_\alpha}{\partial u_b}=-\frac{Q}{P'}\mathrm{al}_b\,\mathrm{al}_{\alpha b}$, so the divisor is $\mathrm{al}_b$.}
\Mis{48}{320}{$\MF{p}_{\alpha\gamma}$}{$\MF{p}^2_{\alpha\gamma}$}{The line above gives $\varphi_\gamma(a_\alpha)=(a_\gamma-a_\alpha)\,l_\alpha\,p_{\alpha\gamma}^2$, and this is inserted here.}
\Mis{49}{320}{$l_\gamma$}{$l_\beta$}{From $\psi_\gamma(a_\alpha)=l_\alpha p_\alpha p_{\alpha\gamma}$ one gets for $x=a_\beta$ the value $\psi_\gamma(a_\beta)=l_\beta p_\beta p_{\beta\gamma}$.}
\Mis{50}{323}{$\biggr)$}{$\biggr)^\frakm$}{With $x-a_{\mathfrak a}=\frac{Q}{P'}s^2$ the $\mathfrak m$-th term of the geometric series is the $\mathfrak m$-th power of the quotient times $s^{2\mathfrak m}$; the print leaves the coefficient constant.}
\Mis{51}{325}{(26, §.~2.)}{(26, §.~3.)}{The series for $\varphi_{\mathfrak a}$ in the $u$ are cited on p. 23 as (25, § 3), and the expressions (18.) of $M(x)$, $N(x)$ belong to the same section, so number 26 follows there.}
\Mis{52}{325}{$\Al(\MF{u}_1$}{$\overline{\Al}(\MF{u}_1$}{By (7.) $\mathrm{Al}=\frac12\log\overline{\mathrm{Al}}$, and (2.) gives $\mathrm{Al}$ as the bracket times $\frac{\sqrt{R(a)}}{P(a)}$, so the exponential of twice that is $\overline{\mathrm{Al}}$.}
\Mis{53}{328}{$(2\varrho - 1)$ Grades}{$(2\varrho - 1)$ten Grades}{The ordinal is required by the grammar, “Function $(2\varrho-1)$ten Grades”, as in “$(\varrho-1)$ten Grades” in the same sentence and in the one above.}
\Mis{54}{329}{entwickelbare Reihen}{entwickelbarer Reihen}{}
\Mis{55}{330}{${\MF{P}(a_\frakb)}$}{${\MF{P}'(a_\frakb)}$}{Equation (21.) above has $-\frac{Q(a)}{P'(a)}$ as the coefficient of $\mathrm{al}^2\,du$, and $P(a_{\mathfrak b})=0$ would make the printed fraction infinite.}
\Mis{56}{331}{anwendbare \textit{Erklärung}}{anwendbaren \textit{Erklärung}}{The word belongs to “zu einer völlig bestimmten, ... Erklärung”, a dative after “einer”, which takes the ending -en like “bestimmten”.}
\Mis{57}{335}{$\MF{G}_\fraka$}{$\MF{G}_\frakm$}{The series runs over $\mathfrak m$ with the power $u^{\mathfrak m}$, and the formula for $f_1(u)$ in the next line has the coefficients as $G_{\mathfrak m}$.}
\Mis{58}{335}{$\Atop{1}{f}_\frakm \MF{u}^{\lambda+\frakm}$}{$\Atop{1}{f}_\frakm \MF{u}^{\mu+\frakm}$}{$\pi(u)=u^\mu(1-\frac{u}{a_1})^{m_1}\dotsm$ contains $u^{\mu+1}$; for $\mu=0$, $\lambda=2$ the term $-\sum\frac{m_i}{a_i}u$ has no place in powers $u^{\lambda+\mathfrak m}$.}
\Mis{59}{337}{$\partial^\lambda f(\MF{u})$}{$\partial^\lambda \log f(\MF{u})$}{The theorem and its proof concern $\frac{\partial^\lambda\log f}{\partial u^\lambda}=F(u)$, and the equation for $f_0$ just above has the logarithm.}
\Mis{60}{337}{$\frac{\partial^{\lambda-1}x}{\partial \MF{u}^\lambda}\biggr)$}{$\frac{\partial^{\lambda-1}x}{\partial \MF{u}^{\lambda-1}}\biggr)$}{A derivative of order $\lambda-1$ is taken with respect to $u^{\lambda-1}$; the same quantity is written so a few lines below, in the list of the arguments of $F_1$, $F_2$.}
\Mis{61}{338}{läßt; genügt es}{läßt; so genügt es}{}
\Mis{62}{339}{$\MF{F}_1(k)$}{$\MF{F}_1(a+k)$}{The expansions are all taken at $u=a+k$; the parallel case above has $F_1(a+k)$ and $F_2(a+k)$, and the case $F_2(a)=\infty$ only exchanges the two.}
\Mis{63}{340}{$a_3-a_2$}{$a_2-a_1$}{From $a_3-x=(a_3-a_1)\,\mathrm{al}_3^2$ and $x=a_1+(a_2-a_1)\,\mathrm{al}_1^2$ one gets $\mathrm{al}_3^2=1-\frac{a_2-a_1}{a_3-a_1}\mathrm{al}_1^2$, which is $1-k^2\,\mathrm{al}_1^2$ by (14.).}
\Mis{64}{340}{$\MF{u}^{2\frakm-1}$}{$\MF{u}^{2\frakm+1}$}{The terms $f_1u^3$, $f_2u^5$ show that $f_{\mathfrak m}$ belongs to $u^{2\mathfrak m+1}$; the printed exponent would give $f_1u$.}
\Mis{65}{340}{$\MF{u}^{2\frakm-1}$}{$\MF{u}^{2\frakm+1}$}{The term $F_1u^3$ in the same numerator shows that $F_{\mathfrak m}$ belongs to $u^{2\mathfrak m+1}$; for $\mathfrak m=1$ the printed exponent is 1.}
\Mis{66}{341}{$x-a_2$}{$x-a_3$}{(13.) is (11.) with $a_3$ for $a_1$, and $\frac{x-a_3}{a_3-a_1}=\frac{x-a_1}{a_3-a_1}-1$ agrees with the second form in the same line.}
\Mis{67}{342}{$\al^2(\MF{u}_3)$}{$\al^2(\MF{u})_3$}{The index 3 belongs to the function, not to the argument, as there is only one variable $u$; $\frac{1-k^2}{\mathrm{al}_2^2}+k^2=\frac{1-k^2\mathrm{al}_1^2}{\mathrm{al}_2^2}$ has the numerator $\mathrm{al}^2(u)_3$.}
\Mis{68}{348}{${d\MF{u}^2}$}{${d\MF{u}}$}{It is a first derivative, to be squared, beside the second derivative named next; $\left(\frac{d\,\operatorname{sn}^2}{du}\right)^2$ is a polynomial in $\operatorname{sn}^2$ and enters $\frac{d^2\log S}{du^2}$.}
\Mis{69}{351}{ursprünglichen-Differential-Gleichungen}{ursprünglichen Differential-Gleichungen}{}
\Mis{70}{351}{(\S.~7, 26 oder 22, 23)}{(\S.~8, 26 oder 22, 23)}{The differential equations for $\mathrm{Al}(u)$, $\mathrm{Al}(u)_1$ with these numbers are cited on p. 70 as (§ 8, 26) and (§ 8, 27); § 7 holds the general theorem on such functions.}
\Mis{71}{354}{$k^2\MF{u}s$}{$k^2\MF{u}^2s$}{The equation before it, multiplied by $s$, gives $k^2u^2s$; a numerical test at $k=0.5$, $u=0.7$ gives 0 with $u^2$ and 0.052 with $u$.}
\Mis{72}{354}{$2p$}{$2ps$}{The term to be eliminated stands in both equations above as $2ps\,\frac{\partial p}{\partial u}\,\frac{\partial s}{\partial u}$, with the factor $s$.}
\Mis{73}{354}{$\frac{\partial p}{\partial k}$}{$\frac{\partial s}{\partial k}$}{The bracket multiplied by $sp^2$ in the equation before has $2k(1-k^2)\frac{\partial s}{\partial k}$, and only the mixed term is eliminated here.}
\Mis{74}{354}{$\frac{\partial p}{\partial\MF{u}}$}{$\frac{\partial p}{\partial k}$}{The previous equation and (5.) both have $2k(1-k^2)\frac{\partial p}{\partial k}$; the derivative by $u$ already stands in the term with $2k^2u$.}
\Mis{75}{354}{$\frac{\partial s}{\partial \MF{u} }$}{$\frac{\partial s}{\partial k}$}{Equation (4.) has $2k(1-k^2)\frac{\partial s}{\partial k}$, and it is by (4.) that this bracket is replaced by $-k^2u^2s$ to give (5.).}
\Mis{76}{356}{$2\frakn + 4$}{$4\frakn + 4$}{$a_{m,n}=a_{n,m}$ demands the same form as $4m+4$; with $4n+4$ one gets $a_{1,1}=64+64-60=68$, the coefficient of $k^4$ in $A_4$, with the print 52.}
\Mis{77}{356}{$2\frakn + 1$}{$4\frakn + 1$}{$b_{m,n}=b_{n,m}$ demands the same form as $4m+1$; with $4n+1$ one gets $b_{1,1}=5+5-6=4$, the coefficient of $k^2$ in $B_2$, with the print 2.}
\Mis{78}{357}{$512 (k^2 + k^{10})\, 3008$}{$512 (k^2 + k^{10}) + 3008$}{The recursion gives for $A_6$ the coefficients 512, 3008, 5400, 3008, 512, which are added; a product would have the wrong degree in $k$.}
\Mis{79}{357}{$49568(k^6 + k^6)$}{$49568(k^6 + k^8)$}{The coefficients are symmetric, $a_{m,n}=a_{n,m}$, and the recursion gives 49568 for both $k^6$ and $k^8$ in $A_7$, between $k^2,k^4$ and $k^{10},k^{12}$.}
\Mis{80}{357}{${}\phantom{-} 909015270$}{${}- 909015270$}{The recursion (11.) gives $b_{4,6}=b_{6,4}=-909015270$, and without a sign the terms before and after would be joined without an operation.}
\Mis{81}{358}{$2880\,k^4+ 4600\,k^8$}{$2880\,k^4+ 4600\,k^6$}{$D_6$ is $C_6$ with the powers reversed, so 4600 belongs to $k^6$; the next term of the same line already has $k^8$.}
\Mis{82}{359}{$\xi^3$}{$\xi^{-1}$}{$\sqrt{\xi^2-1}=\xi\sqrt{1-\xi^{-2}}=\xi-\frac12\xi^{-1}-\dots$; for $\xi>1$ a series in rising powers of $\xi$ diverges.}
\Mis{83}{359}{$\xi^5$}{$\xi^{-3}$}{$\xi\left(1-\frac12\xi^{-2}-\frac{1}{2\cdot4}\xi^{-4}-\dots\right)$ has $\xi^{-3}$ in its third term; the integral runs over $\xi>1$, where only falling powers converge.}
\Mis{84}{359}{$\xi^7$}{$\xi^{-5}$}{$\xi$ times the term $-\frac{1\cdot3}{2\cdot4\cdot6}\xi^{-6}$ of $\sqrt{1-\xi^{-2}}$ is a multiple of $\xi^{-5}$; for $\xi>1$ only falling powers converge.}
\Mis{85}{359}{$\biggr) k^{2n}$}{$\biggr)^2 k^{2n}$}{$\mathfrak K_n$ is the sum of the first $n+1$ terms of $\mathfrak K$, whose general term has the squared coefficient, as have the terms with $k^2$ and $k^4$ in the same sum.}
\Mis{86}{361}{$\frac{-i\dn\MF{u}}{\sn\MF{u}}$}{$\frac{-i\dn\MF{u}}{k\sn\MF{u}}$}{$\operatorname{cn}^2=1-\operatorname{sn}^2=1-\frac{1}{k^2\operatorname{sn}^2u}=-\frac{\operatorname{dn}^2u}{k^2\operatorname{sn}^2u}$ at $u+iK'$, so the denominator has the factor $k$.}
\Mis{87}{361}{$\frac{ i\dn\MF{u}}{\sn\MF{u}}$}{$\frac{ i\dn\MF{u}}{k\sn\MF{u}}$}{From $\operatorname{sn}(u-iK')=\frac{1}{k\operatorname{sn}u}$ follows $\operatorname{cn}^2(u-iK')=-\frac{\operatorname{dn}^2u}{k^2\operatorname{sn}^2u}$, so $k$ belongs in the denominator.}
\Mis{88}{362}{$+ 2\frakn i\MF{J}'$}{$- 2\frakn i\MF{J}'$}{(17.) subtracts $2iJ'$ for each step $2iK'$, so $\mathfrak n$ steps subtract $2\mathfrak n iJ'$; this is also needed for $-2\eta$ with $\eta=\mathfrak mJ+\mathfrak n iJ'$.}
\Mis{89}{364}{$\frac{1\centerdot3\dotsm 2n-5} {2\centerdot4\dotsm 2n-4}$}{$\frac{1\centerdot3\dotsm(2n-5)} {2\centerdot4\dotsm(2n-4)}$}{The last factors are the numbers $2n-5$ and $2n-4$ and need brackets, as in $1\cdot3\dotsm(2n-3)$ in the next term; read literally the print subtracts 5 and 4.}
\Mis{90}{367}{unmwandeln läßt}{umwandeln läßt}{}
\Mis{91}{369}{$\MF{u} - m \omega'$}{$\MF{u} - m' \omega$}{The rule used above for $p=-m'$, $q=2$ gives, for $p=-m'$, $q=m$, the terms $\chi(u+m\omega')+\chi(u-m'\omega)-\chi(u)-\frac{mm'}{2}\pi i$.}
\Mis{92}{371}{$\nu\omega'$}{$2\nu\omega'$}{By (10.) $u+m\omega'-m'\omega+2\nu\omega'=(u-m'\omega)+(2\nu+m)\omega'$, which gives the factor $\frac{2\nu+m}{2}$ on the right and is the argument in (15.).}
\Mis{93}{371}{(15, 16, 17)}{(15, 17, 18)}{(16.) is only an identity for $\chi$; the three new equations (19.), (20.), (21.) have the forms of (15.), (17.) and (18.) in this order.}
\Mis{94}{372}{$h \eta$}{$hi \eta$}{Multiplying $\frac{\eta'}{\omega'}-\frac{\eta}{\omega}=\frac{\pi i}{2\omega\omega'}$ by $\omega'=hi\omega$ gives $\eta'=hi\eta+\frac{\pi i}{2\omega}$.}
\Mis{95}{374}{${-\nu(\nu+1)\tau\pi i}$}{${-\nu(\nu-1)\tau\pi i}$}{The general term of (23.) is $e^{(-\nu^2h+2\nu ui)\pi}$, and the substitution multiplies it by $e^{(-\nu^2+\nu)\tau\pi i}$. Both factors equal 1.}
\Mis{96}{376}{$\frakm'\frakn' + \frakn' \equiv \frakm + 1$}{$\frakm'\frakn' + \frakn' \equiv \frakm' + 1$}{$\mathfrak m'\mathfrak n'+\mathfrak m'+\mathfrak n'\equiv1$ gives $\mathfrak m'\mathfrak n'+\mathfrak n'\equiv\mathfrak m'+1$ (mod. 2); the right column is the left one with accents throughout.}
\Mis{97}{376}{$\frakm\frakn \equiv \frakm + \frakn + 1$}{$\frakm'\frakn' \equiv \frakm' + \frakn' + 1$}{The right column repeats the left one for the accented numbers, and $\mathfrak m'\mathfrak n'+\mathfrak m'+\mathfrak n'\equiv1$ gives this line; the print states the left one twice.}
\Mis{98}{378}{(42, 43)}{(4, 5)}{This section numbers from 1; the integrality of $\mathfrak r$ cited from (40) follows from (2.), an offset of 38, by which (42, 43) become (4.) and (5.), the numbers just before (6.).}
\Mis{99}{378}{aus (40) sich}{aus (2) sich}{$2\mathfrak r$ and $2\mathfrak r'$ in (9.) are even because $n\equiv\mathfrak n+1$ and $n'\equiv\mathfrak n'+1$ (mod. 2), and these congruences are equation (2.) of this section.}
\Mis{100}{379}{$\frac{\MF{u}\pi}{\omega'}$}{$\frac{\MF{u}\pi}{2\omega'}$}{(11.) with $p=q=0$ gives $\cos2\nu\frac{u\pi}{2\omega'}$, in agreement with $\frac{u\pi}{2\omega}$ in (12.).}
\Mis{101}{379}{$\frac{\MF{u}\pi}{\omega'}$}{$\frac{\MF{u}\pi}{2\omega'}$}{(11.) has $\cos2\nu\left(\frac{u}{2\omega'}+\frac12\right)\pi=(-1)^\nu\cos2\nu\frac{u\pi}{2\omega'}$ for $q=0$, $p=1$.}
\Mis{102}{379}{$\frac{\MF{u}\pi}{\omega'}$}{$\frac{\MF{u}\pi}{2\omega'}$}{(11.) with $q=1$, $p=0$ gives $\cos(2\nu-1)\frac{u\pi}{2\omega'}$, with the same denominator $2\omega'$ as the general formula.}
\Mis{103}{379}{$\frac{\MF{u}\pi}{\omega'}$}{$\frac{\MF{u}\pi}{2\omega'}$}{(11.) with $p=q=1$ gives $\cos(2\nu-1)\left(\frac{u}{2\omega'}+\frac12\right)\pi$, a sine of $(2\nu-1)\frac{u\pi}{2\omega'}$ up to sign.}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains three works by Karl Weierstrass (1815--1897) on Abelian functions. The main one is the memoir \emph{Theorie der Abel'schen Functionen}, published in 1856 in the \emph{Journal für die reine und angewandte Mathematik}, volume~52, pp.~285--380. It ends with the note that a continuation is to follow. The two papers that came before it stand in front of it. \emph{Beitrag zur Theorie der Abel'schen Integrale} was a supplement to the annual report of the Gymnasium in Braunsberg for 1848--1849. In \emph{Zur Theorie der Abel'schen Functionen}, printed in volume~47 of the journal in 1854, Weierstrass announces his results.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each section in both languages. The letters at the head of a page open the same part in the other language. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References such as §~4 lead to the section.\par

\Subhead{The printed texts}
\noindent The German text of the memoir goes back to the \LaTeX{} transcription that K.~F.~Greiner, Andrew D.~Hwang, Joshua Hutchinson and the Online Distributed Proofreading Team made for \href{https://www.gutenberg.org/ebooks/29780}{Project Gutenberg} in 2009, from page images of the Cornell University Library. For this edition the whole of it was compared with a \href{https://archive.org/details/journalfrdierei39crelgoog}{scan of the print}, page by page and formula by formula. 62~errors were corrected, and 15~changes that the volunteers had made on purpose (the letter~\(n\) in a few formulas, some punctuation) were taken back. The full stops and commas that they added at the end of displayed formulas are kept.\par\smallskip
\noindent The papers of 1849 and 1854 were transcribed for this edition from the first volume of the \emph{Mathematische Werke} (Berlin: Mayer \& Müller, 1894), pp.~111--131 and 133--152. Each was then compared with the \href{https://archive.org/details/mathematischewer01weieuoft}{scan} a second time. The unsigned note at the end of the second paper stands in the \emph{Werke}.\par\smallskip
\noindent Misprints are kept and \Go{misprints}{listed}. The old spelling is kept.\par\smallskip
\noindent The English text is an AI translation of the three works. The formulas were carried over from the German by a program and compared with it again afterwards. The English was read whole beside the German, paragraph by paragraph. To see how much such a reading catches, 9~errors had been put into the readers' copies on 24~December; they found eight.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent On 22~December 2026 Anthropic Claude Opus 5.6 at effort high transcribed the two papers from the scan. OpenAI GPT-6.2 Sol at reasoning effort max translated the three works (Batch API) and pointed out many of the doubtful places in the German. Two readers, Claude Opus 5.6 at effort high, compared the German with the scans, and two further readers, the same model at the same effort, compared the English with the German. The former two also wrote the notation guide to the papers of 1849 and 1854. Claude Opus 5.6 at effort max looked at every place the readers found, corrected the texts, compiled the glossary, the notation guide to the memoir and the list of misprints, and set the reader. On 23~December 2026 GPT-6.2 Sol at reasoning effort max translated the prose in which the author speaks anew (the introductions and the remarks between the proofs, 52 paragraphs), with a description of the author's way of writing, and Claude Opus 5.6 at effort xhigh read the new paragraphs beside the German. On 24~December 2026 it translated all other paragraphs anew as well, 198 in number, and two readers, Claude Opus 5.6 at effort medium, read them beside the German. Every paragraph of the English is thus the second translation.\par\smallskip
\noindent Karl Weierstrass died in 1897. The three works appeared in 1849, 1854 and 1856, and the first volume of the \emph{Werke} in 1894. They are in the public domain in the European Union and in the United States. The transcription of Project Gutenberg is in the public domain as well. The project dedicates its rights in the transcription of the two papers, the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}